\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Weyl problems for convex co-compact and geometrically finite hyperbolic 3-manifolds, and regularity of convex surfaces in de Sitter space},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremoneprime}{Theorem 1$'$}
\newtheorem*{theoremtwo}{Theorem 2}
\newtheorem*{corollarythree}{Corollary 3}
\newtheorem*{corollaryfour}{Corollary 4}
\newtheorem*{theoremfive}{Theorem 5}
\newtheorem*{theoremsix}{Theorem 6}
\newtheorem*{corollaryseven}{Corollary 7}
\newtheorem*{theoremeight}{Theorem 8}
\newtheorem*{theoremnine}{Theorem 9}
\newtheorem*{theoremten}{Theorem 10}
\newtheorem*{theoremeleven}{Theorem 11}
\newtheorem*{theoremtwelve}{Theorem 12}
\newtheorem*{theoremthirteen}{Theorem 13}
\newtheorem*{theoremfivei}{Theorem 5(i)}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\sys}{\mathrm{sys}}
\newcommand{\sysess}{\mathrm{sys}_{\mathrm{ess}}}
\newcommand{\diam}{\mathrm{diam}}
\newcommand{\Haus}{\mathcal{H}^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\CC}{\mathrm{CC}}
\newcommand{\QF}{\mathcal{QF}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\ch}{\mathrm{ch}}
\newcommand{\dist}{\mathrm{dist}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\PSL}{\mathrm{PSL}_2(\C)}
\newcommand{\MA}{\mathrm{MA}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\Nb}{N^1}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Dome}{Dome}

\title[The Weyl problems and regularity in de Sitter space]{The Weyl problems for convex co-compact and geometrically finite hyperbolic 3-manifolds, and regularity of convex surfaces in de Sitter space}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 53C45, 57K32; Secondary 53C42, 53C50, 52A55, 35J96, 30F40}
\keywords{Weyl problem, dual metric, convex co-compact manifolds, geometrically finite manifolds, de Sitter space}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
Let $M$ be a compact $3$-manifold with convex co-compact interior and boundary components of genus at least two. We prove that every length metric on $\partial M$ of Alexandrov curvature at most $1$, without closed geodesics of length at most $2\pi$ contractible in $M$, is the dual metric of the boundary of a compact convex submanifold of a convex co-compact manifold homeomorphic to $\mathrm{int}\,M$, as Schlenker proved for smooth metrics with $K<1$. We also answer affirmatively Schlenker's question on surfaces in $\Hy^3$ with prescribed third fundamental form and a round circle at infinity, for pinched negative curvature, or a convex pole and pinched negative curvature near infinity. Further, metrics of curvature at least $-1$ are induced metrics of such boundaries, except possibly explicit data on $I$-bundles and handlebodies, as Labourie proved for smooth metrics with $K>-1$; both existence theorems extend, without exceptions, to geometrically finite manifolds with rank-two cusps; mixed data (conformal structures, induced and dual metrics on different components), neither all induced nor all conformal, are realized for incompressible boundary, extending a theorem of Chen and Schlenker; and convex realizations of smooth dual metrics with $K<1$ are smooth and strictly convex in these settings, and unique for cusps.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $M$ be a compact hyperbolic $3$-manifold with convex boundary. Besides its induced metric, each boundary component carries a \emph{dual metric}: the intrinsic metric of the set of its supporting planes, viewed as points of de Sitter space $\dS^3$, taken modulo the holonomy. For a smooth strictly convex boundary it is the third fundamental form. The Weyl problem and its dual ask which metrics occur as induced and as dual metrics, and whether they determine $M$.

When $M$ is a ball, Hodgson and Rivin~\cite{HR93} characterized the dual metrics of compact convex polyhedra, and Schlenker~\cite[Th\'eor\`eme~7.3]{Schlenker96} the third fundamental forms of smooth strictly convex bodies: they are the metrics on $S^2$ of curvature less than $1$ whose closed geodesics have length greater than $2\pi$, and each is realized by a unique body. Labourie and Schlenker~\cite{LS00} proved the analogous statement for Fuchsian manifolds, and Schlenker~\cite[Theorem~0.2]{Schlenker06} extended it to compact manifolds $M$ that admit a convex co-compact hyperbolic metric: a smooth metric on $\partial M$ of curvature less than $1$ whose closed geodesics that are contractible in $M$ have length greater than $2\pi$ is the third fundamental form of the boundary for exactly one hyperbolic metric on $M$, up to isotopy, with smooth strictly convex boundary. Davis and Moussong~\cite[\S7.4]{DM99} announced that Moussong had extended the theorems of Hodgson--Rivin and Schlenker for the ball to general length metrics on the $2$-sphere, using Rivin's theorem and ideas of Aleksandrov; we know of no written proof other than that of the existence part in~\cite{PaperH}. Prosanov~\cite[Theorem~1.10]{Prosanov25} proved the polyhedral analogue of~\cite[Theorem~0.2]{Schlenker06} when all boundary components have genus at least two, and noted that the corresponding results for general dual metrics are still not known~\cite[\S1.2]{Prosanov25}.

In the companion paper~\cite{PaperH} we realized general metrics as dual metrics in three settings: CAT(1) metrics on $S^2$ whose closed geodesics are longer than $2\pi$, by convex bodies; metrics of curvature at most $1$ without contractible closed geodesics of length at most $2\pi$ on surfaces of genus at least two, by convex surfaces invariant under Fuchsian groups; and such metrics on the torus, as Gauss images of cusps. This is the case $k=+1$ of a conjecture of Labeni~\cite[Conjecture~1.2.5]{Labeni20}, whose cases $k=0$ and $k=-1$ are due to Fillastre and Slutskiy~\cite{FS19} and to Labeni~\cite{Labeni22}. In this paper we extend the existence theorem to convex co-compact manifolds and to geometrically finite manifolds whose cusps all have rank two, we show that, in all these settings, convex realizations of smooth metrics with curvature less than $1$ are smooth and strictly convex, and we prove the corresponding existence theorems for the induced metric and metrics of curvature at least $-1$ (\S\ref{sec:introind}). We also realize mixed boundary data (\S\ref{sec:intromixed}), and we prove that smooth strictly convex cusps are determined by their third fundamental form (Theorem~11). Finally, we answer a question of Schlenker on complete surfaces with prescribed third fundamental form and a round circle at infinity, for two classes of metrics (\S\ref{sec:introcomplete}).

\subsection{Convex co-compact manifolds}
A closed curve in the boundary of a $3$-manifold $M$ is \emph{contractible in $M$} if it is null-homotopic in $M$; if $\partial M$ is compressible, as for handlebodies, this includes curves that are essential in $\partial M$. Let $M$ be a compact $3$-manifold with boundary components $S_1,\dots,S_r$, let $N$ be a convex co-compact hyperbolic $3$-manifold, $Q\subset N$ a compact convex submanifold containing the convex core in its interior, and $h\colon M\to Q$ a homeomorphism. The dual metric of each boundary component $h(S_j)$ of $Q$ is a length metric on a closed surface, and an isometry $\psi$ from it to a metric on $S_j$ is \emph{in the marking class of $h$} if $\psi\circ G_j\circ h|_{S_j}$ is isotopic to the identity of $S_j$, where $G_j$ is the canonical identification of $h(S_j)$ with its dual surface: it maps a point $z$ to the supporting plane of $Q$ orthogonal to the geodesic ray from the nearest point of the convex core through $z$ (Definition~\ref{def:ccmarking}).

\begin{theoremone}
Let $M$ be a compact connected orientable $3$-manifold whose interior admits a convex co-compact hyperbolic metric, with nonempty boundary whose components $S_1,\dots,S_r$ have genus at least two. Let $d$ be a length metric on $\partial M$ which, on each component, has curvature at most $1$ in the sense of Alexandrov and has no closed geodesic of length at most $2\pi$ that is contractible in $M$. Then there are a convex co-compact hyperbolic manifold $N$, a compact convex submanifold $Q$ of $N$ containing the convex core in its interior, and a homeomorphism $h\colon M\to Q$ such that for every $j$ the dual metric of $h(S_j)$ is isometric to $(S_j,d|_{S_j})$ by an isometry in the marking class of $h$.
\end{theoremone}

The homeomorphism $h$ extends, by collars of $\partial M$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$ (Proposition~\ref{prop:cctop}), and for compact $M$ with nonempty boundary and convex co-compact interior, the condition on the genus excludes only the ball, the case of~\cite{PaperH}, and the solid torus. Theorem~1 says that the metrics $d|_{S_j}$ are realized simultaneously as the induced metrics, modulo their stabilizers, of convex spacelike surfaces in $\dS^3$ invariant under subgroups of one convex co-compact group. For smooth metrics of curvature less than $1$, the existence part of~\cite[Theorem~0.2]{Schlenker06} gives such a realization, with smooth strictly convex boundary. Schlenker asked in~\cite[\S11]{Schlenker03} whether such results extend to metrics without regularity, for the induced metric and for the third fundamental form; Theorem~1 gives the existence part of the second question, and Theorem~8 (\S\ref{sec:introind}) that of the first, apart from the exceptional data in Theorem~8. The realization of a single surface invariant under a Fuchsian group is the case treated in~\cite[\S9]{PaperH}.

For $M=S\times[0,1]$, with $S$ a closed orientable surface of genus $g\ge2$, the manifold $N$ is quasi-Fuchsian, a compact convex submanifold of $N$ containing the convex core in its interior is homeomorphic to $S\times[0,1]$ (Lemma~\ref{lem:topology}), and the dual metrics of its two boundary components are length metrics on closed surfaces identified with $S$ through the holonomy (Definition~\ref{def:qfreal}). Theorem~1 then reads as follows.

\begin{theoremoneprime}[$M=S\times{[0,1]}$]
Let $d_+$ and $d_-$ be length metrics on $S$ of curvature at most $1$ in the sense of Alexandrov, neither of which has a contractible closed geodesic of length at most $2\pi$. Then there are a quasi-Fuchsian representation $\varrho\colon\pi_1S\to\PSL$ and a compact convex submanifold $Q$ of $\Hy^3/\varrho(\pi_1S)$, containing the convex core in its interior, such that the dual metrics of the two boundary components of $Q$ are isometric to $d_+$ and $d_-$ by isometries in the marking class.
\end{theoremoneprime}

Theorem~1$'$ is the counterpart of Slutskiy's theorem for the induced metric~\cite{Slutskiy18}, and for smooth metrics of curvature less than $1$ its realization is unique (Corollary~4(c)).

The proof follows the scheme of~\cite{PaperH}. We approximate $d$ by smooth metrics with control of area~\cite[Appendix~A]{PaperH}, realize the approximants by Schlenker's theorem~\cite[Theorem~0.2]{Schlenker06}, whose steps specific to the third fundamental form include~\cite[Lemma~6.10, Lemma~7.2 to Corollary~7.7, and Proposition~9.12]{Schlenker06}, prove that the realizations subconverge, and identify the limit. Compactness is the main step. We begin with Theorem~1$'$, in Sections~\ref{sec:qf} and~\ref{sec:limit}. Compared with the Fuchsian case, two further degenerations have to be excluded: the holonomies may diverge in the quasi-Fuchsian space, and the boundary may approach the convex core, where the dual metric degenerates to a pseudo-metric~\cite[\S1.2]{Prosanov25}. We first bound from above the distance from the boundary to the convex core (Proposition~\ref{prop:A}), using the caps and rank-one limits of~\cite[\S7.4]{PaperH}. An orbit separation lemma (Lemma~\ref{lem:OS}) turns the lower bound on the essential systole into a uniform discreteness of orbits on the dual surfaces; it gives a lower bound for the systole of the boundary of the convex core (Lemma~\ref{lem:P}), and then a lower bound for the distance from the boundary to the convex core (Proposition~\ref{prop:C}). The Lipschitz nearest-point map from the dual surface to the boundary of the convex core, Sullivan's theorem and Bers' simultaneous uniformization then give compactness in the quasi-Fuchsian space (Proposition~\ref{prop:B}). The limit is identified in local dome charts by the rigidity lemma of~\cite{PaperH} (Section~\ref{sec:limit}). In Section~\ref{sec:cc} we explain the changes needed for general $M$.

\subsection{Regularity}\label{sec:introreg}
The realizations of~\cite{PaperH} and of Theorems~1 and~6 are convex, but they are obtained as limits, and the construction gives no information on their regularity, even for smooth metrics. In all these settings, convex realizations of smooth metrics with curvature less than $1$ are smooth.

\begin{theoremtwo}
Let $d$ be a $C^\infty$ Riemannian metric of curvature $K_d<1$ on a closed orientable surface $S$, and suppose that $d$ is isometric to the dual metric of one of the following:
\begin{enumerate}[label=(\alph*)]
\item a compact convex set $K\subset\Hy^3$ with nonempty interior, if $S=S^2$;
\item the boundary component $\partial^+K$ of a Fuchsian convex set $K$, as in~\cite[Theorem~9.1]{PaperH}, modulo the group, if $S$ has genus at least two;
\item a cusp $G$, as in~\cite[Definition~10.1]{PaperH}, modulo its lattice, if $S=T^2$;
\item a boundary component of a compact convex submanifold $Q$ of a quasi-Fuchsian manifold that contains the convex core in its interior, if $S$ has genus at least two;
\item a boundary component of a closed convex subset $Q$ of a hyperbolic $3$-manifold $N$, as in~\S\ref{sec:ccsets}, with $N_\eps(\CC(N))\subset Q\subset N_H(\CC(N))$ for some $0<\eps\le H$, where $N$ is convex co-compact, or geometrically finite with all cusps of rank two, if $S$ has genus at least two.
\end{enumerate}
Then the boundary surface in question is a $C^\infty$ surface with positive definite second fundamental form, and its third fundamental form is isometric to $d$: every isometry from its dual metric onto $(S,d)$, composed with the Gauss map, is a $C^\infty$ isometry.
\end{theoremtwo}

In case~(a) the interior of $K$ is nonempty as soon as the closed geodesics of $d$ are longer than $2\pi$, because convex sets with empty interior have dual metrics of systole $2\pi$~\cite[\S2.4]{PaperH}. The proof is local (Theorem~\ref{thm:Cinfty}): wherever the dual metric is locally isometric to a smooth metric of curvature less than $1$, the boundary is smooth and strictly convex. Case~(d) is the quasi-Fuchsian case of~(e). For convex co-compact $N$, the sets $Q$ in~(e) are the compact convex submanifolds containing the convex core in their interior, as in Theorem~1.

For the induced metric the corresponding statement is Pogorelov's regularity theorem~\cite{Pogorelov73}, which~\cite[Theorem~1.10]{FIV16} quotes for $\Hy^3$ in the following form: a convex surface in $\Hy^3$ whose induced metric is regular, with curvature greater than $-1$, is regular. In~\cite{FIV16} it is combined with an existence theorem for general metrics to obtain smooth cusps with prescribed induced metric~\cite[Theorem~1.2]{FIV16}. On the de Sitter side, Milka~\cite{Milka85} announced without proof that convex hypersurfaces in de Sitter space whose curvature is bounded on both sides and less than $1$ are smooth in Alexandrov's sense, that is $C^1$, and strictly convex, which is the first step of Theorem~2 (Theorem~\ref{thm:C1}). Hodgson and Rivin~\cite[\S10]{HR93}, \cite{HR94} announced the smooth case of their characterization, with related regularity results, for a forthcoming paper by Rivin; we know of no such paper. Sokolov~\cite{Sokolov77} proved higher regularity of convex surfaces in Minkowski space once they are known to be $C^1$, and Spruck and Xiao~\cite{SX12} constructed smooth convex spacelike hypersurfaces of constant curvature in de Sitter space by a priori estimates for a Dirichlet problem. Our proof reduces Theorem~2 to an Alexandrov solution of a Monge--Amp\`ere equation (Theorem~5). From there the argument is the standard bootstrap of Alexandrov, Caffarelli and Schauder, as for the induced metric.

\begin{corollarythree}
Let $d$ be a $C^\infty$ metric on the torus $T^2$ of curvature $K_d<1$ without contractible closed geodesics of length at most $2\pi$. Then $d$ is the third fundamental form of a hyperbolic cusp with $C^\infty$ strictly convex boundary.
\end{corollarythree}

Labeni lists this smooth torus case as an open question in~\cite[Table~1.2]{Labeni20}. Fillastre and Izmestiev, who proved the polyhedral version with uniqueness~\cite[Theorem~A]{FI11}, pose the problem for geometrically finite manifolds, for smooth and for polyhedral boundary, and ask similar questions for the dual metric~\cite[\S1.2.2]{FI09}; they note that an extension of~\cite{Schlenker06} to cusped manifolds would give the smooth analogue of their theorem~\cite[\S1.4]{FI11}. Corollary~3 follows from the existence theorem of~\cite{PaperH} and Theorem~2. It is the existence half of this smooth analogue. The uniqueness half is the following theorem, which, with Theorem~2(c), also gives uniqueness among all convex cusps. Here a cusp $(G,\Lambda)$ is invariant under the group $T_\Lambda$ of horizontal translations by a lattice $\Lambda\subset\R^2$, as in~\cite[Definition~10.1]{PaperH}; it is \emph{smooth and strictly convex} if its boundary is a $C^\infty$ surface with positive definite second fundamental form; and an isometry $g$ of $\Hy^3$ with $g(\partial G_2)=\partial G_1$ and $gT_{\Lambda_2}g^{-1}=T_{\Lambda_1}$ \emph{induces} the map $\partial G_2/\Lambda_2\to\partial G_1/\Lambda_1$ that it defines; if moreover $g(G_2)=G_1$, then $g$, acting on $\dS^3$, maps the dual surface of $G_2$ onto that of $G_1$ (\S\ref{sec:paperH}), and it also induces the map between the Gauss images that it defines. Isometries between $C^\infty$ Riemannian metrics are $C^\infty$~\cite{MS39}.

\begin{theoremeleven}
Let $h$ be a $C^\infty$ metric of curvature $K_h<1$ on $T^2$. Up to isometries of $\Hy^3$, there is at most one smooth strictly convex cusp whose third fundamental form is isometric to $h$. More precisely, let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be smooth strictly convex cusps, and let $\Phi$ be an isometry from the third fundamental form of $\partial G_2/\Lambda_2$ onto that of $\partial G_1/\Lambda_1$. Then there is an isometry $g$ of $\Hy^3$ with $g(\infty)=\infty$, $g(G_2)=G_1$ and $gT_{\Lambda_2}g^{-1}=T_{\Lambda_1}$ that induces $\Phi$, and $g$ is unique up to composition with the elements of $T_{\Lambda_1}$. Moreover, any two convex cusps whose Gauss images are isometric to $h$ are smooth and strictly convex, and every isometry between their Gauss images is induced by an isometry $g$ of $\Hy^3$ as above. In particular, if $h$ has no contractible closed geodesic of length at most $2\pi$, the cusp of Corollary~3 is the only convex cusp, up to isometries of $\Hy^3$, whose Gauss image is isometric to $h$.
\end{theoremeleven}

On the torus with the metric $h$, the logarithm of the dome radius of a cusp satisfies a Monge--Amp\`ere equation that contains it only through its derivatives, and a comparison at a maximum point shows that two solutions differ by a constant, which corresponds to a dilation. We also prove the infinitesimal rigidity of smooth strictly convex cusps, for the induced metric and for the third fundamental form (Proposition~\ref{prop:cuspinfrig}), through infinitesimal bendings of periodic convex graphs in Euclidean space. For metrics on the disc that are lifts of torus metrics, Theorem~11 answers the uniqueness part of a question of Schlenker on surfaces in $\Hy^3$ with prescribed third fundamental form whose ideal boundary is a point~\cite[Question~4.12]{Schlenker20}, among surfaces invariant under the corresponding rank-two parabolic group.

\begin{corollaryfour}
\begin{enumerate}[label=(\alph*)]
\item Let $d$ be a $C^\infty$ metric on $S^2$ of curvature $K_d<1$ whose closed geodesics have length greater than $2\pi$. Then any two compact convex bodies in $\Hy^3$ whose dual metrics are isometric to $d$ are congruent.
\item Let $d$ be a $C^\infty$ metric of curvature $K_d<1$ on a closed surface of genus at least two, without contractible closed geodesics of length at most $2\pi$. Then any two Fuchsian convex realizations of $d$, as in~\cite[Theorem~9.1]{PaperH}, are congruent by an isometry of $\Hy^3$ conjugating the groups.
\item Let $d_+,d_-$ be $C^\infty$ metrics as in~(b) on a closed surface $S$ of genus at least two. Then the realization of Theorem~1$'$ is unique: if $Q_i=K_i/\varrho_i(\pi_1S)\subset\Hy^3/\varrho_i(\pi_1S)$, $i=1,2$, are as there, then there is an isometry $Q_1\to Q_2$ compatible with the markings: it maps $\partial_\pm Q_1$ to $\partial_\pm Q_2$, and it lifts to some $A\in\Isom(\Hy^3)$ with $A\varrho_1(\gamma)A^{-1}=\varrho_2(\gamma)$ for all $\gamma\in\pi_1S$ and $A(K_1)=K_2$.
\end{enumerate}
\end{corollaryfour}

Corollary~4 removes the smoothness assumption on the competitors in the uniqueness statements recalled above; uniqueness for general $M$ and for general metrics is discussed in Section~\ref{sec:remarks}. For general metrics on the sphere, Milka proved uniqueness for closed convex surfaces in de Sitter space that are close to a totally geodesic sphere~\cite[Theorem~1]{Milka86}, equivalently for convex bodies contained in a ball of radius $\mathrm{arsinh}\,1$, and stated the general case as open; he also stated uniqueness for regular strictly convex surfaces~\cite[Theorem~2]{Milka86}.

\subsection{The local dual Gauss--Bonnet identity}
Let $G\subset\Hy^3$ be a closed convex set. In the upper half-space model, a supporting plane not through the point $\infty$ with $G$ outside it is a hemisphere $\partial D(c,\rho(c))$, where $\rho(c)$ is the Euclidean distance from $(c,0)$ to $G$. On an open set $U\subset\R^2$ of centres where the nearest points have heights bounded away from zero (a \emph{dome chart}, Definition~\ref{def:domechart}), the map $c\mapsto\partial D(c,\rho(c))$ parametrizes an open set of supporting planes, and the de Sitter metric becomes the chart metric $\delta=(|dc|^2-d\rho^2)/\rho^2$, which agrees with the dual metric at small scales. For $B\subset U$ let $T(B)\subset\partial G$ be the set of points at which the planes $\partial D(c,\rho(c))$, $c\in B$, touch $G$.

\begin{theoremfive}
Let $(G,U,t_{\min})$ be a dome chart, and put $w=(|c|^2-\rho^2)/2$, a convex function.
\begin{enumerate}[label=(\roman*)]
\item For every Borel set $B$ with compact closure in $U$,
\[
\mathrm{area}\,T(B)=|B|_\delta-\omega_\delta(B),
\]
where $|\cdot|_\delta$ is the area and $\omega_\delta$ the curvature measure of the metric $\delta$, a metric of bounded curvature in the sense of Alexandrov.
\item Suppose that $\delta$ is locally isometric to a $C^2$ Riemannian metric $d$ whose curvature $K_d$ satisfies $-\Lambda_0\le K_d\le 1-\lambda_0$ with $\lambda_0>0$. Then $w$ is strictly convex and locally $C^{1,\alpha}$, and it is an Alexandrov solution of
\[
\det D^2w=(1-K_d)\,(1-|\nabla\rho|^2)^2,\qquad \rho^2=|c|^2-2w,
\]
where $K_d$ is evaluated through the local isometry.
\end{enumerate}
\end{theoremfive}

In words, the area of the part of $\partial G$ touched by a set of supporting planes is the dual area of that set minus its dual curvature. For smooth strictly convex boundaries, (i) is the Gauss equation $(1-K_{\III})\,dA_{\III}=dA_{\mathrm{I}}$, and for polyhedra it expresses that a face of area $a$ is dual to a cone point of angle $2\pi+a$~\cite{HR93}. The term $|B|_\delta$ is the area measure of the polar boundary introduced for general convex bodies by Bertrand and Castillon~\cite{BC23}, see also~\cite{Kohlmann91}. The analogue of~(i) for the induced metric, for general convex sets in $\Hy^3$, was stated by Alexandrov and Pogorelov and proved by Veronelli~\cite[Theorem~11 and Remark~13]{Veronelli19}. The dome chart is the half-space model of the steady-state region of de Sitter space used by Montiel~\cite{Montiel03} and by Spruck and Xiao~\cite{SX12}; the formula for the touching points is in~\cite[\S8]{Montiel03}, and the convexity criterion and the Legendre duality between $w$ and the lower boundary of $G$ are in~\cite[(1.28), Lemma~2.1, Theorem~2.2]{SX12}. For smooth data the equation in~(ii) follows from the formulas of~\cite[(1.23), (1.26)]{SX12} and the Gauss equation; what is new is that it holds in the weak sense for arbitrary convex sets.

\subsection{Geometrically finite manifolds}
Let $M$ be a compact connected orientable $3$-manifold with $\partial M=T_1\sqcup\dots\sqcup T_k\sqcup\partial_0M$, where $k\ge1$, the $T_i$ are tori, and $\partial_0M\ne\emptyset$ has components $S_1,\dots,S_r$ of genus at least two. Assume that $\mathrm{int}\,M$ carries a geometrically finite hyperbolic metric whose maximal parabolic subgroups are exactly the conjugates of the images of the $\pi_1T_i$; these are then of rank two, since $\pi_1T_i\cong\mathbb Z^2$ injects into $\pi_1M$: $T_i$ is incompressible, as $M$, whose interior is hyperbolic, is irreducible and is not a solid torus. For a homeomorphism $h$ from $M\setminus(T_1\cup\dots\cup T_k)$ onto a closed convex set $Q$ (\S\ref{sec:ccsets}), isometries in the marking class of $h$ are defined as in~\S1.1, with the boundary components $h(S_j)$ of $Q$; a homeomorphism $\phi\colon h(S_j)\to S_j$, such as the $C^\infty$ isometry of Corollary~7, is in the marking class of $h$ if $\phi\circ h|_{S_j}$ is isotopic to the identity of $S_j$ (Definition~\ref{def:ccmarking}).

\begin{theoremsix}
Let $M$ be as above, and let $d$ be a length metric on $\partial_0M$ which, on each component, has curvature at most $1$ in the sense of Alexandrov and has no closed geodesic of length at most $2\pi$ that is contractible in $M$. Then there are a geometrically finite hyperbolic manifold $N$, a closed convex subset $Q$ of $N$ with $N_\eps(\CC(N))\subset Q\subset N_H(\CC(N))$ for some $0<\eps\le H$, and a homeomorphism $h\colon M\setminus(T_1\cup\dots\cup T_k)\to Q$, such that the maximal parabolic subgroups of $\pi_1N$ are exactly the conjugates of the images of the $\pi_1T_i$ under $h_*$, and for every $j$ the dual metric of $h(S_j)$ is isometric to $(S_j,d|_{S_j})$ by an isometry in the marking class of $h$.
\end{theoremsix}

\begin{corollaryseven}
In Theorem~6, if moreover $d$ is $C^\infty$ with curvature $K_d<1$, then for all $N$, $Q$ and $h$ as there, $\partial Q$ is a $C^\infty$ surface with positive definite second fundamental form, and its third fundamental form is isometric to $d$ by a $C^\infty$ isometry in the marking class of $h$.
\end{corollaryseven}

As in Theorem~1, $h$ extends, by collars of $\partial_0M$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$, which carries the end at each $T_i$ onto a cusp (Section~\ref{sec:gf}). Corollary~7 is Theorem~6 combined with Theorem~2(e). Schlenker guesses at the end of~\cite{Schlenker06} that his theorems extend to geometrically finite manifolds, and names a manifold with one cusp and one torus boundary component as an interesting and simple case. Corollary~3 and Theorem~11 give the existence and the uniqueness in the third fundamental form version of this case, and Theorem~6 with Corollary~7 gives the existence half of this version for geometrically finite manifolds with rank-two cusps whose other boundary components have genus at least two. Dular notes that the results of Labourie and Schlenker that he uses in the convex co-compact case are not known in the geometrically finite case~\cite[p.~3]{Dul26}. We prove Theorem~6 by filling the cusps along arbitrary slopes, realizing smooth approximations of the data on the filled manifolds by Schlenker's theorem~\cite[Theorem~0.2]{Schlenker06}, and passing to the limit: the compactness argument of Section~\ref{sec:cc} applies uniformly along the sequence of filled manifolds, and by Magid's filling theorem with fixed conformal boundary~\cite{Mag12} and the drilling theorem~\cite{BB04} the filled structures converge strongly~\cite{McM99} to a geometrically finite structure on $\mathrm{int}\,M$. Dular uses the same scheme, filling the cusps with fixed conformal boundary, in~\cite[\S4]{Dul26}, and~\cite[Corollary~4.4]{Dul26} proves the strong convergence of the fillings when their conformal boundaries converge, for compressible boundary as well; it contains the strong convergence in Propositions~\ref{prop:filling} and~\ref{prop:strong}. We give a proof independent of~\cite{Dul26}, from~\cite{Mag12,BB04,FPS22b,McM99}; the dependencies are listed in Section~\ref{sec:extres}.

\subsection{The induced metric}\label{sec:introind}
For smooth data, Labourie~\cite{Lab92} proved that, for $M$ as in Theorem~1, every smooth metric on $\partial M$ of curvature greater than $-1$ is the induced metric of the boundary for a hyperbolic metric on $M$ with smooth strictly convex boundary, and Schlenker~\cite[Theorem~0.1]{Schlenker06} proved that this metric is unique up to isotopy. Metrics of curvature at least $-1$ in the sense of Alexandrov were realized in quasi-Fuchsian manifolds by Slutskiy~\cite{Slutskiy18}, and in cusps by Fillastre, Izmestiev and Veronelli~\cite{FIV16}, who raise the question of realizing such metrics on surfaces of genus greater than one as the convex boundary of more general compact hyperbolic manifolds~\cite[\S1.2]{FIV16}. Schlenker's survey~\cite[\S2.3]{Schlenker25} states the realization of such metrics, when their curvature is greater than $-1$, in all convex co-compact manifolds, with a reference to~\cite{Slutskiy18}, which treats $M=S\times[0,1]$. Prosanov~\cite[Theorem~A]{Prosanov22} proved, for $M$ as in Theorem~1, that every convex hyperbolic cone-metric on $\partial M$, with explicit exceptions, is induced on the boundary by a bent metric on $M$, a hyperbolic metric with convex boundary that generalizes convex polyhedral boundary. In a recent preprint Dular and Schlenker~\cite{DS26} prove Thurston's conjecture that a convex co-compact hyperbolic manifold is determined by the induced metric on the boundary of its convex core.

A \emph{CBB$(-1)$ metric} on a closed surface is a length metric inducing its topology that has curvature at least $-1$ in the sense of Alexandrov. A metric $d$ on $\partial M$ is CBB$(-1)$ if each $d|_{S_j}$ is, and it is \emph{hyperbolic} on $S_j$ if $d|_{S_j}$ is locally isometric to $\Hy^2$. If $M=S\times[0,1]$, a metric on $\partial M$ is \emph{proto-Fuchsian} if it is hyperbolic and its restrictions to $S\times\{0\}$ and $S\times\{1\}$ are isotopic through the product structure; if $M$ is the orientable twisted $I$-bundle over a closed non-orientable surface, it is \emph{twisted proto-Fuchsian} if it is hyperbolic and isotopic to its image under the deck involution of $\partial M$ over the base. A \emph{degenerate realization} of such a metric is a discrete faithful representation of $\pi_1M$ whose limit set is the ideal boundary of a plane $P$, together with equivariant isometries from the components of $(\partial M,d)$ onto quotients of $P$; Definition~\ref{def:pf}(c) gives the precise conditions. If $M$ is a handlebody, a metric on $\partial M$ is \emph{doubled} if it is the metric of the quotient, by a convex co-compact representation $\varrho$ of $\pi_1M$ preserving a plane $P$ with limit set a proper subset of $\partial_\infty P$, of the abstract double of a $\varrho$-invariant closed convex set $K\subset P$ that contains the convex hull of the limit set and has compact quotient, with the compatibility of markings of Definition~\ref{def:doubled}; such a quotient is a \emph{degenerate realization of the second kind}.

\begin{theoremeight}
Let $M$ be as in Theorem~1, and let $d$ be a CBB$(-1)$ metric on $\partial M$. Then one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item There are a convex co-compact hyperbolic manifold $N$, a compact convex submanifold $Q$ of $N$ containing the convex core $\CC(N)$, and a homeomorphism $h\colon M\to Q$ such that, for every $j$, $h|_{S_j}$ is an isometry from $(S_j,d|_{S_j})$ onto the boundary component $h(S_j)$ of $Q$ with its intrinsic metric. The homeomorphism $h$ extends, by collars of $\partial M$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$, and $h(S_j)\subset\CC(N)$ if and only if $d|_{S_j}$ is hyperbolic, and then $h(S_j)$ is a component of $\partial\CC(N)$.
\item $M$ is an $I$-bundle over a closed surface and $d$ is proto-Fuchsian or twisted proto-Fuchsian.
\item $M$ is a handlebody and $d$ is doubled, that is, $d$ has a degenerate realization of the second kind.
\end{enumerate}
In case~(ii), $d$ has a degenerate realization.
\end{theoremeight}

In~(i), $\partial\CC(N)$ is the frontier of $\CC(N)$ in $N$, which is $\CC(N)$ itself if $\CC(N)$ is a surface. For smooth metrics of curvature greater than $-1$, Labourie's theorem gives a realization as in~(i) with smooth strictly convex boundary.

\begin{theoremnine}
Let $M$ be as in Theorem~6, and let $d$ be a CBB$(-1)$ metric on $\partial_0M$. Then there are a geometrically finite hyperbolic manifold $N$, a closed convex subset $Q$ of $N$ with compact boundary and $\CC(N)\subset Q\subset N_H(\CC(N))$, where $H$ depends only on the genera and the diameters of the components of $(\partial_0M,d)$, and a homeomorphism $h\colon M\setminus(T_1\cup\dots\cup T_k)\to Q$, such that the maximal parabolic subgroups of $\pi_1N$ are exactly the conjugates of the images of the $\pi_1T_i$ under $h_*$, and for every $j$, $h|_{S_j}$ is an isometry from $(S_j,d|_{S_j})$ onto the boundary component $h(S_j)$ of $Q$ with its intrinsic metric. Moreover, $h(S_j)\subset\CC(N)$ if and only if $d|_{S_j}$ is hyperbolic, and then $h(S_j)$ is a component of $\partial\CC(N)$.
\end{theoremnine}

In Theorem~8(i) and in Theorem~9, the isometry from $(S_j,d|_{S_j})$ onto $h(S_j)$ is $h|_{S_j}$ itself, so the boundary identification is fixed by isotopy, not only by equivariance (compare the Dehn twists about meridians in~\S\ref{sec:ccsets}). As in Theorem~6, $h$ extends, by collars of $\partial_0M$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$, which carries the end at each $T_i$ onto a cusp (Section~\ref{sec:indgf}). The exceptional data of Theorem~8 are treated in~\S\ref{sec:indcond}, using~\cite[Corollary~4.8]{DS26}, and a conditional regularity result for smooth data in Theorem~9 is in~\S\ref{sec:indgfsmooth}.

We prove Theorem~8 by the scheme of the proof of Theorem~1, with Labourie's theorem in place of Schlenker's. The distance from the boundary to the convex core is bounded above by an area argument, but not below, so the limit convex set may touch the convex core or lie in a plane; in the second case $M$ is an $I$-bundle over a closed surface or a handlebody, and the data are proto-Fuchsian, twisted proto-Fuchsian or doubled. The limit is identified through the continuity of the intrinsic metrics of convex surfaces under convergence of the convex sets, which is Alexandrov's convergence theorem for convex surfaces in Euclidean space~\cite[Chapter~III, \S1, Theorem~1]{Ale06}; for hyperbolic space see~\cite{Ale45} and~\cite[\S1.1.4]{Slutskiy18}, where the proof of~\cite{Ale06} is adapted by a Euclidean homothety in the Klein model. We include a proof in the form needed (Proposition~\ref{prop:alexcont}). The marking is fixed through the boundary of the convex core. For Theorem~9 we fill the cusps as in Section~\ref{sec:gf}; the limit convex set then has nonempty interior, since $\pi_1M$ contains a subgroup isomorphic to $\mathbb Z^2$, so Theorem~9 has no exceptional data. Apart from~\cite{PaperH}, the essential inputs are the existence theorems for smooth data (Schlenker's theorem~\cite[Theorem~0.2]{Schlenker06} for the dual metric, Labourie's theorem~\cite{Lab92} for the induced metric, and, for mixed data, the theorem of Chen and Schlenker recalled in~\S\ref{sec:intromixed}), Slutskiy's approximation lemmas~\cite[Lemmas~1.13 and~1.14]{Slutskiy18} for metrics of curvature at least $-1$, and, for geometrically finite manifolds, Magid's filling theorem~\cite[Theorem~1.2]{Mag12} and the drilling theorem of Brock and Bromberg~\cite[Theorem~6.2]{BB04}. The other published results that we use are listed in Section~\ref{sec:extres}.

\subsection{Mixed boundary data}\label{sec:intromixed}
Chen and Schlenker~\cite{CS25} treat convex subsets of convex co-compact hyperbolic manifolds with mixed boundary data: the conformal structure at infinity, and the induced metric or the third fundamental form on their smooth locally convex boundary components. For smooth data on a convex co-compact manifold whose boundary is incompressible and has at least two components, with induced metrics of curvature greater than $-1$ and third fundamental forms of curvature less than $1$ whose contractible closed geodesics are longer than $2\pi$, a realization is given by their theorem~\cite[Theorem~1.6]{CS25}. We extend it to general metrics, and to geometrically finite manifolds with rank-two cusps.

Let $M$ be a compact connected orientable $3$-manifold with $\partial M=T_1\sqcup\dots\sqcup T_c\sqcup\partial_0M$, where $c\ge0$, the $T_a$ are tori, and $\partial_0M=S_1\sqcup\dots\sqcup S_r$ is incompressible in $M$, with $r\ge2$ components of genus at least two. If $c=0$ we assume that $\mathrm{int}\,M$ admits a convex co-compact hyperbolic metric, and if $c\ge1$ that it carries a geometrically finite hyperbolic metric whose maximal parabolic subgroups are exactly the conjugates of the images of the groups $\pi_1T_a$. Fix a partition $\{1,\dots,r\}=I\sqcup J\sqcup\mathcal K$, any part of which may be empty. The \emph{data} are $X=(c_i,d_j,d^*_k)$, where, for $i\in I$, $j\in J$ and $k\in\mathcal K$, $c_i$ is a conformal structure on $S_i$, $d_j$ is a CBB$(-1)$ metric on $S_j$, and $d^*_k$ is a length metric on $S_k$ of curvature at most $1$ in the sense of Alexandrov without closed geodesics of length at most $2\pi$ that are contractible in $M$, that is, in $S_k$. A \emph{realization} of $X$ (Definition~\ref{def:mixreal}) is a triple $(N,Q,h)$, where $N$ is a hyperbolic manifold, convex co-compact if $c=0$ and geometrically finite with cusps exactly at the $T_a$ if $c\ge1$; $Q$ is a closed convex subset of $N$ that contains $\CC(N)$ and the ends of $N$ facing the components $\bar h(S_i)$, $i\in I$, of its conformal boundary; and $h$ is a homeomorphism from $M\setminus(T_1\cup\dots\cup T_c\cup\partial_IM)$ onto $Q$, where $\partial_IM=\bigcup_{i\in I}S_i$, which extends, by collars of $\partial_FM=\partial_0M\setminus\partial_IM$ and $\partial Q$, to a homeomorphism $\bar h$ from $M\setminus(T_1\cup\dots\cup T_c)$ onto the Kleinian manifold of $N$, such that $h|_{S_j}$ is an isometry from $(S_j,d_j)$ onto $h(S_j)$ with the intrinsic metric of $\partial Q$, the dual metric of $h(S_k)$ is isometric to $(S_k,d^*_k)$ by an isometry in the marking class of $h|_{S_k}$, and the conformal structure of $\bar h(S_i)$, pulled back by $\bar h$, is isotopic to $c_i$.

\begin{theoremten}
Let $M$, $I$, $J$, $\mathcal K$ and $X$ be as above.
\begin{enumerate}[label=(\alph*)]
\item If $c=0$ and $I\cup\mathcal K\ne\emptyset$, or if $c\ge1$ and $J\cup\mathcal K\ne\emptyset$, then $X$ has a realization $(N,Q,h)$. Moreover, for $j\in J$, $h(S_j)\subset\CC(N)$ if and only if $d_j$ is hyperbolic, and then $h(S_j)$ is a component of $\partial\CC(N)$; and $Q$ lies in a bounded neighbourhood of $\CC(N)$ if and only if $I=\emptyset$.
\item If $c=0$ and $I=\mathcal K=\emptyset$, then $X$ is a CBB$(-1)$ metric on $\partial M$; it has a realization as in Theorem~8(i) unless $M\cong S\times[0,1]$ and $X$ is proto-Fuchsian, in which case it has a degenerate realization.
\end{enumerate}
\end{theoremten}

If $c\ge1$ and $J=\mathcal K=\emptyset$, the data are conformal structures only; we do not treat this case, which concerns the parametrization of geometrically finite structures by their conformal boundary. We prove Theorem~10 by the scheme of the proofs of Theorems~1 and~8, with the theorem of Chen and Schlenker in place of those of Schlenker and Labourie, and, if $c\ge1$, on Dehn fillings as for Theorems~6 and~9. The convex sets contain the ends facing the conformal components, so the bounds are proved separately for each boundary component, through a localization lemma. A limit with empty interior is excluded by a conformal or a dual component, or by the cusps, and in the geometrically finite case the components of the domain of discontinuity of the limit are labelled through seeds.

\subsection{Complete surfaces with a round circle at infinity}\label{sec:introcomplete}
Schlenker asks~\cite[Question~4.10]{Schlenker20}: ``Let $h$ be a complete conformal metric on the disk $D$, with curvature $K<1$ and closed geodesics of length $L>2\pi$. Is there a unique embedding of $(D,h)$ in $\Hy^3$ with third fundamental form $h$ such that the ideal boundary of the image is a round circle?'' Let $\mathbb D$ be the open disc. A \emph{realization} of a $C^\infty$ Riemannian metric $h$ on $\mathbb D$ is a $C^\infty$ embedding $f\colon\mathbb D\to\Hy^3$ such that $f(\mathbb D)$ is the boundary of a closed convex set with nonempty interior, $f(\mathbb D)$ is strictly convex, $f^*\III=h$, and the ideal boundary $\partial_\infty f(\mathbb D)$, the set of accumulation points of $f(\mathbb D)$ on the sphere at infinity, is a round circle. Two realizations $f_1,f_2$ are \emph{congruent} if $f_1=g\circ f_2$ for an isometry $g$ of $\Hy^3$. For $\eps,\delta>0$ put $a(\eps)=\mathrm{arsinh}\sqrt\eps$ and $b(\delta)=\mathrm{arsinh}(1/\sqrt\delta)$.

\begin{theoremtwelve}
Let $h$ be a complete $C^\infty$ Riemannian metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta$ for some constants $\eps,\delta>0$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item \emph{(Existence.)} $h$ has a realization $f$. Its ideal boundary is a round circle $C$, the closed convex set bounded by $f(\mathbb D)$ has as ideal boundary the closed round disc bounded by $C$, and the induced metric of $f(\mathbb D)$ is complete.
\item \emph{(Uniqueness.)} Any two realizations of $h$ are congruent. Equivalently: if $S_1,S_2$ are smooth strictly convex surfaces in $\Hy^3$ bounding closed convex sets, with round ideal boundaries and with third fundamental forms isometric to $h$, then every isometry between their third fundamental forms is the restriction of an isometry of $\Hy^3$.
\item \emph{(Trapping.)} Let $P$ be the plane with $\partial_\infty P=C$, and put $a=a(\eps)$, $b=b(\delta)$. Every tangent plane of $f(\mathbb D)$ is at distance at least $a$ from $P$, and $f(\mathbb D)$ lies in $\{x:a\le d(x,P)\le b\}$ on one side of $P$, that is, between the two equidistant surfaces of $P$ at distances $a$ and $b$ on that side. The support function $v$ of $f$ relative to $P$, $v(x)=d(P,T_{f(x)}f(\mathbb D))$, satisfies $a\le v\le b$ and $|dv|_h^2\le1/(\eps\delta)-1$.
\item \emph{(Sharpness.)} If $K_h\equiv-\kappa$ is constant, the realization is the equidistant surface at distance $\mathrm{arsinh}(\kappa^{-1/2})$ from $P$, and for $\eps=1/\kappa$, $\delta=\kappa$ every inequality in~(iii) is an equality.
\end{enumerate}
\end{theoremtwelve}

\begin{theoremthirteen}
Let $h$ be a complete $C^\infty$ Riemannian metric on $\mathbb D$, conformally equivalent to the disc, with $-1/\eps\le K_h<1$ on $\mathbb D$ and $K_h\le-\delta<0$ outside a compact set, for some constants $\eps,\delta>0$. Assume that $h$ has a \emph{convex pole}: a point $x_c$ such that $\exp_{x_c}$ is a diffeomorphism from $T_{x_c}\mathbb D$ onto $\mathbb D$ and every geodesic circle about $x_c$ has positive geodesic curvature. Then $h$ has a realization, and any two realizations of $h$ are congruent. The realization lies within bounded distance of the plane $P$ bounded by its ideal circle, its tangent planes are at distance at least $a(\eps)$ from $P$, its induced metric is complete, and the convex set that it bounds has as ideal boundary the closed round disc bounded by its ideal circle.
\end{theoremthirteen}

A complete metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta<0$ satisfies the hypotheses of Question~4.10: $K_h<1$; $(\mathbb D,h)$ has no closed geodesics, by the Cartan--Hadamard theorem, so the length condition is vacuous; and $(\mathbb D,h)$ is conformally equivalent to the disc (Lemma~\ref{lem:cpconf}(a)). Theorem~12 therefore answers Question~4.10 affirmatively for complete metrics with pinched negative curvature, with no assumption on the derivatives of $h$, uniqueness being understood among $C^\infty$ strictly convex surfaces bounding convex sets (Remark~\ref{rem:cpscope}). If $h$ has bounded derivatives in the sense of~\cite[Definition~1.10]{Schlenker20}, the realization of Theorem~12 has principal curvatures pinched between two positive constants, and its second fundamental form has bounded covariant derivatives of all orders (Proposition~\ref{prop:cpboundedgeom}). Theorem~13 answers it affirmatively, in the same sense, for complete metrics conformal to the disc with $-1/\eps\le K_h<1$, $K_h\le-\delta<0$ outside a compact set, and a convex pole; such metrics may have positive curvature, and they satisfy the hypotheses of Question~4.10 because they have no closed geodesics (Lemma~\ref{lem:cppole}(a)). A convex pole exists, for instance, if $K_h\le K^+$ on $\mathbb D$ for some $K^+>0$, $K_h\le0$ outside the $h$-ball of radius $\rho_0<\pi/(2\sqrt{K^+})$ about $x_c$, and $\int_{\mathbb D}K_h^+\,dA_h\le\pi$, or if $h=d\rho^2+J(\rho)^2d\theta^2$ is rotationally symmetric about $x_c$ with $J'>0$ (Lemma~\ref{lem:cppole}).

Theorem~\ref{thm:cpC} gives the uniqueness for all complete metrics with $K_h\ge-1/\eps$ and $K_h\le-\delta<0$ outside a compact set, where the curvature may be positive on a compact set and $h$ may have closed geodesics. Theorem~\ref{thm:cpD} gives uniqueness, for complete metrics with $K_h\ge-1/\eps$, among realizations within bounded distance of the plane bounded by their ideal circle. Theorem~\ref{thm:cpF} gives uniqueness for complete metrics with bounded derivatives in the sense of~\cite[Definition~1.10]{Schlenker20} and $-1/\eps\le K_h\le0$, so that $\sup K_h=0$ is allowed: every realization lies within bounded distance of the plane bounded by its ideal circle and has principal curvatures pinched between two positive constants, and any two realizations are congruent; for $\sup K_h=0$ existence is open. Corollary~\ref{cor:cpE} contains the uniqueness part of the theorem of Labourie and Schlenker~\cite{LS00} for Fuchsian convex surfaces in de Sitter space, read through polar duality, here proved by the maximum principle; non-smooth competitors are treated in Corollary~4(b).

After an isometry, the polar surface of a realization is an entire spacelike graph over $P$ in the hyperbolic slicing of $\dS^3$, whose slices are dual to the equidistant surfaces of $P$, and its graph function, the support function relative to $P$, satisfies a Monge--Amp\`ere equation whose zeroth-order term is strictly monotone (\S\ref{sec:cpeq}). The Omori--Yau maximum principle, applied on $(\mathbb D,h)$ and on $P$, gives the trapping and a comparison principle on the disc, without invariance under a group. For existence we approximate $h$ by metrics invariant under Fuchsian groups, realize them by~\cite[Theorem~9.1]{PaperH} and Theorem~2(b), and pass to the limit by Schlenker's compactness theorem~\cite[Th\'eor\`eme~5.5]{Schlenker96}; for Theorem~13, the support functions of the approximants are bounded by comparison with an explicit supersolution built from the geodesic circles about the pole.

For complete metrics of constant curvature $\tilde K_0<0$, with ends of infinite area, on the sphere minus $N$ points, whose closed geodesics are longer than $2\pi$, Schlenker~\cite[Th\'eor\`eme~B]{Schlenker98aif} proves that the metric is the third fundamental form of an embedded surface in $\Hy^3$ whose boundary at infinity is a disjoint union of circles, unique up to isometries of $\Hy^3$; these results are stated for $N\ge3$, with a remark that they also hold for $N=2$ and that for $N=1$ all the surfaces involved are totally umbilic~\cite[\S1]{Schlenker98aif}, which is the situation of Theorem~12(iv). For complete surfaces in $\Hy^3$ with prescribed third fundamental form on one side of a quasicircle, Chen and Schlenker~\cite[Theorem~1.2(ii)]{CS25} prescribe in addition the conformal welding with the disc at infinity, and the curve is part of the output; in Question~4.10 the curve is a prescribed round circle and no welding is prescribed. For the induced metric, with boundaries understood as in Remark~\ref{rem:cuspLLR}, Zhao~\cite[Theorems~1.1 and~1.2]{Zhao26a} proves the conclusion of the theorem of Luo, Luo and Rao recalled there when the ideal boundaries of the two convex sets are circle-type closed sets, whose components are round discs or points, with countably many components, or are disjoint unions of finitely many closed discs and a set of vanishing one-dimensional Hausdorff measure, and Zhao~\cite[Theorem~1.2]{Zhao26b} proves that every planar CBB$(-1)$ surface, in the sense of~\cite{Zhao26b}, with countably many ends is isometric to the boundary of a closed convex subset of $\Hy^3$ of dimension at least two whose ideal boundary is a circle-type closed set, and that this realization is unique up to isometries of $\Hy^3$.

\subsection*{Organization}
Section~\ref{sec:prelim} collects preliminaries: dual metrics, the dome chart and the parabolic Klein model, the results of~\cite{PaperH} that we use, and convex sets in quasi-Fuchsian manifolds. Section~\ref{sec:GB} proves Theorem~5(i), and Section~\ref{sec:reg} proves Theorem~5(ii) and Theorem~2(a)--(d), case~(d) with the preliminaries of~\S\ref{sec:qfsets}. Section~\ref{sec:cons} proves Corollaries~3 and~4. Sections~\ref{sec:qf} and~\ref{sec:limit} prove Theorem~1$'$: Section~\ref{sec:qf} proves compactness and Section~\ref{sec:limit} identifies the limit. Section~\ref{sec:cc} proves Theorem~1 and, in~\S\ref{sec:ccreg}, Theorem~2(e), and Section~\ref{sec:gf} proves Theorem~6 and Corollary~7. Section~\ref{sec:indcc} proves Theorem~8, and Section~\ref{sec:indgf} proves Theorem~9. Section~\ref{sec:mixed} proves Theorem~10, and Section~\ref{sec:cusps} proves Theorem~11 and the infinitesimal rigidity of smooth strictly convex cusps. Section~\ref{sec:complete} proves Theorems~12 and~13, Theorems~\ref{thm:cpC}, \ref{thm:cpD} and~\ref{thm:cpF}, and Corollary~\ref{cor:cpE}. Section~\ref{sec:remarks} contains remarks and questions, and Section~\ref{sec:extres} the list of external results.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{sec:conv}
Let $\R^{3,1}$ carry the form $\langle x,y\rangle=-x_0y_0+\bar x\cdot\bar y$, with $\Hy^3=\{\langle x,x\rangle=-1,\ x_0>0\}$ and $\dS^3=\{\langle y,y\rangle=1\}$. A point $y\in\dS^3$ is an oriented plane: the plane $y^\perp\cap\Hy^3$ together with the open half-space $U_y=\{x\in\Hy^3:\langle x,y\rangle>0\}$. We write $d$ for the hyperbolic distance, $N_r(A)$ for the closed $r$-neighbourhood of a set $A\subset\Hy^3$, and $\partial_\infty A$ for the set of accumulation points of $A$ on the sphere at infinity. A \emph{supporting plane} of a closed convex set $K\subsetneq\Hy^3$ is a point $y\in\dS^3$ with $K\cap U_y=\emptyset$ and $K\cap y^\perp\ne\emptyset$; it \emph{touches} $K$ at the points of $K\cap y^\perp$.

We also use the upper half-space model $\{(x,t):x\in\R^2,\ t>0\}$, with $\infty$ the ideal point at the top, $D(c,r)=\{|x-c|^2+t^2<r^2\}$ the open half-ball and $\partial D(c,r)$ the hemisphere. A hemisphere oriented so that $U=D(c,r)$ is a \emph{lower dome}. We write $\dist_E$ for the Euclidean distance in $\R^2\times[0,\infty)$, and $o=(0,1)$.

\subsection{Dual surfaces and dual metrics}\label{sec:dual}
Let $K$ be a closed convex set and $\Sigma\subset\dS^3$ a set of supporting planes of $K$. Two supporting planes $y,y'$ satisfy $\langle y,y'\rangle\le1$: otherwise the planes would be disjoint with nested half-spaces $\{\langle\cdot,y\rangle\le0\}$ and $\{\langle\cdot,y'\rangle\le0\}$, and the boundary of the larger one would miss the smaller one, hence $K$. So a Lipschitz curve $y(s)$ in $\Sigma$ has $\langle\dot y,\dot y\rangle=\lim_{s'\to s}(2-2\langle y(s),y(s')\rangle)/(s'-s)^2\ge0$ almost everywhere, and its length is $\int\langle\dot y,\dot y\rangle^{1/2}ds$. The \emph{intrinsic metric} $d_\Sigma$ of $\Sigma$ is the infimum of the lengths of Lipschitz curves in $\Sigma$ between two points. For a compact convex set $K$ the set $K^*$ of all supporting planes is the \emph{dual sphere}, and $d_{K^*}$ is the \emph{dual metric} $\delta_K$ of~\cite[\S2.3]{PaperH}. For Fuchsian convex sets and for cusps the relevant sets of planes are described in~\cite[\S9, \S10]{PaperH}, and for quasi-Fuchsian convex sets in~\S\ref{sec:qfsets}.

If $\partial K$ is a $C^\infty$ surface with positive definite second fundamental form (we say \emph{strictly convex}), the Gauss map sends $p\in\partial K$ to the supporting plane at $p$. It is a diffeomorphism onto its image, and the induced metric of the image is the third fundamental form $\III=\mathrm I(B\cdot,B\cdot)$, where $\mathrm I$ is the induced metric and $B$ the shape operator.

\begin{lemma}\label{lem:gaussIII}
Let $\Sigma_0$ be a $C^\infty$ strictly convex surface in $\Hy^3$ with shape operator $B$ and $\kappa=\det B$. Then $K_{\III}=1-1/\kappa$ and $dA_{\III}=\kappa\,dA_{\mathrm I}$, so that $(1-K_{\III})\,dA_{\III}=dA_{\mathrm I}$. In particular, if $\Sigma_0/\Gamma$ is a closed surface of Euler characteristic $\chi$ for a group $\Gamma$ of isometries, then $\mathrm{area}_{\mathrm I}(\Sigma_0/\Gamma)=\mathrm{area}_{\III}(\Sigma_0/\Gamma)-2\pi\chi$.
\end{lemma}

\begin{proof}
The Gauss equation in $\Hy^3$ gives $K_{\mathrm I}=\kappa-1$, and $dA_{\III}=\det B\,dA_{\mathrm I}$. Since $B$ is a Codazzi tensor, $\nabla^h_XY=B^{-1}\nabla_X(BY)$ is a torsion-free connection preserving $h=\III$, hence its Levi-Civita connection. So $R^h(X,Y)=B^{-1}R(X,Y)B$, and $K_{\III}=K_{\mathrm I}\det B/(\det B)^2=1-1/\kappa$. The last statement follows by integrating $dA_{\mathrm I}=(1-K_{\III})\,dA_{\III}$ and applying the Gauss--Bonnet theorem to $\III$.
\end{proof}

\subsection{The dome chart and the parabolic Klein model}\label{sec:dome}
Let $G\subset\Hy^3$ be a nonempty closed convex set and $\rho(c)=\rho_G(c)=\dist_E((c,0),G)$ for $c\in\R^2$. If $\rho(c)>0$ and the distance is attained, the lower dome $\partial D(c,\rho(c))$ is a supporting plane of $G$; the map $c\mapsto\partial D(c,\rho(c))$ is the \emph{lower chart} of~\cite[Definition~4.1]{PaperH}. On the lower domes, with coordinates $(c,\rho)$, the metric of $\dS^3$ is $(|dc|^2-d\rho^2)/\rho^2$~\cite[\S4]{PaperH}. For an open set $U\subset\R^2$ the \emph{chart length} of a Lipschitz curve $\gamma$ in $U$ is
\[
L(\gamma)=\int\frac{\sqrt{|\gamma'|^2-((\rho\circ\gamma)')^2}}{\rho(\gamma)}\,dt,
\]
and the \emph{chart metric} $\delta_{\ch}$ on $U$ is the infimum of chart lengths of Lipschitz curves in $U$.

\begin{definition}\label{def:domechart}
A \emph{dome chart} $(G,U,t_{\min})$ consists of a nonempty closed convex set $G\subset\Hy^3$, an open set $U\subset\R^2$ and $t_{\min}>0$ such that, for every $c\in U$, $\rho(c)>0$ and every point of the closure $\bar G$ of $G$ in $\R^2\times[0,\infty)$ at Euclidean distance $\rho(c)$ from $(c,0)$ has height at least $t_{\min}$; in particular these points lie in $G$. For $c\in U$ let $T(c)=G\cap\partial D(c,\rho(c))$ be the touching set, and $T(B)=\bigcup_{c\in B}T(c)$ for $B\subset U$. We put $u=(\rho^2-|c|^2)/2$ and $w=-u=(|c|^2-\rho^2)/2$.
\end{definition}

The function $u(c)=\inf_{(x,t)\in G}\bigl(-c\cdot x+(|x|^2+t^2)/2\bigr)$ is an infimum of affine functions, so $w$ is convex and finite on $\R^2$. We use the following facts from~\cite[Lemma~4.2]{PaperH}, which holds on a dome chart: $\rho$ is $1$-Lipschitz and semiconcave; every supergradient of $\rho$ at $c\in U$ satisfies $|\nabla\rho|^2\le1-(t_{\min}/\rho(c))^2$; at a point of differentiability with touching point $(x_\pi,t_\pi)$, $\nabla\rho=(c-x_\pi)/\rho$; and the area element of $\delta_{\ch}$ is $(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc$. Along a Lipschitz curve, $(\rho\circ\gamma)'=\nabla\rho(\gamma)\cdot\gamma'$ almost everywhere for some supergradient, by semiconcavity, so the supergradient bound controls chart lengths.

\begin{lemma}\label{lem:loc}
Let $(G,U,t_{\min})$ be a dome chart and $\Sigma$ a set of supporting planes of $G$ such that the lower chart $\ch\colon U\to\Sigma$ is a homeomorphism onto an open subset of $\Sigma$. Then for every compact $C\subset U$ there is $r_C>0$ such that $d_\Sigma(\ch c,\ch c')=\delta_{\ch}(c,c')$ for all $c,c'\in C$ with $|c-c'|<r_C$.
\end{lemma}

\begin{proof}
Let $C'\subset U$ be a compact neighbourhood of $C$. On $C'$ we have $\rho_{\min}\le\rho\le\rho_{\max}$ and, by the supergradient bound, $|\nabla\rho|\le1-\beta$ for some $\beta>0$. The plane determines its centre smoothly, so a Lipschitz curve in $\ch(C')$ is $\ch\circ\gamma$ for a Lipschitz curve $\gamma$ in $C'$, and its length is $L(\gamma)$; conversely chart curves are curves in $\Sigma$. Since $L(\gamma)\ge\sqrt{1-(1-\beta)^2}\,\mathrm{len}(\gamma)/\rho_{\max}$ on $C'$, a curve in $\Sigma$ that starts in $\ch(C)$ and leaves $\ch(C')$ has length at least $\ell_0:=\beta\,\dist(C,\partial C')/\rho_{\max}$ (the frontier of $\ch(\mathrm{int}\,C')$ in $\Sigma$ lies in $\ch(\partial C')$, because $\ch$ is a homeomorphism onto an open subset), and the same holds for chart curves leaving $C'$. Put $r_C=\rho_{\min}\ell_0$. For $|c-c'|<r_C$ the segment $[c,c']$ gives $\delta_{\ch}(c,c')\le|c-c'|/\rho_{\min}<\ell_0$, so near-minimizing curves for both $d_\Sigma$ and $\delta_{\ch}$ stay in $\ch(C')$, respectively $C'$, where the two length structures agree. (This is the localization argument of~\cite[Lemma~6.2(d)]{PaperH}, for which uniform spacelikeness on compact subsets suffices.)
\end{proof}

\smallskip
\emph{The parabolic Klein model.} Let $\Psi(x,t)=(x,q)$ with $q=(|x|^2+t^2)/2$. It is a homeomorphism of $\Hy^3$ onto $\Omega=\{(x,q):q>|x|^2/2\}$. In the hyperboloid model the point $(x,t)$ is $\bigl((1+s)/2t,\,x/t,\,(s-1)/2t\bigr)$ with $s=|x|^2+t^2$, so $x_0-x_3=1/t>0$ and $x_0+x_3=s/t$; in the affine chart $\{x_0-x_3=1\}$ the point is $(x,s)$. Hence $\Psi$ is the restriction of a projective map, the Klein model followed by a projective transformation that sends $\infty$ to the point at infinity of the $q$-axis. Explicitly, the dome $|x-c|^2+t^2=\rho^2$ goes to the affine plane $q=c\cdot x+(\rho^2-|c|^2)/2$, and a vertical plane $a\cdot x=b$ to the vertical affine plane $a\cdot x=b$. So $\Psi$ maps planes onto intersections of $\Omega$ with affine planes and geodesics onto affine segments, and $A\subset\Hy^3$ is convex if and only if $\Psi(A)$ is convex.

\begin{lemma}\label{lem:legendre}
Let $(G,U,t_{\min})$ be a dome chart.
\begin{enumerate}[label=(\alph*)]
\item $u(c)=\inf_{(x,q)\in\Psi(G)}(q-c\cdot x)$, so $w(c)=\sup_{(x,q)\in\Psi(G)}(c\cdot x-q)$.
\item For $c\in U$, $\Psi$ maps the touching set $T(c)$ onto the face of $\Psi(G)$ exposed by the plane $q=c\cdot x-w(c)$, and the $x$-projection of this face is the subdifferential $\partial w(c)$, a compact convex set.
\item Let $\varphi(x)=\inf\{q:(x,q)\in\Psi(G)\}$, a convex function, and $V=\partial w(U)$. Over $V$ the lower boundary of $G$ is the graph $t=\tau(x)$ with $\tau=(2\varphi-|x|^2)^{1/2}\ge t_{\min}$. Moreover $\varphi=w^*$ on $V$, and for $x\in V$ and $c\in U$, $x\in\partial w(c)$ if and only if $c\in\partial\varphi(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A point $(x,t)$ lies outside $D(c,r)$ if and only if $|x-c|^2+t^2\ge r^2$, that is, $q-c\cdot x\ge(r^2-|c|^2)/2$. Minimizing over $G$ gives (a).

(b) The nearest points of $G$ to $(c,0)$ are the minimizers in~(a), and their images form the face of the convex set $\Psi(G)$ exposed by the linear functional $(x,q)\mapsto q-c\cdot x$. Let $h$ be the support function of the closed convex set $\overline{\Psi(G)}$, so that $w(c)=h(c,-1)$ by~(a). Since $w$ is finite on $\R^2$, the point $(c,-1)$ lies in the interior of $\mathrm{dom}\,h$, so the chain rule~\cite[Theorem~23.9]{Rockafellar} and the description of the subdifferential of a support function as an exposed face~\cite[Corollary~23.5.3]{Rockafellar} show that $\partial w(c)$ is the $x$-projection of the face of $\overline{\Psi(G)}$ exposed by $(c,-1)$; by Definition~\ref{def:domechart} this face lies in $\Psi(G)$. It is convex, being a convex subset of a plane, and the projection is affine.

(c) By (a), $w=\varphi^*=(\mathrm{cl}\,\varphi)^*$, so $w^*=\mathrm{cl}\,\varphi$~\cite[Theorem~12.2]{Rockafellar}. If $x\in\partial w(c)$ with $c\in U$, then $w(c)+w^*(x)=c\cdot x$~\cite[Theorem~23.5]{Rockafellar}, so $(x,w^*(x))$ minimizes $q-c\cdot x$ over $\overline{\Psi(G)}$. By Definition~\ref{def:domechart} it lies in $\Psi(G)$, so $\varphi(x)\le w^*(x)\le\varphi(x)$. Hence $\varphi=w^*$ on $V$, $\partial\varphi(x)=\partial w^*(x)$ for $x\in V$, and $x\in\partial w(c)$ if and only if $c\in\partial\varphi(x)$. The formula for $\tau$ is the definition of $\Psi$, and $\tau\ge t_{\min}$ by Definition~\ref{def:domechart}.
\end{proof}

\begin{remark}\label{rem:touching}
At a point $c\in U$ of differentiability, $\nabla w(c)=c-\rho\nabla\rho=x_\pi$ is the horizontal position of the touching point, and its height is $t_\pi=\rho\,(1-|\nabla\rho|^2)^{1/2}$.
\end{remark}

\subsection{Results from the companion paper}\label{sec:paperH}
We use the following statements of~\cite{PaperH}, with the numbering there.

\emph{Curvature and smoothing.} The dual metric of a compact convex set is CAT(1)~\cite[Lemma~3.1]{PaperH}. For compact polyhedra this follows from~\cite{HR93}, and for convex polyhedral sets in all dimensions it is due to Charney and Davis~\cite{CD95}. The general case was announced in~\cite[\S7.3]{DM99}, and Milka~\cite[Theorem~10]{Milka85} announced the local bound, curvature at most~$1$. A length metric $d$ of curvature at most $1$ on a closed surface $X$ has bounded curvature in the sense of Alexandrov and no cusp points~\cite[Theorems~1.1 and~1.5]{CHRT25}, and its curvature measure satisfies $\omega^+\le\Haus$~\cite[Corollary~A.3, Remark~A.2]{PaperH}. There are Riemannian metrics $d_n$ on $X$ of curvature at most $1$ with $d_n\to d$ uniformly and weak convergence of the area measures; in particular $\limsup_n|A|_{d_n}\le|A|_d$ for every closed $A\subset X$~\cite[Proposition~A.1, Remark~A.2]{PaperH}. Here and below $|\cdot|$ denotes two-dimensional Hausdorff measure. Write $\sysess$ for the length of a shortest non-contractible closed curve and $\sys_c$ for the length of a shortest contractible closed geodesic. If $X$ has genus at least two and $d$ has no contractible closed geodesic of length at most $2\pi$, then, with $L_0=\sysess(d)$:
\begin{itemize}[leftmargin=*]
\item $\liminf_n\sysess(d_n)\ge L_0$; for large $n$ the universal covering $(\tilde X,\tilde d_n)\to(X,d_n)$ is an isometry on balls of radius $L_0/5$, and $\tilde d_n\to\tilde d$ uniformly on compact sets~\cite[Lemma~9.3]{PaperH};
\item $\liminf_n\sys_c(d_n)\ge2\pi$~\cite[Lemma~9.4]{PaperH}.
\end{itemize}

\emph{Rigidity}~\cite[Lemma~6.1, Remark~7.11]{PaperH}. Let $D\subset\R^2$ be an open disc and $\delta\le\delta'$ metrics on $D$ such that: (1) locally $c|x-y|\le\delta(x,y)\le\delta'(x,y)\le C|x-y|$, and both are locally length metrics; (2$'$) $(D,\delta)$ is locally isometric to open subsets of a closed surface of curvature at most $1$; (3) $\Haus_\delta=\Haus_{\delta'}$ on Borel sets. Then $\delta=\delta'$ locally.

\emph{Lower charts of converging sets}~\cite[Lemma~6.3]{PaperH}. Let $K_n$ and $G$ be closed convex sets and $C'$ a closed disc such that $(K_n,U,t_{\min})$ and $(G,U,t_{\min})$ are dome charts for an open set $U\supset C'$ and a constant $t_{\min}>0$ independent of $n$, and suppose that $\rho_{K_n}\to\rho_G$ uniformly on $C'$. Let $\delta_n$ and $\delta_G$ be the chart metrics of the interior of $C'$. Then (a) $\limsup_n\delta_n(c,c')\le\delta_G(c,c')$, and (b) $|A|_{\delta_n}\to|A|_{\delta_G}$ for every Borel set $A$ with compact closure in the interior of $C'$. The proof of~\cite[Lemma~6.3]{PaperH} applies: it needs nothing beyond the uniform convergence, the concavity of $\rho^2_{K_n}-|c|^2$~\cite[Theorem~24.5]{Rockafellar}, and~\cite[Lemma~4.2(b),(c)]{PaperH}.

\emph{Sets with one ideal point.} A set $G$ satisfies (G1)--(G3) if: (G1) $G$ is a nonempty closed convex subset of $\Hy^3$ with $G+\{0\}\times[0,\infty)\subset G$; (G2) the closure of $G$ in the compactified ball meets the sphere at infinity only in $\infty$, and $(0,t_0)\in G$ for some $t_0>0$; (G3) $s(t):=\sup\{|x|:(x,t')\in G,\ t'\le t\}<\infty$ for all $t$, and $\int^\infty s(t)t^{-2}\,dt<\infty$. If $G$ satisfies (G1)--(G2) and has finite boundary area, then (G3) holds~\cite[Lemma~5.1]{PaperH}. We write $W_G$ for the lower chart of $G$ with its chart metric.

\emph{Standing hypotheses}~(S) of~\cite[\S7.4]{PaperH}:
\begin{itemize}[leftmargin=*]
\item $X$ is a closed surface with metrics $d_n\to d$ uniformly; $d$ has curvature at most $1$, the area measures converge weakly, and $\limsup_n|A|_{d_n}\le|A|_d$ for closed $A$;
\item $K_n\subset\Hy^3$ are closed convex sets with $o\in K_n$, converging on compact sets to a closed convex set $G_\infty$;
\item for every compact $C\subset\R^2$, the nearest points of $K_n$ to $(c,0)$, $c\in C$, have height at least $\frac12$ for large $n$;
\item $\Gamma_n$ is a group of isometries preserving $K_n$ and acting freely on a $\Gamma_n$-invariant surface $\Sigma_n$ of supporting planes of $K_n$; the quotient $X_n=\Sigma_n/\Gamma_n$ is a closed surface with its induced length metric, and $\psi_n\colon X_n\to(X,d_n)$ are isometries;
\item the covering $\mathrm{pr}_n\colon\Sigma_n\to X_n$ is an isometry on balls of radius $\sigma_0>0$, for all $n$;
\item for every compact $C$ and large $n$, the lower chart $\ch_n$ of $K_n$ maps $C$ into $\Sigma_n$.
\end{itemize}
Under (S), the conclusions of~\cite[Lemma~6.2]{PaperH} hold with $t_{\min}=\frac12$; in particular $\rho_{K_n}\to\rho_{G_\infty}$ uniformly on compact sets, and nearest points stay in compact sets~\cite[Lemma~7.7]{PaperH}. We use three lemmas of~\cite[\S7.4]{PaperH}:
\begin{itemize}[leftmargin=*]
\item \emph{Cap Lemma}~\cite[Lemma~7.8]{PaperH}: if (S) holds, $G_\infty$ satisfies (G1)--(G3), and $\mathrm{pr}_n\circ\ch_n$ is injective on every compact set for large $n$, then along a subsequence $\psi_n\circ\mathrm{pr}_n\circ\ch_n$ converges to a homeomorphism $\iota$ of $W_{G_\infty}$ onto an open disc $\Omega\subset X$, distance-preserving on small balls, with the boundary properties listed there;
\item \emph{One cap}~\cite[Lemma~7.9]{PaperH}: if $(X,d)$ is a closed surface of genus at least one and curvature at most $1$ and $\Omega$ is as in the Cap Lemma, then $(X,d)$ has a non-constant contractible closed local geodesic of length at most $2\pi$;
\item \emph{Rank one}~\cite[Lemma~7.10]{PaperH}: assume (S); suppose that there are $\beta_n\in\Gamma_n\setminus\{1\}$ converging, in the normalized model, to a translation $\vartheta\ne0$ fixing $\infty$; that $G_\infty$ is $\vartheta$-invariant, upward closed, contained in $\{t\ge1\}$, with $\infty$ as its only ideal point; that for every compact $C$ there is $k_C$ such that, for large $n$, $\mathrm{pr}_n\ch_nc=\mathrm{pr}_n\ch_nc'$ with $c,c'\in C$ implies $\ch_nc'=\beta_n^k\ch_nc$ for some $|k|\le k_C$; and that $\sup_n|X_n|<\infty$. Then for every $s>0$ and all large $n$, $X_n$ contains a loop of length less than $s$ that lifts to a path in $\Sigma_n$ from some plane $\pi$ to $\beta_n\pi$.
\end{itemize}
The statement in~\cite{PaperH} describes these loops by the free homotopy class of $\beta_n$, which is well defined when $\Sigma_n$ is simply connected. Its proof gives the form above; we adapt it.

\begin{proof}[Proof of the Rank-one Lemma]
Write $\rho_n=\rho_{K_n}$, $\rho=\rho_{G_\infty}$, and $\delta_n$, $\delta$ for the chart metrics of $K_n$ and $G_\infty$ on the interior of a closed disc $C'$ that contains the set $C$ below in its interior, as in the lemma on lower charts of converging sets. First, $\rho$ is unbounded. Otherwise $\rho\le R$, and since $G_\infty\subset\{t\ge1\}$, the area element $(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc=t_\pi\rho^{-3}\,dc$ of $\delta$ (\S\ref{sec:dome}) is at least $R^{-3}\,dc$. Let $C$ be the union of $m$ closed discs $D_1,\dots,D_m$ of radius $r$ such that the discs $D_i+k\vartheta$, $1\le i\le m$, $k\in\mathbb Z$, are pairwise disjoint. If $\mathrm{pr}_n\ch_nc=\mathrm{pr}_n\ch_nc'$ with $c,c'\in C$, then $\ch_nc'=\beta_n^k\ch_nc$ with $|k|\le k_C$. As $\beta_n^k\to\vartheta^k$, $\rho_n\to\rho$ uniformly on compact sets, and $\vartheta^k$ maps the lower dome of $G_\infty$ over $c$ to the one over $c+k\vartheta$, this forces $k=0$, hence $c=c'$, for large $n$. So $\mathrm{pr}_n\circ\ch_n$ is injective on $C$, and it preserves distances at small scales~\cite[Lemma~7.7]{PaperH}. By part~(b) of the lemma on lower charts of converging sets, $|X_n|\ge|C|_{\delta_n}\to|C|_\delta\ge m\pi r^2R^{-3}$, which exceeds $\sup_n|X_n|$ for large $m$.

Now let $s>0$, and fix $c$ with $\rho(c)>|\vartheta|(1+2/s)$. The supporting plane $\beta_n\ch_n(c)$ of $K_n$ converges to $\partial D(c+\vartheta,\rho(c))$, so for large $n$ it is a lower dome $\ch_n(c'_n)$, with $c'_n\to c+\vartheta$. The chart length of the segment $[c,c'_n]$ for $K_n$ is at most $|c'_n-c|/\min_{[c,c'_n]}\rho_n$, which tends to $|\vartheta|/\min_{[c,c+\vartheta]}\rho\le|\vartheta|/(\rho(c)-|\vartheta|)<s/2$, as $\rho$ is $1$-Lipschitz. For large $n$, $\ch_n$ maps the segment to a path in $\Sigma_n$ from $\pi=\ch_n(c)$ to $\beta_n\pi$, of length less than $s$, and its projection to $X_n$ is the required loop.
\end{proof}

\emph{Fuchsian convex sets and cusps.} A \emph{Fuchsian convex set} is a set $K$ as in~\cite[Theorem~9.1]{PaperH}: for a cocompact Fuchsian group $\Gamma$ preserving a plane $P$, a $\Gamma$-invariant closed convex set containing $P$ and one of its closed half-spaces, whose boundary component $\partial^+K$ on the other side of $P$ lies at distance between $\eps>0$ and $H<\infty$ from $P$; its dual surface is the set of supporting planes at points of $\partial^+K$, and every such plane lies at distance at least $\eps$ from $P$~\cite[Lemma~9.2(a)]{PaperH}. A \emph{cusp} is a closed convex set $G$ invariant under a lattice $\Lambda$ of horizontal translations, upward closed and contained in $\{t\ge m\}$ for some $m>0$~\cite[Definition~10.1]{PaperH}. Its supporting planes are exactly the lower domes $\partial D(c,\rho_G(c))$, $c\in\R^2$; they form its dual surface $\Sigma_G=\{\partial D(c,\rho_G(c)):c\in\R^2\}$, and its Gauss image is $\Sigma_G/\Lambda=(\R^2,\delta_{\ch})/\Lambda$~\cite[Lemma~10.2]{PaperH}. Every length metric of curvature at most $1$ on $T^2$ without contractible closed geodesics of length at most $2\pi$ is the Gauss image of a cusp~\cite[Theorem~10.3]{PaperH}.

\subsection{Convex sets in quasi-Fuchsian manifolds}\label{sec:qfsets}
Let $S$ be a closed orientable surface of genus $g\ge2$ and $\varrho\colon\pi_1S\to\PSL$ a quasi-Fuchsian representation, with image $\Gamma$, limit set $\Lambda$ (a Jordan curve), and domain of discontinuity $\hat\C\setminus\Lambda=\Omega^+\sqcup\Omega^-$. Let $\CH=\CH(\Lambda)$ be the convex hull of $\Lambda$ and $\CC=\CH/\Gamma$ the convex core; if $\Gamma$ is Fuchsian, $\CH$ is a plane.

\begin{definition}\label{def:qfset}
A \emph{quasi-Fuchsian convex set} for $\Gamma$ is a $\Gamma$-invariant closed convex set $K\subset\Hy^3$ with $N_\eps(\CH)\subset K\subset N_H(\CH)$ for some $0<\eps\le H<\infty$.
\end{definition}

By a compact convex submanifold of $\Hy^3/\Gamma$ we mean a compact quotient $K/\Gamma$ of a $\Gamma$-invariant closed convex set $K\subset\Hy^3$ with nonempty interior. A $\Gamma$-invariant closed convex set $K$ is a quasi-Fuchsian convex set if and only if $Q=K/\Gamma$ is a compact convex submanifold of $\Hy^3/\Gamma$ containing $\CC$ in its interior: compactness of $Q$ bounds the $\Gamma$-invariant function $\dist(\cdot,\CH)$ on $K$, and compactness of $\CC$ gives $N_\eps(\CC)\subset Q$ for some $\eps>0$. A $\Gamma$-invariant closed convex set $K\supset\CH$ with $K/\Gamma$ compact and smooth strictly convex boundary is a quasi-Fuchsian convex set: a supporting plane of $K$ at a point of $\partial K\cap\CH$ would support $\CH$. By Carath\'eodory's theorem in the Klein model the point lies in an ideal simplex with vertices in $\Lambda$, so the plane contains a geodesic with endpoints in $\Lambda$; this geodesic lies in $\CH\subset K$ and in the plane, hence in $\partial K$, which contradicts the positivity of the second fundamental form.

Let $\Nb$ be the set of pairs $(q,\nu)$ with $q\in\partial\CH$ and $\nu$ the outward unit normal at $q$ of a supporting plane $P_0(q,\nu)$ of $\CH$. The open half-space bounded by $P_0(q,\nu)$ that misses $\CH$ has an open ideal disc disjoint from $\Lambda$, hence contained in $\Omega^+$ or in $\Omega^-$; this splits $\Nb=\Nb_+\sqcup\Nb_-$. Here and below, everything stated for the plus side holds for the minus side with $+$ replaced by $-$ throughout. If $\Gamma$ is Fuchsian, $\Nb$ consists of the two unit normal fields of the plane $\CH$. For $x\notin\CH$ let $q(x)$ be the nearest point of $\CH$ and $\nu(x)$ the unit tangent vector at $q(x)$ of the segment $[q(x),x]$; then $(q(x),\nu(x))\in\Nb$, and $x=\exp_{q(x)}(d(x,\CH)\,\nu(x))$.

\begin{lemma}\label{lem:topology}
Let $K$ be a quasi-Fuchsian convex set.
\begin{enumerate}[label=(\alph*)]
\item For $(q,\nu)\in\Nb$ the normal ray $t\mapsto\exp_q(t\nu)$ meets $K$ in a segment $[0,t^*(q,\nu)]$ with $\eps\le t^*\le H$, and $z\mapsto(q(z),\nu(z))$ is a homeomorphism of $\partial K$ onto $\Nb$. Hence $\partial K=\partial_+K\sqcup\partial_-K$, where $\partial_\pm K$ corresponds to $\Nb_\pm$, and $\Hy^3\setminus K=U^+\sqcup U^-$ with $U^\pm=\{\exp_q(t\nu):(q,\nu)\in\Nb_\pm,\ t>t^*(q,\nu)\}$; the closure of $U^\pm$ in $\Hy^3$ is $U^\pm\cup\partial_\pm K$.
\item Rescaling along normal rays is a $\Gamma$-equivariant homeomorphism $K\to N_1(\CH)$, and there is a homeomorphism $S\times[0,1]\to Q=K/\Gamma$ inducing $\varrho$ on fundamental groups and taking $S\times\{1\}$ and $S\times\{0\}$ to $\partial_+Q=\partial_+K/\Gamma$ and $\partial_-Q=\partial_-K/\Gamma$. The sets $\partial_\pm K$ and $\Nb_\pm$ are connected and simply connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\nu$ is an outward normal of a supporting plane of $\CH$ at $q$, the point $\exp_q(t\nu)$ has nearest point $q$ and distance $t$ to $\CH$. As $K$ is convex, contains $q$ and satisfies $N_\eps(\CH)\subset K\subset N_H(\CH)$, the ray meets $K$ in a segment $[0,t^*]$ with $\eps\le t^*\le H$. A point $z\in\partial K$ satisfies $d(z,\CH)\ge\eps$, since $N_\eps(\CH)\subset K$, and it is the last point of $K$ on its own normal ray: a point of $K$ beyond $z$ on that ray would put $z$ in the interior of the convex hull of $B(q(z),\eps)$ and that point. Hence $z\mapsto(q(z),\nu(z))$ is a bijection $\partial K\to\Nb$. It is continuous, because the nearest-point projection is $1$-Lipschitz and $\nu(z)=(z-\cosh t\,q(z))/\sinh t$ with $t=d(z,\CH)\ge\eps$. The map $(q,\nu)\mapsto\exp_q(\nu)$ identifies $\Nb$ with the surface $\{d(\cdot,\CH)=1\}$, and $\partial K$ is a topological surface, so invariance of domain makes the bijection a homeomorphism; in particular $t^*$ is continuous. Every point of $\Hy^3\setminus K$ lies on the normal ray of its nearest point of $\CH$ beyond the exit point, which gives the decomposition of $\Hy^3\setminus K$ and the closures.

(b) The map $\exp_q(t\nu)\mapsto\exp_q((t/t^*(q,\nu))\nu)$ on $K\setminus\CH$, extended by the identity on $\CH$, is a continuous bijection onto $N_1(\CH)$ with continuous inverse, and it is $\Gamma$-equivariant. The manifold $N_1(\CC)$ is homeomorphic to $S\times[0,1]$: the normal flow identifies the Kleinian manifold $(\Hy^3\cup\Omega^+\cup\Omega^-)/\Gamma$ with $N_1(\CC)$ together with an exterior collar of its boundary, and the Kleinian manifold is homeomorphic to $S\times[-1,1]$, since a quasiconformal conjugacy to a Fuchsian group extends equivariantly to the closed ball~\cite{Tukia85} (see also~\cite{Marden74}); uniqueness of collars then applies. The inclusion $Q\to\Hy^3/\Gamma$ is a homotopy equivalence and $\pi_1(\Hy^3/\Gamma)=\Gamma$, so, composing with $(x,t)\mapsto(x,1-t)$ if necessary and with a homeomorphism of $S$ realizing a suitable automorphism of $\pi_1S$ (Dehn--Nielsen--Baer), we obtain a homeomorphism $S\times[0,1]\to Q$ that induces $\varrho$ and takes $S\times\{1\}$ to $\partial_+Q$. Since $\pi_1(S\times\{i\})\to\pi_1(S\times[0,1])$ is an isomorphism for $i=0,1$, the preimages $\partial_\pm K$ of $\partial_\pm Q$ in the universal cover $K$ are connected and simply connected, and so are $\Nb_\pm\cong\partial_\pm K$.
\end{proof}

For a supporting plane $\pi$ of $K$, the open half-space $U_\pi$ misses $\CH$, so its open ideal disc misses $\Lambda$ and lies in $\Omega^+$ or in $\Omega^-$. Let $\Sigma^\pm$ be the set of supporting planes $\pi$ of $K$ with $\partial_\infty U_\pi\subset\Omega^\pm$. For $(q,\nu)\in\Nb_+$ and $s\ge0$, let $P_s(q,\nu)$ be the plane with unit normal $y_s=\sinh s\,q+\cosh s\,\nu$; it is orthogonal to the normal ray at its point $q_s=\cosh s\,q+\sinh s\,\nu$, at distance $s$ from $q$.

\begin{lemma}\label{lem:G}
Let $K$ be a quasi-Fuchsian convex set.
\begin{enumerate}[label=(\alph*)]
\item For each $(q,\nu)\in\Nb_+$ there is exactly one $s=f(q,\nu)$ with $P_s(q,\nu)\in\Sigma^+$, and $\eps\le f\le H$.
\item The map $(q,\nu)\mapsto P_{f(q,\nu)}(q,\nu)$ is a $\Gamma$-equivariant homeomorphism $\Nb_+\to\Sigma^+$. Its inverse is $\pi\mapsto(q(\pi),\nu(\pi))$, where $q(\pi)$ is the unique point of $\CH$ nearest to $\pi$ and $\nu(\pi)$ is the unit vector at $q(\pi)$ pointing towards $\pi$, and $f(q(\pi),\nu(\pi))=\dist(\pi,\CH)\ge\eps$.
\item $\Sigma^+$ is the set of supporting planes of $K$ at points of $\partial_+K$, and $U_\pi\subset U^+$ for $\pi\in\Sigma^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E_s=\{\langle\cdot,y_s\rangle\le0\}$. These closed half-spaces increase with $s$, and $N_s(E_0)\subset E_s$, since $P_s$ supports the convex set $N_s(E_0)$ at $q_s$. Hence $K\subset N_H(\CH)\subset N_H(E_0)\subset E_H$. Put $s^*=\inf\{s:K\subset E_s\}$. Then $K\subset E_{s^*}$, and $s^*\ge\eps$, because $\exp_q(t\nu)\in N_\eps(\CH)\subset K$ for $t<\eps$. The function $F(s)=\sup_{x\in K}\langle x,y_s\rangle$ satisfies $F(s')\le F(s)-(s'-s)$ for $s'>s$, because $\partial_s\langle x,y_s\rangle=\langle x,q_s\rangle\le-1$; and the supremum is attained, locally uniformly in $(q,\nu,s)$ for $s>0$, because the closed ideal disc of $E_0$, which contains $\Lambda$, lies in the open ideal disc of $E_s$, so $\langle x,y_s\rangle\to-\infty$ along $K$ towards $\Lambda$. Hence $F(s^*)=0$ is attained, $P_{s^*}$ touches $K$, and $P_s$ is not a supporting plane for $s\ne s^*$. Finally $U_{P_{s^*}}\subset U_{P_0}$, whose ideal disc lies in $\Omega^+$, so $P_{s^*}\in\Sigma^+$. Put $f(q,\nu)=s^*$; then $f\le H$.

(b) Let $\pi\in\Sigma^+$ with unit normal $y$. Every point of $\CH$ is at distance at least $\eps$ from $\pi$, since $N_\eps(\CH)\subset K$; so the ideal circle of $\pi$ misses $\Lambda$, as a plane whose ideal circle contains a point of $\Lambda$ is at distance $0$ from the geodesic rays of $\CH$ ending there. The function $-\langle\cdot,y\rangle$, which equals $\sinh\dist(\cdot,\pi)$ on $\CH$, is positive on $\CH$, tends to infinity along $\CH$ towards $\Lambda$, and equals its own second derivative along unit-speed geodesics; so it has a unique minimizer $q=q(\pi)$ on $\CH$. By the first-order condition, the plane through $q$ orthogonal to the common perpendicular of $q$ and $\pi$ supports $\CH$, so $\pi=P_{f}(q,\nu)$ with $\nu=\nu(\pi)$ and $f=\dist(\pi,\CH)$; and $(q,\nu)\in\Nb_+$, since the ideal disc of $U_{P_0(q,\nu)}$ is a disc missing $\Lambda$ that contains $\partial_\infty U_\pi\subset\Omega^+$. By the uniqueness in~(a), the two maps are inverse to each other. The map $(q,\nu)\mapsto f(q,\nu)$ is continuous, as the unique zero of the continuous, strictly decreasing function $F$; and $\pi\mapsto q(\pi)$ is continuous, as the unique minimizer of a proper strictly convex function depending continuously on $\pi$. Equivariance is clear.

(c) Let $\pi=P_f(q,\nu)\in\Sigma^+$. The points $\exp_q(t\nu)$ with $t>\max(f,t^*)$ lie in $U_\pi$, since $\langle\exp_q(t\nu),y_f\rangle=\sinh(t-f)$, and in $U^+$. As $U_\pi$ is connected and misses $K$, $U_\pi\subset U^+$, and the touching points of $\pi$ lie in $\overline{U^+}\cap\partial K=\partial_+K$. Conversely, let $\pi$ support $K$ at $z\in\partial_+K$. Then $U_\pi$ lies in $U^+$ or in $U^-$, and $z\in\overline{U_\pi}$; since $z\notin\overline{U^-}$, $U_\pi\subset U^+$. The normal rays of $\Nb_+$ end in $\Omega^+$, so the accumulation set of $U^+$ on the sphere lies in $\Omega^+\cup\Lambda$, and the open disc $\partial_\infty U_\pi$, which misses $\Lambda$, lies in $\Omega^+$.
\end{proof}

\begin{lemma}\label{lem:idealdisc}
Every supporting plane $\pi$ of a quasi-Fuchsian convex set $K$ satisfies $\dist(\pi,\CH)\ge\eps$. If $\pi\in\Sigma^+$, the closed ideal disc $\overline{\partial_\infty U_\pi}$ lies in $\Omega^+$.
\end{lemma}

\begin{proof}
The first statement holds because $N_\eps(\CH)\subset K$. Hence the ideal circle of $\pi$ misses $\Lambda$, as in the proof of Lemma~\ref{lem:G}(b), and the closed disc, which is connected, misses $\Lambda$ and meets $\Omega^+$; so it lies in $\Omega^+$.
\end{proof}

The next lemma provides dome charts at every plane of $\Sigma^+$. Given $\pi\in\Sigma^+$ and an isometry $g$ with $g\pi=\partial D(0,1)$ and $U_{g\pi}=D(0,1)$, Lemma~\ref{lem:idealdisc} provides $\eta\in(0,\frac18]$ with $\bar B(0,1+4\eta)\subset g\Omega^+$.

\begin{lemma}\label{lem:qfchart}
Let $K$ be a quasi-Fuchsian convex set with constants $\eps\le H$, and $\pi\in\Sigma^+$. Let $g$ be an isometry with $g\pi=\partial D(0,1)$ and $U_{g\pi}=D(0,1)$, and let $\eta\in(0,\frac18]$ satisfy $\bar B(0,1+4\eta)\subset g\Omega^+$. Put $t_1=\min(\eta,\eta/(2\sinh H))$, $\hat K=gK$ and $\hat\rho=\rho_{\hat K}$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\hat K\cap\{|x|\le1+3\eta\}\subset\{t\ge t_1\}$;
\item $(\hat K,B(0,\eta),t_1)$ is a dome chart, $\hat\rho(0)=1$, and $1-\eta\le\hat\rho\le1+\eta$ on $\bar B(0,\eta)$;
\item $\ch(c):=g^{-1}\partial D(c,\hat\rho(c))$ lies in $\Sigma^+$ for $c\in\bar B(0,\eta)$, and $\ch(0)=\pi$;
\item $\ch$ is a homeomorphism of $B(0,\eta)$ onto an open neighbourhood of $\pi$ in $\Sigma^+$;
\item on $\bar B(0,\eta)$, every supergradient satisfies $|\nabla\hat\rho|^2\le1-(t_1/\hat\rho)^2$, and the chart length element lies between $(t_1/4)|\dot c|$ and $2|\dot c|$;
\item for $c,c'\in B(0,\eta/4)$ with $|c-c'|<t_1\eta/32$, $d_{\Sigma^+}(\ch c,\ch c')=\delta(c,c')$, where $\delta$ is the chart metric of $B(0,\eta/2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $R=1+4\eta$. Since $g\Lambda$ misses $\bar B(0,R)$, $\CH(g\Lambda)$ lies in the closed half-space $\Hy^3\setminus D(0,R)$. For $|x|\le R-\eta$ and $t\le\eta$, the distance $d'$ from $(x,t)$ to the hemisphere $|X|=R$ satisfies $\sinh d'=(R^2-|x|^2-t^2)/(2Rt)\ge2\eta(R-\eta)/(2Rt)\ge\eta/(2t)$. If $t<t_1$, then $t\le\eta$, so $\sinh d'>\sinh H$; such a point lies in $D(0,R)$ at distance more than $H$ from $\CH(g\Lambda)$, hence outside $\hat K\subset N_H(\CH(g\Lambda))$.

(b) Since $g\pi$ supports $\hat K$ with $\hat K\cap D(0,1)=\emptyset$, $\hat\rho(0)=1$, and $\hat\rho$ is $1$-Lipschitz. For $c\in\bar B(0,\eta)$, the points of the closure of $\hat K$ at Euclidean distance $\hat\rho(c)\le1+\eta$ from $(c,0)$ satisfy $|x|\le1+2\eta$. The ideal points of the closure lie in $g\Lambda\subset\{|x|>R\}$, because $\hat K\subset N_H(\CH(g\Lambda))$ and the closure of $N_H(\CH(g\Lambda))$ in the closed ball meets the sphere at infinity only in $g\Lambda$; so these points lie in $\hat K$, and by (a) their heights are at least $t_1$.

(c) The open half-ball $D(c,\hat\rho(c))$ misses $\hat K$, its boundary touches $\hat K$ by (b), and its ideal disc lies in $B(0,1+2\eta)\subset g\Omega^+$.

(d) The map $\ch$ is continuous and injective. The hemispheres $\partial D(c,r)$ oriented by $U=D(c,r)$ form an open subset of $\dS^3$ with coordinates $(c,r)$. A plane of $\Sigma^+$ close to $\ch(c_0)$, $c_0\in B(0,\eta)$, is therefore $g^{-1}\partial D(c,r)$ with $U=D(c,r)$ and $(c,r)$ close to $(c_0,\hat\rho(c_0))$; since it supports $\hat K$ with $\hat K$ outside $D(c,r)$, $r=\hat\rho(c)$. So $\ch(B(0,\eta))$ is open in $\Sigma^+$, and the inverse map, which records the centre, is continuous.

(e) The supergradient bound is~\cite[Lemma~4.2(b)]{PaperH} with $t_{\min}=t_1$. The length element is at most $|\dot c|/\hat\rho\le2|\dot c|$ and at least $(1-|\nabla\hat\rho|^2)^{1/2}|\dot c|/\hat\rho\ge t_1|\dot c|/\hat\rho^2\ge(t_1/4)|\dot c|$.

(f) By (d), the boundary of $\ch(B(0,\eta/2))$ in $\Sigma^+$ lies in $\ch(\partial B(0,\eta/2))$. A curve in $\Sigma^+$ from $\ch(c)$, $|c|<\eta/4$, that leaves $\ch(B(0,\eta/2))$ has an initial chart sub-curve reaching radius $\eta/2$, of length at least $(t_1/4)(\eta/4)=t_1\eta/16$ by (e). On the other hand $\delta(c,c')\le2|c-c'|<t_1\eta/16$. So near-minimizing curves are chart curves in $B(0,\eta/2)$, and chart curves are curves in $\Sigma^+$.
\end{proof}

By Lemma~\ref{lem:qfchart}(e),(f), the intrinsic metric $d_{\Sigma^+}$ is locally bi-Lipschitz to chart coordinates, so it is finite on the connected set $\Sigma^+$ and induces its topology. The group $\Gamma$ acts on $\Sigma^+$ by isometries of $d_{\Sigma^+}$; by Lemma~\ref{lem:G}(b) the action is conjugate to the action on $\Nb_+$, which is free and properly discontinuous, as the action of $\Gamma$ on $\Hy^3$ is, and cocompact, since $\Nb_+/\Gamma$ is homeomorphic to a boundary component of $N_1(\CC)$. By Lemma~\ref{lem:topology}(b), $\Sigma^+$ is homeomorphic to a plane. Hence $X^+=\Sigma^+/\Gamma$ is a closed surface homeomorphic to $S$, with fundamental group $\Gamma$, and we give it the quotient metric $d_{X^+}([a],[b])=\inf_{\gamma\in\Gamma}d_{\Sigma^+}(a,\gamma b)$. The minimal displacement $s_\Gamma=\inf\{d_{\Sigma^+}(a,\gamma a):a\in\Sigma^+,\ \gamma\in\Gamma\setminus\{1\}\}$ is positive: otherwise, after translating into a compact set $F$ with $\Gamma F=\Sigma^+$, there are $a_n\to a$ and $\gamma_n\ne1$ with $d_{\Sigma^+}(a_n,\gamma_na_n)\to0$; by proper discontinuity only finitely many $\gamma_n$ occur, so some $\gamma\ne1$ fixes $a$, contradicting freeness. For $\sigma=s_\Gamma/4$ and $a,b$ in a ball of radius $\sigma$ we have $d_{\Sigma^+}(a,\gamma b)\ge s_\Gamma-d_{\Sigma^+}(a,b)>d_{\Sigma^+}(a,b)$ for $\gamma\ne1$, so the covering $\Sigma^+\to X^+$ is an isometry on balls of radius $\sigma$.

\begin{definition}\label{def:qfreal}
Let $K$ be a quasi-Fuchsian convex set for $\Gamma=\varrho(\pi_1S)$ and $Q=K/\Gamma$. The \emph{dual metric} of $\partial_\pm Q$ is the quotient $X^\pm=\Sigma^\pm/\Gamma$ of $(\Sigma^\pm,d_{\Sigma^\pm})$. An isometry $\psi\colon X^\pm\to(S,d)$ is \emph{in the marking class} if it lifts to an isometry $\tilde\Phi\colon(\Sigma^\pm,d_{\Sigma^\pm})\to(\tilde S,\tilde d)$ that is $\varrho$-equivariant, $\tilde\Phi(\varrho(\gamma)\pi)=\gamma\cdot\tilde\Phi(\pi)$ for $\gamma\in\pi_1S$, where $\pi_1S$ acts on $\tilde S$ by deck transformations.
\end{definition}

If $\partial K$ is smooth and strictly convex, the Gauss map identifies $X^\pm$ with $\partial_\pm Q$ endowed with its third fundamental form, by Lemma~\ref{lem:G}(c).
\section{The local dual Gauss--Bonnet identity}\label{sec:GB}

Throughout this section $(G,U,t_{\min})$ is a dome chart, with $\rho$, $w$, $\varphi$, $\tau$ and $V=\partial w(U)$ as in~\S\ref{sec:dome}, and $\delta=\delta_{\ch}$ is the chart metric of $U$.

\subsection{Boundary area in the chart}
For a Borel set $B\subset U$ put $\mu_G(B)=\mathrm{area}\,T(B)$, the two-dimensional Hausdorff measure of $T(B)$ for the hyperbolic metric.

\begin{lemma}\label{lem:area}
$\mu_G$ is a Radon measure on $U$, and for every Borel set $B\subset U$
\[
\mu_G(B)=\int_{\partial w(B)}A(x)\,dx,\qquad A(x)=\frac{(1+|\nabla \tau(x)|^2)^{1/2}}{\tau(x)^2}.
\]
For almost every $x\in V$, $A(x)=\rho(c)/\tau(x)^3$ with $c=\nabla\varphi(x)$. If moreover $x=\nabla w(c)$ at a point $c$ of differentiability of $w$, then $A(x)=\rho^{-2}(1-|\nabla\rho|^2)^{-3/2}$, evaluated at $c$. On $\partial w(U')$, $U'\Subset U$, the density $A$ lies between $\rho_{\max}^{-2}$ and $\rho_{\max}t_{\min}^{-3}$, where $\rho_{\max}=\max_{\bar U'}\rho$.
\end{lemma}

\begin{proof}
Let $C\subset U$ be compact, and let $x\in\partial w(c)$, $x'\in\partial w(c')$ with $c,c'\in C$. By Lemma~\ref{lem:legendre}(c), $c\in\partial\varphi(x)$ and $c'\in\partial\varphi(x')$, so $\varphi(x')\ge\varphi(x)+c\cdot(x'-x)$ and $\varphi(x)\ge\varphi(x')+c'\cdot(x-x')$. Hence $\varphi$ is Lipschitz on the compact set $\partial w(C)$, and so is $\tau=(2\varphi-|x|^2)^{1/2}\ge t_{\min}$. Extend $\tau|_{\partial w(C)}$ to a Lipschitz function on $\R^2$. For the metric $(|dx|^2+dt^2)/t^2$, the area formula~\cite[3.2.3]{Federer} gives $\mathrm{area}(\mathrm{graph}\,\tau|_E)=\int_E(1+|\nabla \tau|^2)^{1/2}\tau^{-2}\,dx$ for Borel $E\subset\partial w(C)$, and at density points of $E$ the gradient does not depend on the extension.

By Lemma~\ref{lem:legendre}(b),(c), $T(c)=\{(x,\tau(x)):x\in\partial w(c)\}$, since $c\cdot x-w(c)=w^*(x)=\varphi(x)$ for $x\in\partial w(c)$. So $T(B)$ is the graph of $\tau$ over $\partial w(B)$, a Lebesgue measurable set for Borel $B$~\cite[\S1.1]{Gutierrez}, and the area formula gives the displayed identity for $B$ with compact closure in $U$. If $B\cap B'=\emptyset$, every $x\in\partial w(B)\cap\partial w(B')$ lies in $V$, and $\partial\varphi(x)$ contains two distinct points; such points lie either in the interior of $\mathrm{dom}\,\mathrm{cl}\,\varphi$, where $\mathrm{cl}\,\varphi$ is not differentiable, or on its boundary, and both sets are Lebesgue-null. Hence $B\mapsto\int_{\partial w(B)}A\,dx$ is countably additive, as for Monge--Amp\`ere measures, and finite on compact sets.

At almost every $x\in V$ the function $\varphi$ is differentiable, and $c=\nabla\varphi(x)$ is the unique subgradient; $c\in U$, because $x\in\partial w(c_0)$ for some $c_0\in U$ and then $c_0\in\partial\varphi(x)=\{c\}$. The lower boundary of $G$ lies outside $D(c,\rho(c))$ and touches its boundary at $(x,\tau(x))$, so $\nabla \tau(x)=-(x-c)/\tau(x)$, whence $1+|\nabla \tau|^2=\rho^2/\tau^2$ and $A=\rho/\tau^3$. If $x=\nabla w(c)$, Remark~\ref{rem:touching} gives $\tau(x)=\rho(1-|\nabla\rho|^2)^{1/2}$. Finally $A\ge \tau^{-2}\ge\rho^{-2}$, because the touching points over $c$ lie on a hemisphere of radius $\rho(c)$, and $A=\rho/\tau^3\le\rho_{\max}t_{\min}^{-3}$ almost everywhere.
\end{proof}

\subsection{The smooth case}

\begin{lemma}\label{lem:smooth}
Let $W\subset\R^2$ be open and let $w\in C^\infty(W)$ be the restriction to $W$ of a convex function on $\R^2$, still denoted $w$, with $D^2w>0$, $\nabla w$ injective, $\rho:=(|c|^2-2w)^{1/2}>0$ and $|\nabla\rho|<1$ on $W$. Then
\[
X(c)=\bigl(\nabla w(c),\ \rho(c)(1-|\nabla\rho(c)|^2)^{1/2}\bigr)
\]
is a smooth embedding of $W$ onto a strictly convex surface in $\Hy^3$; its tangent plane at $X(c)$ is $\partial D(c,\rho(c))$, near $X(c)$ the surface lies outside $D(c,\rho(c))$, and its third fundamental form is $X^*\III=\delta=(|dc|^2-d\rho^2)/\rho^2$. Moreover, for Borel $B\subset W$,
\[
\mathrm{area}\,X(B)=\int_B\frac{\det D^2w}{\rho^2(1-|\nabla\rho|^2)^{3/2}}\,dc=\int_B(1-K_\delta)\,dA_\delta,
\qquad
K_\delta=1-\frac{\det D^2w}{(1-|\nabla\rho|^2)^2},
\]
and $dA_\delta=(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc$.
\end{lemma}

\begin{proof}
Since $D^2w>0$ and $\nabla w$ is injective, $\nabla w$ is a diffeomorphism onto the open set $\nabla w(W)$, and the Legendre transform $\varphi=w^*$ is smooth there, with $\nabla\varphi=(\nabla w)^{-1}$ and $D^2\varphi=(D^2w)^{-1}\circ(\nabla w)^{-1}>0$. In the parabolic Klein model the dome $\partial D(c,\rho(c))$ is the affine plane $q=c\cdot x-w(c)$, and the envelope of these planes is the graph of $\varphi$ over $\nabla w(W)$: its tangent plane at $x=\nabla w(c)$ is $q=\varphi(x)+c\cdot(x'-x)=c\cdot x'-w(c)$, and the graph lies above it. At $x=\nabla w(c)$ we have $2\varphi(x)-|x|^2=2c\cdot x-2w-|x|^2=\rho^2-|x-c|^2$, and $x-c=-\rho\nabla\rho$, so the point of $\Hy^3$ over $x$ has height $\rho(1-|\nabla\rho|^2)^{1/2}>0$; this is $X(c)$. The graph of a smooth function with positive definite Hessian is a locally strictly convex surface, and this property is invariant under projective maps; in the Klein model hyperbolic and Euclidean strict convexity agree. Hence $X$ is a smooth embedding onto a strictly convex surface, tangent to $\partial D(c,\rho(c))$ at $X(c)$ and lying outside $D(c,\rho(c))$, since $q\ge c\cdot x-w(c)$ describes the complement of $D(c,\rho(c))$ (proof of Lemma~\ref{lem:legendre}(a)).

The Gauss map of $X(W)$ sends $X(c)$ to the dome with coordinates $(c,\rho(c))$, and in these coordinates the metric of $\dS^3$ is $(|dc|^2-d\rho^2)/\rho^2$. So $X^*\III=\delta$, and $dA_\delta=(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc$ because $\det\delta=(1-|\nabla\rho|^2)\rho^{-4}$. The surface is the graph of $t=(2\varphi-|x|^2)^{1/2}$ over $\nabla w(W)$, tangent at $X(c)$ to the dome; as in the proof of Lemma~\ref{lem:area}, its area density at $x=\nabla w(c)$ is $\rho^{-2}(1-|\nabla\rho|^2)^{-3/2}$. The change of variables $x=\nabla w(c)$ gives the first formula for the area. By Lemma~\ref{lem:gaussIII}, $dA_{\mathrm I}=(1-K_{\III})\,dA_{\III}$, which in the coordinate $c$ reads $\mathrm{area}\,X(B)=\int_B(1-K_\delta)\,dA_\delta$. Comparing the two densities gives the formula for $K_\delta$.
\end{proof}

\subsection{Approximation}
Fix $U'\Subset U$. By the supergradient bound there is $\beta>0$ with $|\nabla\rho|\le1-\beta$ on a neighbourhood of $\bar U'$. Let $\theta_n$ be an even standard mollifier supported in $B(0,1/n)$. Since $w$ is convex and finite on $\R^2$, we may put
\[
w_n=w*\theta_n+\frac{|c|^2}{2n}\qquad\text{on }\R^2.
\]
Then $w_n\in C^\infty(\R^2)$, $D^2w_n\ge I/n$, $w_n\ge w$ by Jensen's inequality, and $w_n\to w$ locally uniformly. The map $\nabla w_n$ is a diffeomorphism of $\R^2$, and $\varphi_n:=w_n^*\in C^\infty(\R^2)$ with $\nabla\varphi_n=(\nabla w_n)^{-1}$. Since $w=(|c|^2-\rho^2)/2$ and $\theta_n$ is even,
\[
\rho_n^2:=|c|^2-2w_n=\rho^2*\theta_n-m_n-\frac{|c|^2}{n},\qquad c-\nabla w_n=(\rho\nabla\rho)*\theta_n-\frac cn,
\]
with $m_n=\int|y|^2\theta_n(y)\,dy\le n^{-2}$. Hence $\rho_n\to\rho$ uniformly on $U'$, and since $(\rho*\theta_n)^2\le\rho^2*\theta_n$,
\[
|\nabla\rho_n|=\frac{|c-\nabla w_n|}{\rho_n}\le\frac{(1-\beta)\,\rho*\theta_n+|c|/n}{\bigl((\rho*\theta_n)^2-m_n-|c|^2/n\bigr)^{1/2}}\le1-\frac\beta2\qquad\text{on }U'
\]
for $n\ge n_0$. Lemma~\ref{lem:smooth} applies to $w_n$ on $W=U'$. Let $X_n(c)=(\nabla w_n(c),\rho_n(1-|\nabla\rho_n|^2)^{1/2})$, $\mu_n(B)=\mathrm{area}\,X_n(B)=\int_{\nabla w_n(B)}A_n\,dx$ with $A_n(x)=\rho_n(\nabla\varphi_n(x))/\tau_n(x)^3$ and $\tau_n=(2\varphi_n-|x|^2)^{1/2}$, and let $\delta_n$ be the chart metric $(|dc|^2-d\rho_n^2)/\rho_n^2$ of $U'$. By Lemma~\ref{lem:smooth}, $\mu_n=|\cdot|_{\delta_n}-\omega_{\delta_n}$ on $U'$, where $\omega_{\delta_n}=K_{\delta_n}dA_{\delta_n}$.

We also need a lower bound for chart lengths. Since $\rho$ is $1$-Lipschitz and $\rho_n-\rho=O(1/n)$, the formula for $c-\nabla w_n$ gives $\nabla\rho_n=\nabla\rho*\theta_n+O(1/n)$ uniformly on $U'$. For each $v$, the function $p\mapsto(|v|^2-(p\cdot v)^2)^{1/2}$ is concave, and Lipschitz with constant $C_\beta|v|$ on $|p|\le1-\beta/2$. For a Lipschitz curve $\gamma$ in $U'$ and $n$ large, Jensen's inequality and Fubini's theorem therefore give
\begin{equation}\label{eq:jensen}
L_n(\gamma)\ge\int L(\gamma-y)\,\theta_n(y)\,dy-o(1)(1+\mathrm{len}\,\gamma),
\end{equation}
where $L_n$ and $L$ are the chart lengths of $\rho_n$ and $\rho$; here we use that $1/\rho_n(\gamma(t))=1/\rho(\gamma(t)-y)+O(1/n)$ for $|y|<1/n$, and that for almost every $y$, $\nabla\rho(\gamma(t)-y)\cdot\gamma'(t)=(\rho\circ(\gamma-y))'(t)$ for almost every $t$.

\begin{lemma}\label{lem:approx}
As $n\to\infty$, on every open $U''\Subset U'$:
\begin{enumerate}[label=(\alph*)]
\item $\mu_n\to\mu_G$ weakly;
\item $|\cdot|_{\delta_n}\to|\cdot|_\delta$ weakly;
\item $\omega_{\delta_n}\to\omega_\delta$ weakly.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\bar\varphi=w^*=\mathrm{cl}\,\varphi$. Since $w_n\ge w$, $\varphi_n\le\bar\varphi$. For $x$ in the interior of $\mathrm{dom}\,\bar\varphi$ and $c\in\partial\bar\varphi(x)$, $\varphi_n(x)\ge c\cdot x-w_n(c)\to\bar\varphi(x)$; so $\varphi_n\to\bar\varphi$ locally uniformly on this open set, and $\nabla\varphi_n(x)\to\nabla\bar\varphi(x)$ at its points of differentiability~\cite[Theorem~24.5]{Rockafellar}. The boundary of $\mathrm{dom}\,\bar\varphi$ is null. For $x\notin\mathrm{cl}\,\mathrm{dom}\,\bar\varphi$, $|\nabla\varphi_n(x)|\to\infty$: if $c_n=\nabla\varphi_n(x)$ stayed bounded along a subsequence, a limit $c$ would satisfy $x\in\partial w(c)$, so $x\in\mathrm{dom}\,\bar\varphi$. As $\varphi_n$ is differentiable, $x\in\nabla w_n(B)$ if and only if $\nabla\varphi_n(x)\in B$, so $\mu_n(B)=\int\mathbf 1_B(\nabla\varphi_n(x))A_n(x)\,dx$. Let $B\subset U''$ be compact. Then $\limsup_n\mathbf 1_B(\nabla\varphi_n(x))\le\mathbf 1_B(\nabla\bar\varphi(x))$ almost everywhere, and $\nabla\bar\varphi(x)\in B\subset U$ forces $x\in V$, since $x\in\partial w(\nabla\bar\varphi(x))$. On $\nabla w_n(B)$ the densities $A_n$ are uniformly bounded, because $\tau_n(\nabla w_n(c))=\rho_n(1-|\nabla\rho_n|^2)^{1/2}$ is bounded below. For almost every $x\in V$, $A_n(x)\to A(x)$, using $\bar\varphi-o(1)\le\varphi_n\le\bar\varphi$ on $\partial w(C)$ and the uniform convergence of $\rho_n$. All the sets $\nabla w_n(B)$ lie in a fixed compact set, so the reverse Fatou lemma gives $\limsup_n\mu_n(B)\le\mu_G(B)$; for open $B$, Fatou's lemma gives $\liminf_n\mu_n(B)\ge\mu_G(B)$. The portmanteau theorem gives (a).

(b) $\nabla\rho_n=(c-\nabla w_n)/\rho_n\to\nabla\rho$ almost everywhere, with $|\nabla\rho_n|\le1-\beta/2$, and dominated convergence applies to the densities $(1-|\nabla\rho_n|^2)^{1/2}\rho_n^{-2}$, as in~\cite[Lemma~6.3(b)]{PaperH}.

(c) This follows from Lemma~\ref{lem:disc} below.
\end{proof}

The curvature convergence theorem of Alexandrov and Zalgaller requires uniform convergence of intrinsic metrics on a whole surface, whereas the metrics $\delta_n$ are intrinsic metrics of $U'$ and are controlled only near the diagonal. We therefore work on discs whose intrinsic metrics behave well.

\begin{lemma}\label{lem:disc}
Let $\bar B(c_0,R_0)\subset U'$ and $D_s=B(c_0,s)$. For $s\in(R_0/2,R_0)$ let $f_s$ be the intrinsic metric of $D_s$ for the chart length $L$, that is, the infimum of $L$ over Lipschitz curves in $D_s$. Then for all but countably many $s_0\in(R_0/2,R_0)$:
\begin{enumerate}[label=(\roman*)]
\item $\delta_n^{D_{s_0}}\to f_{s_0}$ uniformly on $D_{s_0}\times D_{s_0}$, where $\delta_n^{D_{s_0}}$ is the intrinsic metric of $D_{s_0}$ for the chart length of $\rho_n$;
\item every point of $D_{s_0}$ has a neighbourhood $N$ with $f_{s_0}=\delta$ on $N\times N$.
\end{enumerate}
Consequently, $\omega_{\delta_n}\to\omega_\delta$ locally weakly on $D_{s_0}$.
\end{lemma}

\begin{proof}
The metrics $f_s$ are non-increasing in $s$, and $(1/\rho_{\min})$-Lipschitz on $D_s\times D_s$ because $D_s$ is convex. For each pair in a countable dense subset of $D_{R_0}\times D_{R_0}$, the monotone function $s\mapsto f_s$ has countably many discontinuities; choose $s_0$ off their union. Then $f_s\to f_{s_0}$ as $s\downarrow s_0$ on a dense set, hence, by equicontinuity, uniformly on $D_{s_0}\times D_{s_0}$. For a curve $\gamma$ in $D_{s_0}$, the translates $\gamma-y$ with $|y|<1/n$ lie in $D_{s_0+1/n}$, so~\eqref{eq:jensen} gives $\delta_n^{D_{s_0}}\ge f_{s_0+1/n}-o(1)\to f_{s_0}$, uniformly. Conversely, along a fixed near-minimizer $\gamma$ in $D_{s_0}$, $(\rho_n\circ\gamma)'\to(\rho\circ\gamma)'$ weakly-$*$ in $L^\infty$ and $\rho_n\circ\gamma\to\rho\circ\gamma$ uniformly; the integrand of $L_n(\gamma)$ is concave in $(\rho_n\circ\gamma)'$, so $\limsup_nL_n(\gamma)\le L(\gamma)$, as in~\cite[Lemma~6.3(a)]{PaperH}. Hence $\limsup_n\delta_n^{D_{s_0}}\le f_{s_0}$ pointwise, and uniformly because the metrics $\delta_n^{D_{s_0}}$ are equi-Lipschitz. This proves (i). Part (ii) follows from the uniform spacelikeness: $\delta$-near-minimizers between $x$ and $y$ stay in $B(x,C|x-y|)$.

For the last statement we use~\cite[Ch.~VII, Theorem~6, p.~192]{AZ62}: if metrics of bounded curvature on a two-dimensional manifold converge uniformly and their total absolute curvatures are bounded, then their curvature measures converge locally weakly to that of the limit. We apply it on the surface $D_{s_0}$ with the metrics $\delta_n^{D_{s_0}}$ and $f_{s_0}$. They converge uniformly by~(i). The total absolute curvatures are bounded, because $\omega_{\delta_n}=|\cdot|_{\delta_n}-\mu_n$ with $\mu_n\ge0$ gives $|\omega_{\delta_n}|(D_{s_0})\le|D_{s_0}|_{\delta_n}+\mu_n(D_{s_0})$, which is bounded by Lemma~\ref{lem:approx}(a),(b). The limit $f_{s_0}$ has bounded curvature by~\cite[Ch.~VII, Remark~2 after Theorem~6, p.~195]{AZ62}, which derives it from the bound on the total absolute curvatures of the $\delta_n^{D_{s_0}}$. So $\omega_{\delta_n}\to\omega_{f_{s_0}}$ locally weakly on $D_{s_0}$, and $\omega_{f_{s_0}}=\omega_\delta$ on $D_{s_0}$ by (ii), since curvature is local.
\end{proof}

Covering $U''$ by such discs proves Lemma~\ref{lem:approx}(c). By the same token $\delta$ is a metric of bounded curvature on $U$, so its curvature measure $\omega_\delta$ is defined.

\subsection{The identity}

\begin{theoremfivei}\headlabel{5(i)}{thm:GB}
For every Borel set $B$ with compact closure in $U$,
\[
\mathrm{area}\,T(B)=|B|_\delta-\omega_\delta(B).
\]
\end{theoremfivei}

\begin{proof}
On $U'$ we have $\mu_n=|\cdot|_{\delta_n}-\omega_{\delta_n}$. By Lemma~\ref{lem:approx}(a),(b),(c) the three measures converge weakly on every $U''\Subset U'$ to $\mu_G$, $|\cdot|_\delta$ and $\omega_\delta$. Weak limits of Radon measures are unique, so $\mu_G=|\cdot|_\delta-\omega_\delta$ on every $U''\Subset U$, which gives the identity for Borel sets with compact closure in $U$.
\end{proof}

If the lower chart is a homeomorphism of $U$ onto an open subset of a set $\Sigma$ of supporting planes, then by Lemma~\ref{lem:loc} the chart metric agrees with $d_\Sigma$ at small scales; as area and curvature are local, Theorem~\ref{thm:GB} holds equally with the area and curvature of $d_\Sigma$.

\begin{remark}\label{rem:GBchecks}
For a convex polyhedron the identity can be checked directly. The planes through a vertex form a spherical polygon, on which the dual metric has curvature $1$, so both sides vanish. The planes through an edge form a geodesic segment, of zero area and zero curvature, and the edge has zero area. A face of area $a$ is dual to a cone point of angle $2\pi+a$, where $\omega=-a$, so the right-hand side is $a$. For a compact convex body $K$ with nonempty interior, the global identity $|K^*|_{\delta_K}=4\pi+\mathrm{area}\,\partial K$ follows from Lemma~\ref{lem:gaussIII} by smooth approximation, using the continuity of dual areas~\cite[Lemma~8.2]{PaperH}. Since $\mu_G\ge0$, Theorem~\ref{thm:GB} also gives $\omega_\delta^+\le|\cdot|_\delta$, in accordance with~\cite[Corollary~A.3]{PaperH}.
\end{remark}
\section{The Monge--Amp\`ere equation and regularity}\label{sec:reg}

Throughout this section $(G,U,t_{\min})$ is a dome chart, with the notation of~\S\ref{sec:dome} and~\S\ref{sec:GB}, and we write $\MA_w(B)=|\partial w(B)|$ for the Monge--Amp\`ere measure of $w$. We consider the following hypothesis.

\smallskip
(H) \emph{There are a $C^2$ Riemannian surface $(S,d)$ and a map $\psi\colon U\to S$ that is distance-preserving on small balls, from $\delta$ to $d$, and the curvature satisfies $-\Lambda_0\le K_d\le1-\lambda_0$ with $\lambda_0>0$.}

Since all arguments below are local, it suffices that each point of $U$ have a neighbourhood mapped in this way into some $C^2$ Riemannian surface with these curvature bounds; this is the hypothesis of Theorem~5(ii).

\subsection{The Monge--Amp\`ere equation}

\begin{corollary}\label{cor:MA}
Assume (H). Then
\[
\mu_G=(1-K_d\circ\psi)\,dA_\delta,\qquad A(\cdot)\,\MA_w=(1-K_d\circ\psi)(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc,
\]
where $A(\cdot)\,\MA_w$ denotes the measure $B\mapsto\int_{\partial w(B)}A\,dx$. Consequently, for each $U'\Subset U$ there are $0<\lambda\le\Lambda$ with $\lambda|B|\le\MA_w(B)\le\Lambda|B|$ for every Borel set $B\subset U'$.
\end{corollary}

\begin{proof}
A map that preserves distances on small balls is a homeomorphism of small balls onto open sets, and area and curvature are intrinsic and local; so $\omega_\delta=(K_d\circ\psi)\,dA_\delta$, and Theorem~\ref{thm:GB} gives the first identity. The second follows from Lemma~\ref{lem:area} and $dA_\delta=(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc$~\cite[Lemma~4.2(c)]{PaperH}. On $U'$ the chart density is bounded above and below, by the supergradient bound and $\rho_{\min}\le\rho\le\rho_{\max}$; on $\partial w(U')$, $A$ is bounded above and below by Lemma~\ref{lem:area}; and $\lambda_0\le1-K_d\le1+\Lambda_0$.
\end{proof}

In dimension two a lower bound on the Monge--Amp\`ere measure already forces strict convexity~\cite{Aleksandrov42}. We include a short proof.

\begin{lemma}\label{lem:S}
Let $u$ be a convex function on an open set $\Omega\subset\R^2$ with $|\partial u(E)|\ge\lambda|E|$ for every Borel set $E\subset\Omega$, where $\lambda>0$. Then $u$ is strictly convex, that is, no affine function agrees with $u$ on a segment in $\Omega$.
\end{lemma}

\begin{proof}
Suppose otherwise. After subtracting an affine function and an affine change of variables, $u\ge0$ on a neighbourhood $R$ of $I=[-1,1]\times\{0\}$, $u=0$ on $I$, and $u$ is $L$-Lipschitz on $R$. For $s>0$ the quotient $u(x_1,s)/s$ is non-decreasing in $s$, by convexity, with limit $c_+(x_1)$ as $s\downarrow0$. For $a,b\in[-\frac13,\frac13]$, convexity gives $u(b,s)\le\frac12\bigl(u(a,2s)+u(2b-a,0)\bigr)=\frac12u(a,2s)$, so $c_+(b)\le c_+(a)$, and by symmetry $c_+\equiv c$ is constant on $[-\frac13,\frac13]$. By Dini's theorem, $0\le u(x_1,s)-cs\le\eps(s)s$ uniformly for $|x_1|\le\frac13$, with $\eps(s)\to0$ as $s\downarrow0$. Convexity in $x_1$ then gives $|p_1|\le6\eps(s)s$ for $p\in\partial u(x_1,s)$ and $|x_1|\le\frac16$. The same holds for $s<0$, and $p_1=0$ on $I$. Hence the strip $N_\sigma=[-\frac16,\frac16]\times(-\sigma,\sigma)$ satisfies $|\partial u(N_\sigma)|\le24L\sigma\sup_{|s|<\sigma}\eps(s)=o(\sigma)$, whereas $\lambda|N_\sigma|=\frac23\lambda\sigma$, a contradiction for small $\sigma$.
\end{proof}

\begin{theorem}\label{thm:C1}
Assume (H). Then $w$ is strictly convex on $U$, and $w\in C^{1,\alpha(U')}(U')$ for every $U'\Subset U$. Equivalently, every point of $T(U)$ has a unique supporting plane, and every lower dome $\partial D(c,\rho(c))$, $c\in U$, touches $G$ in exactly one point.
\end{theorem}

\begin{proof}
Strict convexity follows from Corollary~\ref{cor:MA} and Lemma~\ref{lem:S}. For strictly convex Alexandrov solutions of $\lambda\,dc\le\MA_w\le\Lambda\,dc$, Caffarelli's interior estimate~\cite{Caffarelli90a,Caffarelli91} gives $w\in C^{1,\alpha}$ on compact subsets, with $\alpha$ depending on $\Lambda/\lambda$; see also~\cite[Theorem~2.14]{DPF14} and~\cite[Chapter~5]{Gutierrez}, and, in dimension two,~\cite{Heinz59}.

For the equivalences, $w$ is $C^1$ on $U$ if and only if each $\partial w(c)$ is a point, that is, by Lemma~\ref{lem:legendre}(b), each $T(c)$ is a point. If a point $p\in T(c_0)$ has a supporting plane $y\ne y_0:=\partial D(c_0,\rho(c_0))$, then either $y=-y_0$, so that $G\subset y_0^\perp$, $T(c)$ is the set of maximizers over $G$ of $x\mapsto(x-c_0)\cdot(c-c_0)$ for $c$ near $c_0$, and $w$ is affine on short segments issuing from $c_0$; or the shorter arc from $y_0$ to $y$ consists of supporting planes at $p$, since these form a convex subset of the sphere of planes through $p$. In the second case, the planes of this arc near $y_0$ are lower domes $\partial D(c,\rho(c))$ touching $G$ at $p$, so their centres lie in $\partial\varphi(x)$, where $x$ is the horizontal position of $p$ (Lemma~\ref{lem:legendre}(c)); the convex set $\partial\varphi(x)$ then contains a segment $[c_0,c_1]\subset U$, and $w(c)=c\cdot x-\varphi(x)$ is affine on it. In both cases $w$ is not strictly convex. Conversely, if $w$ agrees on a segment in $U$ with an affine function, which we may take to support $w$ at an interior point of the segment, of slope $x$, then $x\in\partial w(c)$ for every $c$ in the open segment, and the point of $G$ over $x$ has a segment of supporting planes.
\end{proof}

\begin{lemma}\label{lem:pointwise}
Assume (H) and let $U'\Subset U$. Then $\nabla w$ is a homeomorphism of $U'$ onto the open set $V'=\nabla w(U')$, and $T(c)=\{X(c)\}$ with $X(c)=(\nabla w(c),\rho(c)(1-|\nabla\rho(c)|^2)^{1/2})$. Moreover $\MA_w=h\,dc$ on $U'$, where
\[
h=(1-K_d\circ\psi)(1-|\nabla\rho|^2)^2,\qquad \rho^2=|c|^2-2w,\quad\nabla\rho=(c-\nabla w)/\rho.
\]
The function $h$ is continuous, and $\lambda_0\beta_1\le h\le1+\Lambda_0$ on $U'$, where $\beta_1=\min_{\bar U'}(1-|\nabla\rho|^2)^2>0$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:C1}, $w$ is $C^1$ and strictly convex on $U$. The map $\nabla w$ is injective on $U$, although $U$ need not be convex: if $\nabla w(c)=\nabla w(c')=p$ with $c\ne c'$, then, since $w$ is convex and finite on $\R^2$, the affine functions of slope $p$ supporting $w$ at $c$ and at $c'$ coincide, the contact set with $w$ is convex and contains $[c,c']$, and $w$ is affine on the part of $[c,c']$ near $c$, which lies in $U$. By invariance of domain, $\nabla w|_{U'}$ is a homeomorphism onto an open set. Since $\partial w(c)=\{\nabla w(c)\}$, Lemma~\ref{lem:legendre}(b) and Remark~\ref{rem:touching} give $T(c)=\{X(c)\}$.

Because $\nabla w$ is a homeomorphism, $\MA_w(B)=|\nabla w(B)|$, and $\int_Bf(\nabla w)\,d\MA_w=\int_{\nabla w(B)}f\,dx$ for Borel $f\ge0$. For $x\in V'$, $\partial\varphi(x)=\{(\nabla w)^{-1}(x)\}$, since another element would make $w$ affine on a segment through a point of $U$; so $\varphi$ and $\tau$ are $C^1$ on $V'$, and the computation in the proof of Lemma~\ref{lem:area} gives $A(\nabla w(c))=\rho^{-2}(1-|\nabla\rho|^2)^{-3/2}$ at every $c\in U'$. Lemma~\ref{lem:area} thus reads $\mu_G=A(\nabla w)\,\MA_w$, with a continuous positive density. By Corollary~\ref{cor:MA}, $A(\nabla w)\,\MA_w=(1-K_d\circ\psi)(1-|\nabla\rho|^2)^{1/2}\rho^{-2}\,dc$, and dividing by $A(\nabla w)$ gives $\MA_w=h\,dc$. The map $\psi$ is continuous and $\nabla\rho$ is continuous, so $h$ is continuous, and the bounds follow from $\lambda_0\le1-K_d\le1+\Lambda_0$ and $|\nabla\rho|\le1-\beta$ on $\bar U'$.
\end{proof}

\begin{proof}[Proof of Theorem~5(ii)]
By Theorem~\ref{thm:C1}, $w$ is strictly convex and locally $C^{1,\alpha}$, and by Lemma~\ref{lem:pointwise} it is an Alexandrov solution of $\det D^2w=h$ on every $U'\Subset U$.
\end{proof}

\subsection{Higher regularity}

\begin{lemma}\label{lem:isom}
Assume (H) with $d$ of class $C^\infty$, and suppose that $w\in C^{k+1,\alpha}(U')$ for some $k\ge0$, $\alpha\in(0,1)$ and $U'\Subset U$. Then $g_{\ch}=\rho^{-2}(|dc|^2-d\rho\otimes d\rho)$ is a Riemannian metric of class $C^{k,\alpha}$ on $U'$ whose distance agrees with $\delta$ on small balls, and $\psi$ is a local $C^{k+1,\alpha}$ diffeomorphism on $U'$.
\end{lemma}

\begin{proof}
Since $\rho=(|c|^2-2w)^{1/2}\in C^{k+1,\alpha}$ and $\rho>0$, $g_{\ch}\in C^{k,\alpha}$, and $g_{\ch}\ge\rho^{-2}(1-(1-\beta)^2)|dc|^2$. For a Lipschitz curve $\gamma$, $(\rho\circ\gamma)'=\nabla\rho(\gamma)\cdot\gamma'$ almost everywhere, so the chart length of $\gamma$ is its $g_{\ch}$-length; by uniform spacelikeness short near-minimizers stay in $U'$, so $\delta$ is the distance of $g_{\ch}$ on small balls. The map $\psi$ preserves distances on small balls, so it is a bi-Lipschitz homeomorphism of each small ball $B$ onto an open set. By Rademacher's theorem it is differentiable almost everywhere, and there $d\psi$ is a linear isometry from $g_{\ch}$ to $d$, because both distances are infinitesimally given by continuous metric tensors. Hence $\psi$ preserves Dirichlet energies, $\int_{\psi(B)}|\nabla_du|^2\,dA_d=\int_B|\nabla_{g_{\ch}}(u\circ\psi)|^2\,dA_{g_{\ch}}$ for $u\in W^{1,2}(\psi(B))$, and it pulls back $d$-harmonic functions to weakly $g_{\ch}$-harmonic functions. Let $y^1,y^2$ be harmonic coordinates of the smooth metric $d$ near $\psi(c_0)$; they are smooth. Then $v^j=y^j\circ\psi\in W^{1,\infty}$ solves $\partial_a(\sqrt{\det g_{\ch}}\,g_{\ch}^{ab}\partial_bv^j)=0$ weakly, with coefficients of class $C^{k,\alpha}$, and Schauder theory for equations in divergence form gives $v^j\in C^{k+1,\alpha}$. So $\psi\in C^{k+1,\alpha}$, and since $d\psi$ is an isometry, $\psi$ is a local $C^{k+1,\alpha}$ diffeomorphism.
\end{proof}

This is Taylor's argument~\cite{Taylor06}, here with a smooth target; the regularity of isometries of $C^{k,\alpha}$ metrics goes back to Calabi and Hartman~\cite{CH70}.

\begin{theorem}\label{thm:Cinfty}
Assume (H) with $d$ of class $C^\infty$. Then $w\in C^\infty(U)$, and $X$ is a $C^\infty$ embedding of $U$ onto the open subset $T(U)$ of $\partial G$. The surface $T(U)$ is strictly convex, and its third fundamental form is the $C^\infty$ metric $\delta=g_{\ch}$, which is isometric to $d$ through the local $C^\infty$ diffeomorphism $\psi$.
\end{theorem}

\begin{proof}
The conclusion is local. Each step below, and each step of the induction in Step~2, replaces the domain by a relatively compact open subset of it; we do not record these subsets.

\emph{Step 1: $w\in C^{2,\alpha}$.} By Theorem~\ref{thm:C1}, $w\in C^{1,\alpha}$. The map $\psi$ is locally Lipschitz in $c$, because it preserves distances and $\delta$ is locally bi-Lipschitz to the Euclidean metric, so $K_d\circ\psi$ is Lipschitz; and $\nabla\rho=(c-\nabla w)/\rho\in C^{0,\alpha}$. Hence $h\in C^{0,\alpha}$ and $h\ge\lambda>0$ by Lemma~\ref{lem:pointwise}. Caffarelli's interior $C^{2,\alpha}$ estimate for strictly convex Alexandrov solutions of $\det D^2w=h$ with positive $h\in C^{0,\alpha}$~\cite{Caffarelli90b}, see also~\cite[Theorem~2.19]{DPF14} and~\cite[Chapter~4]{Figalli17}, applied on sections of $w$ compactly contained in $U'$ after an affine normalization, gives $w\in C^{2,\alpha}$; strict convexity is what makes such sections available.

\emph{Step 2: induction.} Suppose $w\in C^{k+2,\alpha}$ for some $k\ge0$. Then $\rho\in C^{k+2,\alpha}$, $g_{\ch}\in C^{k+1,\alpha}$, and $\psi\in C^{k+2,\alpha}$ by Lemma~\ref{lem:isom}. So the function
\[
F(c,z,p,r)=\log\det r-\log\bigl(1-K_d(\psi(c))\bigr)-2\log\Bigl(1-\frac{|c-p|^2}{|c|^2-2z}\Bigr)
\]
is of class $C^{k+2,\alpha}$ in $c$ and smooth in $(z,p,r)$ on the relevant compact range, where $r$ is positive definite and $|c-p|^2<|c|^2-2z$; and $w$ solves $F(c,w,\nabla w,D^2w)=0$. Since $D^2w$ is continuous and $\det D^2w=h\ge\lambda>0$, $D^2w$ takes values in a compact subset of the cone of positive definite matrices, so $F$ is uniformly elliptic along $w$: $\partial F/\partial r=(D^2w)^{-1}$ lies between two positive multiples of the identity. Concretely, regard $h$ as a function of $c$, which is of class $C^{k+1,\alpha}$. The difference quotients $\Delta^t_ew$ satisfy $a^{ij}_tD_{ij}\Delta^t_ew=\Delta^t_e\log h$ with $a_t=\int_0^1(sD^2w(\cdot+te)+(1-s)D^2w)^{-1}\,ds$, which is uniformly elliptic and uniformly of class $C^{k,\alpha}$, and the Schauder estimates give one more derivative; this is standard Schauder theory for fully nonlinear uniformly elliptic equations~\cite[Ch.~17]{GT}. Hence $w\in C^{k+3,\alpha}$, and by induction $w\in C^\infty$.

\emph{Step 3: the surface.} The map $X$ is smooth and, by Lemma~\ref{lem:pointwise}, injective. Since $D^2w$ is positive semidefinite with positive determinant, $D^2w>0$, so $\nabla w$ is a diffeomorphism onto the open set $V=\nabla w(U)$; in the parabolic Klein model $X(U)$ is the graph of $\varphi=w^*\in C^\infty(V)$ with $D^2\varphi=(D^2w)^{-1}\circ(\nabla w)^{-1}>0$. So $X$ is an embedding.

The set $T(U)$ is open in $\partial G$. Let $p_0=X(c_0)$ and $P_0=\partial D(c_0,\rho(c_0))$. By Theorem~\ref{thm:C1}, $P_0$ is the only supporting plane at $p_0$. The supporting planes at points of $\partial G$ near $p_0$ form a relatively compact family, and limits of supporting planes are supporting planes; so they are close to $P_0$. Such a plane is a lower dome $\partial D(c,r)$ with $c\in U$ near $c_0$ and $G$ outside $D(c,r)$, hence $r=\rho(c)$, and its touching point lies in $T(c)$. So a neighbourhood of $p_0$ in $\partial G$ lies in $T(U)$. Since $T(U)$ is a strictly convex surface, $G$ has nonempty interior.

Finally, Lemma~\ref{lem:smooth}, applied with $W=U$, shows that $T(U)$ is strictly convex with $X^*\III=\delta$, and $\delta=g_{\ch}$ is smooth and isometric to $d$ through $\psi$ by Lemma~\ref{lem:isom}.
\end{proof}

\begin{remark}\label{rem:finite}
If $d$ is only of class $C^{k+2,\alpha}$ with $k\ge0$, the same argument gives $w\in C^{k+2,\alpha}$, because $K_d\circ\psi\in C^{k,\alpha}$ and Lemma~\ref{lem:isom} gains one derivative. Then $T(U)$ is a $C^{k+2,\alpha}$ graph, since $\tau^2=2w^*-|x|^2$ and $\nabla w^*=(\nabla w)^{-1}\in C^{k+1,\alpha}$, while the parametrization $X$ is of class $C^{k+1,\alpha}$.
\end{remark}

\subsection{Dome charts at every boundary point and the proof of Theorem~2(a)--(d)}

\begin{lemma}\label{lem:charts}
In each of the following cases, after an isometry of $\Hy^3$ there is a dome chart $(G,U,t_{\min})$ with $p\in T(U)$, such that the lower chart is a homeomorphism of $U$ onto an open subset of the indicated set $\Sigma$ of supporting planes:
\begin{enumerate}[label=(\alph*)]
\item $G=K$ is a compact convex set with nonempty interior, $p\in\partial K$, and $\Sigma=K^*$;
\item $G=K$ is a Fuchsian convex set, $p\in\partial^+K$, and $\Sigma$ is the dual surface of $\partial^+K$;
\item $G$ is a cusp, $p\in\partial G$, and $\Sigma=\Sigma_G$; here one may take $U=\R^2$;
\item $G=K$ is a quasi-Fuchsian convex set, $p\in\partial_\pm K$, and $\Sigma=\Sigma^\pm$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $P$ be a supporting plane at $p$, and apply an isometry that sends an ideal point of the open half-space bounded by $P$ that contains the interior of $K$ to $\infty$. Then $P$ is a hemisphere with $K$ outside the half-ball, that is, a lower dome $\partial D(c_p,\rho(c_p))$, and $p\in T(c_p)$. As $K$ is compact, $K\subset\{t\ge t_0\}$ for some $t_0>0$, so $(K,\R^2,t_0)$ is a dome chart. The lower chart is a homeomorphism of $\R^2$ onto the set of supporting planes not through $\infty$ with $K$ outside the hemisphere, which is open in $K^*$; its inverse records the centre.

(b) Let $s_p=\dist(p,P)\in[\eps,H]$. Apply an isometry so that $p=o$ and $P=\partial D(0,e^{s_p})$, with the far side of $P$, which lies in $K$, equal to the exterior $E$ of the half-ball; the radius $e^{s_p}$ is forced by $\dist(o,\partial D(0,R))=\log R$. Since $K\supset E$, every supporting plane of $K$ is a lower dome, because neither a vertical closed half-space nor a closed half-ball contains $E$. Let $Q=\partial D(c_p,\rho(c_p))$ support $K$ at $p$. By~\cite[Lemma~9.2(a)]{PaperH}, $\dist(Q,P)\ge\eps>0$, and $D(c_p,\rho(c_p))\cap E=\emptyset$; so the two half-balls are nested with disjoint ideal circles, $|c_p|+\rho(c_p)<e^{s_p}$. The set $K\setminus E$ lies within distance $H$ of $P$, so the closure of $K$ in $\R^2\times[0,\infty)$ meets $\{t=0\}$ only in $\{|x|\ge e^{s_p}\}$. As $\rho$ is $1$-Lipschitz, there is a closed disc $\bar U$ around $c_p$ with $|c|+\rho(c)<e^{s_p}$ on $\bar U$; for $c\in\bar U$ the ideal points of the closure are at distance at least $e^{s_p}-|c|>\rho(c)$ from $(c,0)$, so every nearest point lies in $K$. The nearest points over $\bar U$ form a compact subset of $\{t>0\}$, so their heights are bounded below by some $t_{\min}>0$, and $(K,U,t_{\min})$ is a dome chart with $p\in T(c_p)$. Every plane of $\Sigma$ is a lower dome and the centre depends continuously on the plane, so the lower chart is a homeomorphism of $U$ onto the open subset of planes of $\Sigma$ with centres in $U$.

(c) By~\cite[Lemma~10.2(c)]{PaperH}, the supporting planes of $G$ are exactly the lower domes $\partial D(c,\rho_G(c))$, $c\in\R^2$; and $G\subset\{t\ge m\}$, so the closure of $G$ does not meet $\{t=0\}$. Hence $(G,\R^2,m)$ is a dome chart, and the lower chart is a homeomorphism onto $\Sigma_G$.

(d) Let $\pi$ be a supporting plane at $p\in\partial_+K$. By Lemma~\ref{lem:G}(c), $\pi\in\Sigma^+$, and Lemma~\ref{lem:qfchart} gives the dome chart $(gK,B(0,\eta),t_1)$ with $gp\in T(0)$. By Lemma~\ref{lem:qfchart}(d), its lower chart $c\mapsto\partial D(c,\rho_{gK}(c))=g\,\ch(c)$ is a homeomorphism of $B(0,\eta)$ onto an open neighbourhood of $g\pi$ in $g\Sigma^+$, which is the set $\Sigma^+$ of the quasi-Fuchsian convex set $gK$ for the group $g\Gamma g^{-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~2(a)--(d)]
Let $p$ be a point of the boundary surface in question, and take the dome chart of Lemma~\ref{lem:charts} at $p$. By Lemma~\ref{lem:loc}, the intrinsic metric of $\Sigma$ agrees with $\delta$ at small scales on $U$. In cases~(b)--(d) a group acts on $\Sigma$ freely, properly discontinuously and cocompactly by isometries: the Fuchsian group in case~(b)~\cite[Lemma~9.2]{PaperH}, the lattice in case~(c), and the quasi-Fuchsian group in case~(d) (\S\ref{sec:qfsets}); so the covering of the quotient is an isometry on balls of some radius $\sigma>0$. Fix an isometry from the dual metric onto $(S,d)$. Composing the lower chart, this covering (in case~(a), the identity) and this isometry gives a map $\psi\colon U\to S$ that preserves distances on small balls. Since $S$ is compact and $K_d<1$ is continuous, $-\Lambda_0\le K_d\le1-\lambda_0$ for some $\Lambda_0$ and $\lambda_0>0$. So (H) holds, and Theorem~\ref{thm:Cinfty} shows that a neighbourhood $T(U)$ of $p$ in the boundary surface is a $C^\infty$ strictly convex surface whose third fundamental form is isometric to $d$ through the $C^\infty$ map $\psi$. Being a smooth strictly convex surface is a local property, so the whole boundary surface is smooth and strictly convex. Its dual metric is then its third fundamental form, and the fixed isometry, composed with the Gauss map, is given locally by the maps $\psi$, so it is a $C^\infty$ isometry. Case~(e) is proved in~\S\ref{sec:ccreg}.
\end{proof}
\section{Consequences of regularity}\label{sec:cons}

\begin{proof}[Proof of Corollary~3]
A $C^\infty$ metric with $K_d<1$ is a length metric of curvature at most $1$ in the sense of Alexandrov, so~\cite[Theorem~10.3]{PaperH} gives a cusp $G$, invariant under a lattice $\Lambda$, whose Gauss image is isometric to $(T^2,d)$. By Theorem~2(c), $\partial G$ is a $C^\infty$ strictly convex surface and its Gauss image is its third fundamental form. So $G/\Lambda$, which is homeomorphic to $T^2\times[0,\infty)$ and has finite volume~\cite[Lemma~10.2(b)]{PaperH}, is a hyperbolic cusp with $C^\infty$ strictly convex boundary whose third fundamental form is isometric to $d$.
\end{proof}

\begin{proof}[Proof of Corollary~4]
(a) Let $K_1,K_2$ be compact convex bodies whose dual metrics are isometric to $d$. They have nonempty interior, since the closed geodesics of $d$ are longer than $2\pi$~\cite[\S2.4]{PaperH}. By Theorem~2(a) their boundaries are $C^\infty$ and strictly convex, so the dual spheres $K_i^*$ are $C^\infty$ uniformly elliptic embedded spheres in $\dS^3$ with induced metrics isometric to $d$, by $C^\infty$ isometries. By~\cite[Th\'eor\`eme~7.3]{Schlenker96}, a metric on $S^2$ of curvature less than $1$ with closed geodesics longer than $2\pi$ has exactly two uniformly elliptic isometric immersions into $\dS^3$ with a given $1$-jet at a given point, and they are embeddings that differ by a global isometry. The group $O(3,1)$ acts transitively on $1$-jets of isometric immersions, so $K_2^*=A(K_1^*)$ for some $A\in O(3,1)$. The isometry $A$ preserves the time orientation: otherwise one body would lie in the intersection of the closed half-spaces bounded by the supporting planes of the other on the side away from it, which is empty. So $A\in\Isom(\Hy^3)$, and $A(K_1)=K_2$, since a compact convex body is the intersection of the closed half-spaces $\{\langle\cdot,y\rangle\le0\}$, $y\in K^*$.

(b) Let $(K_i,\Gamma_i,P_i)$, $i=1,2$, be Fuchsian convex realizations of $d$, with isometries $\psi_i$ from the dual metric of $\partial^+K_i/\Gamma_i$ onto $(S,d)$. By Theorem~2(b) the surfaces $\partial^+K_i$ are $C^\infty$ and strictly convex, and the $\psi_i$ are $C^\infty$ isometries from the third fundamental forms. Let $\sigma_i$ be the reflection in $P_i$; it commutes with $\Gamma_i$, which preserves $P_i$ and its sides. Put $Q_i=(K_i\cap\sigma_iK_i)/\Gamma_i$, a compact convex hyperbolic manifold with boundary $\partial^+K_i/\Gamma_i\sqcup\sigma_i\partial^+K_i/\Gamma_i$, which is $C^\infty$ and strictly convex; its extension is the Fuchsian manifold $\Hy^3/\Gamma_i$. Supporting planes at points of $\partial^+K_i$ lie at distance at least $\eps$ from $P_i$~\cite[Lemma~9.2(a)]{PaperH}, so each geodesic orthogonal to $P_i$ leaves $K_i\cap\sigma_iK_i$ exactly once on each side, transversally. Hence $Q_i\cong(P_i/\Gamma_i)\times[-1,1]$ smoothly, with $\sigma_i(x,s)=(x,-s)$. Both boundary components have third fundamental form isometric to $d$, and the inclusion of each component induces an isomorphism of fundamental groups, so closed curves contractible in $Q_i$ are those contractible in the component. Thus $(d,d)$ satisfies the hypotheses of~\cite[Theorem~0.2]{Schlenker06}.

Let $f=\psi_2^{-1}\circ\psi_1$ and let $\Phi\colon Q_1\to Q_2$ be its product extension $(x,s)\mapsto(f(x),s)$. Then $\Phi^*g_2$ and $g_1$ induce the same third fundamental form on $\partial Q_1$. By the uniqueness in~\cite[Theorem~0.2]{Schlenker06}, in which hyperbolic metrics are considered up to isotopy~\cite[Definition~0.5]{Schlenker06}, $g_1=\chi^*\Phi^*g_2$ for a diffeomorphism $\chi$ isotopic to the identity. So $\Phi\circ\chi$ is an isometry from $(Q_1,g_1)$ to $(Q_2,g_2)$ taking $\partial^+K_1/\Gamma_1$ to $\partial^+K_2/\Gamma_2$. Its lift to $K_1\cap\sigma_1K_1$ is the restriction of some $A\in\Isom(\Hy^3)$ with $A\Gamma_1A^{-1}=\Gamma_2$ and $A(\partial^+K_1)=\partial^+K_2$. The plane $A(P_1)$ is $\Gamma_2$-invariant, so its ideal circle contains the limit set of $\Gamma_2$, and $A(P_1)=P_2$. Hence $A(K_1)=K_2$.

(c) Let $Q_i=K_i/\Gamma_i$, $i=1,2$, be as in Theorem~1$'$, with $\Gamma_i=\varrho_i(\pi_1S)$ and isometries $\psi_i^\pm$ in the marking class from the dual metrics of $\partial_\pm Q_i$ onto $(S,d_\pm)$. By Theorem~2(d), $\partial K_i$ is $C^\infty$ and strictly convex, and $\psi_i^\pm$ are $C^\infty$ isometries from the third fundamental forms. So each $(Q_i,g_i)$ is a hyperbolic metric with smooth strictly convex boundary on a manifold homeomorphic to $M_0=S\times[0,1]$ (Lemma~\ref{lem:topology}), whose extension is the quasi-Fuchsian manifold $\Hy^3/\Gamma_i$, and closed curves of $\partial Q_i$ are contractible in $Q_i$ if and only if they are contractible in $\partial Q_i$.

Homeomorphic smooth $3$-manifolds are diffeomorphic, by Moise's triangulation theorem and Hauptvermutung~\cite{Moise77} together with the existence and uniqueness of smoothings of PL manifolds of dimension at most three~\cite{Munkres60,Whitehead61}. By Lemma~\ref{lem:topology}(b), there is therefore a diffeomorphism $D_i\colon M_0\to Q_i$. Composing $D_i$, if necessary, with $(x,t)\mapsto(x,1-t)$, and then with $f_i\times\mathrm{id}$ for a diffeomorphism $f_i$ of $S$ realizing a suitable outer automorphism of $\pi_1S$ (Dehn--Nielsen--Baer), we obtain diffeomorphisms $F_i\colon M_0\to Q_i$ with $F_i(S\times\{1\})=\partial_+Q_i$ that induce $\varrho_i$ on fundamental groups, up to conjugation. Transported to $M_0$ by the $F_i$, the data $(d_+,d_-)$ satisfy the hypotheses of~\cite[Theorem~0.2]{Schlenker06}. The diffeomorphisms $\psi_i^\pm\circ F_i$ of the boundary components of $M_0$ onto $S$, with $\partial_\pm Q_i$ identified with $X_i^\pm$ by the Gauss map, induce the identity on $\pi_1S$ up to conjugation: $F_i$ induces $\varrho_i$, the Gauss map lifts to a $\Gamma_i$-equivariant map $\partial_\pm K_i\to\Sigma_i^\pm$, and $\psi_i^\pm$ lifts to a $\varrho_i$-equivariant map (Definition~\ref{def:qfreal}). So they are homotopic to the projections, hence isotopic to them~\cite{Epstein66}, through diffeomorphisms, since the diffeomorphisms of $S$ homotopic to the identity form a contractible group~\cite{EE69}.

Put $h_i=F_i^*g_i$ and $\theta=(\psi_2\circ F_2)^{-1}\circ(\psi_1\circ F_1)$ on $\partial M_0$, where $\psi_i$ stands for $\psi_i^\pm$ on the respective components. Then $\theta$ is isotopic to the identity and $\theta^*\III(h_2)=\III(h_1)$, so $\III(h_1)$ and $\III(h_2)$ define the same point of the space $\mathcal H^*$ of~\cite[Definition~0.5]{Schlenker06}, in which metrics are taken up to isotopy. By the injectivity in~\cite[Theorem~0.2]{Schlenker06}, $h_1=\chi^*h_2$ for a diffeomorphism $\chi$ of $M_0$ isotopic to the identity. Hence $\Phi=F_2\circ\chi\circ F_1^{-1}$ is an isometry $Q_1\to Q_2$ inducing $\varrho_2\circ\varrho_1^{-1}$ on fundamental groups, and on the boundary it is isotopic to $\psi_2^{-1}\circ\psi_1$. It maps $\partial_\pm Q_1$ to $\partial_\pm Q_2$, since $F_i(S\times\{1\})=\partial_+Q_i$ and $\chi$ preserves the components of $\partial M_0$, and a suitable lift is the restriction of some $A\in\Isom(\Hy^3)$ with $A\varrho_1(\gamma)A^{-1}=\varrho_2(\gamma)$ for all $\gamma\in\pi_1S$, $A(K_1)=K_2$ and $A(\partial_+K_1)=\partial_+K_2$. Moreover $\psi_2^\pm\circ\Phi=\psi_1^\pm$ on $\partial_\pm Q_1$: the map $(\psi_1^\pm)^{-1}\circ\psi_2^\pm\circ\Phi$ is an isometry of $(\partial_\pm Q_1,\III)$ homotopic to the identity. If it were not the identity, its fixed points would be isolated, of index $+1$, so its Lefschetz number would be nonnegative, whereas it equals the Euler characteristic of $S$, which is negative.
\end{proof}
\section{Quasi-Fuchsian manifolds: compactness}\label{sec:qf}

In this section and the next, $S$ is a closed orientable surface of genus $g\ge2$ and $d_+,d_-$ are length metrics on $S$ of curvature at most $1$ without contractible closed geodesics of length at most $2\pi$. Put $L_0=\min(\sysess(d_+),\sysess(d_-))$, which is positive because a compact surface of curvature at most $1$ is locally CAT(1), and $\mu_0=L_0/2$.

\subsection{Approximation and realization}\label{sec:setting}
From now on, statements are for all large $n$, along subsequences where needed. Applying~\cite[Proposition~A.1, Remark~A.2, Lemmas~9.3 and~9.4]{PaperH} to $d_+$ and $d_-$ separately, and rescaling the resulting smooth approximations $d'_{\pm,n}$ as in~\cite[\S9.2]{PaperH} by factors $R_n=(1+1/n)\max(1,2\pi/\sys_c(d'_{\pm,n}))\to1$, we obtain $C^\infty$ metrics $d_{\pm,n}$ on $S$ with the following properties:
\begin{enumerate}[label=(\arabic*)]
\item $K_{d_{\pm,n}}<1$, and contractible closed geodesics are longer than $2\pi$;
\item $d_{\pm,n}\to d_\pm$ uniformly;
\item the area measures converge weakly, and $\limsup_n|A|_{d_{\pm,n}}\le|A|_{d_\pm}$ for every closed $A\subset S$;
\item $\sysess(d_{\pm,n})\ge L_0-o(1)$;
\item the universal coverings $(\tilde S,\tilde d_{\pm,n})\to(S,d_{\pm,n})$ are isometries on balls of radius $\sigma_0:=L_0/5$, and $\tilde d_{\pm,n}\to\tilde d_\pm$ uniformly on compact sets.
\end{enumerate}
Since homeomorphisms between smooth surfaces can be approximated uniformly by diffeomorphisms, after pulling back $d'_{\pm,n}$ by diffeomorphisms uniformly close to the identity, and hence isotopic to it, we may assume that $d'_{\pm,n}$ is smooth for the given smooth structure of $S$; properties (1)--(5) are unaffected, and so are the markings.

The manifold $M=S\times[0,1]$ admits a convex co-compact hyperbolic metric, and a closed curve in $\partial M$ is contractible in $M$ if and only if it is contractible in $\partial M$. By~\cite[Theorem~0.2]{Schlenker06} there is a hyperbolic metric $g_n$ on $M$ with smooth strictly convex boundary whose third fundamental forms on $S\times\{1\}$ and $S\times\{0\}$ are $d_{+,n}$ and $d_{-,n}$. The metric is defined on the fixed manifold $M$, so the realization is marked. We use the following notation.
\begin{itemize}[leftmargin=*]
\item $\varrho_n\colon\pi_1S=\pi_1M\to\PSL$ is the holonomy. It is quasi-Fuchsian, since $(M,g_n)$ extends to a convex co-compact hyperbolic manifold homeomorphic to $S\times\R$, and convex co-compact faithful discrete representations of $\pi_1S$ are quasi-Fuchsian (see~\cite{Marden74,Kapovich01}). We write $\Gamma_n=\varrho_n(\pi_1S)$, $\Lambda_n$ for its limit set, $\Omega^\pm_n$ for the components of its domain of discontinuity, $\CH_n=\CH(\Lambda_n)$ and $\CC_n=\CH_n/\Gamma_n$.
\item $K_n\subset\Hy^3$ is the developed image of the universal cover of $M$, a $\Gamma_n$-invariant closed convex set with $K_n/\Gamma_n\cong M$. It contains $\CH_n$, since a nonempty $\Gamma_n$-invariant closed convex set accumulates on $\Lambda_n$ and contains every geodesic between two of its ideal points, and by~\S\ref{sec:qfsets} it is a quasi-Fuchsian convex set with constants $\eps_n:=\dist(\partial K_n,\CH_n)>0$ and $H_n:=\max_{\partial K_n}\dist(\cdot,\CH_n)$; indeed $K_n\subset N_{H_n}(\CH_n)$, because the convex function $\dist(\cdot,\CH_n)$ attains its maximum on $K_n$ at the boundary. We fix an orientation of $M$ and take the developing maps to preserve orientation, so that $[\varrho_n]$ is a well-defined point of the space $\QF(S)$ of marked quasi-Fuchsian representations up to conjugation. We label $\Omega^\pm_n$ so that $\partial_+K_n$ covers $S\times\{1\}$; with these conventions the labels $\pm$ correspond to the same factor of Bers' parametrization (Proposition~\ref{prop:B}) for every $n$.
\item $\Sigma^\pm_n$, $U^\pm_n$ and $\partial_\pm K_n$ are as in~\S\ref{sec:qfsets}. The Gauss map $\partial_\pm K_n\to\Sigma^\pm_n$ is a $\Gamma_n$-equivariant diffeomorphism, and $X^\pm_n=\Sigma^\pm_n/\Gamma_n$. There are isometries $\psi^\pm_n\colon X^\pm_n\to(S,d_{\pm,n})$ in the marking class, with $\varrho_n$-equivariant lifts $\tilde\Phi^\pm_n\colon\Sigma^\pm_n\to(\tilde S,\tilde d_{\pm,n})$.
\item For a supporting plane $\pi$ put $f(\pi)=\dist(\pi,\CH_n)$, and let $\mathrm{pr}_n\colon\Sigma^\pm_n\to X^\pm_n$ be the coverings. By Lemma~\ref{lem:idealdisc}, $f\ge\eps_n$; and $f=\eps_n$ at the supporting plane at a point of $\partial K_n$ nearest to $\CH_n$, since a ball of radius $\eps_n$ around a point of $\CH_n$ lies in $K_n$ and touches $\partial K_n$ there.
\item $m^\pm_n$ is the hyperbolic metric induced on the boundary components $\partial_\pm\CC_n=\partial_\pm\CH_n/\Gamma_n$ of the convex core, where $\partial_\pm\CH_n$ is the set of points $q$ with $(q,\nu)\in\Nb_\pm$ for some $\nu$; it is marked through the product structure. The conformal boundaries are $Y^\pm_n=\Omega^\pm_n/\Gamma_n$, with their Poincar\'e metrics.
\end{itemize}

\subsection{Elementary geometry}

\begin{lemma}\label{lem:speed}
Let $K$ be a quasi-Fuchsian convex set with constants $\eps\le H$, and write $\pi\in\Sigma^+$ as $y=\sinh f\,q+\cosh f\,\nu$ with $(q,\nu)=(q(\pi),\nu(\pi))$ and $f=f(q,\nu)$, as in Lemma~\ref{lem:G}.
\begin{enumerate}[label=(\alph*)]
\item The map $y\mapsto(q,\nu,f)$ is locally Lipschitz on $\Sigma^+$ for the Euclidean norm of $\R^{3,1}$.
\item If $z$ is a touching point of $\pi$ and $r$ is the distance, inside $\pi$, from the foot point $q^\pi=\cosh f\,q+\sinh f\,\nu$ to $z$, then $\sinh\dist(z,P_0(q,\nu))=\sinh f\cosh r$; hence $\cosh r\le\sinh H/\sinh f$.
\item Along a Lipschitz curve $y(s)$ in $\Sigma^+$ put $V=\sinh f\,\dot q+\cosh f\,\dot\nu$. Then almost everywhere $\langle\dot q,\nu\rangle=0$, $\langle\dot q,\dot\nu\rangle\ge0$,
\[
\langle\dot y,\dot y\rangle=|V|^2-\dot f^2,\qquad |V|^2=\sinh^2f\,|\dot q|^2+\cosh^2f\,|\dot\nu|^2+2\sinh f\cosh f\,\langle\dot q,\dot\nu\rangle,
\]
and $|\dot f|\le\tanh(r)\,|V|$. Consequently
\[
\frac{\sinh^2f}{\sinh H}\,|\dot q|\le\frac{|V|}{\cosh r}\le\langle\dot y,\dot y\rangle^{1/2}\le|V|\le\sinh f\,|\dot q|+\cosh f\,|\dot\nu|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $y\in\Sigma^+$ the function $\ell_y=\langle\cdot,y\rangle$ equals $-\sinh\dist(\cdot,\pi)$ on $\CH$, so it is at most $-\sinh\eps$ there, and $\mathrm{Hess}\,\ell_y=\ell_y\,g\le-\sinh\eps\,g$. Let $q,q'$ be the maximizers of $\ell_y,\ell_{y'}$ on $\CH$. First-order optimality and strong concavity along the segment $[q,q']\subset\CH$ give $\ell_y(q)-\ell_y(q')\ge\frac12\sinh\eps\,d(q,q')^2$, and symmetrically for $y'$. Adding,
\[
\sinh\eps\,d(q,q')^2\le\langle q-q',y-y'\rangle\le C\,d(q,q')\,|y-y'|_E
\]
on bounded sets. So $q$ is locally Lipschitz in $y$, and then so are $f=\mathrm{arsinh}(-\langle q,y\rangle)$ and $\nu=(y-\sinh f\,q)/\cosh f$.

(b) Write $z=\cosh r\,q^\pi+\sinh r\,u$ with $u$ a unit vector orthogonal to $q$, $\nu$ and $y$. Then $\sinh\dist(z,P_0)=\langle z,\nu\rangle=\cosh r\sinh f$. As $P_0$ supports $\CH$ and $z\in K\subset N_H(\CH)$, $\dist(z,P_0)\le\dist(z,\CH)\le H$.

(c) By (a) the functions $q,\nu,f$ are Lipschitz along the curve. The function $s'\mapsto\langle q(s'),\nu(s)\rangle$ is non-positive, as $\CH$ lies on the inner side of $P_0(q(s),\nu(s))$, and vanishes at $s'=s$; so $\langle\dot q,\nu\rangle=0$. Adding $\langle q(s')-q(s),\nu(s)\rangle\le0$ and $\langle q(s)-q(s'),\nu(s')\rangle\le0$, dividing by $(s'-s)^2$ and letting $s'\to s$ gives $\langle\dot q,\dot\nu\rangle\ge0$. Next, $\dot y=\dot f\,q^\pi+V$, with $\langle q^\pi,q^\pi\rangle=-1$, and $\langle q^\pi,V\rangle=0$ because $\langle q,\dot q\rangle=\langle\nu,\dot\nu\rangle=\langle\nu,\dot q\rangle=0$ and $\langle q,\dot\nu\rangle=-\langle\dot q,\nu\rangle=0$. The vectors $\dot q,\dot\nu,V$ lie in the positive definite space $(q^\pi)^\perp$, which gives the formulas for $\langle\dot y,\dot y\rangle$ and $|V|^2$ and the last inequality. If $z$ is a touching point of $y(s)$, then $s'\mapsto\langle z,y(s')\rangle\le0$ is maximal at $s$, so $\langle z,\dot y\rangle=0$, that is, $\dot f\cosh r=\sinh r\,\langle u,V\rangle$, and $|\dot f|\le\tanh(r)|V|$. Hence $\langle\dot y,\dot y\rangle\ge|V|^2/\cosh^2r$, and $|V|\ge\sinh f\,|\dot q|$ together with~(b) gives the first inequality.
\end{proof}

\begin{lemma}\label{lem:E}
Let $C\subset\Hy^3$ be closed and convex. If $\dist(x,C)=\dist(x',C)=H$, with nearest points $p,p'$, then $\sinh(d(x,x')/2)\ge\cosh H\,\sinh(d(p,p')/2)$.
\end{lemma}

\begin{proof}
Write $x=\cosh H\,p+\sinh H\,\nu$ and $x'=\cosh H\,p'+\sinh H\,\nu'$, where $\nu,\nu'$ are outward unit normals of supporting planes of $C$ at $p,p'$. Then $\langle p',\nu\rangle\le0$ and $\langle p,\nu'\rangle\le0$. Moreover $\langle\nu,\nu'\rangle\le1$, as for any two supporting planes (\S\ref{sec:dual}). Expanding $-\langle x,x'\rangle$ gives $\cosh d(x,x')\ge\cosh^2H\cosh d(p,p')-\sinh^2H$, which is the claim.
\end{proof}

\begin{lemma}\label{lem:L}
Let $K$ be a quasi-Fuchsian convex set, normalized by an isometry so that $\pi'\in\Sigma^+$ is $\partial D(c',r')$ with $U_{\pi'}=D(c',r')$. Let $\pi''\in\Sigma^+$ be another plane with $U_{\pi''}=D(c'',r'')$ and $|c'-c''|\le r'/2$. Then $d_{\Sigma^+}(\pi',\pi'')\le2|c'-c''|/r'$.
\end{lemma}

\begin{proof}
Let $\rho(c)=\dist_E((c,0),K)$. Then $\rho(c')=r'$ and $\rho(c'')=r''$, and $\rho\ge r'/2$ on $[c',c'']$, because $\rho$ is $1$-Lipschitz. For $c\in[c',c'']$ the infimum defining $\rho(c)$ is attained: a minimizing sequence could only escape to a point $\xi\in\Lambda$ on the circle $|x-c|=\rho(c)$, but $K\supset N_\eps(\CH)$ contains a Euclidean cone of positive angle around a geodesic ray of $\CH$ ending at $\xi$, and this cone enters the open half-ball $D(c,\rho(c))$. So $\partial D(c,\rho(c))$ is a supporting plane of $K$. Its half-ball meets $D(c',r')$ near $(c,0)$, and both half-balls are connected and miss $K$; since $U_{\pi'}\subset U^+$ by Lemma~\ref{lem:G}(c), $D(c,\rho(c))\subset U^+$, the touching point lies in $\partial_+K$, and $\partial D(c,\rho(c))\in\Sigma^+$ by Lemma~\ref{lem:G}(c). Thus $c\mapsto\partial D(c,\rho(c))$ is a Lipschitz curve in $\Sigma^+$, and by the form $(|dc|^2-d\rho^2)/\rho^2$ of the metric its length is at most $\int|dc|/\rho\le2|c'-c''|/r'$.
\end{proof}

\subsection{Orbit separation}

\begin{lemma}\label{lem:OS}
Let $Q\subset\dS^3$ be compact, and put $\delta_0=\frac12\min(\frac15,\frac{\mu_0}5)$. There is $N=N(Q,\mu_0)$ such that, whenever $\sysess(d_{+,n})>5\delta_0$, the following holds: for every isometry $g$ of $\Hy^3$ and every $\pi\in g\Sigma^+_n$, at most $N$ points of the orbit $(g\Gamma_ng^{-1})\cdot\pi$ lie in $Q$.
\end{lemma}

\begin{proof}
For $y\in Q$ choose an isometry $g_y$ taking $y$ to $\partial D(0,1)$ with $U=D(0,1)$, and let $N_y$ be the $g_y$-preimage of the set of hemispheres $\partial D(c,r)$, oriented by $U=D(c,r)$, with $|c|<\delta_0$ and $|r-1|<\delta_0$. It is open and contains $y$. Choose a finite subcover $N_{y_1},\dots,N_{y_N}$ of $Q$; then $N$ depends only on $Q$ and $\delta_0$. For two planes in one $N_y$, in the $g_y$-normalization, $|c'-c''|<2\delta_0\le(1-\delta_0)/2<r'/2$.

Suppose that two distinct orbit points $\gamma\pi\ne\gamma'\pi$ lie in one $N_{y_i}$. Lemma~\ref{lem:L}, applied to $gK_n$ in the $g_{y_i}$-normalization, gives a curve in $g\Sigma^+_n$ between them of length at most $4\delta_0/(1-\delta_0)\le5\delta_0<\mu_0$. Translating it by $\gamma^{-1}$ and projecting to $X^+_n$ gives a loop whose deck class is $\gamma^{-1}\gamma'\ne1$, because the action is free. Since $\Sigma^+_n$ is simply connected (Lemma~\ref{lem:topology}(b)), the loop is essential, and its length is less than $5\delta_0<\sysess(d_{+,n})$, a contradiction. So each $N_{y_i}$ contains at most one orbit point.
\end{proof}

\subsection{The distance bound}

We first isolate the group-theoretic part of the argument.

\begin{lemma}\label{lem:cyclic}
Let $\Gamma_n$ be quasi-Fuchsian groups, with limit sets $\Lambda_n$ and convex hulls $\CH_n$, and let $o\in\Hy^3$ satisfy $\dist(o,\CH_n)=H_n\to\infty$, with nearest points $p_n\in\CH_n$. Suppose that every $\gamma\in\Gamma_n\setminus\{1\}$ moves $o$ by at least $a_0>0$, and that there are $\beta'_n\in\Gamma_n\setminus\{1\}$ with $d(o,\beta'_no)\le2r_*$ for all $n$. Then:
\begin{enumerate}[label=(\alph*)]
\item for every $D\ge2r_*$ there is $n(D)$ such that, for $n\ge n(D)$, every $\gamma\in\Gamma_n$ with $d(o,\gamma o)\le D$ lies in the maximal cyclic subgroup $Z_n$ of $\Gamma_n$ containing $\beta'_n$;
\item if $o=(0,1)$ in the upper half-space model and $\Lambda_n\subset\{|x|\ge e^{H_n}\}\cup\{\infty\}$, then every Chabauty limit $\Gamma_\infty$ of a subsequence of $(\Gamma_n)$ is a nontrivial discrete group of horizontal translations, isomorphic to $\mathbb Z$ or $\mathbb Z^2$, whose nontrivial elements move $o$ by at least $a_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $d(o,\gamma o)\le D$. Lemma~\ref{lem:E}, applied with $C=\CH_n$ to the points $o$ and $\gamma o$, gives $\sinh(d(p_n,\gamma p_n)/2)\le\sinh(D/2)/\cosh H_n$, and the right-hand side tends to~$0$. So for $n\ge n(D)$ all such $\gamma$ move $p_n$ by less than the Margulis constant $\eps_3$, and the subgroup generated by $\{\gamma:d(p_n,\gamma p_n)<\eps_3\}$ is elementary~\cite[Chapter~D]{BP92}. An elementary, torsion-free, discrete group without parabolic elements is trivial or infinite cyclic and loxodromic. This group contains $\beta'_n\ne1$, because $D\ge2r_*$; so all $\gamma$ with $d(o,\gamma o)\le D$ lie in the maximal cyclic subgroup $Z_n$ containing $\beta'_n$, the stabilizer of its axis.

(b) Let $\Gamma_n\to\Gamma_\infty$ in the Chabauty topology along a subsequence. If $g=\lim\gamma_n\in\Gamma_\infty$ satisfies $d(o,go)<a_0$, then $\gamma_n=1$ for large $n$, so $g=1$; hence $\Gamma_\infty$ is discrete, and every nontrivial element moves $o$ by at least $a_0$. By~(a), every $g\in\Gamma_\infty$ is a limit of elements of $Z_n$, whose fixed points lie in $\Lambda_n\subset\{|x|\ge e^{H_n}\}\cup\{\infty\}$ and therefore tend to $\infty$. If $\gamma_n\in Z_n$ converge to $g$, with matrices $\left(\begin{smallmatrix}u_n&v_n\\s_n&w_n\end{smallmatrix}\right)\to\left(\begin{smallmatrix}u&v\\s&w\end{smallmatrix}\right)$, the fixed points of $\gamma_n$ are the roots of $s_nz^2+(w_n-u_n)z-v_n$. If $s\ne0$ both roots stay bounded, which is excluded; so $s=0$. If $u\ne w$, one root tends to $v/(w-u)$, which is finite; so $u=w$, and $g$ is a translation $z\mapsto z+v$. Thus $\Gamma_\infty$ is a discrete group of horizontal translations, isomorphic to $\mathbb Z$ or $\mathbb Z^2$, and it is nontrivial, since a subsequential limit of $\beta'_n$ moves $o$ by at least $a_0$.
\end{proof}

\begin{proposition}\label{prop:A}
$\sup_nH_n<\infty$.
\end{proposition}

\begin{proof}
Suppose that $H_n\to\infty$ along a subsequence. Choose $x_n\in\partial K_n$ with $\dist(x_n,\CH_n)=H_n$; exchanging the roles of plus and minus if necessary, we may assume $x_n\in\partial_+K_n$. Let $p_n$ be its nearest point in $\CH_n$, $\Pi_n$ the plane through $p_n$ orthogonal to $[x_n,p_n]$, which supports $\CH_n$, and $B_n$ the closed half-space of $\Pi_n$ containing $\CH_n$. Apply isometries so that $x_n=o$ and $p_n=(0,e^{H_n})$; then $\Pi_n$ is the hemisphere of radius $e^{H_n}$ centred at $0$, and $B_n$ is its closed exterior. We record the consequences of this normalization.

(N1) $K_n\subset N_{H_n}(\CH_n)\subset N_{H_n}(B_n)=\{|x|^2+(t+\kappa_n)^2\ge(1+\kappa_n)^2\}$ with $\kappa_n=(e^{2H_n}-1)/2$, the exterior of the equidistant cap through $o$ and the circle $|x|=e^{H_n}$. On compact sets this region converges to $\{t\ge1\}$.

(N2) $N_{H_n}(\CH_n)$ contains the hyperbolic ball $B(p_n,H_n)$, the Euclidean ball with centre $(0,e^{H_n}\cosh H_n)$ and radius $e^{H_n}\sinh H_n$, whose lowest point is $o$; so every compact subset of $\{t>1\}$ lies in it for large $n$.

(N3) The surface $E_n=\partial N_{H_n}(\CH_n)$ is of class $C^{1,1}$. By (N1) and (N2), its points in a fixed compact set converge to $\{t=1\}$, and its tangent planes at points $y_n\to(x,1)$ converge to $\partial D(x,1)$, oriented with $U=D(x,1)$, because a plane through $(x,1)$ missing $\{t>1\}$ is $\partial D(x,1)$.

(N4) The tangent plane $\Pi'_n$ of $E_n$ at $o$ is $\partial D(0,1)$. As $o\in K_n\cap E_n$ and $K_n\subset N_{H_n}(\CH_n)$, it supports $K_n$, and it is the unique supporting plane at $o$ since $\partial K_n$ is smooth. So $\Pi'_n\in\Sigma^+_n$, with $U=D(0,1)$.

(N5) $\Omega^+_n\supset\{|x|<e^{H_n}\}$, hence $\Lambda_n\cup\Omega^-_n\subset\{|x|\ge e^{H_n}\}\cup\{\infty\}$. Indeed, this disc bounds the open half-ball $D(0,e^{H_n})$, which misses $\CH_n$, so the disc misses $\Lambda_n$. The downward ray from $o$ continues the normal ray from $p_n$ beyond its exit point, so it lies in $U^+_n$ (Lemma~\ref{lem:topology}(a)), and it ends at $0$; the accumulation set of $U^+_n$ on the sphere lies in $\Omega^+_n\cup\Lambda_n$, so $0\in\Omega^+_n$.

(N6) For $c$ in a compact set $C$ and large $n$, $\rho_{K_n}(c)=\dist_E((c,0),K_n)\le(|c|^2+1)^{1/2}$, the infimum is attained by (N1), and $\ch_n(c):=\partial D(c,\rho_{K_n}(c))\in\Sigma^+_n$: its open half-ball misses $K_n$, and its ideal disc lies in $\{|x|<e^{H_n}\}\subset\Omega^+_n$.

(N7) $\partial_-K_n$ leaves every compact set: a supporting plane at a point of $\partial_-K_n$ has $\partial_\infty U_\pi\subset\Omega^-_n$, so it lies in the closed exterior of the hemisphere of radius $e^{H_n}$.

(N8) For $c\in C$ the nearest points of $K_n$ to $(c,0)$ lie in a fixed compact set $Q_C$, and by (N1) their heights are at least $1-o(1)\ge\frac12$. Hence $\rho_{K_n}\ge1-o(1)$ on compact sets.

(N9) If $\gamma\in\Gamma_n$ maps $\ch_n(c)$ to $\ch_n(c')$ with $c,c'\in C$, it maps the touching point of $\ch_n(c)$, which is unique by strict convexity, to that of $\ch_n(c')$; both lie in $Q_C$, so $d(o,\gamma o)\le D_C:=2\sup_{Q_C}d(o,\cdot)$.

By Blaschke selection, $K_n\to G_\infty$ on compact sets, where $G_\infty$ is closed and convex, contains $o$, lies in $\{t\ge1\}$ by (N1), and has $\infty$ as its only ideal point. It is upward closed: for $y_n\in K_n$ converging to $y$, the segments $[y_n,p_n]\subset K_n$ converge to the vertical ray above $y$.

The hypotheses (S) of~\S\ref{sec:paperH} hold with $X=S$, $d_n=d_{+,n}$, $\Gamma_n$, $\Sigma_n=\Sigma^+_n$ and $\sigma_0=L_0/5$: the metric conditions are (2), (3) and (5) of~\S\ref{sec:setting}, the height condition is (N8), and the chart condition is (N6).

\begin{claim}\label{claim:A}
For large $n$, every $\gamma\in\Gamma_n\setminus\{1\}$ satisfies $d(o,\gamma o)\ge a_0:=2\,\mathrm{arsinh}(\mu_0/2)$.
\end{claim}

\begin{proof}
Suppose that $\gamma_n\ne1$ satisfy $d(o,\gamma_no)<a_0$. Since $\gamma_no\in E_n$, (N3) gives $\gamma_no\to y=(x,1)$ along a subsequence, with $2\,\mathrm{arsinh}(|x|/2)=d(o,y)\le a_0$, so $|x|\le\mu_0$. The plane $\gamma_n\Pi'_n$ is the tangent plane of $E_n$ at $\gamma_no$, so it converges to $\partial D(x,1)$ with $U=D(x,1)$. A lower dome $\partial D(c,r)$ that supports $K_n$ with $K_n$ outside $D(c,r)$ satisfies $r=\rho_{K_n}(c)$; hence $\gamma_n\Pi'_n=\ch_n(c_n)$ with $c_n\to x$, while $\ch_n(0)=\Pi'_n$. The chart curve over $[0,c_n]$ lies in $\Sigma^+_n$ by (N6), and by (N8) its length is at most $|c_n|/(1-o(1))\to|x|\le\mu_0$. It projects to a loop in $X^+_n$ in the class of $\gamma_n\ne1$, which is essential because $\Sigma^+_n$ is simply connected, and its length is less than $L_0-o(1)\le\sysess(d_{+,n})$ for large $n$. This is a contradiction.
\end{proof}

\emph{Case 1: the injectivity radius of $\Hy^3/\Gamma_n$ at $o$ tends to infinity.} By (N9), an element of $\Gamma_n$ identifying two chart planes over a compact set $C$ moves $o$ by at most $D_C$, so it is trivial for large $n$, and $\mathrm{pr}_n\circ\ch_n$ is injective on $C$. For fixed $R$, the ball $B(o,R)$ embeds in $\Hy^3/\Gamma_n$, and $\partial K_n\cap B(o,R)=\partial_+K_n\cap B(o,R)$ by (N7). By lower semicontinuity of boundary area under local Hausdorff convergence, as in~\cite[\S7.1]{PaperH}, and by Lemma~\ref{lem:gaussIII},
\[
\mathrm{area}(\partial G_\infty\cap B(o,R))\le\liminf_n\mathrm{area}(\partial_+K_n/\Gamma_n)=\lim_n|S|_{d_{+,n}}+4\pi(g-1)<\infty.
\]
So $G_\infty$ has finite boundary area, and by~\cite[Lemma~5.1]{PaperH} it satisfies (G1)--(G3). The Cap Lemma and the One-cap Lemma~\cite[Lemmas~7.8 and~7.9]{PaperH} give a non-constant contractible closed local geodesic of $(S,d_+)$ of length at most $2\pi$, which is excluded.

\emph{Case 2: the injectivity radius at $o$ stays bounded, by $r_*$.} Fix $\beta'_n\ne1$ with $d(o,\beta'_no)\le2r_*$. By Claim~\ref{claim:A} and (N5), Lemma~\ref{lem:cyclic} applies. Pass to a subsequence with $\Gamma_n\to\Gamma_\infty$ in the Chabauty topology~\cite[Chapter~E]{BP92}. By Lemma~\ref{lem:cyclic}(b), $\Gamma_\infty$ is a nontrivial discrete group of horizontal translations, and $G_\infty$ is $\Gamma_\infty$-invariant.

\emph{Step 1: rank two is impossible.} Suppose that $\Gamma_\infty$ is a lattice $\Lambda$ of translations. Let $W$ be an open disc containing a closed fundamental domain $W_0$ of $\Lambda$ and its $1$-neighbourhood $N_1(W_0)$. Choose a finite set $F\subset\Lambda$ with $\partial W\subset\bigcup_{\lambda\in F}(W_0+\lambda)$, and $\gamma_{n,\lambda}\in\Gamma_n$ with $\gamma_{n,\lambda}\to T_\lambda=(z\mapsto z+\lambda)$. By~\cite[Lemma~7.7]{PaperH}, $\rho_{K_n}\to\rho_{G_\infty}$ uniformly on compact sets, and $\rho_{G_\infty}$ is $\Lambda$-periodic; also $\gamma_{n,\lambda}^{-1}\to T_{-\lambda}$ uniformly on compact subsets of $\dS^3$. So the centres $c''_n(c)$ of the planes $\gamma_{n,\lambda}^{-1}\ch_n(c)$ converge to $c-\lambda$, uniformly for $c\in\partial W\cap(W_0+\lambda)$, and for large $n$ they lie in $N_1(W_0)\subset W$. Each plane $\gamma_{n,\lambda}^{-1}\ch_n(c)$ touches $K_n$ with $K_n$ outside its half-ball, so it equals $\ch_n(c''_n(c))$. Hence $\mathrm{pr}_n\ch_n(W)=\mathrm{pr}_n\ch_n(\bar W)$. This set is open, because $\ch_n\colon\bar W\to\Sigma^+_n$ is a continuous injection for large $n$, hence open on $W$ by invariance of domain, and $\mathrm{pr}_n$ is open; and it is compact. Hence it equals $X^+_n$, and $\Gamma_n\cdot\ch_n(W)=\Sigma^+_n$. As $W$ and $\Sigma^+_n$ are connected, $\Gamma_n$ is generated by $\{\gamma:\gamma\ch_n(W)\cap\ch_n(W)\ne\emptyset\}$. By (N9) these elements move $o$ by at most $D_{\bar W}$, so by Lemma~\ref{lem:cyclic}(a), applied with $D=\max(D_{\bar W},2r_*)$, they lie in $Z_n$, and $\pi_1S\cong\Gamma_n$ would be cyclic, which is absurd.

\emph{Step 2: rank one.} Now $\Gamma_\infty=\langle\vartheta\rangle$ with $\vartheta\ne0$. Choose $\beta_n\in\Gamma_n$ with $\beta_n\to\vartheta$; we do not pass to primitive roots, since the displacement of $\beta_n^k$ need not be monotone in $|k|$. We check the hypotheses of the Rank-one Lemma (\S\ref{sec:paperH}). Condition (S) holds; $\beta_n\to\vartheta\ne0$, a translation fixing $\infty$, so $\beta_n\ne1$ for large $n$; and $G_\infty$ is $\vartheta$-invariant, upward closed, contained in $\{t\ge1\}$, with $\infty$ as its only ideal point. For the condition on identifications, let $C$ be compact and $M_C=\max\{|m|:2\,\mathrm{arsinh}(|m||\vartheta|/2)\le D_C\}$. By (N9), an element $\gamma_n$ with $\gamma_n\ch_nc=\ch_nc'$, $c,c'\in C$, moves $o$ by at most $D_C$. If infinitely many such $\gamma_n$ were not of the form $\beta_n^m$ with $|m|\le M_C$, a subsequence would converge to some $\vartheta^m$ with $|m|\le M_C$; then $\gamma_n\beta_n^{-m}\to1$, so $\gamma_n\beta_n^{-m}=1$ for large $n$ by Claim~\ref{claim:A}, a contradiction. Finally $\sup_n|X^+_n|=\sup_n|S|_{d_{+,n}}<\infty$. The Rank-one Lemma gives loops in $X^+_n$ of length less than $\mu_0$ that lift to paths in $\Sigma^+_n$ from some plane $\pi$ to $\beta_n\pi\ne\pi$. They are essential, since a null-homotopic loop lifts to closed loops, which contradicts $\sysess(d_{+,n})\ge L_0-o(1)$.
\end{proof}
\subsection{The systole of the convex core boundary}
From now on $H:=\sup_nH_n<\infty$, by Proposition~\ref{prop:A}. For $R>0$ let $Q_R=\{y\in\dS^3:y^\perp\text{ meets }\bar B(o,R)\}=\{|y_0|\le\sinh R\}$, a compact set.

\begin{lemma}\label{lem:P}
There is $s_0=s_0(H,\mu_0)>0$ such that, for large $n$, every closed geodesic of $(\partial_\pm\CC_n,m^\pm_n)$ has length at least $s_0$. Hence
\[
\diam(\partial_\pm\CC_n,m^\pm_n)\le D_0:=\frac{4\pi(g-1)\,s_0}{2\pi(\cosh(s_0/4)-1)}.
\]
\end{lemma}

\begin{proof}
Let $c$ be a closed $m^+_n$-geodesic of length $\ell\le1$, representing $\gamma\in\Gamma_n$. Let $\tilde c\subset\partial_+\CH_n$ be a $\gamma$-invariant lift, $q\in\tilde c$, and $(q,\nu)\in\Nb_+$. By Lemma~\ref{lem:G}(a), the plane $\pi=P_{f(q,\nu)}(q,\nu)\in\Sigma^+_n$ meets $\bar B(q,H)$. For $|k|\le1/\ell$ we have $d(q,\gamma^kq)\le|k|\ell\le1$, since intrinsic distances dominate extrinsic ones, so $\gamma^k\pi$ meets $\bar B(q,H+1)$. These $2\lfloor1/\ell\rfloor+1$ planes are distinct, because $\Gamma_n$ is torsion-free and acts freely on $\Sigma^+_n$. Let $g$ be an isometry with $gq=o$. Lemma~\ref{lem:OS} for $Q_{H+1}$ gives $2\lfloor1/\ell\rfloor+1\le N_1:=N(Q_{H+1},\mu_0)$, so $\ell\ge s_0:=\min(1,2/(N_1+1))$.

The injectivity radius of $(\partial_+\CC_n,m^+_n)$ is therefore at least $s_0/2$. The discs of radius $s_0/4$ around the points of a maximal $s_0/2$-net are embedded and disjoint, and each has area $2\pi(\cosh(s_0/4)-1)$, while the total area is $4\pi(g-1)$; this bounds the number of net points, and connectedness bounds the diameter by $s_0$ times that number.
\end{proof}

\subsection{No collapse}

\begin{proposition}\label{prop:C}
For large $n$, $\eps_n\ge\eps$, where
\[
\sinh\eps=\frac1{\cosh\bigl(r_\triangle+(N_2+1)(D_0+\frac12)\bigr)},\qquad r_\triangle=\ln\sqrt3,\quad N_2=N(Q_{D_0+1},\mu_0).
\]
\end{proposition}

\begin{proof}
The minimum $\eps_n$ of $f$ is attained at a plane of $\Sigma^+_n\cup\Sigma^-_n$; by symmetry we may assume that $\eps_n=f(\pi_n)$ with $\pi_n\in\Sigma^+_n$. Let $q_n=q(\pi_n)$, $\nu_n=\nu(\pi_n)$, and $P_0=P_0(q_n,\nu_n)$, the supporting plane of $\CH_n$ at $q_n$ orthogonal to the common perpendicular of $q_n$ and $\pi_n$. In the Klein model, a supporting hyperplane of the convex hull of a compact set $A$ meets it in the convex hull of its intersection with $A$; so $P_0\cap\CH_n=\conv(\Lambda_n\cap\partial_\infty P_0)$. By Carath\'eodory's theorem in the Klein disc of $P_0$, $q_n$ lies on a geodesic or in an ideal triangle with vertices in $\Lambda_n$, so there is a geodesic $\ell_n\subset P_0\cap\CH_n$ with endpoints in $\Lambda_n$ and $d(q_n,\ell_n)\le r_\triangle$, the inradius $2\,\mathrm{artanh}(2-\sqrt3)=\ln\sqrt3$ of an ideal triangle. The points of $\ell_n$ have $P_0$, with the orientation given by $\nu_n$, as a supporting plane of $\CH_n$, so $\ell_n\subset\partial_+\CH_n$.

As in Lemma~\ref{lem:speed}(b), a point $x\in P_0$ at distance $R$ from $q_n$ satisfies $\sinh\dist(x,\pi_n)=\sinh\eps_n\cosh R$. Let $R_n=\mathrm{arcosh}(1/\sinh\eps_n)$. Since $\cosh(R-h)\cosh h=\frac12(\cosh R+\cosh(R-2h))\le\cosh R$ for $0\le h\le R$, the points of $\ell_n$ within distance $R_n$ of $q_n$ form a segment $I_n$ of length at least $2(R_n-r_\triangle)$, and each point of $I_n$ lies within distance $\mathrm{arsinh}\,1<1$ of $\pi_n$.

Choose points $t_k\in I_n$ with spacing $2D_0+1$; there are at least $2(R_n-r_\triangle)/(2D_0+1)-1$ of them. By Lemma~\ref{lem:P} there are $\gamma_k\in\Gamma_n$ with $d(\gamma_k\ell_n(t_k),q_n)\le D_0$, since both points lie in $\partial_+\CH_n$. The $\gamma_k$ are distinct, because $\gamma_k=\gamma_j$ would give $|t_k-t_j|\le2D_0$. So the planes $\gamma_k\pi_n$ are distinct points of one orbit, and each meets $\bar B(q_n,D_0+1)$. After an isometry taking $q_n$ to $o$, Lemma~\ref{lem:OS} bounds their number by $N_2$. Hence $R_n\le r_\triangle+(N_2+1)(D_0+\frac12)$, which is the claim.
\end{proof}

\subsection{Compactness in the quasi-Fuchsian space}

\begin{lemma}\label{lem:R}
The nearest-point map $q\colon\Sigma^+_n\to\partial_+\CH_n$ is $\Gamma_n$-equivariant and Lipschitz with constant $K_q:=\sinh H/\sinh^2\eps$, from $d_{\Sigma^+_n}$ to the intrinsic metric of $\partial_+\CH_n$. Hence, for every $\gamma\in\pi_1S$,
\[
\ell_{m^+_n}(\gamma)\le K_q\,L_{d_{+,n}}(\gamma)\le K_q\,(L_{d_+}(\gamma)+o(1)),
\]
where $L_d(\gamma)$ is the infimum of the $d$-lengths of curves in the free homotopy class of $\gamma$.
\end{lemma}

\begin{proof}
On compact subsets of the smooth spacelike surface $\Sigma^+_n$ the Euclidean norm of $\R^{3,1}$ is bounded by a constant times $d_{\Sigma^+_n}$, so curves of finite length can be taken Lipschitz in $\R^{3,1}$. By Lemma~\ref{lem:speed}, Proposition~\ref{prop:A} and Proposition~\ref{prop:C}, the speed of such a curve is at least $(\sinh^2f/\sinh H)|\dot q|\ge|\dot q|/K_q$. Since $q(\pi)\in\partial_+\CH_n$, and the length in $\Hy^3$ of a curve in $\partial_+\CH_n$ is its intrinsic length, $q$ is $K_q$-Lipschitz. The metrics $g_n$ live on the fixed manifold $M$ and the Gauss map $\partial_+K_n\to\Sigma^+_n$ is $\Gamma_n$-equivariant, so the markings of $(S,d_{+,n})$ and of $\partial_+\CC_n$ both come from $\pi_1(S\times\{1\})=\pi_1M$ through $\varrho_n$, and the equivariant map $q$ preserves free homotopy classes. This gives the first inequality. The second follows from the polygon argument of~\cite[Lemma~9.3]{PaperH}: the $d_{+,n}$-geodesic chords of a fine $d_+$-polygon lie in small contractible balls.
\end{proof}

\begin{proposition}\label{prop:B}
There are $A_n\in\PSL$ such that, along a subsequence, $A_n\varrho_nA_n^{-1}\to\varrho_\infty$ in the space $\QF(S)$ of marked quasi-Fuchsian representations.
\end{proposition}

\begin{proof}
By Sullivan's theorem in the form of Epstein and Marden~\cite{Sullivan81,EM87}, for a simply connected hyperbolic domain $\Omega\subsetneq\hat\C$ there is a $K_0$-quasiconformal map from $\Omega$ to the boundary of the convex hull of $\hat\C\setminus\Omega$ with its intrinsic metric, with $K_0$ universal, equivariant under the M\"obius maps preserving $\Omega$ and extending to the identity on $\partial\Omega$. For $\Omega=\Omega^\pm_n$ this boundary is $\partial_\pm\CH_n$, and the map descends to a $K_0$-quasiconformal map $Y^\pm_n\to(\partial_\pm\CC_n,m^\pm_n)$ in the marking class. A $K_0$-quasiconformal map multiplies lengths of closed geodesics by factors in $[K_0^{-1},K_0]$~\cite{Wolpert79}. Hence $K_0^{-1}\ell_{m^\pm_n}(\gamma)\le\ell_{Y^\pm_n}(\gamma)\le K_0\,\ell_{m^\pm_n}(\gamma)$ for all $\gamma$; see also~\cite{EMM04,BC03}.

By Lemma~\ref{lem:R}, $\ell_{Y^\pm_n}(\gamma)\le K_0K_q\,(L_{d_\pm}(\gamma)+o(1))$ for each $\gamma$. Fix a finite set $\alpha_1,\dots,\alpha_k$ of simple closed curves that fills $S$. Then $\sum_i\ell_{Y^+_n}(\alpha_i)$ is bounded, and since the total length of a filling set of curves is a proper function on $\Teich(S)$~\cite{Kerckhoff83}, $Y^+_n$ lies in a compact subset of $\Teich(S)$; likewise $Y^-_n$ lies in a compact subset of $\Teich(\bar S)$. By Bers' simultaneous uniformization~\cite{Bers60}, the map $\QF(S)\to\Teich(S)\times\Teich(\bar S)$, $[\varrho]\mapsto(Y^+,Y^-)$, is a homeomorphism respecting markings. So $[\varrho_n]$ lies in a compact subset of $\QF(S)$.
\end{proof}

We use the following standard consequence of convergence in $\QF(S)$.

\begin{lemma}\label{lem:FQC}
In the situation of Proposition~\ref{prop:B}, $A_n\Lambda_n\to\Lambda_\infty$ in the Hausdorff sense, and every compact subset of $\Omega^\pm_\infty$ lies in $A_n\Omega^\pm_n$ for large $n$.
\end{lemma}

\begin{proof}
Convergence in $\QF(S)$ gives Teichm\"uller maps with dilatation tending to $1$ between the conformal boundaries of $\varrho_\infty$ and of $A_n\varrho_nA_n^{-1}$. Lift them, extend the Beltrami coefficients by $0$ on the quasicircle $\Lambda_\infty$, which has measure zero, and solve the normalized Beltrami equation; the solutions $\phi_n$ converge to the identity uniformly on $\hat\C$~\cite{AB60}. By Bers' uniqueness theorem~\cite{Bers60}, $\phi_n\varrho_\infty(\gamma)\phi_n^{-1}=B_n\varrho_n(\gamma)B_n^{-1}$ for M\"obius maps $B_n$, and properness of the conjugation action on irreducible representations forces $B_nA_n^{-1}\to\mathrm{id}$. Hence $A_n\Lambda_n=(A_nB_n^{-1})\phi_n(\Lambda_\infty)\to\Lambda_\infty$, and the conjugacy, which is built from the plus and minus boundary maps separately, preserves the labels $\pm$.
\end{proof}

From now on we replace $\varrho_n$, $K_n$, $\Sigma^\pm_n$ and $\tilde\Phi^\pm_n$ by $A_n\varrho_nA_n^{-1}$, $A_nK_n$, $A_n\Sigma^\pm_n$ and $\tilde\Phi^\pm_n\circ A_n^{-1}$. Thus $\varrho_n\to\varrho_\infty$ in $\QF(S)$, and we write $\Gamma_\infty=\varrho_\infty(\pi_1S)$, with limit set $\Lambda_\infty$, domains $\Omega^\pm_\infty$ and convex hull $\CH_\infty$.
\section{Identification of the limit and the proof of Theorem~1\texorpdfstring{$'$}{'}}\label{sec:limit}

We keep the notation of Section~\ref{sec:qf}, after the normalization at its end, and write $\eps\le H$ for the constants of Propositions~\ref{prop:A} and~\ref{prop:C}.

\subsection{The limit convex set}
Since $\Lambda_n\to\Lambda_\infty$ in the Hausdorff sense (Lemma~\ref{lem:FQC}), and the convex hull is continuous for the Hausdorff distance in the Klein model, $\CH_n\to\CH_\infty$ on compact sets. By Propositions~\ref{prop:A} and~\ref{prop:C}, $N_\eps(\CH_n)\subset K_n\subset N_H(\CH_n)$. By Blaschke selection, along a subsequence $K_n\to K_\infty$ on compact sets, and $N_\eps(\CH_\infty)\subset K_\infty\subset N_H(\CH_\infty)$. Since $\varrho_n(\gamma)K_n=K_n$ and $\varrho_n(\gamma)\to\varrho_\infty(\gamma)$, $K_\infty$ is $\Gamma_\infty$-invariant. So $K_\infty$ is a quasi-Fuchsian convex set for $\Gamma_\infty$ with constants $\eps\le H$, and the results of~\S\ref{sec:qfsets} apply to it: $Q_\infty=K_\infty/\Gamma_\infty$ is a compact convex submanifold of $\Hy^3/\Gamma_\infty$ containing $N_\eps(\CC_\infty)$ and homeomorphic to $S\times[0,1]$, and it has dual surfaces $\Sigma^\pm_\infty$ and dual metrics $X^\pm_\infty$.

\begin{lemma}\label{lem:limplanes}
If $\pi_n\in\Sigma^+_n$ and $\pi_n\to\pi$ in $\dS^3$, then $\pi\in\Sigma^+_\infty$.
\end{lemma}

\begin{proof}
Any $a\in\pi$ and $b\in\CH_\infty$ are limits of points $a_n\in\pi_n$ and $b_n\in\CH_n$, so $\dist(\pi,\CH_\infty)\ge\limsup_n\dist(\pi_n,\CH_n)\ge\eps$, and the ideal circle of $\pi$ misses $\Lambda_\infty$. The foot points $q^{\pi_n}$ of Lemma~\ref{lem:speed} stay bounded: otherwise a subsequence tends to a point $\xi$ of the ideal circle of $\pi$, and the points $q(\pi_n)\in\CH_n$ within distance $H$ of $q^{\pi_n}$ force $\xi\in\Lambda_\infty$, since $\conv(\Lambda_\infty)$ meets the sphere only in $\Lambda_\infty$. By Lemma~\ref{lem:speed}(b), the touching points of $\pi_n$ lie within distance $r_{\max}$ of $q^{\pi_n}$, where $\cosh r_{\max}=\sinh H/\sinh\eps$; so they stay in a compact set, and $\pi$ touches $K_\infty$, which lies on one side of $\pi$. Finally, the open ideal disc of $U_\pi$ misses $\Lambda_\infty$, because $U_\pi\cap\CH_\infty=\emptyset$, so it lies in $\Omega^+_\infty$ or in $\Omega^-_\infty$. A compact subdisc $E$ of it lies in the ideal discs of $U_{\pi_n}$, hence in $\Omega^+_n$, for large $n$. If $E\subset\Omega^-_\infty$, then $E\subset\Omega^-_n$ for large $n$ by Lemma~\ref{lem:FQC}, a contradiction. So $\pi\in\Sigma^+_\infty$.
\end{proof}

\subsection{The marking base point}

\begin{lemma}\label{lem:base}
Fix $\tilde b\in\tilde S$ and put $\pi^\circ_n=(\tilde\Phi^+_n)^{-1}(\tilde b)\in\Sigma^+_n$. Then the planes $\pi^\circ_n$ lie in a compact subset of $\dS^3$; along a subsequence $\pi^\circ_n\to\pi^\circ_\infty$, and $\pi^\circ_\infty\in\Sigma^+_\infty$.
\end{lemma}

\begin{proof}
Let $\gamma_1,\dots,\gamma_k$ generate $\pi_1S$. Since $\tilde\Phi^+_n$ is a $\varrho_n$-equivariant isometry onto $(\tilde S,\tilde d_{+,n})$, and $\tilde d_{+,n}\to\tilde d_+$ uniformly on compact sets,
\[
d_{\Sigma^+_n}(\pi^\circ_n,\varrho_n(\gamma_i)\pi^\circ_n)=\tilde d_{+,n}(\tilde b,\gamma_i\tilde b)\le C.
\]
By Lemma~\ref{lem:R} and equivariance, $x_n:=q(\pi^\circ_n)$ satisfies $d(x_n,\varrho_n(\gamma_i)x_n)\le K_qC$ for every $i$. If $x_n\to\xi\in\partial\Hy^3$ along a subsequence, then $\varrho_n(\gamma_i)x_n\to\varrho_\infty(\gamma_i)\xi$, and the bounded hyperbolic distance forces $\varrho_\infty(\gamma_i)\xi=\xi$ for all $i$, which is impossible since $\Gamma_\infty$ is non-elementary. So $x_n$ stays bounded, and $\pi^\circ_n$, which meets $\bar B(x_n,H)$, stays in a compact subset of $\dS^3$. The last statement is Lemma~\ref{lem:limplanes}.
\end{proof}

\subsection{Uniform local charts}
Fix $\pi\in\Sigma^+_\infty$, an isometry $g=g_\pi$ with $g\pi=\partial D(0,1)$ and $U_{g\pi}=D(0,1)$, and $\eta=\eta_\pi\in(0,\frac18]$ with $\bar B(0,1+4\eta)\subset g\Omega^+_\infty$, as in Lemma~\ref{lem:qfchart}. Put $t_1=\min(\eta,\eta/(2\sinh H))$, $\hat K_n=gK_n$, $\hat K_\infty=gK_\infty$, $\hat\rho_n=\rho_{\hat K_n}$ and $\hat\rho_\infty=\rho_{\hat K_\infty}$.

\begin{lemma}\label{lem:unifchart}
For large $n$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\bar B(0,1+4\eta)\subset g\Omega^+_n$, and $\hat K_n$ and $\hat K_\infty$ meet $\{|x|\le1+3\eta\}$ only in $\{t\ge t_1\}$.
\item $(\hat K_n,B(0,\eta),t_1)$ and $(\hat K_\infty,B(0,\eta),t_1)$ are dome charts, the nearest points of $\hat K_n$ to $(c,0)$, $c\in\bar B(0,\eta)$, lie in the compact set $\{|x|\le1+3\eta,\ t_1\le t\le2\}$, and $\hat\rho_n\to\hat\rho_\infty$ uniformly on $\bar B(0,\eta)$, with $\hat\rho_\infty(0)=1$.
\item For $c\in\bar B(0,\eta)$, $\ch_n(c):=g^{-1}\partial D(c,\hat\rho_n(c))\in\Sigma^+_n$ and $\ch_\infty(c):=g^{-1}\partial D(c,\hat\rho_\infty(c))\in\Sigma^+_\infty$.
\item On $\bar B(0,\eta)$, $\frac12\le\hat\rho_n,\hat\rho_\infty\le2$, every supergradient satisfies $|\nabla\hat\rho|^2\le1-(t_1/\hat\rho)^2$, and the chart length elements lie between $(t_1/4)|\dot c|$ and $2|\dot c|$.
\item Let $\delta_n$ and $\delta_\infty$ be the chart metrics of $B(0,\eta/2)$. For $c,c'\in B(0,\eta/4)$ with $|c-c'|<t_1\eta/32$,
\[
d_{\Sigma^+_n}(\ch_nc,\ch_nc')=\delta_n(c,c'),\qquad d_{\Sigma^+_\infty}(\ch_\infty c,\ch_\infty c')=\delta_\infty(c,c').
\]
\item The two conclusions of~\cite[Lemma~6.3]{PaperH}, as restated in~\S\ref{sec:paperH}, hold for $\hat K_n\to\hat K_\infty$ on $B(0,\eta/2)$.
\item $\ch_\infty$ is a homeomorphism of $B(0,\eta/4)$ onto an open neighbourhood of $\pi$ in $\Sigma^+_\infty$, and $d_{\Sigma^+_\infty}$ is locally bi-Lipschitz to the chart coordinates.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\hat K_\infty$ all statements are contained in Lemma~\ref{lem:qfchart}. By Lemma~\ref{lem:FQC}, $\bar B(0,1+4\eta)\subset g\Omega^+_n$ for large $n$, so the proof of Lemma~\ref{lem:qfchart}(a) applies to $\hat K_n\subset N_H(\CH(g\Lambda_n))$, which gives (a). Since $\hat K_\infty$ touches $\partial D(0,1)$, there are points of $\hat K_n$ converging to a touching point, so $\limsup_n\hat\rho_n(0)\le1$ and $\hat\rho_n\le1+2\eta$ on $\bar B(0,\eta)$ for large $n$. The nearest points therefore lie in $\{|x|\le1+3\eta\}$, they are not ideal because $g\Lambda_n\subset\{|x|>1+4\eta\}$, and by (a) their heights are at least $t_1$. This gives the dome charts and the compact set in (b). Since these nearest points stay in a fixed compact subset of $\Hy^3$, the local Hausdorff convergence $\hat K_n\to\hat K_\infty$ gives $\hat\rho_n\to\hat\rho_\infty$ uniformly on $\bar B(0,\eta)$; in particular $\hat\rho_n(0)\to1$. With (a) and (b) in hand, the proofs of Lemma~\ref{lem:qfchart}(c)--(f) apply to $\hat K_n$ and give (c)--(e), using $\hat\rho_n(0)\to1$ for the bounds in (d). Part (f) follows from (b) and (d), and (g) from Lemma~\ref{lem:qfchart}(d),(e),(f).
\end{proof}

\subsection{One global limit map}
Write $\tilde\Phi_n=\tilde\Phi^+_n$, a $\varrho_n$-equivariant isometry of $(\Sigma^+_n,d_{\Sigma^+_n})$ onto $(\tilde S,\tilde d_{+,n})$. For $\pi'\in\Sigma^+_\infty$ put
\[
\tilde\iota(\pi')=\lim_n\tilde\Phi_n(\pi'_n)\qquad\text{for any }\pi'_n\in\Sigma^+_n\text{ with }\pi'_n\to\pi'\text{ in }\dS^3.
\]

\begin{lemma}\label{lem:iota}
Along a subsequence, $\tilde\iota$ is well defined on $\Sigma^+_\infty$ and continuous, and:
\begin{enumerate}[label=(\roman*)]
\item $\tilde\iota(\varrho_\infty(\gamma)\pi')=\gamma\cdot\tilde\iota(\pi')$ for $\gamma\in\pi_1S$;
\item $\tilde\iota(\pi^\circ_\infty)=\tilde b$;
\item in every chart of Lemma~\ref{lem:unifchart}, $\tilde\Phi_n\circ\ch_n\to\tilde\iota\circ\ch_\infty$ uniformly on $B(0,\eta/4)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Approximating sequences exist: $\ch_n^{\pi'}(0)\to\pi'$ by Lemma~\ref{lem:unifchart}(b), where the superscript indicates the chart at $\pi'$.

\emph{Independence of the sequence.} Let $\pi'_n,\pi''_n\in\Sigma^+_n$ both converge to $\pi'$. In the $g_{\pi'}$-normalization both are hemispheres $\partial D(c,r)$ with $U=D(c,r)$, $c\to0$ and $r\to1$, since the orientation passes to nearby planes. By Lemma~\ref{lem:L}, $d_{\Sigma^+_n}(\pi'_n,\pi''_n)\to0$, so $\tilde d_{+,n}(\tilde\Phi_n\pi'_n,\tilde\Phi_n\pi''_n)\to0$; once the points are known to stay in a compact set, the uniform convergence $\tilde d_{+,n}\to\tilde d_+$ on compact sets shows that the limits agree.

\emph{Boundedness.} Fix $\pi'\in\Sigma^+_\infty$ and a path $\sigma$ in $\Sigma^+_\infty$ from $\pi^\circ_\infty$ to $\pi'$. Cover $\sigma$ by finitely many chart neighbourhoods $\ch^{\pi^j}_\infty(B(0,\eta_j/4))$, $j=1,\dots,m$, with $\pi^1=\pi^\circ_\infty$ and $\pi^m=\pi'$, consecutive ones overlapping at points $\sigma(s_j)$. At such a point, with chart coordinates $c_j$ in chart $j$ and $c'_j$ in chart $j+1$, the planes $\ch^{\pi^j}_n(c_j)$ and $\ch^{\pi^{j+1}}_n(c'_j)$ both converge to $\sigma(s_j)$, so their $\Sigma^+_n$-distance tends to $0$ by Lemma~\ref{lem:L}. Inside chart $j$, chart curves over segments give $d_{\Sigma^+_n}\le2|c'_{j-1}-c_j|$ by Lemma~\ref{lem:unifchart}(c),(d). Together with $\pi^\circ_n\to\pi^\circ_\infty$ (Lemma~\ref{lem:base}), this gives $d_{\Sigma^+_n}(\pi^\circ_n,\pi'_n)\le C(\pi')$ for large $n$, hence $\tilde d_{+,n}(\tilde\Phi_n\pi'_n,\tilde b)\le C(\pi')$. To compare with $\tilde d_+$, let $r_X$ be a convexity radius of $(S,d_+)$ and $0<s<r_X/2$. For large $n$, a $\tilde d_{+,n}$-path of length at most $s$ projects into a convex, hence contractible, $d_+$-ball, so its endpoints have $\tilde d_+$-distance at most $s+\|d_{+,n}-d_+\|_\infty$. Chaining gives $\tilde d_+\le(1+\|d_{+,n}-d_+\|_\infty/s)\,\tilde d_{+,n}+2s$ on $\tilde S$. Hence the points $\tilde\Phi_n\pi'_n$ lie in the compact ball $\bar B_{\tilde d_+}(\tilde b,2C(\pi')+1)$ for large $n$.

\emph{Existence of the limit.} Take a countable dense set $\{\pi^j\}\subset\Sigma^+_\infty$. Since $(\tilde S,\tilde d_+)$ is proper, a diagonal subsequence makes $\tilde\Phi_n(\ch_n^{\pi^j}(0))$ converge for every $j$. For general $\pi'$ and $\pi'_n\to\pi'$, if $\pi^j$ is close to $\pi'$ it lies in the chart at $\pi'$, with coordinate $c^j$, and Lemma~\ref{lem:L} gives $\limsup_n\tilde d_{+,n}(\tilde\Phi_n\pi'_n,\tilde\Phi_n\ch_n^{\pi^j}(0))\le2|c^j|$. So $(\tilde\Phi_n\pi'_n)_n$ is a Cauchy sequence.

\emph{Properties.} For (i), $\varrho_n(\gamma)\pi'_n\to\varrho_\infty(\gamma)\pi'$ and $\tilde\Phi_n(\varrho_n(\gamma)\pi'_n)=\gamma\,\tilde\Phi_n(\pi'_n)$, and the deck transformation $\gamma$ is a homeomorphism of $\tilde S$ and an isometry of every $\tilde d_{+,n}$. Part (ii) holds by definition, since $\tilde\Phi_n(\pi^\circ_n)=\tilde b$. For (iii), $\ch_n\to\ch_\infty$ uniformly by Lemma~\ref{lem:unifchart}(b), and the maps $\tilde\Phi_n\circ\ch_n$ are uniformly Lipschitz, with constant $2$, by Lemma~\ref{lem:unifchart}(d). Continuity of $\tilde\iota$ follows from (iii) and Lemma~\ref{lem:unifchart}(g).
\end{proof}

\subsection{The limit map is a local isometry}

\begin{lemma}\label{lem:localiso}
Every $\pi\in\Sigma^+_\infty$ has a neighbourhood on which $\tilde\iota$ is distance-preserving, from $d_{\Sigma^+_\infty}$ to $\tilde d_+$.
\end{lemma}

\begin{proof}
Use the chart at $\pi$ and put $D=B(0,t_1\eta/64)$, so that $|c-c'|<t_1\eta/32$ for $c,c'\in D$. On $D$ define $\delta_\iota(c,c')=\tilde d_+(\tilde\iota\ch_\infty c,\tilde\iota\ch_\infty c')$. We verify the hypotheses of the rigidity lemma~\cite[Lemma~6.1, Remark~7.11]{PaperH} for $\delta_\iota\le\delta_\infty$.

By Lemma~\ref{lem:iota}(iii), since $\tilde\Phi_n$ is an isometry and chart curves lie in $\Sigma^+_n$ (Lemma~\ref{lem:unifchart}(c)), and by Lemma~\ref{lem:unifchart}(f),
\[
\delta_\iota(c,c')=\lim_n\tilde d_{+,n}(\tilde\Phi_n\ch_nc,\tilde\Phi_n\ch_nc')=\lim_nd_{\Sigma^+_n}(\ch_nc,\ch_nc')\le\limsup_n\delta_n(c,c')\le\delta_\infty(c,c').
\]

\emph{Condition (1).} We have $\delta_\infty\le2|\cdot|$ by Lemma~\ref{lem:unifchart}(d). By Lemma~\ref{lem:unifchart}(e) and~(d), the distance $d_{\Sigma^+_n}(\ch_nc,\ch_nc')$ equals $\delta_n(c,c')$, which is at least $(t_1/4)|c-c'|$, and in the limit $\delta_\iota(c,c')\ge(t_1/4)|c-c'|$. So $\tilde\iota\circ\ch_\infty$ is injective on $D$, hence a homeomorphism onto an open subset of $\tilde S$ by invariance of domain. The metric $\delta_\iota$ is locally a length metric, because $(S,d_+)$ is locally CAT(1), so $\tilde d_+$ agrees with the intrinsic metric of small open sets below a local convexity radius. The metric $\delta_\infty$ is locally a length metric, since near-minimizers between close points of $D$ stay in $D$.

\emph{Condition (2$'$).} $(D,\delta_\iota)$ is locally isometric to open subsets of $(\tilde S,\tilde d_+)$, hence of the closed surface $(S,d_+)$ of curvature at most $1$.

\emph{Condition (3).} Let $p\colon\tilde S\to S$ be the covering; by property~(5) of~\S\ref{sec:setting}, it is an isometry on $\sigma_0$-balls for $\tilde d_{+,n}$, and, letting $n\to\infty$, on balls of radius less than $\sigma_0$ for $\tilde d_+$. Let $A\subset D$ be compact of small diameter. By Lemma~\ref{lem:unifchart}(f), $|A|_{\delta_\infty}=\lim_n|A|_{\delta_n}$. By Lemma~\ref{lem:unifchart}(e), $\tilde\Phi_n\circ\ch_n$ is distance-preserving on pairs at distance less than $t_1\eta/32$, so it preserves Hausdorff measure; if the diameter of $\tilde\Phi_n\ch_n(A)$ is less than $\sigma_0$, then $p$ is injective and distance-preserving on it, and $|A|_{\delta_n}=|p\tilde\Phi_n\ch_n(A)|_{d_{+,n}}$. By Lemma~\ref{lem:iota}(iii), $p\tilde\Phi_n\ch_n(A)\subset\bar N_{\eta'}(p\tilde\iota\ch_\infty(A))$ for large $n$ and any $\eta'>0$. The closed-set area clause~(3) of~\S\ref{sec:setting} then gives
\[
|A|_{\delta_\infty}\le\limsup_n|\bar N_{\eta'}(p\tilde\iota\ch_\infty A)|_{d_{+,n}}\le|\bar N_{\eta'}(p\tilde\iota\ch_\infty A)|_{d_+}\xrightarrow[\eta'\to0]{}|p\tilde\iota\ch_\infty A|_{d_+}=|A|_{\delta_\iota},
\]
since $p\circ\tilde\iota\circ\ch_\infty$ is injective and preserves $\delta_\iota$-distances on small sets. Additivity extends the inequality to all compact $A\subset D$; the reverse inequality follows from $\delta_\iota\le\delta_\infty$, and inner regularity gives equality on Borel sets.

The rigidity lemma now gives $\delta_\iota=\delta_\infty$ locally on $D$. By Lemma~\ref{lem:unifchart}(e), $\delta_\infty$ is the intrinsic metric of $\Sigma^+_\infty$ at small scales, which proves the lemma.
\end{proof}

\subsection{Marking and degree one}

\begin{lemma}\label{lem:degree}
The map $\tilde\iota$ descends to an isometry $\bar\iota\colon X^+_\infty\to(S,d_+)$ in the marking class of $\varrho_\infty$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:iota}(i), $\tilde\iota$ descends to a map $\bar\iota$, which is a local isometry by Lemma~\ref{lem:localiso}, since $\Gamma_\infty$ acts freely and properly discontinuously on $\Sigma^+_\infty$ and the quotient metric is locally the intrinsic one. As $X^+_\infty$ is compact and connected and $\bar\iota$ is a local homeomorphism to a connected surface, $\bar\iota$ is a finite covering. Since $\Sigma^+_\infty$ is simply connected, $\pi_1(X^+_\infty)=\Gamma_\infty$, and by (i) the induced map on fundamental groups is $\varrho_\infty^{-1}\colon\Gamma_\infty\to\pi_1S$, an isomorphism; so the covering has degree one, and $\bar\iota$ is a homeomorphism. A bijective local isometry between compact length spaces preserves lengths of curves in both directions, so it is an isometry. Its lift $\tilde\iota$ is $\varrho_\infty$-equivariant, so $\bar\iota$ is in the marking class.
\end{proof}

On the minus side, with a base point $\tilde b_-$ and after passing to a further subsequence, which does not change $\varrho_\infty$, $\Gamma_\infty$ and $K_\infty$, we obtain an isometry $X^-_\infty\to(S,d_-)$, again in the marking class of $\varrho_\infty$. Here $X^\pm_\infty$ is identified with $\partial_\pm Q_\infty$ through the $\Gamma_\infty$-equivariant homeomorphisms $\Sigma^\pm_\infty\to\Nb_\pm\to\partial_\pm K_\infty$ of Lemmas~\ref{lem:G}(b) and~\ref{lem:topology}(a). The resulting identifications $\partial_\pm Q_\infty\to X^\pm_\infty\to S$ both induce $\varrho_\infty^{-1}$ on fundamental groups; so the inclusions of the two boundary components, composed with the inverses of these isometries, are homotopic maps $S\to Q_\infty\cong S\times[0,1]$, their projections to $S$ are homotopic homeomorphisms and hence isotopic~\cite{Epstein66}, and a single homeomorphism $S\times[0,1]\to Q_\infty$ realizes both identifications.

\begin{proof}[Proof of Theorem~1$'$]
Let $d_{\pm,n}$, $g_n$ and $\varrho_n$ be as in~\S\ref{sec:setting}. By Propositions~\ref{prop:A}, \ref{prop:C} and~\ref{prop:B}, after conjugation and passing to a subsequence, $\varrho_n\to\varrho_\infty$ in $\QF(S)$ and $K_n\to K_\infty$, where $K_\infty$ is a quasi-Fuchsian convex set for $\Gamma_\infty=\varrho_\infty(\pi_1S)$. So $Q_\infty=K_\infty/\Gamma_\infty$ is a compact convex submanifold of the quasi-Fuchsian manifold $\Hy^3/\Gamma_\infty$ containing the convex core in its interior. By Lemma~\ref{lem:degree} and its version for the minus side, the dual metrics of its two boundary components are isometric to $d_+$ and $d_-$ by isometries in the marking class.
\end{proof}

\section{General convex co-compact manifolds}\label{sec:cc}

In this section we prove Theorem~1, by the argument of Sections~\ref{sec:qf} and~\ref{sec:limit}, and Theorem~2(e). We first describe what changes. The two sides of a quasi-Fuchsian group become the components $\Omega_\alpha$ of the domain of discontinuity, which the group permutes. Nearest points and normal rays are still taken with respect to the convex hull of the limit set of the whole group; they identify the boundary of a convex set with the domain of discontinuity, and each supporting plane faces exactly one component. The dual surface facing $\Omega_\alpha$ is homeomorphic to the planar domain $\Omega_\alpha$, which is not simply connected if the corresponding boundary component of $M$ is compressible. Where Section~\ref{sec:qf} uses simple connectivity, we use the deck-class principle: a loop in a dual metric is essential if its lift to the dual surface joins two distinct points of an orbit (\S\ref{sec:ccsets}). Closed geodesics of the boundary of the convex core that correspond to compressible curves escape the systole bound of Section~\ref{sec:qf}; a separate geometric argument bounds their lengths from below (\S\ref{sec:ccP}), and this gives the bound on the injectivity radius needed in the theorem of Bridgeman and Canary relating the boundary of the convex core to the conformal boundary~\cite{BC12}, which replaces Sullivan's theorem. Bers' simultaneous uniformization is replaced by the parametrization of convex co-compact structures by their conformal boundaries (\S\ref{sec:ccFQC}). Finally, for a compressible boundary component, equivariance does not determine the isotopy class of the boundary identification, so the marking is defined by isotopy, and the marking of the limit is controlled through quasiconformal conjugacies (\S\ref{sec:cclimit}).

Throughout, $M$ is as in Theorem~1, with boundary components $S_1,\dots,S_k$ of genera $g_j\ge2$, $d$ is as there, and $d_j=d|_{S_j}$.

\subsection{Convex sets for Kleinian groups}\label{sec:ccsets}
In this subsection $\Gamma$ is a torsion-free, non-elementary Kleinian group with limit set $\Lambda$, domain of discontinuity $\Omega=\hat\C\setminus\Lambda$ with components $\Omega_\alpha$, stabilizers $\Gamma_\alpha=\Stab_\Gamma(\Omega_\alpha)$, and convex hull $\CH=\CH(\Lambda)$. In this section $\Gamma$ will mostly be convex co-compact; in~\S\ref{sec:ccreg} and Section~\ref{sec:gf} we apply the same results to geometrically finite groups, and the statements below indicate which compactness assumptions they use.

\begin{definition}\label{def:Gconvex}
A \emph{$\Gamma$-convex set} is a $\Gamma$-invariant closed convex set $K\subset\Hy^3$ with $N_\eps(\CH)\subset K\subset N_H(\CH)$ for some $0<\eps\le H<\infty$.
\end{definition}

For quasi-Fuchsian $\Gamma$ these are the quasi-Fuchsian convex sets of Definition~\ref{def:qfset}. If $\Gamma$ is convex co-compact, the two criteria for quasi-Fuchsian convex sets in~\S\ref{sec:qfsets} apply, since all they require of $\Lambda$ is that it be closed with at least two points: a $\Gamma$-invariant closed convex set $K$ is $\Gamma$-convex if and only if $K/\Gamma$ is a compact convex submanifold of $\Hy^3/\Gamma$ containing $\CC=\CH/\Gamma$ in its interior, and a $\Gamma$-invariant closed convex set $K\supset\CH$ with $K/\Gamma$ compact and smooth strictly convex boundary is $\Gamma$-convex.

A \emph{closed convex subset} of $N=\Hy^3/\Gamma$ is a quotient $Q=K/\Gamma$ of a $\Gamma$-invariant closed convex set $K\subset\Hy^3$. Since the preimage of $N_r(\CC)$ is $N_r(\CH)$, such a $Q$ satisfies $N_\eps(\CC)\subset Q\subset N_H(\CC)$ if and only if $K$ is $\Gamma$-convex. This is the sense of Theorem~2(e) and Theorem~6.

Let $\Nb$ be the set of pairs $(q,\nu)$ with $q$ in the frontier $\partial\CH$ of $\CH$ in $\Hy^3$ and $\nu$ the outward unit normal at $q$ of a supporting plane $P_0(q,\nu)$ of $\CH$, topologized as a subset of the unit tangent bundle. Let $U_0(q,\nu)$ be the open half-space bounded by $P_0(q,\nu)$ that contains $\exp_q(t\nu)$ for $t>0$, and $\Delta_0(q,\nu)=\partial_\infty U_0(q,\nu)$ its open ideal disc; it misses $\Lambda$, since a point of $\Lambda$ in $\Delta_0(q,\nu)$ would be the endpoint of geodesic rays of $\CH$ entering $U_0(q,\nu)$. Let $e(q,\nu)\in \Delta_0(q,\nu)\subset\Omega$ be the endpoint of the ray $t\mapsto\exp_q(t\nu)$.

\begin{lemma}\label{lem:normalrays}
\begin{enumerate}[label=(\alph*)]
\item The map $\Phi\colon\Nb\times(0,\infty]\to(\Hy^3\setminus\CH)\cup\Omega$, $\Phi((q,\nu),t)=\exp_q(t\nu)$ for $t<\infty$ and $\Phi((q,\nu),\infty)=e(q,\nu)$, is a homeomorphism, and for $t<\infty$ the point $\Phi((q,\nu),t)$ has nearest point $q$ in $\CH$, at distance $t$.
\item The map $e\colon\Nb\to\Omega$ is a homeomorphism. Its inverse sends $\xi\in\Omega$ to $(r(\xi),\nu_\xi)$, where $r(\xi)$ is the point at which the largest closed horoball centred at $\xi$ with interior disjoint from $\CH$ touches $\CH$, and $\nu_\xi$ points from $r(\xi)$ to $\xi$.
\item $\Phi$ and $e$ are equivariant under all M\"obius transformations preserving $\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
The set $E_1=\{x:d(x,\CH)=1\}$ is the frontier of the closed convex set $N_1(\CH)$, which has nonempty interior, so it is a topological surface; the map $(q,\nu)\mapsto\exp_q(\nu)$ is a continuous bijection $\Nb\to E_1$ with continuous inverse $x\mapsto(q(x),\nu(x))$, where $q$ is the nearest-point projection and $\nu(x)=(x-\cosh(1)\,q(x))/\sinh 1$. Hence $\Nb\times(0,\infty]$ is a $3$-manifold with boundary $\Nb\times\{\infty\}$. In the Klein model a convex combination of points of the sphere lies on the sphere only if it is one of them, so $\CH\cup\Lambda$ is the closure of $\CH$ in the closed ball $\bar B^3$, and $(\Hy^3\setminus\CH)\cup\Omega=\bar B^3\setminus(\CH\cup\Lambda)$ is a $3$-manifold with boundary $\Omega$. The map $\Phi$ is continuous, because $(v,t)\mapsto\exp(tv)\in\bar B^3$ is continuous on $T^1\Hy^3\times[0,\infty]$, and the nearest-point statement holds because $\nu$ is the outward normal of a supporting plane of $\CH$ at $q$, as in the proof of Lemma~\ref{lem:topology}(a).

For finite $t$, injectivity follows from the nearest-point statement, and points with finite and infinite $t$ have images in $\Hy^3$ and in $\Omega$ respectively. Suppose that $e(q,\nu)=e(q',\nu')=\xi$, and let $B,B'$ be the closed horoballs centred at $\xi$ with $q\in\partial B$ and $q'\in\partial B'$. The ray from $q$ to $\xi$ is orthogonal to $P_0(q,\nu)$, so $\partial B$ is tangent to $P_0(q,\nu)$ at $q$ and $B\setminus\{q\}\subset U_0(q,\nu)$; hence the interior of $B$ misses $\CH$, and likewise for $B'$. Concentric horoballs are nested, and $B\subsetneq B'$ would put $q\in\CH$ in the interior of $B'$; so $B=B'$. If $q\ne q'$, the open segment $(q,q')\subset\CH$ would lie in the interior of $B$, by strict convexity of horoballs. Hence $q=q'$, and $\nu=\nu'$ is the direction of $\xi$.

A point $x\in\Hy^3\setminus\CH$ equals $\Phi((q(x),\nu(x)),d(x,\CH))$. Let $\xi\in\Omega$. Small horoballs centred at $\xi$ miss the closed set $\CH\cup\Lambda$; let $B_\xi$ be the largest closed horoball centred at $\xi$ whose interior misses $\CH$. Then $B_\xi\cap\CH$ is compact, because the closure of $B_\xi$ in $\bar B^3$ meets the sphere only in $\xi\notin\Lambda$; it is nonempty by maximality, and a single point $r(\xi)$ by strict convexity. A plane separating the interior of $B_\xi$ from $\CH$ passes through $r(\xi)$, so it is the tangent plane of $\partial B_\xi$ there; it supports $\CH$, and its normal $\nu_\xi$ towards $\xi$ gives $(r(\xi),\nu_\xi)\in\Nb$ with $e(r(\xi),\nu_\xi)=\xi$.

Thus $\Phi$ is a continuous bijection between $3$-manifolds with boundary, mapping boundary onto boundary. The doubles along the boundaries, which have collars~\cite{Brown62}, are $3$-manifolds without boundary, and the doubled map is a continuous bijection, hence open by invariance of domain. So $\Phi$ is a homeomorphism, and (b) is its restriction to $\Nb\times\{\infty\}$. Part (c) holds because M\"obius transformations preserving $\Lambda$ act isometrically on $\Hy^3$ and preserve $\CH$.
\end{proof}

\begin{corollary}\label{cor:cctopology}
Let $K$ be a $\Gamma$-convex set with constants $\eps\le H$.
\begin{enumerate}[label=(\alph*)]
\item For $(q,\nu)\in\Nb$ the normal ray $t\mapsto\exp_q(t\nu)$ meets $K$ in a segment $[0,t^*(q,\nu)]$ with $\eps\le t^*\le H$, the function $t^*$ is continuous, and $z\mapsto(q(z),\nu(z))$ is a homeomorphism of $\partial K$ onto $\Nb$.
\item Put $\Nb_\alpha=e^{-1}(\Omega_\alpha)$, and let $\partial_\alpha K\subset\partial K$ correspond to $\Nb_\alpha$ under~(a). The sets $\partial_\alpha K$ are the components of $\partial K$; $\Delta_0(q,\nu)\subset\Omega_\alpha$ for $(q,\nu)\in\Nb_\alpha$; $\gamma\,\partial_\alpha K=\partial_{\gamma\alpha}K$ for $\gamma\in\Gamma$; and $\Stab_\Gamma(\partial_\alpha K)=\Gamma_\alpha$.
\item There is a $\Gamma$-equivariant, orientation-preserving homeomorphism $F\colon K\to\Hy^3\cup\Omega$ which is the identity on $\CH$ and satisfies $F(z)=e(q(z),\nu(z))$ for $z\in\partial K$. In particular $F(\partial_\alpha K)=\Omega_\alpha$, and $F$ induces a homeomorphism of $K/\Gamma$ onto the Kleinian manifold $(\Hy^3\cup\Omega)/\Gamma$ which induces the identity of $\Gamma$ on fundamental groups.
\item The boundary components of $K/\Gamma$ are the surfaces $\partial_\alpha K/\Gamma_\alpha$, one for each $\Gamma$-orbit of components of $\Omega$, and $\partial_\alpha K/\Gamma_\alpha\cong\Omega_\alpha/\Gamma_\alpha$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The argument of Lemma~\ref{lem:topology}(a) goes through, since it rests on convexity, $N_\eps(\CH)\subset K\subset N_H(\CH)$ and the identification of $\Nb$ with $E_1$.

(b) By Lemma~\ref{lem:normalrays}(b) the sets $\Nb_\alpha$ are open, closed, connected and homeomorphic to the $\Omega_\alpha$, and $\Delta_0(q,\nu)$ is a connected subset of $\Omega$ containing $e(q,\nu)$. The rest follows from (a) and equivariance.

(c) Fix a homeomorphism $\tau\colon(0,1]\to(0,\infty]$ with $\tau(s)=s$ for $s\le\frac12$. Every point of $K\setminus\CH$ is $\exp_q(t\nu)$ with $(q,\nu)\in\Nb$ and $0<t\le t^*(q,\nu)$; put $F(\exp_q(t\nu))=\Phi((q,\nu),\tau(t/t^*(q,\nu)))$, and $F=\mathrm{id}$ on $\CH$. By (a) and Lemma~\ref{lem:normalrays}, $F$ is a bijection and a homeomorphism off $\CH$. If $x_m\to q_0\in\CH$ with $x_m\notin\CH$, then $s_m=d(x_m,\CH)/t^*\le d(x_m,\CH)/\eps\to0$, and $F(x_m)=\exp_{q(x_m)}(s_m\nu(x_m))\to q_0$. Likewise, if $y_m\to q_0$ with $y_m\notin\CH$, then $F^{-1}(y_m)$ lies within $H\,d(y_m,\CH)$ of $q(y_m)\to q_0$. So $F$ is a homeomorphism; it is equivariant since $q$, $\nu$, $t^*$ and $\Phi$ are. In the coordinates $\Nb\times(0,\infty)$ given by $\Phi$, $F$ is $(x,t)\mapsto(x,\tau(t/t^*(x)))$ on $K\setminus(\CH\cup\partial K)$, which preserves the first factor and is increasing in the second; so $F$ preserves orientation there, hence on $K$, since $\mathrm{int}\,K$ is connected.

(d) If $\gamma\,\partial_\alpha K\cap\partial_\alpha K\ne\emptyset$, then $\gamma\in\Gamma_\alpha$ by (b). So $\partial_\alpha K/\Gamma_\alpha\to\partial K/\Gamma$ is injective, with open and closed image, and $\partial_\alpha K/\Gamma_\alpha\cong\Nb_\alpha/\Gamma_\alpha\cong\Omega_\alpha/\Gamma_\alpha$ by (a) and Lemma~\ref{lem:normalrays}(b).
\end{proof}

For a $\Gamma$-convex set $K$ and a component $\Omega_\alpha$ of $\Omega$, let $\Sigma_\alpha=\Sigma_\alpha(K)$ be the set of supporting planes $\pi$ of $K$ with $\partial_\infty U_\pi\subset\Omega_\alpha$.

\begin{lemma}\label{lem:sides}
Let $K$ be a $\Gamma$-convex set.
\begin{enumerate}[label=(\alph*)]
\item For every supporting plane $\pi$ of $K$, the closed ideal disc of $U_\pi$ misses $\Lambda$, and the open disc $\partial_\infty U_\pi$ lies in a unique component $\Omega_\alpha$. In particular, the sets $\Sigma_\alpha$ are pairwise disjoint, and their union is the set of all supporting planes of $K$.
\item \emph{(Overlap principle.)} Let $U,U'$ be open half-spaces whose open ideal discs $D,D'$ miss $\Lambda$. If $U\cap U'\ne\emptyset$, then $D$ and $D'$ lie in the same component of $\Omega$.
\item $\Sigma_\alpha$ is the set of supporting planes of $K$ at points of $\partial_\alpha K$.
\item $\gamma\Sigma_\alpha=\Sigma_{\gamma\alpha}$ for $\gamma\in\Gamma$. If $\pi$ and $\gamma\pi$ lie in $\Sigma_\alpha$, then $\gamma\in\Gamma_\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As in the proof of Lemma~\ref{lem:idealdisc}, $\dist(\pi,\CH)\ge\eps$, so the ideal circle of $\pi$ misses $\Lambda$; the open disc misses $\Lambda$ because $U_\pi$ misses $\CH$; and the closed disc is connected.

(b) It suffices to show $D\cap D'\ne\emptyset$, since then $D\cup D'$ is a connected subset of $\Omega$. Suppose $D\cap D'=\emptyset$ and normalize $D=\{|z|<1\}$, so that $U=\{|x|^2+t^2<1\}$. Then $D'$ lies in $\{|z|\ge1\}\cup\{\infty\}$, and one of three cases occurs. If $D'=\{|z-c|<r\}$ with $|c|\ge1+r$, a point $(x,t)\in U\cap U'$ would satisfy $|x|<1$ and $|x-c|<r$, so $|c|<1+r$. If $D'=\{|z-c|>r\}\cup\{\infty\}$ with $r\ge|c|+1$, then $U'=\{|x-c|^2+t^2>r^2\}$, while on $U$ we have $|x-c|^2+t^2<(|x|+|c|)^2+1-|x|^2\le(|c|+1)^2\le r^2$. If $D'$ is an open half-plane at distance at least $1$ from $0$, then $U'$ is a vertical half-space $\{\mathrm{Re}(e^{i\theta}x)>s\}$ with $s\ge1$, while $U\subset\{|x|<1\}$. In each case $U\cap U'=\emptyset$, a contradiction.

(c) Let $\pi$ support $K$ at $z\in\partial_\beta K$, and $(q,\nu)=(q(z),\nu(z))\in\Nb_\beta$. Then $z=\exp_q(t\nu)$ with $t\ge\eps$, so $z$ lies in the open set $U_0(q,\nu)$; points of $U_\pi$ accumulate at $z$, so $U_\pi\cap U_0(q,\nu)\ne\emptyset$. By (b), $\partial_\infty U_\pi$ lies in the component containing $\Delta_0(q,\nu)$, which is $\Omega_\beta$ by Corollary~\ref{cor:cctopology}(b); so $\pi\in\Sigma_\beta$. Conversely, a plane of $\Sigma_\alpha$ touches $K$ at a point of some $\partial_\beta K$, hence lies in $\Sigma_\beta$, and $\beta=\alpha$ by (a).

(d) The first statement holds because $\Gamma$ preserves $K$. If $\pi,\gamma\pi\in\Sigma_\alpha$, then $\gamma\pi\in\Sigma_{\gamma\alpha}\cap\Sigma_\alpha$, so $\gamma\alpha=\alpha$ by (a).
\end{proof}

\begin{lemma}\label{lem:ccG}
Let $K$ be a $\Gamma$-convex set and $\Omega_\alpha$ a component of $\Omega$. Then Lemmas~\ref{lem:G}(a),(b), \ref{lem:idealdisc} and~\ref{lem:qfchart} hold for $K$, with $\Omega^+$, $\Nb_+$ and $\Sigma^+$ replaced by $\Omega_\alpha$, $\Nb_\alpha$ and $\Sigma_\alpha$; in particular $(q,\nu)\mapsto P_{f(q,\nu)}(q,\nu)$ is a $\Gamma_\alpha$-equivariant homeomorphism $\Nb_\alpha\to\Sigma_\alpha$ with inverse $\pi\mapsto(q(\pi),\nu(\pi))$, and $f(q(\pi),\nu(\pi))=\dist(\pi,\CH)\ge\eps$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:G}(a) uses $K\subset N_H(\CH)\subset E_H$, $N_\eps(\CH)\subset K$, and the fact that the closure of $K$ in $\bar B^3$ meets the sphere only in $\Lambda$, which holds since $K\subset N_H(\CH)$; its last step becomes: $U_{P_{s^*}}\subset U_0(q,\nu)$, whose ideal disc lies in $\Omega_\alpha$ by Corollary~\ref{cor:cctopology}(b). In the proof of Lemma~\ref{lem:G}(b), $\Delta_0(q,\nu)$ is a disc in $\Omega$ containing $\partial_\infty U_\pi\subset\Omega_\alpha$, so $(q,\nu)\in\Nb_\alpha$; equivariance under $\Gamma_\alpha$ follows from Lemma~\ref{lem:sides}(d). Lemma~\ref{lem:idealdisc} is Lemma~\ref{lem:sides}(a). In Lemma~\ref{lem:qfchart}, part (a) follows from $g\Lambda\cap\bar B(0,1+4\eta)=\emptyset$ and $\hat K\subset N_H(\CH(g\Lambda))$; part (c) uses that the ideal disc of $D(c,\hat\rho(c))$ lies in $B(0,1+2\eta)\subset g\Omega_\alpha$, which puts the plane in $\Sigma_\alpha$ by definition; and parts (b), (d)--(f) are local.
\end{proof}

\begin{lemma}\label{lem:ccdual}
Let $K$ be a $\Gamma$-convex set and $\Omega_\alpha$ a component of $\Omega$ with $\Omega_\alpha/\Gamma_\alpha$ compact.
\begin{enumerate}[label=(\alph*)]
\item The map $E_\alpha\colon\Sigma_\alpha\to\Omega_\alpha$, $\pi\mapsto e(q(\pi),\nu(\pi))$, is a $\Gamma_\alpha$-equivariant homeomorphism. The intrinsic metric $d_{\Sigma_\alpha}$ is finite, locally bi-Lipschitz to chart coordinates, and induces the topology of $\Sigma_\alpha$.
\item $\Gamma_\alpha$ acts on $(\Sigma_\alpha,d_{\Sigma_\alpha})$ by isometries, freely, properly discontinuously and cocompactly. The quotient $X_\alpha=\Sigma_\alpha/\Gamma_\alpha$, with the quotient metric, is a closed surface homeomorphic to $\Omega_\alpha/\Gamma_\alpha$ and to $\partial_\alpha K/\Gamma_\alpha$; the covering $\Sigma_\alpha\to X_\alpha$ is an isometry on balls of some radius $\sigma_\alpha>0$; and there is an exact sequence $1\to\pi_1(\Sigma_\alpha)\to\pi_1(X_\alpha)\to\Gamma_\alpha\to1$.
\item If $\Omega_\alpha/\Gamma_\alpha$ has genus at least two, then $\Gamma_\alpha$ is non-elementary.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first statement follows from Lemma~\ref{lem:ccG} and Lemma~\ref{lem:normalrays}(b); the second follows, as for $\Sigma^+$ in~\S\ref{sec:qfsets}, from the local charts and the connectedness of $\Sigma_\alpha$.

(b) By Lemma~\ref{lem:sides}(d), $\Gamma_\alpha$ preserves $\Sigma_\alpha$, and it acts by isometries. By (a) the action is conjugate to that on $\Omega_\alpha$, which is properly discontinuous, free since $\Gamma$ is torsion-free, and cocompact by assumption. The statement on the covering follows, as for $\Sigma^+$ in~\S\ref{sec:qfsets}, from the positivity of the minimal displacement, and the exact sequence is covering space theory, $\Sigma_\alpha\to X_\alpha$ being a regular covering with deck group $\Gamma_\alpha$.

(c) A torsion-free elementary Kleinian group is trivial, infinite cyclic generated by a loxodromic or a parabolic element, or a parabolic group isomorphic to $\mathbb Z^2$. If $\Gamma_\alpha$ is trivial, $\Omega_\alpha$ is compact and open in $\hat\C$, hence equal to $\hat\C$, which is impossible. If $\Gamma_\alpha=\langle\gamma\rangle$ is loxodromic, $\Omega_\alpha/\Gamma_\alpha$ is a compact open subset of the torus $(\hat\C\setminus\mathrm{Fix}\,\gamma)/\langle\gamma\rangle$, hence equal to it. If $\Gamma_\alpha$ is parabolic with fixed point $\infty$, $\Omega_\alpha/\Gamma_\alpha$ is a compact open subset of $\C/\Gamma_\alpha$, which is an open annulus or a torus. Each case contradicts the assumption on the genus.
\end{proof}

For a $\Gamma$-convex set $K$ and a component $\Omega_\alpha$ with $\Omega_\alpha/\Gamma_\alpha$ compact, $X_\alpha$ is the \emph{dual metric} of the boundary component $\partial_\alpha K/\Gamma_\alpha$ of $K/\Gamma$; this is the metric meant in Theorem~2(e) and in Definition~\ref{def:ccmarking}. Let $c$ be a loop in $X_\alpha$ with a lift to $\Sigma_\alpha$ from $\pi$ to $g\pi$, $g\in\Gamma_\alpha$; we call $g$ the \emph{deck class} of the lift. If $g\ne1$, then $c$ is not null-homotopic in $X_\alpha$, since a null-homotopic loop lifts to closed loops in every covering.

For a component $\Omega_\alpha$ let $\Dome(\Omega_\alpha)=\partial\CH(\hat\C\setminus\Omega_\alpha)$ be its dome. If $\hat\C\setminus\Omega_\alpha$ lies in a round circle, $\CH(\hat\C\setminus\Omega_\alpha)$ lies in a plane, and we let $\mathcal D_\alpha$ be the double of this planar convex set along its relative boundary, with its intrinsic metric, and $\varpi_\alpha\colon\mathcal D_\alpha\to\Hy^3$ the folding map. Otherwise $\mathcal D_\alpha$ is $\Dome(\Omega_\alpha)$ with its intrinsic metric, the infimum of the lengths of curves in it, and $\varpi_\alpha$ is the inclusion. This is the convention of~\cite[\S3.2]{BC12}.

\begin{lemma}\label{lem:domes}
Let $\Omega_\alpha$ be a component of $\Omega$ with $\Omega_\alpha/\Gamma_\alpha$ compact, and put $\partial_\alpha\CH=\{q:(q,\nu)\in\Nb_\alpha\text{ for some }\nu\}$.
\begin{enumerate}[label=(\alph*)]
\item $\partial_\alpha\CH=\Dome(\Omega_\alpha)$. This set is closed and $\Gamma_\alpha$-invariant, with compact quotient.
\item $\mathcal D_\alpha$ is a complete hyperbolic surface: there is a geodesic lamination on $\Hy^2$ whose pleating map $\Hy^2\to\mathcal D_\alpha$ is a locally isometric covering. The map $\varpi_\alpha$ is $1$-Lipschitz and preserves lengths of curves. Each leaf of the bending lamination (a \emph{bending line}) is a complete simple geodesic of $\mathcal D_\alpha$, mapped by $\varpi_\alpha$ onto a complete geodesic of $\Hy^3$ contained in $\partial\CH$ with endpoints in $\Lambda$; in the double case the bending lines are the boundary geodesics of the planar convex set.
\item The map $\Nb_\alpha\to\mathcal D_\alpha$, $(q,\nu)\mapsto q$ (in the double case, $q$ on the side determined by $\nu$), is continuous, surjective and $\Gamma_\alpha$-equivariant, and its composition with $e^{-1}|_{\Omega_\alpha}$ is the nearest-point retraction $r\colon\Omega_\alpha\to\mathcal D_\alpha$, which is a homotopy equivalence. The quotient $\partial_\alpha\CC=\mathcal D_\alpha/\Gamma_\alpha$ is a closed hyperbolic surface, and the map $\partial_\alpha K/\Gamma_\alpha\to\partial_\alpha\CC$ induced by $z\mapsto q(z)$ is a homotopy equivalence for every $\Gamma$-convex set $K$. If $\Omega_\alpha$ is simply connected, $\mathcal D_\alpha$ is isometric to $\Hy^2$.
\item If $\Lambda$ does not lie in a round circle, the domes of distinct components of $\Omega$ are disjoint, only finitely many of them meet a given compact subset of $\Hy^3$, and they are the components of $\partial\CH$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(q,\nu)\in\Nb_\alpha$. Then $\Delta_0(q,\nu)\subset\Omega_\alpha$, so $\CH(\hat\C\setminus\Omega_\alpha)$ lies in the closed half-space $\Hy^3\setminus U_0(q,\nu)$; it contains $q\in\CH(\Lambda)$, which lies on $P_0(q,\nu)$, so $q\in\Dome(\Omega_\alpha)$. Conversely, let $q\in\Dome(\Omega_\alpha)$, let $P$ be a supporting plane of $\CH(\hat\C\setminus\Omega_\alpha)$ at $q$, and $U$ its open half-space missing the hull. The open ideal disc $D$ of $U$ misses $\hat\C\setminus\Omega_\alpha$, so $D\subset\Omega_\alpha$. In the Klein model, the face $P\cap\CH(\hat\C\setminus\Omega_\alpha)$ is the convex hull of $(\hat\C\setminus\Omega_\alpha)\cap\partial_\infty P$, and this set lies in $\bar D\setminus\Omega_\alpha\subset\partial\Omega_\alpha\subset\Lambda$. So $q\in\CH(\Lambda)$, $P$ supports $\CH(\Lambda)$ at $q$, and its normal $\nu$ satisfies $(q,\nu)\in\Nb$ with $\Delta_0(q,\nu)=D\subset\Omega_\alpha$. The set is closed, being a frontier, and $\Gamma_\alpha$-invariant; the projection $\Nb_\alpha\to\partial_\alpha\CH$ is continuous, surjective and equivariant, and $\Nb_\alpha/\Gamma_\alpha\cong\Omega_\alpha/\Gamma_\alpha$ is compact.

(b) This is~\cite[\S3.2 and Lemma~3.2]{BC12}, which rests on Thurston's description of domes and on~\cite[\S\S1.11--1.12]{EM87}. The endpoints of the image of a bending line lie in $\Lambda$, because the image lies in $\CH$, whose closure in $\bar B^3$ is $\CH\cup\Lambda$.

(c) The first assertion follows from (a), and $r\circ e=q$ by Lemma~\ref{lem:normalrays}(b), $r$ being defined by the same horoballs; $r$ is a homotopy equivalence by~\cite[\S3.2]{BC12}. The group $\Gamma_\alpha$ acts freely on $\mathcal D_\alpha$, since $\varpi_\alpha$ is equivariant and $\Gamma$ acts freely on $\Hy^3$, and properly discontinuously, since $\varpi_\alpha$ is proper; with (a) and (b), $\partial_\alpha\CC$ is a closed hyperbolic surface. By Corollary~\ref{cor:cctopology}(a),(d), the map $\partial_\alpha K/\Gamma_\alpha\to\partial_\alpha\CC$ is the composition of the homeomorphism $\partial_\alpha K/\Gamma_\alpha\cong\Omega_\alpha/\Gamma_\alpha$ with the map induced by $r$. The latter induces isomorphisms on the fundamental groups of the coverings $\Omega_\alpha$ and $\mathcal D_\alpha$ and on their deck groups, both equal to $\Gamma_\alpha$, hence on fundamental groups by the five lemma; both surfaces are aspherical, so it is a homotopy equivalence. If $\Omega_\alpha$ is simply connected, so is the complete hyperbolic surface $\mathcal D_\alpha$.

(d) Let $x$ lie in the domes of $\Omega_\alpha$ and $\Omega_\beta$, $\alpha\ne\beta$. By (a) there are supporting planes $P,P'$ of $\CH$ at $x$ whose open half-spaces $U,U'$ have ideal discs in $\Omega_\alpha$ and $\Omega_\beta$; by Lemma~\ref{lem:sides}(b), $U\cap U'=\emptyset$. Two disjoint open half-spaces whose boundary planes pass through a common point are complementary, so $P=P'$, $\CH\subset\Hy^3\setminus(U\cup U')=P$, and $\Lambda$ lies in the circle $\partial_\infty P$, a contradiction. A plane meeting a compact set $B\subset\Hy^3$ bounds, on either side, an ideal disc of spherical radius at least $c(B)>0$; so a dome meeting $B$ forces its component to contain such a disc, and disjoint components contain only finitely many of them. Finally, if $q\in\partial\CH$ and $U$ is the open half-space of a supporting plane of $\CH$ at $q$, the ideal disc of $U$ lies in some $\Omega_\alpha$, and $q\in\Dome(\Omega_\alpha)$ by the inclusion $\partial_\alpha\CH\subset\Dome(\Omega_\alpha)$ of (a). So the domes cover $\partial\CH$; by local finiteness each is open and closed in $\partial\CH$, and each is connected, being the image of the connected set $\Nb_\alpha\cong\Omega_\alpha$ under $(q,\nu)\mapsto q$ (part~(a)).
\end{proof}

We now fix the marking data. Fix $b\in M$, a lift $\tilde b$ to the universal cover $\tilde M$, and for each $j$ a point $b_j\in S_j$ and a path from $b$ to $b_j$; lifting it from $\tilde b$ gives $\tilde b_j$. Let $\tilde S_j\subset\tilde M$ be the component of the preimage of $S_j$ containing $\tilde b_j$, $\Pi_j\subset\pi_1(M,b)$ its stabilizer, which is the image of $\pi_1(S_j,b_j)$, and $\mathcal N_j=\ker(\pi_1S_j\to\pi_1M)$. Then $\tilde S_j\to S_j$ is the covering associated with $\mathcal N_j$, with deck group $\Pi_j$; it is the universal covering if and only if $S_j$ is incompressible. A closed curve in $S_j$ is contractible in $M$ if and only if it lifts to a closed curve in $\tilde S_j$, and it is \emph{compressible}, that is, essential in $S_j$ and contractible in $M$, if and only if moreover its lift is not null-homotopic in $\tilde S_j$.

Let $\varrho\colon\pi_1M\to\PSL$ be discrete, faithful and convex co-compact, with image $\Gamma$, let $K$ be a $\Gamma$-convex set, and let $h\colon M\to K/\Gamma$ be a homeomorphism with a $\varrho$-equivariant lift $\tilde h\colon\tilde M\to K$. Then $\tilde h(\tilde S_j)$ is a component $\partial_{\alpha_j}K$ of $\partial K$, and $\Gamma_{\alpha_j}=\varrho(\Pi_j)$ by equivariance and Corollary~\ref{cor:cctopology}(b). For every $\alpha$, the map $z\mapsto\tilde G_\alpha(z)=P_{f(q(z),\nu(z))}(q(z),\nu(z))$ is a $\Gamma_\alpha$-equivariant homeomorphism $\partial_\alpha K\to\Sigma_\alpha$ (Corollary~\ref{cor:cctopology}(a), Lemma~\ref{lem:ccG}); let $G_j\colon\partial_{\alpha_j}K/\Gamma_{\alpha_j}\to X_{\alpha_j}$ be the homeomorphism induced by $\tilde G_{\alpha_j}$.

\begin{definition}\label{def:ccmarking}
In this situation, an isometry $\psi$ from the dual metric $X_{\alpha_j}$ of $h(S_j)$ onto $(S_j,d_j)$ is \emph{in the marking class} of $h$ if $\psi\circ G_j\circ h|_{S_j}$ is isotopic to the identity of $S_j$. More generally, a homeomorphism $\phi\colon h(S_j)\to S_j$ is \emph{in the marking class} of $h$ if $\phi\circ h|_{S_j}$ is isotopic to the identity of $S_j$; thus $\psi$ is in the marking class of $h$ if and only if $\psi\circ G_j$ is.
\end{definition}

If $S_j$ is incompressible, $\psi$ is in the marking class if and only if it lifts to an isometry $(\Sigma_{\alpha_j},d_{\Sigma_{\alpha_j}})\to(\tilde S_j,\tilde d_j)$ that is $\varrho|_{\Pi_j}$-equivariant: the lift of $\psi\circ G_j\circ h|_{S_j}$ to the universal cover then commutes with the deck group, so this map is homotopic to the identity by the geodesic homotopy of a hyperbolic metric on $S_j$, hence isotopic to it~\cite{Epstein66}; conversely, lifting an isotopy from the identity to $\psi\circ G_j\circ h|_{S_j}$, starting at the identity of $\tilde S_j$, gives a lift of this map that commutes with the deck group, and composing it with the inverses of the lifts of $h$ and $G_j$ gives such a lift of $\psi$. For $M=S\times[0,1]$ this is Definition~\ref{def:qfreal}. If $S_j$ is compressible, equivariance is weaker than isotopy: a Dehn twist about a meridian lifts to $\tilde S_j$ as the product of the twists about all lifts of the meridian, which commutes with $\Pi_j$, but it is not isotopic to the identity.

The identifications $\tilde G_\alpha$ are compared with other choices of supporting planes, such as the Gauss map when $\partial K$ is $C^1$, by the following lemma.

\begin{lemma}\label{lem:segment}
Let $K$ be a $\Gamma$-convex set, $\Omega_\alpha$ a component of $\Omega$, and $z\mapsto\pi_z$ a continuous $\Gamma_\alpha$-equivariant map from $\partial_\alpha K$ to the set of supporting planes of $K$ such that $\pi_z$ supports $K$ at $z$. For $u\in[0,1]$ let $x_u(z)$ be the point at the fraction $u$ of the segment of $\pi_z$ from $\exp_{q(\pi_z)}(f(\pi_z)\,\nu(\pi_z))$ to $z$, where $(q(\pi),\nu(\pi))$ and $f(\pi)=f(q(\pi),\nu(\pi))$ are as in Lemma~\ref{lem:ccG}.
\begin{enumerate}[label=(\alph*)]
\item The map $(u,z)\mapsto(q(x_u(z)),\nu(x_u(z)))$ is a $\Gamma_\alpha$-equivariant homotopy in $\Nb_\alpha$ from $z\mapsto(q(\pi_z),\nu(\pi_z))$ to $z\mapsto(q(z),\nu(z))$.
\item Through $\Gamma_\alpha$-equivariant maps, $z\mapsto\pi_z$ is homotopic to $\tilde G_\alpha$ in $\Sigma_\alpha$, $z\mapsto e(q(\pi_z),\nu(\pi_z))$ is homotopic to $F|_{\partial_\alpha K}$ in $\Omega_\alpha$, and, if $\Omega_\alpha/\Gamma_\alpha$ is compact, $z\mapsto q(\pi_z)$ is homotopic to $z\mapsto q(z)$ in $\mathcal D_\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sides}(c), $\pi_z\in\Sigma_\alpha$, and $\dist(\pi_z,\CH)\ge\eps$ by Lemma~\ref{lem:ccG}; so the segment, which lies in $\pi_z$, misses $\CH$, and $(q(x_u(z)),\nu(x_u(z)))\in\Nb$ is defined, continuous in $(u,z)$ and equivariant. At $u=0$ it equals $(q(\pi_z),\nu(\pi_z))$, because the initial point of the segment lies on the normal ray of this pair (Lemma~\ref{lem:normalrays}(a)); at $u=1$ it equals $(q(z),\nu(z))$, which lies in $\Nb_\alpha$ by Corollary~\ref{cor:cctopology}(a),(b). Since $\Nb_\alpha$ is open and closed in $\Nb$, the homotopy stays in $\Nb_\alpha$. Part~(b) follows from~(a) by composing with the homeomorphism $\Nb_\alpha\to\Sigma_\alpha$ of Lemma~\ref{lem:ccG}, which maps $(q(\pi_z),\nu(\pi_z))$ to $\pi_z$ and $(q(z),\nu(z))$ to $\tilde G_\alpha(z)$, with $e$, using $F(z)=e(q(z),\nu(z))$ (Corollary~\ref{cor:cctopology}(c)), and with the map $\Nb_\alpha\to\mathcal D_\alpha$ of Lemma~\ref{lem:domes}(c).
\end{proof}

\subsection{Approximation and realization}\label{sec:ccsetting}
Put $L_0=\min_j\sysess(d_j)$, which is positive because each $(S_j,d_j)$ is compact and locally CAT(1), $\mu_0=L_0/2$ and $\sigma_0=L_0/5$. Let $L_c(d)$ be the infimum of the $d$-lengths of compressible closed curves on $\partial M$, with $L_c(d)=\infty$ if $\partial M$ is incompressible.

\begin{lemma}\label{lem:Lc}
If $\partial M$ is compressible, then $L_c(d)$ is the length of a compressible closed geodesic of $d$, and $L_c(d)>2\pi$.
\end{lemma}

\begin{proof}
Let $c_m$ be compressible closed curves with lengths tending to $L_c(d)$, on one component $S_j$, parametrized proportionally to arc length. They are uniformly Lipschitz, so a subsequence converges uniformly to a closed curve $c_*$ of length at most $L_c(d)$. For large $m$, $c_m$ and $c_*$ are uniformly closer than a convexity radius of $(S_j,d_j)$, so they are freely homotopic; since $\mathcal N_j$ is normal, $c_*$ is compressible, and its length is $L_c(d)$. A shortcut of $c_*$ inside a small convex ball would give a shorter compressible curve, so $c_*$ is a closed geodesic. It is non-constant and contractible in $M$, so its length is greater than $2\pi$ by hypothesis.
\end{proof}

Put $\delta_c=\frac12(L_c(d)-2\pi)\in(0,\infty]$. Applying~\cite[Proposition~A.1, Remark~A.2, Lemmas~9.3 and~9.4]{PaperH} and the rescaling of~\cite[\S9.2]{PaperH} to each $(S_j,d_j)$, as in~\S\ref{sec:setting}, we obtain $C^\infty$ metrics $d_{j,n}$ on $S_j$ with properties (1)--(5) of~\S\ref{sec:setting}, with $S$ and $d_\pm$ replaced by $S_j$ and $d_j$, and moreover:
\begin{enumerate}[label=(\arabic*),start=6]
\item $\liminf_nL_c(d_{j,n})\ge L_c(d_j)$, where $L_c(d_{j,n})$ is the infimum of the $d_{j,n}$-lengths of compressible closed curves on $S_j$; in particular these lengths are at least $2\pi+\delta_c$ for large $n$.
\end{enumerate}
Indeed, rescaling by factors $R_n\ge1$ only increases lengths, so it suffices to prove (6) for the approximations $d'_{j,n}$ of~\cite[Proposition~A.1]{PaperH}, and we may assume $L_c(d'_{j,n})\le L_c(d_j)+1$. Let $c_n$ be a compressible closed curve of $d'_{j,n}$-length at most $L_c(d'_{j,n})+1/n$, and choose consecutive points on it at $d'_{j,n}$-arc distance at most $\eps_1$, where $4\eps_1$ is less than a convexity radius of $d_j$. Joining consecutive points by $d_j$-geodesics gives a closed curve freely homotopic to $c_n$ for large $n$, because consecutive arcs lie in small convex $d_j$-balls; so it is compressible. Its $d_j$-length is at most the $d'_{j,n}$-length of $c_n$ plus the number of vertices, at most $(L_c(d_j)+2)/\eps_1+1$, times $\|d'_{j,n}-d_j\|_\infty$. Hence $L_c(d_j)\le L_c(d'_{j,n})+o(1)$.

\begin{lemma}\label{lem:kernelcover}
Let $\tilde d_{j,n}$ and $\tilde d_j$ be the lifts of $d_{j,n}$ and $d_j$ to $\tilde S_j$. For large $n$, the covering $(\tilde S_j,\tilde d_{j,n})\to(S_j,d_{j,n})$ is an isometry on balls of radius $\sigma_0$, and so is every covering of $S_j$ with the lift of $d_{j,n}$. If $r_j$ is a convexity radius of $(S_j,d_j)$ and $0<s<r_j/2$, then $\tilde d_j\le(1+\|d_{j,n}-d_j\|_\infty/s)\,\tilde d_{j,n}+2s$ for large $n$, and symmetrically; in particular $\tilde d_{j,n}\to\tilde d_j$ uniformly on compact sets.
\end{lemma}

\begin{proof}
Let $\hat p\colon\hat S\to S_j$ be the universal covering; it factors through $\tilde S_j$, or through any covering of $S_j$, which we also denote by $\tilde S_j$, and by property (5) it is an isometry on $\sigma_0$-balls for the lifts of $d_{j,n}$. Let $x\in\tilde S_j$ and $a,b\in B(x,\sigma_0)$. Lifting $x$ to $\hat x$ and paths of length less than $\sigma_0$ from $x$ to $a$ and to $b$, we get $\hat a,\hat b\in B(\hat x,\sigma_0)$, and since both covering maps out of $\hat S$ and $\tilde S_j$ are $1$-Lipschitz, the distance of the images of $a,b$ in $S_j$ equals $d(\hat a,\hat b)\ge\tilde d_{j,n}(a,b)$, which is at least that distance. For the comparison, a $\tilde d_{j,n}$-path of length at most $s$ projects into a convex, hence contractible, $d_j$-ball for large $n$, so its endpoints have $\tilde d_j$-distance at most $s+\|d_{j,n}-d_j\|_\infty$; chaining along a near-minimizing path gives the inequality, as in the proof of Lemma~\ref{lem:iota}.
\end{proof}

The paper~\cite{Schlenker06} considers compact connected $3$-manifolds whose interior admits a convex co-compact hyperbolic metric, and~\cite[Theorem~0.2]{Schlenker06} applies to $M$, which is neither a ball nor a solid torus (\S1.1). Let $d_n$ be the metric on $\partial M$ equal to $d_{j,n}$ on $S_j$; it is $C^\infty$ with curvature less than $1$. A closed $d_n$-geodesic that is contractible in $M$ is either contractible in its component, hence of length greater than $2\pi$ by (1), or compressible, hence of length at least $2\pi+\delta_c$ by (6) for large $n$. So~\cite[Theorem~0.2]{Schlenker06} gives a hyperbolic metric $g_n$ on $M$ with smooth strictly convex boundary whose third fundamental form is $d_n$ up to an isotopy of $\partial M$: there are isometries $(S_j,\III_{g_n})\to(S_j,d_{j,n})$ isotopic to the identity.

In~\S\S\ref{sec:ccA}--\ref{sec:ccB} we prove compactness for more general sequences, which are used in Section~\ref{sec:gf}. Let $M_n$ be compact connected orientable $3$-manifolds whose interiors admit convex co-compact hyperbolic metrics, with $\partial M_n$ identified with $\partial M$, and let $g_n$ be hyperbolic metrics on $M_n$ with smooth strictly convex boundary whose third fundamental forms are the metrics $d_n$ up to an isotopy of $\partial M$, where the $d_{j,n}$ satisfy (1)--(5) and
\begin{enumerate}[label=(6$'$)]
\item for large $n$, every closed curve on $S_j$ that is compressible in $M_n$ has $d_{j,n}$-length at least $2\pi+\delta_c$,
\end{enumerate}
for some $\delta_c\in(0,\infty]$. For $M_n=M$ and the metrics $g_n$ above, (6$'$) is (6). We fix base points in $M_n$ as in~\S\ref{sec:ccsets}, and write $\tilde M_n$, $\tilde S_j\subset\tilde M_n$ and $\Pi_j\subset\pi_1M_n$ for the universal cover, the covering of $S_j$ associated with $\ker(\pi_1S_j\to\pi_1M_n)$ and its stabilizer. We use the following notation, which extends that of~\S\ref{sec:setting}; the results of~\S\S\ref{sec:ccA}--\ref{sec:ccB} and their proofs hold for every such sequence, with constants depending only on $L_0$, $\mu_0$, $A_0$, $\delta_c$, the genera $g_j$ and $H=\sup_nH_n$ (Proposition~\ref{prop:ccA}), which depends on the sequence.
\begin{itemize}[leftmargin=*]
\item The universal cover $(\tilde M_n,\tilde g_n)$ is simply connected with convex boundary, so it embeds isometrically in $\Hy^3$ with convex image~\cite[\S2]{Schlenker06}. Let $\mathrm{dev}_n\colon\tilde M_n\to K_n$ be this embedding, orientation-preserving for orientations of the $M_n$ inducing a fixed orientation of $\partial M$, and $\mathrm{hol}_n\colon\pi_1M_n\to\PSL$ the holonomy; if $M_n=M$ we write $\varrho_n=\mathrm{hol}_n$. It is faithful, since $\mathrm{dev}_n$ is injective; $\Gamma_n=\mathrm{hol}_n(\pi_1M_n)$ acts freely, properly discontinuously and cocompactly on $K_n$, which has nonempty interior, so $\Gamma_n$ is discrete, and it is torsion-free, since a finite group preserving $K_n$ fixes the circumcentre of an orbit. As in~\S\ref{sec:setting}, $K_n\supset\CH_n=\CH(\Lambda_n)$, so $\Gamma_n$ is convex co-compact, and $K_n$ is a $\Gamma_n$-convex set with constants $\eps_n=\dist(\partial K_n,\CH_n)>0$ and $H_n=\max_{\partial K_n}\dist(\cdot,\CH_n)$. Let $F_n\colon K_n\to\Hy^3\cup\Omega_n$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c).
\item $\partial_{(j)}K_n=\mathrm{dev}_n(\tilde S_j)$, a component of $\partial K_n$, faces the component $\Omega_{n,j}=F_n(\partial_{(j)}K_n)$ of $\Omega_n$, whose stabilizer is $\Gamma_{n,j}=\mathrm{hol}_n(\Pi_j)$. Every component of $\partial K_n$ is $\mathrm{hol}_n(\gamma)\partial_{(j)}K_n$ for some $\gamma\in\pi_1M_n$ and a unique $j$. Since $\Omega_{n,j}/\Gamma_{n,j}\cong\partial_{(j)}K_n/\Gamma_{n,j}\cong S_j$, \S\ref{sec:ccsets} applies to every component of $\Omega_n$, and $\Omega_{n,j}$ is simply connected if and only if $S_j$ is incompressible in $M_n$.
\item $\Sigma_{n,j}=\Sigma_{\Omega_{n,j}}(K_n)$, and $X_{n,j}=\Sigma_{n,j}/\Gamma_{n,j}$. The Gauss map $\partial_{(j)}K_n\to\Sigma_{n,j}$ is a $\Gamma_{n,j}$-equivariant diffeomorphism, by Lemma~\ref{lem:sides}(c) and strict convexity. Composing its inverse with $\mathrm{dev}_n^{-1}$ and with the lift $\tilde\imath_n\colon\tilde S_j\to\tilde S_j$ of the isometry $(S_j,\III_{g_n})\to(S_j,d_{j,n})$ obtained by lifting an isotopy from the identity to it, which commutes with $\Pi_j$ and is equivariantly homotopic to the identity, gives a $\mathrm{hol}_n|_{\Pi_j}$-equivariant isometry $\tilde\Phi_{n,j}\colon(\Sigma_{n,j},d_{\Sigma_{n,j}})\to(\tilde S_j,\tilde d_{j,n})$, which descends to an isometry $\psi_{n,j}\colon X_{n,j}\to(S_j,d_{j,n})$; $\mathrm{pr}_n\colon\Sigma_{n,j}\to X_{n,j}$ is the covering. If $M_n=M$, the isometry $\psi_{n,j}$ is in the marking class of $h=\mathrm{dev}_n/\pi_1M\colon M\to K_n/\Gamma_n$ (Definition~\ref{def:ccmarking}). Indeed, by Lemma~\ref{lem:segment}(b) the Gauss map is $\Gamma_{n,j}$-equivariantly homotopic to the lift $\tilde G_{\Omega_{n,j}}$ of $G_j$; so $\psi_{n,j}\circ G_j\circ h|_{S_j}$ is homotopic to the isometry $(S_j,\III_{g_n})\to(S_j,d_{j,n})$ isotopic to the identity, and homotopic homeomorphisms of $S_j$ are isotopic~\cite{Epstein66}. For a supporting plane $\pi$ put $f(\pi)=\dist(\pi,\CH_n)$; as in~\S\ref{sec:setting}, $f\ge\eps_n$, with equality at the supporting plane at a point of $\partial K_n$ nearest to $\CH_n$.
\item $\partial_j\CH_n=\partial_{\Omega_{n,j}}\CH_n$, $\mathcal D_{n,j}=\mathcal D_{\Omega_{n,j}}$ with $\varpi_{n,j}$ (Lemma~\ref{lem:domes}), and $\partial_j\CC_n=\mathcal D_{n,j}/\Gamma_{n,j}$ with its hyperbolic metric $m_{n,j}$, marked by $S_j$ through $z\mapsto q(z)$ (Lemma~\ref{lem:domes}(c)).
\item $Y_{n,j}=\Omega_{n,j}/\Gamma_{n,j}$ with its Poincar\'e metric, marked by $S_j$ through $F_n\circ\mathrm{dev}_n$, and $Y_n=(Y_{n,1},\dots,Y_{n,k})\in\Teich(\partial M)=\prod_j\Teich(S_j)$, where $S_j$ carries the boundary orientation induced by $M$ and by $M_n$. By Corollary~\ref{cor:cctopology}(c) and the choice of $\mathrm{dev}_n$, the markings $F_n\circ\mathrm{dev}_n$ are orientation-preserving for every $n$, and the same convention is used for $\beta$ in Theorem~\ref{thm:param}.
\item The constant $A_0=\sup_n\max_j(|S_j|_{d_{j,n}}+4\pi(g_j-1))$ is finite by (3); by Lemma~\ref{lem:gaussIII}, $\mathrm{area}(\partial_{(j)}K_n/\Gamma_{n,j})\le A_0$.
\end{itemize}
Since the components of $\partial K_n$ are the $\Gamma_n$-translates of the sides $\partial_{(j)}K_n$, a statement about some component of $\partial K_n$ can be moved by an element of $\Gamma_n$ to one about some $\partial_{(j)}K_n$, with $j$ constant along a subsequence; this replaces the exchange of the plus and minus sides used in Section~\ref{sec:qf}.

\begin{lemma}\label{lem:deckreal}
Let $c$ be a loop in $X_{n,j}$ with a lift to $\Sigma_{n,j}$ from $\pi$ to $g\pi$, $g\in\Gamma_{n,j}$. If $g\ne1$, then $\psi_{n,j}(c)$ is not contractible in $M_n$; in particular it is essential in $S_j$. If $g=1$ and the lift is not null-homotopic in $\Sigma_{n,j}$, then $\psi_{n,j}(c)$ is compressible in $M_n$.
\end{lemma}

\begin{proof}
Under $\tilde\Phi_{n,j}$ the lift corresponds to a lift of $\psi_{n,j}(c)$ to $\tilde S_j$ from $y$ to $\mathrm{hol}_n^{-1}(g)y$. If $g\ne1$, this lift is not closed, so $\psi_{n,j}(c)$ is not contractible in $M_n$. If $g=1$, it is closed and not null-homotopic in $\tilde S_j$.
\end{proof}

\subsection{The distance bound}\label{sec:ccA}
Lemmas~\ref{lem:speed} and~\ref{lem:E} carry over to $\Gamma$-convex sets and planes of one $\Sigma_\alpha$: the proof of Lemma~\ref{lem:speed} rests on $N_\eps(\CH)\subset K\subset N_H(\CH)$ and Lemma~\ref{lem:G}(a),(b), which hold by Lemma~\ref{lem:ccG}, and Lemma~\ref{lem:E} holds for every closed convex set. Since the proof of Lemma~\ref{lem:cyclic} needs nothing beyond discreteness, torsion-freeness, the absence of parabolic elements, Lemma~\ref{lem:E} with $C=\CH_n$ and the Margulis lemma, it applies to the groups $\Gamma_n$.

\begin{lemma}\label{lem:Lstrong}
Let $K$ be a $\Gamma$-convex set, normalized by an isometry so that $\pi'\in\Sigma_\alpha$ is $\partial D(c',r')$ with $U_{\pi'}=D(c',r')$, and let $\pi''$ be any supporting plane of $K$ with $U_{\pi''}=D(c'',r'')$ and $|c'-c''|\le r'/2$. Then $\pi''\in\Sigma_\alpha$, the planes $\partial D(c,\rho(c))$, $c\in[c',c'']$, form a Lipschitz curve in $\Sigma_\alpha$, and $d_{\Sigma_\alpha}(\pi',\pi'')\le2|c'-c''|/r'$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:L} shows that $\partial D(c,\rho(c))$ is a supporting plane of $K$ for $c\in[c',c'']$; the attainment argument there uses a cone around a geodesic ray of $\CH$, which lies in $N_\eps(\CH)\subset K$. For such $c$ the half-balls $D(c,\rho(c))$ and $D(c',r')$ both contain $(c,t)$ for small $t>0$, since $|c-c'|<r'$, so by Lemma~\ref{lem:sides}(b) their ideal discs lie in the same component of $\Omega$, and $\partial D(c,\rho(c))\in\Sigma_\alpha$. For $c=c''$ this plane is $\pi''$, since a lower dome that supports $K$ with $K$ outside its half-ball has radius $\rho$. The length bound is that of Lemma~\ref{lem:L}.
\end{proof}

The second plane in Lemma~\ref{lem:L} was assumed to lie in $\Sigma^+$; in the next lemma two points of one orbit may a priori lie on different sides, and the strengthened form is needed.

\begin{lemma}\label{lem:ccOS}
Let $Q\subset\dS^3$ be compact, and let $\delta_0$ and $N=N(Q,\mu_0)$ be as in Lemma~\ref{lem:OS}. Whenever $\min_j\sysess(d_{j,n})>5\delta_0$, the following holds: for every isometry $g$ of $\Hy^3$ and every supporting plane $\pi$ of $gK_n$, at most $N$ points of the orbit $(g\Gamma_ng^{-1})\cdot\pi$ lie in $Q$.
\end{lemma}

\begin{proof}
Let $N_{y_1},\dots,N_{y_N}$ be the cover of $Q$ constructed in the proof of Lemma~\ref{lem:OS}, and suppose that $\gamma\pi\ne\gamma'\pi$ lie in one $N_{y_i}$, with $\gamma,\gamma'\in g\Gamma_ng^{-1}$. Let $\beta$ be the component with $\gamma\pi\in\Sigma_\beta(gK_n)$. By Lemma~\ref{lem:Lstrong} in the $g_{y_i}$-normalization, $\gamma'\pi\in\Sigma_\beta$, and a curve in $\Sigma_\beta$ of length at most $5\delta_0<\mu_0$ joins the two planes. Then $\pi$ and $\gamma^{-1}\gamma'\pi$ lie in $\Sigma_{\gamma^{-1}\beta}$, so $\gamma^{-1}\gamma'$ lies in the stabilizer $\Gamma_{\gamma^{-1}\beta}$ of the component $\gamma^{-1}\beta$ in $g\Gamma_ng^{-1}$ by Lemma~\ref{lem:sides}(d), and the $\gamma^{-1}$-translate of the curve projects to a loop in $\Sigma_{\gamma^{-1}\beta}/\Gamma_{\gamma^{-1}\beta}$ with deck class $\gamma^{-1}\gamma'\ne1$, the action being free. An element of $g\Gamma_ng^{-1}$ moves $\gamma^{-1}\beta$ to a component facing a labelled side, so $\Sigma_{\gamma^{-1}\beta}/\Gamma_{\gamma^{-1}\beta}$ is isometric to some $X_{n,j}$, hence to $(S_j,d_{j,n})$. By the deck-class principle of~\S\ref{sec:ccsets}, the loop is essential, so its length is at least $\sysess(d_{j,n})>5\delta_0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:ccA}
$\sup_nH_n<\infty$.
\end{proposition}

\begin{proof}
We follow the proof of Proposition~\ref{prop:A}. Suppose $H_n\to\infty$, and choose $x_n\in\partial K_n$ with $\dist(x_n,\CH_n)=H_n$; by~\S\ref{sec:ccsetting} we may assume $x_n\in\partial_{(j)}K_n$ for a fixed $j$. We normalize as in the proof of Proposition~\ref{prop:A}. Statements (N1)--(N4), (N8) and (N9), Blaschke selection and the upward closedness of $G_\infty$ hold as before, and $\Pi'_n\in\Sigma_{n,j}$ in (N4) by Lemma~\ref{lem:sides}(c). Statements (N5)--(N7) become the following.

\emph{(N5)} $\Omega_{n,j}\supset\{|x|<e^{H_n}\}$, so $\Lambda_n$ and all other components of $\Omega_n$ lie in $\{|x|\ge e^{H_n}\}\cup\{\infty\}$. Indeed, the disc misses $\Lambda_n$ as before; the downward ray from $o$ continues the normal ray of $(p_n,\nu_n)=(q(o),\nu(o))\in\Nb_{\Omega_{n,j}}$, so its endpoint $0$ lies in $\Omega_{n,j}$ by Corollary~\ref{cor:cctopology}(b); and the disc is connected.

\emph{(N6)} For $c$ in a compact set and large $n$, $\rho_{K_n}(c)=\dist_E((c,0),K_n)\le(|c|^2+1)^{1/2}$, the infimum is attained by (N1), and $\ch_n(c)=\partial D(c,\rho_{K_n}(c))$ lies in $\Sigma_{n,j}$: its half-ball misses $K_n$, and its ideal disc lies in $\{|x|<e^{H_n}\}\subset\Omega_{n,j}$.

\emph{(N7)} For every component $\Omega'\ne\Omega_{n,j}$ of $\Omega_n$, the side of $K_n$ facing $\Omega'$ leaves every compact set. Indeed, a supporting plane $\pi$ at a point of this side has $\partial_\infty U_\pi\subset\Omega'$ (Lemma~\ref{lem:sides}(c)), which is disjoint from $\{|x|<e^{H_n}\}$; by the proof of Lemma~\ref{lem:sides}(b), $U_\pi\cap D(0,e^{H_n})=\emptyset$, so $\pi$ and its touching points lie in $\{|x|^2+t^2\ge e^{2H_n}\}$. Hence $\partial K_n\cap B(o,R)\subset\partial_{(j)}K_n$ for large $n$.

The hypotheses (S) of~\S\ref{sec:paperH} hold with $X=S_j$, $d_n=d_{j,n}$, the group $\Gamma_{n,j}$, $\Sigma_n=\Sigma_{n,j}$, $\psi_n=\psi_{n,j}$ and $\sigma_0=L_0/5$, by properties (2) and (3), Lemma~\ref{lem:kernelcover}, transported to $\Sigma_{n,j}\to X_{n,j}$ by $\tilde\Phi_{n,j}$, (N8), (N6) and Lemma~\ref{lem:ccdual}(b).

In Claim~\ref{claim:A}, the proof gives $\gamma_n\Pi'_n=\ch_n(c_n)$ with $c_n\to x$ and $|x|\le\mu_0$. Both planes lie in $\Sigma_{n,j}$, so $\gamma_n\in\Gamma_{n,j}$ by Lemma~\ref{lem:sides}(d), and the projection of the chart curve over $[0,c_n]$ is a loop in $X_{n,j}$ with deck class $\gamma_n\ne1$. It is essential by the deck-class principle of~\S\ref{sec:ccsets}, and its length is less than $L_0-o(1)\le\sysess(d_{j,n})$, a contradiction.

Case~1 carries over. An element identifying two chart planes over a compact set $C$ lies in $\Gamma_{n,j}$ and moves $o$ by at most $D_C$, so $\mathrm{pr}_n\circ\ch_n$ is injective on $C$ for large $n$. By (N7), $\partial K_n\cap B(o,R)\subset\partial_{(j)}K_n$, and it embeds in $\partial_{(j)}K_n/\Gamma_{n,j}$, whose area is $|S_j|_{d_{j,n}}+4\pi(g_j-1)$ by Lemma~\ref{lem:gaussIII}. So $G_\infty$ has finite boundary area, and the Cap and One-cap Lemmas~\cite[Lemmas~7.8 and~7.9]{PaperH}, with $(X,d)=(S_j,d_j)$, give a closed geodesic of $d_j$ of length at most $2\pi$ which is contractible in $S_j$. This is excluded by the hypothesis on $d$.

In Case~2, Lemma~\ref{lem:cyclic} applies to $\Gamma_n$ by Claim~\ref{claim:A} and (N5). In Step~1, the planes $\gamma_{n,\lambda}^{-1}\ch_n(c)$, $c\in\partial W\cap(W_0+\lambda)$, are chart planes in $\Sigma_{n,j}$, as are the $\ch_n(c)$, so $\gamma_{n,\lambda}\in\Gamma_{n,j}$ by Lemma~\ref{lem:sides}(d). The argument then shows that $\Gamma_{n,j}\cdot\ch_n(W)=\Sigma_{n,j}$ and, since $W$ and $\Sigma_{n,j}$ are connected, that $\Gamma_{n,j}$ is generated by elements of the cyclic group $Z_n$. But $\Gamma_{n,j}$ is non-elementary by Lemma~\ref{lem:ccdual}(c). In Step~2, fix $c$; then $\ch_n(c)\to\partial D(c,\rho_{G_\infty}(c))$, so $\beta_n\ch_n(c)$, a supporting plane of $K_n$, converges to $\partial D(c+\vartheta,\rho_{G_\infty}(c))$, and for large $n$ it is a lower dome $\ch_n(c_n)$ with $c_n\to c+\vartheta$. By (N6) and Lemma~\ref{lem:sides}(d), $\beta_n\in\Gamma_{n,j}$. The remaining hypotheses of the Rank-one Lemma hold as before: identifications of chart planes are by elements of $\Gamma_{n,j}$, the Chabauty argument and Claim~\ref{claim:A} take place in $\Gamma_n$, and $\sup_n|X_{n,j}|<\infty$. The Rank-one Lemma (\S\ref{sec:paperH}) gives loops in $X_{n,j}$ of length less than $\mu_0$ with deck class $\beta_n\ne1$; they are essential by the deck-class principle of~\S\ref{sec:ccsets}, which contradicts property~(4).
\end{proof}

\subsection{The boundary of the convex core}\label{sec:ccP}
From now on $H=\sup_nH_n$, which is finite by Proposition~\ref{prop:ccA}, and $Q_R$ is as in Section~\ref{sec:qf}. A closed geodesic $c$ of $\partial_j\CC_n=\mathcal D_{n,j}/\Gamma_{n,j}$ has a \emph{deck class} $\gamma\in\Gamma_{n,j}$: a lift of $c$ to $\mathcal D_{n,j}$ starting at $\hat x$ ends at $\gamma\hat x$.

\begin{lemma}\label{lem:ccP}
There is $s_0=s_0(H,\mu_0)>0$ such that, for large $n$ and every $j$, every closed geodesic of $(\partial_j\CC_n,m_{n,j})$ with nontrivial deck class has length at least $s_0$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:P} applies. The lift through $\hat x$ is a $\gamma$-invariant geodesic of $\mathcal D_{n,j}$; put $q=\varpi_{n,j}(\hat x)\in\partial_j\CH_n$, and choose $\nu$ with $(q,\nu)\in\Nb_{\Omega_{n,j}}$, on the side of $\hat x$ in the double case. Then $d(q,\gamma^kq)\le|k|\ell$, since $\varpi_{n,j}$ is $1$-Lipschitz; the planes $\gamma^k\pi$ are distinct, since $\Gamma_{n,j}$ is torsion-free and acts freely on $\Sigma_{n,j}$; and the count uses Lemma~\ref{lem:ccOS} for $Q_{H+1}$.
\end{proof}

If the deck class of a closed geodesic $c$ is trivial, $c$ lifts to a closed geodesic of $\mathcal D_{n,j}$, which is not null-homotopic there; by Lemma~\ref{lem:domes}(c), the corresponding closed curve of $S_j$ is compressible. The argument of Lemma~\ref{lem:P} gives nothing for such $c$, since all the planes $\gamma^k\pi$ coincide. In~\cite[Proposition~7.4]{Schlenker06}, the diameter bound is proved for the induced metric: it passes to $\partial\CC$ because the nearest-point retraction is $1$-Lipschitz, and~\cite{BC03} handles compressible boundary; the third fundamental form is reduced to this case through the $C^\infty$ convergence of~\cite[Corollary~7.7]{Schlenker06}, which needs a smooth limit, and Lemma~\ref{lem:Pc} replaces this step for our limits, which need not be smooth. We need two facts about the plane. Neither a point nor an arc separates the $2$-sphere, and if a compact subset of the $2$-sphere separates two points, then one of its components separates them~\cite[Chapter~V]{Newman51}.

\begin{lemma}\label{lem:planar}
Let $C\subset\Hy^2$ be a closed convex set with nonempty interior such that $\partial C$ has a compact component $Z$. Then $C$ is the closed disc bounded by the Jordan curve $Z$.
\end{lemma}

\begin{proof}
Let $\Delta$ be the closed disc bounded by $Z$. Every point of the interior of $\Delta$ lies on a geodesic both of whose rays from it meet $Z$, so it lies in the convex hull of $Z$, which is contained in $C$; hence $\mathrm{int}\,\Delta\subset\mathrm{int}\,C$. The interior of $C$ is connected, misses $\partial C\supset Z$ and meets $\mathrm{int}\,\Delta$, so it lies in $\mathrm{int}\,\Delta$, and $C=\overline{\mathrm{int}\,C}\subset\Delta$.
\end{proof}

Let $\delta_c$ be as in (6$'$) and $A_0$ as in~\S\ref{sec:ccsetting}. If $\delta_c<\infty$, define $h_1,L_1>0$ by $\cosh h_1=\coth L_1=1+\delta_c/4\pi$, and put
\[
c_1=4\,\mathrm{arsinh}(\exp(-1)\tanh h_1),\qquad k_0=\lfloor A_0/c_1\rfloor,
\]
\[
\tau_{\max}=H+\tfrac52+2k_0+L_1(k_0+1),\qquad s_c=1/\cosh \tau_{\max};
\]
if $\delta_c=\infty$, put $s_c=\infty$.

\begin{lemma}\label{lem:Pc}
For large $n$ and every $j$, every closed geodesic of $(\partial_j\CC_n,m_{n,j})$ with trivial deck class has length at least $s_c$.
\end{lemma}

Here ``large $n$'' means that $H_n\le H$, that (6$'$) holds, and that $\mathrm{area}(\partial_{(j)}K_n/\Gamma_{n,j})\le A_0$. Only the positivity of $\eps_n$ is needed here, not the lower bound of Proposition~\ref{prop:ccC} below, which rests on this lemma through Corollary~\ref{cor:ccD}. If $\delta_c=\infty$, no closed curve on $S_j$ is compressible in $M_n$, so $\mathcal D_{n,j}$ is simply connected (Lemma~\ref{lem:domes}(c)) and there is no closed geodesic with trivial deck class. Let $\delta_c<\infty$, fix such $n$ and $j$, write $\mathcal D=\mathcal D_{n,j}$, $\varpi=\varpi_{n,j}$, $K=K_n$ and $\CH=\CH_n$, and suppose that $c$ is a closed geodesic of $\partial_j\CC_n$ with trivial deck class and length $\ell<s_c$. We keep this setting until the end of the proof of Lemma~\ref{lem:Pc}, and derive a contradiction. The idea is that the wide collar of $c$ forces $\CH$, hence $K$, into a thin tube around a bending line $\zeta$ over a long stretch (Steps~0 and~1 below, Lemmas~\ref{lem:thin} and~\ref{lem:tube}); at a point $p$ of $\zeta$ in this stretch, the supporting planes of $K$ orthogonal to the rays from $p$ perpendicular to $\zeta$ then form a loop in $\Sigma_{n,j}$ of length at most $2\pi+\delta_c/2$ whose image in $S_j$ is compressible (Lemmas~\ref{lem:loop} and~\ref{lem:deckreal}), contradicting (6$'$). The proof of Lemma~\ref{lem:Pc} follows Lemma~\ref{lem:loop}.

\emph{Step 0: the collar.} We may assume that $c$ is primitive: if $c=c_0^m$ with $c_0$ primitive, the deck class $g$ of $c_0$ satisfies $g^m=1$, so $g=1$, as $\Gamma_n$ is torsion-free. Since $\ell<1<2\,\mathrm{arsinh}\,1$, $c$ is simple and has an embedded collar $A=\{x:\dist(x,c)\le w\}$, $\sinh w=1/\sinh(\ell/2)$, with Fermi coordinates $(\tau,\theta)\in[-w,w]\times\R/\ell\mathbb Z$ in which the metric is $d\tau^2+\cosh^2\tau\,d\theta^2$~\cite[Theorem~4.1.1 and \S4.2]{Buser92}. The geodesic $c$ lifts to a closed geodesic $\tilde c\subset\mathcal D$, and the component $\tilde A$ of the preimage of $A$ containing $\tilde c$ is a covering of $A$ in which the generator of $\pi_1A$ lifts to a closed curve; so $\tilde A\to A$ is a homeomorphism, and
\begin{equation}\label{eq:collar}
\gamma\tilde A\cap\tilde A=\emptyset\qquad\text{for }\gamma\in\Gamma_{n,j}\setminus\{1\}.
\end{equation}
Put $\tau_0=\mathrm{arcosh}(1/\ell)$. Then $\tau_0<w$, since $\cosh w=\coth(\ell/2)$ and $\ell\coth(\ell/2)\ge2$. Let $\tilde A_{\tau_0}=\{|\tau|\le \tau_0\}\subset\tilde A$, a closed annulus bounded by the level curves $\tilde c_{\pm \tau_0}$; each level curve $\tilde c_\tau$, $|\tau|\le \tau_0$, is a closed curve of length $\ell\cosh\tau\le1$.

\emph{Step 1: a bending line.} The geodesic $\tilde c$ crosses a bending line of $\mathcal D$ transversally. Otherwise $\tilde c$ is a bending line or lies in the closure of a component of the complement of the bending lamination. The first is impossible, because $\varpi$ maps bending lines onto complete geodesics of $\Hy^3$ (Lemma~\ref{lem:domes}(b)). In the second case, lift to $\Hy^2$ by the pleating map: the axis $\hat c$ of the deck transformation $g\ne1$ corresponding to $\tilde c$ lies in the closure of a complementary region of the lifted lamination, on which the composition of the pleating map with $\varpi$ is an isometry onto a convex subset of a plane~\cite[\S3.1]{BC12}, hence injective on $\hat c$; but it takes the same value at $x$ and $gx\ne x$, for $x\in\hat c$. Let $\hat\zeta$ be a bending line crossing $\tilde c$ transversally, and $\zeta=\varpi(\hat\zeta)$, a complete geodesic of $\Hy^3$ contained in $\partial_j\CH\subset\CH$, with endpoints in $\Lambda_n$. Parametrize $\hat\zeta$ and $\zeta$ by arc length, with $\hat\zeta(0)$ a crossing point. In the universal cover of the collar, the strip $\{|\tau|<w\}$ around the axis, the arc of $\hat\zeta$ through the crossing point is a geodesic meeting the axis at an angle $\omega\in(0,\pi/2]$, and $\sinh\tau(\hat\zeta(u))=\sinh u\,\sin\omega$ as long as the arc stays in the strip. Define $u_1$ by $\sinh \tau_0=\sinh u_1\sin\omega$; then $u_1\ge \tau_0$, $\hat\zeta([-u_1,u_1])\subset\tilde A_{\tau_0}$, and $\tau\circ\hat\zeta$ is an increasing bijection of $[-u_1,u_1]$ onto $[-\tau_0,\tau_0]$. Every level curve $\tilde c_\tau$, $|\tau|\le \tau_0$, passes through a point $\hat\zeta(u)$ with $|u|\le u_1$ and has length at most $1$; since $\varpi$ is $1$-Lipschitz,
\begin{equation}\label{eq:hug}
d(\varpi(x),\zeta)\le\tfrac12\quad\text{for }x\in\tilde A_{\tau_0},\qquad\varpi(\tilde c_{\pm \tau_0})\subset\bar B(\zeta(\pm u_1),\tfrac12).
\end{equation}
For $x\in\Hy^3$ let $s(x)$ be the parameter of the point of $\zeta$ nearest to $x$, and $\rho_x=d(x,\zeta)$. The function $s$ is $1$-Lipschitz, its level set $V_t=s^{-1}(t)$ is the plane orthogonal to $\zeta$ at $\zeta(t)$, and $d(x,\zeta)=d(x,\zeta(t))$ for $x\in V_t$. Choose orthonormal vectors $e_1,e_2\in\R^{3,1}$ orthogonal to the $2$-plane containing $\zeta$; they define cylindrical coordinates $(\rho,\phi,s)$, with $x=\cosh\rho\,\zeta(s)+\sinh\rho\,(\cos\phi\,e_1+\sin\phi\,e_2)$. By~\eqref{eq:hug}, $s\circ\varpi\ge u_1-\frac12$ on $\tilde c_{\tau_0}$ and $s\circ\varpi\le-u_1+\frac12$ on $\tilde c_{-\tau_0}$.

\begin{lemma}[Thin hull]\label{lem:thin}
For $|t|<u_1-\frac12$,
\begin{equation}\label{eq:thin}
\CH\cap V_t\subset\bar B(\zeta(t),\tfrac12)\qquad\text{and}\qquad\varpi^{-1}(V_t)\subset\tilde A_{\tau_0}.
\end{equation}
\end{lemma}

\begin{proof}
The set $\Xi=\{x\in\tilde A_{\tau_0}:s(\varpi(x))=t\}$ is compact, misses $\tilde c_{\pm \tau_0}$, and, by the intermediate value theorem, meets every path in $\tilde A_{\tau_0}$ from $\tilde c_{-\tau_0}$ to $\tilde c_{\tau_0}$. Cap $\tilde A_{\tau_0}$ by discs $\Delta_\pm$ along $\tilde c_{\pm \tau_0}$ to obtain a $2$-sphere, and choose points $a\in\mathrm{int}\,\Delta_-$, $b\in\mathrm{int}\,\Delta_+$. Then $\Xi$ separates $a$ from $b$, so some component $\Xi_0$ of $\Xi$ separates them, and $\Xi_0$ is not contained in any subset of the sphere minus $\{a,b\}$ homeomorphic to a point or to an arc.

Suppose first that $\CH$ has nonempty interior. Then $\varpi$ is an embedding onto $\partial_j\CH\subset\partial\CH$ inducing the subspace topology, because near an interior point $\partial\CH$ is a Lipschitz radial graph. By~\eqref{eq:hug} the set $\varpi(\tilde A_{\tau_0})\subset\CH$ has points strictly on both sides of $V_t$, so $V_t$ meets the interior of $\CH$, and $C_t=\CH\cap V_t$ is a closed convex subset of the plane $V_t$ with nonempty relative interior, whose relative boundary $J_t=\partial\CH\cap V_t$ is a $1$-manifold with components Jordan curves or properly embedded lines. The connected set $\varpi(\Xi_0)\subset J_t$ lies in one component $Z$ of $J_t$. If $Z$ is a line, or a Jordan curve not contained in $\varpi(\tilde A_{\tau_0})$, then $Z\cap\varpi(\tilde A_{\tau_0})$ is a compact proper subset of $Z$, whose components are points or arcs; $\varpi(\Xi_0)$ lies in one of them, and pulling back by the embedding $\varpi$ contradicts the property of $\Xi_0$. So $Z$ is a Jordan curve contained in $\varpi(\tilde A_{\tau_0})$, and by Lemma~\ref{lem:planar}, $C_t$ is the closed disc bounded by $Z$ and $J_t=Z$. Hence $\varpi^{-1}(V_t)=\varpi^{-1}(J_t)=\varpi^{-1}(Z)\subset\tilde A_{\tau_0}$, and $C_t$, the convex hull of $Z$, lies in $\bar B(\zeta(t),\frac12)$ by~\eqref{eq:hug}.

Suppose now that $\Lambda_n$ lies in a round circle $C$. Then $\Lambda_n\ne C$, since otherwise all domes are planes and $\mathcal D$ is simply connected; so $\Omega_n=\Omega_{n,j}$ is connected, $\mathcal D$ is the double of the planar convex set $\CH$, contained in the plane $\Hy_C$ bounded by $C$, and $\zeta$ is a boundary geodesic of $\CH$ in $\Hy_C$. The geodesic $g_t=V_t\cap\Hy_C$ is orthogonal to $\zeta$ at $\zeta(t)$, and $I_t=\CH\cap V_t=\CH\cap g_t$ is a closed convex subset of $g_t$ with endpoint $\zeta(t)$: a point, a compact segment or a ray. Since $\CH$ is a two-dimensional convex subset of $\Hy_C$ lying on one side of its boundary geodesic $\zeta$, the geodesic $g_t$ meets the relative interior of $\CH$: near $\zeta(t)$ it meets $\conv(\{o\}\cup\zeta)\setminus\zeta$ for any relative interior point $o$ of $\CH$. So the interior points of $I_t$ lie in the relative interior of $\CH$ and its endpoints on the relative boundary. Hence $Z=\varpi^{-1}(V_t)=\varpi^{-1}(I_t)$ is the double of $I_t$, a Jordan curve or a line, and it contains $\Xi_0$. As before, $Z$ is a Jordan curve contained in $\tilde A_{\tau_0}$, which gives the second inclusion of~\eqref{eq:thin}, and $I_t=\varpi(Z)\subset\bar B(\zeta(t),\frac12)$.
\end{proof}

Put $u_2=u_1-\frac32-H$ and, for $s\in\R$, $\bar\rho(s)=\max\{d(x,\zeta(s)):x\in K\cap V_s\}$ when this set is compact.

\begin{lemma}[Tube]\label{lem:tube}
The following hold.
\begin{enumerate}[label=(T\arabic*)]
\item for $|s|<u_1-\frac12-H$, $K\cap V_s\subset\bar B(\zeta(s),H+\frac12)$;
\item for such $s$, $Z_s=\partial K\cap V_s$ is a smooth Jordan curve, the relative boundary of $K\cap V_s$, and $Z_s\subset\partial_{(j)}K$;
\item $R=\partial K\cap\{|s|\le u_2\}$ lies in $\partial_{(j)}K$ and maps injectively to $\partial_{(j)}K/\Gamma_{n,j}$; hence $\mathrm{area}(R)\le A_0$;
\item for $[a,b]\subset[-u_2,u_2]$, $\mathrm{area}(R\cap\{a\le s\le b\})\ge\int_a^b\mathcal H^1(Z_s)\,ds\ge\int_a^b2\bar\rho(s)\,ds$;
\item $\bar\rho(s)\ge\mathrm{arsinh}(e^{-|s-s'|}\tanh\bar\rho(s'))$ for $s,s'$ as in (T1);
\item if $u_2>1+2k_0+L_1(k_0+1)$, there is $t$ with $[t-L_1,t+L_1]\subset[-u_2+1,u_2-1]$ such that every $x\in K$ with $|s(x)-t|\le L_1$ satisfies $\rho_x\le h_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (T1), let $x\in K\cap V_s$ and $y\in\CH$ with $d(x,y)\le H$. Then $|s(y)-s|\le H$, so $|s(y)|<u_1-\frac12$, and $d(y,\zeta)\le\frac12$ by~\eqref{eq:thin}; so $d(x,\zeta(s))=d(x,\zeta)\le H+\frac12$. For (T2), $\zeta(s)\in\CH\subset\mathrm{int}\,K$, so $K\cap V_s$ is a compact convex subset of $V_s$ with nonempty relative interior, whose relative boundary is the Jordan curve $\partial K\cap V_s$. The plane $V_s$ is transverse to $\partial K$ along $Z_s$: otherwise it would be the supporting plane at a point of $Z_s$, and $K$ would lie on one side of it, contradicting $\zeta(s)\in\mathrm{int}\,K\cap V_s$. So $Z_s$ is smooth. Choose $\nu$ with $(\zeta(s),\nu)\in\Nb_{\Omega_{n,j}}$, which is possible since $\zeta(s)\in\partial_j\CH$; then $\nu\perp\zeta'(s)$, since the supporting plane $P_0(\zeta(s),\nu)$ of $\CH$ at a point of the geodesic $\zeta\subset\CH$ contains $\zeta$; so the normal ray $r\mapsto\exp_{\zeta(s)}(r\nu)$ lies in $V_s$, and by Corollary~\ref{cor:cctopology}(a),(b) it leaves $K$ at a point of $\partial_{(j)}K\cap Z_s$. As $Z_s$ is connected, $Z_s\subset\partial_{(j)}K$. For (T3), $R=\bigcup_{|s|\le u_2}Z_s\subset\partial_{(j)}K$ by (T2). Let $x,\gamma x\in R$ with $\gamma\in\Gamma_n$. Then $\gamma\in\Gamma_{n,j}$ by Corollary~\ref{cor:cctopology}(b). The nearest point $q(x)$ satisfies $d(x,q(x))\le H$, so $|s(q(x))|\le u_2+H<u_1-\frac12$. Let $\hat x\in\mathcal D$ be the image of $(q(x),\nu(x))\in\Nb_{\Omega_{n,j}}$ under the map of Lemma~\ref{lem:domes}(c); then $\varpi(\hat x)=q(x)\in V_{s(q(x))}$, so $\hat x\in\tilde A_{\tau_0}$ by~\eqref{eq:thin}. By equivariance, $\gamma\hat x$ is the image of $(q(\gamma x),\nu(\gamma x))$, and the same argument gives $\gamma\hat x\in\tilde A_{\tau_0}$. By~\eqref{eq:collar}, $\gamma=1$. For (T4), the function $s|_{\partial K}$ is smooth with gradient of norm at most $|\nabla s|=1/\cosh\rho\le1$, and the coarea formula on the compact set $R\cap\{a\le s\le b\}$ gives the first inequality. If $x_s\in Z_s$ is at distance $\bar\rho(s)$ from $\zeta(s)$, the geodesic of $V_s$ through $x_s$ and $\zeta(s)$ meets $Z_s$ again at a point $z'$ beyond $\zeta(s)$, and each of the two arcs of $Z_s$ from $x_s$ to $z'$ has length at least $d(x_s,z')\ge\bar\rho(s)$. For (T5), let $x\in K\cap V_{s'}$ with $d(x,\zeta(s'))=\bar\rho(s')=:r$. By convexity, $K$ contains the convex hull of $x$ and $\zeta$. In the upper half-plane model of the plane through $\zeta$ and $x$, with $\zeta(u)=ie^u$, we have $x=e^{s'}(\tanh r+i\,\mathrm{sech}\,r)$; the ray from $x$ to $\zeta(+\infty)$ is the vertical line $\mathrm{Re}\,z=e^{s'}\tanh r$, and for $s>s'$ it meets $V_s$, the semicircle $|z|=e^s$, at a point at distance $\rho(s)$ from $\zeta(s)$ with
\[
\sinh\rho(s)=\frac{\tanh r}{(e^{2(s-s')}-\tanh^2r)^{1/2}}\ge e^{-(s-s')}\tanh r.
\]
The case $s<s'$ is symmetric, and $\bar\rho(s)\ge\rho(s)$. For (T6), let $B$ be the set of $s\in[-u_2+1,u_2-1]$ with $\bar\rho(s)>h_1$, and $v_1<\dots<v_{k'}$ a maximal subset of $B$ with pairwise gaps greater than $2$. The intervals $[v_i-1,v_i+1]\subset[-u_2,u_2]$ have disjoint interiors, and by (T4) and (T5) the area of $R$ over each of them is at least $4\,\mathrm{arsinh}(\exp(-1)\tanh h_1)=c_1$; by (T3), $k'c_1\le A_0$, so $k'\le k_0$. By maximality $B\subset\bigcup_i[v_i-2,v_i+2]$, and the rest of $[-u_2+1,u_2-1]$ is a union of at most $k'+1$ intervals of total length at least $2u_2-2-4k'$. One of them has length at least $(2u_2-2-4k_0)/(k_0+1)>2L_1$, and we choose $[t-L_1,t+L_1]$ inside it.
\end{proof}

Suppose that the hypothesis of (T6) holds, let $t$ be as there, and $p=\zeta(t)\in\partial_j\CH\subset\mathrm{int}\,K$. For $\theta\in\R/2\pi\mathbb Z$ let $u(\theta)=\cos\theta\,e_1+\sin\theta\,e_2$, a unit vector at $p$ orthogonal to $\zeta'(t)$, and for $a\ge0$ let $y_a(\theta)=\sinh a\,p+\cosh a\,u(\theta)$, the plane $P_a(p,u(\theta))$ of~\S\ref{sec:qfsets}. Define $a(\theta)\in(0,\infty]$ by
\[
\tanh a(\theta)=\sup_{x\in K}\frac{\langle x,u(\theta)\rangle}{-\langle x,p\rangle}=\sup_{x\in K}\frac{\tanh\rho_x\cos(\phi_x-\theta)}{\cosh(s(x)-t)},
\]
the second expression being the first in cylindrical coordinates.

\begin{lemma}[Loop]\label{lem:loop}
The following hold.
\begin{enumerate}[label=(L\arabic*)]
\item $x\in U_{y_a(\theta)}$ if and only if $\dfrac{\tanh\rho_x\cos(\phi_x-\theta)}{\cosh(s(x)-t)}>\tanh a$; and $\langle\exp_p(r\,u(\theta)),y_a(\theta)\rangle=\sinh(r-a)$;
\item $\tanh\eps_n\le\tanh a(\theta)\le\max(\tanh h_1,\mathrm{sech}\,L_1)<1$;
\item $\pi(\theta)=y_{a(\theta)}(\theta)$ is a supporting plane of $K$;
\item $\theta\mapsto\pi(\theta)$ is Lipschitz, with $\langle\dot\pi,\dot\pi\rangle=\cosh^2a-\dot a^2$ almost everywhere, and its length is at most $2\pi\max(\cosh h_1,\coth L_1)=2\pi+\delta_c/2$;
\item $\pi(\theta)\in\Sigma_{n,j}$ for every $\theta$;
\item the loop $\theta\mapsto\pi(\theta)$ is not null-homotopic in $\Sigma_{n,j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (L1), $\langle x,y_a\rangle=\cosh a\,(\langle x,u\rangle-\tanh a\,(-\langle x,p\rangle))$ with $-\langle x,p\rangle>0$, and $\exp_p(ru)=\cosh r\,p+\sinh r\,u$. For (L2), the points $\exp_p(r\,u(\theta))$, $r<\eps_n$, lie in $N_{\eps_n}(\CH)\subset K$ and have ratio $\tanh r$; if $|s(x)-t|\le L_1$, the ratio is at most $\tanh h_1$ by (T6), and otherwise it is at most $1/\cosh(s(x)-t)<\mathrm{sech}\,L_1$. For (L3), $K\cap U_{\pi(\theta)}=\emptyset$ by (L1). In the Klein model centred at $p$ the ratio is the linear functional $X\mapsto X\cdot u(\theta)$, so its supremum over $K$ is attained at a point $X^*$ of the closure of $K$ in the closed ball. If $X^*\in\Hy^3$, then $X^*\in K\cap\pi(\theta)$. Otherwise $X^*=\xi$ lies on the sphere, hence in $\Lambda_n$, since $K\subset N_{H_n}(\CH)$, and $\xi\in\partial_\infty\pi(\theta)$. The geodesic ray from $p$ to $\xi$ lies in $\CH$ and is asymptotic to $\pi(\theta)$, so it contains points $y$ with $d(y,\pi(\theta))<\eps_n$; the ball $B(y,\eps_n)\subset K$ then meets $U_{\pi(\theta)}$, a contradiction. For (L4), $\tanh a$ is a supremum of $1$-Lipschitz functions of $\theta$, hence $1$-Lipschitz, and $a\le a_*=\max(h_1,\mathrm{artanh}(\mathrm{sech}\,L_1))$ by (L2), so $a$ is Lipschitz. Writing $\pi=\sinh a\,p+\cosh a\,u$, we get $\dot\pi=\dot a\,(\cosh a\,p+\sinh a\,u)+\cosh a\,u'$, where $u'=-\sin\theta\,e_1+\cos\theta\,e_2$ is a unit vector orthogonal to $p$ and $u$, and the first vector has square $-1$; so $\langle\dot\pi,\dot\pi\rangle=\cosh^2a-\dot a^2\le\cosh^2a_*$, and $\cosh a_*=\max(\cosh h_1,\coth L_1)=1+\delta_c/(4\pi)$. For (L5), the set of $\theta$ with $\pi(\theta)\in\Sigma_{n,j}$ is nonempty: there is $\nu$ with $(p,\nu)\in\Nb_{\Omega_{n,j}}$, and since $\zeta\subset\CH$ lies in the closed half-space bounded by $P_0(p,\nu)$ and passes through $p$, we have $\zeta\subset P_0(p,\nu)$ and $\nu=u(\theta_0)$ for some $\theta_0$; by (L1), $U_{\pi(\theta_0)}\subset U_{y_0(\theta_0)}=U_0(p,\nu)$, whose ideal disc lies in $\Omega_{n,j}$ (Corollary~\ref{cor:cctopology}(b)). The set is open and closed: for $r>a(\theta)$ the point $\exp_p(r\,u(\theta))$ lies in $U_{\pi(\theta)}$ by (L1), hence in $U_{\pi(\theta')}$ for $\theta'$ near $\theta$, and Lemma~\ref{lem:sides}(b) applies. For (L6), let $E=E_{\Omega_{n,j}}\colon\Sigma_{n,j}\to\Omega_{n,j}$ be the homeomorphism of Lemma~\ref{lem:ccdual}(a), and $D_\theta=\Delta_0(q(\pi(\theta)),\nu(\pi(\theta)))\subset\Omega_{n,j}$, an open round disc depending continuously on $\theta$ by Lemma~\ref{lem:speed}(a). It contains $E(\pi(\theta))$, the endpoint of the normal ray of $(q(\pi(\theta)),\nu(\pi(\theta)))$, and the endpoint $\xi(\theta)$ of the ray $r\mapsto\exp_p(r\,u(\theta))$: this ray meets $\pi(\theta)$ orthogonally and then stays in $U_{\pi(\theta)}$, and $U_{\pi(\theta)}\subset U_0(q(\pi(\theta)),\nu(\pi(\theta)))$ because $\pi(\theta)=P_f(q(\pi(\theta)),\nu(\pi(\theta)))$ with $f\ge0$ (Lemma~\ref{lem:ccG}). Joining $E(\pi(\theta))$ to $\xi(\theta)$ by the Poincar\'e geodesic of $D_\theta$ gives a homotopy in $\Omega_{n,j}$ from $E\circ\pi$ to $\xi$. The loop $\xi$ parametrizes the round circle $\partial_\infty V_t$ once, and this circle separates the endpoints $\zeta(\pm\infty)\in\Lambda_n$; so $\xi$ is not null-homotopic in $\hat\C\setminus\{\zeta(\pm\infty)\}\supset\Omega_{n,j}$, and $\theta\mapsto\pi(\theta)$ is not null-homotopic in $\Sigma_{n,j}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:Pc}]
Suppose that the hypothesis of (T6) holds. By Lemma~\ref{lem:loop}, (L4)--(L6), and Lemma~\ref{lem:deckreal}, the projection of $\theta\mapsto\pi(\theta)$ to $X_{n,j}$ is mapped by $\psi_{n,j}$ to a closed curve compressible in $M_n$ of $d_{j,n}$-length at most $2\pi+\delta_c/2<2\pi+\delta_c$, since $d_{\Sigma_{n,j}}$-lengths are at most de Sitter lengths. This contradicts (6$'$). Hence $u_2\le1+2k_0+L_1(k_0+1)$, and since $u_2\ge \tau_0-\frac32-H$ we get $\tau_0\le \tau_{\max}$, that is, $\ell=1/\cosh \tau_0\ge s_c$, which contradicts $\ell<s_c$.
\end{proof}

\begin{corollary}\label{cor:ccD}
Put $s_1=\min(s_0,s_c)$ and $D_0=\max_j4\pi(g_j-1)\,s_1/(2\pi(\cosh(s_1/4)-1))$. For large $n$ and every $j$, every closed geodesic of $(\partial_j\CC_n,m_{n,j})$ has length at least $s_1$, and $\diam(\partial_j\CC_n,m_{n,j})\le D_0$.
\end{corollary}

\begin{proof}
The first statement is Lemmas~\ref{lem:ccP} and~\ref{lem:Pc}, and the second is the net argument of Lemma~\ref{lem:P}, with $\mathrm{area}(\partial_j\CC_n)=4\pi(g_j-1)$.
\end{proof}

\begin{proposition}\label{prop:ccC}
For large $n$, $\eps_n\ge\eps$, where $\sinh\eps=1/\cosh(r_\triangle+(N_2+1)(D_0+\frac12))$, $r_\triangle=\ln\sqrt3$ and $N_2=N(Q_{D_0+1},\mu_0)$.
\end{proposition}

\begin{proof}
The function $f$ is $\Gamma_n$-invariant and continuous on the set of supporting planes of $K_n$, whose quotient $\bigsqcup_jX_{n,j}$ is compact; so its minimum $\eps_n$ is attained, and after a translation by $\Gamma_n$ and passing to a subsequence, at a plane $\pi_n\in\Sigma_{n,j}$ with $j$ fixed. The proof of Proposition~\ref{prop:C} then applies, modified as follows. Every $q'\in\ell_n\subset P_0\cap\CH_n$ has $P_0$ as a supporting plane of $\CH_n$ with the open half-space $U_0(q_n,\nu_n)$, whose ideal disc lies in $\Omega_{n,j}$ by Corollary~\ref{cor:cctopology}(b) and Lemma~\ref{lem:ccG}; so $(q',\nu')\in\Nb_{\Omega_{n,j}}$ for the corresponding normal $\nu'$, and $q'\in\partial_j\CH_n$, on the side of $\nu_n$ in the double case. Corollary~\ref{cor:ccD} gives $\gamma_k\in\Gamma_{n,j}$ with $d(\gamma_k\ell_n(t_k),q_n)\le D_0$, since $\varpi_{n,j}$ is $1$-Lipschitz, and the count uses Lemma~\ref{lem:ccOS}.
\end{proof}

\subsection{The conformal boundary}\label{sec:ccB}
For a free homotopy class $\gamma$ of closed curves in $S_j$, let $L_d(\gamma)$ be the infimum of the $d$-lengths of curves in $\gamma$, and $\ell_{m_{n,j}}(\gamma)$ the length of the closed $m_{n,j}$-geodesic in the class corresponding to $\gamma$ under the marking of $\partial_j\CC_n$. The proof of Lemma~\ref{lem:R} via translation lengths in the dome does not see compressible classes, whose translation length in $\mathcal D_{n,j}$ is zero; we replace it by the following lemma.

\begin{lemma}\label{lem:ccR}
\begin{enumerate}[label=(\alph*)]
\item The nearest-point map $q\colon\Sigma_{n,j}\to\mathcal D_{n,j}$, $\pi\mapsto q(\pi)$ (on the side of $\nu(\pi)$ in the double case), is $\Gamma_{n,j}$-equivariant and Lipschitz with constant $K_q=\sinh H/\sinh^2\eps$, from $d_{\Sigma_{n,j}}$ to the metric of $\mathcal D_{n,j}$.
\item It descends to a $K_q$-Lipschitz map $\bar q\colon X_{n,j}\to\partial_j\CC_n$, and $\bar q\circ\psi_{n,j}^{-1}\colon S_j\to\partial_j\CC_n$ is homotopic to the marking of $\partial_j\CC_n$.
\item For every free homotopy class $\gamma$ of closed curves in $S_j$, compressible classes included,
\[
\ell_{m_{n,j}}(\gamma)\le K_q\,L_{d_{j,n}}(\gamma)\le K_q\,(L_{d_j}(\gamma)+o(1)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The proof of Lemma~\ref{lem:R} applies, with Propositions~\ref{prop:ccA} and~\ref{prop:ccC}, and $q(\pi)\in\partial_j\CH_n$ by Lemma~\ref{lem:ccG}; in the double case the length of a curve in $\mathcal D_{n,j}$ equals the length of its image under $\varpi_{n,j}$.

(b) The map $\psi_{n,j}^{-1}$ is induced by $\mathrm{Gauss}_n\circ\mathrm{dev}_n\circ\tilde\imath_n^{-1}$, where $\mathrm{Gauss}_n$ is the Gauss map and $\tilde\imath_n$ is as in~\S\ref{sec:ccsetting}, equivariantly homotopic to the identity. By Lemma~\ref{lem:segment}(b), applied to the Gauss map, $q\circ\mathrm{Gauss}_n$ is $\Gamma_{n,j}$-equivariantly homotopic to $z\mapsto q(z)$ in $\mathcal D_{n,j}$.

(c) If $c$ is a $d_{j,n}$-shortest closed curve in $\gamma$, then by (b) $\bar q(\psi_{n,j}^{-1}(c))$ is a closed curve in the class corresponding to $\gamma$, of length at most $K_qL_{d_{j,n}}(\gamma)$. The second inequality is the polygon argument of~\cite[Lemma~9.3]{PaperH}.
\end{proof}

\begin{proposition}\label{prop:ccB}
The marked conformal boundaries $Y_n$ lie in a compact subset of $\Teich(\partial M)$.
\end{proposition}

\begin{proof}
If $\Lambda_n$ does not lie in a round circle, $\Dome(\Omega_n)=\partial\CH_n$ is the disjoint union of the domes of the components of $\Omega_n$, which are its components, with their own intrinsic metrics (Lemma~\ref{lem:domes}(d)). If $\Lambda_n$ is a round circle, the domes of the two components of $\Omega_n$ are planes; if $\Lambda_n$ is a proper subset of a round circle, $\Omega_n$ is connected and its dome is the double $\mathcal D_{n,1}$. In all cases each component of the dome is a $\Gamma_n$-translate of some $\mathcal D_{n,j}$. A homotopically nontrivial loop in $\mathcal D_{n,j}$ projects to a closed curve of $\partial_j\CC_n$ with trivial deck class, which is freely homotopic to a closed geodesic with trivial deck class; by Lemma~\ref{lem:Pc} its length is at least $s_c$. So the injectivity radius of the dome of $\Omega_n$ is at least $\hat\nu=s_c/2$; if $s_c=\infty$, the domes are simply connected, and we put $\hat\nu=1$.

By~\cite[Corollary~1.3 and Theorem~1.2]{BC12}, if $\Gamma$ is a Kleinian group, $\Omega(\Gamma)$ has injectivity radius bounded below in its Poincar\'e metric, and $\hat\nu>0$ is a lower bound for the injectivity radius of the dome of $\Omega(\Gamma)$, then there is a $K_{\mathrm{BC}}(\hat\nu)$-quasiconformal map from $\Omega(\Gamma)/\Gamma$ to the quotient of the dome, with $K_{\mathrm{BC}}(\hat\nu)=24\pi/\hat\nu+12\pi$, which is homotopic to the map induced by the nearest-point retraction $r$. The first hypothesis holds for $\Gamma_n$, since $\Omega_n/\Gamma_n$ is compact. The homotopy preserves components, and $r(\Omega_{n,j})=\mathcal D_{n,j}$; since $r\circ F_n=q$ on $\partial K_n$ by Lemma~\ref{lem:normalrays}(b), the induced map carries the marking of $Y_{n,j}$ through $F_n\circ\mathrm{dev}_n$ to the marking of $\partial_j\CC_n$ through $z\mapsto q(z)$. So~\cite{Wolpert79} and Lemma~\ref{lem:ccR}(c) give
\[
\ell_{Y_{n,j}}(\gamma)\le K_{\mathrm{BC}}(\hat\nu)\,\ell_{m_{n,j}}(\gamma)\le K_{\mathrm{BC}}(\hat\nu)\,K_q\,(L_{d_j}(\gamma)+o(1))
\]
for every class $\gamma$ in $S_j$. For a finite set of simple closed curves filling $S_j$ the sum of the lengths is therefore bounded, and this sum is a proper function on $\Teich(S_j)$~\cite{Kerckhoff83}.
\end{proof}

If $\partial M_n$ is incompressible, the domes are simply connected, and Sullivan's theorem as in the proof of Proposition~\ref{prop:B} can be used instead.

\subsection{Compactness of the holonomies}\label{sec:ccFQC}
In~\S\S\ref{sec:ccFQC} and~\ref{sec:cclimit}, $M_n=M$ and $\varrho_n=\mathrm{hol}_n$. Bers' simultaneous uniformization is replaced by the following theorem, which combines work of Ahlfors, Bers, Kra, Marden, Maskit, Sullivan and Thurston; we use it in the form stated in Canary's surveys~\cite[Theorem~11.1 and pp.~23--24]{Can10}, \cite[\S3, Theorem~3.1 and p.~5]{Can10b}, whose page numbers here and below refer to the arXiv versions; see also~\cite[\S2.3, Theorems~2.11 and~2.12]{Prosanov25}.

\begin{theorem}\label{thm:param}
Let $\mathrm{Mod}_0(M)$ be the group of isotopy classes of orientation-preserving homeomorphisms of $M$ homotopic to the identity, and let $\mathcal C$ be the set of conjugacy classes $[\varrho]$ of convex co-compact faithful representations $\varrho\colon\pi_1M\to\PSL$ for which there is an orientation-preserving homeomorphism $j_\varrho\colon M\to M_\varrho=(\Hy^3\cup\Omega(\varrho))/\varrho(\pi_1M)$ inducing $\varrho$ up to conjugation. Then the class $\beta([\varrho])$ of the marked conformal boundary $(\Omega(\varrho)/\varrho(\pi_1M),j_\varrho|_{\partial M})$ in $\Teich(\partial M)/\mathrm{Mod}_0(M)$ is well defined, and $\beta\colon\mathcal C\to\Teich(\partial M)/\mathrm{Mod}_0(M)$ is injective. If $\partial M$ is incompressible, $\mathrm{Mod}_0(M)$ is trivial.
\end{theorem}

In fact $\mathcal C$ is a component of the interior of $AH(M)$ and $\beta$ is a homeomorphism~\cite[Theorem~11.1]{Can10}, \cite[\S3, Theorem~3.1]{Can10b}; only injectivity is used below, except that the case of Theorem~10 in which all the data are conformal structures ($F=\emptyset$ in~\S\ref{sec:mixthm}) uses surjectivity. Well-definedness holds because two choices of $j_\varrho$ differ by an orientation-preserving homeomorphism of $M$ inducing an inner automorphism, which is homotopic to the identity since $M$ is aspherical. Injectivity follows from Maskit's extension theorem and Ahlfors' theorem that limit sets of geometrically finite groups have measure zero~\cite[p.~5]{Can10b}. Surjectivity follows from the measurable Riemann mapping theorem of Ahlfors and Bers~\cite{AB60} and Thurston's geometrization theorem~\cite[p.~5]{Can10b}. If $\partial M$ is incompressible, $\pi_1M$ is freely indecomposable~\cite[p.~721]{ACM00}, and then $\mathrm{Mod}_0(M)$ is trivial~\cite[p.~24]{Can10}.

\begin{lemma}\label{lem:ccFQC}
After passing to a subsequence, there are $A_n\in\PSL$, a convex co-compact faithful representation $\varrho_\infty$ with $[\varrho_\infty]\in\mathcal C$, and quasiconformal homeomorphisms $\phi_n$ of $\hat\C$ converging uniformly to the identity, such that $A_n\varrho_nA_n^{-1}\to\varrho_\infty$ and $\phi_n\varrho_\infty(\gamma)\phi_n^{-1}=A_n\varrho_n(\gamma)A_n^{-1}$ for all $\gamma\in\pi_1M$. Moreover, $A_n\Lambda_n\to\Lambda_\infty=\Lambda(\varrho_\infty)$ in the Hausdorff sense; for every component $\Omega'$ of $\Omega_\infty=\Omega(\varrho_\infty)$, $\phi_n(\Omega')$ is a component of $A_n\Omega_n$, with stabilizer $A_n\varrho_n(\varrho_\infty^{-1}(\Stab\,\Omega'))A_n^{-1}$; and every compact subset of $\Omega'$ lies in $\phi_n(\Omega')$ for large $n$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:ccB} we may assume $Y_n\to Y_\infty$ in $\Teich(\partial M)$. The map $j_{\varrho_n}=(F_n\circ\mathrm{dev}_n)/\pi_1M\colon M\to M_{\varrho_n}$ is an orientation-preserving homeomorphism inducing $\varrho_n$ (Corollary~\ref{cor:cctopology}(c)), so $[\varrho_n]\in\mathcal C$, and $\beta([\varrho_n])$ is the class of $Y_n$.

Let $T\colon Y_1\to Y_\infty$ be a quasiconformal map in the marking class. Lift its Beltrami coefficient to a $\Gamma_1$-invariant coefficient on $\Omega_1$, extend it by $0$ on $\Lambda_1$, and let $w$ be the normalized solution of the Beltrami equation~\cite{AB60}. Then $\varrho_\infty=w\varrho_1w^{-1}$ is faithful, discrete and convex co-compact, being a quasiconformal conjugate of $\varrho_1$~\cite{Marden74}; $w$ extends to an orientation-preserving equivariant homeomorphism $\mathrm{Ext}(w)$ of $\bar B^3$~\cite{Tukia85}, so $j_{\varrho_\infty}=\mathrm{Ext}(w)\circ j_{\varrho_1}$ shows $[\varrho_\infty]\in\mathcal C$; and $w$ descends to a conformal map from $Y_1$, with the Beltrami coefficient of $T$, to $\Omega_\infty/\varrho_\infty(\pi_1M)$, so $\beta([\varrho_\infty])$ is the class of $Y_\infty$. Next, let $T_n\colon Y_\infty\to Y_n$ be Teichm\"uller maps in the marking class, whose dilatations tend to $1$. Lift their Beltrami coefficients to $\Omega_\infty$, extend them by $0$ on $\Lambda_\infty$, and let $w_n$ be the normalized solutions; they converge to the identity uniformly on $\hat\C$~\cite{AB60}. As before, $\varrho'_n=w_n\varrho_\infty w_n^{-1}$ satisfies $[\varrho'_n]\in\mathcal C$, with $j_{\varrho'_n}=\mathrm{Ext}(w_n)\circ j_{\varrho_\infty}$, and $\beta([\varrho'_n])$ is the class of $Y_n$. By Theorem~\ref{thm:param}, $[\varrho'_n]=[\varrho_n]$: there are $A_n$ with $A_n\varrho_nA_n^{-1}=\varrho'_n$. Since $\varrho'_n(\gamma)=w_n\varrho_\infty(\gamma)w_n^{-1}\to\varrho_\infty(\gamma)$ uniformly on $\hat\C$, $A_n\varrho_nA_n^{-1}\to\varrho_\infty$, and we put $\phi_n=w_n$.

Then $A_n\Lambda_n=\phi_n(\Lambda_\infty)\to\Lambda_\infty$, and $\phi_n$ maps $\Omega_\infty$ onto $A_n\Omega_n$ and components onto components, with the stated stabilizers. Also $\phi_n^{-1}\to\mathrm{id}$ uniformly, and if $\sup|\phi_n^{-1}-\mathrm{id}|<\dist(C,\hat\C\setminus\Omega')$ for a compact $C\subset\Omega'$, then $\phi_n^{-1}(C)\subset\Omega'$.
\end{proof}

In Proposition~\ref{prop:B} the limit $\varrho_\infty$ came from Bers' theorem and properness of the conjugation action was needed; here $\varrho_\infty$ is constructed directly, and $A_n$ comes from injectivity. From now on we replace $\varrho_n$, $\mathrm{dev}_n$, $K_n$, $\Sigma_{n,j}$ and $\tilde\Phi_{n,j}$ by $A_n\varrho_nA_n^{-1}$, $A_n\circ\mathrm{dev}_n$, $A_nK_n$, $A_n\Sigma_{n,j}$ and $\tilde\Phi_{n,j}\circ A_n^{-1}$, and $\Omega_{n,j}$, $\Gamma_{n,j}$, $F_n$ and $\mathcal D_{n,j}$ accordingly. Thus $\varrho_n\to\varrho_\infty$, and $\phi_n$ conjugates $\varrho_\infty$ to $\varrho_n$. We write $\Gamma_\infty=\varrho_\infty(\pi_1M)$, with limit set $\Lambda_\infty$, domain of discontinuity $\Omega_\infty$ and convex hull $\CH_\infty$, and $\CC_\infty=\CH_\infty/\Gamma_\infty$.

\subsection{Identification of the limit}\label{sec:cclimit}
Let $\eps\le H$ be the constants of Propositions~\ref{prop:ccA} and~\ref{prop:ccC}. The group $\Gamma_\infty$ is torsion-free, non-elementary and convex co-compact, and $\phi_n$ maps each component of $\Omega_\infty$ onto a component of $\Omega_n$, equivariantly; so the quotient of each component by its stabilizer is a closed surface of genus at least two, and~\S\ref{sec:ccsets} applies to $\Gamma_\infty$. As in~\S\ref{sec:limit}, $\CH_n\to\CH_\infty$ on compact sets, and along a subsequence $K_n\to K_\infty$ with $N_\eps(\CH_\infty)\subset K_\infty\subset N_H(\CH_\infty)$; since $K_\infty$ is $\Gamma_\infty$-invariant, it is a $\Gamma_\infty$-convex set, and $Q_\infty=K_\infty/\Gamma_\infty$ is a compact convex submanifold of $\Hy^3/\Gamma_\infty$ containing $N_\eps(\CC_\infty)$. Let $F_\infty\colon K_\infty\to\Hy^3\cup\Omega_\infty$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c).

\begin{lemma}\label{lem:cclabels}
Fix $j$, and put $\pi^\circ_{n,j}=\tilde\Phi_{n,j}^{-1}(\tilde b_j)$.
\begin{enumerate}[label=(\alph*)]
\item If $\pi_n\in\Sigma_{n,j}$ and $\pi_n\to\pi$ in $\dS^3$, then $\pi$ is a supporting plane of $K_\infty$ with $\dist(\pi,\CH_\infty)\ge\eps$.
\item The planes $\pi^\circ_{n,j}$ lie in a compact subset of $\dS^3$; along a subsequence they converge to a plane $\pi^\circ_{\infty,j}$.
\item There is a unique component $\Omega_{\infty,j}$ of $\Omega_\infty$ with $\phi_n(\Omega_{\infty,j})=\Omega_{n,j}$ for all large $n$, and $\Stab_{\Gamma_\infty}(\Omega_{\infty,j})=\varrho_\infty(\Pi_j)=:\Gamma_{\infty,j}$.
\item In (a), $\pi\in\Sigma_{\infty,j}=\Sigma_{\Omega_{\infty,j}}(K_\infty)$; in particular $\pi^\circ_{\infty,j}\in\Sigma_{\infty,j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The part of the proof of Lemma~\ref{lem:limplanes} showing that $\pi$ touches $K_\infty$ relies only on $\CH_n\to\CH_\infty$, $\dist(\pi_n,\CH_n)\ge\eps$, the boundedness of the foot points, whose limit would otherwise lie in $\Lambda_\infty$ since $\conv(\Lambda_\infty)$ meets the sphere only in $\Lambda_\infty$, and Lemma~\ref{lem:speed}(b).

(b) The proof of Lemma~\ref{lem:base} applies, with generators $\gamma_1,\dots,\gamma_t$ of $\Pi_j$: we have\[d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\varrho_n(\gamma_i)\pi^\circ_{n,j})=\tilde d_{j,n}(\tilde b_j,\gamma_i\tilde b_j)\le C\]by Lemma~\ref{lem:kernelcover}; since $\varpi_{n,j}$ is $1$-Lipschitz, Lemma~\ref{lem:ccR}(a) gives $d(x_n,\varrho_n(\gamma_i)x_n)\le K_qC$ for $x_n=q(\pi^\circ_{n,j})$. If $x_n\to\xi\in\partial\Hy^3$ along a subsequence, then $\varrho_\infty(\gamma_i)\xi=\xi$ for all $i$, which is impossible, because $\varrho_\infty(\Pi_j)$ is isomorphic to $\Pi_j\cong\Gamma_{n,j}$, which is non-elementary by Lemma~\ref{lem:ccdual}(c), and torsion-free elementary Kleinian groups are abelian.

(c) By (a), (b) and Lemma~\ref{lem:sides}(a) for $K_\infty$, the open ideal disc of $U_{\pi^\circ_{\infty,j}}$ lies in a component $\Omega'$ of $\Omega_\infty$. A closed round disc $\Delta$ in it lies in $\partial_\infty U_{\pi^\circ_{n,j}}\subset\Omega_{n,j}$ for large $n$, since the oriented planes converge, and in $\phi_n(\Omega')$ for large $n$, by Lemma~\ref{lem:ccFQC}. Two components of $\Omega_n$ that meet coincide, so $\phi_n(\Omega')=\Omega_{n,j}$; uniqueness holds because $\phi_n$ is a bijection on components. The stabilizer is given by Lemma~\ref{lem:ccFQC}, since $\Stab_{\Gamma_n}(\Omega_{n,j})=\varrho_n(\Pi_j)$.

(d) The open ideal disc of $U_\pi$ lies in a component $\Omega''$, and a closed subdisc lies in $\partial_\infty U_{\pi_n}\subset\Omega_{n,j}$ and in $\phi_n(\Omega'')$ for large $n$; so $\phi_n(\Omega'')=\Omega_{n,j}=\phi_n(\Omega_{\infty,j})$ and $\Omega''=\Omega_{\infty,j}$.
\end{proof}

Labels of limit components cannot be read off stabilizers alone: in the quasi-Fuchsian case the two components of $\Omega_\infty$ have the same stabilizer. In Section~\ref{sec:limit} the labels were tracked by the separate Teichm\"uller maps of Lemma~\ref{lem:FQC}; here they are tracked through the base planes.

Lemmas~\ref{lem:unifchart}, \ref{lem:iota} and~\ref{lem:localiso} hold for each $j$, with $\Omega^+_\infty$, $\Omega^+_n$, $\Sigma^+_\infty$, $\Sigma^+_n$, $(\tilde S,\tilde d_{+,n})$, $(\tilde S,\tilde d_+)$, $\tilde\Phi^+_n$ and $\pi^\circ_n$ replaced by $\Omega_{\infty,j}$, $\Omega_{n,j}$, $\Sigma_{\infty,j}$, $\Sigma_{n,j}$, $(\tilde S_j,\tilde d_{j,n})$, $(\tilde S_j,\tilde d_j)$, $\tilde\Phi_{n,j}$ and $\pi^\circ_{n,j}$. The only external input of Lemma~\ref{lem:unifchart} is its part (a), $\bar B(0,1+4\eta)\subset g\Omega_{n,j}$ for large $n$; it holds because $g^{-1}\bar B(0,1+4\eta)$ is a compact subset of $\Omega_{\infty,j}$, hence of $\phi_n(\Omega_{\infty,j})=\Omega_{n,j}$ for large $n$ (Lemmas~\ref{lem:ccFQC} and~\ref{lem:cclabels}(c)); the rest of its proof is local and uses Lemma~\ref{lem:ccG}. In the proof of Lemma~\ref{lem:iota}, approximating sequences exist by Lemma~\ref{lem:unifchart}(b), independence of the sequence follows from Lemma~\ref{lem:Lstrong}, boundedness uses a path in the connected surface $\Sigma_{\infty,j}$ and Lemma~\ref{lem:cclabels}, and the comparison between $\tilde d_j$ and $\tilde d_{j,n}$ is Lemma~\ref{lem:kernelcover}. This gives a continuous map $\tilde\iota_j\colon\Sigma_{\infty,j}\to\tilde S_j$, $\tilde\iota_j(\pi')=\lim_n\tilde\Phi_{n,j}(\pi'_n)$ for any $\pi'_n\in\Sigma_{n,j}$ converging to $\pi'$, with $\tilde\iota_j(\varrho_\infty(\gamma)\pi')=\gamma\cdot\tilde\iota_j(\pi')$ for $\gamma\in\Pi_j$ (since $\varrho_n(\gamma)\pi'_n\in\Sigma_{n,j}$ converges to $\varrho_\infty(\gamma)\pi'$), $\tilde\iota_j(\pi^\circ_{\infty,j})=\tilde b_j$, and the chart convergence of Lemma~\ref{lem:iota}(iii). In the proof of Lemma~\ref{lem:localiso}, condition (2$'$) holds because $(\tilde S_j,\tilde d_j)$ is locally isometric to the closed surface $(S_j,d_j)$ of curvature at most $1$, and condition (3) uses Lemma~\ref{lem:kernelcover} and property (3). So every point of $\Sigma_{\infty,j}$ has a neighbourhood on which $\tilde\iota_j$ is distance-preserving.

\begin{lemma}\label{lem:ccdegree}
The map $\tilde\iota_j$ descends to an isometry $\bar\iota_j\colon X_{\infty,j}=\Sigma_{\infty,j}/\Gamma_{\infty,j}\to(S_j,d_j)$, and $\tilde\iota_j\colon\Sigma_{\infty,j}\to\tilde S_j$ is a $\varrho_\infty|_{\Pi_j}$-equivariant homeomorphism.
\end{lemma}

\begin{proof}
By the equivariance of $\tilde\iota_j$ and Lemma~\ref{lem:cclabels}(c), $\tilde\iota_j$ descends to a map $\bar\iota_j$, which is a local isometry by the local isometry property and Lemma~\ref{lem:ccdual}(b). As $X_{\infty,j}$ is compact and connected, $\bar\iota_j$ is a finite covering of some degree $m$. By Lemma~\ref{lem:ccdual}(b), $X_{\infty,j}$ is homeomorphic to $\Omega_{\infty,j}/\Gamma_{\infty,j}$, which $\phi_n$ maps homeomorphically onto $\Omega_{n,j}/\Gamma_{n,j}\cong S_j$; so $\chi(S_j)=\chi(X_{\infty,j})=m\,\chi(S_j)$, and $m=1$ since $g_j\ge2$. A bijective local isometry between compact length spaces is an isometry. If $\tilde\iota_j(\pi_1)=\tilde\iota_j(\pi_2)$, then $\pi_2=\varrho_\infty(\gamma)\pi_1$ with $\gamma\in\Pi_j$ fixing $\tilde\iota_j(\pi_1)$, so $\gamma=1$, as $\Pi_j$ acts freely on $\tilde S_j$; surjectivity follows from that of $\bar\iota_j$ and equivariance. So $\tilde\iota_j$ is a bijective local homeomorphism, hence a homeomorphism.
\end{proof}

If $S_j$ is incompressible, the argument of Lemma~\ref{lem:degree} also applies. If $S_j$ is compressible, equivariance does not determine the isotopy class of the boundary identification (\S\ref{sec:ccsets}); it is fixed by the next two lemmas. Let $E_n\colon\Sigma_{n,j}\to\Omega_{n,j}$ and $E_\infty\colon\Sigma_{\infty,j}\to\Omega_{\infty,j}$ be the homeomorphisms $\pi\mapsto e(q(\pi),\nu(\pi))$ of Lemma~\ref{lem:ccdual}(a).

\begin{lemma}\label{lem:endpoints}
If $\pi_n\in\Sigma_{n,j}$ converge to $\pi\in\Sigma_{\infty,j}$ in $\dS^3$, then $E_n(\pi_n)\to E_\infty(\pi)$.
\end{lemma}

\begin{proof}
The point $q_n=q(\pi_n)$ minimizes $-\langle\cdot,\pi_n\rangle=\sinh\dist(\cdot,\pi_n)$ on $\CH_n$. The foot points $q^{\pi_n}$ are bounded, by the proof of Lemma~\ref{lem:cclabels}(a), and $d(q_n,q^{\pi_n})=f(\pi_n)\le H$; so the $q_n$ are bounded. Let $q'\in\CH_\infty$ be a subsequential limit. For $x\in\CH_\infty$ choose $x_n\in\CH_n$ with $x_n\to x$; then $-\langle q_n,\pi_n\rangle\le-\langle x_n,\pi_n\rangle$ gives $-\langle q',\pi\rangle\le-\langle x,\pi\rangle$. The minimizer of $-\langle\cdot,\pi\rangle$ on $\CH_\infty$ is unique, since this function is positive by Lemma~\ref{lem:cclabels}(a) and equals its own second derivative along unit-speed geodesics; so $q_n\to q(\pi)$. Then $f(\pi_n)=\mathrm{arsinh}(-\langle q_n,\pi_n\rangle)\to f(\pi)$, $\nu(\pi_n)=(\pi_n-\sinh f(\pi_n)\,q_n)/\cosh f(\pi_n)\to\nu(\pi)$, and the endpoint map $T^1\Hy^3\to\hat\C$ is continuous.
\end{proof}

\begin{lemma}\label{lem:ccmark}
For large $n$, let $h_0=h_0^{(n)}\colon M\to Q_\infty$ be the homeomorphism induced by $\tilde h_0=F_\infty^{-1}\circ\mathrm{Ext}(\phi_n)^{-1}\circ F_n\circ\mathrm{dev}_n$, where $\mathrm{Ext}(\phi_n)$ is the equivariant extension of $\phi_n$ to $\bar B^3$~\cite{Tukia85}. Then $\tilde h_0(\tilde S_j)=\partial_{(j)}K_\infty:=F_\infty^{-1}(\Omega_{\infty,j})$, and $h_0|_{S_j}$ is homotopic, as a map $S_j\to\partial_{(j)}K_\infty/\Gamma_{\infty,j}$, to $\theta_j=(\bar\iota_j\circ G_j)^{-1}$, where $G_j$ is as in Definition~\ref{def:ccmarking}.
\end{lemma}

\begin{proof}
The first statement holds because $\tilde h_0$ maps $\tilde S_j$ to $\partial_{(j)}K_n$, then to $\Omega_{n,j}$, to $\phi_n^{-1}(\Omega_{n,j})=\Omega_{\infty,j}$ and to $\partial_{(j)}K_\infty$. Put $\tilde f_n=\phi_n^{-1}\circ E_n\circ\tilde\Phi_{n,j}^{-1}$ and $\tilde f_\infty=E_\infty\circ\tilde\iota_j^{-1}$. Both are $\varrho_\infty|_{\Pi_j}$-equivariant homeomorphisms $\tilde S_j\to\Omega_{\infty,j}$ (Lemma~\ref{lem:ccdegree}), and they descend to homeomorphisms $f_n,f_\infty$ from $S_j$ onto the closed hyperbolic surface $Y_{\infty,j}=\Omega_{\infty,j}/\Gamma_{\infty,j}$, with the quotient of the Poincar\'e metric.

Let $C\subset\tilde S_j$ be a compact set with $\Pi_j\cdot C=\tilde S_j$. We claim that $\sup_{y\in C}d_{\mathrm{sph}}(\tilde f_n(y),\tilde f_\infty(y))\to0$. Otherwise there are $y_n\to y$ in $C$, along a subsequence, with $d_{\mathrm{sph}}(\tilde f_n(y_n),\tilde f_\infty(y_n))\ge\eta'>0$. Put $\pi_n=\tilde\Phi_{n,j}^{-1}(y_n)$; then $d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\pi_n)=\tilde d_{j,n}(\tilde b_j,y_n)$ is bounded, so by Lemma~\ref{lem:ccR}(a) the points $q(\pi_n)$ stay within bounded distance of the bounded points $q(\pi^\circ_{n,j})$, and since $\pi_n$ meets $\bar B(q(\pi_n),H)$, a subsequence converges to some $\pi'$, which lies in $\Sigma_{\infty,j}$ by Lemma~\ref{lem:cclabels}(d). By definition $\tilde\iota_j(\pi')=\lim\tilde\Phi_{n,j}(\pi_n)=y$. By Lemma~\ref{lem:endpoints} and $\phi_n^{-1}\to\mathrm{id}$, $\tilde f_n(y_n)\to E_\infty(\pi')=\tilde f_\infty(y)$, while $\tilde f_\infty(y_n)\to\tilde f_\infty(y)$; a contradiction.

The compact set $\tilde f_\infty(C)\subset\Omega_{\infty,j}$ has a compact neighbourhood in $\Omega_{\infty,j}$ which contains $\tilde f_n(C)$ for large $n$, and on which the spherical and Poincar\'e metrics are uniformly equivalent. So $\sup_Cd_P(\tilde f_n,\tilde f_\infty)\to0$, and by equivariance the same holds on $\tilde S_j$. Hence $\sup_{S_j}d_{Y_{\infty,j}}(f_n,f_\infty)\to0$, and for large $n$, $f_n$ and $f_\infty$ are homotopic through shortest geodesics.

Let $\tilde G_j(z)=P_{f(q(z),\nu(z))}(q(z),\nu(z))$ for $z\in\partial_{(j)}K_\infty$, a lift of $G_j$. By Lemma~\ref{lem:ccG}, $(q,\nu)(\tilde G_j(z))=(q(z),\nu(z))$, so $E_\infty\circ\tilde G_j=F_\infty$ on $\partial_{(j)}K_\infty$, $\tilde f_\infty=F_\infty\circ\tilde G_j^{-1}\circ\tilde\iota_j^{-1}$, and $f_\infty=\bar F_\infty\circ\theta_j$, where $\bar F_\infty$ is induced by $F_\infty$. On the other hand, $\tilde f_n=\phi_n^{-1}\circ E_n\circ\mathrm{Gauss}_n\circ\mathrm{dev}_n\circ\tilde\imath_n^{-1}$ on $\tilde S_j$. By Lemma~\ref{lem:segment}(b), applied to the Gauss map, $E_n\circ\mathrm{Gauss}_n$ is $\Gamma_{n,j}$-equivariantly homotopic to $F_n$ on $\partial_{(j)}K_n$ through maps into $\Omega_{n,j}$, and $\tilde\imath_n$ is equivariantly homotopic to the identity. So $\tilde f_n$ is equivariantly homotopic to $\phi_n^{-1}\circ F_n\circ\mathrm{dev}_n=F_\infty\circ\tilde h_0$ on $\tilde S_j$, and $f_n$ is homotopic to $\bar F_\infty\circ h_0|_{S_j}$. Hence $\bar F_\infty\circ h_0|_{S_j}\simeq f_n\simeq f_\infty=\bar F_\infty\circ\theta_j$, and $h_0|_{S_j}\simeq\theta_j$.
\end{proof}

\begin{proposition}\label{prop:cctop}
There is an orientation-preserving homeomorphism $h\colon M\to Q_\infty$ with a $\varrho_\infty$-equivariant lift $\tilde h\colon\tilde M\to K_\infty$ such that, for every $j$, $\tilde h(\tilde S_j)=\partial_{(j)}K_\infty$ and $\bar\iota_j\circ G_j\circ h|_{S_j}=\mathrm{id}_{S_j}$. Moreover $h$ induces, via collars, a homeomorphism $\mathrm{int}\,M\to N_\infty=\Hy^3/\Gamma_\infty$ inducing $\varrho_\infty$.
\end{proposition}

\begin{proof}
Fix $n$ so large that Lemmas~\ref{lem:cclabels}(c) and~\ref{lem:ccmark} hold for every $j$, and let $h_0$ be as in Lemma~\ref{lem:ccmark}. Each factor of $\tilde h_0$ is an equivariant, orientation-preserving homeomorphism: $\mathrm{dev}_n$ onto $K_n$, $F_n$ and $F_\infty$ by Corollary~\ref{cor:cctopology}(c), and $\mathrm{Ext}(\phi_n)^{-1}$ from $\Hy^3\cup\Omega_n$ onto $\Hy^3\cup\Omega_\infty$. So $h_0$ is an orientation-preserving homeomorphism inducing $\varrho_\infty$.

By Lemma~\ref{lem:ccmark} and~\cite{Epstein66}, $\kappa_j=h_0^{-1}\circ\theta_j\colon S_j\to S_j$ is isotopic to the identity through homeomorphisms $\kappa_j^s$, with $\kappa_j^0=\mathrm{id}$ and $\kappa_j^1=\kappa_j$. Let $c\colon\partial M\times[0,1]\to M$ be a collar with $c(x,0)=x$, disjoint from the base point $b$, and define $\kappa\colon M\to M$ by $\kappa(c(x,s))=c(\kappa_j^{1-s}(x),s)$ for $x\in S_j$, and $\kappa=\mathrm{id}$ off the collar. Then $\kappa$ is a homeomorphism with $\kappa|_{S_j}=\kappa_j$, isotopic to the identity relative to the complement of the collar (replace $\kappa_j^{1-s}$ by $\kappa_j^{u(1-s)}$, $u\in[0,1]$); so $\kappa$ induces the identity on $\pi_1(M,b)$, and lifting the isotopy gives a lift $\tilde\kappa$ preserving each $\tilde S_j$. Put $h=h_0\circ\kappa$ and $\tilde h=\tilde h_0\circ\tilde\kappa$. Then $\tilde h$ is $\varrho_\infty$-equivariant, $\tilde h(\tilde S_j)=\partial_{(j)}K_\infty$, and $h|_{S_j}=\theta_j$.

By Lemma~\ref{lem:normalrays}(a) and Corollary~\ref{cor:cctopology}(a), the map $\partial K_\infty\times[0,\infty)\to\Hy^3\setminus\mathrm{int}\,K_\infty$, $(z,s)\mapsto\exp_{q(z)}((d(z,\CH_\infty)+s)\,\nu(z))$, is a $\Gamma_\infty$-equivariant homeomorphism; so $N_\infty\cong Q_\infty\cup_\partial(\partial Q_\infty\times[0,\infty))$. Likewise $\mathrm{int}\,M\cong M\cup_\partial(\partial M\times[0,\infty))$, and $h\cup(h|_{\partial M}\times\mathrm{id})$ is the required homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~1]
Let $d_{j,n}$, $g_n$ and $\varrho_n$ be as in~\S\ref{sec:ccsetting}. By Propositions~\ref{prop:ccA}, \ref{prop:ccC} and~\ref{prop:ccB} and Lemma~\ref{lem:ccFQC}, after conjugation and passing to a subsequence, $\varrho_n\to\varrho_\infty$ with $\Gamma_\infty=\varrho_\infty(\pi_1M)$ convex co-compact, and $K_n\to K_\infty$, a $\Gamma_\infty$-convex set (\S\ref{sec:cclimit}). Put $N=\Hy^3/\Gamma_\infty$ and $Q=Q_\infty=K_\infty/\Gamma_\infty$, a compact convex submanifold of $N$ containing $N_\eps(\CC_\infty)$, hence the convex core in its interior, and let $h\colon M\to Q$ be the homeomorphism of Proposition~\ref{prop:cctop}; it extends, via collars, to a homeomorphism $\mathrm{int}\,M\to N$. For each $j$, $\bar\iota_j$ is an isometry from the dual metric $X_{\infty,j}$ of $h(S_j)$ onto $(S_j,d_j)$ (Lemma~\ref{lem:ccdegree}), and $\bar\iota_j\circ G_j\circ h|_{S_j}=\mathrm{id}$, so $\bar\iota_j$ is in the marking class of $h$.
\end{proof}

For $M=S\times[0,1]$ the proof reduces to that of Sections~\ref{sec:qf} and~\ref{sec:limit}: Theorem~\ref{thm:param} is the injectivity half of Bers' theorem in this case, Lemma~\ref{lem:Pc} is vacuous, and for every incompressible component the homotopy of Lemma~\ref{lem:ccmark} may be taken to be the equivariant geodesic homotopy of the Poincar\'e metric of the simply connected domain $\Omega_{\infty,j}$.

\subsection{Smooth data}\label{sec:ccreg}
\begin{proof}[Proof of Theorem~2(e)]
Let $N=\Hy^3/\Gamma$ and $Q$ be as in Theorem~2(e). The group $\Gamma$ is torsion-free, and it is non-elementary: otherwise $\CH$ would be empty or a geodesic, so $\partial Q$ would be empty or a torus. The preimage $K\subset\Hy^3$ of $Q$ is a $\Gamma$-convex set (\S\ref{sec:ccsets}), and the boundary component in question is $\partial_\alpha K/\Gamma_\alpha\cong\Omega_\alpha/\Gamma_\alpha$ for some component $\Omega_\alpha$ of $\Omega$ (Corollary~\ref{cor:cctopology}(d)), which is compact. Indeed, $\Omega/\Gamma$ is compact if $\Gamma$ is convex co-compact, and also if $\Gamma$ is geometrically finite without rank-one cusps, since $(\Hy^3\cup\Omega)/\Gamma$ is then the union of a compact submanifold and solid cusp tori, which are quotients of open horoballs~\cite[Proposition~4.2 and \S\S2.5--2.6]{Marden74}; Marden's hypothesis, a finite-sided fundamental polyhedron, is equivalent to geometric finiteness~\cite[\S2]{Can10}, \cite[\S3]{Can10b}. So \S\ref{sec:ccsets} applies to $\Omega_\alpha$, the dual metric of $\partial_\alpha K/\Gamma_\alpha$ is $X_\alpha$, and we fix an isometry $\psi\colon X_\alpha\to(S,d)$. Since $S$ is compact and $K_d<1$ is continuous, $-\Lambda_0\le K_d\le1-\lambda_0$ for some $\Lambda_0$ and $\lambda_0>0$.

Let $z\in\partial_\alpha K$, and let $\pi$ be a supporting plane of $K$ at $z$; then $\pi\in\Sigma_\alpha$ by Lemma~\ref{lem:sides}(c). Let $g$ be an isometry with $g\pi=\partial D(0,1)$ and $U_{g\pi}=D(0,1)$. By Lemma~\ref{lem:sides}(a), the closed ideal disc of $U_\pi$ misses $\Lambda$, so it lies in $\Omega_\alpha$, and $\bar B(0,1+4\eta)\subset g\Omega_\alpha$ for some $\eta\in(0,\frac18]$. With this $\eta$ and $t_1$ as in Lemma~\ref{lem:qfchart}, Lemma~\ref{lem:ccG} (Lemma~\ref{lem:qfchart}(b)--(f)) shows that $(gK,B(0,\eta),t_1)$ is a dome chart whose lower chart is $g\,\ch$, where $\ch$ is a homeomorphism of $B(0,\eta)$ onto an open neighbourhood of $\pi$ in $\Sigma_\alpha$ with $\ch(0)=\pi$; by Lemma~\ref{lem:loc}, the chart metric $\delta$ agrees with $d_{\Sigma_\alpha}$, through $\ch$, on small balls of a smaller disc $U$. The covering $\Sigma_\alpha\to X_\alpha$ is an isometry on small balls (Lemma~\ref{lem:ccdual}(b)); so the composition $\psi_U\colon U\to(S,d)$ of $\ch$, this covering and $\psi$ preserves distances on small balls. This is hypothesis~(H) of Section~\ref{sec:reg}, and Theorem~\ref{thm:Cinfty} shows that the touching set $T(U)$, which contains $gz$ since $g\pi=\partial D(0,1)$ touches $gK$ at $gz$, is an open subset of $\partial(gK)$ and a $C^\infty$ strictly convex surface, whose third fundamental form is isometric to $d$ through the local $C^\infty$ diffeomorphism $\psi_U$. So $\partial_\alpha K$ is a $C^\infty$ surface with positive definite second fundamental form. Its dual metric is its third fundamental form, since the Gauss map is a bijection of $\partial_\alpha K$ onto $\Sigma_\alpha$, by Lemma~\ref{lem:sides}(c) and strict convexity, as for quasi-Fuchsian convex sets in~\S\ref{sec:qfsets}. Finally, $\psi$, composed with the Gauss map, is given locally by the maps $\psi_U$; so it is a $C^\infty$ isometry.
\end{proof}

The proof rests on the dome charts of Lemma~\ref{lem:ccG} and the local isometry property of the covering $\Sigma_\alpha\to X_\alpha$ alone, so it applies to compressible boundary components as well. By Lemma~\ref{lem:segment}(b), the Gauss map is $\Gamma_\alpha$-equivariantly homotopic to $\tilde G_\alpha$, so in the situation of Definition~\ref{def:ccmarking} or of Theorem~6, if $\psi$ is in the marking class of $h$, then $\psi\circ\mathrm{Gauss}\circ h|_{S_j}$ is homotopic, hence isotopic~\cite{Epstein66}, to the identity of $S_j$: the $C^\infty$ isometry $\psi\circ\mathrm{Gauss}$ is again in the marking class of $h$, in the sense of Definition~\ref{def:ccmarking}.
\section{Geometrically finite manifolds}\label{sec:gf}

In this section we prove Theorem~6 and Corollary~7. Let $M$ be as in Theorem~6: $\partial M=T_1\sqcup\dots\sqcup T_k\sqcup\partial_0M$ with $k\ge1$, the $T_i$ are tori, $\partial_0M=S_1\sqcup\dots\sqcup S_r$ has components of genera $g_j\ge2$, and $\mathrm{int}\,M$ carries a minimally parabolic geometrically finite hyperbolic structure in the sense of~\cite[\S2.4]{FPS22b}: a geometrically finite structure whose maximal parabolic subgroups are exactly the conjugates of the images of the $\pi_1T_i$. We call such structures \emph{admissible}; all their cusps have rank two. Put $T=T_1\cup\dots\cup T_k$ and $M^\circ=M\setminus T$. We keep the notation $S_j$, $d_j$, $\tilde S_j$, $\Pi_j$ and $\mathcal N_j$ of~\S\ref{sec:ccsets}, and the terms \emph{contractible in $M$} and \emph{compressible} defined there; thus $\tilde S_j\to S_j$ is the covering associated with $\mathcal N_j=\ker(\pi_1S_j\to\pi_1M)$.

The strategy is to fill the cusps, apply the compactness argument of Section~\ref{sec:cc} to the filled manifolds, which are convex co-compact, and pass to the limit, using the strong convergence of the fillings to an admissible structure on $\mathrm{int}\,M$. The slopes are arbitrary, so a component $S_j$ may be compressible in the filled manifolds even if it is incompressible in $M$, and the coverings of $S_j$ associated with the filled manifolds change with the filling.

\subsection{Dehn filling}\label{sec:gffill}
Fix a basis of $H_1(T_i)$ for each $i$. A \emph{slope} on $T_i$ is the isotopy class of an essential simple closed curve; a sequence of tuples $s_n=(s_n^1,\dots,s_n^k)$ \emph{tends to infinity} if each $s_n^i$ leaves every finite set of slopes. We fix such a sequence; in this section no other condition is imposed on the slopes. Let $M_n^{(i)}=M(s_n^1,\dots,s_n^i)$ be obtained by gluing solid tori to $T_1,\dots,T_i$ so that $s_n^l$ bounds a meridian disc, and $M_n=M_n^{(k)}$. Then $M\subset M_n^{(i)}$, $\partial M_n=\partial_0M$, and $\mathrm{int}\,M_n^{(i)}$ minus the cores of the solid tori is homeomorphic to $\mathrm{int}\,M$. Let $q_n\colon\pi_1M\to\pi_1M_n$ be induced by the inclusion; it is surjective, with kernel normally generated by the $s_n^i$.

If $\partial_0M$ is incompressible in $M$, the slopes can be chosen so that it stays incompressible in the fillings. The main line of this section works with arbitrary slopes; this choice serves to simplify the coverings of the $S_j$ associated with the fillings, and it rests on the following two results. Let $X$ be a compact orientable $3$-manifold, $T'$ a torus component of $\partial X$, and $S'\subset\partial X\setminus T'$ a surface incompressible in $X$. (In~\cite{Wu92,CGLS87} a surface is incompressible if it has no compressing disc; for boundary surfaces of positive genus this is equivalent, by the loop theorem, to $\pi_1$-injectivity, the sense used in~\S\ref{sec:ccsets} and in~\cite[\S2.4]{Brm11}.) For a slope $\gamma$ on $T'$, let $X(\gamma)$ be the Dehn filling of $X$ along $\gamma$, and let $\Delta$ denote the minimal geometric intersection number of slopes. If $X$ contains no incompressible annulus with one boundary component in $S'$ and the other in $T'$, then there are at most three slopes $\gamma$ such that $S'$ compresses in $X(\gamma)$~\cite[Theorem~1]{Wu92}. If $X$ is irreducible, $X\not\cong T^2\times[0,1]$, and $X$ contains such an annulus, then its boundary curve in $T'$, which is not null-homotopic, has a slope $\gamma_0$, and $S'$ is incompressible in $X(\gamma)$ whenever $\Delta(\gamma,\gamma_0)>1$~\cite[Theorem~2.4.3(b)]{CGLS87}. Both results are needed, since $M$ may contain incompressible annuli joining $\partial_0M$ to a torus $T_i$; in an admissible structure their cores are accidental parabolic elements of the subgroups corresponding to the $\Pi_j$.

\begin{lemma}\label{lem:slopes}
If $\partial_0M$ is incompressible in $M$, there are tuples of slopes $s_n$ tending to infinity such that, for all large $n$ and $1\le i\le k$, $\partial_0M$ is incompressible in $M_n^{(i)}$.
\end{lemma}

\begin{proof}
Fix an admissible structure $\zeta_0$ and disjoint horocusps $\mathcal H_1,\dots,\mathcal H_k$ of $\zeta_0$ at $T_1,\dots,T_k$. We choose $s_n^i$ by induction on $i$. Suppose that $s_n^1,\dots,s_n^{i-1}$ have been chosen, tend to infinity, and that $\partial_0M$ is incompressible in $M_n^{(i-1)}$ for $n\ge n_{i-1}$ (for $i=1$, $M_n^{(0)}=M$ and $n_0=1$). For large $n$ the geodesic representatives of $s_n^1,\dots,s_n^{i-1}$ on $\partial\mathcal H_1,\dots,\partial\mathcal H_{i-1}$ have length greater than $6$, so by the $6$-theorem for pared manifolds~\cite[Theorem~3.1]{FPS22b}, $(M_n^{(i-1)},T_i\cup\dots\cup T_k)$ is a pared manifold; in particular $M_n^{(i-1)}$ is irreducible. For $i=1$ this holds because $\mathrm{int}\,M$ is hyperbolic. Also $M_n^{(i-1)}\not\cong T^2\times[0,1]$, since $\partial_0M\ne\emptyset$. Fix $n\ge n_{i-1}$ so large that these properties hold. By the two results above, applied to $X=M_n^{(i-1)}$, $T'=T_i$ and $S'=S_j$, for each $j$ the set of slopes $\gamma$ on $T_i$ for which $S_j$ compresses in $M_n^{(i-1)}(\gamma)$ either has at most three elements, or is contained in $\{\gamma:\Delta(\gamma,\gamma_j)\le1\}$ for some slope $\gamma_j$, which depends on $n$; and $\partial_0M$ compresses if and only if some $S_j$ does. The complement of the union of these sets contains slopes of arbitrarily large norm in $H_1(T_i)$: if $(\gamma_0,\beta)$ is a basis of $H_1(T_i)$, chosen for this $n$, with $\gamma_0$ one of the $\gamma_j$ if there are any, then the slopes $x\gamma_0+2\beta$ with $x$ odd satisfy $\Delta(x\gamma_0+2\beta,\gamma_0)=2$, and for $|x|$ large they avoid the finite sets and satisfy $\Delta\ge2$ with every $\gamma_j\ne\gamma_0$. We choose $s_n^i$ in this complement, of norm at least $n$; for the finitely many other $n$ we choose $s_n^i$ arbitrarily, of norm at least $n$. Then $s_n^i$ tends to infinity, and $\partial_0M$ is incompressible in $M_n^{(i)}=M_n^{(i-1)}(s_n^i)$ for large $n$.
\end{proof}

For such slopes and large $n$, each $S_j$ is incompressible in $M_n$, so the covering $p_n$ of~\S\ref{sec:gfB1} is a homeomorphism, and $q_n$ is injective on $\Pi_j$.

Until the end of the proof of Proposition~\ref{prop:fillingc} below, $N$ is a compact connected oriented $3$-manifold with $\partial N=P\sqcup\partial_0N$, where $P$ is a possibly empty union of tori and $\partial_0N\ne\emptyset$ has components of genus at least two, compressible or not, and $N^\circ=N\setminus P$. Teichm\"uller spaces are spaces of conformal structures on fixed surfaces up to isotopy, and $\Mod_0(N)$ is the group of orientation-preserving homeomorphisms of $N$ homotopic to the identity, up to isotopy through homeomorphisms, as in Theorem~\ref{thm:param}.

\begin{definition}\label{def:gfstructure}
A \emph{geometrically finite structure on $(N,P)$} is a complete hyperbolic metric $g$ on $\mathrm{int}\,N$, with orientation-preserving developing maps, such that:
\begin{enumerate}[label=(\alph*)]
\item $g$ is geometrically finite, and the maximal parabolic subgroups of its holonomy $\rho_g\colon\pi_1N\to\PSL$ are exactly the conjugates of the images of the fundamental groups of the components of $P$;
\item the end of $\mathrm{int}\,N$ at each component $P_i$ of $P$ has a neighbourhood which is a horocusp, the quotient of an open horoball by its stabilizer, which is conjugate to $\rho_g(\pi_1P_i)$;
\item $N^\circ$ has an atlas of charts into $\Hy^3\cup\hat\C$ whose transition maps are restrictions of elements of $\PSL$, which on $\mathrm{int}\,N$ defines the metric $g$ and on $\partial_0N$ is the atlas of a conformal structure $c_g$.
\end{enumerate}
The point $c_g\in\Teich(\partial_0N)$ is the \emph{marked conformal boundary} of $g$.
\end{definition}

This is the framework of~\cite[\S6]{BB04}, \cite[\S3]{Mag12} and~\cite[\S2.5]{Brm11}. Pulling $g$ back by a diffeomorphism of $N^\circ$ isotopic to the identity changes neither $\rho_g$, up to conjugation, nor $c_g$. For $(N,P)=(M,T)$, condition~(a) says that $g$ is admissible. Conversely, every admissible structure $\zeta$ is isometric to a geometrically finite structure on $(M,T)$: if $\Gamma_\zeta$ is the image of its holonomy $\varrho_\zeta$, there is an orientation-preserving homeomorphism $h\colon M^\circ\to(\Hy^3\cup\Omega(\Gamma_\zeta))/\Gamma_\zeta$ inducing $\varrho_\zeta$ and carrying the end at each $T_i$ onto a cusp~\cite{Marden74}, and the pull-back by $h$ of the hyperbolic metric, with the charts given by $h$, is such a structure.

\begin{lemma}\label{lem:gfmarking}
Let $g$ be a geometrically finite structure on $(N,P)$, with holonomy $\rho$ and image $\Gamma$. The developing map of the atlas of Definition~\ref{def:gfstructure}(c) is a $\rho$-equivariant homeomorphism from the universal covering of $N^\circ$ onto $\Hy^3\cup\Omega(\Gamma)$. It induces a homeomorphism $j_g\colon N^\circ\to\bar N_g=(\Hy^3\cup\Omega(\Gamma))/\Gamma$ which induces $\rho$ up to conjugation, maps $\mathrm{int}\,N$ isometrically onto $\Hy^3/\Gamma$, and restricts to a biholomorphism from $(\partial_0N,c_g)$ onto $\Omega(\Gamma)/\Gamma$.
\end{lemma}

\begin{proof}
Let $\tilde N^\circ$ be the universal covering of $N^\circ$; since the inclusion $\mathrm{int}\,N\subset N^\circ$ is a homotopy equivalence, the interior of $\tilde N^\circ$ is the universal covering of $\mathrm{int}\,N$. An element of $\PSL$ is determined by its restriction to any nonempty open subset of $\Hy^3$, and every chart domain meets $\mathrm{int}\,N$; so analytic continuation of the charts gives a $\rho$-equivariant local homeomorphism $D\colon\tilde N^\circ\to\Hy^3\cup\hat\C$, which maps $\partial\tilde N^\circ$ into $\hat\C$ and is, on the interior, the developing map of the complete metric $g$, an isometry onto $\Hy^3$. If two points $x\ne y$ of $\partial\tilde N^\circ$ had the same image $\xi$, disjoint chart neighbourhoods of $x$ and $y$ would be mapped onto neighbourhoods of $\xi$, which meet in $\Hy^3$, contradicting injectivity on the interior. So $D$ is a homeomorphism onto the open set $\Hy^3\cup D(\partial\tilde N^\circ)$. The set $D(\partial\tilde N^\circ)\subset\hat\C$ is open and $\Gamma$-invariant, and $\Gamma$ acts on it properly discontinuously, as $\pi_1N$ does on $\partial\tilde N^\circ$; so $D(\partial\tilde N^\circ)\subset\Omega(\Gamma)$, and $D$ induces a homeomorphism $j_g$ from $N^\circ$ onto the open subset $(\Hy^3\cup D(\partial\tilde N^\circ))/\Gamma$ of $\bar N_g$.

Conversely, let $z\in\Omega(\Gamma)$, let $\tilde r$ be a geodesic ray in $\Hy^3$ ending at $z$, and let $r$ be its projection to $\Hy^3/\Gamma$. Then $r(t)\to[z]$ in $\bar N_g$ as $t\to\infty$, so the path $x_t=j_g^{-1}(r(t))$ leaves every compact subset of $\mathrm{int}\,N$, and its tail lies in a neighbourhood of one end. If this were the end at a component of $P$, then by Definition~\ref{def:gfstructure}(b) the tail of $\tilde r$ would lie in the preimage of an embedded horocusp, a disjoint union of open horoballs, hence in one of them, and $\tilde r$ would end at its centre, a parabolic fixed point, which lies in $\Lambda(\Gamma)$. So it is the end at a component $S$ of $\partial_0N$: in a collar $S\times[0,1)$ of $S$ in $N^\circ$ we have $x_t=(y_t,\sigma_t)$ with $\sigma_t\to0$, and along a sequence $t_m\to\infty$, $y_{t_m}\to y$. Then $r(t_m)\to j_g(y,0)$, and $[z]=j_g(y,0)$, since $\bar N_g$ is Hausdorff; as $D(\partial\tilde N^\circ)$ is $\Gamma$-invariant, $z\in D(\partial\tilde N^\circ)$. Hence $D(\partial\tilde N^\circ)=\Omega(\Gamma)$. The map $j_g$ induces $\rho$ by equivariance, it is an isometry on $\mathrm{int}\,N$, and on $\partial_0N$ it is given by the charts of $c_g$.
\end{proof}

\begin{lemma}\label{lem:gfunique}
Let $g$ and $g'$ be geometrically finite structures on $(N,P)$ whose marked conformal boundaries have the same image in $\Teich(\partial_0N)/\Mod_0(N)$. Then there is an isometry $\iota\colon(\mathrm{int}\,N,g)\to(\mathrm{int}\,N,g')$ homotopic to the identity. For every $\eps>0$ less than a Margulis constant, $\iota$ maps the $\eps$-thin part of the cusp of $g$ at each component of $P$ onto the $\eps$-thin part of the cusp of $g'$ at this component.
\end{lemma}

\begin{proof}
If $P=\emptyset$, the holonomies are conjugate by Theorem~\ref{thm:param}, applied with the homeomorphisms of Lemma~\ref{lem:gfmarking}. In general we use the same parametrization, which allows torus boundary components~\cite[\S3, Theorem~3.1 and p.~5]{Can10b}. The manifold $N$ is irreducible, since $\mathrm{int}\,N$ has universal covering $\Hy^3$ and every sphere in $N$ can be pushed into $\mathrm{int}\,N$. It is atoroidal in the sense of~\cite[\S3]{Can10b}: $\rho_g$ maps every subgroup of $\pi_1N$ isomorphic to $\mathbb Z^2$ to a parabolic subgroup of a torsion-free Kleinian group, hence into a maximal parabolic subgroup, a conjugate of the image of $\pi_1P_i$ for some $i$. The holonomies $\rho_g$ and $\rho_{g'}$ are geometrically finite, and each of their parabolic elements lies in a free abelian subgroup of rank two, so they lie in the interior of $AH(N)$ (Marden and Sullivan, see~\cite[\S3]{Can10b}). By Lemma~\ref{lem:gfmarking}, $j_g^{-1}$ and $j_{g'}^{-1}$ are orientation-preserving homeomorphisms from the Kleinian manifolds onto $N^\circ$ which induce the identity of $\pi_1N$ up to conjugation. So, in the parametrization of~\cite[Theorem~3.1]{Can10b}, both holonomies lie in the component labelled by $N$ with the identity marking, and they are mapped to the classes of $c_g$ and $c_{g'}$ in $\Teich(\partial_0N)/\Mod_0(N)$. This map is injective~\cite[p.~5]{Can10b}, see also~\cite[Theorem~11.1]{Can10} and~\cite[Theorem~2.7]{FPS22b}; so $\rho_{g'}=A\rho_gA^{-1}$ for some $A\in\PSL$. If $D$ and $D'$ are the developing maps of $g$ and $g'$ on the universal covering of $\mathrm{int}\,N$, then $D'^{-1}\circ A\circ D$ commutes with the deck transformations and induces an isometry $\iota$ which induces the identity of $\pi_1N$ up to conjugation; $\iota$ is homotopic to the identity, since $\mathrm{int}\,N$ is aspherical. It maps the cusp of $g$ whose parabolic group is conjugate to $\rho_g(\pi_1P_i)$ onto the cusp of $g'$ whose parabolic group is conjugate to $\rho_{g'}(\pi_1P_i)$, and $\eps$-thin parts onto $\eps$-thin parts.
\end{proof}

Let $\gamma\subset\mathrm{int}\,N$ be a simple closed curve, $W$ an open tubular neighbourhood of $\gamma$, $\hat N=N\setminus W$, $\hat P=P\cup\partial W$, and $\beta$ a meridian slope on $\partial W$; thus $\partial_0\hat N=\partial_0N$. The \emph{normalized length} of a slope in a rank-two cusp is its length on a horospherical torus divided by the square root of the area of the torus. Let $\hat Z$ be a geometrically finite structure on $(\hat N,\hat P)$, and $Z$ one on $(N,P)$ in which $\gamma$ is a closed geodesic. Then $Z$ is the \emph{$\beta$-filling} of $\hat Z$ if the inclusion $\mathrm{int}\,\hat N\subset\mathrm{int}\,N$ extends to a conformal map between the conformal boundaries~\cite[p.~7]{Brm11}, that is, if $c_Z=c_{\hat Z}$ in $\Teich(\partial_0N)$; maps in the homotopy class of this inclusion are called \emph{filling maps}~\cite[\S\S2.5 and~3.1]{Brm11}. Hyperbolic Dehn filling of geometrically finite manifolds goes back to Bonahon and Otal~\cite{BO88} and Comar~\cite{Com96}; effective versions in finite volume are due to Hodgson and Kerckhoff~\cite{HK05}, and in the geometrically finite case to Magid~\cite[\S4]{Mag12}. We use Magid's filling theorem, which is stated for geometrically finite manifolds without rank-one cusps, with no condition on the boundary.

\begin{theorem}[{\cite[Theorem~1.2(i),(iii)]{Mag12}}]\label{lem:corelength}
There is a constant $K_{\mathrm M}\ge4\sqrt2\,\pi$ with the following property. If $\hat Z$ is a geometrically finite structure on $(\hat N,\hat P)$ in which $\beta$ has normalized length $L\ge K_{\mathrm M}$, then the $\beta$-filling $Z$ of $\hat Z$ exists: $Z$ is a geometrically finite structure on $(N,P)$ with $c_Z=c_{\hat Z}$, in which $\gamma$ is a closed geodesic of length at most $2\pi/(L^2-4(2\pi)^2)$.
\end{theorem}

Here $K_{\mathrm M}$ is the constant of~\cite[Theorem~1.2]{Mag12} for fixed values of its parameters $J$ and $\eps$. What we quote from~\cite[Theorem~1.2(i),(iii)]{Mag12} is the existence of the filling, with the same conformal boundary as $\hat Z$, and the bound on the length of the geodesic representative of the core of the solid torus. That this geodesic is $\gamma$ itself, and that $c_Z=c_{\hat Z}$ holds in $\Teich(\partial_0N)$, are justified here: the filled structure is the endpoint of a family of geometrically finite cone-metrics on $\mathrm{int}\,N$, singular along $\gamma$, whose cone angle increases from $0$ at $\hat Z$ to $2\pi$, and along which the conformal structure on $\partial_0N$ is fixed~\cite[\S4.3 and Lemma~4.6]{Mag12}, and Lemma~\ref{lem:bromcont} below, with the pull-back by the isometries it provides, which are conformal at infinity, keeps this conformal structure fixed as a point of $\Teich(\partial_0N)$.

When $\partial_0N$ is incompressible in $N$, as it is for the manifolds $M_n^{(i)}$ if $\partial_0M$ is incompressible in $M$ and the slopes are chosen as in Lemma~\ref{lem:slopes}, the following lemma gives an alternative derivation of the existence of $Z$ and of a bound on the length of $\gamma$, from~\cite{FPS22b} and~\cite[Corollary~6.13]{FPS22a}, with explicit constants for links. It can replace Theorem~\ref{lem:corelength} in the proof of Proposition~\ref{prop:fillingc}(a) below, with $\Theta^2>\max\{244.8,\,115.12+2\pi/\min(\ell,\ell_0)\}$.

\begin{lemma}\label{lem:corelengthalt}
Let $N$, $W$, $\hat N$ and $\hat P$ be as above, except that $\gamma=\gamma_1\cup\dots\cup\gamma_c$ may be a link, with $W=W_1\cup\dots\cup W_c$ and $\beta=(\beta_1,\dots,\beta_c)$, where $\beta_i$ is a meridian slope on $\partial W_i$; $\beta$-fillings are defined as above. Suppose that $\partial_0N$ is incompressible in $N$. Let $\hat Z$ be a geometrically finite structure on $(\hat N,\hat P)$, and let $L$ be the total normalized length of $\beta$ in $\hat Z$, given by $L^{-2}=\sum_iL_{\hat Z}(\beta_i)^{-2}$~\cite[(1.1)]{FPS22b}, where $L_{\hat Z}(\beta_i)$ is the normalized length of $\beta_i$. If $L^2>244.8$, then the $\beta$-filling $Z$ of $\hat Z$ exists and is unique up to isometries isotopic to the identity, it is geometrically finite with rank-two cusps exactly at the components of $P$, and the total length of the geodesic link $\gamma$ in $Z$ is at most $2\pi/(L^2-115.12)$.
\end{lemma}

\begin{proof}
We follow~\cite[\S7]{FPS22b}, whose $(M,P,\Sigma,Z,Y)$ are our $(N,P,\gamma,\hat Z,Z)$. The pared manifold of $\hat Z$ is $(\hat N,P\cup\partial W)$~\cite[Corollary~2.4]{FPS22b}, and $\hat Z$ has infinite volume, since $\partial_0N\ne\emptyset$. Since $L^2>230.1$, \cite[Theorem~7.2]{FPS22b} shows that $(N,P)$ is a pared manifold carrying a hyperbolic structure $Z$ with the same end invariants as $\hat Z$, that is, with the same marked conformal boundary on the common free sides $\partial_0N$~\cite[\S2.3 and proof of Theorem~3.1]{FPS22b}. In our geometrically finite case $Z$ is the Ahlfors--Bers structure with this conformal boundary~\cite[Theorem~2.7]{FPS22b}, which is geometrically finite with rank-two cusps exactly at the components of $P$. By~\cite[Theorem~7.2(4)]{FPS22b}, $\gamma$ is isotopic to a geodesic link in $Z$; after pulling $Z$ back by a diffeomorphism of $\mathrm{int}\,N$ with compact support isotopic to the identity, we may assume that $\gamma$ itself is this geodesic link, and this changes neither the marked conformal boundary nor the holonomy. So $Z$ is a $\beta$-filling of $\hat Z$. Every $\beta$-filling of $\hat Z$ is geometrically finite and minimally parabolic, since its conformal boundary is the closed surface $\partial_0N$: it has no rank-one cusps, and all its ends are geometrically finite. Since $\partial_0N$ is incompressible, the Ahlfors--Bers parametrization~\cite[Theorem~2.3]{Brm11} shows that any two $\beta$-fillings of $\hat Z$ differ by an isometry homotopic to the identity, hence isotopic to it, as $\mathrm{Mod}_0(N)$ is trivial~\cite[p.~24]{Can10}.

By~\cite[Theorem~7.2(1),(3)--(5) and Theorem~7.1(1)]{FPS22b}, for large $m$ there are geometrically finite structures $\hat Z_m$ on $\mathrm{int}\,\hat N$ and $Z_m$ on $\mathrm{int}\,N$ (their $W_m$ and $V_m$), whose conformal boundaries carry a common circle packing and whose holonomies converge strongly to those of $\hat Z$ and $Z$, such that: the double-doubles $\mathrm{DD}(\hat Z_m^\circ)$ and $\mathrm{DD}(Z_m^\circ)$ of the scooped manifolds~\cite[Definition~2.16]{FPS22b} are finite-volume hyperbolic manifolds; $\gamma$ is isotopic to a geodesic link $\gamma_m\subset Z_m^\circ\subset Z_m$; $\mathrm{DD}(Z_m^\circ)$ contains the geodesic link $\mathrm{DD}(\gamma_m)$, made of four isometric copies of $\gamma_m$, so its total length is $4\,\mathrm{len}_{Z_m}(\gamma_m)$; and $\mathrm{DD}(Z_m^\circ)\setminus\mathrm{DD}(\gamma_m)\cong\mathrm{DD}(\hat Z_m^\circ)$. We also use two facts from~\cite{FPS22b}. First, the homeomorphism $\mathrm{DD}(\hat Z_m^\circ)\cong\mathrm{DD}(Z_m^\circ)\setminus\mathrm{DD}(\gamma_m)$ carries the tuple $\mathrm{DD}(\beta)$, made of four copies of each $\beta_i$, to the meridians of $\mathrm{DD}(\gamma_m)$, since $\partial\hat Z_m^\circ$ and $\partial Z_m^\circ$ carry the same pattern of red and blue faces~\cite[pp.~28 and~30, proof of Theorem~7.2(5)]{FPS22b}. Second, $L_{\hat Z_m}(\beta_i)\to L_{\hat Z}(\beta_i)$ for each $i$~\cite[pp.~28 and~30]{FPS22b}: the holonomies converge algebraically, so the parabolic subgroups at $\partial W_i$ converge generator by generator, and so do their translation lattices once the fixed points are conjugated to $\infty$, as in the proof of Proposition~\ref{prop:filling}. By the first fact and Mostow--Prasad rigidity, $\mathrm{DD}(\hat Z_m^\circ)$ is the complete hyperbolic structure on $\mathrm{DD}(Z_m^\circ)\setminus\mathrm{DD}(\gamma_m)$, in which the slopes $\mathrm{DD}(\beta)$ are the meridians of $\mathrm{DD}(\gamma_m)$. Each cusp of $\hat Z_m$ at $\partial W_i$ has four isometric copies in $\mathrm{DD}(\hat Z_m^\circ)$, so the total normalized length $L'_m$ of these meridians satisfies $L_m'^{-2}=4L_m^{-2}$~\cite[(7.2)]{FPS22b}, where $L_m$ is the total normalized length of $\beta$ in $\hat Z_m$. By the second fact, $L_m\to L$, so for large $m$ we have $L_m^2\ge244.8>4\cdot7.823^2$, that is, $L'_m>7.823$. Then~\cite[Corollary~6.13(1)]{FPS22a}, applied to the finite-volume manifold $\mathrm{DD}(Z_m^\circ)$ and the geodesic link $\mathrm{DD}(\gamma_m)$, gives
\[
4\,\mathrm{len}_{Z_m}(\gamma_m)<\frac{2\pi}{L_m'^2-28.78}=\frac{8\pi}{L_m^2-115.12}.
\]
That corollary assumes only finite volume, so the other cusps of $\mathrm{DD}(Z_m^\circ)$ are allowed. Finally, $\gamma_m$ is isotopic to $\gamma$, so the components of $\gamma_m$ and $\gamma$ are the closed geodesics of the images, under the holonomies of $Z_m$ and $Z$, of fixed elements of $\pi_1N$ represented by $\gamma_1,\dots,\gamma_c$. These holonomies converge, the images under the holonomy of $Z$ are loxodromic, and a complex translation length $\lambda$ satisfies $2\cosh(\lambda/2)=\pm\mathrm{tr}$. So the lengths converge, and $\mathrm{len}_Z(\gamma)=\lim_m\mathrm{len}_{Z_m}(\gamma_m)\le2\pi/(L^2-115.12)$.
\end{proof}

To identify the holonomies we need a bilipschitz filling map, that is, one in the homotopy class of the inclusion; we obtain it from the drilling theorem of Brock and Bromberg.

\begin{theorem}[\cite{BB04}]\label{thm:drill}
Let $J>1$, and let $\eps_*>0$ be less than a Margulis constant. There is $\ell_0=\ell_0(J,\eps_*)>0$ with the following property. Let $Z$ be a geometrically finite structure on $(N,P)$ in which $\gamma$ is a closed geodesic of length less than $\ell_0$. Then there are a geometrically finite structure $\hat Z'$ on $(\hat N,\hat P)$ with $c_{\hat Z'}=c_Z$, and a $J$-bilipschitz diffeomorphism from the complement of the $\eps_*$-thin part of the cusp of $\hat Z'$ at $\partial W$ onto the complement of the $\eps_*$-thin part of the tube about $\gamma$ in $Z$, which is homotopic to the inclusion as a map into $\mathrm{int}\,N$.
\end{theorem}

This is~\cite[Theorem~6.2]{BB04}, whose tube-radius hypothesis holds for short geodesics by~\cite[Theorem~6.9]{BB04}; the constant depends only on $J$, $\eps_*$ and the cone angle $2\pi$, and the theorem is stated in this uniform form, for every geometrically finite manifold without rank-one cusps, in~\cite[Theorem~1.1]{FPS22b}. The structure $\hat Z'$ is the endpoint of a family of cone-metrics on $\mathrm{int}\,N$, singular along $\gamma$, with cone angle decreasing from $2\pi$ to $0$ and fixed conformal structure on $\partial_0N$~\cite[Theorem~6.1]{BB04}; so $c_{\hat Z'}=c_Z$, the end of $\hat Z'$ at $\partial W$ is a rank-two cusp~\cite[Theorem~3.2(1)]{Mag12}, as are its ends at $P$, and $\hat Z'$ has no rank-one cusps, since its conformal boundary consists of closed surfaces. The bilipschitz map is the identity of $\mathrm{int}\,\hat N$ on the $\eps_*$-thick part, extended over the other thin parts by maps that are the identity near their boundaries~\cite[proof of Theorem~6.2, Corollary~6.10 and Theorem~6.12]{BB04}, \cite[Theorem~1.1(1)]{BBinf17}. Since $\mathrm{int}\,N$ is aspherical, and the fundamental group of the boundary of each such thin part, a solid torus or a cusp neighbourhood, surjects onto that of the part, this map is homotopic to the inclusion.

\emph{The cone deformations.} The structures $Z$ of Theorem~\ref{lem:corelength} and $\hat Z'$ of Theorem~\ref{thm:drill} are endpoints of families of geometrically finite cone-metrics on $\mathrm{int}\,N$, singular along $\gamma$, with fixed conformal structure on $\partial_0N$: along the family of $Z$, constructed in~\cite[\S4.3]{Mag12}, the cone angle increases from $0$ at $\hat Z$, and along that of $\hat Z'$, the family of~\cite[Theorem~1.2]{Bro04} (see~\cite[Theorem~6.1]{BB04}), it decreases from $2\pi$ at $Z$. Along such a family the developing maps stay orientation-preserving, so $Z$ and $\hat Z'$ satisfy the convention of Definition~\ref{def:gfstructure} when $\hat Z$ and $Z$ do. The families are paths in Bromberg's space $GF(N,\gamma)$ of such cone-metrics modulo diffeomorphisms isotopic to the identity that preserve $\gamma$~\cite[\S1]{Bro04}; as in Definition~\ref{def:gfstructure}(c), the charts at $\partial_0N$ are part of the data of a cone-metric, and the cone angle and the conformal boundary, a point of $\Teich(\partial_0N)$, are well defined on $GF(N,\gamma)$. At cone angle $0$ the cone-metric is a complete metric on $\mathrm{int}\,N\setminus\gamma$ with a rank-two cusp at $\gamma$. The families are constructed from the local parametrization~\cite[Theorem~1.1]{Bro04}, by which these two invariants are local coordinates on $GF(N,\gamma)$ at every cone-metric whose singular locus has tube radius at least $\mathrm{arsinh}\sqrt2$, a sufficient condition, and continued through geometric limits~\cite[Theorem~6.11]{Bro04}; see~\cite[Theorems~3.2 and~3.7]{Mag12}. We use the continuation in the form of the following lemma, which is part of the proof of~\cite[Theorem~6.11]{Bro04}; with the pull-back by the isometries it provides, which are conformal at infinity, it keeps the conformal boundary constant as a point of $\Teich(\partial_0N)$, which gives the equalities $c_Z=c_{\hat Z}$ and $c_{\hat Z'}=c_Z$ used in the proof of Proposition~\ref{prop:fillingc}(b).

\begin{lemma}[{\cite[proof of Theorem~6.11]{Bro04}}]\label{lem:bromcont}
Let $(\mathcal Z_t)$ be one of these families, with cone angle $t$ and constant conformal boundary $\mathfrak c\in\Teich(\partial_0N)$, defined for $t$ in an interval $I$ with endpoint $t_\infty\in[0,2\pi]$. Suppose that the singular locus of every $\mathcal Z_t$ has tube radius greater than $\mathrm{arsinh}\sqrt2$, and that, for a sequence $t_n\to t_\infty$ in $I$, the cone-manifolds $(\mathrm{int}\,N,\mathcal Z_{t_n})$ converge geometrically to a geometrically finite hyperbolic cone-manifold homeomorphic to $\mathrm{int}\,N$, with cone angle $t_\infty$ along the image of $\gamma$ (a rank-two cusp if $t_\infty=0$, as above) and the same conformal boundary components as the $\mathcal Z_t$. Then there are a compact manifold $N'$ with a closed curve $\gamma'\subset\mathrm{int}\,N'$, a family $(\mathcal Z'_t)$ of geometrically finite cone-metrics on $\mathrm{int}\,N'$, singular along $\gamma'$, with cone angle $t$ and constant conformal boundary $\mathfrak c'\in\Teich(\partial_0N')$, defined for $t$ in an interval $I'$ containing $t_\infty$ that is relatively open in $[0,2\pi]$, and, for large $n$, isometries $\upsilon_n\colon(\mathrm{int}\,N,\mathcal Z_{t_n})\to(\mathrm{int}\,N',\mathcal Z'_{t_n})$.
\end{lemma}

For the family of $\hat Z'$, the tube radius is greater than $\mathrm{arsinh}\sqrt2$ by~\cite[Proposition~4.1]{Bro04}, and the geometric convergence is established in the proofs of~\cite[Theorems~6.10 and~6.11]{Bro04}. For the family of $Z$, the tube radius is greater than $\mathrm{arsinh}\sqrt2$ by~\cite[Lemma~4.5]{Mag12}, since $L\ge K_{\mathrm M}\ge4\sqrt2\,\pi$, and the geometric convergence is~\cite[Theorem~3.2(2)]{Mag12}, which~\cite{Mag12} states as~\cite[Theorem~6.11]{Bro04} and applies to this family in~\cite[\S4.3]{Mag12}.

Fix $n$ as in Lemma~\ref{lem:bromcont}, so large that $t_n\in I'$. As an isometry, $\upsilon_n$ maps the singular locus $\gamma$ onto $\gamma'$, and it is smooth off $\gamma$~\cite{MS39}. It is also conformal at infinity. Indeed, off a compact subset of $\mathrm{int}\,N$ containing $\gamma$, $\upsilon_n$ is an isometry from the geometrically finite ends of $\mathcal Z_{t_n}$ onto those of $\mathcal Z'_{t_n}$. The developing map of each of these ends extends continuously to its projective boundary~\cite[\S6.1]{Bro04}, so the end determines this boundary and how it is attached, and lifting $\upsilon_n$ to the developing maps of these ends gives isometries of $\Hy^3$ that carry the projective boundary of each end onto that of its image. So $\upsilon_n$ extends to a homeomorphism from $\partial_0N$ onto $\partial_0N'$, given in the charts at the conformal boundaries by isometries of $\Hy^3$, which carries the conformal structure of $\mathcal Z_{t_n}$, a representative of $\mathfrak c$, onto that of $\mathcal Z'_{t_n}$, a representative of $\mathfrak c'$. Hence, for $t\in I'$, $\upsilon_n^*\mathcal Z'_t$ is a geometrically finite cone-metric on $\mathrm{int}\,N$, singular along $\gamma$, with cone angle $t$ and conformal boundary $\upsilon_n^*\mathfrak c'=\mathfrak c$, and $\upsilon_n^*\mathcal Z'_{t_n}=\mathcal Z_{t_n}$ as metrics. So the path in $GF(N,\gamma)$ that follows $\mathcal Z_t$ up to $t_n$ and $\upsilon_n^*\mathcal Z'_t$ from $t_n$ on continues the family through $t_\infty$, with cone angle $t$ and conformal boundary $\mathfrak c$; by~\cite[Theorem~1.1]{Bro04}, applied at $\mathcal Z_{t_n}$, whose singular locus has tube radius greater than $\mathrm{arsinh}\sqrt2$, it agrees with $(\mathcal Z_t)$ for $t$ near $t_n$.

\begin{proposition}\label{prop:fillingc}
Let $J>1$, $\ell>0$ and $\eps_*>0$ less than a Margulis constant, let $\ell_0=\ell_0(J,\eps_*)$ be as in Theorem~\ref{thm:drill}, and let $\Theta=\Theta(J,\ell,\eps_*)\ge K_{\mathrm M}$ be such that $\Theta^2>4(2\pi)^2+2\pi/\min(\ell,\ell_0)$. Let $\hat Z$ be a geometrically finite structure on $(\hat N,\hat P)$ in which $\beta$ has normalized length at least $\Theta$. Then:
\begin{enumerate}[label=(\alph*)]
\item the $\beta$-filling $Z$ of $\hat Z$ exists: it is a geometrically finite structure on $(N,P)$ with $c_Z=c_{\hat Z}$ in $\Teich(\partial_0N)$, in which $\gamma$ is a closed geodesic of length less than $\min(\ell,\ell_0)$; if $P=\emptyset$, $Z$ is convex co-compact;
\item there is a $J$-bilipschitz diffeomorphism $\psi$ from the complement of the $\eps_*$-thin part of the cusp of $\hat Z$ at $\partial W$ onto the complement of the $\eps_*$-thin part of the tube about $\gamma$ in $Z$ which, as a map into $\mathrm{int}\,N$, is homotopic to the restriction of the inclusion $\mathrm{int}\,\hat N\subset\mathrm{int}\,N$. In particular $\psi$ is a filling map, and it induces on fundamental groups the quotient map $\pi_1\hat N\to\pi_1N$, whose kernel is the normal closure of $\beta$.
\end{enumerate}
\end{proposition}

The constant $\Theta$ depends only on $J$, $\ell$ and $\eps_*$, and not on $\hat Z$.

\begin{proof}
(a) Let $L\ge\Theta$ be the normalized length of $\beta$. Since $\Theta\ge K_{\mathrm M}$, Theorem~\ref{lem:corelength} gives the $\beta$-filling $Z$, with $c_Z=c_{\hat Z}$, in which $\gamma$ is a closed geodesic of length at most $2\pi/(L^2-4(2\pi)^2)<\min(\ell,\ell_0)$. Its ends at the components of $P$ are the rank-two cusps of $\hat Z$ other than the one at $\partial W$, and it has no rank-one cusps, since its conformal boundary consists of closed surfaces; so $Z$ is a geometrically finite structure on $(N,P)$, without parabolic elements if $P=\emptyset$.

(b) Since $\gamma$ has length less than $\ell_0$ in $Z$, Theorem~\ref{thm:drill} gives a geometrically finite structure $\hat Z'$ on $(\hat N,\hat P)$ with $c_{\hat Z'}=c_Z$, and a $J$-bilipschitz diffeomorphism $\iota_{\mathrm{dr}}$ from the complement of the $\eps_*$-thin part of the cusp of $\hat Z'$ at $\partial W$ onto the complement of the $\eps_*$-thin part of the tube about $\gamma$ in $Z$, homotopic to the inclusion. By (a), $c_{\hat Z'}=c_Z=c_{\hat Z}$; these are equalities in $\Teich(\partial_0\hat N)=\Teich(\partial_0N)$, since all three structures induce conformal structures on the same surface $\partial_0N$. By Lemma~\ref{lem:gfunique}, applied to $(\hat N,\hat P)$, there is an isometry $\iota\colon(\mathrm{int}\,\hat N,\hat Z)\to(\mathrm{int}\,\hat N,\hat Z')$ homotopic to the identity, which maps the $\eps_*$-thin part of the cusp of $\hat Z$ at $\partial W$ onto that of $\hat Z'$. Put $\psi=\iota_{\mathrm{dr}}\circ\iota$. As maps into $\mathrm{int}\,N$, $\psi$ is homotopic to the inclusion composed with $\iota$, which is homotopic to the inclusion through the homotopy from $\iota$ to the identity of $\mathrm{int}\,\hat N$; these homotopies need not preserve the domain of $\psi$. Gluing the solid torus $\bar W$, in which $\beta$ bounds a meridian disc, gives $\pi_1N=\pi_1\hat N/\langle\langle\beta\rangle\rangle$ by van Kampen's theorem, and the inclusion, hence $\psi$, induces this quotient map.
\end{proof}

For an admissible structure $\zeta$ on $\mathrm{int}\,M$ and $\mathfrak d\ge0$, let $\zeta^{\le\mathfrak d}$ be the complement in $\zeta$ of the open horoball neighbourhoods of depth $\mathfrak d$ of a fixed choice of disjoint horoball neighbourhoods of the cusps, and let $r_{\mathfrak d}\in(0,1]$ be a lower bound for the injectivity radius of $\zeta$ on $\zeta^{\le\mathfrak d}$, non-increasing in $\mathfrak d$. We say that a map is $J$-bilipschitz if its differential changes the lengths of tangent vectors by factors in $[J^{-1},J]$. If $\varphi$ is a $J$-bilipschitz embedding defined on the closed ball $\bar B(x,R)$, then
\begin{equation}\label{eq:frontier}
B(\varphi(x),R/J)\subset\varphi(B(x,R)),
\end{equation}
since a path from $\varphi(x)$ of length less than $R/J$ that leaves $\varphi(B(x,R))$ would first cross $\varphi(\partial B(x,R))$, and its pull-back from $x$ would have length less than $R$. If moreover $B(x,R)$ is embedded, a loop at $\varphi(x)$ of length less than $R/J$ pulls back to a loop in $B(x,R)$, which is null-homotopic there; so the injectivity radius at $\varphi(x)$ is at least $R/(2J)$.

\begin{lemma}\label{lem:bilip}
Let $\zeta$ be an admissible structure on $\mathrm{int}\,M$, with holonomy $\varrho_\zeta$ and image $\Gamma_\zeta$, and let $0\le i\le k$. For each $n$ let $\zeta_n$ be a complete hyperbolic structure on $\mathrm{int}\,M_n^{(i)}$ with holonomy $\mathrm{hol}_n\colon\pi_1M_n^{(i)}\to\PSL$, and let $q_n^{(i)}\colon\pi_1M\to\pi_1M_n^{(i)}$ be induced by the inclusion. Suppose that there are $\mathfrak d_n\to\infty$, $J_n\to1$ and $J_n$-bilipschitz embeddings $\psi_n\colon\zeta^{\le\mathfrak d_n}\to\zeta_n$ homotopic to the inclusion $\zeta^{\le\mathfrak d_n}\subset\mathrm{int}\,M\subset\mathrm{int}\,M_n^{(i)}$. Then, after passing to a subsequence and conjugating the $\mathrm{hol}_n$, the representations $\varrho'_n=\mathrm{hol}_n\circ q_n^{(i)}$ converge to $\varrho_\zeta$ strongly in the sense of~\cite[\S4]{McM99}: $\varrho'_n\to\varrho_\zeta$ algebraically, and $\varrho'_n(\pi_1M)\to\Gamma_\zeta$ geometrically.
\end{lemma}

\begin{proof}
Passing to a subsequence, we may assume that $\mathfrak d_n$ is increasing. Let $\mathrm{dev}_n$ and $\mathrm{dev}_\zeta$ be developing maps of $\zeta_n$ and $\zeta$. The inclusion lifts to a $q_n^{(i)}$-equivariant map between universal covers, and so does the homotopy from it to $\psi_n$; this gives a lift $\hat\psi_n$, and $\tilde\psi_n=\mathrm{dev}_n\circ\hat\psi_n\circ\mathrm{dev}_\zeta^{-1}$ satisfies $\tilde\psi_n\circ\varrho_\zeta(\gamma)=\varrho'_n(\gamma)\circ\tilde\psi_n$. Its domain $W_n\subset\Hy^3$, the preimage of $\zeta^{\le\mathfrak d_n}$, is the complement of a locally finite family of disjoint open horoballs; it is connected, and the $W_n$ increase and exhaust $\Hy^3$. Fix $\tilde z\in W_1$ and normalize, by conjugating $\mathrm{hol}_n$, so that $\tilde\psi_n(\tilde z)=\tilde z$. The maps $\tilde\psi_n$ are local $J_n$-bilipschitz diffeomorphisms, and by~\eqref{eq:frontier}, applied to $\psi_n$ on embedded balls of radius $r_{\mathfrak d_m}$ centred in $\zeta^{\le\mathfrak d_m}$, they satisfy $d(\tilde\psi_nx,\tilde\psi_ny)\ge d(x,y)/J_n$ for every $m$, nearby points $x,y\in W_m$ and large $n$; so by Arzel\`a--Ascoli a subsequence converges uniformly on compact sets to a map that is distance-preserving on small balls, hence to the restriction of an isometry $A$ of $\Hy^3$ fixing $\tilde z$. Replacing $\mathrm{hol}_n$ by $A^{-1}\mathrm{hol}_nA$ and $\tilde\psi_n$ by $A^{-1}\tilde\psi_n$, we get $\tilde\psi_n\to\mathrm{id}$ uniformly on compact sets. For $\gamma\in\pi_1M$ and four points $x_a$ near $\tilde z$ not on a common plane, $\varrho'_n(\gamma)(\tilde\psi_nx_a)=\tilde\psi_n(\varrho_\zeta(\gamma)x_a)$, with $\tilde\psi_nx_a\to x_a$ and $\tilde\psi_n(\varrho_\zeta(\gamma)x_a)\to\varrho_\zeta(\gamma)x_a$; so $\varrho'_n(\gamma)\to\varrho_\zeta(\gamma)$.

It remains to show that if $\varrho'_n(\gamma_n)\to h$ along a subsequence, then $h\in\Gamma_\zeta$. Let $z$ be the projection of $\tilde z$ and $\ell'=d(\tilde z,h\tilde z)+1$; for large $n$, $d(\tilde z,\varrho'_n(\gamma_n)\tilde z)<\ell'$, $J_n\le2$, and $B(z,2\ell'+2)\subset\zeta^{\le\mathfrak d_n}$. The projection to $\zeta_n$ of the segment $[\tilde z,\varrho'_n(\gamma_n)\tilde z]$ is a loop at $\psi_n(z)$ of length less than $\ell'$, which lies in $\psi_n(B(z,2\ell'))$ by~\eqref{eq:frontier}. Its pull-back by $\psi_n$ is a loop at $z$ of length less than $2\ell'$, representing some $\gamma'_n\in\pi_1M$ with $d(\tilde z,\varrho_\zeta(\gamma'_n)\tilde z)<2\ell'$. By equivariance, the lift from $\tilde z$ of the projected segment ends at $\varrho'_n(\gamma'_n)\tilde z$; it also ends at $\varrho'_n(\gamma_n)\tilde z$, and $\varrho'_n(\pi_1M)$ acts freely, so $\varrho'_n(\gamma'_n)=\varrho'_n(\gamma_n)$. Only finitely many $\gamma'$ satisfy $d(\tilde z,\varrho_\zeta(\gamma')\tilde z)<2\ell'$, so along a subsequence $\gamma'_n=\gamma'$ is constant, and $h=\lim\varrho'_n(\gamma')=\varrho_\zeta(\gamma')\in\Gamma_\zeta$.
\end{proof}

\begin{proposition}\label{prop:filling}
Let $\zeta$ be a geometrically finite structure on $(M,T)$, with holonomy $\varrho_\zeta$, image $\Gamma_\zeta$ and marked conformal boundary $m\in\Teich(\partial_0M)$. For large $n$:
\begin{enumerate}[label=(\roman*)]
\item $\mathrm{int}\,M_n$ carries a convex co-compact hyperbolic structure $\zeta'_n$, a geometrically finite structure on $(M_n,\emptyset)$, whose marked conformal boundary, with the marking through $\partial_0M\subset M_n$, is $m$;
\item after passing to a subsequence and conjugating the holonomies $\mathrm{hol}'_n\colon\pi_1M_n\to\PSL$ of $\zeta'_n$, the representations $\varrho'_n=\mathrm{hol}'_n\circ q_n$ converge to $\varrho_\zeta$ strongly in the sense of~\cite[\S4]{McM99}: algebraically, and $\Gamma'_n=\varrho'_n(\pi_1M)\to\Gamma_\zeta$ geometrically;
\item the homeomorphism $j'_n=j_{\zeta'_n}\colon M_n\to(\Hy^3\cup\Omega(\mathrm{hol}'_n))/\mathrm{hol}'_n(\pi_1M_n)$ of Lemma~\ref{lem:gfmarking} induces $\mathrm{hol}'_n$, is orientation-preserving, and its marked conformal boundary, the surface $\Omega(\mathrm{hol}'_n)/\mathrm{hol}'_n(\pi_1M_n)$ marked by $j'_n|_{\partial_0M}$, is $m$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $h^\zeta=j_\zeta\colon M^\circ\to\bar M_\zeta=(\Hy^3\cup\Omega(\Gamma_\zeta))/\Gamma_\zeta$ be the homeomorphism of Lemma~\ref{lem:gfmarking}. It is orientation-preserving, it induces $\varrho_\zeta$, it carries the end of $M^\circ$ at each $T_i$ onto a cusp, by Definition~\ref{def:gfstructure}(b), the conformal boundary is $m$ through it, and $\zeta$ is the pull-back by $h^\zeta$ of the hyperbolic metric of $\bar M_\zeta$. Fix disjoint collars $T_i\times[0,1]$ of the tori $T_i=T_i\times\{0\}$ in $M$, disjoint from $\partial_0M$. Since $h^\zeta$ carries the end at $T_i$ onto a cusp, there are disjoint closed horocusp neighbourhoods $\bar{\mathcal H}_i$ of the cusps, with boundary tori $\partial\mathcal H_i$, such that $\mathcal U_i=(h^\zeta)^{-1}(\bar{\mathcal H}_i)$ lies in $T_i\times(0,\frac12)$; then the interior of $\mathcal U_i$ contains $T_i\times(0,u_1]$ for some $u_1>0$. We identify $\bar{\mathcal H}_i$ with $\partial\mathcal H_i\times[0,\infty)$ by the geodesic rays orthogonal to $\partial\mathcal H_i$, and let $N_\zeta$ be the compact manifold obtained from $\bar M_\zeta$ by adding the torus $\partial\mathcal H_i\times\{\infty\}$ at each cusp. The hyperbolic metric of $\bar M_\zeta$ is a geometrically finite structure on $N_\zeta$ relative to these tori, with marked conformal boundary $\Omega(\Gamma_\zeta)/\Gamma_\zeta$.

The map $h^\zeta$ is homotopic, relative to the complement of the sets $\mathcal U_i$, to the restriction of a homeomorphism $\bar h^\zeta\colon M\to N_\zeta$. Indeed, let $\mathcal A_i=(h^\zeta)^{-1}(\partial\mathcal H_i)$, a locally flat torus, and let $\mathcal R_i\subset\mathcal U_i$ be the compact region between $\mathcal A_i$ and $T_i\times\{u_1\}$. Since $\mathcal U_i\cong\partial\mathcal H_i\times[0,\infty)$, the inclusion $\mathcal A_i\subset\mathcal U_i$ induces an isomorphism of fundamental groups. The composition $T_i\times\{u_1\}\subset\mathcal U_i\subset T_i\times(0,1)$ also does, so the second inclusion induces a surjection between groups isomorphic to $\mathbb Z^2$, which is an isomorphism, as $\mathbb Z^2$ is Hopfian; hence $T_i\times\{u_1\}\subset\mathcal U_i$ induces an isomorphism as well. By van Kampen's theorem, $\pi_1\mathcal U_i$ is the amalgamated product of $\pi_1\mathcal R_i$ and $\pi_1(T_i\times(0,u_1])$ over $\pi_1(T_i\times\{u_1\})$, so $\mathcal R_i\subset\mathcal U_i$, and therefore $\mathcal A_i\subset\mathcal R_i$, induce isomorphisms. The manifold $\mathcal R_i$ is irreducible: a $2$-sphere in $\mathcal R_i$ bounds a ball in the irreducible manifold $\mathcal U_i$, and this ball lies in $\mathcal R_i$, since otherwise it would contain the non-compact set $T_i\times(0,u_1)$, which is connected and misses the sphere. So $\mathcal R_i$, with its PL structure~\cite{Moise77}, contains no fake $3$-cell, its Poincar\'e associate~\cite[p.~88]{Hem76} is $\mathcal R_i$ itself, and Hempel's theorem~\cite[Theorem~10.2, p.~89]{Hem76}, applied to $\mathcal R_i$ and its boundary torus $\mathcal A_i$, gives a homeomorphism $\mathcal R_i\to\mathcal A_i\times[0,1]$, which we may take to be $y\mapsto(y,0)$ on $\mathcal A_i$; it maps $T_i\times\{u_1\}$ onto $\mathcal A_i\times\{1\}$. Together with the collar $T_i\times[0,u_1]$, this gives a homeomorphism from the closure $\mathcal U_i\cup T_i$ of $\mathcal U_i$ in $M$ onto $\mathcal A_i\times[0,\infty]$, equal to $y\mapsto(y,0)$ on $\mathcal A_i$ and mapping $T_i$ onto $\mathcal A_i\times\{\infty\}$. Composed with $h^\zeta|_{\mathcal A_i}\times\mathrm{id}$, it is a homeomorphism from $\mathcal U_i\cup T_i$ onto $\bar{\mathcal H}_i\cup(\partial\mathcal H_i\times\{\infty\})$ which agrees with $h^\zeta$ on $\mathcal A_i$. Let $\bar h^\zeta$ be this map on each $\mathcal U_i\cup T_i$, and $h^\zeta$ elsewhere; it is a continuous bijection from $M$ onto $N_\zeta$, hence a homeomorphism. On $\mathcal U_i$, which deformation retracts onto $\mathcal A_i$, the maps $\bar h^\zeta$ and $h^\zeta$ agree on $\mathcal A_i$, so they are homotopic relative to $\mathcal A_i$. In particular $\bar h^\zeta=h^\zeta$ on $\partial_0M$, and $\bar h^\zeta|_{M^\circ}$ induces $\varrho_\zeta$.

We carry out the fillings below on $N_\zeta$, along the slopes $\bar h^\zeta(s_n^i)$ on the added tori, and transport the resulting structures to the $M_n^{(i)}$ by $\bar h^\zeta$, extended over the solid tori. Of these structures, only their holonomies, the homeomorphisms of Lemma~\ref{lem:gfmarking}, their marked conformal boundaries and the maps $\Psi_n^{(i)}$ below appear in what follows, so we suppress $\bar h^\zeta$ from the notation.

Choose $J_p\downarrow1$, $\ell_p\downarrow0$ and $\eps_p\downarrow0$, with $\eps_p$ less than a Margulis constant, and let $\Theta_p=\Theta(J_p,\ell_p,\eps_p)$ be as in Proposition~\ref{prop:fillingc}. Let $L_\zeta(s)$ denote the normalized length of a slope $s$ in the cusps of $\zeta$. A Euclidean torus has only finitely many slopes of normalized length less than a given bound, so $\min_iL_\zeta(s_n^i)\to\infty$; let $p(n)$ be the largest $p\le n$ with $\frac12\min_iL_\zeta(s_n^i)\ge\Theta_p$, defined for large $n$, and put $(J(n),\ell(n),\eps(n))=(J_{p(n)},\ell_{p(n)},\eps_{p(n)})$. Then $p(n)\to\infty$.

We prove by induction on $i\in\{0,\dots,k\}$ the following statement: for large $n$ there is a geometrically finite structure $\zeta_n^{(i)}$ on $(M_n^{(i)},T_{i+1}\cup\dots\cup T_k)$, the $s_n^i$-filling of $\zeta_n^{(i-1)}$ if $i\ge1$, with marked conformal boundary $m$, and there are integers $\mathfrak d_i(n)\to\infty$ and $J(n)^i$-bilipschitz embeddings $\Psi_n^{(i)}\colon\zeta^{\le\mathfrak d_i(n)}\to\zeta_n^{(i)}$ homotopic to the inclusion. For $i=0$ we take $\zeta_n^{(0)}=\zeta$, $\mathfrak d_0(n)=n$ and $\Psi_n^{(0)}=\mathrm{id}$.

Let $1\le i\le k$ and assume the statement for $i-1$. By Lemma~\ref{lem:bilip}, applied to the maps $\Psi_n^{(i-1)}$ along any subsequence, every subsequence of $\mathrm{hol}_n^{(i-1)}\circ q_n^{(i-1)}$ has a further subsequence converging to $\varrho_\zeta$ after conjugation, where $\mathrm{hol}_n^{(i-1)}$ is the holonomy of $\zeta_n^{(i-1)}$ and $q_n^{(i-1)}\colon\pi_1M\to\pi_1M_n^{(i-1)}$ is induced by the inclusion. Along such a subsequence, the parabolic groups $\mathrm{hol}_n^{(i-1)}(q_n^{(i-1)}(\pi_1T_i))$ converge, generator by generator, to $\varrho_\zeta(\pi_1T_i)$; their fixed points converge, so after conjugating the fixed points to $\infty$ by convergent M\"obius transformations, their translation lattices $\omega_n\colon\mathbb Z^2\to\C$ converge to that $\omega$ of $\zeta$, so $|\omega_n(s)-\omega(s)|\le\delta_n|\omega(s)|$ for all $s$, with $\delta_n\to0$, and the covolumes converge. Since normalized lengths are invariant under conjugation and scaling, $L_{\zeta_n^{(i-1)}}(s)\ge\frac12L_\zeta(s)$ for all slopes $s$ on $T_i$ and all large $n$ in the subsequence; as every subsequence has such a further subsequence, this holds for all large $n$. Hence $L_{\zeta_n^{(i-1)}}(s_n^i)\ge\Theta_{p(n)}$. Proposition~\ref{prop:fillingc}, applied to $(N,P)=(M_n^{(i)},T_{i+1}\cup\dots\cup T_k)$, to the core $\gamma$ of the solid torus glued to $T_i$, so that $\hat N=M_n^{(i-1)}$ and $\partial W=T_i$, to $\beta=s_n^i$ and to $\hat Z=\zeta_n^{(i-1)}$, gives the $s_n^i$-filling $\zeta_n^{(i)}$, a geometrically finite structure on $(M_n^{(i)},T_{i+1}\cup\dots\cup T_k)$ with marked conformal boundary $m$, and a filling map $\psi_n^{(i)}$, homotopic to the inclusion, which is a $J(n)$-bilipschitz diffeomorphism from the complement of the $\eps(n)$-thin part of the cusp of $\zeta_n^{(i-1)}$ at $T_i$ onto its image. Now, for large $n$, let $\mathfrak d_i(n)$ be the largest integer $\mathfrak d$ with $0\le\mathfrak d\le\mathfrak d_{i-1}(n)-1$ and $\eps(n)<r_{\mathfrak d}/(2J(n)^{i-1})$; it exists, and $\mathfrak d_i(n)\to\infty$, since $r_{\mathfrak d}$ does not depend on $n$, $\mathfrak d_{i-1}(n)\to\infty$ and $\eps(n)\to0$. Let $\mathfrak d=\mathfrak d_i(n)$ and $x\in\zeta^{\le\mathfrak d}$. The ball $B(x,r_{\mathfrak d})$ is embedded, and its closure lies in $\zeta^{\le\mathfrak d+1}\subset\zeta^{\le\mathfrak d_{i-1}(n)}$, since $r_{\mathfrak d}\le1$; so by~\eqref{eq:frontier} the injectivity radius of $\zeta_n^{(i-1)}$ at $\Psi_n^{(i-1)}(x)$ is at least $r_{\mathfrak d}/(2J(n)^{i-1})>\eps(n)$. So $\psi_n^{(i)}$ is $J(n)$-bilipschitz on $\Psi_n^{(i-1)}(\zeta^{\le\mathfrak d})$, and $\Psi_n^{(i)}=\psi_n^{(i)}\circ\Psi_n^{(i-1)}$ is a $J(n)^i$-bilipschitz embedding on $\zeta^{\le\mathfrak d_i(n)}$, homotopic to the inclusion. This completes the induction.

Put $\zeta'_n=\zeta_n^{(k)}$, a geometrically finite structure on $(M_n,\emptyset)$ with marked conformal boundary $m$. It has no parabolic elements, so it is convex co-compact. This proves (i). Part (ii) is Lemma~\ref{lem:bilip}, applied to the maps $\Psi_n^{(k)}$ on $\zeta^{\le\mathfrak d_k(n)}$, which are $J(n)^k$-bilipschitz with $J(n)^k\to1$. Part (iii) is Lemma~\ref{lem:gfmarking}, applied to $\zeta'_n$, which satisfies the orientation convention of Definition~\ref{def:gfstructure} for the orientation of $M_n$ inducing the fixed orientation of $\partial_0M$, as $\zeta$ does.
\end{proof}

\subsection{Realization on the fillings and uniform compactness}\label{sec:gfB1}
Let $d$ be as in Theorem~6. Let $L_0$, $\mu_0$, $\sigma_0$ and the metrics $d_{j,n}$ on $S_j$, with properties (1)--(5), be as in~\S\ref{sec:ccsetting}, with $\partial M$ replaced by $\partial_0M$; we use one approximant for each filling. Let $L_c(d)$ be the infimum of the $d$-lengths of closed curves on $\partial_0M$ that are compressible in $M$, with $L_c(d)=\infty$ if there are none; by the proof of Lemma~\ref{lem:Lc}, $L_c(d)>2\pi$. Put
\[
\delta_0=\tfrac12\bigl(\min(L_c(d),2\pi+2)-2\pi\bigr)\in(0,1].
\]

\begin{lemma}\label{lem:survival}
For every finite set $F\subset\pi_1M\setminus\{1\}$, the map $q_n$ is injective on $F\cup\{1\}$ for large $n$.
\end{lemma}

\begin{proof}
Let $g$ be one of the finitely many elements $x^{-1}y$ with $x\ne y$ in $F\cup\{1\}$, and fix a geometrically finite structure $\zeta$ on $(M,T)$, which exists since every admissible structure is isometric to one (\S\ref{sec:gffill}). Every subsequence of $(s_n)$ tends to infinity, so Proposition~\ref{prop:filling}(ii), applied to $\zeta$ and to this subsequence, gives a further subsequence along which $\mathrm{hol}'_n(q_n(g))$ converges to $\varrho_\zeta(g)$ after conjugation. As $\varrho_\zeta$ is faithful, $\varrho_\zeta(g)\ne1$, so $q_n(g)\ne1$ for all large $n$ in the further subsequence. Hence $q_n(g)\ne1$ for all large $n$.
\end{proof}

Fix base points as in~\S\ref{sec:ccsets}, and lift the inclusion to a $q_n$-equivariant map $\tilde M\to\tilde M_n$ of universal coverings. It maps $\tilde S_j$ into a component $\tilde S_j^{(n)}$ of the preimage of $S_j$ in $\tilde M_n$, the covering of $S_j$ associated with $\ker(\pi_1S_j\to\pi_1M_n)$, whose stabilizer is $q_n(\Pi_j)$. Since $\mathcal N_j\subset\ker(\pi_1S_j\to\pi_1M_n)$, the induced map $p_n\colon\tilde S_j\to\tilde S_j^{(n)}$ is a $q_n|_{\Pi_j}$-equivariant covering map with deck group $\ker(q_n|_{\Pi_j})$. We denote the lifts of $d_{j,n}$ to $\tilde S_j$ and to $\tilde S_j^{(n)}$ by $\tilde d_{j,n}$; then $p_n$ is a local isometry.

\begin{lemma}\label{lem:gfkernel}
\begin{enumerate}[label=(\alph*)]
\item For every compact set $C\subset\tilde S_j$, $p_n$ is injective on $C$ for large $n$.
\item For every $R>0$ and large $n$, $p_n$ maps the ball $B(\tilde b_j,R)$ of $(\tilde S_j,\tilde d_{j,n})$ isometrically onto the ball $B(p_n(\tilde b_j),R)$ of $(\tilde S_j^{(n)},\tilde d_{j,n})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The set of $\gamma\in\Pi_j$ with $\gamma C\cap C\ne\emptyset$ is finite, since $\Pi_j$ acts properly discontinuously on $\tilde S_j$, and by Lemma~\ref{lem:survival}, for large $n$, none of its elements other than $1$ lies in $\ker q_n$. If $x,y\in C$ and $p_n(x)=p_n(y)$, then $y=\gamma x$ for some $\gamma$ in the deck group $\ker(q_n|_{\Pi_j})$ of $p_n$, so $\gamma=1$.

(b) By Lemma~\ref{lem:kernelcover}, which holds for every covering of $S_j$, the ball of radius $3R$ about $\tilde b_j$ for $\tilde d_{j,n}$ lies, for large $n$, in the compact ball $\bar B(\tilde b_j,3R+1)$ for $\tilde d_j$, on which $p_n$ is injective for large $n$, by (a). Let $x,y\in B(\tilde b_j,R)$. As a local isometry, $p_n$ does not increase distances. A path from $p_n(x)$ to $p_n(y)$ of length less than $2R$ lifts to a path of the same length from $x$ to a point $y'$ with $p_n(y')=p_n(y)$ and $\tilde d_{j,n}(\tilde b_j,y')<3R$; so $y'=y$, and $\tilde d_{j,n}(x,y)=\tilde d_{j,n}(p_n(x),p_n(y))$. Paths of length less than $R$ starting at $p_n(\tilde b_j)$ lift to paths starting at $\tilde b_j$, so the image is the whole ball.
\end{proof}

\begin{lemma}\label{lem:margin}
\begin{enumerate}[label=(\alph*)]
\item There is $n_1$ such that, for $n\ge n_1$, every closed curve on $\partial_0M$ which is essential in $\partial_0M$ and contractible in $M_n$ has $d$-length at least $2\pi+2\delta_0$.
\item For large $n$, every closed curve on $S_j$ that is compressible in $M_n$ has $d_{j,n}$-length at least $2\pi+\delta_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The free homotopy classes of closed curves on $S_j$ that are essential in $S_j$ and contain a curve of $d_j$-length less than $2\pi+2\delta_0+1$ are finitely many, since $\pi_1S_j$ acts properly discontinuously and cocompactly on the universal covering of $S_j$. If such a class is contractible in $M$, its curves are compressible, so their lengths are at least $L_c(d)\ge2\pi+2\delta_0$. Each of the other classes determines a nontrivial conjugacy class of $\pi_1M$, and by Lemma~\ref{lem:survival}, applied to a representative of each, none of them is contractible in $M_n$ for $n\ge n_1$.

(b) A closed curve on $S_j$ compressible in $M_n$ is essential in $S_j$ and contractible in $M_n$. The argument proving property (6) in~\S\ref{sec:ccsetting} turns such a curve of $d_{j,n}$-length less than $2\pi+\delta_0$ into a freely homotopic closed curve of $d_j$-length less than $2\pi+\delta_0+o(1)$, where $o(1)$ does not depend on the curve; for large $n$ this is less than $2\pi+2\delta_0$, which contradicts (a).
\end{proof}

For large $n$, $M_n$ is a compact connected orientable $3$-manifold whose interior admits a convex co-compact hyperbolic metric, by Proposition~\ref{prop:filling}(i), applied to any geometrically finite structure on $(M,T)$ (such structures exist, since every admissible structure is isometric to one, \S\ref{sec:gffill}), and its boundary $\partial_0M$ has components of genus at least two, so it is neither a ball nor a solid torus. The metric $d_n=(d_{j,n})_j$ on $\partial_0M$ is $C^\infty$ with curvature less than $1$, and a closed $d_n$-geodesic that is contractible in $M_n$ is either contractible in its component, hence longer than $2\pi$ by (1), or compressible in $M_n$, hence of length at least $2\pi+\delta_0$ by Lemma~\ref{lem:margin}(b). So~\cite[Theorem~0.2]{Schlenker06} gives a hyperbolic metric $g_n$ on $M_n$ with smooth strictly convex boundary whose third fundamental form is $d_n$ up to an isotopy of $\partial_0M$. Thus $(M_n,g_n)$ is a sequence as in~\S\ref{sec:ccsetting}, with $\partial M$ replaced by $\partial_0M$, and (6$'$) holds with $\delta_c=\delta_0$, by Lemma~\ref{lem:margin}(b).

We use the notation of~\S\ref{sec:ccsetting} for $(M_n,g_n)$; the covering $\tilde S_j\subset\tilde M_n$ of~\S\ref{sec:ccsetting} is $\tilde S_j^{(n)}$, with stabilizer $q_n(\Pi_j)$. Put $\varrho_n=\mathrm{hol}_n\circ q_n\colon\pi_1M\to\PSL$, so that $\Gamma_n=\varrho_n(\pi_1M)$ and $\Gamma_{n,j}=\mathrm{hol}_n(q_n(\Pi_j))=\varrho_n(\Pi_j)$. The realization isometries $\tilde\Phi_{n,j}\colon(\Sigma_{n,j},d_{\Sigma_{n,j}})\to(\tilde S_j^{(n)},\tilde d_{j,n})$ satisfy $\tilde\Phi_{n,j}(\varrho_n(\gamma)\pi)=q_n(\gamma)\cdot\tilde\Phi_{n,j}(\pi)$ for $\gamma\in\Pi_j$, and $Y_n\in\Teich(\partial_0M)$ is the conformal boundary of $\Gamma_n$, marked through $F_n\circ\mathrm{dev}_n$, that is, through $\partial_0M\subset M_n$.

\begin{lemma}\label{lem:B1}
Put $H=\sup_nH_n$. Then $H<\infty$, and there are constants $s_1$, $D_0$, $\eps$ and $K_q$, depending only on $H$, $\mu_0$, $A_0$, $\delta_0$ and the genera $g_j$, such that the following hold for large $n$ and every $j$: $\eps\le\eps_n\le H_n\le H$; every closed geodesic of $(\partial_j\CC_n,m_{n,j})$ has length at least $s_1$, and its diameter is at most $D_0$; the conclusions of Lemma~\ref{lem:ccR} hold; and $\{Y_n\}$ lies in a compact subset of $\Teich(\partial_0M)$.
\end{lemma}

\begin{proof}
This is~\S\S\ref{sec:ccA}--\ref{sec:ccB} for the sequence $(M_n,g_n)$, with $\delta_c=\delta_0$: Propositions~\ref{prop:ccA}, \ref{prop:ccC} and~\ref{prop:ccB}, Lemmas~\ref{lem:ccP}, \ref{lem:Pc} and~\ref{lem:ccR} and Corollary~\ref{cor:ccD}, with $s_1=\min(s_0,s_c)$ in Corollary~\ref{cor:ccD} and $\hat\nu=s_c/2$ in Proposition~\ref{prop:ccB}; the constants are those of~\S\S\ref{sec:ccP}--\ref{sec:ccB}. These results and their proofs hold for every sequence as in~\S\ref{sec:ccsetting}. The coverings $\tilde S_j^{(n)}$ enter them only for fixed $n$: through Lemma~\ref{lem:kernelcover}, which holds for every covering of $S_j$, through Lemma~\ref{lem:deckreal}, and through (6$'$) in Lemma~\ref{lem:Pc}.
\end{proof}

\subsection{Strong convergence of the holonomies}\label{sec:gfstrong}
By Lemma~\ref{lem:B1}, after passing to a subsequence, $Y_n\to Y_\infty$ in $\Teich(\partial_0M)$. Fix an admissible structure $\zeta_0$, with holonomy $\varrho_0$, image $\Gamma_0$ and conformal boundary $m_0$, and an orientation-preserving homeomorphism $h^{\zeta_0}\colon M^\circ\to(\Hy^3\cup\Omega(\Gamma_0))/\Gamma_0$ inducing $\varrho_0$ and carrying $\partial_0M$ onto $\Omega(\Gamma_0)/\Gamma_0$ with the marking that defines $m_0$, as provided by Marden's theorem~\cite{Marden74} (\S\ref{sec:gffill}). Let $\Upsilon\colon m_0\to Y_\infty$ be a quasiconformal map in the marking class, lift its Beltrami coefficient to $\Omega(\Gamma_0)$, extend it by $0$ on $\Lambda(\Gamma_0)$, and let $w$ be the normalized solution of the Beltrami equation~\cite{AB60}. Put $\varrho_\infty=w\varrho_0w^{-1}$ and $\Gamma_\infty=\varrho_\infty(\pi_1M)$, with limit set $\Lambda_\infty$ and domain of discontinuity $\Omega_\infty$. As a quasiconformal conjugate of $\Gamma_0$, $\Gamma_\infty$ is discrete and geometrically finite~\cite{Marden74}; a homeomorphic conjugacy preserves the number of fixed points of each element, so the parabolic elements of $\Gamma_\infty$ are exactly the conjugates of the nontrivial elements of the groups $\varrho_\infty(\pi_1T_i)$, of rank two. So $\varrho_\infty$ is the holonomy of an admissible structure $\zeta$. The map $w$ extends to an orientation-preserving equivariant homeomorphism $\mathrm{Ext}(w)$ of $\bar B^3$~\cite{Tukia85}, so $h^\zeta=\mathrm{Ext}(w)\circ h^{\zeta_0}\colon M^\circ\to\bar M_\infty=(\Hy^3\cup\Omega_\infty)/\Gamma_\infty$ is a homeomorphism inducing $\varrho_\infty$; and $w$ descends to a conformal map from $m_0$, with the Beltrami coefficient of $\Upsilon$, to $\Omega_\infty/\Gamma_\infty$, so the conformal boundary of $\zeta$, marked through $h^\zeta$, is $Y_\infty$. We take $\zeta$ to be the pull-back by $h^\zeta$ of the hyperbolic metric of $\bar M_\infty$, with the charts given by $h^\zeta$; it is a geometrically finite structure on $(M,T)$, and $j_\zeta=h^\zeta$ (Lemma~\ref{lem:gfmarking}). In particular $\Omega_\infty/\Gamma_\infty\cong\partial_0M$ is compact; the lift $\tilde h^\zeta$ maps $\tilde S_j$ homeomorphically onto a component $\Omega^\zeta_j$ of $\Omega_\infty$ with stabilizer $\varrho_\infty(\Pi_j)$, and every component of $\Omega_\infty$ is a $\Gamma_\infty$-translate of exactly one $\Omega^\zeta_j$.

\begin{proposition}\label{prop:strong}
After conjugating each $\varrho_n$ by some $A_n\in\PSL$, replacing $\mathrm{dev}_n$, $K_n$, $\Sigma_{n,j}$ and $\tilde\Phi_{n,j}$ accordingly, as in the renormalization of~\S\ref{sec:ccFQC}, and passing to a subsequence:
\begin{enumerate}[label=(\alph*)]
\item $\varrho_n\to\varrho_\infty$ algebraically;
\item $\Gamma_n\to\Gamma_\infty$ geometrically;
\item $\Lambda_n\to\Lambda_\infty$ in the Hausdorff topology, and $\CH_n\to\CH_\infty$ on compact subsets of $\Hy^3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:filling} to $\zeta$: for large $n$ we obtain convex co-compact structures $\zeta'_n$ on $\mathrm{int}\,M_n$ whose holonomies $\mathrm{hol}'_n$, suitably normalized, satisfy $\varrho'_n=\mathrm{hol}'_n\circ q_n\to\varrho_\infty$ strongly, and orientation-preserving homeomorphisms $j'_n\colon M_n\to(\Hy^3\cup\Omega(\mathrm{hol}'_n))/\mathrm{hol}'_n(\pi_1M_n)$ inducing $\mathrm{hol}'_n$, through which the marked conformal boundary is exactly $Y_\infty\in\Teich(\partial_0M)$ (Proposition~\ref{prop:filling}(iii)). Let $\Upsilon_n\colon Y_\infty\to Y_n$ be the Teichm\"uller map in the marking class of $\partial_0M$; its dilatation tends to $1$. Lift its Beltrami coefficient to $\Omega(\mathrm{hol}'_n)$ through $j'_n$, extend it by $0$ on the limit set, and let $w_n$ be the normalized solution. The norms of the coefficients tend to $0$, so $w_n\to\mathrm{id}$ and $w_n^{-1}\to\mathrm{id}$ uniformly on $\hat\C$~\cite{AB60}, whatever the groups. As in the proof of Lemma~\ref{lem:ccFQC}, $\mathrm{hol}''_n=w_n\mathrm{hol}'_nw_n^{-1}$ is convex co-compact, $\mathrm{Ext}(w_n)\circ j'_n$ is a homeomorphism inducing it, and its marked conformal boundary is $Y_n$. The holonomy $\mathrm{hol}_n$ of the realization also has marked conformal boundary $Y_n$, through the homeomorphism $(F_n\circ\mathrm{dev}_n)/\pi_1M_n$ of Corollary~\ref{cor:cctopology}(c). So $\mathrm{hol}_n$ and $\mathrm{hol}''_n$ have the same image $[Y_n]$ in $\Teich(\partial_0M)/\Mod_0(M_n)$, and by Theorem~\ref{thm:param}, applied to $M_n$, there is $A_n$ with $A_n\mathrm{hol}_nA_n^{-1}=\mathrm{hol}''_n$; composing with $q_n$, $A_n\varrho_nA_n^{-1}=w_n\varrho'_nw_n^{-1}$. We conjugate so that $\varrho_n=w_n\varrho'_nw_n^{-1}$.

(a) For $\gamma\in\pi_1M$, $\varrho_n(\gamma)=w_n\varrho'_n(\gamma)w_n^{-1}\to\varrho_\infty(\gamma)$ uniformly on $\hat\C$, hence in $\PSL$.

(b) Every element of $\Gamma_\infty$ is a limit of elements of $\Gamma_n$ by (a). If $\varrho_{n_m}(\gamma_m)\to h$ along a subsequence, then $\varrho'_{n_m}(\gamma_m)=w_{n_m}^{-1}\varrho_{n_m}(\gamma_m)w_{n_m}\to h$ uniformly on $\hat\C$, hence in $\PSL$, and $h\in\Gamma_\infty$ by Proposition~\ref{prop:filling}(ii). So $\Gamma_n\to\Gamma_\infty$ geometrically, and the surjections $\varrho_n\circ\varrho_\infty^{-1}\colon\Gamma_\infty\to\Gamma_n$ converge to the identity elementwise; this is strong convergence in the sense of~\cite[\S4]{McM99}, which allows such surjections.

(c) Since $\Gamma_\infty$ is geometrically finite, the convergence of cores theorem~\cite[Theorem~4.1]{McM99} gives $\Lambda_n\to\Lambda_\infty$ in the Hausdorff topology, and the convex hull is continuous for the Hausdorff distance in the Klein model.
\end{proof}

The conjugacy $w_n$ relates two structures on the same manifold $M_n$; there is no quasiconformal conjugacy between $\varrho_n$ and $\varrho_\infty$. This is why the identification of the limit in~\S\ref{sec:cclimit}, which used the maps $\phi_n$, has to be redone.

\subsection{Identification of the limit}\label{sec:gflimit}
The group $\Gamma_\infty$ is torsion-free and geometrically finite, its parabolic subgroups have rank two, and $\Omega_\infty/\Gamma_\infty\cong\partial_0M$ is compact. The results of~\S\ref{sec:ccsets} hold for $\Gamma_\infty$: Lemma~\ref{lem:normalrays}, Corollary~\ref{cor:cctopology}, Lemmas~\ref{lem:sides}, \ref{lem:ccG} and~\ref{lem:ccdual}, and the deck-class principle were stated for torsion-free non-elementary Kleinian groups, with the compactness of $\Omega_\alpha/\Gamma_\alpha$ assumed where it is used; Lemma~\ref{lem:ccdual}(c) includes the parabolic cases. By Lemma~\ref{lem:B1}, $N_\eps(\CH_n)\subset K_n\subset N_H(\CH_n)$, so by Blaschke selection and Proposition~\ref{prop:strong}(c), along a subsequence $K_n\to K_\infty$ on compact sets, with $N_\eps(\CH_\infty)\subset K_\infty\subset N_H(\CH_\infty)$; as $K_\infty$ is $\Gamma_\infty$-invariant, it is a $\Gamma_\infty$-convex set. Let $F_\infty\colon K_\infty\to\Hy^3\cup\Omega_\infty$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c), and put $\pi^\circ_{n,j}=\tilde\Phi_{n,j}^{-1}(p_n(\tilde b_j))$. The proof of Lemma~\ref{lem:cclabels}(a) goes through, with Proposition~\ref{prop:strong}(c) for the convergence of $\CH_n$ and $\Lambda_n$: if $\pi_n\in\Sigma_{n,j}$ and $\pi_n\to\pi$ in $\dS^3$, then $\pi$ is a supporting plane of $K_\infty$ with $\dist(\pi,\CH_\infty)\ge\eps$.

\begin{lemma}\label{lem:gfbase}
The planes $\pi^\circ_{n,j}$ lie in a compact subset of $\dS^3$, and along a subsequence they converge to a plane $\pi^\circ_{\infty,j}$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:cclabels}(b) applies, modified as follows. First, for generators $\gamma_1,\dots,\gamma_t$ of $\Pi_j$, let $\hat\gamma_i\in\pi_1S_j$ be elements mapped to $\gamma_i$, let $\hat d_{j,n}$ be the lift of $d_{j,n}$ to the universal covering $\hat S_j$ of $S_j$, and let $\hat b_j\in\hat S_j$ lie over $\tilde b_j$. The covering $\hat S_j\to\tilde S_j^{(n)}$ does not increase distances, so
\[
d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\varrho_n(\gamma_i)\pi^\circ_{n,j})=\tilde d_{j,n}(p_n(\tilde b_j),q_n(\gamma_i)p_n(\tilde b_j))\le\hat d_{j,n}(\hat b_j,\hat\gamma_i\hat b_j)\le C,
\]
where $C$ does not depend on $n$, by property (5). Second, the group $\varrho_\infty(\Pi_j)$ is the stabilizer of $\Omega^\zeta_j$, with $\Omega^\zeta_j/\varrho_\infty(\Pi_j)\cong S_j$, so it is non-elementary by Lemma~\ref{lem:ccdual}(c).
\end{proof}

Let $\Omega_{\infty,j}$ be the component of $\Omega_\infty$ containing the open ideal disc of $U_{\pi^\circ_{\infty,j}}$ (Lemma~\ref{lem:sides}(a)), and $\Sigma_{\infty,j}=\Sigma_{\Omega_{\infty,j}}(K_\infty)$, so that $\pi^\circ_{\infty,j}\in\Sigma_{\infty,j}$.

\begin{lemma}\label{lem:gflabels}
\begin{enumerate}[label=(\alph*)]
\item Every compact subset of $\Omega_{\infty,j}$ lies in $\Omega_{n,j}$ for large $n$.
\item If $\pi_n\in\Sigma_{n,j}$, $d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\pi_n)\le C$ for all $n$, and $\pi_n\to\pi$, then $\pi\in\Sigma_{\infty,j}$.
\item $\varrho_\infty(\Pi_j)\subset\Stab_{\Gamma_\infty}(\Omega_{\infty,j})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E_0$ be a closed round disc in the ideal disc of $U_{\pi^\circ_{\infty,j}}$. The oriented planes $\pi^\circ_{n,j}$ converge to $\pi^\circ_{\infty,j}$, so $E_0\subset\partial_\infty U_{\pi^\circ_{n,j}}\subset\Omega_{n,j}$ for large $n$. Given a compact $E\subset\Omega_{\infty,j}$, there is a compact connected set $E'\subset\Omega_{\infty,j}$ containing $E\cup E_0$, obtained by joining finitely many closed discs covering $E$ to $E_0$ by paths. Since $E'\cap\Lambda_\infty=\emptyset$ and $\Lambda_n\to\Lambda_\infty$, $E'\cap\Lambda_n=\emptyset$ for large $n$; so $E'$ lies in one component of $\Omega_n$, which contains $E_0$, hence is $\Omega_{n,j}$.

(b) Let $c_n\colon[0,1]\to\Sigma_{n,j}$ be paths from $\pi^\circ_{n,j}$ to $\pi_n$ of length at most $C+1$, parametrized proportionally to arc length. By Lemma~\ref{lem:ccR}(a) their foot points $q(c_n(s))$ lie within distance $K_q(C+1)$ of the bounded points $q(\pi^\circ_{n,j})$, and each plane $c_n(s)$ meets $\bar B(q(c_n(s)),H)$; so all $c_n(s)$ lie in a compact set $Q'\subset\dS^3$. Writing $c_n(s)=\sinh f\,q+\cosh f\,\nu$, Lemma~\ref{lem:speed}(c), with $\cosh r\le\sinh H/\sinh f$ and $\langle\dot q,\dot\nu\rangle\ge0$, bounds $|\dot q|$, $|\dot\nu|$ and $|\dot f|$ by constants depending on $\eps$ and $H$ times the speed; so the $c_n$ are equi-Lipschitz into $\R^{3,1}$, and a subsequence converges uniformly to a path $c$ from $\pi^\circ_{\infty,j}$ to $\pi$. Each $c(s)$ is a supporting plane of $K_\infty$, by Lemma~\ref{lem:cclabels}(a) as above. Each $\Sigma_\alpha(K_\infty)$ is open in the set of supporting planes of $K_\infty$: if $\pi'\in\Sigma_\alpha$ and a supporting plane $\pi''$ is close to $\pi'$, the half-spaces $U_{\pi'}$ and $U_{\pi''}$ meet, and Lemma~\ref{lem:sides}(b) applies. So the connected set $c([0,1])$ lies in one side, which contains $\pi^\circ_{\infty,j}$, and $\pi\in\Sigma_{\infty,j}$.

(c) Let $\gamma\in\Pi_j$. The plane $\varrho_n(\gamma)\pi^\circ_{n,j}$ lies in $\Sigma_{n,j}$, at distance $\tilde d_{j,n}(p_n(\tilde b_j),q_n(\gamma)p_n(\tilde b_j))\le C_\gamma$ from $\pi^\circ_{n,j}$, by the bound in the proof of Lemma~\ref{lem:gfbase}, and it converges to $\varrho_\infty(\gamma)\pi^\circ_{\infty,j}$. By (b) and Lemma~\ref{lem:sides}(a),(d), $\varrho_\infty(\gamma)\pi^\circ_{\infty,j}\in\Sigma_{\infty,j}\cap\Sigma_{\varrho_\infty(\gamma)\Omega_{\infty,j}}$, so $\varrho_\infty(\gamma)\Omega_{\infty,j}=\Omega_{\infty,j}$.
\end{proof}

Lemma~\ref{lem:unifchart} holds for $\pi\in\Sigma_{\infty,j}$, with $\Omega^+_n$, $\Sigma^+_n$ and $\Sigma^+_\infty$ replaced by $\Omega_{n,j}$, $\Sigma_{n,j}$ and $\Sigma_{\infty,j}$: its only external input, $\bar B(0,1+4\eta)\subset g\Omega_{n,j}$ for large $n$, follows from Lemma~\ref{lem:gflabels}(a), and the rest is local. The boundedness step in the proof of Lemma~\ref{lem:iota} then shows: for every $\pi'\in\Sigma_{\infty,j}$ there is $C(\pi')$ such that every sequence $\pi'_n\in\Sigma_{n,j}$ converging to $\pi'$ satisfies $d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\pi'_n)\le C(\pi')$ for large $n$; such sequences exist; and two of them have $d_{\Sigma_{n,j}}$-distance tending to $0$, by Lemma~\ref{lem:Lstrong}.

\begin{lemma}\label{lem:gfstab}
$\Stab_{\Gamma_\infty}(\Omega_{\infty,j})=\varrho_\infty(\Pi_j)=:\Gamma_{\infty,j}$.
\end{lemma}

\begin{proof}
One inclusion is Lemma~\ref{lem:gflabels}(c). Let $g=\varrho_\infty(\gamma)$ stabilize $\Omega_{\infty,j}$, $\gamma\in\pi_1M$. Pick $z\in\Omega_{\infty,j}$ and a closed disc $F\subset\Omega_{\infty,j}$ around $gz$. By Lemma~\ref{lem:gflabels}(a), $\{z\}\cup F\subset\Omega_{n,j}$ for large $n$, and $\varrho_n(\gamma)z\to gz$, an interior point of $F$, so $\varrho_n(\gamma)z\in F$ for large $n$. Thus $\varrho_n(\gamma)$ maps a point of $\Omega_{n,j}$ into $\Omega_{n,j}$, so $\varrho_n(\gamma)\in\Gamma_{n,j}=\mathrm{hol}_n(q_n(\Pi_j))$, and $q_n(\gamma)\in q_n(\Pi_j)$, since $\mathrm{hol}_n$ is faithful. The planes $\varrho_n(\gamma)\pi^\circ_{n,j}\in\Sigma_{n,j}$ converge to $g\pi^\circ_{\infty,j}\in\Sigma_{\infty,j}$, so by the boundedness statement above,
\[
\tilde d_{j,n}(p_n(\tilde b_j),q_n(\gamma)p_n(\tilde b_j))=d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\varrho_n(\gamma)\pi^\circ_{n,j})\le C(g\pi^\circ_{\infty,j})=:C.
\]
By Lemma~\ref{lem:gfkernel}(b), for large $n$ there is $y_n\in\tilde S_j$ with $\tilde d_{j,n}(\tilde b_j,y_n)\le C$ and $p_n(y_n)=q_n(\gamma)p_n(\tilde b_j)$. Then $y_n$ lies over $b_j$, so $y_n=\gamma'_n\tilde b_j$ with $\gamma'_n\in\Pi_j$, and $q_n(\gamma'_n)p_n(\tilde b_j)=p_n(\gamma'_n\tilde b_j)=q_n(\gamma)p_n(\tilde b_j)$, so $q_n(\gamma'_n)=q_n(\gamma)$, as $q_n(\Pi_j)$ acts freely on $\tilde S_j^{(n)}$. By Lemma~\ref{lem:kernelcover}, $\tilde d_j(\tilde b_j,\gamma'_n\tilde b_j)$ is bounded, so the $\gamma'_n$ lie in a finite set, and along a subsequence $\gamma'_n=\gamma'$. Then $\varrho_n(\gamma)=\varrho_n(\gamma')$ for infinitely many $n$, so $\varrho_\infty(\gamma)=\varrho_\infty(\gamma')$ by Proposition~\ref{prop:strong}(a), and $\gamma=\gamma'\in\Pi_j$, since $\varrho_\infty$ is faithful.
\end{proof}

By Lemma~\ref{lem:gfkernel}(b) and a diagonal argument, there are $R(n)\to\infty$ such that $p_n$ maps the ball $B(\tilde b_j,R(n))$ of $(\tilde S_j,\tilde d_{j,n})$ isometrically onto the ball $B(p_n(\tilde b_j),R(n))$ of $(\tilde S_j^{(n)},\tilde d_{j,n})$. Let $\ell_n$ be the inverse isometry, and put $\hat\Phi_{n,j}=\ell_n\circ\tilde\Phi_{n,j}$ on the ball of radius $R(n)$ about $\pi^\circ_{n,j}$ in $\Sigma_{n,j}$. Then $\hat\Phi_{n,j}(\pi^\circ_{n,j})=\tilde b_j$, $\hat\Phi_{n,j}$ preserves distances, and, since $p_n(\gamma y)=q_n(\gamma)p_n(y)$, we have $\hat\Phi_{n,j}(\varrho_n(\gamma)\pi)=\gamma\cdot\hat\Phi_{n,j}(\pi)$ for $\gamma\in\Pi_j$ whenever $\hat\Phi_{n,j}(\pi)$ and $\gamma\cdot\hat\Phi_{n,j}(\pi)$ lie in $B(\tilde b_j,R(n))$. By the boundedness statement, every sequence $\pi'_n\in\Sigma_{n,j}$ converging to a plane of $\Sigma_{\infty,j}$ lies in the domain of $\hat\Phi_{n,j}$ for large $n$. Lemmas~\ref{lem:iota} and~\ref{lem:localiso} now hold for each $j$ as in~\S\ref{sec:cclimit}, with $\hat\Phi_{n,j}$ in place of $\tilde\Phi_{n,j}$, with the inputs above in place of Lemma~\ref{lem:cclabels}, and with Lemma~\ref{lem:kernelcover} for the covering $\tilde S_j$. They give a continuous map $\tilde\iota_j\colon\Sigma_{\infty,j}\to\tilde S_j$, $\tilde\iota_j(\pi')=\lim_n\hat\Phi_{n,j}(\pi'_n)$ for $\pi'_n\in\Sigma_{n,j}$ converging to $\pi'$, which is locally distance-preserving from $d_{\Sigma_{\infty,j}}$ to $\tilde d_j$, satisfies $\tilde\iota_j(\pi^\circ_{\infty,j})=\tilde b_j$, and is $\varrho_\infty|_{\Pi_j}$-equivariant, since $\varrho_n(\gamma)\pi'_n\in\Sigma_{n,j}$ converges to $\varrho_\infty(\gamma)\pi'$, which lies in $\Sigma_{\infty,j}$ by Lemma~\ref{lem:gfstab}, and $\hat\Phi_{n,j}(\varrho_n(\gamma)\pi'_n)=\gamma\cdot\hat\Phi_{n,j}(\pi'_n)$ for large $n$: the points $\hat\Phi_{n,j}(\pi'_n)$ stay in a ball about $\tilde b_j$ of bounded radius, by the boundedness statement, and $\tilde d_{j,n}(\tilde b_j,\gamma\tilde b_j)$ is bounded, by Lemma~\ref{lem:kernelcover}, so $\gamma\cdot\hat\Phi_{n,j}(\pi'_n)\in B(\tilde b_j,R(n))$ for large $n$.

\begin{lemma}\label{lem:gfmatch}
For every $j$, $\Omega_{\infty,j}=\Omega^\zeta_j$.
\end{lemma}

\begin{proof}
The group $G=\varrho_\infty(\Pi_j)$ stabilizes both components, by~\S\ref{sec:gfstrong} and Lemma~\ref{lem:gfstab}, and it is finitely generated. Each of the two components is a full component of $\Omega(G)\supset\Omega_\infty$: if $W$ is the component of $\Omega(G)$ containing $\Omega^\zeta_j$, then $W$ is $G$-invariant, and $\Omega^\zeta_j/G$ is compact and open in the connected surface $W/G$, hence equal to it; likewise for $\Omega_{\infty,j}$. Suppose that $\Omega_{\infty,j}\ne\Omega^\zeta_j$. Then $G$ has two invariant components, so it is quasi-Fuchsian by a theorem of Maskit~\cite[Theorem~7]{Har78}, \cite{Mas70}: its limit set is a Jordan curve and $\Omega(G)$ is the union of the two complementary discs, which must be $\Omega_{\infty,j}$ and $\Omega^\zeta_j$. Then $\Omega(G)=\Omega_{\infty,j}\cup\Omega^\zeta_j\subset\Omega_\infty\subset\Omega(G)$, so $\Lambda_\infty=\Lambda(G)$ is a Jordan curve. The subgroup of index at most two of $\Gamma_\infty$ preserving each complementary disc acts freely and properly discontinuously by Poincar\'e isometries on the disc $\Omega_{\infty,j}$, and it contains a subgroup isomorphic to $\mathbb Z^2$, since $\Gamma_\infty\supset\varrho_\infty(\pi_1T_1)\cong\mathbb Z^2$. But a discrete torsion-free abelian subgroup of $\mathrm{PSL}_2(\R)$ is cyclic.
\end{proof}

\begin{lemma}\label{lem:gfdegree}
The map $\tilde\iota_j$ descends to an isometry $\bar\iota_j\colon X_{\infty,j}=\Sigma_{\infty,j}/\Gamma_{\infty,j}\to(S_j,d_j)$, and $\tilde\iota_j$ is a $\varrho_\infty|_{\Pi_j}$-equivariant homeomorphism onto $\tilde S_j$.
\end{lemma}

\begin{proof}
We argue as for Lemma~\ref{lem:ccdegree}, with Lemma~\ref{lem:gfstab} for the descent; in the degree argument, by Lemma~\ref{lem:gfmatch}, $X_{\infty,j}\cong\Omega_{\infty,j}/\Gamma_{\infty,j}=\Omega^\zeta_j/\varrho_\infty(\Pi_j)$, which $h^\zeta$ identifies with $S_j$; so $\chi(X_{\infty,j})=\chi(S_j)\ne0$, and the covering $\bar\iota_j$ has degree one.
\end{proof}

The cusps of $\Gamma_\infty$ lie in the interior of $K_\infty$. Indeed, let $p\in\Lambda_\infty$ be a parabolic fixed point, normalized to $p=\infty$, with stabilizer a lattice $P$ of translations. Then $\Lambda_\infty\setminus\{\infty\}$ is nonempty and $P$-invariant. The ideal tetrahedron with vertices $\infty,a,b,c\in\Lambda_\infty$ contains $\{(x,t):x\in\conv(a,b,c),\ t\ge R_{abc}\}$, where $R_{abc}$ is the circumradius of the triangle $abc$, since its face opposite $\infty$ is the hemisphere through $a,b,c$; applying this to triangles with vertices in a $P$-orbit shows $\CH_\infty\supset\{t\ge t_0\}$ for some $t_0$. Hence $K_\infty\supset N_\eps(\{t\ge t_0\})$, while $\partial K_\infty$, which lies at distance at least $\eps$ from $\CH_\infty$, lies in $\{t\le t_0e^{-\eps}\}$. Together with geometric finiteness this shows that the complement in $K_\infty/\Gamma_\infty$ of disjoint cusp neighbourhoods is compact, and that $\partial K_\infty/\Gamma_\infty\cong\Omega_\infty/\Gamma_\infty$ (Corollary~\ref{cor:cctopology}(d)) is compact and misses the cusp regions.

\begin{proposition}\label{prop:gftop}
Put $Q=K_\infty/\Gamma_\infty\subset N=\Hy^3/\Gamma_\infty$. The map $h_0=\bar F_\infty^{-1}\circ h^\zeta\colon M^\circ\to Q$, where $\bar F_\infty$ is induced by $F_\infty$, is an orientation-preserving homeomorphism inducing $\varrho_\infty$. Its lift $\tilde h_0=F_\infty^{-1}\circ\tilde h^\zeta$ maps $\tilde S_j$ onto $\partial_{(j)}K_\infty=F_\infty^{-1}(\Omega_{\infty,j})$, and $h_0$ carries the end of $M^\circ$ at $T_i$ onto the cusp of $Q$ corresponding to $\varrho_\infty(\pi_1T_i)$.
\end{proposition}

\begin{proof}
The map $h^\zeta$ is a homeomorphism inducing $\varrho_\infty$ (\S\ref{sec:gfstrong}), and $F_\infty$ is a $\Gamma_\infty$-equivariant orientation-preserving homeomorphism (Corollary~\ref{cor:cctopology}(c)). By~\S\ref{sec:gfstrong} and Lemma~\ref{lem:gfmatch}, $\tilde h^\zeta(\tilde S_j)=\Omega^\zeta_j=\Omega_{\infty,j}$. The ends of $M^\circ$ are the ends at the $T_i$, and those of $Q$ are its cusps, since the complement in $Q$ of disjoint cusp neighbourhoods is compact; $h_0$ induces $\varrho_\infty$, which maps $\pi_1T_i$ onto the corresponding maximal parabolic subgroup.
\end{proof}

The marking of compressible components is recovered in Teichm\"uller space, by means of the following lemma, which we also use in Section~\ref{sec:indgf}. A sequence of domains $\Omega_n\subset\hat\C$ containing $z_0$ has \emph{kernel} $\Omega$ with respect to $z_0$ if $\Omega$ is the largest domain containing $z_0$ each of whose compact subsets lies in $\Omega_n$ for all large $n$.

\begin{lemma}\label{lem:confrigid}
\begin{enumerate}[label=(\alph*)]
\item Let $\Omega_n$ and $\Omega$ be domains in $\hat\C$ whose complements have at least three points, and $z_0\in\Omega$. Suppose that every compact subset of $\Omega$ lies in $\Omega_n$ for large $n$, and that every point of $\partial\Omega$ is the limit of a sequence $(x_n)$ with $x_n\in\hat\C\setminus\Omega_n$ for all large $n$. Then $z_0\in\Omega_n$ for large $n$, and the universal coverings $\varpi_n\colon(\Delta,0)\to(\Omega_n,z_0)$, for large $n$, and $\varpi\colon(\Delta,0)\to(\Omega,z_0)$ from the unit disc, normalized by a positive derivative at $0$ in the chart $w\mapsto w-z_0$ of $\hat\C$ at $z_0$ (or $w\mapsto1/w$ if $z_0=\infty$), satisfy $\varpi_n\to\varpi$ uniformly on compact subsets of $\Delta$, for the spherical metric, and local inverses of $\varpi_n$ converge to the corresponding local inverses of $\varpi$, uniformly on compact subsets of their domains.
\item Let $\Gamma$ be a torsion-free Kleinian group, and $\Omega'$ a component of $\Omega(\Gamma)$ whose stabilizer $\Gamma'$ is non-elementary, with $Y=\Omega'/\Gamma'$ compact. Let $\tilde S\to S$ be a regular covering of a closed surface, with deck group $\Pi'$, let $\varrho'\colon\Pi'\to\Gamma'$ be an isomorphism, and let $f,g\colon S\to Y$ be homeomorphisms with $\varrho'$-equivariant lifts $\tilde f,\tilde g\colon\tilde S\to\Omega'$ that are homeomorphisms. If $a\circ f$ is homotopic to $g$ for a biholomorphism $a$ of $Y$, then $f$ is homotopic to $g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Hejhal's theorem~\cite[Theorem~1]{Hej74} concerns domains $B_n$ and $B$ in $\hat\C$ that contain $\infty$ and have at least three boundary points: if every subsequence of $(B_n)$ has kernel $B$ with respect to $\infty$, then the universal coverings $\pi_n\colon\Delta\to B_n$ and $\pi\colon\Delta\to B$, normalized by $\pi_n(t)\sim c_n/t$ and $\pi(t)\sim c/t$ as $t\to0$ with $c_n,c>0$, satisfy $\pi_n\to\pi$ uniformly on compact subsets of $\Delta$, for the spherical metric~\cite[pp.~7--8]{Hej74}. We apply it after the change of variable $w\mapsto1/(w-z_0)$, or none if $z_0=\infty$, which maps $z_0$ to $\infty$ and turns our normalization into this one. The point $z_0$ lies in $\Omega_n$ for large $n$, since $\{z_0\}$ is a compact subset of $\Omega$. Every subsequence of $(\Omega_n)$ has kernel $\Omega$ with respect to $z_0$. Indeed, every compact subset of $\Omega$ lies in $\Omega_n$ for large $n$; conversely, let $U\ni z_0$ be a domain whose compact subsets lie in $\Omega_n$ for all large $n$ along a subsequence. If $\xi\in U\cap\partial\Omega$, let $(x_n)$ be as in the second hypothesis; a closed disc $E$ about $\xi$ contained in $U$ lies in $\Omega_n$ for large $n$ along the subsequence, whereas $x_n\in E\setminus\Omega_n$ for large $n$, a contradiction. So $U$ misses $\partial\Omega$, and $U\subset\Omega$, since $U$ is connected and contains $z_0$. This gives the convergence of $\varpi_n$, and the convergence of local inverses follows from Hurwitz's theorem, applied in spherical charts, since $\varpi$ is locally injective.

(b) The covering $\Omega'\to Y$ is regular, and the subgroup of $\pi_1Y$ corresponding to it is $f_*(\mathcal N)=g_*(\mathcal N)$, where $\mathcal N\subset\pi_1S$ corresponds to $\tilde S\to S$, since $f$ and $g$ lift to homeomorphisms $\tilde S\to\Omega'$. As $a\circ f\simeq g$, $a_*$ maps this normal subgroup to a conjugate, that is, to itself, so $a$ lifts to a biholomorphism $\tilde a$ of $\Omega'$. Lift a homotopy from $a\circ f$ to $g$, composed with $\tilde S\to S$, to a homotopy $\tilde S\to\Omega'$ starting at $\tilde a\circ\tilde f$; it ends at a lift $\gamma_0\circ\tilde g$ of $g$, with $\gamma_0\in\Gamma'$. Along the lifted homotopy, the homomorphism $\Pi'\to\Gamma'$ expressing its equivariance is constant, so $\tilde a\varrho'(\gamma)\tilde a^{-1}=\gamma_0\varrho'(\gamma)\gamma_0^{-1}$ for $\gamma\in\Pi'$, and $\hat a=\gamma_0^{-1}\tilde a$ is a lift of $a$ which commutes with $\Gamma'$. The automorphism group of $Y$ is finite, so $a^m=\mathrm{id}$ for some $m\ge1$; then $\hat a^m$ is a lift of the identity, that is, an element of $\Gamma'$, and it commutes with $\Gamma'$, whose centre is trivial, so $\hat a^m=\mathrm{id}$.

The map $\hat a$ is an isometry of the Poincar\'e metric of $\Omega'$ commuting with $\Gamma'$, so its displacement is $\Gamma'$-invariant, hence bounded by some $C$, since $Y$ is compact. Let $\delta(z)$ be the spherical distance from $z\in\Omega'$ to $\hat\C\setminus\Omega'$, and $\lambda$ the density of the Poincar\'e metric of $\Omega'$ with respect to the spherical metric. Fix three points of $\hat\C\setminus\Omega'$. Comparing $\Omega'$ with the complement of a nearest point of $\hat\C\setminus\Omega'$ and two of these points, by the Schwarz--Pick lemma and the bound $c/(|\zeta|\log(1/|\zeta|))$ for the Poincar\'e density of $\hat\C\setminus\{0,1,\infty\}$ near $0$, with a compact family of normalizing M\"obius transformations, gives $\lambda(z)\ge c'/(\delta(z)\log(1/\delta(z)))$ for small $\delta(z)$. Hence a path of Poincar\'e length at most $C$ from $z$ stays in $\{\delta<s(z)\}$, with $s(z)=\delta(z)^{e^{-C/c'}}$, and its spherical length is at most $C\,s(z)\log(1/s(z))/c'$, which tends to $0$ as $\delta(z)\to0$. So the spherical distance from $z$ to $\hat a(z)$ tends to $0$ as $\delta(z)\to0$, and $\hat a$, extended by the identity on $\hat\C\setminus\Omega'$, is a homeomorphism of the sphere. It is periodic, orientation-preserving, since it is conformal on $\Omega'$, and it fixes pointwise the set $\hat\C\setminus\Omega'$, which contains the infinite limit set of $\Gamma'$. By Ker\'ekj\'art\'o's theorem~\cite{Ker19,CK94}, a periodic orientation-preserving homeomorphism of the sphere is conjugate to a rotation, and a nontrivial rotation fixes exactly two points. So $\hat a=\mathrm{id}$, $a=\mathrm{id}$, and $f\simeq g$.
\end{proof}

Fix $j$, let $\tilde G_j\colon\partial_{(j)}K_\infty\to\Sigma_{\infty,j}$ be the lift $z\mapsto P_{f(q(z),\nu(z))}(q(z),\nu(z))$ of the homeomorphism $G_j\colon\partial_{(j)}K_\infty/\Gamma_{\infty,j}\to X_{\infty,j}$ of Definition~\ref{def:ccmarking}, and put $\theta_j=(\bar\iota_j\circ G_j)^{-1}$ and $\tilde\theta_j=(\tilde\iota_j\circ\tilde G_j)^{-1}$. By Lemma~\ref{lem:gfdegree} and Proposition~\ref{prop:gftop}, $\tilde\theta_j$ and $\tilde h_0|_{\tilde S_j}$ are $\varrho_\infty|_{\Pi_j}$-equivariant maps $\tilde S_j\to\partial_{(j)}K_\infty$, lifting $\theta_j$ and $h_0|_{S_j}$. If $S_j$ is compressible, equivariance does not determine the homotopy class of $h_0|_{S_j}$ (\S\ref{sec:ccsets}); it is determined by the next lemma, for every $j$. Let $E_n\colon\Sigma_{n,j}\to\Omega_{n,j}$ and $E_\infty\colon\Sigma_{\infty,j}\to\Omega_{\infty,j}$ be the homeomorphisms $\pi\mapsto e(q(\pi),\nu(\pi))$ of Lemma~\ref{lem:ccdual}(a). Lemma~\ref{lem:endpoints} carries over unchanged, with Proposition~\ref{prop:strong}(c) for the convergence of $\CH_n$ and with Lemma~\ref{lem:cclabels}(a), established above for this sequence.

\begin{lemma}\label{lem:gfmark}
For every $j$, $h_0|_{S_j}$ is homotopic to $\theta_j$, as a map $S_j\to\partial_{(j)}K_\infty/\Gamma_{\infty,j}$.
\end{lemma}

\begin{proof}
Put $Y=\Omega_{\infty,j}/\Gamma_{\infty,j}$, a closed Riemann surface of genus $g_j$. Since $E_\infty\circ\tilde G_j=F_\infty$ on $\partial_{(j)}K_\infty$, as in the proof of Lemma~\ref{lem:ccmark}, the maps $\tilde f_\infty=E_\infty\circ\tilde\iota_j^{-1}=F_\infty\circ\tilde\theta_j$ and $\tilde g_\infty=F_\infty\circ\tilde h_0|_{\tilde S_j}=\tilde h^\zeta|_{\tilde S_j}$ are $\varrho_\infty|_{\Pi_j}$-equivariant homeomorphisms $\tilde S_j\to\Omega_{\infty,j}$, by Lemmas~\ref{lem:gfmatch} and~\ref{lem:gfdegree} and Proposition~\ref{prop:gftop}. They induce homeomorphisms $f_\infty=\bar F_\infty\circ\theta_j$ and $g_\infty=\bar F_\infty\circ h_0|_{S_j}$ from $S_j$ onto $Y$, and $(Y,g_\infty)$ represents the component $Y_{\infty,j}$ of $Y_\infty$ (\S\ref{sec:gfstrong}). We show that $f_\infty$ is homotopic to $g_\infty$.

The map $\tilde f_n=E_n\circ\tilde\Phi_{n,j}^{-1}\colon\tilde S_j^{(n)}\to\Omega_{n,j}$ is a $q_n|_{\Pi_j}$-equivariant homeomorphism; it induces a homeomorphism $f_n$ from $S_j$ onto $Y_{n,j}=\Omega_{n,j}/\Gamma_{n,j}$, which is homotopic to the marking of $Y_{n,j}$ through $F_n\circ\mathrm{dev}_n$, by Lemma~\ref{lem:segment}(b), applied as for the Gauss map in the proof of Lemma~\ref{lem:ccmark}. So $(Y_{n,j},f_n)$ represents the component $Y_{n,j}$ of $Y_n$ in $\Teich(S_j)$. On $B(\tilde b_j,R(n))\subset\tilde S_j$ put $\hat f_n=\tilde f_n\circ p_n=E_n\circ\hat\Phi_{n,j}^{-1}$; then $\hat f_n(\gamma y)=\varrho_n(\gamma)\hat f_n(y)$ for $\gamma\in\Pi_j$ whenever $y$ and $\gamma y$ lie in this ball.

First, $\hat f_n\to\tilde f_\infty$ uniformly on compact subsets of $\tilde S_j$, in the spherical metric. Otherwise there are $y_n\to y$ in $\tilde S_j$ with $d_{\mathrm{sph}}(\hat f_n(y_n),\tilde f_\infty(y_n))\ge\eta'>0$ along a subsequence. Put $\pi_n=\hat\Phi_{n,j}^{-1}(y_n)$. Then $d_{\Sigma_{n,j}}(\pi^\circ_{n,j},\pi_n)=\tilde d_{j,n}(\tilde b_j,y_n)$ is bounded, so, as in the proof of Lemma~\ref{lem:gflabels}(b), along a subsequence $\pi_n$ converges to some $\pi'\in\Sigma_{\infty,j}$, and $\tilde\iota_j(\pi')=\lim\hat\Phi_{n,j}(\pi_n)=y$. By Lemma~\ref{lem:endpoints}, $\hat f_n(y_n)=E_n(\pi_n)\to E_\infty(\pi')=\tilde f_\infty(y)$, while $\tilde f_\infty(y_n)\to\tilde f_\infty(y)$, a contradiction.

Next, let $z_0=\tilde f_\infty(\tilde b_j)$. Every compact subset of $\Omega_{\infty,j}$ lies in $\Omega_{n,j}$ for large $n$, by Lemma~\ref{lem:gflabels}(a), and every point of $\partial\Omega_{\infty,j}\subset\Lambda_\infty$ is the limit of a sequence $(x_n)$ with $x_n\in\Lambda_n\subset\hat\C\setminus\Omega_{n,j}$, by Proposition~\ref{prop:strong}(c). So Lemma~\ref{lem:confrigid}(a) applies to $\Omega_n=\Omega_{n,j}$ and $\Omega=\Omega_{\infty,j}$, whose complements contain the infinite sets $\Lambda_n$ and $\Lambda_\infty$; let $\varpi_n$ and $\varpi$ be the universal coverings given there.

For a loop $c$ in $S_j$ at the image $b_j$ of $\tilde b_j$, let $\tilde c$ be its lift to $\tilde S_j$ from $\tilde b_j$; it ends at $\gamma_c\tilde b_j$ with $\gamma_c\in\Pi_j$, and it lies in $B(\tilde b_j,R(n))$ for large $n$. By the convergence $\hat f_n\to\tilde f_\infty$ and Lemma~\ref{lem:confrigid}(a), there are $u_n\to0$ in $\Delta$ with $\varpi_n(u_n)=\hat f_n(\tilde b_j)$. Let $u'_n$ be the endpoint of the lift through $\varpi_n$, from $u_n$, of the path $\hat f_n(\tilde c)$, which ends at $\varrho_n(\gamma_c)\hat f_n(\tilde b_j)$, and let $\kappa_n(c)\in\mathrm{PSL}_2(\R)$ be the deck transformation of the universal covering $\Delta\to Y_{n,j}$ with $\kappa_n(c)u_n=u'_n$. Then $\varpi_n\circ\kappa_n(c)=\varrho_n(\gamma_c)\circ\varpi_n$, and $c\mapsto\kappa_n(c)$ is a Fuchsian representation of $\pi_1(S_j,b_j)$ representing $(Y_{n,j},f_n)$. Define $\kappa_\infty$ in the same way from $\varpi$ and $\tilde f_\infty$; it represents $(Y,f_\infty)$. By the same convergence and Lemma~\ref{lem:confrigid}(a), $u'_n\to\kappa_\infty(c)(0)$, and for $v$ near $0$, $\kappa_n(c)(v)$ is the value at $\varrho_n(\gamma_c)\varpi_n(v)$ of the local inverse of $\varpi_n$ near $u'_n$, which converges to $\kappa_\infty(c)(v)$. So $\kappa_n(c)\to\kappa_\infty(c)$ in $\mathrm{PSL}_2(\R)$, and $(Y_{n,j},f_n)\to(Y,f_\infty)$ in the space of marked surfaces with markings of either orientation, which is $\Teich(S_j)$ together with its mirror image; by the holonomy it is identified with the space of conjugacy classes of discrete faithful representations of $\pi_1S_j$ into $\mathrm{PSL}_2(\R)$, which is Hausdorff. Since $(Y_{n,j},f_n)$ also represents $Y_{n,j}$, which converges to $Y_{\infty,j}$, the marked surfaces $(Y,f_\infty)$ and $(Y,g_\infty)$ represent the same point of this space: there is a biholomorphism $a$ of $Y$ such that $a\circ f_\infty$ is homotopic to $g_\infty$; in particular $f_\infty$ preserves orientation, as $g_\infty$ does.

By Lemma~\ref{lem:confrigid}(b), applied to $\Gamma=\Gamma_\infty$, $\Omega'=\Omega_{\infty,j}$, whose stabilizer is $\Gamma_{\infty,j}$ (Lemma~\ref{lem:gfstab}), the covering $\tilde S_j\to S_j$ and $\varrho'=\varrho_\infty|_{\Pi_j}$, $f_\infty\simeq g_\infty$, that is, $\bar F_\infty\circ\theta_j\simeq\bar F_\infty\circ h_0|_{S_j}$, and $h_0|_{S_j}\simeq\theta_j$.
\end{proof}

\begin{proof}[Proof of Theorem~6]
Let $d_n$, $g_n$ and $\varrho_n$ be as in~\S\ref{sec:gfB1}, along the subsequence of~\S\S\ref{sec:gfstrong}--\ref{sec:gflimit}, renormalized as in Proposition~\ref{prop:strong}. The manifold $N=\Hy^3/\Gamma_\infty$ is geometrically finite, and its maximal parabolic subgroups are exactly the conjugates of the groups $\varrho_\infty(\pi_1T_i)$, of rank two (\S1.4). The set $Q=K_\infty/\Gamma_\infty$ is closed and convex, with $N_\eps(\CC(N))\subset Q\subset N_H(\CC(N))$; in particular it contains $\CC(N)$ in its interior.

By Lemma~\ref{lem:gfmark} and~\cite{Epstein66}, $h_0|_{S_j}$ is isotopic to $\theta_j$ for every $j$. As in the proof of Proposition~\ref{prop:cctop}, we modify $h_0$ in collars of the $S_j$ in $M^\circ$, disjoint from each other, from the ends at the $T_i$ and from the base point, by homeomorphisms isotopic to the identity relative to the complement of the collars, and obtain a homeomorphism $h\colon M^\circ\to Q$ inducing $\varrho_\infty$, with $h|_{S_j}=\theta_j$ for every $j$, and carrying the ends at the $T_i$ onto the cusps.

By Lemma~\ref{lem:normalrays}(a) and Corollary~\ref{cor:cctopology}(a), which hold for $\Gamma_\infty$-convex sets, the map\[\partial K_\infty\times[0,\infty)\to\Hy^3\setminus\mathrm{int}\,K_\infty,\qquad(z,s)\mapsto\exp_{q(z)}((d(z,\CH_\infty)+s)\,\nu(z)),\]is a $\Gamma_\infty$-equivariant homeomorphism; so $N\cong Q\cup_\partial(\partial Q\times[0,\infty))$. Likewise $\mathrm{int}\,M\cong M^\circ\cup_\partial(\partial_0M\times[0,\infty))$, and $h\cup(h|_{\partial_0M}\times\mathrm{id})$ is a homeomorphism $\mathrm{int}\,M\to N$ inducing $\varrho_\infty$ and carrying the ends at the $T_i$ to the cusps. As $h$ induces $\varrho_\infty$, the maximal parabolic subgroups of $\pi_1N=\Gamma_\infty$ are the conjugates of the images of the $\pi_1T_i$ under $h_*$. For each $j$, $\bar\iota_j$ is an isometry from the dual metric $X_{\infty,j}$ of $h(S_j)=\partial_{(j)}K_\infty/\Gamma_{\infty,j}$ onto $(S_j,d_j)$ (Lemma~\ref{lem:gfdegree}), and $\bar\iota_j\circ G_j\circ h|_{S_j}=\mathrm{id}$, so $\bar\iota_j$ is in the marking class of $h$.
\end{proof}

\subsection{Smooth data}\label{sec:gfsmooth}
\begin{proof}[Proof of Corollary~7]
Let $N$, $Q$ and $h$ be as in Theorem~6, and let $\psi_j$ be isometries in the marking class of $h$ from the dual metrics of the $h(S_j)$ onto $(S_j,d_j)$. By Theorem~6, $N$ is geometrically finite and its maximal parabolic subgroups are the conjugates of the images under $h_*$ of the groups $\pi_1T_i\cong\mathbb Z^2$, which inject into $\pi_1M$ (\S1.4); so all cusps of $N$ have rank two, and by Theorem~2(e) each boundary component $h(S_j)$ of $Q$ is a $C^\infty$ surface with positive definite second fundamental form, and $\psi_j$, composed with the Gauss map, is a $C^\infty$ isometry from its third fundamental form onto $(S_j,d_j)$; since the Gauss map is equivariantly homotopic to $\tilde G_{\alpha_j}$ (\S\ref{sec:ccreg}), it is in the marking class of $h$.
\end{proof}
\section{The induced metric: convex co-compact manifolds}\label{sec:indcc}

In this section we prove Theorem~8 and Proposition~\ref{prop:indcond}, by the scheme described in~\S\ref{sec:introind}.

Throughout, $M$ is a compact connected orientable $3$-manifold whose interior admits a convex co-compact hyperbolic metric, with nonempty boundary whose components $S_1,\dots,S_k$ have genera $g_j\ge2$. Base points, the coverings $\tilde S_j\to S_j$ associated with $\mathcal N_j=\ker(\pi_1S_j\to\pi_1M)$, the stabilizers $\Pi_j$ and compressible curves are as in the marking data of~\S\ref{sec:ccsets}.

\subsection{Data, degenerate realizations and the theorem}\label{sec:inddata}
CBB$(-1)$ metrics on $\partial M$, and metrics hyperbolic on $S_j$, are defined in~\S\ref{sec:introind}; for a metric $d$ on $\partial M$ we put $d_j=d|_{S_j}$. For a homeomorphism $\phi\colon S\to S'$ of surfaces and metrics $\delta$ on $S$ and $\delta'$ on $S'$ we put $\phi_*\delta=\delta(\phi^{-1}\cdot,\phi^{-1}\cdot)$ and $\phi^*\delta'=\delta'(\phi\,\cdot,\phi\,\cdot)$. Two metrics on a surface $S$ are \emph{isotopic} if some isometry between them is isotopic to the identity of $S$.

\begin{definition}\label{def:pf}
\begin{enumerate}[label=(\alph*)]
\item Let $M=S\times[0,1]$, so that $k=2$, with $S_1=S\times\{0\}$, $S_2=S\times\{1\}$ and the projections $\pi_j\colon S_j\to S$. The metric $d$ is \emph{proto-Fuchsian} if $d_1$ is hyperbolic and $(\pi_1)_*d_1$ is isotopic to $(\pi_2)_*d_2$.
\item Let $M$ be the orientable twisted $I$-bundle over a closed non-orientable surface, so that $k=1$, and let $\tau$ be the deck involution of the double cover of the base by $S_1$. The metric $d$ is \emph{twisted proto-Fuchsian} if $d_1$ is hyperbolic and $\tau^*d_1$ is isotopic to $d_1$.
\item A \emph{degenerate realization} of $d$ is a discrete faithful representation $\varrho\colon\pi_1M\to\PSL$ with $[\varrho]\in\mathcal C$ (Theorem~\ref{thm:param}) whose limit set is the ideal circle $\partial_\infty P$ of a plane $P$, such that for every $j$ there is an isometry from $(S_j,d_j)$ onto $P/\varrho(\Pi_j)$ with a $\varrho|_{\Pi_j}$-equivariant lift $\tilde S_j\to P$.
\end{enumerate}
\end{definition}

The term \emph{proto-Fuchsian} is taken from~\cite[Definition~1.12]{Prosanov22}, where it is defined for convex hyperbolic cone-metrics; Definition~\ref{def:pf}(a) is case~(1) there, with metrics without cone points replaced by hyperbolic metrics. In~(c) the convex set realizing $d$ is the plane $P$, which has empty interior.

Now let $\varrho\colon\pi_1M\to\PSL$ be faithful and convex co-compact with $[\varrho]\in\mathcal C$, put $\Gamma=\varrho(\pi_1M)$, and suppose that $\Lambda=\Lambda(\varrho)$ is a proper subset of the ideal circle of a plane $P$. Then $\Gamma$ preserves $P$, the domain of discontinuity $\Omega=\Omega(\varrho)$ is connected, and $k=1$ (Lemma~\ref{lem:indfuchs}(b) below). Let $j_\varrho\colon M\to M_\varrho$ be a homeomorphism inducing $\varrho$, as in Theorem~\ref{thm:param}. We label the sides of $P$ by $+$ and $-$, let $e_P$ be the unit normal field of $P$ pointing to the side $+$, and put $\omega(\gamma)=1$ if $\gamma\in\Gamma$ preserves the sides of $P$ and $\omega(\gamma)=-1$ otherwise. The surface $\mathcal D$ of~\S\ref{sec:ccsets} for the component $\Omega$ is the double of $\CH=\CH(\Lambda)\subset P$ along its relative boundary. We write its points as $(p,\sigma)$ with $p\in\CH$ and $\sigma\in\{+,-\}$, where $(p,+)=(p,-)$ for $p$ in the relative boundary, and we label the sheets so that the map $\varkappa\colon\Nb\to\mathcal D$ of Lemma~\ref{lem:domes}(c) satisfies $\varkappa(q,\sigma e_P)=(q,\sigma)$ for $q$ in the relative interior of $\CH$. Let $r_\Omega=\varkappa\circ e^{-1}\colon\Omega\to\mathcal D$ be the nearest-point retraction of Lemma~\ref{lem:domes}(c).

\begin{definition}\label{def:doubled}
\begin{enumerate}[label=(\alph*)]
\item Let $K\subset P$ be a $\Gamma$-invariant closed convex set with $\CH\subset K$ and $K/\Gamma$ compact. The \emph{abstract double} $D(K)$ is the quotient of $K\times\{+,-\}$ in which $(p,+)$ and $(p,-)$ are identified for every $p$ in the relative boundary $\partial_{\mathrm{rel}}K$ of $K$ in $P$, the \emph{fold}. Its metric $d_D$ is the length metric induced by the folding map $\varpi_K\colon D(K)\to K$: $d_D(a,b)$ is the infimum of the lengths of the curves $\varpi_K\circ c$ over the paths $c$ in $D(K)$ from $a$ to $b$. The group $\Gamma$ acts on $D(K)$ by $\gamma(p,\sigma)=(\gamma p,\omega(\gamma)\sigma)$. For $K=\CH$, $D(K)=\mathcal D$.
\item The \emph{sheeted retraction} $\hat q_K\colon D(K)\to\mathcal D$ is $\hat q_K(p,\sigma)=(q(p),\sigma)$, where $q$ is the nearest-point retraction of $P$ onto $\CH$.
\item A \emph{degenerate realization of the second kind} of $d$ consists of $\varrho$, $j_\varrho$ and $K$ as above and an isometry $\psi\colon(S_1,d_1)\to D(K)/\Gamma$ such that $\bar{\hat q}_K\circ\psi$ and $\bar r_\Omega\circ j_\varrho|_{S_1}$ are homotopic maps $S_1\to\mathcal D/\Gamma$, where $\bar{\hat q}_K\colon D(K)/\Gamma\to\mathcal D/\Gamma$ and $\bar r_\Omega\colon\Omega/\Gamma\to\mathcal D/\Gamma$ are induced by $\hat q_K$ and $r_\Omega$.
\item The metric $d$ is \emph{doubled} if it has a degenerate realization of the second kind.
\item The metric $d$ is \emph{twisted doubled} if it has a degenerate realization of the second kind in which some element of $\Gamma$ exchanges the two sides of $P$.
\end{enumerate}
\end{definition}

In~(a), $K\ne P$, since $K/\Gamma$ is compact and $P/\Gamma$ is not; so the fold is nonempty and $D(K)$ is connected. The group $\Gamma$ acts on $D(K)$ freely, properly discontinuously, cocompactly and by isometries, as it does on $K$. The map $\hat q_K$ is well defined and continuous, because $q$ maps $\partial_{\mathrm{rel}}K$ into $\partial_{\mathrm{rel}}\CH$, which is the fold of $\mathcal D$ (a point of $\partial_{\mathrm{rel}}K\cap\CH$ lies in $\partial_{\mathrm{rel}}\CH$, since the relative interior of $\CH$ lies in that of $K$). It is $\Gamma$-equivariant, and it does not increase lengths of curves, because $\varpi\circ\hat q_K=q\circ\varpi_K$ for the folding map $\varpi$ of $\mathcal D$, $q$ is $1$-Lipschitz, and the length of a curve in $\mathcal D$ is that of its image under $\varpi$ (Lemma~\ref{lem:domes}(b)). Condition~(c) depends on the labelling of the sheets: the involution $(p,\sigma)\mapsto(p,-\sigma)$ commutes with $\Gamma$ and induces an orientation-reversing homeomorphism of the closed orientable surface $\mathcal D/\Gamma$, which is not homotopic to the identity.

\begin{remark}\label{rem:inddouble}
Let $(\varrho,j_\varrho,K,\psi)$ be a degenerate realization of the second kind of $d$. By Lemma~\ref{lem:indfuchs}(b), $M$ is an $I$-bundle over the compact surface $F_0=\CH/\Gamma$, which has nonempty geodesic boundary, so $M$ is a handlebody of genus $g_1=1-\chi(F_0)$. The map $\bar r_\Omega\circ j_\varrho|_{S_1}$ is a homotopy equivalence (Lemma~\ref{lem:domes}(c)), hence so is $\bar{\hat q}_K$, and condition~(c) determines $\psi$ up to homotopy, hence up to isotopy~\cite{Epstein66}: since $j_\varrho$ is part of the data, it fixes the marking by isotopy. If $d_1$ is hyperbolic, then $K=\CH$. Indeed, $D(K)/\Gamma\to K/\Gamma$ is two-to-one off the image of the fold, which is a finite union of rectifiable curves, so $\mathrm{area}(S_1,d_1)=2\,\mathrm{area}(K/\Gamma)\ge2\,\mathrm{area}(F_0)=4\pi(g_1-1)$ by the Gauss--Bonnet theorem, with equality only if $K=\CH$; and $\mathrm{area}(S_1,d_1)=4\pi(g_1-1)$ if $d_1$ is hyperbolic. If $\Gamma$ preserves the sides of $P$, then $D(K)/\Gamma$ is the double of the hyperbolic surface $K/\Gamma$ along its locally convex boundary, the analogue, for CBB$(-1)$ metrics, of case~(2) of~\cite[Definition~1.12]{Prosanov22}.
\end{remark}

\begin{theoremeight}\headlabel{8}{thm:indcc}
Let $d$ be a CBB$(-1)$ metric on $\partial M$. Then one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item There are a convex co-compact hyperbolic manifold $N$, a compact convex submanifold $Q$ of $N$ containing the convex core $\CC(N)$, and a homeomorphism $h\colon M\to Q$ such that, for every $j$, $h|_{S_j}$ is an isometry from $(S_j,d_j)$ onto the boundary component $h(S_j)$ of $Q$ with its intrinsic metric. The homeomorphism $h$ extends, by collars of $\partial M$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$, and $h(S_j)\subset\CC(N)$ if and only if $d_j$ is hyperbolic, and then $h(S_j)$ is a component of $\partial\CC(N)$.
\item $M$ is an $I$-bundle over a closed surface and $d$ is proto-Fuchsian or twisted proto-Fuchsian.
\item $M$ is a handlebody and $d$ is doubled, that is, $d$ has a degenerate realization of the second kind.
\end{enumerate}
In case~(ii), $d$ has a degenerate realization.
\end{theoremeight}

\subsection{Approximation and realization}\label{sec:indsetting}
Let $d$ be a CBB$(-1)$ metric on $\partial M$. By~\cite[Lemmas~1.13 and~1.14]{Slutskiy18}, combined by a diagonal argument, there are $C^\infty$ Riemannian metrics $d_{j,n}$ on $S_j$ of curvature greater than $-1$ such that $\mu_n=\max_j\|d_{j,n}-d_j\|_\infty$ tends to $0$, where $\|\cdot\|_\infty$ is the supremum over $S_j\times S_j$; as in~\S\ref{sec:setting}, we may assume that they are smooth for the given smooth structures. Let $d_n$ be the metric on $\partial M$ equal to $d_{j,n}$ on $S_j$. By Labourie's theorem~\cite{Lab92} (the existence part of~\cite[Theorem~0.1]{Schlenker06}), which applies to $M$ for the reason given in~\S\ref{sec:ccsetting}, there is a hyperbolic metric $g_n$ on $M$ with smooth strictly convex boundary whose induced metric $\mathrm I_{g_n}$ is $d_n$ up to an isotopy of $\partial M$: there are isometries $\iota_n\colon(S_j,\mathrm I_{g_n})\to(S_j,d_{j,n})$ isotopic to the identity.

We use the notation of~\S\ref{sec:ccsetting} for $M_n=M$ and the metrics $g_n$; it is defined there for every hyperbolic metric on $M$ with smooth strictly convex boundary. Thus $\mathrm{dev}_n\colon\tilde M\to K_n$ is the developing map, $\varrho_n$ the holonomy, with image $\Gamma_n$, limit set $\Lambda_n$, domain of discontinuity $\Omega_n$ and convex hull $\CH_n$; $K_n$ is a $\Gamma_n$-convex set with constants $\eps_n=\dist(\partial K_n,\CH_n)>0$ and $H_n=\max_{\partial K_n}\dist(\cdot,\CH_n)$; $F_n\colon K_n\to\Hy^3\cup\Omega_n$ is the homeomorphism of Corollary~\ref{cor:cctopology}(c); the side $\partial_{(j)}K_n=\mathrm{dev}_n(\tilde S_j)$ faces the component $\Omega_{n,j}$, with stabilizer $\Gamma_{n,j}=\varrho_n(\Pi_j)$; $\mathcal D_{n,j}$ is the surface of~\S\ref{sec:ccsets} for $\Omega_{n,j}$, with folding map $\varpi_{n,j}$, and $\partial_j\CC_n=\mathcal D_{n,j}/\Gamma_{n,j}$, with its hyperbolic metric $m_{n,j}$, is marked through $z\mapsto q(z)$; and $Y_n\in\Teich(\partial M)$ is the marked conformal boundary. The constants $A_0$ and $H$ of~\S\S\ref{sec:ccsetting}--\ref{sec:ccP} are replaced by those of Lemma~\ref{lem:inddata} and Proposition~\ref{prop:inddist} below. We also write $q$ for the nearest-point retraction of $\Hy^3$ onto a convex hull, which extends the map $z\mapsto q(z)$ of~\S\ref{sec:qfsets} by the identity on the hull. For a component $\Omega_\alpha$ as in Lemma~\ref{lem:domes}, let $\varkappa_\alpha\colon\Nb_\alpha\to\mathcal D_\alpha$ be the map $(q,\nu)\mapsto q$ of Lemma~\ref{lem:domes}(c), on the side of $\nu$ in the double case, and $r_{\Omega_\alpha}=\varkappa_\alpha\circ e^{-1}\colon\Omega_\alpha\to\mathcal D_\alpha$ the nearest-point retraction.

Let $I_n$ be the intrinsic metric of $\partial K_n$, the infimum of the lengths of curves in $\partial K_n$; it is infinite between distinct components. Let $\tilde\imath_n\colon\tilde S_j\to\tilde S_j$ be the lift of $\iota_n$ obtained by lifting an isotopy from the identity; it commutes with $\Pi_j$ and is $\Pi_j$-equivariantly homotopic to the identity. Let $\tilde d_j$ and $\tilde d_{j,n}$ be the lifts of $d_j$ and $d_{j,n}$ to $\tilde S_j$, and put
\[
f_{n,j}=\mathrm{dev}_n\circ\tilde\imath_n^{-1}\colon(\tilde S_j,\tilde d_{j,n})\to(\partial_{(j)}K_n,I_n).
\]
Since $\mathrm{dev}_n$ is an isometric embedding of $(\tilde M,\tilde g_n)$, it maps the lift of the Riemannian metric $\mathrm I_{g_n}|_{S_j}$ onto the induced Riemannian metric of $\partial_{(j)}K_n$. So $f_{n,j}$ is a $\varrho_n|_{\Pi_j}$-equivariant isometry onto $\partial_{(j)}K_n$, and it induces an isometry from $(S_j,d_{j,n})$ onto $\partial_{(j)}K_n/\Gamma_{n,j}$ with the quotient metric; in particular both have the same area.

Fix $r_0>0$ such that, for every $j$, every $d_j$-ball of radius $r_0$ lies in an open disc of $S_j$, and discard the $n$ with $\mu_n\ge r_0/16$. For a metric $\delta$ on $S_j$ and a free homotopy class $\gamma$ of closed curves, $L_\delta(\gamma)$ is the infimum of the $\delta$-lengths of curves in $\gamma$, as in~\S\ref{sec:ccB}.

\begin{lemma}\label{lem:inddata}
For every $j$ and $n$:
\begin{enumerate}[label=(\alph*)]
\item every $d_{j,n}$-ball of radius $r_0/2$ lies in a $d_j$-ball of radius $r_0$;
\item for $\delta=d_j$ and for $\delta=d_{j,n}$, and every covering $\hat S\to S_j$ with the lifted metric $\hat\delta$, the covering map is an isometry from each $\hat\delta$-ball of radius $r_0/8$ onto the $\delta$-ball of radius $r_0/8$ about the image of its centre; and
\[
\tilde d_j\le\tilde d_{j,n}+\Big(\frac{16\,\tilde d_{j,n}}{r_0}+1\Big)\mu_n,\qquad\tilde d_{j,n}\le\tilde d_j+\Big(\frac{16\,\tilde d_j}{r_0}+1\Big)\mu_n;
\]
\item $D_j=\sup_n\diam(S_j,d_{j,n})$ is finite, and $4\pi(g_j-1)<\mathrm{area}(S_j,d_{j,n})\le A_j=2\pi(\cosh D_j-1)$;
\item $\limsup_nL_{d_{j,n}}(\gamma)\le L_{d_j}(\gamma)$ for every free homotopy class $\gamma$ of closed curves in $S_j$.
\end{enumerate}
\end{lemma}

We put $A_0=\max_jA_j$. By~(b), $\tilde d_{j,n}\to\tilde d_j$ uniformly on compact subsets of $\tilde S_j\times\tilde S_j$.

\begin{proof}
(a) $B_{d_{j,n}}(x,r_0/2)\subset B_{d_j}(x,r_0/2+\mu_n)\subset B_{d_j}(x,r_0)$.

(b) Let $x\in S_j$, $\hat x\in\hat S$ a lift, and $U=B_{d_j}(x,r_0)$. It is path-connected and lies in a disc, so loops in $U$ are null-homotopic in $S_j$, and $U$ is evenly covered; let $\hat U$ be the sheet containing $\hat x$. For $y\in B_\delta(x,r_0/8)$ we have $B_\delta(y,r_0/4)\subset B_\delta(x,3r_0/8)\subset U$, by~(a) if $\delta=d_{j,n}$. So paths from $y$ of $\delta$-length less than $r_0/4$ stay in $U$, and their lifts starting in $\hat U$ stay in $\hat U$. Hence the $\hat\delta$-ball of radius $r_0/8$ about $\hat x$ lies in $\hat U$, every point of $B_\delta(x,r_0/8)$ has a lift in this ball, and for $y,z\in B_\delta(x,r_0/8)$ with lifts $\hat y,\hat z\in\hat U$ we get $\hat\delta(\hat y,\hat z)\le\delta(y,z)$ by lifting near-minimizing paths; the reverse inequality holds since the covering map is $1$-Lipschitz. For the comparison, let $c$ be a path in $\tilde S_j$ from $\tilde x$ to $\tilde y$ of $\tilde d_{j,n}$-length $\ell\le\tilde d_{j,n}(\tilde x,\tilde y)+\eta$, and choose points $\tilde z_0=\tilde x,\dots,\tilde z_N=\tilde y$ on $c$ at $\tilde d_{j,n}$-arclength steps at most $r_0/16$, with $N\le16\ell/r_0+1$. Their images satisfy $d_j(z_i,z_{i+1})\le d_{j,n}(z_i,z_{i+1})+\mu_n<r_0/8$, and $\tilde z_{i+1}$ lies in the sheet over $B_{d_j}(z_i,r_0)$ containing $\tilde z_i$, since the arc of $c$ between them projects into $B_{d_{j,n}}(z_i,r_0/16)$. By the isometry on balls of radius $r_0/8$, for $\delta=d_j$, $\tilde d_j(\tilde z_i,\tilde z_{i+1})=d_j(z_i,z_{i+1})$. Summing, $\tilde d_j(\tilde x,\tilde y)\le\ell+N\mu_n$, and we let $\eta\to0$. The second inequality has the same proof.

(c) The diameters are at most $\diam(S_j,d_j)+\sup_n\mu_n$. Since $d_{j,n}$ is smooth with curvature greater than $-1$, Bishop's comparison theorem gives $\mathrm{area}\,B(x,R)\le2\pi(\cosh R-1)$ for its balls, and $S_j$ is the closed ball of radius $D_j$ about any point. By the Gauss--Bonnet theorem, $\int K\,dA=4\pi(1-g_j)$, and $K>-1$ gives $\mathrm{area}(S_j,d_{j,n})>4\pi(g_j-1)$.

(d) Let $c$ be a closed curve in $\gamma$ of $d_j$-length at most $L_{d_j}(\gamma)+\eta$, with consecutive vertices $v_0,\dots,v_N=v_0$ at $d_j$-arclength at most $r_0/16$. Join consecutive vertices by $d_{j,n}$-shortest paths. Such a path has $d_{j,n}$-length at most $d_j(v_i,v_{i+1})+\mu_n<r_0/8$, so it lies in $B_{d_j}(v_i,r_0/4)$, and so does the arc of $c$ between $v_i$ and $v_{i+1}$; both lie in a disc containing $B_{d_j}(v_i,r_0)$. So the new closed curve is freely homotopic to $c$, and its $d_{j,n}$-length is at most $L_{d_j}(\gamma)+\eta+N\mu_n$.
\end{proof}

\subsection{The distance bound}\label{sec:inddist}
The bound on the distance from the boundary to the convex core comes from the following contraction property of the nearest-point retraction, applied to each boundary component separately.

\begin{lemma}\label{lem:indcontract}
Let $C\subset\Hy^3$ be a nonempty closed convex set, $r_C$ the nearest-point retraction onto $C$, and $s\ge0$. If $d(x,C)\ge s$ and $d(y,C)\ge s$, then
\[
\sinh\tfrac12d(r_C(x),r_C(y))\le\frac{\sinh\frac12d(x,y)}{\cosh s}.
\]
In particular $r_C$ is $1$-Lipschitz, and $\mathrm{length}(r_C\circ c)\le\mathrm{length}(c)/\cosh s$ for every rectifiable curve $c$ in $\{d(\cdot,C)\ge s\}$.
\end{lemma}

\begin{proof}
Put $p=r_C(x)$, $q=r_C(y)$ and $\ell=d(p,q)$, and assume $\ell>0$. Let $\sigma$ be the geodesic with $\sigma(0)=p$ and $\sigma(\ell)=q$, parametrized by arc length, and use cylindrical coordinates around $\sigma$ as in Step~1 of the proof of Lemma~\ref{lem:Pc}: a point is $z=\cosh\rho\,\sigma(t)+\sinh\rho\,(\cos\phi\,e_1+\sin\phi\,e_2)$, with $d(z,\sigma)=\rho$ and foot $\sigma(t)$ on $\sigma$, and
\[
\cosh d(z,z')=\cosh\rho\cosh\rho'\cosh(t-t')-\sinh\rho\sinh\rho'\cos(\phi-\phi').
\]
Let $(\rho_x,\phi_x,t_x)$ and $(\rho_y,\phi_y,t_y)$ be the coordinates of $x$ and $y$. Since $\cosh d(x,\sigma(t))=\cosh\rho_x\cosh(t-t_x)$, and $p$ is the unique point of $C\supset[p,q]$ nearest to $x$, the minimum of $t\mapsto d(x,\sigma(t))$ on $[0,\ell]$ is attained only at $t=0$; so $t_x\le0$, and likewise $t_y\ge\ell$. Put $\alpha=-t_x$, $\beta=t_y-\ell$, $a=d(x,p)\ge s$ and $b=d(y,q)\ge s$. Then $\cosh a=\cosh\rho_x\cosh\alpha$ and $\cosh b=\cosh\rho_y\cosh\beta$, so $\sinh\rho_x\le\sinh a$ and $\sinh\rho_y\le\sinh b$. Using $\cos\le1$, $\cosh(\ell+\alpha+\beta)\ge\cosh\ell\cosh\alpha\cosh\beta$ and these bounds,
\begin{align*}
\cosh d(x,y)&\ge\cosh\ell\cosh a\cosh b-\sinh a\sinh b\\
&=\tfrac12(\cosh\ell-1)\cosh(a+b)+\tfrac12(\cosh\ell+1)\cosh(a-b).
\end{align*}
For $a,b\ge s$ the right-hand side is at least its value at $a=b=s$, so $\cosh d(x,y)-1\ge\frac12(\cosh\ell-1)(\cosh2s+1)=(\cosh\ell-1)\cosh^2s$, which is the claim. For $s=0$ it shows that $r_C$ is $1$-Lipschitz. For a curve $c$, let $d_i=d(c(t_i),c(t_{i+1}))$ for a partition of mesh tending to $0$; then $d(r_C(c(t_i)),r_C(c(t_{i+1})))\le2\sinh(d_i/2)/\cosh s\le d_i(1+d_i^2)/\cosh s$ for $d_i\le1$, and $\sum_id_i^3\le(\max_id_i)^2\,\mathrm{length}(c)\to0$.
\end{proof}

\begin{lemma}\label{lem:indseg}
Let $\Gamma$ be a convex co-compact non-elementary Kleinian group with $\Omega\ne\emptyset$, and $K\supset\CH$ a $\Gamma$-invariant closed convex set with nonempty interior and $K/\Gamma$ compact. Then every point of $\mathrm{int}\,K$ lies on a segment joining two points of $\partial K$, $K\subset N_{H'}(\CH)$ with $H'=\max_{\partial K}\dist(\cdot,\CH)$, and if $\partial K\subset\CH$, then $K=\CH$.
\end{lemma}

\begin{proof}
The function $\dist(\cdot,\CH)$ is $\Gamma$-invariant and $K/\Gamma$ is compact, so $K\subset N_D(\CH)$ for some $D$, and the closure of $K$ in the closed ball $\bar B^3$ meets the sphere only in $\Lambda$. The set $\Lambda$ has measure zero by Ahlfors' theorem (\S\ref{sec:ccFQC}). For $x\in\mathrm{int}\,K$, the visual map from the unit sphere at $x$ to the sphere at infinity is a diffeomorphism, so the directions at $x$ pointing to $\Lambda$, and their opposites, form sets of measure zero, and some geodesic through $x$ has both endpoints in $\Omega$. It leaves $K$ in both directions, so $x$ lies on a segment joining two points of $\partial K$. As $\dist(\cdot,\CH)$ is convex, $\dist(x,\CH)\le H'$, the maximum being attained since $\partial K/\Gamma$ is compact. If $\partial K\subset\CH$, then $\mathrm{int}\,K\subset\CH$ by convexity of $\CH$, and $K$, the closure of its interior, equals $\CH$.
\end{proof}

\begin{proposition}\label{prop:inddist}
For every $n$ and $j$:
\begin{enumerate}[label=(\alph*)]
\item $\min_{\partial_{(j)}K_n}\dist(\cdot,\CH_n)\le\mathrm{arcosh}\big((\mathrm{area}(S_j,d_{j,n})/4\pi(g_j-1))^{1/2}\big)$;
\item $\max_{\partial_{(j)}K_n}\dist(\cdot,\CH_n)-\min_{\partial_{(j)}K_n}\dist(\cdot,\CH_n)\le\diam(S_j,d_{j,n})$.
\end{enumerate}
Moreover, $H_n\le H$ and $K_n\subset N_H(\CH_n)$ for all $n$, where
\[
H=\max_j\Big(D_j+\mathrm{arcosh}\big((A_j/4\pi(g_j-1))^{1/2}\big)\Big).
\]
\end{proposition}

The arguments of $\mathrm{arcosh}$ are greater than $1$ by Lemma~\ref{lem:inddata}(c).

\begin{proof}
(b) The function $\dist(\cdot,\CH_n)$ is $\Gamma_n$-invariant and $1$-Lipschitz for the distance of $\Hy^3$, which is at most $I_n$. For $z,z'\in\partial_{(j)}K_n$, since $f_{n,j}$ induces an isometry from $(S_j,d_{j,n})$ onto $\partial_{(j)}K_n/\Gamma_{n,j}$, there is $\gamma\in\Gamma_{n,j}$ with $I_n(z,\gamma z')\le\diam(S_j,d_{j,n})$, and $|\dist(z,\CH_n)-\dist(z',\CH_n)|\le I_n(z,\gamma z')$.

(a) Let $m$ be the minimum, attained since $\partial_{(j)}K_n/\Gamma_{n,j}$ is compact. The map $z\mapsto\varkappa_{n,j}(q(z),\nu(z))$ from $\partial_{(j)}K_n$ to $\mathcal D_{n,j}$, where $\varkappa_{n,j}$ is the map of Lemma~\ref{lem:domes}(c) for $\Omega_{n,j}$, induces a homotopy equivalence from $\partial_{(j)}K_n/\Gamma_{n,j}\cong(S_j,d_{j,n})$ onto $\partial_j\CC_n$ (Lemma~\ref{lem:domes}(c)), which therefore has degree $\pm1$ and is surjective. The length of the image of a curve $c$ in $\partial_{(j)}K_n$ is the length of $q\circ c$ (Lemma~\ref{lem:domes}(b)), which is at most $\mathrm{length}(c)/\cosh m$ by Lemma~\ref{lem:indcontract}, since $\partial_{(j)}K_n\subset\{\dist(\cdot,\CH_n)\ge m\}$. So the induced map $(S_j,d_{j,n})\to(\partial_j\CC_n,m_{n,j})$ is $(1/\cosh m)$-Lipschitz and surjective. Since Lipschitz maps with constant $L$ multiply $2$-dimensional Hausdorff measure by at most $L^2$, and $\partial_j\CC_n$ is a closed hyperbolic surface of genus $g_j$,
\[
4\pi(g_j-1)=\mathrm{area}(\partial_j\CC_n)\le\mathrm{area}(S_j,d_{j,n})/\cosh^2m.
\]
By (a), (b) and Lemma~\ref{lem:inddata}(c), $\dist(\cdot,\CH_n)\le H$ on every side $\partial_{(j)}K_n$, hence on $\partial K_n$, whose components are translates of the sides. So $H_n\le H$, and $K_n\subset N_{H_n}(\CH_n)$ by Lemma~\ref{lem:indseg}.
\end{proof}

\subsection{Compressible curves and the boundary of the convex core}\label{sec:indPc}
For a metric $\delta$ on $S_j$, let $L_c(\delta)$ be the infimum of the $\delta$-lengths of closed curves on $S_j$ that are compressible in $M$, with $L_c(\delta)=\infty$ if $S_j$ is incompressible, and put $L_c=\min_jL_c(d_j)$. For the induced metric, compressible curves are automatically long:

\begin{lemma}\label{lem:indLc}
For every $j$, $L_c(d_j)\ge2r_0$ and $\liminf_nL_c(d_{j,n})\ge L_c(d_j)$. In particular $L_c>0$, and, if $L_c<\infty$, $L_c(d_{j,n})>L_c/2$ for all $j$ and all large $n$.
\end{lemma}

\begin{proof}
A closed curve of $d_j$-length less than $2r_0$ lies in the $d_j$-ball of radius $r_0$ about any of its points, hence in a disc, so it is not compressible; thus $L_c(d_j)\ge2r_0$. Let $S_j$ be compressible. Lemma~\ref{lem:inddata}(d), applied to a compressible class $\gamma$ with $L_{d_j}(\gamma)\le L_c(d_j)+1$, gives $L_c(d_{j,n})\le L_c(d_j)+2$ for large $n$. Let $c_n$ be a compressible closed curve of $d_{j,n}$-length $\ell_n\le L_c(d_{j,n})+1/n\le L_c(d_j)+3$, with consecutive vertices $v_0,\dots,v_N=v_0$ at $d_{j,n}$-arclength at most $r_0/16$, where $N\le16\ell_n/r_0+1$. Then $d_j(v_i,v_{i+1})<r_0/8$. Join consecutive vertices by $d_j$-shortest paths, which exist since $(S_j,d_j)$ is a compact length space. Such a path lies in $B_{d_j}(v_i,r_0/8)$, and so does the arc of $c_n$ between $v_i$ and $v_{i+1}$, which lies in $B_{d_{j,n}}(v_i,r_0/16)$; both lie in a disc. So the new closed curve is freely homotopic to $c_n$, hence compressible, and its $d_j$-length is at most $\ell_n+N\mu_n$. Therefore $L_c(d_j)\le L_c(d_{j,n})+1/n+(16(L_c(d_j)+3)/r_0+1)\mu_n$.
\end{proof}

If $L_c<\infty$, define $h_c>0$, $c_2$, $k_c$, $\tau_c$ and $s_{\mathrm I}$ by
\[
\sinh h_c=\frac{L_c}{4\pi},\qquad c_2=4\,\mathrm{arsinh}(\exp(-1)\tanh h_c),\qquad k_c=\lfloor A_0/c_2\rfloor,
\]
\[
\tau_c=H+\tfrac52+2k_c,\qquad s_{\mathrm I}=1/\cosh\tau_c;
\]
if $L_c=\infty$, put $s_{\mathrm I}=\infty$. These constants depend only on $L_c$, $A_0$ and $H$.

\begin{lemma}\label{lem:indPc}
Let $n$ be such that $L_c(d_{j,n})>L_c/2$ for every $j$ (no condition if $L_c=\infty$). Then, for every $j$, every closed geodesic of $(\partial_j\CC_n,m_{n,j})$ with trivial deck class has length at least $s_{\mathrm I}$.
\end{lemma}

\begin{proof}
If $L_c=\infty$, every $S_j$ is incompressible, so $\Omega_{n,j}$ and $\mathcal D_{n,j}$ are simply connected (\S\ref{sec:ccsetting}, Lemma~\ref{lem:domes}(c)), and there is no closed geodesic with trivial deck class. Let $L_c<\infty$, fix $j$, and suppose that $c$ is a closed geodesic of $\partial_j\CC_n$ with trivial deck class and length $\ell<s_{\mathrm I}$; note that $s_{\mathrm I}<1$. Write $K=K_n$, $\CH=\CH_n$, $\mathcal D=\mathcal D_{n,j}$ and $\varpi=\varpi_{n,j}$.

\emph{Step 1: the tube.} Steps~0 and~1 of the proof of Lemma~\ref{lem:Pc}, Lemma~\ref{lem:thin} and statements (T1)--(T5) of Lemma~\ref{lem:tube} hold, with the notation $\tau_0=\mathrm{arcosh}(1/\ell)$, $\zeta$, $u_1\ge\tau_0$, $s(\cdot)$, $V_t$, $\bar\rho$, $u_2=u_1-\frac32-H$, $Z_s$ and $R$ introduced there. Indeed, their proofs require only $\ell<1$, Lemma~\ref{lem:domes}(b), the absence of torsion in $\Gamma_n$, the inclusions $K\subset N_H(\CH)$ (Proposition~\ref{prop:inddist}) and $\CH\subset\mathrm{int}\,K$ (since $\eps_n>0$), the smoothness of $\partial K$, and, in (T3), the bound $\mathrm{area}(\partial_{(j)}K/\Gamma_{n,j})\le A_0$, which holds by Lemma~\ref{lem:inddata}(c), since $f_{n,j}$ induces an isometry from $(S_j,d_{j,n})$ onto this quotient. Since $\ell<s_{\mathrm I}$, we have $\tau_0>\tau_c$, hence $u_2\ge\tau_0-\frac32-H>1+2k_c$.

\emph{Step 2: a thin slice.} We show that $\bar\rho(t)\le h_c$ for some $t\in[-u_2+1,u_2-1]$. Let $B$ be the set of $s\in[-u_2+1,u_2-1]$ with $\bar\rho(s)>h_c$, and $v_1<\dots<v_{k'}$ a maximal subset of $B$ with pairwise gaps greater than $2$. The intervals $[v_i-1,v_i+1]$ lie in $[-u_2,u_2]$ and have disjoint interiors. By (T5), $\bar\rho\ge\mathrm{arsinh}(\exp(-1)\tanh h_c)$ on each of them, so by (T4) the area of $R$ over each of them is at least $c_2$, and by (T3), $k'c_2\le A_0$, that is, $k'\le k_c$. By maximality, $B\subset\bigcup_i[v_i-2,v_i+2]$, a set of total length at most $4k_c<2u_2-2$. So $B\ne[-u_2+1,u_2-1]$.

\emph{Step 3: the slice is short.} By (T2), $Z_t\subset\partial_{(j)}K$ is a smooth Jordan curve, the relative boundary of the compact convex set $K\cap V_t$ in the plane $V_t$, whose relative interior contains $\zeta(t)\in\CH\subset\mathrm{int}\,K$. By Step~2, $K\cap V_t$ lies in the disc of $V_t$ of radius $h_c$ about $\zeta(t)$. The perimeter of compact convex sets in $\Hy^2$ is monotone under inclusion, since the nearest-point retraction onto the smaller set is $1$-Lipschitz (Lemma~\ref{lem:indcontract}) and maps the boundary of the larger set onto that of the smaller. Hence $\mathrm{length}(Z_t)\le2\pi\sinh h_c=L_c/2$.

\emph{Step 4: the slice is essential in $\partial_{(j)}K$.} First, $\partial_\infty V_t\subset\Omega_n$: if $\xi\in\partial_\infty V_t\cap\Lambda_n$, the geodesic ray from $\zeta(t)\in\CH$ to $\xi$ lies in $\CH\cap V_t$, which is bounded by Lemma~\ref{lem:thin}, since $|t|<u_1-\frac12$. For $z\in Z_t$ let $\beta_z\colon[0,\infty]\to\Hy^3\cup\partial_\infty V_t$ be the geodesic ray in $V_t$ from $z$ pointing away from $\zeta(t)$, and $\xi(z)=\beta_z(\infty)$. Since $\zeta(t)$ lies in the relative interior of $K\cap V_t$ and $z$ on its relative boundary, $\beta_z((0,\infty))$ misses $K$. The map $(z,s)\mapsto\beta_z(s)$ is continuous on $Z_t\times[0,\infty]$ for the topology of the closed ball, and $\xi$ is a homeomorphism of $Z_t$ onto $\partial_\infty V_t$, the radial projection from $\zeta(t)$ in $V_t$. By Lemma~\ref{lem:normalrays}(a) and Corollary~\ref{cor:cctopology}(a), the map from $\partial K\times[0,\infty]$ to $(\Hy^3\setminus\mathrm{int}\,K)\cup\Omega_n$ sending $(z,s)$ to $\exp_{q(z)}((d(z,\CH)+s)\,\nu(z))$ for $s<\infty$ and to $e(q(z),\nu(z))=F_n(z)$ for $s=\infty$ is a homeomorphism; let $\mathrm{pr}_K$ be its inverse followed by the projection to $\partial K$. Then $\mathrm{pr}_K$ is continuous, $\mathrm{pr}_K=\mathrm{id}$ on $\partial K$, and $\mathrm{pr}_K=F_n^{-1}$ on $\Omega_n$. So $(z,s)\mapsto\mathrm{pr}_K(\beta_z(s))$ is a homotopy in $\partial K$ from the inclusion of $Z_t$ to $F_n^{-1}\circ\xi$. Its image is connected and contains $Z_t\subset\partial_{(j)}K$, so it lies in $\partial_{(j)}K$, and $\partial_\infty V_t=\xi(Z_t)$ lies in $F_n(\partial_{(j)}K)=\Omega_{n,j}$. The plane $V_t$ is orthogonal to $\zeta$, so the circle $\partial_\infty V_t$ separates the endpoints of $\zeta$, which lie in $\Lambda_n$ (Lemma~\ref{lem:domes}(b)). As $\xi$ parametrizes this circle once, it is not null-homotopic in the complement of these endpoints, which contains $\Omega_{n,j}$. Since $F_n$ restricts to a homeomorphism from $\partial_{(j)}K$ onto $\Omega_{n,j}$, the curve $F_n^{-1}\circ\xi$, hence $Z_t$, is not null-homotopic in $\partial_{(j)}K$.

\emph{Step 5: conclusion.} The closed curve $f_{n,j}^{-1}(Z_t)$ in $\tilde S_j$ is not null-homotopic there, so its projection to $S_j$ is compressible (\S\ref{sec:ccsets}). Its $d_{j,n}$-length is the length of $Z_t$, since $f_{n,j}$ is an isometry and the covering $\tilde S_j\to S_j$ is a local isometry; by Step~3 it is at most $L_c/2$, which contradicts $L_c(d_{j,n})>L_c/2$. Hence $\ell\ge s_{\mathrm I}$.
\end{proof}

\subsection{The conformal boundary and the holonomies}\label{sec:indconf}
For a free homotopy class $\gamma$ of closed curves in $S_j$, $\ell_{m_{n,j}}(\gamma)$ is the length of the closed $m_{n,j}$-geodesic in the class corresponding to $\gamma$ under the marking of $\partial_j\CC_n$, as in~\S\ref{sec:ccB}, and $0$ if $\gamma$ is trivial.

\begin{proposition}\label{prop:indconf}
\begin{enumerate}[label=(\alph*)]
\item For all $n$ and $j$ and every free homotopy class $\gamma$ of closed curves in $S_j$, compressible classes included,
\[
\ell_{m_{n,j}}(\gamma)\le L_{d_{j,n}}(\gamma)\le L_{d_j}(\gamma)+o(1).
\]
\item The marked conformal boundaries $Y_n$ lie in a compact subset of $\Teich(\partial M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The marking of $\partial_j\CC_n$ is induced by the map $z\mapsto\varkappa_{n,j}(q(z),\nu(z))$ from $\partial_{(j)}K_n$ to $\mathcal D_{n,j}$, composed with the identification of $S_j$ with $\partial_{(j)}K_n/\Gamma_{n,j}$ through $\mathrm{dev}_n$. Since $\mathrm{dev}_n=f_{n,j}\circ\tilde\imath_n$ on $\tilde S_j$, and $\tilde\imath_n$ is $\Pi_j$-equivariantly homotopic to the identity, the identification through $f_{n,j}$ gives the same marking up to homotopy. As in the proof of Proposition~\ref{prop:inddist}(a), with $m$ replaced by $0$, the map $z\mapsto\varkappa_{n,j}(q(z),\nu(z))$ does not increase lengths of curves. So a closed curve in $\gamma$ of $d_{j,n}$-length at most $L_{d_{j,n}}(\gamma)+\eta$ is mapped to a closed curve of at most this length in the class of $\partial_j\CC_n$ corresponding to $\gamma$. If $\gamma$ is nontrivial, so is this class, the marking being a homotopy equivalence, and its closed geodesic is a shortest curve in it. The second inequality is Lemma~\ref{lem:inddata}(d).

(b) The argument of Proposition~\ref{prop:ccB} goes through, with Lemma~\ref{lem:Pc} replaced by Lemma~\ref{lem:indPc}, which holds for large $n$ by Lemma~\ref{lem:indLc}, $s_c$ by $s_{\mathrm I}$, and Lemma~\ref{lem:ccR}(c) by~(a), that is, $K_q$ by $1$.
\end{proof}

The proof of Lemma~\ref{lem:ccFQC} goes through for the present sequence $\varrho_n$: by Proposition~\ref{prop:indconf}(b) we may assume that $Y_n$ converges in $\Teich(\partial M)$; the homeomorphism $j_{\varrho_n}=(F_n\circ\mathrm{dev}_n)/\pi_1M$, which is defined as soon as $\eps_n>0$, shows that $[\varrho_n]\in\mathcal C$, with $\beta([\varrho_n])$ the class of $Y_n$; and the rest of the proof does not involve the realizations. We renormalize by the elements $A_n$ of Lemma~\ref{lem:ccFQC}, as in~\S\ref{sec:ccFQC}, replacing moreover $f_{n,j}$ by $A_n\circ f_{n,j}$; Propositions~\ref{prop:inddist} and~\ref{prop:indconf} are invariant under this. Thus $\varrho_n\to\varrho_\infty$ with $[\varrho_\infty]\in\mathcal C$, the quasiconformal homeomorphisms $\phi_n$ converge uniformly to the identity and satisfy $\phi_n\varrho_\infty(\gamma)\phi_n^{-1}=\varrho_n(\gamma)$ for $\gamma\in\pi_1M$, and $\Gamma_\infty$, $\Lambda_\infty$, $\Omega_\infty$, $\CH_\infty$ and $\CC_\infty$ are as there. As $\phi_n$ maps each component of $\Omega_\infty$ equivariantly onto a component of $\Omega_n$, \S\ref{sec:ccsets} applies to $\Gamma_\infty$, as in~\S\ref{sec:cclimit}.

\subsection{Continuity of intrinsic metrics}\label{sec:indalex}
Closed sets $A_n\subset\Hy^3$ \emph{converge on compact sets} to a closed set $A$ if every point of $A$ is a limit of points $a_n\in A_n$, and every limit of points $a_{n_k}\in A_{n_k}$ lies in $A$. Every sequence of closed sets has a subsequence converging in this sense (Blaschke selection), limits of convex sets are convex, and for compact sets contained in a fixed compact set this is convergence in the Hausdorff distance. The intrinsic metric of the boundary $F$ of a closed convex set is the infimum of the lengths of curves in $F$; a curve in $F$ has the same length for the intrinsic metric and for the distance of $\Hy^3$.

\begin{lemma}\label{lem:indconv}
Let $A_n\to A$ be closed convex subsets of $\Hy^3$ converging on compact sets.
\begin{enumerate}[label=(\alph*)]
\item If $B(y,2r)\subset A$, then $B(y,r)\subset A_n$ for large $n$.
\item If $\mathrm{int}\,A\ne\emptyset$ and $x_n\in\partial A_n$ converge to $x$, then $x\in\partial A$.
\item If $B$ is a closed ball with $\mathrm{int}\,A\cap\mathrm{int}\,B\ne\emptyset$, then $A_n\cap B\to A\cap B$ in the Hausdorff distance, and $\mathrm{int}(A\cap B)\ne\emptyset$.
\item Let $C_n\to C$ be compact convex sets with $B(o,2r)\subset C$ for some $o$ and $r>0$. Then $\partial C$ and, for large $n$, $\partial C_n$ are topological spheres, and there is $L$ such that $d_{\partial C_n}(X,X')\le L\,d(X,X')$ for all $X,X'\in\partial C_n$ and large $n$, and likewise for $C$, where $d_{\partial C}$ denotes the intrinsic metric.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose finitely many points of $B(y,2r)$ whose convex hull contains $\bar B(y,3r/2)$, for instance the vertices of a polyhedron in the Klein model centred at $y$, and approximate them by points of $A_n$. For large $n$ the convex hull of the approximants contains $B(y,r)$, and it lies in $A_n$.

(b) The point $x$ lies in $A$. If it lay in $\mathrm{int}\,A$, then $B(x,2r)\subset A$ for some $r>0$, and $x_n\in B(x,r)\subset\mathrm{int}\,A_n$ for large $n$ by~(a), a contradiction.

(c) Limits of points of $A_n\cap B$ lie in $A\cap B$. Conversely, let $y\in A\cap B$ and $y_0\in\mathrm{int}\,A\cap\mathrm{int}\,B$. The points $y'\ne y$ of the segment $[y,y_0]$ lie in $\mathrm{int}\,A\cap\mathrm{int}\,B$, hence in $A_n$ for large $n$ by~(a), and a diagonal argument gives points of $A_n\cap B$ converging to $y$. In the compact set $B$ this is Hausdorff convergence.

(d) In the Klein model centred at $o$, for large $n$ the sets $C_n$ and $C$ are Euclidean convex bodies containing a Euclidean ball $B_E(0,r')$ and contained in $B_E(0,R')$ with $R'<1$, by~(a) and Hausdorff convergence. The gauge function of such a body is convex and at most $|x|/r'$, hence $(1/r')$-Lipschitz, and the radial function $\rho_C$ on the unit sphere is its reciprocal, so it is $(R'^2/r')$-Lipschitz. Hence the radial maps $u\mapsto\rho_C(u)u$ from the unit sphere onto $\partial C_n$ and $\partial C$ are uniformly bi-Lipschitz for the Euclidean metric, hence for the hyperbolic metric, which is uniformly equivalent to the Euclidean metric on $B_E(0,R')$. In particular these boundaries are topological spheres, and the intrinsic distance of two of their points is at most the length of the image of a shortest great-circle arc joining their directions, which gives $L$.
\end{proof}

\begin{proposition}\label{prop:alexcont}
Let $C_n,C\subset\Hy^3$ be compact convex sets with nonempty interior such that $C_n\to C$ in the Hausdorff distance, and let $F_n=\partial C_n$ and $F=\partial C$, with their intrinsic metrics $d_{F_n}$ and $d_F$. If $X_n,Y_n\in F_n$ converge to $X,Y$, then $X,Y\in F$ and $d_{F_n}(X_n,Y_n)\to d_F(X,Y)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:indconv}(b), $X,Y\in F$. By Lemma~\ref{lem:indconv}(d), $(F_n,d_{F_n})$ is a compact length space, hence geodesic.

\emph{Lower bound.} Let $c_n$ be $d_{F_n}$-shortest paths from $X_n$ to $Y_n$. Their lengths $\ell_n\le L\,d(X_n,Y_n)$ are bounded. Parametrize them proportionally to arc length, and pass to a subsequence realizing $\liminf_n\ell_n$. By the Arzel\`a--Ascoli theorem the $c_n$ converge uniformly to a curve $c$ from $X$ to $Y$, which lies in $F$ by Lemma~\ref{lem:indconv}(b), and $\mathrm{length}(c)\le\liminf_n\ell_n$ by lower semicontinuity of length. So $d_F(X,Y)\le\liminf_nd_{F_n}(X_n,Y_n)$.

\emph{Upper bound.} Let $\gamma$ be a $d_F$-shortest path from $X$ to $Y$, of length $\ell$. Work in the Klein model centred at a point $o\in\mathrm{int}\,C$, and let $h_\lambda$, $\lambda>1$, be the Euclidean homothety of ratio $\lambda$ about $o$. For $\lambda$ close to $1$, $h_\lambda(C)$ is a compact subset of $\Hy^3$; let $\kappa(\lambda)$ be the supremum over $C$ of the norm of $dh_\lambda$ for the hyperbolic metric, so that $\kappa(\lambda)\to1$ as $\lambda\to1$. Since $o\in\mathrm{int}\,C$, $C$ lies in the interior of $h_\lambda(C)$, so $C_n\subset\mathrm{int}\,h_\lambda(C)$ for large $n$. The curve $h_\lambda\circ\gamma$ lies in $\partial h_\lambda(C)$, hence outside $C_n$. The nearest-point retraction $P_n$ onto $C_n$ is $1$-Lipschitz (Lemma~\ref{lem:indcontract}) and maps $\Hy^3\setminus C_n$ into $F_n$, so $P_n\circ h_\lambda\circ\gamma$ is a curve in $F_n$ of length at most $\kappa(\lambda)\ell$. Moreover $d(P_n(h_\lambda X),X_n)\le2\,d(h_\lambda X,X_n)$, since $d(h_\lambda X,C_n)\le d(h_\lambda X,X_n)$, so $d_{F_n}(X_n,P_n(h_\lambda X))\le2L(d(h_\lambda X,X)+d(X,X_n))$ by Lemma~\ref{lem:indconv}(d), and likewise for $Y$. Hence
\[
\limsup_nd_{F_n}(X_n,Y_n)\le\kappa(\lambda)\ell+2L\big(d(h_\lambda X,X)+d(h_\lambda Y,Y)\big),
\]
and we let $\lambda\to1$.
\end{proof}

\begin{corollary}\label{cor:alexlocal}
Let $K_n\to K$ be closed convex subsets of $\Hy^3$ converging on compact sets, with $\mathrm{int}\,K\ne\emptyset$, and let $I_{K_n}$ and $I_K$ be the intrinsic metrics of $\partial K_n$ and $\partial K$. If $X_n,Y_n\in\partial K_n$ converge to $X,Y$ and $\sup_nI_{K_n}(X_n,Y_n)<\infty$, then $I_K(X,Y)<\infty$ and $I_{K_n}(X_n,Y_n)\to I_K(X,Y)$.
\end{corollary}

\begin{proof}
Put $D=\sup_nI_{K_n}(X_n,Y_n)+1$ and $\hat B=\bar B(X,2D+4)$. By Lemma~\ref{lem:indconv}(b), $X\in\partial K$, which lies in the closure of $\mathrm{int}\,K$; so $\mathrm{int}\,K\cap\mathrm{int}\,\hat B\ne\emptyset$, and by Lemma~\ref{lem:indconv}(c), Proposition~\ref{prop:alexcont} applies to $K_n\cap\hat B\to K\cap\hat B$. With $F_n=\partial(K_n\cap\hat B)$ and $F=\partial(K\cap\hat B)$, we get $d_{F_n}(X_n,Y_n)\to d_F(X,Y)$. For $n$ with $d(X_n,X)<1$, a path from $X_n$ of length less than $D$, in $\partial K_n$ or in $F_n$, stays in $B(X,D+1)\subset\mathrm{int}\,\hat B$, where $F_n$ and $\partial K_n$ coincide. Hence $d_{F_n}(X_n,Y_n)\le I_{K_n}(X_n,Y_n)<D$, and then $I_{K_n}(X_n,Y_n)\le d_{F_n}(X_n,Y_n)$; so the two distances are equal. In the limit $d_F(X,Y)\le D-1$, and the same two arguments for $K$ give $I_K(X,Y)=d_F(X,Y)$; in particular $X$ and $Y$ lie in the same component of $\partial K$.
\end{proof}

For limits with empty interior we use a one-sided version. In the Klein model with $P=\{x_3=0\}$, the vertical chords are the geodesics orthogonal to $P$, since they are fixed by the reflection $(x_1,x_2,x_3)\mapsto(x_1,x_2,-x_3)$, which is an isometry; so the vertical projection is the nearest-point retraction onto $P$. For a closed disc $E\subset P$ put $\mathrm{cyl}(E)=\{x\in B^3:(x_1,x_2,0)\in E\}$.

\begin{proposition}\label{prop:indplane}
Let $D\subset D'\subset P$ be concentric closed Euclidean discs of radii $a<a'<1$, and let $K_n$ be closed convex sets such that, for large $n$,
\begin{enumerate}[label=(\roman*)]
\item $K_n\cap\mathrm{cyl}(D')\subset\{|x_3|\le\eta_n\}$, where $\eta_n\to0$, and
\item every vertical chord over a point of $D'$ meets $\mathrm{int}\,K_n$.
\end{enumerate}
Then for large $n$:
\begin{enumerate}[label=(\alph*)]
\item $K_n\cap\mathrm{cyl}(D')=\{(p,t):p\in D',\ u_n^-(p)\le t\le u_n^+(p)\}$, where $u_n^+$ is concave, $u_n^-$ is convex, $u_n^-<u_n^+$, $|u_n^\pm|\le\eta_n$, and $u_n^\pm$ are $2\eta_n/(a'-a)$-Lipschitz on $D$ for the Euclidean metric; in particular, $\partial K_n\cap\mathrm{cyl}(\mathrm{int}\,D)$ is the disjoint union of the graphs $G_n^\pm$ of $u_n^\pm$ over $\mathrm{int}\,D$;
\item for every point of $G_n^\pm$ and every supporting plane of $K_n$ there, with open half-space $U$, the ideal disc $\partial_\infty U$ contains $\{x\in S^2:\pm x_3>c_n\}$, where $c_n\to0$ depends only on $\eta_n$ and $a'-a$;
\item for every rectifiable curve $c$ in $D$, its lift $\hat c=(c,u_n^+\circ c)$ to the closure of $G_n^+$ satisfies $\mathrm{length}(\hat c)\le(1+\vartheta_n)\,\mathrm{length}_P(c)$, where $\vartheta_n\to0$ does not depend on $c$; likewise for $G_n^-$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A vertical chord over $p\in D'$ meets $K_n$ in a segment, which meets $\mathrm{int}\,K_n$ by~(ii); its endpoints define $u_n^-(p)<u_n^+(p)$, with $|u_n^\pm|\le\eta_n$ by~(i). The upper boundary function of a convex set over a convex domain is concave and the lower one is convex, so $u_n^\pm$ are continuous on $\mathrm{int}\,D'$, and the points strictly between the two graphs are interior points of $K_n$. A concave function $u$ with $|u|\le\eta$ on $D'$ satisfies $|u(p)-u(p')|\le2\eta|p-p'|/(a'-a)$ for $p,p'\in D$, by monotonicity of slopes along the chord through $p$ and $p'$, extended to $\partial D'$.

(b) Let $z=(p,u_n^+(p))$ with $p\in\mathrm{int}\,D$, and let $\nu=(\nu_h,\nu_3)$ be the outward unit normal of a Euclidean supporting plane of $K_n$ at $z$; Euclidean and hyperbolic supporting planes coincide in the Klein model. Testing against $(p,u_n^-(p))\in K_n$ gives $\nu_3\ge0$, and testing against the points of $K_n$ over $p+(a'-a)\nu_h/|\nu_h|\in D'$ gives $(a'-a)|\nu_h|\le2\eta_n\nu_3$. So $\nu_3>0$ and $|\nu_h|/\nu_3\le2\eta_n/(a'-a)$. For $x\in S^2$,
\[
\langle x-z,\nu\rangle\ge x_3\nu_3-2|\nu_h|-\eta_n\nu_3,
\]
which is positive if $x_3>c_n=4\eta_n/(a'-a)+\eta_n$; such $x$ lie in $\partial_\infty U=\{x\in S^2:\langle x-z,\nu\rangle>0\}$. The graph $G_n^-$ is symmetric.

(c) The Klein metric $g_K$ is smooth on the compact set $\{|p|\le a,\ |t|\le\eta_0\}$, where $\eta_0=\sup_n\eta_n$, and on horizontal vectors at $(p,0)$ it restricts to the hyperbolic metric of $P$. Hence there is $C$ with $|w|_{g_K(p,t)}\le(1+C|t|)\,|w|_{g_K(p,0)}$ for horizontal $w$ and $|s\,e_3|_{g_K(p,t)}\le C|s|$. Writing $\hat c'=(c',du_n^+(c'))$ with $|du_n^+(c')|\le(2\eta_n/(a'-a))|c'|_E\le C'(\eta_n/(a'-a))\,|c'|_P$ and integrating gives the claim, with $\vartheta_n=C''(\eta_n+\eta_n/(a'-a))$.
\end{proof}

\subsection{Limits, labels and the dichotomy}\label{sec:indlimit}

\begin{lemma}\label{lem:indlimits}
After passing to a subsequence:
\begin{enumerate}[label=(\alph*)]
\item $\CH_n\to\CH_\infty$ and $K_n\to K_\infty$ on compact sets, where $K_\infty$ is a $\Gamma_\infty$-invariant closed convex set with $\CH_\infty\subset K_\infty\subset N_H(\CH_\infty)$ and $K_\infty/\Gamma_\infty$ compact;
\item for every $j$, the points $f_{n,j}(\tilde b_j)$ lie in a compact subset of $\Hy^3$;
\item for every $j$, $f_{n,j}$ converges uniformly on compact subsets of $\tilde S_j$ to a map $f_j$, which is $1$-Lipschitz from $(\tilde S_j,\tilde d_j)$ to $\Hy^3$ and $\varrho_\infty|_{\Pi_j}$-equivariant;
\item for every $j$ there is a unique component $\Omega_{\infty,j}$ of $\Omega_\infty$ with $\phi_n(\Omega_{\infty,j})=\Omega_{n,j}$ for all large $n$; its stabilizer is $\Gamma_{\infty,j}=\varrho_\infty(\Pi_j)$; and if $\pi_n$ is a supporting plane of $K_n$ at $f_{n,j}(\tilde b_j)$ and $\pi_n\to\pi$ in $\dS^3$, then $\pi$ is a supporting plane of $K_\infty$ at $f_j(\tilde b_j)$ whose open ideal disc $\partial_\infty U_\pi$ lies in $\Omega_{\infty,j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As in~\S\ref{sec:limit}, $\CH_n\to\CH_\infty$ on compact sets, since $\Lambda_n\to\Lambda_\infty$. By Proposition~\ref{prop:inddist}, $K_n\subset N_H(\CH_n)$, and Blaschke selection gives $K_n\to K_\infty$ along a subsequence. Points of $\CH_\infty$ are limits of points of $\CH_n\subset K_n$, so $\CH_\infty\subset K_\infty$. If $x_n\in K_n$ converge to $x$, choose $y_n\in\CH_n$ with $d(x_n,y_n)\le H$; their subsequential limits lie in $\CH_\infty$, so $x\in N_H(\CH_\infty)$. Invariance holds since $\varrho_n(\gamma)K_n=K_n$ and $\varrho_n(\gamma)\to\varrho_\infty(\gamma)$, and $K_\infty/\Gamma_\infty$ is compact since $\CC_\infty$ is.

(b) Let $\gamma_1,\dots,\gamma_t$ generate $\Pi_j$, and put $x_n=f_{n,j}(\tilde b_j)$. Then
\[
d(x_n,\varrho_n(\gamma_i)x_n)\le I_n(x_n,\varrho_n(\gamma_i)x_n)=\tilde d_{j,n}(\tilde b_j,\gamma_i\tilde b_j),
\]
which is bounded by Lemma~\ref{lem:inddata}(b). If $x_n\to\xi\in\partial\Hy^3$ along a subsequence, then $\varrho_\infty(\gamma_i)\xi=\xi$ for all $i$. This is impossible, because $\varrho_\infty(\Pi_j)$ is isomorphic to $\Gamma_{n,j}$, which is non-elementary (Lemma~\ref{lem:ccdual}(c)), and torsion-free elementary Kleinian groups are abelian.

(c) By Lemma~\ref{lem:inddata}(b), $d(f_{n,j}(x),f_{n,j}(y))\le\tilde d_{j,n}(x,y)\le\tilde d_j(x,y)+(16\tilde d_j(x,y)/r_0+1)\mu_n$. With~(b), the Arzel\`a--Ascoli theorem for asymptotically equicontinuous sequences and a diagonal argument over an exhaustion of $\tilde S_j$ by compact sets and over $j$ give the convergence, and the limit is $1$-Lipschitz. Equivariance passes to the limit, as $\varrho_n(\gamma)\to\varrho_\infty(\gamma)$.

(d) By Lemma~\ref{lem:sides}(c), $\partial_\infty U_{\pi_n}\subset\Omega_{n,j}$. The limit $\pi$ passes through $f_j(\tilde b_j)$, and $U_\pi$ misses $K_\infty$, since a point of $K_\infty$ in the open set $U_\pi$ would be a limit of points of $K_n$ lying in $U_{\pi_n}$; so $\pi$ supports $K_\infty$ at $f_j(\tilde b_j)$. The open ideal disc of $U_\pi$ misses $\Lambda_\infty$: otherwise a geodesic ray of $\CH_\infty\subset K_\infty$ ending at a point of $\Lambda_\infty$ in this disc would eventually enter $U_\pi$. So this disc lies in a component $\Omega'$ of $\Omega_\infty$. A closed round disc $\Delta$ in it lies in $\partial_\infty U_{\pi_n}\subset\Omega_{n,j}$ for large $n$, since the oriented planes converge, and in $\phi_n(\Omega')$ for large $n$, by Lemma~\ref{lem:ccFQC}. Two components of $\Omega_n$ that meet coincide, so $\phi_n(\Omega')=\Omega_{n,j}$, and $\Omega_{\infty,j}=\Omega'$ is unique since $\phi_n$ is a bijection on components. Its stabilizer is given by Lemma~\ref{lem:ccFQC}, as $\Stab_{\Gamma_n}(\Omega_{n,j})=\varrho_n(\Pi_j)$.
\end{proof}

Since $K_\infty$ may touch $\CH_\infty$, the description of the sides of $\Gamma$-convex sets in~\S\ref{sec:ccsets} does not apply to it. The following lemma, proved with open ideal discs and the overlap principle, replaces it. We state it for Kleinian groups with compact $\Omega/\Gamma$, which include the convex co-compact groups, since it is also used in Section~\ref{sec:indgf}.

\begin{lemma}\label{lem:indsides}
Let $\Gamma$ be a torsion-free, non-elementary Kleinian group with $\Omega/\Gamma$ compact, and let $K$ be a $\Gamma$-invariant closed convex set with nonempty interior and $\CH\subset K\subset N_{H'}(\CH)$ for some $H'<\infty$. Then $K'=N_1(K)$ is a $\Gamma$-convex set with constants $1\le H'+1$. Let $R\colon K'\to K$ be the nearest-point retraction.
\begin{enumerate}[label=(\alph*)]
\item For every supporting plane $\pi$ of $K$, the open ideal disc $\partial_\infty U_\pi$ lies in a unique component of $\Omega$, which $\pi$ is said to \emph{face}. For a component $\Omega_\alpha$, let $\partial_\alpha K$ be the set of points of $\partial K$ at which $K$ has a supporting plane facing $\Omega_\alpha$. The sets $\partial_\alpha K$ are pairwise disjoint and cover $\partial K$, and at a point of $\partial_\alpha K$ every supporting plane of $K$ faces $\Omega_\alpha$.
\item Each $\partial_\alpha K$ is open and closed in $\partial K$.
\item $R(\partial_\alpha K')=\partial_\alpha K$, where $\partial_\alpha K'$ is as in Corollary~\ref{cor:cctopology}(b). Each $\partial_\alpha K$ is nonempty and connected, and the sets $\partial_\alpha K$ are the components of $\partial K$.
\item $\gamma\,\partial_\alpha K=\partial_{\gamma\alpha}K$ for $\gamma\in\Gamma$, and $\Stab_\Gamma(\partial_\alpha K)=\Gamma_\alpha$.
\item Each $\partial_\alpha K/\Gamma_\alpha$ is compact, and $\partial K/\Gamma$ has finitely many components.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\gamma\Omega_\alpha\cap\Omega_\alpha\ne\emptyset$, then $\gamma\in\Gamma_\alpha$; so $\Omega_\alpha/\Gamma_\alpha\to\Omega/\Gamma$ is injective, with open and closed image, and $\Omega_\alpha/\Gamma_\alpha$ is compact. Hence the results of~\S\ref{sec:ccsets}, including Lemma~\ref{lem:domes}, hold for $\Gamma$ and all components of $\Omega$, as recorded for $\Gamma_\infty$ in~\S\ref{sec:gflimit}. The set $K'$ is closed, convex and $\Gamma$-invariant, with $N_1(\CH)\subset K'\subset N_{H'+1}(\CH)$.

(a) The half-space $U_\pi$ misses $K\supset\CH$. A point of $\Lambda$ in $\partial_\infty U_\pi$ would be the endpoint of a geodesic ray in $\CH$ that eventually enters $U_\pi$, since geodesics joining points of $\Lambda$ lie in $\CH$. So the connected set $\partial_\infty U_\pi$ lies in $\Omega$, hence in one component. If $z\in\partial K$ has supporting planes $\pi,\pi'$ facing different components, then $U_\pi\cap U_{\pi'}=\emptyset$ by the overlap principle (Lemma~\ref{lem:sides}(b)), which holds for any two open half-spaces whose open ideal discs miss $\Lambda$. Two disjoint open half-spaces whose boundary planes pass through $z$ are complementary, so $K\subset\pi=\pi'$, which contradicts $\mathrm{int}\,K\ne\emptyset$. Every point of $\partial K$ has a supporting plane.

(b) Let $z\in\partial_\alpha K$, let $z_m\to z$ in $\partial K$, and let $\pi_m$ support $K$ at $z_m$. A subsequential limit $\pi'$ of $(\pi_m)$ supports $K$ at $z$, so it faces $\Omega_\alpha$ by~(a). Along the subsequence, the point of $U_{\pi'}$ at distance $1$ from $z$ on the normal of $\pi'$ through $z$ lies in $U_{\pi_m}$ for large $m$, so $\pi_m$ faces $\Omega_\alpha$ by the overlap principle. Hence $z_m\in\partial_\alpha K$ for all large $m$, and $\partial_\alpha K$ is open; it is closed, being the complement of the union of the others.

(c) For $z\in\partial K$ and the outward unit normal $\nu$ of a supporting plane at $z$, the point $y=\exp_z(\nu)$ satisfies $d(y,K)=1$ and $R(y)=z$; so $R(\partial K')=\partial K$. Let $y\in\partial_\alpha K'$ and $z=R(y)$. The plane $\pi_z$ through $z$ orthogonal to $[z,y]$ supports $K$. The plane $\pi_y$ through $y$ orthogonal to $[z,y]$ supports $K'$, since $K'$ lies in the closed $1$-neighbourhood of the closed half-space $\Hy^3\setminus U_{\pi_z}$, whose boundary is tangent to $\pi_y$ at $y$. The two planes are ultraparallel, with common perpendicular $[z,y]$, so $U_{\pi_y}\subset U_{\pi_z}$. By Lemma~\ref{lem:sides}(c), applied to the $\Gamma$-convex set $K'$, $\pi_y$ faces $\Omega_\alpha$; by the overlap principle, so does $\pi_z$, and $z\in\partial_\alpha K$. With~(a), $R(\partial_\alpha K')=\partial_\alpha K$. The set $\partial_\alpha K'$ is nonempty and connected, being homeomorphic to $\Omega_\alpha$ (Corollary~\ref{cor:cctopology}(a),(b) and Lemma~\ref{lem:normalrays}(b)), and so is its image. With~(a) and~(b), the sets $\partial_\alpha K$ are the components of $\partial K$.

(d) The first statement holds because $\Gamma$ preserves $K$, and with~(a) it gives the second.

(e) The map $R\colon\partial_\alpha K'\to\partial_\alpha K$ is continuous, $\Gamma_\alpha$-equivariant and onto, and $\partial_\alpha K'/\Gamma_\alpha\cong\Omega_\alpha/\Gamma_\alpha$ is compact (Corollary~\ref{cor:cctopology}(d)); so $\partial_\alpha K/\Gamma_\alpha$ is compact. By~(c) and~(d), the components of $\partial K/\Gamma$ correspond to the $\Gamma$-orbits of components of $\Omega$, which are finitely many, since $\Omega/\Gamma$ is compact.
\end{proof}

The degenerate limits are Fuchsian groups. For a plane $P$, let $\hat\C_\pm$ be the two open discs bounded by $\partial_\infty P$.

\begin{lemma}\label{lem:indfuchs}
Let $\varrho\colon\pi_1M\to\PSL$ be faithful and convex co-compact with $[\varrho]\in\mathcal C$, put $\Gamma=\varrho(\pi_1M)$, and suppose that $\Lambda=\Lambda(\varrho)\subset\partial_\infty P$ for a plane $P$. Then $\Gamma$ preserves $P$.
\begin{enumerate}[label=(\alph*)]
\item If $\Lambda=\partial_\infty P$, then $M$ is an $I$-bundle over the closed surface $F=P/\Gamma$, and every $S_j$ is incompressible. If $\Gamma$ preserves the sides of $P$, then $M\cong F\times[0,1]$, $k=2$, and the components of $\Omega(\varrho)$ are $\hat\C_+$ and $\hat\C_-$, both with stabilizer $\Gamma$. Otherwise $F$ is non-orientable, $M$ is the orientable twisted $I$-bundle over $F$, $k=1$, and the stabilizer of $\hat\C_\pm$ is the subgroup of index two of the elements preserving the sides of $P$.
\item If $\Lambda\ne\partial_\infty P$, then $\Omega(\varrho)$ is connected, $k=1$, $F_0=\CH(\Lambda)/\Gamma$ is a compact surface with nonempty geodesic boundary, and $M$ is homeomorphic to an $I$-bundle over $F_0$. In particular $M$ is a handlebody of genus $1-\chi(F_0)$, and $S_1$ is compressible.
\end{enumerate}
\end{lemma}

\begin{proof}
As $\Gamma$ is non-elementary, $\Lambda$ has at least three points, so $\partial_\infty P$ is the only circle containing $\Lambda$, and $\Gamma$ preserves it, hence $P$. Since $[\varrho]\in\mathcal C$, $M$ is homeomorphic to $(\Hy^3\cup\Omega(\varrho))/\Gamma$ by a homeomorphism inducing $\varrho$, and the boundary components of $M$ correspond to the $\Gamma$-orbits of components of $\Omega(\varrho)$ (Corollary~\ref{cor:cctopology}(d)). In the Klein model with $P=\{x_3=0\}$, the vertical chords are the geodesics orthogonal to $P$, and the relative height of a point on its vertical chord is the hyperbolic tangent of its signed distance to $P$. So recording the vertical projection and the relative height identifies the closed ball with the quotient of $\bar\Delta\times[-1,1]$, where $\bar\Delta$ is the closed unit disc of the plane $x_3=0$, in which $\{p\}\times[-1,1]$ is collapsed to a point for every $p\in\partial\Delta$. This identification is equivariant for the isometries preserving $P$, which act on the second factor by $t\mapsto t$ or $t\mapsto-t$ according to whether they preserve the sides of $P$; those that do not reverse the orientation of $P$, since $\Gamma$ preserves the orientation of $\Hy^3$.

(a) Here $\Hy^3\cup\Omega(\varrho)$ is identified with $\Delta\times[-1,1]$, and $(\Hy^3\cup\Omega(\varrho))/\Gamma$ is an $I$-bundle over $F=\Delta/\Gamma=P/\Gamma$, which is a closed surface, as $\Gamma$ acts freely on $P$ and $P/\Gamma=\CH(\Lambda)/\Gamma$ is compact. The bundle is trivial, with $F$ orientable, if $\Gamma$ preserves the sides of $P$, and twisted otherwise. The statements on components and stabilizers follow, and each boundary component of an $I$-bundle over a closed surface is incompressible.

(b) The discs $\hat\C_\pm$ lie in $\Omega(\varrho)$ and are joined through the nonempty open set $\partial_\infty P\setminus\Lambda$, so $\Omega(\varrho)$ is connected, and $k=1$. The group $\Gamma$ acts properly discontinuously and cocompactly on $\Delta\cup(\partial\Delta\setminus\Lambda)$, with quotient a compact surface $F_1$ with boundary $(\partial\Delta\setminus\Lambda)/\Gamma$; it contains $F_0=\CH(\Lambda)/\Gamma$, a compact hyperbolic surface with nonempty geodesic boundary, and $F_1\setminus\mathrm{int}\,F_0$ is a collar of $\partial F_1$, since each component of $\Delta\setminus\CH(\Lambda)$, together with its ideal arc, is a closed half-plane bounded by a geodesic $\beta$, homeomorphic to $\beta\times[0,\infty]$ equivariantly under the stabilizer of $\beta$. So $(\Hy^3\cup\Omega(\varrho))/\Gamma$ is the quotient of an $I$-bundle over $F_1$ in which each fibre over $\partial F_1$ is collapsed to a point. Over a collar of $\partial F_1$, this collapse is locally the product of an arc with the quotient of $[0,1]\times[-1,1]$ in which $\{0\}\times[-1,1]$ is collapsed to a point, a closed triangle; a closed triangle is homeomorphic to $[0,1]\times[-1,1]$ relative to the side $\{1\}\times[-1,1]$, by a homeomorphism commuting with $t\mapsto-t$, so the collapse can be undone over the collar. Hence $M$ is homeomorphic to an $I$-bundle over $F_1\cong F_0$. An orientable $I$-bundle over a compact surface with nonempty boundary is a handlebody, of genus the rank of the free group $\pi_1F_0$, which is $1-\chi(F_0)$; and $S_1$ is compressible, since $\pi_1S_1$, the fundamental group of a closed surface of genus at least two, is not free.
\end{proof}

\begin{lemma}\label{lem:inddich}
Suppose that $\mathrm{int}\,K_\infty=\emptyset$. Then $K_\infty$ lies in a plane $P$, $\Gamma_\infty$ preserves $P$, and $\CH_\infty\subset K_\infty\subset P$. Moreover:
\begin{enumerate}[label=(D\arabic*)]
\item if $\Lambda_\infty=\partial_\infty P$, then $K_\infty=\CH_\infty=P$, and Lemma~\ref{lem:indfuchs}(a) applies to $\varrho_\infty$; in particular every $S_j$ is incompressible;
\item if $\Lambda_\infty\ne\partial_\infty P$, then Lemma~\ref{lem:indfuchs}(b) applies to $\varrho_\infty$; in particular $M$ is a handlebody, $k=1$, $\Omega_{\infty,1}=\Omega_\infty$ and $\Gamma_{\infty,1}=\Gamma_\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
A closed convex set with empty interior lies in a plane, its affine hull in the Klein model having dimension at most two. As $\Gamma_\infty$ is non-elementary, $\Lambda_\infty$ has at least three points, so $\CH_\infty\subset K_\infty$ contains an ideal triangle, the plane $P$ containing $K_\infty$ is unique, and $\Lambda_\infty\subset\partial_\infty P$. Lemma~\ref{lem:indfuchs} applies, since $[\varrho_\infty]\in\mathcal C$. In case~(D1), $P=\CH_\infty\subset K_\infty\subset P$. In case~(D2), $\Omega_\infty$ is connected, so $\Omega_{\infty,1}=\Omega_\infty$ and $\Gamma_{\infty,1}=\Gamma_\infty$.
\end{proof}

If $\mathrm{int}\,K_\infty\ne\emptyset$ we are in case~(ND). Thus exactly one of~(ND), (D1) and~(D2) holds. If $M$ is neither an $I$-bundle over a closed surface nor a handlebody, then~(ND) holds.

\subsection{Limits with nonempty interior}\label{sec:indND}
In this subsection we assume $\mathrm{int}\,K_\infty\ne\emptyset$. By Lemma~\ref{lem:indlimits}(a), Lemma~\ref{lem:indsides} applies to $\Gamma_\infty$ and $K_\infty$. We put $\partial_{(j)}K_\infty=\partial_{\Omega_{\infty,j}}K_\infty$, $Q_\infty=K_\infty/\Gamma_\infty$ and $N_\infty=\Hy^3/\Gamma_\infty$, and we let $I_\infty$ be the intrinsic metric of $\partial K_\infty$.

\begin{proposition}\label{prop:indident}
For every $j$, $f_j$ is an isometry from $(\tilde S_j,\tilde d_j)$ onto $(\partial_{(j)}K_\infty,I_\infty)$, and it induces an isometry $\psi_j$ from $(S_j,d_j)$ onto $\partial_{(j)}K_\infty/\Gamma_{\infty,j}$ with the quotient metric. Every component of $\partial K_\infty$ is a $\Gamma_\infty$-translate of exactly one $\partial_{(j)}K_\infty$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:indconv}(b), $f_j(\tilde S_j)\subset\partial K_\infty$. By Lemma~\ref{lem:indlimits}(d), $K_\infty$ has a supporting plane at $f_j(\tilde b_j)$ facing $\Omega_{\infty,j}$, so $f_j(\tilde b_j)\in\partial_{(j)}K_\infty$, and $f_j(\tilde S_j)$, which is connected, lies in the component $\partial_{(j)}K_\infty$ of $\partial K_\infty$ (Lemma~\ref{lem:indsides}(c)). For $x,y\in\tilde S_j$, $I_n(f_{n,j}(x),f_{n,j}(y))=\tilde d_{j,n}(x,y)\to\tilde d_j(x,y)$ by Lemma~\ref{lem:inddata}(b); these distances are bounded, so $I_\infty(f_j(x),f_j(y))=\tilde d_j(x,y)$ by Corollary~\ref{cor:alexlocal}.

Near each of its points $z$, $\partial K_\infty$ coincides with the boundary of $K_\infty\cap\hat B$ for a closed ball $\hat B$ centred at $z$, so by Lemma~\ref{lem:indconv}(c),(d) and the argument of the proof of Corollary~\ref{cor:alexlocal}, $\partial K_\infty$ is a topological surface whose topology is induced by $I_\infty$. So $f_j$ is a continuous injective map from the surface $\tilde S_j$ to the surface $\partial_{(j)}K_\infty$. Its image is open by invariance of domain, and closed because it is complete for $I_\infty$, $(\tilde S_j,\tilde d_j)$ being complete as the lift of a compact length metric. As $\partial_{(j)}K_\infty$ is connected, $f_j$ is onto.

The map $f_j$ is a $\varrho_\infty|_{\Pi_j}$-equivariant bijection onto $\partial_{(j)}K_\infty$, whose stabilizer is $\Gamma_{\infty,j}=\varrho_\infty(\Pi_j)$ (Lemmas~\ref{lem:indsides}(d) and~\ref{lem:indlimits}(d)); so it induces a bijection $\psi_j\colon S_j\to\partial_{(j)}K_\infty/\Gamma_{\infty,j}$. Both coverings are isometries on small balls, by Lemma~\ref{lem:inddata}(b) and because $\Gamma_{\infty,j}$ acts on $(\partial_{(j)}K_\infty,I_\infty)$ freely, properly discontinuously, cocompactly and by isometries. So $\psi_j$ is a bijective local isometry between compact length spaces, hence an isometry.

For $j\ne j'$, $\Omega_{\infty,j}$ and $\Omega_{\infty,j'}$ lie in different $\Gamma_\infty$-orbits, since $\phi_n$ conjugates $\varrho_\infty$ to $\varrho_n$ and $\Omega_{n,j}$, $\Omega_{n,j'}$ lie in different $\Gamma_n$-orbits; and every component of $\Omega_\infty$ is a translate of some $\Omega_{\infty,j}$, as every component of $\Omega_n$ is a translate of some $\Omega_{n,j}$. The last statement follows by Lemma~\ref{lem:indsides}(c),(d).
\end{proof}

The next three lemmas and Proposition~\ref{prop:indside}(a),(b) hold for every $\Gamma$ and $K$ as in Lemma~\ref{lem:indsides}; we use them for $K_\infty$, in~\S\ref{sec:indcond} and in Section~\ref{sec:indgf}.

\begin{lemma}\label{lem:indtop}
Let $\Gamma$, $K$, $K'$ and $R$ be as in Lemma~\ref{lem:indsides}, and put $\tilde W=K'\setminus\mathrm{int}\,K$ and $\tilde W_\alpha=\tilde W\cap R^{-1}(\partial_\alpha K)$.
\begin{enumerate}[label=(\alph*)]
\item $\tilde W$ is a $3$-manifold with boundary $\partial K\sqcup\partial K'$, and there is a $\Gamma$-equivariant homeomorphism from $\tilde W$ onto $\partial K\times[0,1]$ mapping each $z\in\partial K$ to $(z,0)$, $\partial K'$ onto $\partial K\times\{1\}$, and $\tilde W_\alpha$ onto $\partial_\alpha K\times[0,1]$ for every $\alpha$. Let $p_W\colon\tilde W\to\partial K$ be its first component.
\item There is a $\Gamma$-equivariant, orientation-preserving homeomorphism $\tilde\Psi\colon K'\to K$ which is $\Gamma$-equivariantly homotopic to $R$ and equals $p_W$ on $\partial K'$; in particular $\tilde\Psi(\partial_\alpha K')=\partial_\alpha K$ for every $\alpha$.
\item $K/\Gamma$ is a $3$-manifold with boundary $\partial K/\Gamma$, homeomorphic to $K'/\Gamma$ and, through the homeomorphism $F_{K'}$ of Corollary~\ref{cor:cctopology}(c) for $K'$, to $(\Hy^3\cup\Omega)/\Gamma$, by homeomorphisms inducing the identity of $\Gamma$. If $\Gamma$ is convex co-compact, then $K/\Gamma$ is compact.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the region between $K$ and $K'$.} The sets $\tilde W_\alpha$ are closed, open in $\tilde W$, and cover it, by Lemma~\ref{lem:indsides}(b),(c) and the continuity of $R$; moreover $\gamma\tilde W_\alpha=\tilde W_{\gamma\alpha}$, so $\gamma\tilde W_\alpha\cap\tilde W_\alpha\ne\emptyset$ implies $\gamma\in\Gamma_\alpha$, and the stabilizer of $\tilde W_\alpha$ is $\Gamma_\alpha$ (Lemma~\ref{lem:indsides}(d)). The set $\tilde W$ is a $3$-manifold with boundary $\partial K\sqcup\partial K'$: points at distance strictly between $0$ and $1$ from $K$ are interior points of $\Hy^3$ in $\tilde W$; near $\partial K'$, $K'$ has $C^1$ boundary, being the $1$-neighbourhood of a convex set; and near $z\in\partial K$, in the Klein model centred at an interior point of $K$, $K$ is locally $\{x_3\le\varphi(x_1,x_2)\}$ in suitable coordinates, with $\varphi$ Lipschitz, so that $\tilde W$ is locally $\{x_3\ge\varphi\}$. By Lemma~\ref{lem:indsides}(c), the boundary of $\tilde W_\alpha$ is $\partial_\alpha K\sqcup\partial_\alpha K'$. For $y\in\tilde W$, the points of the segment $[R(y),y]$ have nearest point $R(y)$ in $K$, so the straight-line homotopy along these segments is a $\Gamma_\alpha$-equivariant deformation retraction of $\tilde W_\alpha$ onto $\partial_\alpha K$; in particular $\tilde W_\alpha$ is connected. The quotient $W_\alpha=\tilde W_\alpha/\Gamma_\alpha$ is compact: if $F\subset\partial_\alpha K$ is compact with $\Gamma_\alpha F=\partial_\alpha K$ (Lemma~\ref{lem:indsides}(e)), then $\tilde W_\alpha=\Gamma_\alpha\{y\in\tilde W_\alpha:R(y)\in F\}$, and this set is closed and contained in the compact set $N_1(F)$.

\emph{Step 2: Hempel's theorem.} Put $A_\alpha=\partial_\alpha K/\Gamma_\alpha$, a closed surface (Lemma~\ref{lem:indsides}(e)), orientable since it is a boundary component of the orientable $3$-manifold $W_\alpha$. By the deformation retraction of Step~1, the inclusion induces an isomorphism $\pi_1A_\alpha\to\pi_1W_\alpha$. The manifold $W_\alpha$ is irreducible. We work in the PL category, which is possible by Moise's theorem~\cite{Moise77}. Every PL $2$-sphere in $W_\alpha$ is isotopic, along a collar of $\partial W_\alpha$~\cite{Brown62}, to one in $\mathrm{int}\,W_\alpha$, so it suffices to consider the latter. Such a sphere lifts to a locally flat, hence bicollared~\cite{Brown62}, sphere in $\mathrm{int}\,\tilde W_\alpha\subset\Hy^3$, which bounds a ball $B\subset\Hy^3$ by the Schoenflies theorem~\cite{Brown60}. If $B$ met $\mathrm{int}\,K$, the connected unbounded set $\mathrm{int}\,K$ would meet $\partial B\subset\tilde W_\alpha$, which is impossible. By Lemma~\ref{lem:normalrays}(a) and Corollary~\ref{cor:cctopology}(a),(b) for the $\Gamma$-convex set $K'$, the map $\partial K'\times[0,\infty)\to\Hy^3\setminus\mathrm{int}\,K'$, $(z,s)\mapsto\exp_{q(z)}((d(z,\CH)+s)\,\nu(z))$, is a homeomorphism, as in the proof of Proposition~\ref{prop:cctop}; so the components of $\Hy^3\setminus K'$ are the images of the sets $\partial_\beta K'\times(0,\infty)$. Each of them is connected and unbounded, so if $B$ met one of them, that component would meet $\partial B\subset K'$, which is impossible. Hence $B\subset\tilde W$, and $B\subset\tilde W_\alpha$ since $\tilde W_\alpha$ is open and closed in $\tilde W$. If $\gamma B\cap B\ne\emptyset$ for some $\gamma\in\Gamma_\alpha\setminus\{1\}$, then, as $\gamma\,\partial B\cap\partial B=\emptyset$, one of $B$ and $\gamma B$ contains the other, and Brouwer's fixed point theorem gives a fixed point of $\gamma$ or $\gamma^{-1}$, which contradicts freeness. So $B$ projects homeomorphically onto a ball in $W_\alpha$ bounded by the given sphere, which is a PL ball by Moise's theorem~\cite{Moise77}. The same argument shows that $W_\alpha$ contains no fake $3$-cell: a compact contractible submanifold of $W_\alpha$ bounded by a $2$-sphere lifts to $\tilde W_\alpha$ as the ball bounded by the lifted sphere. Finally, $A_\alpha$ is not a sphere, since its fundamental group surjects onto the deck group $\Gamma_\alpha\ne1$ of the covering $\partial_\alpha K\to A_\alpha$. By Hempel's theorem~\cite[Theorem~10.2, p.~89]{Hem76}, if $Y$ is a compact $3$-manifold and $A\subset\partial Y$ a compact connected surface, other than a disc, a sphere or a projective plane, such that $\pi_1A\to\pi_1Y$ is an isomorphism, then the Poincar\'e associate $\mathcal P(Y)$ of $Y$~\cite[p.~88]{Hem76} is homeomorphic to $A\times[0,1]$ by a homeomorphism taking $A$ to $A\times\{0\}$. Since $W_\alpha$ is irreducible and contains no fake $3$-cell, $\mathcal P(W_\alpha)=W_\alpha$. So there is a homeomorphism $W_\alpha\to A_\alpha\times[0,1]$ taking $A_\alpha$ to $A_\alpha\times\{0\}$, hence $\partial_\alpha K'/\Gamma_\alpha$ onto $A_\alpha\times\{1\}$; composing it with the product of the inverse of its restriction $A_\alpha\to A_\alpha$ and the identity of $[0,1]$, we may assume that it restricts to $a\mapsto(a,0)$ on $A_\alpha$.

\emph{Step 3: lifting.} The covering $\tilde W_\alpha\to W_\alpha$ corresponds to the image of $\pi_1(\partial_\alpha K)$ in $\pi_1W_\alpha\cong\pi_1A_\alpha$, and the covering of $A_\alpha\times[0,1]$ associated with a subgroup of $\pi_1A_\alpha$ is the product of the corresponding covering of $A_\alpha$ with $[0,1]$. So the homeomorphism of Step~2 lifts to a homeomorphism $\tilde W_\alpha\to\partial_\alpha K\times[0,1]$ taking $\partial_\alpha K'$ to $\partial_\alpha K\times\{1\}$, which we choose to fix one point of $\partial_\alpha K$. On $\partial_\alpha K$ it is a lift of the identity of $A_\alpha$ fixing a point, hence it is $z\mapsto(z,0)$; and it conjugates each $\gamma\in\Gamma_\alpha$ to a deck transformation that agrees with $\gamma$ on $\partial_\alpha K\times\{0\}$, hence to $\gamma$, so it is $\Gamma_\alpha$-equivariant. Choosing such maps for representatives $\alpha$ of the $\Gamma$-orbits of components of $\Omega$, and extending them $\Gamma$-equivariantly, gives~(a).

\emph{Step 4: the collar.} The set $K$ is a topological $3$-manifold with boundary $\partial K$, being a closed convex set with nonempty interior, and $\Gamma$ acts on it freely and properly discontinuously; so $K/\Gamma$ is a $3$-manifold with boundary $\partial K/\Gamma$, which is compact (Lemma~\ref{lem:indsides}(e)). If $\Gamma$ is convex co-compact, then $K/\Gamma$ is compact, since $K\subset N_{H'}(\CH)$ and $\CH/\Gamma$ is compact. By Brown's collar theorem~\cite{Brown62}, $\partial K/\Gamma$ has a collar in $K/\Gamma$; by the homotopy lifting property it lifts to a $\Gamma$-equivariant embedding $c\colon\partial K\times[0,1]\to K$ with $c(z,0)=z$, onto a closed neighbourhood of $\partial K$. The map from $\partial K\times[-1,1]$ onto $c(\partial K\times[0,1])\cup\tilde W$ sending $(z,u)$ to $c(z,u)$ for $u\ge0$ and to the point of $\tilde W$ with coordinates $(z,-u)$ for $u\le0$ is a homeomorphism. Define $\tilde\Psi$ in these coordinates by $(z,u)\mapsto(z,(u+1)/2)$, and as the identity on $K\setminus c(\partial K\times[0,1))$. Then $\tilde\Psi$ is a $\Gamma$-equivariant homeomorphism from $K'$ onto $K$ which equals $p_W$ on $\partial K'=\{u=-1\}$, and it preserves orientation, since in the coordinates $(z,u)$ it preserves the first factor and is increasing in the second. The maps $(z,u)\mapsto(z,(1-s)(u+1)/2+s\max(u,0))$, $s\in[0,1]$, extended by the identity, form a $\Gamma$-equivariant homotopy from $\tilde\Psi$ to the map equal to $p_W$ on $\tilde W$ and to the identity on $K$; and $y\mapsto p_W(y_t)$, where $y_t$ is the point at the fraction $t\in[0,1]$ of the segment $[R(y),y]$, is a $\Gamma$-equivariant homotopy relative to $\partial K$ from $R|_{\tilde W}$ to $p_W$. So $\tilde\Psi$ is equivariantly homotopic to $R$, which proves~(b). Part~(c) follows from~(b), since $F_{K'}$ induces a homeomorphism $K'/\Gamma\to(\Hy^3\cup\Omega)/\Gamma$ (Corollary~\ref{cor:cctopology}(c)).
\end{proof}

\begin{lemma}\label{lem:indrhat}
Let $\Gamma$ and $K$ be as in Lemma~\ref{lem:indsides}, and $\Omega_\alpha$ a component of $\Omega$. There is a continuous $\Gamma_\alpha$-equivariant map $\hat q_\alpha\colon\partial_\alpha K\to\mathcal D_\alpha$ with $\varpi_\alpha\circ\hat q_\alpha=q$ on $\partial_\alpha K$ which does not increase lengths of curves, and multiplies the lengths of curves contained in $\{d(\cdot,\CH)\ge s\}$ by at most $1/\cosh s$. If $\Lambda$ lies in no round circle, or if $\Lambda$ is a round circle, then $\mathcal D_\alpha$ is $\Dome(\Omega_\alpha)$ with the subspace topology, and $\hat q_\alpha=q$. If $\Lambda$ is a proper subset of a round circle $\partial_\infty P$, then $\Omega$ is connected; if some point $z$ of $\partial K$ lies in the relative interior of $\CH$, then $K$ lies in one closed side of $P$, and a neighbourhood of $z$ in $\partial K$ lies in $P$ (we call such points \emph{face points}); and $\hat q_\alpha(z)=\varkappa(q(z),\hat\nu(z))$, where $\hat\nu(z)=\nu(z)$ if $z\notin\CH$, and $\hat\nu(z)$ is the outward unit normal of a supporting plane of $K$ at $z$ if $z\in\CH$; the image does not depend on the choice.
\end{lemma}

\begin{proof}
Let $z\in\partial_\alpha K$. If $z\notin\CH$, the open half-space $U_0(q(z),\nu(z))$ contains $z$, so it meets $U_\pi$ for every supporting plane $\pi$ of $K$ at $z$; by the overlap principle and Lemma~\ref{lem:indsides}(a), $\Delta_0(q(z),\nu(z))\subset\Omega_\alpha$, that is, $(q(z),\nu(z))\in\Nb_\alpha$. If $z\in\CH$, every supporting plane $\pi$ of $K$ at $z$ supports $\CH$, and $(z,\nu_\pi)\in\Nb_\alpha$ for its outward normal $\nu_\pi$, by Lemma~\ref{lem:indsides}(a). In both cases $q(z)\in\Dome(\Omega_\alpha)$ by Lemma~\ref{lem:domes}(a).

If $\Lambda$ lies in no round circle, $\Dome(\Omega_\alpha)$ is a component of $\partial\CH$ (Lemma~\ref{lem:domes}(d)), which near each of its points is a Lipschitz radial graph in the Klein model centred at an interior point of $\CH$; so its intrinsic metric induces its subspace topology, and $\hat q_\alpha=q$ is continuous. If $\Lambda=\partial_\infty P$, then $\Dome(\Omega_\alpha)=P$.

Let $\Lambda$ be a proper subset of a round circle $\partial_\infty P$. Then $\Omega$ is connected, as in the proof of Lemma~\ref{lem:indfuchs}(b), so $\Nb_\alpha=\Nb$ and $\mathcal D_\alpha=\mathcal D$ is the double of $\CH\subset P$. Let $z\in\partial K\cap\CH$ and $\pi$ a supporting plane of $K$ at $z$, which supports $\CH$. If $z$ lies in the relative boundary of $\CH$, then $\varkappa(z,\nu_\pi)$ is the fold point $z$ for every such $\pi$. If $z$ lies in the relative interior of $\CH$, then $\pi$ contains a neighbourhood of $z$ in $P$, so $\pi=P$, $K$ lies in one closed side of $P$, say the side $+$, and the outward normal is $-e_P$; moreover, a neighbourhood of $z$ in $\partial K$ lies in $P$, since for $o\in\mathrm{int}\,K$ the cone from $o$ over a small disc of $\CH$ about $z$ lies in $K$ and contains every point near $z$ on the open side $+$. So $\hat q_\alpha$ is well defined. It is continuous off $\CH$, since $(q,\nu)$ is continuous there (Lemma~\ref{lem:normalrays}(a)) and $\varkappa$ is continuous (Lemma~\ref{lem:domes}(c)); at a point $z$ of the relative boundary of $\CH$, since $q(z')\to z$ as $z'\to z$, and $d_{\mathcal D}((p,\sigma),z)\le d(p,z)$ for $p\in\CH$ and both sheets $\sigma$; and at a face point, since the nearby points of $\partial K$ are face points with the same normal.

In all cases $\hat q_\alpha$ is equivariant, since $q$, $\nu$ and $\varkappa$ are; $\varpi_\alpha\circ\hat q_\alpha=q$, $\varpi_\alpha$ preserves lengths of curves (Lemma~\ref{lem:domes}(b)), and Lemma~\ref{lem:indcontract} applies to $q$.
\end{proof}

\begin{lemma}\label{lem:indhtpy}
Let $\Gamma$, $K$, $K'$ and $R$ be as in Lemma~\ref{lem:indsides}, $\tilde\Psi$ as in Lemma~\ref{lem:indtop}, and $\Omega_\alpha$ a component of $\Omega$. Let $F_{K'}\colon K'\to\Hy^3\cup\Omega$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c), $r_{K'}\colon\partial_\alpha K'\to\mathcal D_\alpha$ the map $z'\mapsto\varkappa_\alpha(q(z'),\nu(z'))$, and $r_{\Omega_\alpha}\colon\Omega_\alpha\to\mathcal D_\alpha$ the nearest-point retraction. Bars denote the maps induced on quotients by $\Gamma_\alpha$, and $A'=\partial_\alpha K'/\Gamma_\alpha$.
\begin{enumerate}[label=(\alph*)]
\item $r_{K'}=r_{\Omega_\alpha}\circ F_{K'}$ on $\partial_\alpha K'$, and $\bar r_{K'}$ is a homotopy equivalence.
\item $\hat q_\alpha\circ R$ and $r_{K'}$ are $\Gamma_\alpha$-equivariantly homotopic maps $\partial_\alpha K'\to\mathcal D_\alpha$.
\item $\bar\Psi|_{A'}$ and $\bar R|_{A'}$ are homotopic maps $A'\to\partial_\alpha K/\Gamma_\alpha$.
\item The map $\bar{\hat q}_\alpha\colon\partial_\alpha K/\Gamma_\alpha\to\partial_\alpha\CC$ induced by $\hat q_\alpha$ is homotopic to $\bar r_{K'}\circ(\bar\Psi|_{A'})^{-1}$, and it is a homotopy equivalence; in particular it is surjective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $F_{K'}(z')=e(q(z'),\nu(z'))$ (Corollary~\ref{cor:cctopology}(c)) and $r_{\Omega_\alpha}=\varkappa_\alpha\circ e^{-1}$. The second statement is Lemma~\ref{lem:domes}(c) for the $\Gamma$-convex set $K'$.

(b) For $w\notin\CH$, put $\hat q(w)=\varkappa_\beta(q(w),\nu(w))$, where $\Omega_\beta$ is the component with $(q(w),\nu(w))\in\Nb_\beta$. This map is continuous on $\Hy^3\setminus\CH$, since $(q,\nu)$ is continuous there (Lemma~\ref{lem:normalrays}(a)), the sets $\Nb_\beta$ are open in $\Nb$ (Lemma~\ref{lem:normalrays}(b)), and the maps $\varkappa_\beta$ are continuous; it is $\Gamma$-equivariant, and it agrees with $\hat q_\alpha$ on $\partial_\alpha K\setminus\CH$, since $(q(z),\nu(z))\in\Nb_\alpha$ for $z\in\partial_\alpha K\setminus\CH$, as shown in the proof of Lemma~\ref{lem:indrhat}. For $y\in\partial_\alpha K'$ and $t\in[0,1]$, let $w_t(y)$ be the point of $[R(y),y]$ at distance $t$ from $R(y)$. For $t>0$, $w_t\notin K\supset\CH$, and $w_t$ lies in the open half-space $U_0(q(w_t),\nu(w_t))$ and in the open half-space bounded by the supporting plane of $K$ at $R(y)$ orthogonal to $[R(y),y]$, which faces $\Omega_\alpha$ since $R(y)\in\partial_\alpha K$ (Lemma~\ref{lem:indsides}(a),(c)). By the overlap principle, $(q(w_t),\nu(w_t))\in\Nb_\alpha$, so $\hat q(w_t)\in\mathcal D_\alpha$. The map $(y,t)\mapsto\hat q(w_t(y))$, with $\hat q(w_0)=\hat q_\alpha(R(y))$, is continuous: for $t>0$, and near points $(y,0)$ with $R(y)\notin\CH$, by the continuity of the extension; near points $(y,0)$ with $R(y)\in\CH$, by the continuity argument of Lemma~\ref{lem:indrhat}, since near a face point $R(y)$ the points $w_t(y')$, $t>0$, lie on the normal rays $t\mapsto\exp_{R(y')}(-te_P)$ at face points $R(y')$. It is a $\Gamma_\alpha$-equivariant homotopy from $\hat q_\alpha\circ R$ to $r_{K'}$, since $\hat q(y)=r_{K'}(y)$ for $y\in\partial_\alpha K'$.

(c) Let $A=\partial_\alpha K/\Gamma_\alpha$ and $W=W_\alpha$ (Lemma~\ref{lem:indtop}). The maps $\bar p_W$ and $\bar R|_W$ are retractions of $W$ onto $A$, and the inclusion $i\colon A\to W$ satisfies $i\circ\bar R|_W\simeq\mathrm{id}_W$, through the straight-line homotopy along the segments $[R(y),y]$. Hence $\bar p_W=\bar p_W\circ\mathrm{id}_W\simeq\bar p_W\circ i\circ\bar R|_W=\bar R|_W$ through maps $W\to A$, and $\bar p_W=\bar\Psi$ on $A'\subset W$ by Lemma~\ref{lem:indtop}(b).

(d) By~(b) and~(c), $\bar{\hat q}_\alpha\circ\bar\Psi|_{A'}\simeq\bar{\hat q}_\alpha\circ\bar R|_{A'}\simeq\bar r_{K'}$, a homotopy equivalence by~(a). Since $\bar\Psi|_{A'}$ is a homeomorphism onto $\partial_\alpha K/\Gamma_\alpha$, the claim follows, and a homotopy equivalence between closed surfaces has degree $\pm1$, hence is surjective.
\end{proof}

\begin{proposition}\label{prop:indside}
Let $\Gamma$ and $K$ be as in Lemma~\ref{lem:indsides}, and $I_K$ the intrinsic metric of $\partial K$.
\begin{enumerate}[label=(\alph*)]
\item If $\Lambda$ lies in no round circle, or if $\Lambda$ is a round circle, then for every component $\Omega_\alpha$ the following are equivalent: $(\partial_\alpha K,I_K)/\Gamma_\alpha$ is hyperbolic; $\partial_\alpha K=\Dome(\Omega_\alpha)$; $\partial_\alpha K\subset\CH$.
\item If $\Lambda$ is a proper subset of a round circle, then $(\partial K,I_K)/\Gamma$ is not hyperbolic, and $\partial K\not\subset\CH$.
\item In case~(ND), $\partial_{(j)}K_\infty\subset\CH_\infty$ if and only if $d_j$ is hyperbolic, and then $\partial_{(j)}K_\infty=\Dome(\Omega_{\infty,j})$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first show, for every component $\Omega_\alpha$, that if $X=(\partial_\alpha K,I_K)/\Gamma_\alpha$ is hyperbolic, then $\partial_\alpha K\subset\CH$. Suppose that some $z_0\in\partial_\alpha K$ has $d(z_0,\CH)=s_0>0$, and let $V\subset X$ be the image of $\{z\in\partial_\alpha K:d(z,\CH)>s_0/2\}$, a nonempty open set. The map $\bar{\hat q}_\alpha\colon X\to\partial_\alpha\CC$ is surjective by Lemma~\ref{lem:indhtpy}(d), and $1$-Lipschitz by Lemma~\ref{lem:indrhat}, both spaces being length spaces. It is locally $(1/\cosh(s_0/4))$-Lipschitz on $V$: two points at $I_K$-distance less than $s_0/16$ from a point of $\{d(\cdot,\CH)>s_0/2\}$ are joined by curves of length less than $s_0/8$, which stay in $\{d(\cdot,\CH)\ge s_0/4\}$ because $d(\cdot,\CH)$ is $1$-Lipschitz for $I_K$, so Lemma~\ref{lem:indrhat} applies, and the coverings are isometries on small balls. The closed hyperbolic surfaces $X$ and $\partial_\alpha\CC$ are homotopy equivalent (Lemma~\ref{lem:indhtpy}(d)), so they have the same area $4\pi(g-1)$, where $g$ is their genus. Since Lipschitz maps with constant $L$ multiply $2$-dimensional Hausdorff measure by at most $L^2$, and $V$ has positive area,
\[
4\pi(g-1)=\mathrm{area}(\partial_\alpha\CC)\le\mathrm{area}(X\setminus V)+\frac{\mathrm{area}(V)}{\cosh^2(s_0/4)}<\mathrm{area}(X)=4\pi(g-1),
\]
a contradiction.

(a) If $\partial_\alpha K\subset\CH$, then $\hat q_\alpha=q$ is the identity of $\partial_\alpha K$, which maps $\partial_\alpha K$ into $\Dome(\Omega_\alpha)$ (Lemma~\ref{lem:indrhat}) and onto it, since $\bar{\hat q}_\alpha$ is surjective; so $\partial_\alpha K=\Dome(\Omega_\alpha)$. If $\partial_\alpha K=\Dome(\Omega_\alpha)$, then $(\partial_\alpha K,I_K)$ is $\mathcal D_\alpha$, a complete hyperbolic surface (Lemma~\ref{lem:domes}(b)), so $X$ is hyperbolic. The remaining implication follows from the area comparison with $\partial_\alpha\CC$.

(b) Here $\Omega$ is connected, so $\partial K$ is connected, with stabilizer $\Gamma$ (Lemma~\ref{lem:indsides}(c),(d)). If $(\partial K,I_K)/\Gamma$ were hyperbolic, we would have $\partial K\subset\CH\subset P$, where $\partial_\infty P$ is the circle containing $\Lambda$. But a closed convex set with nonempty interior whose boundary lies in $P$ contains an open half-space bounded by $P$: if $o\in\mathrm{int}\,K\setminus P$, every point on the side of $o$ is joined to $o$ by a segment that misses $P$, hence $\partial K$, so it lies in $\mathrm{int}\,K$. This contradicts $K\subset N_{H'}(\CH)\subset N_{H'}(P)$, and the same argument shows $\partial K\not\subset\CH$.

(c) By Proposition~\ref{prop:indident}, $(\partial_{(j)}K_\infty,I_\infty)/\Gamma_{\infty,j}$ is isometric to $(S_j,d_j)$. If $\Lambda_\infty$ lies in no round circle or is a round circle, (a) applies. If $\Lambda_\infty$ is a proper subset of a round circle, then $\Omega_\infty$ is connected, so $k=1$ and $\partial_{(1)}K_\infty=\partial K_\infty$, and by~(b), $d_1$ is not hyperbolic and $\partial K_\infty\not\subset\CH_\infty$.
\end{proof}

\subsection{Limits with empty interior}\label{sec:inddeg}
In this subsection we assume $\mathrm{int}\,K_\infty=\emptyset$, so that $K_\infty\subset P$ by Lemma~\ref{lem:inddich}. We label the sides of $P$ by $+$ and $-$ and use Klein models with $P=\{x_3=0\}$, centred at points of $P$, with the side $+$ equal to $\{x_3>0\}$; changing the centre is an isometry preserving $P$ and its sides, and the vertical chords are the geodesics orthogonal to $P$ in each of these models. We write $\mathrm{relint}\,K_\infty$ for the relative interior of $K_\infty$ in $P$; in case~(D1), $\mathrm{relint}\,K_\infty=P$.

\begin{lemma}\label{lem:indgraphs}
Let $D'\subset\mathrm{relint}\,K_\infty$ be a closed disc of $P$ and $D\subset\mathrm{int}\,D'$ a concentric closed disc. In the Klein model centred at the centre of $D'$, hypotheses~(i) and~(ii) of Proposition~\ref{prop:indplane} hold for the sets $K_n$.
\end{lemma}

\begin{proof}
(i) Let $x_m\in K_{n_m}\cap\mathrm{cyl}(D')$ with $|x_{m,3}|\ge\eta>0$ converge to $x$ in the closed ball. If $x\in\Hy^3$, then $x\in K_\infty\subset P$, which is impossible. If $x$ lies on the sphere, choose $y_m\in\CH_{n_m}$ with $d(x_m,y_m)\le H$ (Proposition~\ref{prop:inddist}); then $y_m\to x$, and $x$ lies in the limit of the Euclidean convex hulls $\conv(\Lambda_{n_m})$, which is $\conv(\Lambda_\infty)$ since $\Lambda_n\to\Lambda_\infty$, and which meets the sphere only in $\Lambda_\infty\subset\partial_\infty P$. This contradicts $|x_3|\ge\eta$.

(ii) Let $D''\subset\mathrm{relint}\,K_\infty$ be a closed disc concentric with $D'$ and of larger radius. Choose $y^1,\dots,y^m\in K_\infty$ whose convex hull contains $D''$, and $y^i_n\in K_n$ with $y^i_n\to y^i$. For large $n$ the vertical projection of $\Delta_n=\conv(y^1_n,\dots,y^m_n)\subset K_n$ contains $D'$ in its relative interior. If the vertical chord $\ell_p$ over some $p\in D'$ missed $\mathrm{int}\,K_n$, then, separating the open convex set $\mathrm{int}\,K_n$ from $\ell_p$, a plane $W\supset\ell_p$ would bound a closed half-space containing $K_n$, the closure of its interior. As $W$ contains a vertical line, it is vertical, $W\cap P$ is a line through $p$, and the projection of $\Delta_n$ would lie on one side of this line, which contradicts the fact that $p$ is an interior point of this projection.
\end{proof}

\begin{proposition}\label{prop:indPF}
Assume~(D1). Then every $f_j$ is a $\varrho_\infty|_{\Pi_j}$-equivariant isometry from $(\tilde S_j,\tilde d_j)$ onto $P$, every $d_j$ is hyperbolic, $\varrho_\infty$ is a degenerate realization of $d$, and $d$ is proto-Fuchsian if $M$ is the trivial $I$-bundle and twisted proto-Fuchsian if $M$ is the twisted $I$-bundle.
\end{proposition}

\begin{proof}
Fix $j$. By Lemma~\ref{lem:indfuchs}(a), $\Omega_{\infty,j}$ is $\hat\C_+$ or $\hat\C_-$; exchanging the labels of the sides, we may assume $\Omega_{\infty,j}=\hat\C_+=\{x_3>0\}\cap S^2$.

\emph{Step 1: graphs.} By Lemma~\ref{lem:indgraphs} and Proposition~\ref{prop:indplane}, for every pair of concentric discs $D\subset\mathrm{int}\,D'$ in $P$ and large $n$, $\partial K_n\cap\mathrm{cyl}(\mathrm{int}\,D)$ is the disjoint union of the graphs $G_n^\pm$.

\emph{Step 2: the side $\partial_{(j)}K_n$ is the upper graph.} Fix closed discs $\Delta_\pm\subset\hat\C_\pm$. By Proposition~\ref{prop:indplane}(b), for large $n$, $\Delta_-$ lies in the ideal disc of every supporting plane of $K_n$ at a point of $G_n^-$; it also lies in $\phi_n(\hat\C_-)$ (Lemma~\ref{lem:ccFQC}), a component of $\Omega_n$ different from $\phi_n(\hat\C_+)=\Omega_{n,j}$. So these planes do not face $\Omega_{n,j}$, and $G_n^-\cap\partial_{(j)}K_n=\emptyset$ by Lemma~\ref{lem:sides}(a),(c) for $K_n$. Likewise $G_n^+\subset\partial_{(j)}K_n$. Hence, if $f_j(x)$ lies over $\mathrm{int}\,D$, then $f_{n,j}(x)\in G_n^+$ for large $n$.

\emph{Step 3: distances.} Let $x,y\in\tilde S_j$, and choose $D\subset\mathrm{int}\,D'$ as in Step~1, in a Klein model centred at a point of $P$, with $f_j(x)$ and $f_j(y)$ over $\mathrm{int}\,D$. Let $p_n$ and $p'_n$ be the vertical projections of $f_{n,j}(x)$ and $f_{n,j}(y)$. The geodesic segment of $P$ between them lies in $D$, since Euclidean discs are hyperbolically convex in the Klein model, and its lift to $G_n^+$ joins $f_{n,j}(x)$ to $f_{n,j}(y)$. By Proposition~\ref{prop:indplane}(c),
\[
\tilde d_{j,n}(x,y)=I_n(f_{n,j}(x),f_{n,j}(y))\le(1+\vartheta_n)\,d_P(p_n,p'_n).
\]
As $p_n\to f_j(x)$ and $p'_n\to f_j(y)$, we get $\tilde d_j(x,y)\le d_P(f_j(x),f_j(y))$. Conversely, $f_j$ is $1$-Lipschitz into $\Hy^3$ (Lemma~\ref{lem:indlimits}(c)), and the distance of $\Hy^3$ restricts to $d_P$ on $P$. So $f_j$ preserves distances.

\emph{Step 4: the realization.} As in the proof of Proposition~\ref{prop:indident}, by invariance of domain and completeness, $f_j$ is onto $P$. It is $\varrho_\infty|_{\Pi_j}$-equivariant, and $\Gamma_{\infty,j}=\varrho_\infty(\Pi_j)$ acts on $P$ freely and properly discontinuously; so it induces a bijective local isometry, hence an isometry, from $(S_j,d_j)$ onto $P/\Gamma_{\infty,j}$, and $d_j$ is hyperbolic. Since $\Lambda_\infty=\partial_\infty P$ and $[\varrho_\infty]\in\mathcal C$, $\varrho_\infty$ is a degenerate realization of $d$.

\emph{Step 5: the trivial bundle.} Let $M=S\times[0,1]$. We may assume that the base points and paths of~\S\ref{sec:ccsets} were chosen with $b=b_1=(s_0,0)$, $b_2=(s_0,1)$ and the path along the fibre. Then $\tilde M=\tilde S\times[0,1]$, $\tilde S_1=\tilde S\times\{0\}$, $\tilde S_2=\tilde S\times\{1\}$, and $\Pi_1=\Pi_2=\pi_1M$ acts diagonally. The map $(x,0)\mapsto(x,1)$ from $\tilde S_1$ to $\tilde S_2$ and the isometry $f_2^{-1}\circ f_1\colon(\tilde S_1,\tilde d_1)\to(\tilde S_2,\tilde d_2)$ both commute with $\pi_1M$, since both $f_j$ are $\varrho_\infty$-equivariant onto $P$. The maps $S_1\to S_2$ that they induce, $v$ and an isometry $\bar f\colon(S_1,d_1)\to(S_2,d_2)$, are therefore homotopic, by the equivariant geodesic homotopy of the hyperbolic metric $\tilde d_2$, hence isotopic~\cite{Epstein66}. So $\pi_2\circ\bar f\circ\pi_1^{-1}$ is an isometry from $(S,(\pi_1)_*d_1)$ onto $(S,(\pi_2)_*d_2)$ isotopic to $\pi_2\circ v\circ\pi_1^{-1}=\mathrm{id}_S$, and $d$ is proto-Fuchsian.

\emph{Step 6: the twisted bundle.} Let $M$ be the twisted $I$-bundle over $F$. Then $\tilde M=\tilde F\times[-1,1]$, where $\pi_1M=\pi_1F$ acts by $\gamma(x,t)=(\gamma x,o(\gamma)t)$, $o$ being the orientation character of $F$, and we may assume that $\tilde S_1=\tilde F\times\{1\}=:\tilde S$, with stabilizer $\Pi_1=\ker o$. Fix $\gamma_0\in\pi_1M\setminus\Pi_1$. The fibre flip $(x,t)\mapsto(x,-t)$ commutes with $\pi_1M$ and induces $\tau$ on $S_1$, so $\tau$ lifts to $\tilde S$ as $x\mapsto\gamma_0x$. The map $f'_1=\varrho_\infty(\gamma_0)^{-1}\circ f_1\circ\gamma_0$ is an isometry from $(\tilde S,\gamma_0^*\tilde d_1)$, the lift of $\tau^*d_1$, onto $P$, because $\varrho_\infty(\gamma_0)$ preserves $P$; and it is $\varrho_\infty|_{\Pi_1}$-equivariant, since for $\gamma\in\Pi_1$ we have $\gamma_0\gamma\gamma_0^{-1}\in\Pi_1$ and
\[
f'_1(\gamma x)=\varrho_\infty(\gamma_0)^{-1}\varrho_\infty(\gamma_0\gamma\gamma_0^{-1})f_1(\gamma_0x)=\varrho_\infty(\gamma)f'_1(x).
\]
So $f_1^{-1}\circ f'_1\colon(\tilde S,\gamma_0^*\tilde d_1)\to(\tilde S,\tilde d_1)$ is an isometry commuting with $\Pi_1$, and it induces an isometry $(S_1,\tau^*d_1)\to(S_1,d_1)$ which is homotopic, hence isotopic, to the identity. So $d$ is twisted proto-Fuchsian.
\end{proof}

The following lemma does not involve the sequence $(g_n)$; its proof uses the notation of Steps~5 and~6 above.

\begin{lemma}\label{lem:indPFreal}
Let $M$ be an $I$-bundle over a closed surface, and let $d$ be a proto-Fuchsian or twisted proto-Fuchsian metric on $\partial M$. Then $d$ has a degenerate realization. If $M=S\times[0,1]$, a Fuchsian representation of $\pi_1M\cong\pi_1S$ uniformizing the hyperbolic surface $(S,(\pi_1)_*d_1)$ is one.
\end{lemma}

\begin{proof}
We use the identification of $\Hy^3\cup\Omega(\varrho)$ with $P\times[-1,1]$ in the proof of Lemma~\ref{lem:indfuchs}, for representations $\varrho$ with limit set $\partial_\infty P$; in it, $\varrho(\gamma)$ acts on the second factor by $u\mapsto u$ or $u\mapsto-u$, according to whether it preserves the sides of $P$.

\emph{The product.} Let $M=S\times[0,1]$, so that $d$ is proto-Fuchsian, and put $m=(\pi_1)_*d_1$. Let $\mathrm{dev}\colon(\tilde S,\tilde m)\to P$ be an isometry onto a plane, and $\varrho\colon\pi_1M=\pi_1S\to\PSL$ the representation with values in the stabilizer of $P$ and of its sides such that $\mathrm{dev}(\gamma x)=\varrho(\gamma)\,\mathrm{dev}(x)$; it is the Fuchsian representation uniformizing $(S,m)$, and it is discrete, faithful and convex co-compact, with limit set $\partial_\infty P$. The map $(x,t)\mapsto(\mathrm{dev}(x),2t-1)$ from $\tilde M=\tilde S\times[0,1]$ to $P\times[-1,1]$ is $\varrho$-equivariant, so it induces a homeomorphism $M\to M_\varrho$ inducing $\varrho$. Composing it, if necessary, with the map induced by $(p,u)\mapsto(p,-u)$, which is $\varrho$-equivariantly homotopic to the identity, we obtain an orientation-preserving one; so $[\varrho]\in\mathcal C$. The map $(x,0)\mapsto\mathrm{dev}(x)$ is a $\varrho$-equivariant isometry from $(\tilde S_1,\tilde d_1)$ onto $P$. Let $\psi\colon(S,m)\to(S,(\pi_2)_*d_2)$ be an isometry isotopic to the identity, and $\tilde\psi$ its lift obtained by lifting an isotopy from the identity, which commutes with $\pi_1S$; then $(x,1)\mapsto\mathrm{dev}(\tilde\psi^{-1}(x))$ is a $\varrho$-equivariant isometry from $(\tilde S_2,\tilde d_2)$ onto $P$. So $\varrho$ is a degenerate realization of $d$.

\emph{The twisted bundle: an isometric involution.} Let $M$ be the twisted $I$-bundle over $F$, and $d=d_1$ twisted proto-Fuchsian: there is an isometry $\phi\colon(S_1,\tau^*d_1)\to(S_1,d_1)$ isotopic to the identity. Then $\tau'=\tau\circ\phi^{-1}$ is an isometry of $(S_1,d_1)$, isotopic to $\tau$, and it reverses orientation, as $\tau$ does. The isometry $\tau'^2$ is isotopic to $\tau^2=\mathrm{id}$, so $\tau'^2=\mathrm{id}$, since an isometry $\iota$ of the closed hyperbolic surface $(S_1,d_1)$ that is homotopic to the identity is the identity. Indeed, $\tilde S=\tilde F\times\{1\}$ is simply connected (Step~6 of the proof of Proposition~\ref{prop:indPF}), so it is the universal covering of $S_1$, and lifting a homotopy from the identity to $\iota$ gives a lift $\tilde\iota$ that commutes with $\Pi_1$, since the equivariance is constant along a lifted homotopy. Then $\tilde\iota$ is an isometry of the hyperbolic plane $(\tilde S,\tilde d_1)$ that fixes the endpoints of the axis of every $\delta\in\Pi_1\setminus\{1\}$, as $\tilde\iota\delta\tilde\iota^{-1}=\delta$. These endpoints include at least three points, since $\Pi_1$ is non-elementary; so $\tilde\iota=\mathrm{id}$, and $\iota=\mathrm{id}$.

\emph{The extension.} Let $\hat\Pi$ be the group of homeomorphisms of $\tilde S$ that are lifts of $\mathrm{id}_{S_1}$ or of $\tau'$; it contains the deck group $\Pi_1$ with index two. Lifting an isotopy from $\tau$ to $\tau'$, starting at the lift $x\mapsto\gamma_0x$ of $\tau$, gives a lift $\tilde\tau'$ of $\tau'$ with $\tilde\tau'\delta\tilde\tau'^{-1}=\gamma_0\delta\gamma_0^{-1}$ for $\delta\in\Pi_1$. So the extensions of $\mathbb Z/2$ by $\Pi_1$ given by $\pi_1M$ and by $\hat\Pi$ induce the same homomorphism $\mathbb Z/2\to\mathrm{Out}(\Pi_1)$, and they are isomorphic by an isomorphism that is the identity on $\Pi_1$. Indeed, $\tilde\tau'^2$ and $\gamma_0^2$ lie in $\Pi_1$ and induce the same automorphism of $\Pi_1$, so they are equal, since $\Pi_1$ has trivial centre, being non-elementary; with the identities $(\delta\gamma_0)\delta'=\delta(\gamma_0\delta'\gamma_0^{-1})\gamma_0$ and $(\delta\gamma_0)(\delta'\gamma_0)=\delta(\gamma_0\delta'\gamma_0^{-1})\gamma_0^2$ for $\delta,\delta'\in\Pi_1$, and their analogues in $\hat\Pi$, this shows that the bijection $\gamma\mapsto\gamma^\sharp$ from $\pi_1M$ onto $\hat\Pi$ with $\delta^\sharp=\delta$ and $(\delta\gamma_0)^\sharp=\delta\tilde\tau'$ for $\delta\in\Pi_1$ is an isomorphism.

\emph{Freeness.} The group $\pi_1M$ is torsion-free, since it acts freely on $\Hy^3$ through the holonomy of a hyperbolic metric on $\mathrm{int}\,M$. If $\tau'$ fixed a point $x$, the lift of $\tau'$ fixing a point over $x$ would be an element of $\hat\Pi\setminus\Pi_1$ whose square, an element of $\Pi_1$ with a fixed point, is trivial, which contradicts the torsion-freeness of $\hat\Pi\cong\pi_1M$. So $\tau'$ is a free involution of $S_1$, and $\hat\Pi$ acts freely on $\tilde S$.

\emph{The twisted Fuchsian group.} Let $\mathrm{dev}\colon(\tilde S,\tilde d_1)\to P$ be an isometry onto a plane. The elements of $\hat\Pi$ are isometries of $(\tilde S,\tilde d_1)$, and for $g\in\hat\Pi$ let $\hat g$ be the orientation-preserving isometry of $\Hy^3$ that preserves $P$ and restricts to $\mathrm{dev}\circ g\circ\mathrm{dev}^{-1}$ on $P$; it preserves the sides of $P$ if and only if $g$ preserves orientation, that is, $g\in\Pi_1$. Put $\varrho(\gamma)=\widehat{\gamma^\sharp}$ for $\gamma\in\pi_1M$. Then $\varrho$ is a faithful representation, $\varrho(\gamma)$ preserves the sides of $P$ if and only if $\gamma\in\Pi_1$, and $\mathrm{dev}$ is $\varrho|_{\Pi_1}$-equivariant. The group $\Gamma=\varrho(\pi_1M)$ acts on $P$ freely, properly discontinuously and cocompactly, as $\hat\Pi$ does on $\tilde S$; so it is discrete and convex co-compact, with limit set $\partial_\infty P$, and $F'=P/\Gamma$ is a closed surface, non-orientable since $\varrho(\gamma_0)$ reverses the orientation of $P$.

\emph{The marking.} The closed non-orientable surfaces $F$ and $F'$ have the same Euler characteristic $\chi(S_1)/2$, so they are homeomorphic, and by the Dehn--Nielsen--Baer theorem for closed non-orientable surfaces~\cite{Mangler39}, every isomorphism $\pi_1F\to\pi_1F'$ is induced, up to an inner automorphism, by a homeomorphism $F\to F'$. Apply this to $\varrho$, with $\pi_1F=\pi_1M$ and $\pi_1F'=\Gamma$ acting as the deck groups of $\tilde F\to F$ and $P\to F'$, and compose a lift of the homeomorphism with an element of $\Gamma$: this gives a homeomorphism $\tilde f\colon\tilde F\to P$ with $\tilde f(\gamma x)=\varrho(\gamma)\tilde f(x)$ for $\gamma\in\pi_1M$. Since $\varrho(\gamma)$ acts on the second factor of $P\times[-1,1]$ by $u\mapsto o(\gamma)u$, the map $(x,t)\mapsto(\tilde f(x),t)$ from $\tilde M=\tilde F\times[-1,1]$ to $P\times[-1,1]$ is $\varrho$-equivariant, and it induces a homeomorphism $M\to M_\varrho$ inducing $\varrho$. Composing it, if necessary, with the map induced by the fibre flip $(x,t)\mapsto(x,-t)$, which commutes with $\pi_1M$ and is equivariantly homotopic to the identity, we obtain an orientation-preserving one; so $[\varrho]\in\mathcal C$. Finally, $\mathrm{dev}$ induces an isometry from $(S_1,d_1)$ onto $P/\varrho(\Pi_1)$, with the $\varrho|_{\Pi_1}$-equivariant lift $\mathrm{dev}$. So $\varrho$ is a degenerate realization of $d$.
\end{proof}

For the rest of this subsection we assume~(D2). Write $K=K_\infty\subset P$, $f=f_1$ and $f_n=f_{n,1}$. Recall that $k=1$, $\Gamma_{\infty,1}=\Gamma_\infty$, so that $\Pi_1=\pi_1M$, and $\partial K_n=\partial_{(1)}K_n$ since $\Omega_n=\phi_n(\Omega_\infty)$ is connected. By Lemma~\ref{lem:indgraphs} and Proposition~\ref{prop:indplane}, for every compact set $E\subset\mathrm{relint}\,K$ and all large $n$, every geodesic orthogonal to $P$ through a point of $E$ meets $K_n$ in a nondegenerate segment; we call its endpoints on the sides $+$ and $-$ the \emph{upper} and \emph{lower} points of $K_n$ over that point, and we write $G_n^\pm(E)$ for the sets of upper and lower points over $E$.

\begin{lemma}\label{lem:indsheets}
Let $U=f^{-1}(\mathrm{relint}\,K)$, an open $\Pi_1$-invariant subset of $\tilde S_1$. After passing to a subsequence, there is a locally constant function $\sigma\colon U\to\{+,-\}$ such that:
\begin{enumerate}[label=(\alph*)]
\item for every compact connected set $C\subset U$, $\sigma$ is constant on $C$, and for all large $n$, $f_n(C)$ consists of upper points of $K_n$ if $\sigma=+$ on $C$, and of lower points if $\sigma=-$;
\item for $x\in U$, the open half-spaces bounded by the supporting planes of $K_n$ at $f_n(x)$ converge to the open half-space of $P$ on the side $\sigma(x)$;
\item $\sigma(\gamma x)=\omega(\varrho_\infty(\gamma))\,\sigma(x)$ for $\gamma\in\pi_1M$ and $x\in U$, with $\omega$ as in~\S\ref{sec:inddata}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C\subset U$ be compact and connected. Cover $f(C)$ by the interiors of finitely many discs $D_i\subset\mathrm{int}\,D'_i\subset D'_i\subset\mathrm{relint}\,K$, and let $W=\bigcup_i\mathrm{int}\,D_i$. By Lemma~\ref{lem:indgraphs} and Proposition~\ref{prop:indplane}(a), for large $n$ the upper and lower points of $K_n$ over $W$ depend continuously on the point of $W$ and are distinct; so the part of $\partial K_n$ over $W$ is the disjoint union of the sets of upper and of lower points, each closed in it, hence open in it. For large $n$, $f_n(C)$ lies over $W$, by uniform convergence, and it is connected, so it lies in one of these sets; call its sign $\sigma_n(C)$. Let $\{C_i\}$ be a countable family of closed $\tilde d_1$-balls contained in $U$, with centres in a countable dense subset and rational radii, whose interiors cover $U$; these balls are connected, since $(\tilde S_1,\tilde d_1)$ is a complete locally compact length space, hence geodesic. A diagonal subsequence makes every $\sigma_n(C_i)$ eventually constant, equal to $\sigma(C_i)$. If $C_i\cap C_l\ne\emptyset$, the compact connected set $C_i\cup C_l$ shows that $\sigma(C_i)=\sigma(C_l)$. Hence $\sigma(x)=\sigma(C_i)$ for $x\in C_i$ is well defined and locally constant, so it is constant on every connected set; and for a compact connected $C\subset U$ and any $C_i$ meeting $C$, the compact connected set $C\cup C_i$ shows that $\sigma_n(C)=\sigma_n(C_i)=\sigma(C_i)$ for large $n$.

(b) Let $x\in U$. By~(a), applied to a small closed ball about $x$, $f_n(x)$ is an upper point if $\sigma(x)=+$ and a lower point if $\sigma(x)=-$, for large $n$. By the proof of Proposition~\ref{prop:indplane}(b), in a Klein model centred near $f(x)$, the outward unit normal of $K_n$ at $f_n(x)$, unique since $\partial K_n$ is smooth, is within angle $\arctan(2\eta_n/(a'-a))$ of $\sigma(x)e_3$, and $f_n(x)\to f(x)\in P$. So the oriented supporting planes converge to $P$, oriented towards the side $\sigma(x)$.

(c) By equivariance and uniqueness of supporting planes, the open half-space at $f_n(\gamma x)$ is the image under $\varrho_n(\gamma)$ of that at $f_n(x)$. Since $\varrho_n(\gamma)\to\varrho_\infty(\gamma)$, and $\varrho_\infty(\gamma)$ maps the side $\sigma$ of $P$ to the side $\omega(\varrho_\infty(\gamma))\sigma$, the claim follows from~(b).
\end{proof}

Let $D(K)$ be the abstract double of $K$ (Definition~\ref{def:doubled}(a), for $\varrho=\varrho_\infty$ and these labels of the sides of $P$), with folding map $\varpi_K$.

\begin{proposition}\label{prop:inddouble}
Define $\hat f\colon\tilde S_1\to D(K)$ by $\hat f(x)=(f(x),\sigma(x))$ for $x\in U$, and $\hat f(x)=f(x)$, a point of the fold, for $x\notin U$. Then $\hat f$ is a $\varrho_\infty$-equivariant isometry from $(\tilde S_1,\tilde d_1)$ onto $(D(K),d_D)$ with $\varpi_K\circ\hat f=f$, and it induces an isometry $\psi_1$ from $(S_1,d_1)$ onto $D(K)/\Gamma_\infty$.
\end{proposition}

\begin{proof}
\emph{Step 0: facts on $D(K)$.} The $d_D$-length of a path $c$ in $D(K)$ is the length of $\varpi_K\circ c$. Two points $(a,\tau)$ and $(b,\tau)$ on one sheet satisfy $d_D((a,\tau),(b,\tau))=d_P(a,b)$, since the segment $[a,b]\subset K$ lifts to the sheet $\tau$ and every path between them has image of length at least $d_P(a,b)$. Two points on different sheets satisfy $d_D((a,+),(b,-))=\min_{p\in\partial_{\mathrm{rel}}K}(d_P(a,p)+d_P(p,b))$, since a path from one open sheet to the other meets the fold, and the minimum exists by properness. Finally, $D(K)$ is a connected topological surface without boundary: near a point of $\partial_{\mathrm{rel}}K$, $K$ is homeomorphic to a closed half-plane, and the double of a half-plane along its boundary line is a plane.

\emph{Step 1: $\hat f$ is continuous, equivariant and $1$-Lipschitz.} The map $f$ takes values in $K$, so $f(x)\in\partial_{\mathrm{rel}}K$ for $x\notin U$. On $U$, $\sigma$ is locally constant; at $x\notin U$, $d_D(\hat f(y),\hat f(x))=d_P(f(y),f(x))\to0$ as $y\to x$, by Step~0. Equivariance follows from Lemma~\ref{lem:indsheets}(c) and the equivariance of $f$. For a $\tilde d_1$-shortest path $c$ from $x$ to $y$, the $d_D$-length of $\hat f\circ c$ is the length of $f\circ c$, which is at most $\tilde d_1(x,y)$, as $f$ is $1$-Lipschitz into $\Hy^3$ (Lemma~\ref{lem:indlimits}(c)).

\emph{Step 2: $\tilde d_1(x,y)\le d_D(\hat f(x),\hat f(y))$ for $x,y\in U$.} Put $a=\hat f(x)$ and $b=\hat f(y)$, fix discs $D\subset\mathrm{int}\,D'$ in $\mathrm{relint}\,K$ about $f(x)$ and about $f(y)$ as in Lemma~\ref{lem:indgraphs}, and let $\delta>0$ be small compared with their radii. By Step~0, a $d_D$-shortest path $\gamma$ from $a$ to $b$ is a segment of $P$ on one sheet, or two segments $[f(x),p]$ on the sheet $\sigma(x)$ and $[p,f(y)]$ on the sheet $\sigma(y)$, with $p\in\partial_{\mathrm{rel}}K$. Replace each point $q'$ of a segment on the sheet $\tau$ by $\exp_{q'}(\delta\,\tau e_P)$, and, in the second case, insert at $p$ the half-circle $\theta\mapsto\exp_p(\delta(\cos\theta\,\nu+\sin\theta\,e_P))$, $\theta\in[-\pi/2,\pi/2]$, where $\nu\in T_pP$ is an outward unit normal of $K$ at $p$ in $P$. The resulting curve $\gamma^\delta$ lies at distance exactly $\delta$ from $K$: the nearest point of $P$, hence of $K$, to $\exp_{q'}(\delta\,\tau e_P)$ is $q'$; and for $w=\cos\theta\,\nu+\sin\theta\,e_P$ and every $v\in T_pP$ pointing into $K$ we have $\langle w,v\rangle=\cos\theta\langle\nu,v\rangle\le0$, so the nearest point of $K$ to $\exp_p(\delta w)$ is $p$. The equidistant surfaces at distance $\delta$ from $P$ carry the metric $\cosh^2\delta\,g_P$, and the half-circle has length $\pi\sinh\delta$, so $\mathrm{length}(\gamma^\delta)\le\cosh\delta\,d_D(a,b)+\pi\sinh\delta$. The compact curve $\gamma^\delta$ misses $K_n$ for large $n$. The nearest-point retraction $R_n$ onto $K_n$ is $1$-Lipschitz (Lemma~\ref{lem:indcontract}) and maps $\Hy^3\setminus K_n$ into $\partial K_n$, so $R_n\circ\gamma^\delta$ is a path in $\partial K_n$ of length at most $\cosh\delta\,d_D(a,b)+\pi\sinh\delta$, from $x_n^\delta=R_n(w_x)$, where $w_x=\exp_{f(x)}(\delta\,\sigma(x)e_P)$, to $y_n^\delta=R_n(w_y)$, defined likewise.

Since $f_n(x)\to f(x)$, $d(w_x,K_n)\le\delta+o(1)$, so $d(x_n^\delta,f(x))\le2\delta+o(1)$. The open segment $(w_x,x_n^\delta)$ misses $K_n$, lies over $D$, and starts at height about $\delta$ on the side $\sigma(x)$, while $|u_n^\pm|\le\eta_n\to0$ over $D$. If $x_n^\delta$ were not a point on the side $\sigma(x)$, that is, an upper point if $\sigma(x)=+$ and a lower point if $\sigma(x)=-$, then the signed height of this segment above the graph on the side $\sigma(x)$ would change sign, and a point of the open segment would lie on this graph, hence in $K_n$. So $x_n^\delta$ and, for large $n$, $f_n(x)$ (Lemma~\ref{lem:indsheets}(a)) lie on the same graph over $D$, and lifting to this graph the segment of $P$ between their vertical projections gives $I_n(f_n(x),x_n^\delta)\le(1+\vartheta_n)(2\delta+o(1))$ by Proposition~\ref{prop:indplane}(c). The same holds for $y$. Hence
\[
\tilde d_{1,n}(x,y)=I_n(f_n(x),f_n(y))\le\cosh\delta\,d_D(a,b)+\pi\sinh\delta+2(1+\vartheta_n)(2\delta+o(1)).
\]
We let $n\to\infty$, using Lemma~\ref{lem:inddata}(b), and then $\delta\to0$.

\emph{Step 3: $U$ is dense in $\tilde S_1$.} Suppose that $V\subset\tilde S_1\setminus U$ is open and nonempty. Choose $x_0\in V$ and $\rho\in(0,r_0/16)$ with $\bar B_{\tilde d_1}(x_0,2\rho)\subset V$, and put $V'=\bar B_{\tilde d_1}(x_0,\rho)$; then $A=f(V')$ is a compact subset of $\partial_{\mathrm{rel}}K$. For large $n$, $V'$ contains the $\tilde d_{1,n}$-ball of radius $\rho/2$ about $x_0$ (Lemma~\ref{lem:inddata}(b)), on which the covering is an isometry. By the Bishop--Gromov inequality for the smooth closed surface $(S_1,d_{1,n})$ of curvature greater than $-1$, the ratio $\mathrm{area}\,B(x,s)/V_{-1}(s)$, with $V_{-1}(s)=2\pi(\cosh s-1)$, is non-increasing in $s$; since $S_1$ is the ball of radius $D_1$ about any point and $\mathrm{area}(S_1,d_{1,n})>4\pi(g_1-1)$, the balls of radius $\rho/2$ have area at least $c_0=4\pi(g_1-1)V_{-1}(\rho/2)/V_{-1}(D_1)>0$. As $f_n$ is an isometry onto the smooth surface $\partial K_n$, on which intrinsic and Riemannian areas agree, $\mathrm{area}(f_n(V'))\ge c_0$. On the other hand, take $o\in P$ and $R>0$ with $N_1(A)\subset B(o,R)$. The set $\partial_{\mathrm{rel}}K\cap B(o,R)$ lies in the relative boundary of $K\cap\bar B(o,R)$ in $P$, a convex curve of length at most $2\pi\sinh R$ by the monotonicity of perimeter used in Step~3 of the proof of Lemma~\ref{lem:indPc}. So, for $0<r<1$, $A$ is covered by at most $2\pi\sinh R/r+1$ balls $B(p_i,r)$, and $N_r(A)\subset\bigcup_iB(p_i,2r)$. For large $n$, $f_n(V')\subset N_r(A)$. Boundary area is monotone for nested compact convex sets in $\Hy^3$, since the nearest-point retraction onto the smaller set is $1$-Lipschitz and maps the boundary of the larger set onto that of the smaller; so $\mathrm{area}(\partial K_n\cap B(p_i,2r))\le\mathrm{area}\,\partial(K_n\cap\bar B(p_i,2r))\le4\pi\sinh^2(2r)$. Hence $\mathrm{area}(f_n(V'))\le(2\pi\sinh R/r+1)\,4\pi\sinh^2(2r)$, which tends to $0$ with $r$. Choosing $r$ small and then $n$ large contradicts the lower bound.

\emph{Step 4: conclusion.} By Steps~1 and~2, $d_D(\hat f(x),\hat f(y))=\tilde d_1(x,y)$ for $x,y\in U$. Both sides are continuous on $\tilde S_1\times\tilde S_1$, so by Step~3 equality holds everywhere, and $\hat f$ is an isometric embedding of the complete surface $(\tilde S_1,\tilde d_1)$ into the connected surface $D(K)$. Its image is open by invariance of domain and closed by completeness, so $\hat f$ is onto. As $\hat f$ is equivariant and the deck group of $\tilde S_1\to S_1$ is $\Pi_1=\pi_1M$, it induces a bijection $\psi_1\colon S_1\to D(K)/\Gamma_\infty$, which is a local isometry of compact length spaces, both coverings being isometries on small balls; hence $\psi_1$ is an isometry.
\end{proof}

\subsection{Marking by isotopy}\label{sec:indmark}
When $S_j$ is compressible, equivariance does not determine the isotopy class of a boundary identification (\S\ref{sec:ccsets}). In~\S\ref{sec:cclimit} this class was fixed by a comparison in the conformal boundary, which used that $K_\infty$ is $\Gamma_\infty$-convex. Here we compare in the boundary of the convex core, through the retraction $\hat q$ of Lemma~\ref{lem:indrhat}, which is defined on $\partial K_\infty$ itself, or through the sheeted retraction of Definition~\ref{def:doubled} in case~(D2). In case~(ND) we write $\mathcal D_{\infty,j}$, $\varkappa_{\infty,j}$ and $\hat q_j$ for $\mathcal D_\alpha$, $\varkappa_\alpha$ and $\hat q_\alpha$ with $\Omega_\alpha=\Omega_{\infty,j}$ and $K=K_\infty$; in case~(D2), $\mathcal D_\infty$ is the double of $\CH_\infty$, with the labelling of the sheets of~\S\ref{sec:inddata}. Let $r_{\infty,j}\colon\Omega_{\infty,j}\to\mathcal D_{\infty,j}$ be the nearest-point retraction.

\begin{lemma}\label{lem:indendpts}
Let $x_n\to x$ in $\tilde S_j$, put $z_n=f_{n,j}(x_n)$, $z=f_j(x)$ and $\xi'_n=\phi_n^{-1}(F_n(z_n))\in\Omega_{\infty,j}$, and let $(q_n,\nu_n)=(q(z_n),\nu(z_n))$, the nearest point and normal for $\CH_n$, so that $F_n(z_n)=e(q_n,\nu_n)$. Then, along a subsequence, $(q_n,\nu_n)$ converges to a pair $(q',\nu')$ in the set $\Nb$ of $\CH_\infty$, with $q'=q(z)$, $\xi'_n\to e(q',\nu')\in\Omega_{\infty,j}$, and $r_{\infty,j}(\xi'_n)\to\varkappa_{\infty,j}(q',\nu')$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item if $z\notin\CH_\infty$, then $\nu'=\nu(z)$;
\item in case~(ND), if $\Lambda_\infty$ is a proper subset of a round circle $\partial_\infty P$, $z$ lies in the relative interior of $\CH_\infty$, and $K_\infty$ lies on the side $+$ of $P$, then $\nu'=-e_P$;
\item in case~(D2), if $z$ lies in the relative interior of $\CH_\infty$, then $\nu'=\sigma(x)e_P$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $d(z_n,\CH_n)\le H$, the $q_n$ are bounded. Let $q'\in\CH_\infty$ be a subsequential limit. For $y\in\CH_\infty$, choose $y_n\in\CH_n$ with $y_n\to y$; then $d(z_n,q_n)\le d(z_n,y_n)$ gives $d(z,q')\le d(z,y)$, so $q'=q(z)$. Pass to a subsequence with $\nu_n\to\nu'$. The open half-spaces $U_0(q_n,\nu_n)$ miss $\CH_n$, so $U_0(q',\nu')$ misses $\CH_\infty$, since a point of $\CH_\infty$ in this open set would be a limit of points of $\CH_n$ eventually lying in $U_0(q_n,\nu_n)$; hence $(q',\nu')\in\Nb$. The endpoint map $T^1\Hy^3\to\hat\C$ is continuous and $\phi_n^{-1}\to\mathrm{id}$ uniformly, so $\xi'_n\to e(q',\nu')$, which lies in $\Omega_\infty$ (Lemma~\ref{lem:normalrays}(b)), hence in $\Omega_{\infty,j}$, which is closed in $\Omega_\infty$ and contains the $\xi'_n$. As $r_{\infty,j}=\varkappa_{\infty,j}\circ e^{-1}$ is continuous, $r_{\infty,j}(\xi'_n)\to\varkappa_{\infty,j}(q',\nu')$.

(i) If $z\notin\CH_\infty$, then $d(z_n,q_n)\to d(z,q')>0$, and the directions from $q_n$ to $z_n$ converge to the direction from $q(z)$ to $z$.

If $z\in\CH_\infty$, as in~(ii) and~(iii), then $q'=z$ and $d(q_n,z_n)\to0$, so the direction $\nu''_n$ at $z_n$ of the normal ray through $z_n$ has the same limit $\nu'$ as $\nu_n$.

(ii) The normal ray beyond $z_n$, $t\mapsto\exp_{z_n}(t\nu''_n)$, $t>0$, lies outside $K_n$ (Corollary~\ref{cor:cctopology}(a)), so its limits $\exp_z(t\nu')$, $t>0$, are not in $\mathrm{int}\,K_\infty$, by Lemma~\ref{lem:indconv}(a). For small $t>0$, $\exp_z(te_P)\in\mathrm{int}\,K_\infty$, by the cone argument in the proof of Lemma~\ref{lem:indrhat}. So $\nu'\ne e_P$, and $\nu'=-e_P$, as the supporting planes of $\CH_\infty$ at $z$ are $P$ with normals $\pm e_P$.

(iii) For large $n$, $z_n$ lies on the graph on the side $\sigma(x)$ over a disc about $z$ (Lemma~\ref{lem:indsheets}(a), applied to a small closed ball about $x$ in $U$), where the outward unit normal $N_n$ of $K_n$ is within $o(1)$ of $\sigma(x)e_P$ (Proposition~\ref{prop:indplane}(b)). The ray beyond $z_n$ in the direction $\nu''_n$ lies outside $K_n$, and a direction $v$ at $z_n$ with $\langle v,N_n\rangle<0$ would enter $\mathrm{int}\,K_n$, as $\partial K_n$ is smooth; so $\langle\nu''_n,N_n\rangle\ge0$, and in the limit $\langle\nu',\sigma(x)e_P\rangle\ge0$. Since $\nu'=\pm e_P$, $\nu'=\sigma(x)e_P$.
\end{proof}

\begin{proposition}\label{prop:indmark}
Assume~(ND), and let $\psi_j$ be the isometries of Proposition~\ref{prop:indident}. There is an orientation-preserving homeomorphism $h\colon M\to Q_\infty$ with a $\varrho_\infty$-equivariant lift $\tilde h\colon\tilde M\to K_\infty$ such that $\tilde h(\tilde S_j)=\partial_{(j)}K_\infty$ and $h|_{S_j}=\psi_j$ for every $j$. It extends, by collars of $\partial M$ and $\partial Q_\infty$, to a homeomorphism $\mathrm{int}\,M\to N_\infty$ inducing $\varrho_\infty$.
\end{proposition}

\begin{proof}
Let $K'=N_1(K_\infty)$, let $F_{K'}$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c) for $K'$, $\mathrm{Ext}(\phi_n)$ the equivariant extension of $\phi_n$ to the closed ball~\cite{Tukia85}, and $\tilde\Psi$ the homeomorphism of Lemma~\ref{lem:indtop} for $K_\infty$. For large $n$, put
\[
\tilde h_0=\tilde h_0^{(n)}=\tilde\Psi\circ F_{K'}^{-1}\circ\mathrm{Ext}(\phi_n)^{-1}\circ F_n\circ\mathrm{dev}_n.
\]
Each factor is an equivariant, orientation-preserving homeomorphism, and along the chain
\[
\tilde S_j\to\partial_{(j)}K_n\to\Omega_{n,j}\to\phi_n^{-1}(\Omega_{n,j})=\Omega_{\infty,j}\to\partial_{\Omega_{\infty,j}}K'\to\partial_{(j)}K_\infty
\]
by Lemmas~\ref{lem:indlimits}(d) and~\ref{lem:indtop}(b). So $\tilde h_0$ induces an orientation-preserving homeomorphism $h_0\colon M\to Q_\infty$, inducing $\varrho_\infty$, with $\tilde h_0(\tilde S_j)=\partial_{(j)}K_\infty$; this is the construction of Lemma~\ref{lem:ccmark}, with $F_\infty^{-1}$ replaced by $\tilde\Psi\circ F_{K'}^{-1}$.

We show that $h_0|_{S_j}$ is homotopic to $\psi_j$ for large $n$. By Lemma~\ref{lem:indhtpy}(d), the map $\bar{\hat q}_j\colon\partial_{(j)}K_\infty/\Gamma_{\infty,j}\to\partial_j\CC_\infty$ induced by $\hat q_j$ is a homotopy equivalence, so it suffices to show that $\bar{\hat q}_j\circ h_0|_{S_j}\simeq\bar{\hat q}_j\circ\psi_j$. By Lemma~\ref{lem:indhtpy}(d),(a), $\bar{\hat q}_j\circ\bar\Psi\simeq\bar r_{K'}$ on $\partial_{\Omega_{\infty,j}}K'/\Gamma_{\infty,j}$ and $r_{K'}\circ F_{K'}^{-1}=r_{\infty,j}$ on $\Omega_{\infty,j}$; so $\bar{\hat q}_j\circ h_0|_{S_j}$ is homotopic to the map induced by $r_{\infty,j}\circ\phi_n^{-1}\circ F_n\circ\mathrm{dev}_n$. On $\tilde S_j$, $\mathrm{dev}_n=f_{n,j}\circ\tilde\imath_n$, and $\tilde\imath_n$ is $\Pi_j$-equivariantly homotopic to the identity. So $\bar{\hat q}_j\circ h_0|_{S_j}\simeq\bar g_n$, where $g_n=r_{\infty,j}\circ\phi_n^{-1}\circ F_n\circ f_{n,j}\colon\tilde S_j\to\mathcal D_{\infty,j}$ is $\varrho_\infty|_{\Pi_j}$-equivariant. On the other hand, $\bar{\hat q}_j\circ\psi_j=\bar g_\infty$, with $g_\infty=\hat q_j\circ f_j$, which is continuous and equivariant.

Let $C\subset\tilde S_j$ be a compact set with $\Pi_j\cdot C=\tilde S_j$. Suppose that $\sup_Cd_{\mathcal D}(g_n,g_\infty)$ does not tend to $0$. Then there are $x_n\to x$ in $C$, along a subsequence, with $d_{\mathcal D}(g_n(x_n),g_\infty(x_n))\ge\eta'>0$. On the one hand $g_\infty(x_n)\to g_\infty(x)$. On the other hand, by Lemma~\ref{lem:indendpts}, along a further subsequence $g_n(x_n)=r_{\infty,j}(\xi'_n)$ converges to $\varkappa_{\infty,j}(q(f_j(x)),\nu')$. This limit is $\hat q_j(f_j(x))=g_\infty(x)$: if $\Lambda_\infty$ lies in no round circle or is a round circle, because then $\varkappa_{\infty,j}(q',\nu')=q'$; and if $\Lambda_\infty$ is a proper subset of a round circle, by Lemma~\ref{lem:indendpts}(i),(ii) and the definition of $\hat q_j$, since at a face point $K_\infty$ lies in one closed side of $P$ (Lemma~\ref{lem:indrhat}), and the sheet is irrelevant at fold points. This is a contradiction. By equivariance, $\sup_{\tilde S_j}d_{\mathcal D}(g_n,g_\infty)\to0$, so $\bar g_n$ and $\bar g_\infty$ are uniformly close maps into the closed hyperbolic surface $\partial_j\CC_\infty$, and for large $n$ they are homotopic through shortest geodesics.

Fix $n$ so large that this holds for every $j$. Then $h_0|_{S_j}$ and $\psi_j$ are homotopic homeomorphisms from $S_j$ onto $\partial_{(j)}K_\infty/\Gamma_{\infty,j}$, hence isotopic~\cite{Epstein66}, and the collar twist used in the proof of Proposition~\ref{prop:cctop}, with $\theta_j$ replaced by $\psi_j$, gives $h$ and $\tilde h$. For the extension, the normal rays of $K'$ give $N_\infty\setminus\mathrm{int}(K'/\Gamma_\infty)\cong(\partial K'/\Gamma_\infty)\times[0,\infty)$, as for $K_\infty$ in the proof of Proposition~\ref{prop:cctop}, and with $\tilde W/\Gamma_\infty\cong\partial Q_\infty\times[0,1]$ (Lemma~\ref{lem:indtop}(a)) this gives $N_\infty\setminus\mathrm{int}\,Q_\infty\cong\partial Q_\infty\times[0,\infty)$; then $h\cup(h|_{\partial M}\times\mathrm{id})$ is the required homeomorphism.
\end{proof}

\begin{proposition}\label{prop:inddoublemark}
Assume~(D2). For large $n$, the map $j^{(n)}=(\mathrm{Ext}(\phi_n)^{-1}\circ F_n\circ\mathrm{dev}_n)/\pi_1M$ from $M$ to $M_{\varrho_\infty}=(\Hy^3\cup\Omega_\infty)/\Gamma_\infty$ is an orientation-preserving homeomorphism inducing $\varrho_\infty$, and $(\varrho_\infty,j^{(n)},K_\infty,\psi_1)$, with $\psi_1$ as in Proposition~\ref{prop:inddouble}, is a degenerate realization of the second kind of $d$. In particular $d$ is doubled.
\end{proposition}

\begin{proof}
Each factor of the lift is an equivariant, orientation-preserving homeomorphism: $\mathrm{dev}_n$ onto $K_n$, $F_n$ onto $\Hy^3\cup\Omega_n$ (Corollary~\ref{cor:cctopology}(c)), and $\mathrm{Ext}(\phi_n)^{-1}$ onto $\Hy^3\cup\Omega_\infty$~\cite{Tukia85}. Let $r_\Omega=r_{\infty,1}$ and $\hat q_K$ be as in Definition~\ref{def:doubled}, for $K=K_\infty$. As in the proof of Proposition~\ref{prop:indmark}, $\bar r_\Omega\circ j^{(n)}|_{S_1}\simeq\bar g_n$ with $g_n=r_\Omega\circ\phi_n^{-1}\circ F_n\circ f_{n,1}$, and $\bar{\hat q}_K\circ\psi_1=\bar g_\infty$ with $g_\infty=\hat q_K\circ\hat f$, which is continuous and equivariant (Proposition~\ref{prop:inddouble}). For uniform closeness on a compact fundamental domain, let $x_n\to x$ and $z=f(x)$. By Lemma~\ref{lem:indendpts}, $g_n(x_n)$ converges along a subsequence to $\varkappa(q(z),\nu')$. If $z$ lies in the relative interior of $\CH_\infty$, then $q(z)=z$ and $\nu'=\sigma(x)e_P$ (Lemma~\ref{lem:indendpts}(iii)), so the limit is $\varkappa(z,\sigma(x)e_P)=(z,\sigma(x))=\hat q_K(\hat f(x))$, by the labelling of the sheets. Otherwise $q(z)$ lies in the relative boundary of $\CH_\infty$: if $z\in K_\infty\setminus\CH_\infty$, because the nearest point of the planar set $\CH_\infty$ to $z\in P$ lies on its relative boundary, and if $z\in\partial_{\mathrm{rel}}\CH_\infty$, because $q(z)=z$. Then the limit is the fold point $q(z)=\hat q_K(\hat f(x))$, whatever the sheets. So $g_n(x_n)$ and $g_\infty(x_n)$ have the same limit, and we conclude as in the proof of Proposition~\ref{prop:indmark}, the target $\mathcal D_\infty/\Gamma_\infty$ being a closed hyperbolic surface.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:indcc}]
Let $d_{j,n}$ and $g_n$ be as in~\S\ref{sec:indsetting}. By Propositions~\ref{prop:inddist} and~\ref{prop:indconf}, Lemma~\ref{lem:ccFQC} (\S\ref{sec:indconf}) and Lemma~\ref{lem:indlimits}, after conjugation and passing to a subsequence, $\varrho_n\to\varrho_\infty$, $K_n\to K_\infty$ and $f_{n,j}\to f_j$. If $\mathrm{int}\,K_\infty\ne\emptyset$, let $N=N_\infty$, let $Q=Q_\infty$, which is a compact convex submanifold of $N$ containing $\CC(N)$ by Lemmas~\ref{lem:indlimits}(a) and~\ref{lem:indtop}(c), and let $h$ be as in Proposition~\ref{prop:indmark}. Then $h|_{S_j}=\psi_j$ is an isometry from $(S_j,d_j)$ onto $h(S_j)=\partial_{(j)}K_\infty/\Gamma_{\infty,j}$ with its intrinsic metric (Proposition~\ref{prop:indident}), $h$ extends to a homeomorphism $\mathrm{int}\,M\to N$, and $h(S_j)\subset\CC(N)$ if and only if $d_j$ is hyperbolic (Proposition~\ref{prop:indside}(c)). In that case $\partial_{(j)}K_\infty=\Dome(\Omega_{\infty,j})$ (Proposition~\ref{prop:indside}(c)), which is a component of $\partial\CH_\infty$, the preimage of $\partial\CC(N)$ (the frontier of $\CC(N)$ in $N$, as in~\S\ref{sec:introind}): by Lemma~\ref{lem:domes}(d) if $\Lambda_\infty$ lies in no round circle, and because $\Dome(\Omega_{\infty,j})=P=\CH_\infty$ if $\Lambda_\infty=\partial_\infty P$; by Proposition~\ref{prop:indside}(b), $\Lambda_\infty$ is not a proper subset of a round circle. So $h(S_j)$ is a component of $\partial\CC(N)$, and~(i) holds. If $\mathrm{int}\,K_\infty=\emptyset$, Lemma~\ref{lem:inddich} gives case~(D1) or case~(D2). In case~(D1), $M$ is an $I$-bundle over a closed surface, and $d$ is proto-Fuchsian or twisted proto-Fuchsian by Proposition~\ref{prop:indPF}; this is~(ii). In case~(D2), $M$ is a handlebody, and $d$ is doubled by Proposition~\ref{prop:inddoublemark}; this is~(iii). The last statement is Lemma~\ref{lem:indPFreal}.
\end{proof}

\subsection{Proto-Fuchsian and doubled data}\label{sec:indcond}
A \emph{non-degenerate realization} of a CBB$(-1)$ metric $d$ on $\partial M$ is a triple $(N,Q,h)$ as in Theorem~8(i). We use the following notation of~\cite{DS26}. The space $\mathcal{CC}$ is the space of convex co-compact hyperbolic metrics on $\mathrm{int}\,M$, with markings up to isotopy~\cite[\S2.5]{DS26}; we represent a point of $\mathcal{CC}$ by a convex co-compact hyperbolic manifold $N$ with a homeomorphism $\mathfrak m\colon\mathrm{int}\,M\to N$, where $(N,\mathfrak m)$ and $(N',\mathfrak m')$ represent the same point if $\mathfrak m'$ is isotopic through homeomorphisms to $\iota\circ\mathfrak m$ for an isometry $\iota\colon N\to N'$. The map $\mathcal I\colon\mathcal{CC}\to\Teich(\partial M)$ sends a metric to the induced metric on the boundary of its convex core, marked by $\partial M$ through the nearest-point retraction from the conformal boundary; for a Fuchsian metric, whose convex core is a surface, the boundary of the convex core is replaced by its abstract boundary, obtained from the unit normal double cover of the convex core by identifying the two points over each point of its boundary~\cite[\S2.7]{DS26}. The statement of~\cite[Corollary~4.8]{DS26} is that if $g_0,g_1\in\mathcal{CC}$, $g_0$ is not Fuchsian, and $\mathcal I(g_0)=\mathcal I(g_1)$, then $g_0=g_1$. The proof of the following proposition uses it, with the conventions of~\cite[\S\S2.5 and~2.7]{DS26}.

\begin{proposition}\label{prop:indcond}
If $M$ is an $I$-bundle over a closed surface and $d$ is proto-Fuchsian or twisted proto-Fuchsian, or if $M$ is a handlebody and $d$ is hyperbolic and doubled, then $d$ has no non-degenerate realization.
\end{proposition}

\begin{proof}
Let $(N,Q,h)$ be a non-degenerate realization of a CBB$(-1)$ metric $d$, with $N=\Hy^3/\Gamma$, holonomy $\varrho$, and $K\subset\Hy^3$ the preimage of $Q$. Then $K$ is $\Gamma$-invariant, closed and convex, with nonempty interior, $\CH\subset K$ since $\CC(N)\subset Q$, and $K/\Gamma=Q$ is compact; so $K\subset N_{H'}(\CH)$ by Lemma~\ref{lem:indseg}, and Lemmas~\ref{lem:indsides} and~\ref{lem:indtop}--\ref{lem:indhtpy} and Proposition~\ref{prop:indside}(a),(b) apply. Lift $h$ to a $\varrho$-equivariant homeomorphism $\tilde h\colon\tilde M\to K$. Then $\tilde h(\tilde S_j)$ is a component of $\partial K$, hence a side $\partial_{\alpha_j}K$ (Lemma~\ref{lem:indsides}(c)), with stabilizer $\varrho(\Pi_j)$, and $h|_{S_j}$ is an isometry from $(S_j,d_j)$ onto $(\partial_{\alpha_j}K,I_K)/\varrho(\Pi_j)$. By Lemma~\ref{lem:indtop}(c), $[\varrho]\in\mathcal C$, for a suitable orientation of $N$. We may take the extension of $h$ to a homeomorphism $\mathrm{int}\,M\to N$ to be the one built from the product structure of Lemma~\ref{lem:indtop}(a) and the normal rays of $K'=N_1(K)$, as in the proof of Proposition~\ref{prop:indmark}; this defines a point $g_N\in\mathcal{CC}$, and the induced homeomorphism from $M$ onto $(\Hy^3\cup\Omega)/\Gamma$ is given on $\tilde S_j$ by $F_{K'}\circ\tilde\Psi^{-1}\circ\tilde h$.

We first show the following: \emph{if every $d_j$ is hyperbolic and $\Lambda$ lies in no round circle, then $Q=\CC(N)$, $g_N$ is not Fuchsian, and $\mathcal I(g_N)=[d]$.} By Proposition~\ref{prop:indside}(a), every side $\partial_{\alpha_j}K$, hence every side of $K$, is the dome of the component of $\Omega$ that it faces, and by Lemma~\ref{lem:domes}(d) the domes are the components of $\partial\CH$; so $\partial K\subset\CH$, and $K=\CH$ by Lemma~\ref{lem:indseg}. As $\Lambda$ lies in no round circle, $g_N$ is not Fuchsian. The marking of $\mathcal I(g_N)$ on $S_j$ is induced by $r_{\Omega_{\alpha_j}}\circ F_{K'}\circ\tilde\Psi^{-1}\circ\tilde h=r_{K'}\circ\tilde\Psi^{-1}\circ\tilde h$ (Lemma~\ref{lem:indhtpy}(a)), and by Lemma~\ref{lem:indhtpy}(d) the induced map $S_j\to\partial_{\alpha_j}\CC$ is homotopic to $\bar{\hat q}_{\alpha_j}\circ h|_{S_j}=h|_{S_j}$, since $\hat q_{\alpha_j}=q$ is the identity on $\partial_{\alpha_j}K=\Dome(\Omega_{\alpha_j})$. As $h|_{S_j}$ is an isometry from $(S_j,d_j)$ onto $\partial_{\alpha_j}\CC$, $\mathcal I(g_N)=[d]$.

\emph{Proto-Fuchsian data.} Let $M=S\times[0,1]$, let $d=(d_1,d_2)$ be proto-Fuchsian, and suppose that $(N,Q,h)$ is a non-degenerate realization of $d$. Both $d_j$ are hyperbolic, since $(\pi_2)_*d_2$ is isotopic to $(\pi_1)_*d_1$. If $\Lambda$ were a round circle $\partial_\infty P$, then by Proposition~\ref{prop:indside}(a) the sides $\partial_{\alpha_1}K$ and $\partial_{\alpha_2}K$, which lie in different $\Gamma$-orbits, would both equal the dome $P$, which contradicts Lemma~\ref{lem:indsides}(a). If $\Lambda$ were a proper subset of a round circle, $M$ would be a handlebody by Lemma~\ref{lem:indfuchs}(b), whereas $\pi_1M\cong\pi_1S$ is not free. So $\Lambda$ lies in no round circle, and by the claim, $g_N$ is not Fuchsian and $\mathcal I(g_N)=[d]$. Let $g_F\in\mathcal{CC}$ be the Fuchsian metric uniformizing the closed hyperbolic surface $(S,(\pi_1)_*d_1)$, marked through the product structure of $M$. Its convex core is this surface, and its abstract boundary consists of two copies of it, marked by $S_1$ and $S_2$ through $\pi_1$ and $\pi_2$. So $\mathcal I(g_F)$ is the class of the pair $(\pi_1^*(\pi_1)_*d_1,\pi_2^*(\pi_1)_*d_1)=(d_1,\pi_2^*(\pi_1)_*d_1)$, which is $[d]$, since $(\pi_1)_*d_1$ is isotopic to $(\pi_2)_*d_2$. By~\cite[Corollary~4.8]{DS26}, $g_N=g_F$, which is impossible, since $g_F$ is Fuchsian and $g_N$ is not.

\emph{Twisted proto-Fuchsian data.} Let $M$ be the twisted $I$-bundle over $F$, so that $S_1\to F$ is the orientation double cover, with deck involution $\tau$. The double cover of $M$ corresponding to the orientation character of $F$ is $M'=S_1\times[-1,1]$, with deck involution $(x,t)\mapsto(\tau x,-t)$; it maps $S_1\times\{1\}$ to $S_1$ by $(x,1)\mapsto x$ and $S_1\times\{-1\}$ to $S_1$ by $(x,-1)\mapsto\tau x$. So the lift of $d_1$ to $\partial M'$ is, under the projections to $S_1$, the pair $(d_1,\tau^*d_1)$, which is proto-Fuchsian if $d$ is twisted proto-Fuchsian. A non-degenerate realization $(N,Q,h)$ of $d$ lifts to a non-degenerate realization of the lifted data: if $\Gamma'\subset\Gamma$ is the image of $\pi_1M'$, a subgroup of index two, then $\Hy^3/\Gamma'$, $K/\Gamma'$ and the lift $M'\to K/\Gamma'$ of $h$ form such a realization. This contradicts the trivial case.

\emph{Hyperbolic doubled data.} Let $M$ be a handlebody, and $d_1$ hyperbolic and doubled, with a degenerate realization $(\varrho_F,j_F,K_F,\psi)$ of the second kind. By Remark~\ref{rem:inddouble}, $K_F=\CH(\Lambda(\varrho_F))$, so $\hat q_{K_F}$ is the identity of $\mathcal D$, and condition~(c) of Definition~\ref{def:doubled} says that $\psi$ is homotopic to $\bar r_\Omega\circ j_F|_{S_1}$. Let $g_F\in\mathcal{CC}$ be the Fuchsian metric defined by $\varrho_F$ and $j_F$. Its abstract boundary is $\mathcal D/\varrho_F(\pi_1M)$, the sheets corresponding to the unit normals as in~\S\ref{sec:inddata}, marked through $\bar r_\Omega\circ j_F|_{S_1}$; so $\mathcal I(g_F)=[d_1]$. Suppose that $(N,Q,h)$ is a non-degenerate realization of $d_1$. The limit set $\Lambda$ of $N$ is not a round circle, since otherwise $M$ would be an $I$-bundle over a closed surface by Lemma~\ref{lem:indfuchs}(a), whose fundamental group is not free; and it is not a proper subset of a round circle, since otherwise $\Omega$ would be connected, $\partial K=\partial_{\alpha_1}K$, and $(\partial K,I_K)/\Gamma$, which is isometric to $(S_1,d_1)$, would be hyperbolic, contradicting Proposition~\ref{prop:indside}(b). So $\Lambda$ lies in no round circle, and by the claim, $g_N$ is not Fuchsian and $\mathcal I(g_N)=[d_1]=\mathcal I(g_F)$. By~\cite[Corollary~4.8]{DS26}, $g_N=g_F$, which is impossible.
\end{proof}

\begin{remark}\label{rem:pf}
For proto-Fuchsian data on $S\times[0,1]$, twisted proto-Fuchsian data on twisted
$I$-bundles over closed surfaces, and hyperbolic twisted doubled data on handlebodies
(Definitions~\ref{def:pf} and~\ref{def:doubled}), limits of realizations of
approximating metrics can be degenerate, as for the convex cores of convex co-compact
structures converging to a Fuchsian one, and by~\cite[Corollary~4.8]{DS26}
these data have no non-degenerate realization (Proposition~\ref{prop:indcond}).
In the existence statements~\cite[Theorem~1.6]{Slutskiy18}, for $S\times[0,1]$,
and~\cite[Theorem~A]{Prosanov22}, for twisted $I$-bundles, these data therefore need to
be excluded, or allowed to degenerate as in Theorem~8.
\end{remark}
\section{The induced metric: geometrically finite manifolds}\label{sec:indgf}

In this section we prove Theorem~9, in the more precise form below, and Corollary~\ref{cor:indsmooth}. Throughout, $M$ is a compact connected orientable $3$-manifold with $\partial M=T_1\sqcup\dots\sqcup T_k\sqcup\partial_0M$, where $k\ge1$, the $T_i$ are tori, and $\partial_0M=S_1\sqcup\dots\sqcup S_r\ne\emptyset$ has components of genera $g_j\ge2$, any of which may be compressible in $M$. We assume that $\mathrm{int}\,M$ carries an admissible structure (Section~\ref{sec:gf}), and put $T=T_1\cup\dots\cup T_k$ and $M^\circ=M\setminus T$. Base points, the coverings $\tilde S_j\subset\tilde M$, the groups $\Pi_j\subset\pi_1(M,b)$ and $\mathcal N_j=\ker(\pi_1S_j\to\pi_1M)$ are as in~\S\ref{sec:ccsets}: $\tilde S_j\to S_j$ is the covering associated with $\mathcal N_j$, with deck group $\Pi_j$, and it is the universal covering if and only if $S_j$ is incompressible in $M$. For a length metric $\delta$ on $S_j$ we write $\tilde\delta$ for its lift to whichever covering of $S_j$ is in use, and $L_\delta(\gamma)$ for the infimum of the $\delta$-lengths of the closed curves in a free homotopy class $\gamma$. The \emph{intrinsic metric} of the boundary of a closed convex set $K\subset\Hy^3$ with nonempty interior is the infimum of the lengths of the curves in $\partial K$ joining two points; points of distinct components of $\partial K$ are at infinite distance.

For $g\ge2$ and $\delta\ge0$ with $\cosh\delta-1\ge2(g-1)$ put
\[
\Phi_g(\delta)=\delta+\mathrm{arcosh}\Big(\Big(\frac{\cosh\delta-1}{2(g-1)}\Big)^{1/2}\Big),
\]
and for a metric $d$ on $\partial_0M$ as in the following theorem put $H_0(d)=\max_j\Phi_{g_j}(\diam(S_j,d|_{S_j}))$; the condition on $\delta=\diam(S_j,d|_{S_j})$ holds by Lemma~\ref{lem:indgfdata}.

\begin{theoremnine}\headlabel{9}{thm:indgf}
Let $M$ be as above, and let $d$ be a CBB$(-1)$ metric on $\partial_0M$, with the definitions used in Theorem~\ref{thm:indcc}; put $d_j=d|_{S_j}$. Then there are a geometrically finite hyperbolic manifold $N=\Hy^3/\Gamma$, a closed convex subset $Q=K/\Gamma$ of $N$, and a homeomorphism $h\colon M^\circ\to Q$ with a lift $\tilde h\colon\tilde M^\circ\to K$ that is equivariant for a faithful representation $\varrho\colon\pi_1M\to\PSL$ with image $\Gamma$, such that the following hold.
\begin{enumerate}[label=(\roman*)]
\item The maximal parabolic subgroups of $\Gamma$ are exactly the conjugates of the groups $\varrho(\pi_1T_i)$, all of rank two.
\item $\CC(N)\subset Q\subset N_{H_0(d)}(\CC(N))$, and $\partial Q$ is compact.
\item For every $j$, $\tilde h(\tilde S_j)$ is a component of $\partial K$ with stabilizer $\varrho(\Pi_j)$, which is simply connected if and only if $S_j$ is incompressible in $M$; $\tilde h|_{\tilde S_j}$ is an isometry from $(\tilde S_j,\tilde d_j)$ onto this component with its intrinsic metric, and $h|_{S_j}$ is an isometry from $(S_j,d_j)$ onto the boundary component $h(S_j)$ of $Q$ with its intrinsic metric.
\item $h$ extends, by collars of $\partial_0M$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$ inducing $\varrho$, which carries the end at each $T_i$ onto the cusp of $\varrho(\pi_1T_i)$.
\item For every $j$, $h(S_j)\subset\CC(N)$ if and only if $h(S_j)$ is a component of $\partial\CC(N)$, and if and only if $d_j$ is hyperbolic.
\end{enumerate}
\end{theoremnine}

The proof follows the scheme of Section~\ref{sec:gf}, with the induced metric in place of the dual metric (\S\S\ref{sec:indgffill}--\ref{sec:indgfstrong}). It departs from Section~\ref{sec:gf} as follows. The boundary of the limit convex set may touch the convex core, so this set need not be $\Gamma_\infty$-convex, and, as in the proof of Theorem~\ref{thm:indcc}, we pass through its $1$-neighbourhood (\S\S\ref{sec:indgflimit}--\ref{sec:indgftop}). And since there is no quasiconformal conjugacy between the realizations and the limit, the sides of the limit are identified through the side maps and the continuity of intrinsic metrics (\S\ref{sec:indgfident}), and the marking of compressible components is recovered in Teichm\"uller space (\S\ref{sec:indgfmark}).

\subsection{Fillings and realizations}\label{sec:indgffill}
If $\partial_0M$ is incompressible, we fix tuples of slopes $s_n$ as in Lemma~\ref{lem:slopes}, discard the finitely many $n$ for which its conclusion fails, and use the filled manifolds $M_n=M(s_n)$ of~\S\ref{sec:gffill}. If $\partial_0M$ is compressible, we fix any tuples of slopes $s_n$ tending to infinity. In both cases, for large $n$, $M_n$ is a compact connected orientable $3$-manifold with $\partial M_n=\partial_0M$ whose interior admits a convex co-compact hyperbolic metric (Proposition~\ref{prop:filling}(i), applied to any geometrically finite structure on $(M,T)$), and it is neither a ball nor a solid torus, since its boundary components have genus at least two. Let $q_n\colon\pi_1M\to\pi_1M_n$ be induced by the inclusion; it is onto.

Fix base points in $M_n$ through the inclusion $M\subset M_n$, and lift the inclusion to a $q_n$-equivariant map $\tilde M\to\tilde M_n$. It maps $\tilde S_j$ into a component $\tilde S_j^{(n)}$ of the preimage of $S_j$ in $\tilde M_n$, whose stabilizer is $\Pi_j^{(n)}=q_n(\Pi_j)$. As coverings of $S_j$, $\tilde S_j$ and $\tilde S_j^{(n)}$ are associated with $\mathcal N_j\subset\mathcal N_j^{(n)}=\ker(\pi_1S_j\to\pi_1M_n)$, so the induced map
\[
p_n\colon\tilde S_j\to\tilde S_j^{(n)}
\]
is a covering map, with $p_n(\gamma x)=q_n(\gamma)p_n(x)$ for $\gamma\in\Pi_j$ and $x\in\tilde S_j$, whose deck group is the kernel of $q_n|_{\Pi_j}$. It preserves lengths of curves, so it is $1$-Lipschitz for lifted length metrics. If $\partial_0M$ is incompressible in $M$, it is incompressible in $M_n$ by the choice of the slopes, $p_n$ is a homeomorphism, and $q_n$ is injective on $\Pi_j$ (\S\ref{sec:gffill}). The deck-class principle of~\S\ref{sec:ccsets} holds for $M_n$ and $\tilde S_j^{(n)}$: a closed curve on $S_j$ is contractible in $M_n$ if and only if it lifts to a closed curve in $\tilde S_j^{(n)}$, and it is compressible in $M_n$ if and only if moreover this lift is not null-homotopic in $\tilde S_j^{(n)}$.

Let $d$ be as in Theorem~\ref{thm:indgf}, and $d_j=d|_{S_j}$. Let $d_{j,n}$ be $C^\infty$ Riemannian metrics on $S_j$ of curvature greater than $-1$, also regarded as length metrics, with
\[
\mu_n=\max_j\sup_{S_j\times S_j}|d_{j,n}-d_j|\to0;
\]
they exist by~\cite[Lemmas~1.13 and~1.14]{Slutskiy18}, combined by a diagonal argument. If each $d_j$ is itself a $C^\infty$ Riemannian metric of curvature greater than $-1$, we take $d_{j,n}=d_j$. Put $d_n=(d_{j,n})_j$, a $C^\infty$ metric on $\partial_0M=\partial M_n$.

For large $n$, Labourie's theorem~\cite{Lab92}, in the form stated in~\cite[Theorem~0.1]{Schlenker06}, applies to $M_n$, which is compact and connected, has convex co-compact interior and is not a solid torus: there is a hyperbolic metric $g_n$ on $M_n$ with smooth strictly convex boundary whose induced metric $\mathrm I_{g_n}$ is $d_n$ up to an isotopy of $\partial_0M$, that is, there are isometries $\iota_n\colon(S_j,\mathrm I_{g_n})\to(S_j,d_{j,n})$ isotopic to the identity. (Smoothness refers to a smooth structure on $S_j$, which is unique up to isotopy.) We realize the approximant with index $n$ on the filling with the same index.

We use the notation of~\S\ref{sec:ccsetting} for the sequence $(M_n,g_n)$, with $\partial M$ replaced by $\partial_0M$, with $\tilde S_j^{(n)}$ and $\Pi_j^{(n)}$ in place of the covering and the group denoted there by $\tilde S_j\subset\tilde M_n$ and $\Pi_j$, and without the dual surfaces: the developing maps $\mathrm{dev}_n\colon\tilde M_n\to K_n$ and the holonomies $\mathrm{hol}_n$; the convex co-compact groups $\Gamma_n=\mathrm{hol}_n(\pi_1M_n)$; the sets $K_n$, which are $\Gamma_n$-convex, since $\partial K_n$ is smooth and strictly convex, with constants $\eps_n=\dist(\partial K_n,\CH_n)>0$ and $H_n=\max_{\partial K_n}\dist(\cdot,\CH_n)$; the homeomorphisms $F_n$; the sides $\partial_{(j)}K_n=\mathrm{dev}_n(\tilde S_j^{(n)})$, facing $\Omega_{n,j}$, with stabilizers $\Gamma_{n,j}=\mathrm{hol}_n(\Pi_j^{(n)})$; the domes $\mathcal D_{n,j}$ and the marked hyperbolic surfaces $(\partial_j\CC_n,m_{n,j})$; and the marked conformal boundaries $Y_n=(Y_{n,j})_j\in\Teich(\partial_0M)$, marked through $F_n\circ\mathrm{dev}_n$. Put $\varrho_n=\mathrm{hol}_n\circ q_n$, so that $\Gamma_n=\varrho_n(\pi_1M)$ and $\Gamma_{n,j}=\varrho_n(\Pi_j)$; in general $\varrho_n$ is not injective on $\Pi_j$. Let $I_n$ be the intrinsic metric of $\partial K_n$.

Let $\tilde\imath_n\colon\tilde S_j^{(n)}\to\tilde S_j^{(n)}$ be the lift of $\iota_n$ obtained by lifting an isotopy from the identity; it commutes with $\Pi_j^{(n)}$ and is equivariantly isotopic to the identity. Since $\mathrm{dev}_n$ is an isometric embedding of $(\tilde M_n,\tilde g_n)$, it carries the lift of $\mathrm I_{g_n}$ to the induced Riemannian metric of $\partial_{(j)}K_n$, and the corresponding length metrics to each other. So the \emph{side map}
\[
f_{n,j}=\mathrm{dev}_n\circ\tilde\imath_n^{-1}\colon(\tilde S_j^{(n)},\tilde d_{j,n})\to(\partial_{(j)}K_n,I_n)
\]
is an isometry, with $f_{n,j}(gy)=\mathrm{hol}_n(g)f_{n,j}(y)$ for $g\in\Pi_j^{(n)}$, and it descends to an isometry from $(S_j,d_{j,n})$ onto $\partial_{(j)}K_n/\Gamma_{n,j}$ with the quotient of $I_n$, which is the intrinsic metric of this boundary component of $K_n/\Gamma_n$. The \emph{lifted side map} $\hat f_{n,j}=f_{n,j}\circ p_n\colon\tilde S_j\to\partial_{(j)}K_n$ is a covering map and a local isometry from $\tilde d_{j,n}$ to $I_n$, and for $\gamma\in\Pi_j$ and $x,y\in\tilde S_j$,
\begin{equation}\label{eq:indgfside}
\begin{gathered}
\hat f_{n,j}(\gamma x)=\varrho_n(\gamma)\hat f_{n,j}(x),\\
d(\hat f_{n,j}(x),\hat f_{n,j}(y))\le I_n(\hat f_{n,j}(x),\hat f_{n,j}(y))=\tilde d_{j,n}(p_nx,p_ny)\le\tilde d_{j,n}(x,y).
\end{gathered}
\end{equation}

\subsection{Uniform compactness along the fillings}\label{sec:indgfB}
No constant in this subsection depends on $n$, on $M_n$ or on the slopes. Fix $r_0>0$ such that, for every $j$, every $d_j$-ball of radius $r_0$ lies in an open disc of $S_j$, and discard the $n$ with $\mu_n\ge r_0/16$. Lemma~\ref{lem:inddata} and its proof concern the metrics $d_j$ and $d_{j,n}$ on the surfaces $S_j$ and the coverings of $S_j$, so the lemma holds for the present data, with the constants $D_j$ and $A_j$ defined there.

\begin{lemma}\label{lem:indgfdata}
For every $n$ and $j$, every closed curve on $S_j$ of $d_{j,n}$-length less than $r_0$ is null-homotopic in $S_j$, and $4\pi(g_j-1)<\mathrm{area}(S_j,d_{j,n})\le2\pi(\cosh\diam(S_j,d_{j,n})-1)$. Moreover, $\cosh\diam(S_j,d_j)-1\ge2(g_j-1)$.
\end{lemma}

\begin{proof}
A closed curve of $d_{j,n}$-length less than $r_0$ lies in the $d_{j,n}$-ball of radius $r_0/2$ about any of its points, hence in a $d_j$-ball of radius $r_0$ (Lemma~\ref{lem:inddata}(a)), which lies in a disc; so it is null-homotopic in $S_j$. The area bounds are those of the proof of Lemma~\ref{lem:inddata}(c), with Bishop's comparison theorem applied to the ball of radius $\diam(S_j,d_{j,n})$ about a point. Letting $n\to\infty$ in $4\pi(g_j-1)<2\pi(\cosh\diam(S_j,d_{j,n})-1)$ gives the last inequality, since $|\diam(S_j,d_{j,n})-\diam(S_j,d_j)|\le\mu_n$.
\end{proof}

Since a closed curve on $S_j$ that is compressible in $M_n$ is essential in $S_j$, Lemma~\ref{lem:indgfdata} shows that its $d_{j,n}$-length is at least $r_0$, for every $n$ and whatever the slopes.

\begin{proposition}\label{prop:indgfdist}
For every $n$ and $j$,
\begin{gather*}
\min_{\partial_{(j)}K_n}\dist(\cdot,\CH_n)\le\mathrm{arcosh}\Big(\Big(\frac{\mathrm{area}(S_j,d_{j,n})}{4\pi(g_j-1)}\Big)^{1/2}\Big),\\
\max_{\partial_{(j)}K_n}\dist(\cdot,\CH_n)-\min_{\partial_{(j)}K_n}\dist(\cdot,\CH_n)\le\diam(S_j,d_{j,n}).
\end{gather*}
Moreover, $H_n\le\max_j\Phi_{g_j}(\diam(S_j,d_{j,n}))$ for every $n$, the supremum $H=\sup_nH_n$ is finite, and $\limsup_nH_n\le H_0(d)$.
\end{proposition}

\begin{proof}
The arguments of $\mathrm{arcosh}$ are greater than $1$, by Lemma~\ref{lem:indgfdata}. The two inequalities are Proposition~\ref{prop:inddist} for the realization $(M_n,g_n)$. Its proof concerns a single realization and needs only the contraction Lemma~\ref{lem:indcontract}, the $\Gamma_n$-invariance of $\dist(\cdot,\CH_n)$, the isometry from $(S_j,d_{j,n})$ onto $\partial_{(j)}K_n/\Gamma_{n,j}$ induced by $f_{n,j}$, and the fact that the nearest-point retraction onto $\CH_n$ maps $\partial_{(j)}K_n$ into $\mathcal D_{n,j}$ and induces a homotopy equivalence of $\partial_{(j)}K_n/\Gamma_{n,j}$ onto $\partial_j\CC_n$ (Corollary~\ref{cor:cctopology}(a) and Lemma~\ref{lem:domes}(c)), a closed hyperbolic surface of area $4\pi(g_j-1)$. The bound on $H_n$ follows from Lemma~\ref{lem:indgfdata}, and the last statement from $\diam(S_j,d_{j,n})\to\diam(S_j,d_j)$ and the continuity of $\Phi_{g_j}$.
\end{proof}

\begin{lemma}\label{lem:indgfPc}
Let $s_{\mathrm I}>0$ be the constant $1/\cosh\tau_c$ of~\S\ref{sec:indPc}, with $L_c$ replaced by $r_0$, $A_0=\max_jA_j$, and $H$ as in Proposition~\ref{prop:indgfdist}; it depends only on $H$, $A_0$ and $r_0$. For every $n$ and $j$, every closed geodesic of $(\partial_j\CC_n,m_{n,j})$ with trivial deck class has length at least $s_{\mathrm I}$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:indPc} and its proof apply to the realization $(M_n,g_n)$, for each $n$, with $L_c$ replaced by $r_0$, the covering $\tilde S_j$ by $\tilde S_j^{(n)}$, and compressibility in $M$ by compressibility in $M_n$. Indeed, by Lemma~\ref{lem:indgfdata}, since compressible curves are essential in $S_j$, the closed curves on $S_j$ that are compressible in $M_n$ have $d_{j,n}$-length at least $r_0>r_0/2$, which is the hypothesis of Lemma~\ref{lem:indPc} in this setting. The other inputs of that proof hold here: the bound $K_n\subset N_H(\CH_n)$ (Proposition~\ref{prop:indgfdist}); $\eps_n>0$ and the smoothness of $\partial K_n$; the bound $\mathrm{area}(\partial_{(j)}K_n/\Gamma_{n,j})\le A_0$, which holds since $f_{n,j}$ induces an isometry from $(S_j,d_{j,n})$ onto this quotient (Lemma~\ref{lem:inddata}(c)); and the deck-class principle, here in $M_n$. If $S_j$ is incompressible in $M_n$, then $\mathcal D_{n,j}$ is simply connected and the statement is vacuous.
\end{proof}

\begin{proposition}\label{prop:indgfconf}
\begin{enumerate}[label=(\alph*)]
\item For every $n$, $j$ and every free homotopy class $\gamma$ of closed curves on $S_j$, $\ell_{m_{n,j}}(\gamma)\le L_{d_{j,n}}(\gamma)\le L_{d_j}(\gamma)+o(1)$, where $\ell_{m_{n,j}}(\gamma)$ is the length of the closed geodesic of $\partial_j\CC_n$ in the class corresponding to $\gamma$ under the marking of $\partial_j\CC_n$.
\item The marked conformal boundaries $Y_n$ lie in a compact subset of $\Teich(\partial_0M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The nearest-point retraction $q$ onto $\CH_n$ is $1$-Lipschitz (Lemma~\ref{lem:indcontract}) and $\Gamma_{n,j}$-equivariant, it maps $\partial_{(j)}K_n$ into $\mathcal D_{n,j}$, and composed with the identification of $S_j$ with $\partial_{(j)}K_n/\Gamma_{n,j}$ through $\mathrm{dev}_n$ it induces the marking of $\partial_j\CC_n$ (\S\ref{sec:ccsetting}, Lemma~\ref{lem:domes}(c)); the identification through $f_{n,j}$ differs from this one by the isotopy $\iota_n$. In the double case, the length of a curve in $\mathcal D_{n,j}$ is that of its image under $\varpi_{n,j}$ (Lemma~\ref{lem:domes}(b)). So a closed curve in $\gamma$ of $d_{j,n}$-length at most $L_{d_{j,n}}(\gamma)+\eta$ is mapped to a closed curve of at most this length in the corresponding class of $\partial_j\CC_n$. Lemma~\ref{lem:inddata}(d) gives the second inequality.

(b) We argue as for Proposition~\ref{prop:ccB}, using Lemma~\ref{lem:indgfPc} (with the constant $s_{\mathrm I}$) where that proof uses Lemma~\ref{lem:Pc} (with $s_c$), and~(a) where it uses Lemma~\ref{lem:ccR}(c). Its constants depend only on $s_{\mathrm I}$.
\end{proof}

\subsection{Strong convergence and the kernel coverings}\label{sec:indgfstrong}
By Proposition~\ref{prop:indgfconf}(b), after passing to a subsequence, $Y_n\to Y_\infty$ in $\Teich(\partial_0M)$. Let $\zeta$ be the geometrically finite structure on $(M,T)$ of~\S\ref{sec:gfstrong}, with marked conformal boundary $Y_\infty$, and let $\varrho_\infty$, $\Gamma_\infty$, $\Lambda_\infty$, $\Omega_\infty$, $\CH_\infty$, $h^\zeta$ and $\Omega^\zeta_j$ be as there. By~\S\ref{sec:gfstrong}, $\Omega^\zeta_j/\varrho_\infty(\Pi_j)\cong S_j$, so the group $\varrho_\infty(\Pi_j)$ is non-elementary (Lemma~\ref{lem:ccdual}(c)), and $\Omega^\zeta_j$ is simply connected if and only if $S_j$ is incompressible in $M$. As in~\S\S\ref{sec:gfstrong}--\ref{sec:gflimit}, $\varrho_\infty$ is faithful, $\Gamma_\infty$ is torsion-free and geometrically finite, its parabolic elements are exactly the conjugates of the nontrivial elements of the rank-two groups $\varrho_\infty(\pi_1T_i)$, $\Omega_\infty/\Gamma_\infty\cong\partial_0M$ is compact, and the results of~\S\ref{sec:ccsets} hold for $\Gamma_\infty$.

\begin{proposition}\label{prop:indgfstrong}
After conjugating each $\varrho_n$ by some $A_n\in\PSL$, replacing $\mathrm{dev}_n$, $K_n$, $F_n$, $f_{n,j}$, $\hat f_{n,j}$, $\Omega_{n,j}$ and $\mathcal D_{n,j}$ accordingly, and passing to a subsequence:
\begin{enumerate}[label=(\alph*)]
\item $\varrho_n\to\varrho_\infty$ algebraically;
\item $\Gamma_n\to\Gamma_\infty$ geometrically;
\item $\Lambda_n\to\Lambda_\infty$ in the Hausdorff topology, and $\CH_n\to\CH_\infty$ on compact subsets of $\Hy^3$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof of Proposition~\ref{prop:strong} applies, since the marked conformal boundary of $\mathrm{hol}_n$ through the homeomorphism $(F_n\circ\mathrm{dev}_n)/\pi_1M_n$ of Corollary~\ref{cor:cctopology}(c), which exists since $K_n$ is $\Gamma_n$-convex, is $Y_n$, and $Y_n\to Y_\infty$.
\end{proof}

All statements below are along the subsequence of Proposition~\ref{prop:indgfstrong}, or along further subsequences, and for large $n$.

\begin{lemma}\label{lem:indgfsurv}
For every finite set $F\subset\pi_1M\setminus\{1\}$, $\varrho_n(g)\ne1$ and $q_n(g)\ne1$ for all $g\in F$ and all large $n$.
\end{lemma}

\begin{proof}
For $g\in F$, $\varrho_n(g)\to\varrho_\infty(g)\ne1$, since $\varrho_\infty$ is faithful, and $\varrho_n=\mathrm{hol}_n\circ q_n$.
\end{proof}

\begin{corollary}\label{cor:indgfkernel}
\begin{enumerate}[label=(\alph*)]
\item For every compact set $C\subset\tilde S_j$, $p_n$ is injective on $C$ for all large $n$.
\item For $x,y\in\tilde S_j$ and all large $n$, $\tilde d_{j,n}(p_nx,p_ny)=\tilde d_{j,n}(x,y)$; in particular, $\tilde d_{j,n}(p_nx,p_ny)\to\tilde d_j(x,y)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The set $G_C=\{\gamma\in\Pi_j:\gamma C\cap C\ne\emptyset\}$ is finite, since $\Pi_j$ acts properly discontinuously on $\tilde S_j$, and by Lemma~\ref{lem:indgfsurv}, $q_n(\gamma)\ne1$ for $\gamma\in G_C\setminus\{1\}$ and large $n$. If $x,y\in C$ and $p_n(x)=p_n(y)$, then $y=\gamma x$ with $\gamma$ in the deck group $\ker(q_n|_{\Pi_j})$ of $p_n$; so $\gamma\in G_C$ and $q_n(\gamma)=1$, hence $\gamma=1$.

(b) Put $\ell_0=\tilde d_j(x,y)$ and $C=\bar B_{\tilde d_j}(x,\ell_0+3)$, which is compact, since $\tilde d_j$ is the lift of a length metric on a compact surface. Let $n$ be so large that $p_n$ is injective on $C$, that $\tilde d_{j,n}(x,y)\le\ell_0+1$, and that the comparison of Lemma~\ref{lem:inddata}(b) adds at most $1$ to distances at most $\ell_0+1$. Since $(\tilde S_j^{(n)},\tilde d_{j,n})$ is a complete locally compact length space, there is a shortest path from $p_nx$ to $p_ny$, of length $\tilde d_{j,n}(p_nx,p_ny)\le\tilde d_{j,n}(x,y)\le\ell_0+1$. Its lift through $p_n$ from $x$ has the same length and ends at a point $y'$ with $p_n(y')=p_n(y)$, so $\tilde d_j(x,y')\le\ell_0+2$ and $y,y'\in C$. Hence $y'=y$, and $\tilde d_{j,n}(x,y)\le\tilde d_{j,n}(p_nx,p_ny)$. The last assertion follows from Lemma~\ref{lem:inddata}(b).
\end{proof}

\subsection{The limit convex set}\label{sec:indgflimit}
Convergence on compact sets of closed subsets of $\Hy^3$ is as in~\S\ref{sec:indalex}.

\begin{lemma}\label{lem:indgfnondeg}
After passing to a further subsequence, $K_n\to K_\infty$ on compact sets, where $K_\infty$ is a $\Gamma_\infty$-invariant closed convex set with $\CH_\infty\subset K_\infty\subset N_{H_0(d)}(\CH_\infty)$. Moreover, $\Lambda_\infty$ lies in no round circle, and $\mathrm{int}\,K_\infty\supset\mathrm{int}\,\CH_\infty\ne\emptyset$.
\end{lemma}

\begin{proof}
By Blaschke selection a subsequence of $(K_n)$ converges to a closed set $K_\infty$, which is convex, since limits of segments in $K_n$ are segments in $K_\infty$. Every point of $\CH_\infty$ is a limit of points of $\CH_n\subset K_n$ (Proposition~\ref{prop:indgfstrong}(c)), so $\CH_\infty\subset K_\infty$. If $x=\lim x_n$ with $x_n\in K_n$ and $\gamma\in\pi_1M$, then $\varrho_\infty(\gamma)x=\lim\varrho_n(\gamma)x_n\in K_\infty$ by Proposition~\ref{prop:indgfstrong}(a), so $K_\infty$ is $\Gamma_\infty$-invariant. For such $x$, choose $y_n\in\CH_n$ with $d(x_n,y_n)\le H_n$, which is possible since $K_n$ is $\Gamma_n$-convex with constant $H_n$. A subsequential limit $y$ of $(y_n)$ lies in $\CH_\infty$, because $\Lambda_n\to\Lambda_\infty$ and the convex hull is continuous for the Hausdorff distance in the Klein model, and $d(x,y)\le\limsup_nH_n\le H_0(d)$ by Proposition~\ref{prop:indgfdist}.

Suppose that $\Lambda_\infty$ lies in a round circle $\partial_\infty P$, where $P$ is a plane. Since $\Lambda_\infty$ is infinite, it determines the circle, so $\Gamma_\infty$ preserves $P$. Its subgroup $\Gamma^+$ of index at most two preserving the sides of $P$ is isomorphic, by restriction to $P$, to a discrete torsion-free subgroup of $\mathrm{PSL}_2(\R)$, since an orientation-preserving isometry of $\Hy^3$ preserving $P$ and its sides and fixing $P$ pointwise is the identity. But $\Gamma^+\cap\varrho_\infty(\pi_1T_1)$ has index at most two in $\varrho_\infty(\pi_1T_1)\cong\mathbb Z^2$, so it is isomorphic to $\mathbb Z^2$, while discrete torsion-free abelian subgroups of $\mathrm{PSL}_2(\R)$ are cyclic. Hence $\Lambda_\infty$ contains four points not on a common circle. They span an ideal tetrahedron with nonempty interior contained in $\CH_\infty$, so $\mathrm{int}\,K_\infty\supset\mathrm{int}\,\CH_\infty\ne\emptyset$.
\end{proof}

In particular, the domes of the components of $\Omega_\infty$ are embedded in $\Hy^3$, and they are the components of $\partial\CH_\infty$ (Lemma~\ref{lem:domes}(d)). Lemma~\ref{lem:indsides}, which describes the sides of convex sets whose boundary may touch the convex hull, applies to $\Gamma_\infty$ and $K_\infty$, with $H'=H_0(d)$, by Lemma~\ref{lem:indgfnondeg}.

\begin{lemma}\label{lem:indgfcusps}
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\Lambda_\infty$ be a parabolic fixed point, normalized to $p=\infty$ in the upper half-space model, with coordinates $(x,t)$. Then $\CH_\infty\supset\{t\ge t_p\}$ for some $t_p$, the open horoball $\{t>t_p\}$ lies in $\mathrm{int}\,K_\infty$, and $\partial K_\infty\subset\{t\le t_p\}$.
\item $\partial K_\infty/\Gamma_\infty$ is compact, and $Q_\infty=K_\infty/\Gamma_\infty$ is the union of a compact set and finitely many cusp regions $B/\Stab_{\Gamma_\infty}(B)\cong T^2\times(0,\infty)$, one for each cusp of $N_\infty=\Hy^3/\Gamma_\infty$, where $B\subset\mathrm{int}\,K_\infty$ is an open horoball. In particular, the ends of $Q_\infty$ are its cusps.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The argument by ideal tetrahedra in~\S\ref{sec:gflimit} that gives $\CH_\infty\supset\{t\ge t_0\}$ depends on the limit set alone; so $\CH_\infty\supset\{t\ge t_p\}$ for some $t_p$. The open set $\{t>t_p\}$ lies in $\mathrm{int}\,\CH_\infty\subset\mathrm{int}\,K_\infty$, so it misses $\partial K_\infty$.

(b) Compactness of $\partial K_\infty/\Gamma_\infty$ is Lemma~\ref{lem:indsides}(e). By geometric finiteness~\cite{Marden74}, there are finitely many $\Gamma_\infty$-orbits of parabolic fixed points, and the convex core minus disjoint open horoball neighbourhoods of the cusps is compact. Put $H_0=H_0(d)$. For each orbit choose a representative $p$, normalized as in~(a), and $s_p>0$ so large that the horoballs $B_p=\{t>s_pe^{-H_0}\}$ and their $\Gamma_\infty$-translates are pairwise disjoint, $B_p$ is precisely invariant under $\Stab_{\Gamma_\infty}(p)$, and $s_pe^{-H_0}\ge t_p$. Let $C_0$ be the convex core minus the images of the horoballs $\{t>s_p\}$; it is compact. Let $x\in K_\infty$ lie in no translate of any $B_p$, and choose $y\in\CH_\infty$ with $d(x,y)\le H_0$ (Lemma~\ref{lem:indgfnondeg}). For every $\gamma\in\Gamma_\infty$ and every representative $p$, in the normalization at $p$ we have $|\log t(\gamma x)-\log t(\gamma y)|\le d(\gamma x,\gamma y)\le H_0$, so $t(\gamma y)\le t(\gamma x)e^{H_0}\le s_p$. Hence the image of $y$ lies in $C_0$, and $Q_\infty$ minus the cusp regions $B_p/\Stab_{\Gamma_\infty}(p)$ lies in the compact set $N_{H_0}(C_0)$. By~(a), $B_p\subset\{t>t_p\}\subset\mathrm{int}\,K_\infty$.
\end{proof}

\subsection{Side maps, labels and the identification of the limit}\label{sec:indgfident}
Let $I_\infty$ be the intrinsic metric of $\partial K_\infty$.

\begin{lemma}\label{lem:indgfsidemaps}
\begin{enumerate}[label=(\alph*)]
\item For each $j$, the points $x_{n,j}=\hat f_{n,j}(\tilde b_j)$ lie in a compact subset of $\Hy^3$.
\item After passing to a further subsequence, $\hat f_{n,j}\to f_j$ uniformly on compact subsets of $\tilde S_j$, for every $j$. The map $f_j\colon(\tilde S_j,\tilde d_j)\to\Hy^3$ is $1$-Lipschitz and $\varrho_\infty|_{\Pi_j}$-equivariant, and $f_j(\tilde S_j)\subset\partial K_\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\gamma_1,\dots,\gamma_t$ generate $\Pi_j$. By~\eqref{eq:indgfside} and Lemma~\ref{lem:inddata}(b), $d(x_{n,j},\varrho_n(\gamma_i)x_{n,j})\le\tilde d_{j,n}(\tilde b_j,\gamma_i\tilde b_j)\le\tilde d_j(\tilde b_j,\gamma_i\tilde b_j)+1$ for large $n$. If $x_{n,j}\to\xi\in\partial\Hy^3$ along a subsequence, then $\varrho_n(\gamma_i)x_{n,j}\to\xi$ as well, since the hyperbolic distances are bounded; as $\varrho_n(\gamma_i)\to\varrho_\infty(\gamma_i)$ uniformly on $\bar B^3$, $\varrho_\infty(\gamma_i)\xi=\xi$ for all $i$. Then $\varrho_\infty(\Pi_j)$ fixes a point of the sphere and is elementary, which contradicts~\S\ref{sec:indgfstrong}.

(b) By~\eqref{eq:indgfside} and Lemma~\ref{lem:inddata}(b), $d(\hat f_{n,j}(x),\hat f_{n,j}(y))\le\tilde d_{j,n}(x,y)\le\tilde d_j(x,y)+o(1)$, uniformly on compact sets. With~(a), the Arzel\`a--Ascoli theorem for asymptotically equicontinuous sequences and a diagonal argument over an exhaustion of $\tilde S_j$ and over $j$ give the convergence, and the limit is $1$-Lipschitz. Equivariance passes to the limit by~\eqref{eq:indgfside} and Proposition~\ref{prop:indgfstrong}(a). Points of $f_j(\tilde S_j)$ are limits of points of $\partial K_n$, so they lie in $\partial K_\infty$ by Lemma~\ref{lem:indconv}(b), since $\mathrm{int}\,K_\infty\ne\emptyset$.
\end{proof}

Let $\pi_{n,j}$ be the tangent plane of the smooth surface $\partial K_n$ at $x_{n,j}$, oriented so that its open half-space $U_{\pi_{n,j}}$ misses $K_n$. Oriented planes meeting a fixed compact set form a compact set, so by Lemma~\ref{lem:indgfsidemaps}(a), after passing to a subsequence, $\pi_{n,j}\to\pi^\circ_j$. The plane $\pi^\circ_j$ supports $K_\infty$ at $x_j=f_j(\tilde b_j)$: it contains $x_j$, and a point of $K_\infty\cap U_{\pi^\circ_j}$ would be a limit of points $y_n\in K_n$, which would lie in $U_{\pi_{n,j}}$ for large $n$. Let $\Omega_{\infty,j}$ be the component of $\Omega_\infty$ faced by $\pi^\circ_j$; by Lemma~\ref{lem:indsides}(a), it depends only on $x_j$. Put $\partial_{(j)}K_\infty=\partial_{\Omega_{\infty,j}}K_\infty$, which contains $x_j$, and $\Gamma_{\infty,j}=\varrho_\infty(\Pi_j)$.

\begin{lemma}\label{lem:indgflabels}
\begin{enumerate}[label=(\alph*)]
\item Every compact subset of $\Omega_{\infty,j}$ lies in $\Omega_{n,j}$ for all large $n$.
\item $f_j(\tilde S_j)\subset\partial_{(j)}K_\infty$, and every supporting plane of $K_\infty$ at a point of $f_j(\tilde S_j)$ faces $\Omega_{\infty,j}$.
\item $\Gamma_{\infty,j}\subset\Stab_{\Gamma_\infty}(\Omega_{\infty,j})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The plane $\pi_{n,j}$ supports $K_n$ at a point of $\partial_{(j)}K_n$, so the open disc $\partial_\infty U_{\pi_{n,j}}$ lies in $\Omega_{n,j}$, by Lemma~\ref{lem:sides}(a),(c). With $\pi_{n,j}$ and $\pi^\circ_j$ in place of $\pi^\circ_{n,j}$ and $\pi^\circ_{\infty,j}$, the proof of Lemma~\ref{lem:gflabels}(a) applies, with Proposition~\ref{prop:indgfstrong}(c) for the convergence of the limit sets.

(b) The set $f_j(\tilde S_j)$ is connected, lies in $\partial K_\infty$ and contains $x_j\in\partial_{(j)}K_\infty$, and the sets $\partial_\alpha K_\infty$ are the components of $\partial K_\infty$ (Lemma~\ref{lem:indsides}(c)); so $f_j(\tilde S_j)\subset\partial_{(j)}K_\infty$. The second statement is Lemma~\ref{lem:indsides}(a).

(c) For $\gamma\in\Pi_j$, $\varrho_\infty(\gamma)x_j=f_j(\gamma\tilde b_j)$ lies in $\partial_{(j)}K_\infty$ by~(b), and in $\varrho_\infty(\gamma)\partial_{(j)}K_\infty=\partial_{\varrho_\infty(\gamma)\Omega_{\infty,j}}K_\infty$ by Lemma~\ref{lem:indsides}(d). These sets are disjoint unless $\varrho_\infty(\gamma)\Omega_{\infty,j}=\Omega_{\infty,j}$.
\end{proof}

The identification of the sides needs an upper bound for intrinsic distances at finite stage, without an a priori bound.

\begin{lemma}\label{lem:indgfintrinsic}
Let $C_n\to C$ be closed convex subsets of $\Hy^3$ converging on compact sets, with $\mathrm{int}\,C\ne\emptyset$, and let $I_{C_n}$, $I_C$ be the intrinsic metrics of $\partial C_n$, $\partial C$.
\begin{enumerate}[label=(\alph*)]
\item Every $z\in\partial C$ has a neighbourhood in $\partial C$ on which $I_C\le L_z\,d$ for some $L_z<\infty$. In particular, points of one component of $\partial C$ are at finite $I_C$-distance, and $I_C$ induces the topology of $\partial C$.
\item Let $X,Y$ lie in one component of $\partial C$, and let $X_n,Y_n\in\partial C_n$ converge to $X,Y$. Then, for all large $n$, $X_n$ and $Y_n$ lie in one component of $\partial C_n$, and $I_{C_n}(X_n,Y_n)\to I_C(X,Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $z\in\partial C$. The set $C_z=C\cap\bar B(z,2)$ is a compact convex set with nonempty interior, since $z$ lies in the closure of $\mathrm{int}\,C$. By Lemma~\ref{lem:indconv}(d), applied to the constant sequence $C_z$, there is $L_z\ge1$ with $d_{\partial C_z}\le L_z\,d$ on $\partial C_z$. Let $Z,Z'\in\partial C\cap B(z,1/(4L_z))$. They lie in $\partial C_z$, and a $d_{\partial C_z}$-shortest path between them has length at most $1/2$, so it stays in $B(z,1)$, where $\partial C_z$ coincides with $\partial C$; hence $I_C(Z,Z')\le L_z\,d(Z,Z')$. Consequently, for $X$ in a component $\Sigma$ of $\partial C$, the set of points of $\Sigma$ at finite $I_C$-distance from $X$ and its complement in $\Sigma$ are open, so the first set is $\Sigma$; and since $d\le I_C$, the metric $I_C$ induces the topology of $\partial C$.

(b) Put $\ell=I_C(X,Y)$, finite by~(a), $\hat B=\bar B(X,\ell+4)$, $D=C\cap\hat B$ and $D_n=C_n\cap\hat B$. Since $X$ lies in the closure of $\mathrm{int}\,C$ and in $\mathrm{int}\,\hat B$, Lemma~\ref{lem:indconv}(a),(c) shows that $D_n\to D$ in the Hausdorff distance, and that $D$ and, for large $n$, $D_n$ have nonempty interior. For large $n$, $d(X_n,X)<1$ and $d(Y_n,Y)<1$, so $X_n,Y_n\in\partial C_n\cap B(X,\ell+1)\subset\partial D_n$, and Proposition~\ref{prop:alexcont} gives $d_{\partial D_n}(X_n,Y_n)\to d_{\partial D}(X,Y)$. A path in $\partial C$ from $X$ to $Y$ of length less than $\ell+\eta$, with $\eta<1$, stays in $B(X,\ell+1)\subset\mathrm{int}\,\hat B$, where $\partial D$ coincides with $\partial C$; so $d_{\partial D}(X,Y)\le\ell$. Hence, for large $n$, there is a path in $\partial D_n$ from $X_n$ to $Y_n$ of length less than $\ell+1$. It stays in $B(X_n,\ell+1)\subset B(X,\ell+2)\subset\mathrm{int}\,\hat B$, where $\partial D_n$ coincides with $\partial C_n$, so it is a path in $\partial C_n$. Thus $X_n$ and $Y_n$ lie in one component of $\partial C_n$, and $I_{C_n}(X_n,Y_n)<\ell+1$ for large $n$. Corollary~\ref{cor:alexlocal} now gives $I_{C_n}(X_n,Y_n)\to I_C(X,Y)$.
\end{proof}

\begin{lemma}\label{lem:indgfstab}
$\Stab_{\Gamma_\infty}(\Omega_{\infty,j})=\Gamma_{\infty,j}$.
\end{lemma}

\begin{proof}
One inclusion is Lemma~\ref{lem:indgflabels}(c). Let $g=\varrho_\infty(\gamma)$, with $\gamma\in\pi_1M$, stabilize $\Omega_{\infty,j}$. Pick $z\in\Omega_{\infty,j}$ and a closed disc $E\subset\Omega_{\infty,j}$ around $gz$. By Lemma~\ref{lem:indgflabels}(a), $\{z\}\cup E\subset\Omega_{n,j}$ for large $n$, and $\varrho_n(\gamma)z\to gz$, so $\varrho_n(\gamma)z\in E$ for large $n$. Since $\Gamma_n$ permutes the components of $\Omega_n$, $\varrho_n(\gamma)\in\Gamma_{n,j}=\mathrm{hol}_n(\Pi_j^{(n)})$, and $q_n(\gamma)\in\Pi_j^{(n)}$, as $\mathrm{hol}_n$ is faithful.

Put $X_n=x_{n,j}=f_{n,j}(p_n\tilde b_j)$ and $X'_n=\varrho_n(\gamma)X_n$. Since $q_n(\gamma)\in\Pi_j^{(n)}$ acts on $\tilde S_j^{(n)}$ as a deck transformation, $X'_n=f_{n,j}(q_n(\gamma)p_n\tilde b_j)\in\partial_{(j)}K_n$. Now $X_n\to x_j$ and $X'_n\to gx_j$, and both limits lie in $\partial_{(j)}K_\infty$, since $g\,\partial_{(j)}K_\infty=\partial_{g\Omega_{\infty,j}}K_\infty=\partial_{(j)}K_\infty$ (Lemma~\ref{lem:indsides}(d)). By Lemma~\ref{lem:indgfintrinsic}(b), $I_n(X_n,X'_n)\to I_\infty(x_j,gx_j)<\infty$, so $I_n(X_n,X'_n)\le C$ for large $n$. As $f_{n,j}$ is an isometry onto $(\partial_{(j)}K_n,I_n)$, $\tilde d_{j,n}(p_n\tilde b_j,q_n(\gamma)p_n\tilde b_j)\le C$.

Since $(\tilde S_j^{(n)},\tilde d_{j,n})$ is a complete locally compact length space, there is a path of length at most $C$ from $p_n\tilde b_j$ to $q_n(\gamma)p_n\tilde b_j$. Its lift through $p_n$ from $\tilde b_j$ has the same length, and it ends at a point $y_n$ with $p_n(y_n)=q_n(\gamma)p_n\tilde b_j$, which lies over the image of $\tilde b_j$ in $S_j$; so $y_n=\gamma'_n\tilde b_j$ for a unique $\gamma'_n\in\Pi_j$. Then $q_n(\gamma'_n)p_n\tilde b_j=p_n(y_n)=q_n(\gamma)p_n\tilde b_j$, and $q_n(\gamma'_n)=q_n(\gamma)$, since $\Pi_j^{(n)}$ acts freely. By Lemma~\ref{lem:inddata}(b), $\tilde d_j(\tilde b_j,\gamma'_n\tilde b_j)\le C+1$ for large $n$. As $\Pi_j$ acts properly on $\tilde S_j$, the $\gamma'_n$ lie in a finite set, and $\gamma'_n=\gamma'$ along a subsequence. Then $\varrho_n(\gamma)=\varrho_n(\gamma')$ for infinitely many $n$, so $\varrho_\infty(\gamma)=\varrho_\infty(\gamma')$, and $\gamma=\gamma'\in\Pi_j$, since $\varrho_\infty$ is faithful.
\end{proof}

\begin{lemma}\label{lem:indgfmatch}
For every $j$, $\Omega_{\infty,j}=\Omega^\zeta_j$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:gfmatch} applies, with Lemma~\ref{lem:indgfstab} in place of Lemma~\ref{lem:gfstab}: $G=\varrho_\infty(\Pi_j)$ is finitely generated and is the stabilizer of $\Omega^\zeta_j$ and of $\Omega_{\infty,j}$, both quotients by $G$ are compact (\S\ref{sec:indgfstrong} and Lemma~\ref{lem:indsides}), and $\varrho_\infty(\pi_1T_1)\cong\mathbb Z^2$.
\end{proof}

\begin{corollary}\label{cor:indgfcomp}
\begin{enumerate}[label=(\alph*)]
\item $\tilde h^\zeta|_{\tilde S_j}$ is a $\varrho_\infty|_{\Pi_j}$-equivariant homeomorphism from $\tilde S_j$ onto $\Omega_{\infty,j}$, and $\Omega_{\infty,j}$ is simply connected if and only if $S_j$ is incompressible in $M$.
\item The components $\Omega_{\infty,1},\dots,\Omega_{\infty,r}$ lie in distinct $\Gamma_\infty$-orbits, and every component of $\Omega_\infty$ is a $\Gamma_\infty$-translate of exactly one of them.
\item Every component of $\partial K_\infty$ is a $\Gamma_\infty$-translate of exactly one $\partial_{(j)}K_\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
Parts (a) and (b) follow from Lemma~\ref{lem:indgfmatch} and the properties of the components $\Omega^\zeta_j$ stated in~\S\ref{sec:indgfstrong}. Part (c) follows from (b) and Lemma~\ref{lem:indsides}(c),(d).
\end{proof}

\begin{proposition}\label{prop:indgfident}
For each $j$, $f_j$ is an isometry from $(\tilde S_j,\tilde d_j)$ onto $(\partial_{(j)}K_\infty,I_\infty)$, and it descends to an isometry $\psi_j$ from $(S_j,d_j)$ onto the boundary component $\partial_{(j)}K_\infty/\Gamma_{\infty,j}$ of $Q_\infty$ with its intrinsic metric.
\end{proposition}

\begin{proof}
We follow the proof of Proposition~\ref{prop:indident}. For $x,y\in\tilde S_j$, \eqref{eq:indgfside} and Corollary~\ref{cor:indgfkernel}(b) give $I_n(\hat f_{n,j}(x),\hat f_{n,j}(y))=\tilde d_{j,n}(p_nx,p_ny)\to\tilde d_j(x,y)$, while $\hat f_{n,j}(x)\to f_j(x)$ and $\hat f_{n,j}(y)\to f_j(y)$ (Lemma~\ref{lem:indgfsidemaps}(b)). These distances are bounded, so Corollary~\ref{cor:alexlocal}, which applies since $\mathrm{int}\,K_\infty\ne\emptyset$, gives $I_\infty(f_j(x),f_j(y))=\tilde d_j(x,y)$. By Lemma~\ref{lem:indgflabels}(b), $f_j$ maps $\tilde S_j$ into $\partial_{(j)}K_\infty$, a connected open subset of the boundary of the convex body $K_\infty$ (Lemma~\ref{lem:indsides}(c)), hence a topological surface without boundary, whose topology is induced by $I_\infty$ (Lemma~\ref{lem:indgfintrinsic}(a)). The map $f_j$ is continuous and injective on the surface $\tilde S_j$, so its image is open, by invariance of domain; the image is complete, hence closed, because $(\tilde S_j,\tilde d_j)$ is complete. So $f_j$ is onto. By Lemmas~\ref{lem:indsides}(d) and~\ref{lem:indgfstab}, $\Stab_{\Gamma_\infty}(\partial_{(j)}K_\infty)=\Gamma_{\infty,j}=\varrho_\infty(\Pi_j)$, and $\varrho_\infty$ is injective. Since $f_j$ is $\varrho_\infty|_{\Pi_j}$-equivariant and $\Pi_j$ is the deck group of $\tilde S_j\to S_j$, $f_j$ induces a bijection $\psi_j\colon S_j\to\partial_{(j)}K_\infty/\Gamma_{\infty,j}$, and for $u,v\in S_j$ with lifts $\tilde u,\tilde v$,
\[
\bar I_\infty(\psi_j(u),\psi_j(v))=\inf_{\gamma\in\Pi_j}I_\infty(f_j(\tilde u),\varrho_\infty(\gamma)f_j(\tilde v))=\inf_{\gamma\in\Pi_j}\tilde d_j(\tilde u,\gamma\tilde v)=d_j(u,v),
\]
where $\bar I_\infty$ is the quotient metric of $I_\infty$, which is the intrinsic metric of the boundary component, since the covering preserves lengths of curves.
\end{proof}

\begin{proposition}\label{prop:indgfcore}
For each $j$ the following are equivalent: $\partial_{(j)}K_\infty\subset\CH_\infty$; $\partial_{(j)}K_\infty=\Dome(\Omega_{\infty,j})$; $d_j$ is hyperbolic.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:indgfnondeg}, $\Lambda_\infty$ lies in no round circle, so Proposition~\ref{prop:indside}(a) applies to $\Gamma_\infty$, $K_\infty$ and the component $\Omega_{\infty,j}$, whose stabilizer is $\Gamma_{\infty,j}$ (Lemma~\ref{lem:indgfstab}); and $(\partial_{(j)}K_\infty,I_\infty)/\Gamma_{\infty,j}$ is isometric to $(S_j,d_j)$ by Proposition~\ref{prop:indgfident}.
\end{proof}

\subsection{Topology relative to the cusps}\label{sec:indgftop}
A side of $K_\infty$ may touch $\CH_\infty$ (Proposition~\ref{prop:indgfcore}), so $K_\infty$ need not be $\Gamma_\infty$-convex, and Corollary~\ref{cor:cctopology}(c) does not apply to it directly. As in the proof of Theorem~\ref{thm:indcc}, we pass through the $\Gamma_\infty$-convex set $N_1(K_\infty)$.
From now on $K'=N_1(K_\infty)$, a $\Gamma_\infty$-convex set (Lemma~\ref{lem:indsides}), $R\colon K'\to K_\infty$ is the nearest-point retraction, $F_{K'}\colon K'\to\Hy^3\cup\Omega_\infty$ is the homeomorphism of Corollary~\ref{cor:cctopology}(c) for $K'$, and $p_W$ and $\tilde\Psi$ are given by Lemma~\ref{lem:indtop} for $\Gamma_\infty$ and $K_\infty$.

\begin{proposition}\label{prop:indgfh0}
The map $\tilde h_0=\tilde\Psi\circ F_{K'}^{-1}\circ\tilde h^\zeta\colon\tilde M^\circ\to K_\infty$ is a $\varrho_\infty$-equivariant, orientation-preserving homeomorphism with $\tilde h_0(\tilde S_j)=\partial_{(j)}K_\infty$ for every $j$. It descends to a homeomorphism $h_0\colon M^\circ\to Q_\infty$ inducing $\varrho_\infty$, which carries the end of $M^\circ$ at each $T_i$ onto the cusp of $Q_\infty$ corresponding to $\varrho_\infty(\pi_1T_i)$.
\end{proposition}

\begin{proof}
Each factor is an equivariant, orientation-preserving homeomorphism: $\tilde h^\zeta$ by~\S\ref{sec:gfstrong}, $F_{K'}^{-1}$ by Corollary~\ref{cor:cctopology}(c), and $\tilde\Psi$ by Lemma~\ref{lem:indtop}(b). By Corollary~\ref{cor:indgfcomp}(a), Corollary~\ref{cor:cctopology}(c) and Lemma~\ref{lem:indtop}(b), the factors map $\tilde S_j$ to $\Omega_{\infty,j}$, then to $\partial_{\Omega_{\infty,j}}K'$, then to $\partial_{(j)}K_\infty$. The ends of $M^\circ$ are the ends at the $T_i$, and the ends of $Q_\infty$ are its cusps (Lemma~\ref{lem:indgfcusps}(b)). A neighbourhood of the end at $T_i$ is mapped into a cusp region $B/\Stab_{\Gamma_\infty}(B)$; on fundamental groups, up to conjugacy, this gives $\varrho_\infty(\pi_1T_i)\subset\Stab_{\Gamma_\infty}(B)$, and both groups are maximal parabolic subgroups, so the cusp is that of $\varrho_\infty(\pi_1T_i)$.
\end{proof}

\subsection{The marking by isotopy}\label{sec:indgfmark}
For compressible $S_j$ the difficulty of~\S\ref{sec:indmark} recurs: equivariance does not determine the isotopy class, and, unlike in Lemma~\ref{lem:ccmark}, there is no quasiconformal conjugacy. We therefore compare the two markings of the conformal boundary in Teichm\"uller space. The maps $F_n\circ\hat f_{n,j}$ need not converge at points of $\partial K_\infty\cap\CH_\infty$, where the normal cone of $\CH_\infty$ may be more than a ray, so we use maps in the opposite direction, from $\Omega_{n,j}$ to $\tilde S_j^{(n)}$, through the $\Gamma_n$-convex sets $N_1(K_n)$. The argument applies to all components.

\begin{lemma}\label{lem:indgfnormal}
Let $\xi_n\in\Omega_n$ converge to $\xi\in\Omega_\infty$, and let $(a_n,\nu_n)$ and $(a,\nu)$ be the normal pairs of $\CH_n$ and of $\CH_\infty$ with $e(a_n,\nu_n)=\xi_n$ and $e(a,\nu)=\xi$ (Lemma~\ref{lem:normalrays}(b)). Then $(a_n,\nu_n)\to(a,\nu)$ in the unit tangent bundle of $\Hy^3$.
\end{lemma}

\begin{proof}
Work in the upper half-space model with $\xi=\infty$. Let $A_n\in\PSL$ be the identity if $\xi_n=\infty$, and $A_n(w)=w/(1-w/\xi_n)$ otherwise; then $A_n(\xi_n)=\infty$ and $A_n\to\mathrm{id}$. Put $\Lambda'_n=A_n(\Lambda_n)$ and $C_n=A_n(\CH_n)=\CH(\Lambda'_n)$; then $\Lambda'_n\to\Lambda_\infty$ in the Hausdorff topology and $C_n\to\CH_\infty$ on compact sets (Proposition~\ref{prop:indgfstrong}(c)). The characterization of Lemma~\ref{lem:normalrays}(b) is invariant under M\"obius transformations, so $(a'_n,\nu'_n)=(A_na_n,dA_n\nu_n)$ is the normal pair of $C_n$ with endpoint $\infty$. For a closed set $\Lambda'\subset\C$ with at least two points, the closed horoballs centred at $\infty$ are the sets $\{t\ge c\}$, and the largest one whose interior misses $\CH(\Lambda')$ touches it exactly at the highest points of $\CH(\Lambda')$; there is only one, since the set of highest points is a convex subset of a horosphere, which contains no geodesic segment. So $a'_n$ is the highest point of $C_n$ and $\nu'_n$ the upward vertical vector at $a'_n$, and likewise for $(a,\nu)$ and $\CH_\infty$. Since $\infty\notin\Lambda_\infty$, there is $\rho_0$ with $\Lambda'_n\subset\{|w|<\rho_0+1\}$ for large $n$; then $C_n$ lies in the closed half-space bounded by the hemisphere over $\{|w|=\rho_0+1\}$ containing this disc, so $t(a'_n)\le\rho_0+1$, and the horizontal coordinate of $a'_n$ has modulus at most $\rho_0+1$. For distinct $u,v\in\Lambda_\infty$ and $u_n,v_n\in\Lambda'_n$ converging to them, the geodesic from $u_n$ to $v_n$ lies in $C_n$ and reaches height $|u_n-v_n|/2$, so $t(a'_n)\ge|u-v|/4$ for large $n$. Hence the $a'_n$ lie in a compact subset of $\Hy^3$. A limit point $a^*$ of $(a'_n)$ lies in $\CH_\infty$; for $y\in\CH_\infty$ and $y_n\in C_n$ converging to $y$, $t(y_n)\le t(a'_n)$ gives $t(y)\le t(a^*)$, so $a^*=a$. Hence $(a'_n,\nu'_n)\to(a,\nu)$, and $(a_n,\nu_n)=(A_n^{-1}a'_n,dA_n^{-1}\nu'_n)\to(a,\nu)$.
\end{proof}

\begin{lemma}\label{lem:indgfexit}
Let $C_n\to C$ be closed convex subsets of $\Hy^3$ converging on compact sets, let $o\in\mathrm{int}\,C$, and let $(o_n,v_n)\to(o,v)$ in the unit tangent bundle. Suppose that $t^*=\sup\{t\ge0:\exp_o(tv)\in C\}$ is finite, and put $t^*_n=\sup\{t\ge0:\exp_{o_n}(tv_n)\in C_n\}$. Then $t^*_n\to t^*$, and $\exp_{o_n}(t^*_nv_n)\to\exp_o(t^*v)$.
\end{lemma}

\begin{proof}
Let $B(o,2s)\subset C$. By Lemma~\ref{lem:indconv}(a), $B(o,s)\subset C_n$ for large $n$, so $o_n\in C_n$, and by convexity $\{t\ge0:\exp_{o_n}(tv_n)\in C_n\}$ is a closed interval containing $0$; likewise for $C$. Let $0\le s'<t^*$. The point $\exp_o(s'v)$ lies on a half-open segment from the interior point $o$ to a point of $C$, so it is an interior point of $C$; by Lemma~\ref{lem:indconv}(a), a ball around it lies in $C_n$ for large $n$, and $\exp_{o_n}(s'v_n)\to\exp_o(s'v)$, so $t^*_n\ge s'$ for large $n$. Let $s'>t^*$. If $t^*_n\ge s'$ for infinitely many $n$, then $\exp_{o_n}(s'v_n)\in C_n$ for these $n$, and its limit $\exp_o(s'v)$ lies in $C$, so $t^*\ge s'$, a contradiction. Hence $t^*_n\to t^*$, and the last statement follows from the continuity of $(p,w,t)\mapsto\exp_p(tw)$.
\end{proof}

\begin{lemma}\label{lem:indgfinverse}
Put $K'_n=N_1(K_n)$, and let $F'_n\colon K'_n\to\Hy^3\cup\Omega_n$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c) for $K'_n$.
\begin{enumerate}[label=(\alph*)]
\item $K'_n$ is $\Gamma_n$-convex, and $K'_n\to K'$ on compact sets.
\item The nearest-point retraction $R_n\colon\partial K'_n\to\partial K_n$ onto $K_n$ is a $\Gamma_n$-equivariant homeomorphism, with inverse $z\mapsto\exp_z(\mathbf n_n(z))$, where $\mathbf n_n$ is the outward unit normal field of $\partial K_n$, and $R_n(\partial_{\Omega_{n,j}}K'_n)=\partial_{(j)}K_n$.
\item The map $\mathcal G_n=f_{n,j}^{-1}\circ R_n\circ(F'_n)^{-1}\colon\Omega_{n,j}\to\tilde S_j^{(n)}$ is a homeomorphism with $\mathcal G_n(\mathrm{hol}_n(g)\xi)=g\,\mathcal G_n(\xi)$ for $g\in\Pi_j^{(n)}$. The induced homeomorphism $\bar{\mathcal G}_n\colon Y_{n,j}\to S_j$ has an inverse homotopic to the marking of $Y_{n,j}$, and $(Y_{n,j},\bar{\mathcal G}_n^{-1})$ represents the point $Y_{n,j}$ of $\Teich(S_j)$.
\item The map $\mathcal G_\infty=f_j^{-1}\circ R\circ F_{K'}^{-1}\colon\Omega_{\infty,j}\to\tilde S_j$ is continuous, with $\mathcal G_\infty(\varrho_\infty(\gamma)\xi)=\gamma\,\mathcal G_\infty(\xi)$ for $\gamma\in\Pi_j$, and it is equivariantly homotopic to the equivariant homeomorphism $\mathcal G'_\infty=f_j^{-1}\circ\tilde\Psi\circ F_{K'}^{-1}\colon\Omega_{\infty,j}\to\tilde S_j$. Moreover, with $Y=\Omega_{\infty,j}/\Gamma_{\infty,j}$, the induced map $\bar{\mathcal G}_\infty\colon Y\to S_j$ is homotopic to the homeomorphism $\bar{\mathcal G}'_\infty$ induced by $\mathcal G'_\infty$, and $(\bar{\mathcal G}'_\infty)^{-1}=\bar F_{K'}\circ\bar\Psi^{-1}\circ\psi_j$, where $\bar F_{K'}$ and $\bar\Psi$ are induced by $F_{K'}$ and $\tilde\Psi$.
\item If $\xi_n\in\Omega_{n,j}$ converge to $\xi\in\Omega_{\infty,j}$, then
\[
\tilde d_{j,n}(p_n\mathcal G_\infty(\xi),\mathcal G_n(\xi_n))\to0\quad\text{and}\quad d_j(\bar{\mathcal G}_\infty[\xi],\bar{\mathcal G}_n[\xi_n])\to0,
\]
where $[\cdot]$ denotes classes in $Y$ and in $Y_{n,j}$. Moreover, for every compact set $E\subset\Omega_{\infty,j}$, $\sup_{\xi\in E}d_j(\bar{\mathcal G}_\infty[\xi],\bar{\mathcal G}_n[\xi])\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Closed neighbourhoods of closed convex sets are closed and convex, and invariant if the set is, and $N_1(\CH_n)\subset K'_n\subset N_{H_n+1}(\CH_n)$. If $x_m\in K'_{n_m}$ converge to $x$, choose $y_m\in K_{n_m}$ with $d(x_m,y_m)\le1$; a subsequence of $(y_m)$ converges to a point $y\in K_\infty$ with $d(x,y)\le1$, so $x\in K'$. Conversely, let $x\in K'$, $y\in K_\infty$ with $d(x,y)\le1$, and $y_n\in K_n$ with $y_n\to y$; put $x_n=x$ if $d(x,y_n)\le1$, and otherwise let $x_n$ be the point of $[y_n,x]$ at distance $1$ from $y_n$. Then $x_n\in K'_n$ and $x_n\to x$.

(b) For $y\in\partial K'_n$ we have $d(y,K_n)=1$, since the convex function $d(\cdot,K_n)$ has no local minimum outside $K_n$. The plane through $R_n(y)$ orthogonal to $[R_n(y),y]$ supports $K_n$, so the unit vector from $R_n(y)$ to $y$ is $\mathbf n_n(R_n(y))$, and $y=\exp_{R_n(y)}(\mathbf n_n(R_n(y)))$. Conversely, $\exp_z(\mathbf n_n(z))$ lies in $\partial K'_n$ and has nearest point $z$. So $R_n$ is a continuous equivariant bijection with continuous inverse. The last statement is Lemma~\ref{lem:indsides}(c) for $\Gamma_n$ and $K_n$, whose sides are those of Corollary~\ref{cor:cctopology}(b), by Lemma~\ref{lem:sides}(c).

(c) The map $\mathcal G_n$ is the composition of the homeomorphisms $(F'_n)^{-1}\colon\Omega_{n,j}\to\partial_{\Omega_{n,j}}K'_n$ (Corollary~\ref{cor:cctopology}(b),(c)), $R_n$ and $f_{n,j}^{-1}$, and it is equivariant since they are. For $w\in\Hy^3\setminus\CH_n$, let $E_n(w)=e(q(w),\nu(w))$ be the endpoint of the normal ray of $\CH_n$ through $w$, where $q(w)$ and $\nu(w)$ are taken with respect to $\CH_n$; $E_n$ is continuous and $\Gamma_n$-equivariant (Lemma~\ref{lem:normalrays}). For $z\in\partial_{(j)}K_n$ and $t\in[0,1]$, the point $\exp_z(t\,\mathbf n_n(z))$ is not in $\CH_n$, since $\eps_n>0$; put $\mathcal E_t(z)=E_n(\exp_z(t\,\mathbf n_n(z)))$. Then $\mathcal E_0=F_n$ and $\mathcal E_1=F'_n\circ R_n^{-1}$ on $\partial_{(j)}K_n$, by the description of $F$ on the boundary in Corollary~\ref{cor:cctopology}(c), for $K_n$ and for $K'_n$. For each $z$, $t\mapsto\mathcal E_t(z)$ is a path in $\Omega_n$ starting in $\Omega_{n,j}$, so it stays in $\Omega_{n,j}$. Hence, equivariantly on $\tilde S_j^{(n)}$,
\[
\mathcal G_n^{-1}=F'_n\circ R_n^{-1}\circ f_{n,j}\simeq F_n\circ f_{n,j}=F_n\circ\mathrm{dev}_n\circ\tilde\imath_n^{-1}\simeq F_n\circ\mathrm{dev}_n,
\]
since $\tilde\imath_n$ is equivariantly isotopic to the identity. On the quotients, $\bar{\mathcal G}_n^{-1}$ is homotopic to the map induced by $F_n\circ\mathrm{dev}_n$, which is the marking of $Y_{n,j}$, and homotopic markings define the same point of $\Teich(S_j)$.

(d) The map $F_{K'}^{-1}\colon\Omega_{\infty,j}\to\partial_{\Omega_{\infty,j}}K'$ is a homeomorphism (Corollary~\ref{cor:cctopology}(b),(c)); $R$ is continuous and maps $\partial_{\Omega_{\infty,j}}K'$ into $\partial_{(j)}K_\infty$ (Lemma~\ref{lem:indsides}(c)); and $f_j^{-1}\colon\partial_{(j)}K_\infty\to\tilde S_j$ is continuous, since $f_j$ is an isometry onto $(\partial_{(j)}K_\infty,I_\infty)$ (Proposition~\ref{prop:indgfident}) and $I_\infty$ induces the topology of $\partial K_\infty$ (Lemma~\ref{lem:indgfintrinsic}(a)). So $\mathcal G_\infty$ is continuous, and it is equivariant since its factors are. For $y\in\partial K'$ and $s\in[0,1]$, let $w_s(y)$ be the point of $[R(y),y]$ at distance $s$ from $R(y)$. Then $R(w_s(y))=R(y)$ and $d(w_s(y),K_\infty)=s$, so $w_s(y)\in\tilde W_\alpha$ if $y\in\partial_\alpha K'$ (Lemma~\ref{lem:indsides}(c)). The map $\Xi(y,s)=p_W(w_s(y))$ is a $\Gamma_\infty$-equivariant homotopy, with $\Xi(\partial_\alpha K'\times[0,1])\subset\partial_\alpha K_\infty$, from $R|_{\partial K'}$, since $p_W(z)=z$ on $\partial K_\infty$, to $\tilde\Psi|_{\partial K'}$, by Lemma~\ref{lem:indtop}. So $(\xi,s)\mapsto f_j^{-1}(\Xi(F_{K'}^{-1}(\xi),s))$ is an equivariant homotopy from $\mathcal G_\infty$ to $\mathcal G'_\infty$, which is the composition of the homeomorphisms $F_{K'}^{-1}|_{\Omega_{\infty,j}}$, $\tilde\Psi|_{\partial_{\Omega_{\infty,j}}K'}\colon\partial_{\Omega_{\infty,j}}K'\to\partial_{(j)}K_\infty$ and $f_j^{-1}$. Passing to the quotients gives the last two statements.

(e) Let $(a_n,\nu_n)$ and $(a,\nu)$ be the normal pairs with endpoints $\xi_n$ and $\xi$; by Lemma~\ref{lem:indgfnormal}, $(a_n,\nu_n)\to(a,\nu)$. By Corollary~\ref{cor:cctopology}(a),(c) for $K'_n$, the normal ray of $(a_n,\nu_n)$ meets $K'_n$ in a segment $[0,t^*_n]$, and $w_n=(F'_n)^{-1}(\xi_n)=\exp_{a_n}(t^*_n\nu_n)$; likewise $w=F_{K'}^{-1}(\xi)=\exp_a(t^*\nu)$. Since $a\in\CH_\infty$ and $N_1(\CH_\infty)\subset K'$, $a$ is an interior point of $K'$, and Lemma~\ref{lem:indgfexit}, with~(a), gives $w_n\to w$. Next, $R_n(w)\to R(w)$: $d(w,K_n)\to d(w,K_\infty)$, the points $R_n(w)$ are bounded, and each of their limit points is a point of $K_\infty$ at distance $d(w,K_\infty)$ from $w$, hence equals $R(w)$. Since $R_n$ is $1$-Lipschitz (Lemma~\ref{lem:indcontract}), $z_n=R_n(w_n)\to z=R(w)$. Here $z_n\in\partial_{(j)}K_n$ by~(b), since $w_n\in\partial_{\Omega_{n,j}}K'_n$, and $z\in\partial_{(j)}K_\infty$ by Lemma~\ref{lem:indsides}(c). Put $x=\mathcal G_\infty(\xi)=f_j^{-1}(z)$. By Lemma~\ref{lem:indgfsidemaps}(b), $\hat f_{n,j}(x)\to f_j(x)=z$, and Lemma~\ref{lem:indgfintrinsic}(b), applied with $X=Y=z$ to the sequences $\hat f_{n,j}(x)$ and $z_n$, gives $I_n(\hat f_{n,j}(x),z_n)\to0$. Both points lie in $\partial_{(j)}K_n$, and $\hat f_{n,j}(x)=f_{n,j}(p_nx)$; since $f_{n,j}$ is an isometry onto $(\partial_{(j)}K_n,I_n)$,
\[
\tilde d_{j,n}(p_nx,\mathcal G_n(\xi_n))=I_n(\hat f_{n,j}(x),z_n)\to0.
\]
The projection $\tilde S_j^{(n)}\to S_j$ does not increase distances, so $d_{j,n}(\bar{\mathcal G}_\infty[\xi],\bar{\mathcal G}_n[\xi_n])\to0$, and $d_j\le d_{j,n}+\mu_n$. If the last statement failed, there would be $\eta>0$ and, along a subsequence, points $\xi_n\in E$ with $d_j(\bar{\mathcal G}_\infty[\xi_n],\bar{\mathcal G}_n[\xi_n])\ge\eta$, and after passing to a further subsequence $\xi_n\to\xi\in E$; the sequential statement, whose proof applies along subsequences, and the continuity of $\bar{\mathcal G}_\infty$ give a contradiction.
\end{proof}

\begin{proposition}\label{prop:indgfhomotopy}
For every $j$, $h_0|_{S_j}$ is homotopic to $\psi_j$ as a map $S_j\to\partial_{(j)}K_\infty/\Gamma_{\infty,j}$.
\end{proposition}

\begin{proof}
Fix $j$, and put $Y=\Omega_{\infty,j}/\Gamma_{\infty,j}$, a closed Riemann surface of genus $g_j$ (Corollary~\ref{cor:indgfcomp}(a)). We write $Y_{n,j}$ both for the Riemann surface $\Omega_{n,j}/\Gamma_{n,j}$ and for the point of $\Teich(S_j)$ that it represents with its marking.

\emph{Step 0: two markings of $Y$.} Put $\tilde f_\infty=(\mathcal G'_\infty)^{-1}=F_{K'}\circ\tilde\Psi^{-1}\circ f_j$ and $\tilde g_\infty=\tilde h^\zeta|_{\tilde S_j}$. Both are $\varrho_\infty|_{\Pi_j}$-equivariant homeomorphisms $\tilde S_j\to\Omega_{\infty,j}$ (Lemma~\ref{lem:indgfinverse}(d) and Corollary~\ref{cor:indgfcomp}(a)), with quotient homeomorphisms $f_\infty,g_\infty\colon S_j\to Y$. By Propositions~\ref{prop:indgfident} and~\ref{prop:indgfh0}, $\psi_j=\bar\Psi\circ\bar F_{K'}^{-1}\circ f_\infty$ and $h_0|_{S_j}=\bar\Psi\circ\bar F_{K'}^{-1}\circ g_\infty$, so it suffices to show that $f_\infty\simeq g_\infty$. By~\S\ref{sec:indgfstrong} and Lemma~\ref{lem:indgfmatch}, $(Y,g_\infty)$ represents the point $Y_{\infty,j}=\lim_nY_{n,j}$ of $\Teich(S_j)$, and by Lemma~\ref{lem:indgfinverse}(c), $(Y_{n,j},\bar{\mathcal G}_n^{-1})$ represents $Y_{n,j}$.

\emph{Step 1: convergence of the components.} Fix $z_0\in\Omega_{\infty,j}$. By Lemma~\ref{lem:indgflabels}(a), every compact subset of $\Omega_{\infty,j}$ lies in $\Omega_{n,j}$ for large $n$, and every point of $\partial\Omega_{\infty,j}\subset\Lambda_\infty$ is the limit of a sequence $(x_n)$ with $x_n\in\Lambda_n\subset\hat\C\setminus\Omega_{n,j}$ (Proposition~\ref{prop:indgfstrong}(c)). So Lemma~\ref{lem:confrigid}(a) applies to $\Omega_{n,j}$ and $\Omega_{\infty,j}$, whose complements contain the limit sets of the non-elementary groups $\Gamma_{n,j}$ and $\Gamma_{\infty,j}$; let $\chi_n\colon(\Delta,0)\to(\Omega_{n,j},z_0)$ and $\chi\colon(\Delta,0)\to(\Omega_{\infty,j},z_0)$ be the universal coverings given there. Thus $\chi_n\to\chi$ uniformly on compact subsets of $\Delta$, for the spherical metric, and local inverses of $\chi_n$ converge to the corresponding local inverses of $\chi$.

\emph{Step 2: the limit of the points $Y_{n,j}$ is represented by $(Y,f_\infty)$.} Let $\bar\chi_n\colon\Delta\to Y_{n,j}$ and $\bar\chi\colon\Delta\to Y$ be $\chi_n$ and $\chi$ followed by the quotient maps; they are universal coverings, with $\bar\chi_n(0)=x_{0,n}=[z_0]_n$ and $\bar\chi(0)=x_0=[z_0]$. For a closed surface $X$ with a universal covering $\bar\chi_X\colon\Delta\to X$, a point $v\in S_j$ and a homotopy equivalence $\mathfrak m\colon S_j\to X$ with $\mathfrak m(v)=\bar\chi_X(0)$, the holonomy $\kappa_{\mathfrak m}\colon\pi_1(S_j,v)\to\mathrm{PSL}_2(\R)$ sends $[c]$ to the deck transformation of $\bar\chi_X$ that takes $0$ to the endpoint of the lift of $\mathfrak m\circ c$ from $0$. Its conjugacy class depends only on the class of $(X,\mathfrak m)$, and this defines a homeomorphism from the space of marked surfaces onto the space of conjugacy classes of discrete faithful representations, which is Hausdorff. We allow markings of either orientation, so that this space of marked surfaces is $\Teich(S_j)$ together with its mirror image; all markings below turn out to preserve orientation.

Put $v_\infty=\bar{\mathcal G}_\infty(x_0)\in S_j$ and $\tilde v_\infty=\mathcal G_\infty(z_0)$, and fix loops $c_1,\dots,c_m$ at $v_\infty$ generating $\pi_1(S_j,v_\infty)$. For a loop $c$ at $v_\infty$, let $\gamma_c\in\Pi_j$ be such that the lift of $c$ from $\tilde v_\infty$ ends at $\gamma_c\tilde v_\infty$. Since $\bar{\mathcal G}_\infty$ is homotopic to the homeomorphism $\bar{\mathcal G}'_\infty$, the homomorphism $\bar{\mathcal G}_{\infty*}\colon\pi_1(Y,x_0)\to\pi_1(S_j,v_\infty)$ is an isomorphism. For $c=c_i$, choose a loop $\bar\sigma_c$ at $x_0$ with $\bar{\mathcal G}_{\infty*}[\bar\sigma_c]=[c]$, and let $\sigma_c$ be its lift to $\Omega_{\infty,j}$ from $z_0$. The path $\mathcal G_\infty\circ\sigma_c$ is the lift from $\tilde v_\infty$ of $\bar{\mathcal G}_\infty\circ\bar\sigma_c$, which is homotopic to $c$ relative to $v_\infty$, so it ends at $\gamma_c\tilde v_\infty$. The endpoint of $\sigma_c$ is $\varrho_\infty(\gamma')z_0$ for some $\gamma'\in\Pi_j$, and $\gamma_c\tilde v_\infty=\mathcal G_\infty(\varrho_\infty(\gamma')z_0)=\gamma'\tilde v_\infty$; so $\gamma'=\gamma_c$, and $\sigma_c$ runs from $z_0$ to $\varrho_\infty(\gamma_c)z_0$.

Fix a closed spherical disc $B_c\subset\Omega_{\infty,j}$ centred at $\varrho_\infty(\gamma_c)z_0$. For large $n$, $\sigma_c\cup B_c\subset\Omega_{n,j}$ (Lemma~\ref{lem:indgflabels}(a)) and $\varrho_n(\gamma_c)z_0\in B_c$ (Proposition~\ref{prop:indgfstrong}(a)). Let $\lambda_{n,c}$ be the spherical geodesic segment in $B_c$ from $\varrho_\infty(\gamma_c)z_0$ to $\varrho_n(\gamma_c)z_0$, and $\sigma_{n,c}=\sigma_c*\lambda_{n,c}$, a path in $\Omega_{n,j}$ from $z_0$ to $\varrho_n(\gamma_c)z_0$ whose projection $\bar\sigma_{n,c}$ is a loop at $x_{0,n}$. Let $\kappa_n(c)$ be the deck transformation of $\bar\chi_n$ taking $0$ to the endpoint of the $\chi_n$-lift of $\sigma_{n,c}$ from $0$, and $\kappa_\infty(c)$ the deck transformation of $\bar\chi$ taking $0$ to the endpoint of the $\chi$-lift of $\sigma_c$ from $0$.

We claim that $\kappa_n(c)\to\kappa_\infty(c)$ in $\mathrm{PSL}_2(\R)$. Parametrize $\sigma_{n,c}$ on $[0,1]$, with $\sigma_c$ on $[0,1/2]$; then $\sigma_{n,c}$ converges uniformly to $\sigma_c$ followed by the constant path at $\varrho_\infty(\gamma_c)z_0$. Covering the $\chi$-lift of the latter by finitely many discs on which $\chi$ is injective, Step~1 shows, arc by arc, that the $\chi_n$-lifts of $\sigma_{n,c}$ from $0$ converge uniformly to the $\chi$-lift; so their endpoints $u_{n,c}$ converge to its endpoint $u_c$. The deck transformation $\kappa_n(c)$ covers the deck transformation $\varrho_n(\gamma_c)$ of $\Omega_{n,j}\to Y_{n,j}$, which takes $z_0$ to $\varrho_n(\gamma_c)z_0$; so $\chi_n\circ\kappa_n(c)=\varrho_n(\gamma_c)\circ\chi_n$, and likewise $\chi\circ\kappa_\infty(c)=\varrho_\infty(\gamma_c)\circ\chi$. For $u$ in a small disc about $0$, $\kappa_n(c)(u)=\chi_n^{-1}(\varrho_n(\gamma_c)\chi_n(u))$, with the branch of the local inverse of $\chi_n$ near $u_{n,c}$, and this converges to $\chi^{-1}(\varrho_\infty(\gamma_c)\chi(u))=\kappa_\infty(c)(u)$, by Proposition~\ref{prop:indgfstrong}(a) and Step~1. M\"obius transformations of $\Delta$ that converge on an open set converge in $\mathrm{PSL}_2(\R)$.

Next, put $v_n=\bar{\mathcal G}_n(x_{0,n})$. By Lemma~\ref{lem:indgfinverse}(e), applied to the compact set $\sigma_c([0,1])\cup B_c$ and, in its sequential form, to the points $\lambda_{n,c}(s)$, which converge to $\varrho_\infty(\gamma_c)z_0$ uniformly in $s$,
\[
\sup_{s\in[0,1]}d_j\big(\bar{\mathcal G}_n(\bar\sigma_{n,c}(s)),\bar{\mathcal G}_\infty((\bar\sigma_c*\mathrm{const})(s))\big)\to0;
\]
in particular $v_n\to v_\infty$. Let $\alpha_n$ be a $d_j$-shortest path from $v_\infty$ to $v_n$. The loop $\alpha_n*(\bar{\mathcal G}_n\circ\bar\sigma_{n,c})*\alpha_n^{-1}$ and the loop $\bar{\mathcal G}_\infty\circ(\bar\sigma_c*\mathrm{const})$, padded by constant paths at $v_\infty$ on the first and last thirds, are based at $v_\infty$, and for large $n$ they are uniformly within $r_0/4$ of each other. Subdividing $[0,1]$ so that corresponding arcs have diameter less than $r_0/4$, and joining corresponding subdivision points by $d_j$-shortest paths, we obtain quadrilaterals of diameter less than $r_0$, each contained in a disc, by the choice of $r_0$; so the two loops are homotopic relative to $v_\infty$. The second one is homotopic to $c$ relative to $v_\infty$. Hence $\bar{\mathcal G}_n\circ\bar\sigma_{n,c}\simeq\alpha_n^{-1}*c*\alpha_n$ relative to $v_n$. Put $\mathfrak m_n=\bar{\mathcal G}_n^{-1}$, and let $\mathfrak m'_n\simeq\mathfrak m_n$ be obtained by a homotopy dragging the base point along $\mathfrak m_n\circ\alpha_n$, so that $\mathfrak m'_n(v_\infty)=x_{0,n}$ and $\mathfrak m'_n\circ c\simeq\mathfrak m_n\circ(\alpha_n^{-1}*c*\alpha_n)$ relative to $x_{0,n}$ for every loop $c$ at $v_\infty$. Applying $\mathfrak m_n$ to the previous homotopy gives $\bar\sigma_{n,c}\simeq\mathfrak m'_n\circ c$ relative to $x_{0,n}$, so $\kappa_{\mathfrak m'_n}(c_i)=\kappa_n(c_i)$ for all $i$ and large $n$. Since $\mathfrak m'_n\simeq\mathfrak m_n$, $(Y_{n,j},\mathfrak m'_n)$ represents $Y_{n,j}$, and by the claim, the representations $\kappa_{\mathfrak m'_n}$ converge, on the generators and hence in $\mathrm{Hom}(\pi_1(S_j,v_\infty),\mathrm{PSL}_2(\R))$, to the homomorphism $\kappa_\infty$ determined by the values $\kappa_\infty(c_i)$.

Finally, let $\mathfrak m_\infty\colon(S_j,v_\infty)\to(Y,x_0)$ be a based map with $\mathfrak m_{\infty*}=(\bar{\mathcal G}_{\infty*})^{-1}$; it exists since $S_j$ and $Y$ are aspherical. It is a homotopy inverse of $\bar{\mathcal G}_\infty$, hence homotopic to $(\bar{\mathcal G}'_\infty)^{-1}=f_\infty$ (Lemma~\ref{lem:indgfinverse}(d)). For $c=c_i$, $[\mathfrak m_\infty\circ c]=[\bar\sigma_c]$, so $\kappa_{\mathfrak m_\infty}(c_i)=\kappa_\infty(c_i)$, and $\kappa_\infty$ is the holonomy of $(Y,\mathfrak m_\infty)$, which represents the same point as $(Y,f_\infty)$. So the points $Y_{n,j}$ converge to the point represented by $(Y,f_\infty)$.

\emph{Step 3: conclusion.} The space of marked surfaces of Step~2 is Hausdorff, and by Steps~0 and~2 the sequence $Y_{n,j}$ converges to the points represented by $(Y,g_\infty)$ and by $(Y,f_\infty)$; so these are equal, and there is a biholomorphism $a$ of $Y$ with $a\circ f_\infty\simeq g_\infty$. In particular $f_\infty$ preserves orientation, as $g_\infty$ does. By Lemma~\ref{lem:confrigid}(b), applied to $\Gamma=\Gamma_\infty$, $\Omega'=\Omega_{\infty,j}$, whose stabilizer is $\Gamma_{\infty,j}$ (Lemma~\ref{lem:indgfstab}), the covering $\tilde S_j\to S_j$ and $\varrho'=\varrho_\infty|_{\Pi_j}$, $f_\infty\simeq g_\infty$.
\end{proof}

\begin{proposition}\label{prop:indgfmarked}
There is an orientation-preserving homeomorphism $h\colon M^\circ\to Q_\infty$ inducing $\varrho_\infty$, with a $\varrho_\infty$-equivariant lift $\tilde h\colon\tilde M^\circ\to K_\infty$, such that for every $j$, $\tilde h(\tilde S_j)=\partial_{(j)}K_\infty$, $h|_{S_j}=\psi_j$ and $\tilde h|_{\tilde S_j}=f_j$. It carries the end at each $T_i$ onto the corresponding cusp, and it extends, by collars of $\partial_0M$ and $\partial Q_\infty$, to a homeomorphism $\mathrm{int}\,M\to N_\infty$ inducing $\varrho_\infty$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:indgfhomotopy} and~\cite{Epstein66}, $(h_0|_{S_j})^{-1}\circ\psi_j$ is isotopic to the identity of $S_j$ for every $j$. As in the proofs of Proposition~\ref{prop:cctop} and Theorem~6, we modify $h_0$ in pairwise disjoint collars of the $S_j$ in $M^\circ$, contained in a compact subset of $M^\circ$ and missing the base point, by homeomorphisms isotopic to the identity relative to the complement of the collars. This gives a homeomorphism $h$ inducing $\varrho_\infty$ with $h|_{S_j}=\psi_j$, which agrees with $h_0$ near the ends and is the composition of $h_0$ with a homeomorphism of $M^\circ$ isotopic to the identity; composing $\tilde h_0$ with the lift of this homeomorphism obtained by lifting the isotopy gives a $\varrho_\infty$-equivariant lift $\tilde h$ of $h$ with $\tilde h(\tilde S_j)=\partial_{(j)}K_\infty$. Both $\tilde h|_{\tilde S_j}$ and $f_j$ are lifts of $\psi_j$ composed with $\tilde S_j\to S_j$, through the regular covering $\partial_{(j)}K_\infty\to\partial_{(j)}K_\infty/\Gamma_{\infty,j}$, and $\tilde S_j$ is connected; so $\tilde h|_{\tilde S_j}=g\circ f_j$ for some $g\in\Gamma_{\infty,j}$. Both are $\varrho_\infty|_{\Pi_j}$-equivariant, so $g\varrho_\infty(\gamma)$ and $\varrho_\infty(\gamma)g$ agree on $\partial_{(j)}K_\infty$ for $\gamma\in\Pi_j$; orientation-preserving isometries of $\Hy^3$ that agree on three points not on a geodesic coincide, so $g$ commutes with $\Gamma_{\infty,j}$, whose centre is trivial, and $g=1$. For the extension, the normal-ray homeomorphism $\partial K'\times[0,\infty)\to\Hy^3\setminus\mathrm{int}\,K'$ of the proof of Theorem~6, for the $\Gamma_\infty$-convex set $K'$, together with $(K'\setminus\mathrm{int}\,K_\infty)/\Gamma_\infty\cong(\partial K_\infty/\Gamma_\infty)\times[0,1]$ (Lemma~\ref{lem:indtop}(a)), glued along $\partial K'/\Gamma_\infty$, gives $N_\infty\setminus\mathrm{int}\,Q_\infty\cong\partial Q_\infty\times[0,\infty)$ with $\partial Q_\infty=\partial Q_\infty\times\{0\}$. Likewise $\mathrm{int}\,M\cong M^\circ\cup_\partial(\partial_0M\times[0,\infty))$, and $h\cup(h|_{\partial_0M}\times\mathrm{id})$ is the required homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:indgf}]
Let $d_{j,n}$, $g_n$ and $\varrho_n$ be as in~\S\ref{sec:indgffill}, along the subsequences of~\S\S\ref{sec:indgfB}--\ref{sec:indgfident}, renormalized as in Proposition~\ref{prop:indgfstrong}. Put $N=\Hy^3/\Gamma_\infty$, $\varrho=\varrho_\infty$, $K=K_\infty$ and $Q=Q_\infty$, and let $h$ and $\tilde h$ be as in Proposition~\ref{prop:indgfmarked}. Part~(i) holds by~\S\ref{sec:indgfstrong}. The set $Q$ is a closed convex subset of $N$; since the preimages of $\CC(N)$ and of $N_s(\CC(N))$ are $\CH_\infty$ and $N_s(\CH_\infty)$, Lemma~\ref{lem:indgfnondeg} gives $\CC(N)\subset Q\subset N_{H_0(d)}(\CC(N))$, and $\partial Q$ is compact by Lemma~\ref{lem:indgfcusps}(b). For~(iii), $\tilde h(\tilde S_j)=\partial_{(j)}K_\infty$ is a component of $\partial K_\infty$ with stabilizer $\varrho_\infty(\Pi_j)$ (Lemmas~\ref{lem:indsides}(d) and~\ref{lem:indgfstab}); it is homeomorphic to $\tilde S_j$ through $f_j$, hence simply connected if and only if $S_j$ is incompressible in $M$; and $\tilde h|_{\tilde S_j}=f_j$ and $h|_{S_j}=\psi_j$ are isometries by Proposition~\ref{prop:indgfident}. Part~(iv) is Proposition~\ref{prop:indgfmarked}. For~(v), the preimage of $\partial\CC(N)$ is $\partial\CH_\infty$, whose components are the domes of the components of $\Omega_\infty$ (Lemmas~\ref{lem:domes}(d) and~\ref{lem:indgfnondeg}), and the stabilizer of $\Dome(\Omega_{\infty,j})$ is $\Gamma_{\infty,j}$; so~(v) follows from Proposition~\ref{prop:indgfcore}.
\end{proof}

\subsection{Smooth data}\label{sec:indgfsmooth}
Part~(b) of the following corollary assumes the following statement.
\begin{enumerate}[label=(\Alph*)]
\item \emph{Pogorelov's regularity theorem, as quoted in~\cite[Theorem~1.10]{FIV16}.} Let $S$ be a surface with a $C^k$ Riemannian metric of curvature greater than $-1$, $k\ge5$. If $S$ admits a convex isometric embedding into $\Hy^3$, then its image is a $C^{k-1}$ surface.
\end{enumerate}

Part~(a) uses Labourie's compactness theorem for Monge--Amp\`ere structures~\cite{Lab97}, applied to isometric immersions. A \emph{Monge--Amp\`ere structure} on a manifold $\mathcal M$ without boundary is a triple $(\mathcal W,\mathcal J,\mathcal V)$, where $\mathcal W$ is a distribution of rank four, $\mathcal J$ is a complex structure on $\mathcal W$ and $\mathcal V\subset\mathcal W$ is a distribution of rank two with $\mathcal W=\mathcal V\oplus\mathcal J\mathcal V$, subject to two further conditions~\cite[\S1.1]{Lab97}. Fix a complete Riemannian metric on $\mathcal M$. A \emph{holomorphic curve} is an immersed surface $\mathcal S$ with complete induced metric such that $T\mathcal S\subset\mathcal W$ and $\mathcal J(T\mathcal S)=T\mathcal S$; it is a \emph{solution} if $T\mathcal S\cap\mathcal V=0$ at every point, and a \emph{curtain surface} if $\dim(T\mathcal S\cap\mathcal V)=1$ at every point. Pointed holomorphic curves $(w_n,\mathcal S_n)$ \emph{converge} to $(w_\infty,\mathcal S_\infty)$ if, for every open subset $U$ of the minimal parametrization of $\mathcal S_\infty$, called its \emph{repr\'esentant}, containing $w_\infty$ and whose closure is a closed disc, every $\eps>0$ and every $k$, for all large $n$ some neighbourhood of $w_n$ in $\mathcal S_n$ is $\eps$-close to $U$ in the $C^k$ topology; this is the topology of~\cite[\S1.1]{Lab97}, with the sets $U$ taken to contain the base point, as is natural for pointed curves. By~\cite[Th\'eor\`eme~1.2]{Lab97}, if $\mathcal S_n$ are solutions and $w_n\in\mathcal S_n$ converge in $\mathcal M$, then a subsequence of $(w_n,\mathcal S_n)$ converges to some $(w_\infty,\mathcal S_\infty)$, where $\mathcal S_\infty$ is a solution or a curtain surface.

Let $(O,g_O)$ be an oriented Riemannian surface of curvature greater than some $k_0>-1$. The space $J^1_{\mathrm{iso}}(O,\Hy^3)$ of $1$-jets of isometric immersions of $O$ into $\Hy^3$ is the manifold of triples $(y,x,\phi)$, where $y\in O$, $x\in\Hy^3$ and $\phi\colon T_yO\to T_x\Hy^3$ is a linear isometric embedding; let $\pi_O$ be the projection $(y,x,\phi)\mapsto y$. For such $\phi$ let $\phi^\perp=\phi(e_1)\times\phi(e_2)$, where $(e_1,e_2)$ is a positive orthonormal basis of $T_yO$; it is a unit normal of the plane $\phi(T_yO)$. The \emph{$1$-jet graph} of an isometric immersion $F$ of an open set $O'\subset O$ into $\Hy^3$ is $j^1F(O')=\{(y,F(y),dF_y):y\in O'\}$. The space $J^1_{\mathrm{iso}}(O,\Hy^3)$ carries the Monge--Amp\`ere structure described in~\cite[\S2.10]{Lab97}, which is constructed in~\cite{Lab89}. We use the following properties of it: part~(a) of the following corollary assumes~(S1) and~(S2), and~(S3) is stated in~\cite[\S2.10]{Lab97}, made precise using the completeness built into the definition of curtain surfaces~\cite[\S1.1]{Lab97}.
\begin{enumerate}[label=(S\arabic*)]
\item The $1$-jet graphs of isometric immersions of $O$ into $\Hy^3$ are solutions.
\item $\mathcal V$ consists of the vectors of $\mathcal W$ that are tangent to the fibres of $\pi_O$.
\item The curtain surfaces are the complete fold surfaces: for geodesics $a$ of $(O,g_O)$ and $b$ of $\Hy^3$, parametrized by arc length on the maximal interval $I$ of definition of $a$, the fold surface is the set of triples $(a(t),b(t),\phi)$ with $t\in I$ and $\phi(a'(t))=b'(t)$.
\end{enumerate}

\begin{corollary}[conditional]\label{cor:indsmooth}
In Theorem~\ref{thm:indgf}, suppose moreover that each $d_j$ is the length metric of a $C^\infty$ Riemannian metric of curvature greater than $-1$.
\begin{enumerate}[label=(\alph*)]
\item If~(S1) and~(S2) hold, or if~(A) holds, there are $N$, $Q$ and $h$ as in Theorem~\ref{thm:indgf} such that $\partial Q$ is a $C^\infty$ surface with positive definite second fundamental form, $N_\eps(\CC(N))\subset Q$ for some $\eps>0$, and each $h|_{S_j}$ is a $C^\infty$ isometry from $(S_j,d_j)$ onto $h(S_j)$ with its induced Riemannian metric.
\item If~(A) holds, the conclusions of~(a) hold for all $N$, $Q$ and $h$ as in Theorem~\ref{thm:indgf}.
\end{enumerate}
\end{corollary}

Part~(b) is the counterpart of Corollary~7 for the induced metric, and~(a) that of the existence of smooth realizations given by Theorem~6 with Corollary~7. In the rest of this subsection, $\tilde g_j$ denotes the lift of the Riemannian metric $d_j$ to whichever covering of $S_j$ is in use, and $c_0>0$ is such that its curvature is at least $-1+c_0$.

\begin{lemma}\label{lem:indgfsmoothside}
Let $\Gamma$ and $K$ be as in Lemma~\ref{lem:indsides}, let $\Sigma=\partial_\alpha K$ be a side which is a $C^\infty$ surface, and let $f\colon(\tilde S,\tilde g)\to\Sigma$ be a distance-preserving map onto $\Sigma$ with its intrinsic metric, where $(\tilde S,\tilde g)$ is a complete $C^\infty$ Riemannian surface of curvature greater than $-1$.
\begin{enumerate}[label=(\alph*)]
\item $f$ is a $C^\infty$ isometry onto $\Sigma$ with its induced Riemannian metric, and the second fundamental form of $\Sigma$ is positive definite.
\item $\Sigma\cap\CH=\emptyset$.
\item If every side of $K$ is as in~(a), then $K$ is $\Gamma$-convex.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The intrinsic metric of a $C^\infty$ surface in $\Hy^3$ is the distance of its induced Riemannian metric, so $f$ is a distance-preserving bijection between $C^\infty$ Riemannian manifolds, hence a $C^\infty$ isometry~\cite{MS39}. By the Gauss equation, the curvature of $\Sigma$ is $-1+\det B$, where $B$ is the shape operator; it equals the curvature of $\tilde g$, transported by $f$, which is greater than $-1$, so $\det B>0$. Since $K$ is convex, $B$ is semi-definite for the normal pointing out of $K$, and with $\det B>0$ it is definite.

(b) We argue locally, as in the proof in~\S\ref{sec:qfsets} that a smooth strictly convex boundary does not meet $\CH$. Let $\pi$ be a supporting plane of $K$ at a point $z\in\Sigma\cap\CH$; it supports $\CH$. By Carath\'eodory's theorem in the Klein model, $z$ lies in the relative interior of an ideal simplex of positive dimension with vertices in $\Lambda$; this simplex lies in $\CH$, hence in $\pi$. So $\CH\cap\pi$ contains a nondegenerate geodesic segment through $z$, which lies in $K\cap\pi\subset\partial K$ and, near $z$, in $\Sigma$; this contradicts~(a).

(c) By~(b) and Lemma~\ref{lem:indsides}(e), the continuous $\Gamma$-invariant function $\dist(\cdot,\CH)$ is positive on $\partial K$ and has a positive minimum $\eps$ there. If $x\notin K$ and $\dist(x,\CH)<\eps$, the segment from $x$ to its nearest point in $\CH\subset K$ meets $\partial K$ at a point at distance less than $\eps$ from $\CH$, a contradiction. So $N_\eps(\CH)\subset K$, as $K$ is closed, and with $K\subset N_{H'}(\CH)$, $K$ is $\Gamma$-convex.
\end{proof}

\begin{proposition}[conditional on~(A)]\label{prop:indgfrouteA}
Assume~(A), and let $(N,Q,h)$ be as in Theorem~\ref{thm:indgf}, with $d$ as in Corollary~\ref{cor:indsmooth}. Then the conclusions of Corollary~\ref{cor:indsmooth}(a) hold for $(N,Q,h)$.
\end{proposition}

\begin{proof}
Let $N=\Hy^3/\Gamma$, let $K\subset\Hy^3$ be the preimage of $Q$, and $\tilde h$ the lift of $h$. The group $\Gamma\cong\pi_1M$ is torsion-free. It is non-elementary: by half-lives-half-dies, the image of $H_1(\partial M;\mathbb Q)\to H_1(M;\mathbb Q)$ has dimension $\frac12\dim H_1(\partial M;\mathbb Q)=k+\sum_jg_j\ge3$, while the torsion-free elementary Kleinian groups have abelianization of rank at most two. The quotient $\Omega(\Gamma)/\Gamma$ is compact, since $N$ is geometrically finite without rank-one cusps (proof of Theorem~2(e)). By Theorem~\ref{thm:indgf}(ii), $\CH\subset K\subset N_{H_0(d)}(\CH)$, and $\mathrm{int}\,K\ne\emptyset$, since $Q$ is homeomorphic to the $3$-manifold $M^\circ$. So Lemma~\ref{lem:indsides} applies to $\Gamma$ and $K$. The component $\Sigma_j=\tilde h(\tilde S_j)$ of $\partial K$ is a convex surface, and $\tilde h|_{\tilde S_j}$ is an isometry from $(\tilde S_j,\tilde d_j)$ onto $\Sigma_j$ with its intrinsic metric (Theorem~\ref{thm:indgf}(iii)). So $(\tilde S_j,\tilde g_j)$ is a surface with a $C^k$ Riemannian metric of curvature greater than $-1$, for every $k$, with a convex isometric embedding onto $\Sigma_j$; by~(A), $\Sigma_j$ is a $C^{k-1}$ surface for every $k\ge5$, hence $C^\infty$. Every side of $K$ is a $\Gamma$-translate of some $\Sigma_j$, since the boundary components of $Q$ are the surfaces $h(S_j)$. By Lemma~\ref{lem:indgfsmoothside}, applied to every side, $\partial Q$ has positive definite second fundamental form, $K$ is $\Gamma$-convex, so that $N_\eps(\CC(N))\subset Q$ for some $\eps>0$, and $\tilde h|_{\tilde S_j}$, hence $h|_{S_j}$, is a $C^\infty$ isometry for the induced Riemannian metric.
\end{proof}

\begin{proposition}[conditional on~(S1) and~(S2)]\label{prop:indgfsmooth}
Assume~(S1) and~(S2). Take $d_{j,n}=d_j$ in~\S\ref{sec:indgffill}, and let $K_\infty$ and $f_j$ be as in~\S\S\ref{sec:indgflimit}--\ref{sec:indgfident}. Then every $f_j$ is a $C^\infty$ immersion pulling the hyperbolic metric back to $\tilde g_j$, every side $\partial_{(j)}K_\infty$ is a $C^\infty$ surface, and $K_\infty$ is $\Gamma_\infty$-convex.
\end{proposition}

\begin{proof}
Fix $j$ and $y_0\in\tilde S_j$, and let $O\ni y_0$ be an open disc in $\tilde S_j$ with compact closure, for instance a small geodesic disc of $\tilde g_j$. Put $g_O=\tilde g_j|_O$, with the orientation induced from $S_j$; its curvature is at least $-1+c_0$, greater than $k_0=-1+c_0/2$, while $\Hy^3$ has curvature $-1<k_0$. Fix a complete Riemannian metric on $J^1_{\mathrm{iso}}(O,\Hy^3)$.

\emph{Step 1: the solutions.} The isometries $\iota_n\colon(S_j,\mathrm I_{g_n})\to(S_j,d_j)$ between $C^\infty$ Riemannian metrics are $C^\infty$~\cite{MS39}, so $f_{n,j}=\mathrm{dev}_n\circ\tilde\imath_n^{-1}$ is a $C^\infty$ embedding pulling the hyperbolic metric back to $\tilde g_j$ on $\tilde S_j^{(n)}$. As $p_n$ is a local isometry for the lifted metrics, $F_n=\hat f_{n,j}|_O=f_{n,j}\circ p_n|_O$ is a $C^\infty$ isometric immersion of $(O,g_O)$ into $\Hy^3$, with image in $\partial_{(j)}K_n$. Its $1$-jet graph $\mathcal S_n=j^1F_n(O)$ is the image of a section of $\pi_O$, hence a closed embedded surface, and its induced metric is complete; by~(S1), it is a solution.

\emph{Step 2: the base points.} Put $w_n=j^1F_n(y_0)=(y_0,F_n(y_0),(dF_n)_{y_0})$. Since $F_n(y_0)\to x_0=f_j(y_0)$ (Lemma~\ref{lem:indgfsidemaps}(b)), and the linear isometric embeddings of $T_{y_0}O$ into the tangent spaces of $\Hy^3$ at points of a compact set form a compact set, the points $w_n$ converge in $J^1_{\mathrm{iso}}(O,\Hy^3)$ along a subsequence. By~\cite[Th\'eor\`eme~1.2]{Lab97}, after passing to a further subsequence, $(w_n,\mathcal S_n)$ converges to some $(w_\infty,\mathcal S_\infty)$, where $\mathcal S_\infty$ is a solution or a curtain surface. Applying the definition of convergence to small discs $U\ni w_\infty$ shows that $w_\infty=\lim w_n$; so $w_\infty=(y_0,x_0,\phi_\infty)$ for some $\phi_\infty$, and $\pi_O(w_\infty)=y_0$.

\emph{Step 3: $\mathcal S_\infty$ is not a curtain surface.} Suppose that it is. By~(S3) and Step~2 there are geodesics $a$ of $(O,g_O)$ and $b$ of $\Hy^3$, parametrized by arc length on the maximal interval of definition of $a$, with $a(0)=y_0$ and $b(0)=x_0$, such that $\mathcal S_\infty$ is the set of triples $(a(t),b(t),\phi)$ with $\phi(a'(t))=b'(t)$. For each $t$ these triples form a whole circle, since $\mathcal S_\infty$ is complete; we write it as $\phi_\theta(t)$, $\theta\in\R/2\pi\mathbb Z$, where $\phi_\theta(t)$ maps the unit normal of $a'(t)$ in $T_{a(t)}O$ to the unit vector orthogonal to $b'(t)$ obtained by rotating a fixed one by the angle $\theta$. Then $\phi_\theta(t)$ and $\phi_{\theta+\pi}(t)$ have the same image plane, and $\phi_{\theta+\pi}(t)^\perp=-\phi_\theta(t)^\perp$. Write $w_\infty=\phi_{\theta_0}(0)$, and fix small $\tau,\eta>0$. The set $U=\{\phi_\theta(t):|t|<\tau,\ |\theta-\theta_0|<\pi/2+\eta\}$ is an open subset of $\mathcal S_\infty$ containing $w_\infty$, whose closure is a closed disc. By the definition of convergence, applied to $U$ with $\eps\to0$, there are points $y_n^\pm\in O$ with $j^1F_n(y_n^\pm)\to\phi_{\theta_0\pm\pi/2}(0)$. Hence $y_n^\pm\to y_0$, $F_n(y_n^\pm)\to x_0$, and $(dF_n)_{y_n^+}^\perp\to\mathbf u$ and $(dF_n)_{y_n^-}^\perp\to-\mathbf u$, where $\mathbf u=\phi_{\theta_0+\pi/2}(0)^\perp$. The immersion $F_n$ maps $O$ locally diffeomorphically into the $C^\infty$ surface $\partial K_n$, so the outward unit normal of $\partial K_n$ at $F_n(y)$ is $\varsigma_n(dF_n)_y^\perp$, with $\varsigma_n\in\{1,-1\}$ independent of $y$, since $O$ is connected; after passing to a subsequence, $\varsigma_n=\varsigma$ for all $n$. Since $\partial K_n$ is smooth and $K_n$ is convex, $K_n$ lies in the closed half-space bounded by the tangent plane at $F_n(y_n^+)$ on the side opposite to the outward normal, and likewise at $F_n(y_n^-)$. These closed half-spaces converge to the closed half-spaces bounded by the plane through $x_0$ orthogonal to $\mathbf u$ on the sides of $-\varsigma\mathbf u$ and of $\varsigma\mathbf u$, respectively. Every point of $K_\infty$ is a limit of points of $K_n$ (Lemma~\ref{lem:indgfnondeg}), so it lies in both limit half-spaces, and $K_\infty$ lies in a plane. This contradicts $\mathrm{int}\,K_\infty\ne\emptyset$ (Lemma~\ref{lem:indgfnondeg}).

\emph{Step 4: identification.} So $\mathcal S_\infty$ is a solution, and $T_{w_\infty}\mathcal S_\infty\cap\mathcal V=0$. Since $T_{w_\infty}\mathcal S_\infty\subset\mathcal W$, (S2) shows that no nonzero vector of $T_{w_\infty}\mathcal S_\infty$ is tangent to the fibre of $\pi_O$; so $\pi_O$ restricts to a diffeomorphism from a neighbourhood $U$ of $w_\infty$ in $\mathcal S_\infty$, whose closure is a closed disc, onto an open disc $O_1\ni y_0$, and $U$ is the image of a $C^\infty$ section $y\mapsto(y,F_\infty(y),\Phi_\infty(y))$ of $\pi_O$ over $O_1$. For every $\eps>0$ and $k$, for large $n$ a neighbourhood of $w_n$ in $\mathcal S_n=j^1F_n(O)$ is $\eps$-close to $U$ in the $C^k$ topology. As these neighbourhoods are images of sections of $\pi_O$ and $U$ is transverse to the fibres, it follows that, on a smaller disc $O_2\ni y_0$, $F_n\to F_\infty$ and $dF_n\to\Phi_\infty$ in the $C^k$ topology, for every $k$. Hence $\Phi_\infty=dF_\infty$, and $F_\infty$ is a $C^\infty$ immersion of $O_2$ pulling the hyperbolic metric back to $\tilde g_j$. Since $F_n=\hat f_{n,j}|_O\to f_j|_O$ uniformly (Lemma~\ref{lem:indgfsidemaps}(b)), $f_j=F_\infty$ on $O_2$. As $y_0$ is arbitrary, $f_j$ is a $C^\infty$ immersion pulling the hyperbolic metric back to $\tilde g_j$, and since it is a homeomorphism onto $\partial_{(j)}K_\infty$ (Proposition~\ref{prop:indgfident}), this side is a $C^\infty$ surface. Every side of $K_\infty$ is a translate of some $\partial_{(j)}K_\infty$ (Corollary~\ref{cor:indgfcomp}(c)), and Lemma~\ref{lem:indgfsmoothside} applies, with $f=f_j$; so $K_\infty$ is $\Gamma_\infty$-convex.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:indsmooth}]
(a) If~(A) holds, (a) follows from Theorem~\ref{thm:indgf} and~(b). Assume~(S1) and~(S2), and construct the triple of Theorem~\ref{thm:indgf} with the constant approximations $d_{j,n}=d_j$, in place of those given by the approximation lemmas of~\cite{Slutskiy18}. By Proposition~\ref{prop:indgfsmooth} and Lemma~\ref{lem:indgfsmoothside}, $\partial K_\infty$ is a $C^\infty$ surface with positive definite second fundamental form, and $K_\infty$ is $\Gamma_\infty$-convex, so $N_\eps(\CC(N))\subset Q$ for some $\eps>0$. By Lemma~\ref{lem:indgfsmoothside}(a), applied to $f_j=\tilde h|_{\tilde S_j}$ (Proposition~\ref{prop:indgfmarked}), $\tilde h|_{\tilde S_j}$ is a $C^\infty$ isometry onto $\partial_{(j)}K_\infty$ with its induced Riemannian metric, and so is its quotient $h|_{S_j}=\psi_j$.

(b) This is Proposition~\ref{prop:indgfrouteA}. It also applies to the triples $(N,Q,h)$ of Theorem~9 in the form stated in~\S\ref{sec:introind}: for such a triple, put $\varrho=h_*$ and let $K$ be the preimage of $Q$ in $\Hy^3$; the lift of $h$ maps $\tilde S_j$ onto a component of $\partial K$ with stabilizer $\varrho(\Pi_j)$, isometrically for the lifted intrinsic metrics, since the covering of $h(S_j)$ by this component preserves lengths of curves; and the proof of Proposition~\ref{prop:indgfrouteA} needs from Theorem~\ref{thm:indgf}(ii) only the inclusions $\CH\subset K\subset N_{H'}(\CH)$, for some $H'$.
\end{proof}
\section{Mixed boundary data}\label{sec:mixed}

In this section we prove Theorem~10, following the outline in~\S\ref{sec:intromixed}; the localization lemma is Lemma~\ref{lem:mixloc}, and the seeds are introduced in~\S\ref{sec:mixseeds}.

\subsection{Mixed sets}\label{sec:mixsets}
In this subsection $\Gamma$ is a torsion-free, non-elementary Kleinian group, with the notation of~\S\ref{sec:ccsets}, and the components of $\Omega$ are divided into two $\Gamma$-invariant classes, the \emph{$I$-components} and the \emph{$F$-components}, with unions $\Omega^I$ and $\Omega^F$. For a component $\Omega_\alpha$ put $\Nb_\alpha=e^{-1}(\Omega_\alpha)$, and put $\Nb_I=e^{-1}(\Omega^I)$ and $\Nb_F=e^{-1}(\Omega^F)$. A pair $(q,\nu)\in\Nb$, and its normal ray $t\mapsto\exp_q(t\nu)$, $t\ge0$, are an \emph{$\alpha$-ray} if $(q,\nu)\in\Nb_\alpha$, and an \emph{$I$-ray} or an \emph{$F$-ray} if $(q,\nu)\in\Nb_I$ or $(q,\nu)\in\Nb_F$. The open set $\Phi(\Nb_\alpha\times(0,\infty))$ of Lemma~\ref{lem:normalrays}(a) is the \emph{$\alpha$-region}. For a supporting plane $\pi$ of a closed convex set $C\supset\CH$, let $U_\pi$ be the open half-space bounded by $\pi$ that misses $C$. Its open ideal disc misses $\Lambda$, since a point of $\Lambda$ in it would be the endpoint of geodesic rays of $\CH\subset C$ entering $U_\pi$; so it lies in a single component $\Omega_\alpha$, and we say that $\pi$ \emph{faces} $\Omega_\alpha$. Let $\Sigma_\alpha(C)$ be the set of supporting planes of $C$ facing $\Omega_\alpha$, and $\partial_\alpha C$ the set of points of $\partial C$ at which $C$ has a supporting plane facing $\Omega_\alpha$; for $\Gamma$-convex sets these are the sets of~\S\ref{sec:ccsets}, by Lemma~\ref{lem:sides}(a),(c). The planes $P_s(q,\nu)$ are defined for $(q,\nu)\in\Nb$ as in~\S\ref{sec:qfsets}. The overlap principle, Lemma~\ref{lem:sides}(b), is a statement about $\Lambda$ alone, and we use it for all the half-spaces below. In particular, we use the following \emph{overlap step}: if $\pi$ is a supporting plane of a closed convex set $C\supset\CH$ at a point $z=\exp_q(t\nu)$, where $(q,\nu)\in\Nb$ and $t>0$, then $\pi$ faces the component containing $e(q,\nu)$, since $z$ lies in the open half-space $U_0(q,\nu)$, whose ideal disc lies in that component, and points of $U_\pi$ accumulate at $z$, so that the two half-spaces meet.

\begin{definition}\label{def:mixset}
A \emph{mixed set} is a $\Gamma$-invariant closed convex set $K\subset\Hy^3$ with $\CH\subset K$ such that every $I$-ray lies in $K$, and every $F$-ray meets $K$ in a compact segment $[0,t^*(q,\nu)]$, with $H_F=\sup_{\Nb_F}t^*<\infty$. For an $F$-component $\Omega_\alpha$ put $H_\alpha=\sup_{\Nb_\alpha}t^*$ and $\eps_\alpha=\inf_{\Nb_\alpha}t^*$, and put $\eps_*=\inf_{\Nb_F}t^*$.
\end{definition}

\begin{lemma}\label{lem:mixloc}
Let $K$ be a mixed set and $\Omega_\alpha$ an $F$-component.
\begin{enumerate}[label=(\alph*)]
\item Let $U$ be an open half-space with $U\cap\CH=\emptyset$ whose open ideal disc $D$ lies in a component $\Omega_\beta$. Then every $x\in U$ lies on a $\beta$-ray, at parameter $\dist(x,\CH)$, whose endpoint lies in $D$. If $\beta=\alpha$, then $K\cap U\subset N_{H_\alpha}(\CH)$.
\item The closure of $K$ in $\bar B^3$ meets the sphere exactly in $\Lambda\cup\Omega^I$.
\item $\Phi(\Nb_I\times(0,\infty))\subset\mathrm{int}\,K$. Every $z\in\partial K\setminus\CH$ lies on an $F$-ray, at parameter $\dist(z,\CH)\le t^*(q(z),\nu(z))$; in particular $\partial K\subset N_{H_F}(\CH)$.
\item Every supporting plane of $K$ faces an $F$-component. If $\pi\in\Sigma_\alpha(K)$ touches $K$ at $z$, then $z\in\CH$, or $z$ lies on an $\alpha$-ray and $\dist(z,\CH)\le H_\alpha$.
\item Every $\pi\in\Sigma_\alpha(K)$ satisfies $\dist(\pi,\CH)\ge\eps_\alpha$.
\item Let $R>H_F$ and $\hat K=K\cap N_R(\CH)$. Then $\hat K$ is a $\Gamma$-invariant closed convex set with $\CH\subset\hat K\subset N_R(\CH)$, which coincides with $K$ on $\{\dist(\cdot,\CH)<R\}$; $\partial\hat K=\partial K\sqcup\partial^I\hat K$, where $\partial^I\hat K=\{\exp_q(R\nu):(q,\nu)\in\Nb_I\}$; $\hat K$ and $K$ have the same supporting planes at the points of $\partial K$; and every supporting plane of $\hat K$ at a point $\exp_q(R\nu)$ of $\partial^I\hat K$ faces the component containing $e(q,\nu)$. If $\eps_*>0$, then $\hat K$ is a $\Gamma$-convex set with constants $\eps_*\le R$, and $\partial_\beta\hat K=\{\exp_q(t^*(q,\nu)\nu):(q,\nu)\in\Nb_\beta\}$ and $\Sigma_\beta(\hat K)=\Sigma_\beta(K)$ for every $F$-component $\Omega_\beta$.
\item Suppose that $\eps_\alpha>0$, and let $R>H_F$, $0<\eps\le\eps_\alpha$, and $K'$ the closure of $\conv(\hat K\cup N_\eps(\CH))$. Then $K'$ is a $\Gamma$-convex set with constants $\eps\le R$. Every $\alpha$-ray meets $K'$ in $[0,t^*(q,\nu)]$, so $K'$ and $K$ have the same points in the $\alpha$-region. Moreover $\partial_\alpha K=\partial_\alpha K'=\{\exp_q(t^*(q,\nu)\nu):(q,\nu)\in\Nb_\alpha\}$, the map $z\mapsto(q(z),\nu(z))$ is a homeomorphism of this set onto $\Nb_\alpha$, and $\Sigma_\alpha(K')=\Sigma_\alpha(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x\in U$; then $x\notin\CH$. The geodesic ray from $q(x)$ through $x$ starts at $q(x)\in\CH\subset\Hy^3\setminus U$ and passes through $x\in U$. It is not contained in the plane $\partial U$, so it meets it at most once, and after $x$ it stays in $U$. Its endpoint therefore lies in the closed disc $\bar D$, and not on the circle $\partial D$, since a geodesic through a point of $\partial U$ and a point of $\partial_\infty\partial U$ lies in $\partial U$. So $e(q(x),\nu(x))\in D\subset\Omega_\beta$, and $x$ lies on a $\beta$-ray at parameter $\dist(x,\CH)$. If $\beta=\alpha$ and $x\in K$, then $\dist(x,\CH)\le t^*\le H_\alpha$.

(b) $\Lambda$ lies in the closure of $\CH$, and the endpoints of the $I$-rays, which lie in $K$, fill $\Omega^I$ (Lemma~\ref{lem:normalrays}(b)). Conversely, let $y_m\in K$ converge to a point $\xi$ of an $F$-component. Eventually $y_m\notin\CH$, since the closure of $\CH$ meets the sphere only in $\Lambda$; by Lemma~\ref{lem:normalrays}(a), $y_m=\Phi(x_m,t_m)$ with $x_m\to e^{-1}(\xi)$ and $t_m\to\infty$. For large $m$, $x_m$ lies in the open set $\Nb_F$ and $t_m>H_F$, which is impossible.

(c) The set $\Phi(\Nb_I\times(0,\infty))$ is open and contained in $K$, hence in $\mathrm{int}\,K$. A point $z\in\partial K\setminus\CH$ lies on its normal ray at parameter $\dist(z,\CH)$; this ray is not an $I$-ray, so it is an $F$-ray, and $\dist(z,\CH)\le t^*\le H_F$.

(d) Let $\pi$ support $K$. Its open ideal disc lies in one component of $\Omega$, and not in an $I$-component: by~(b), a point $\xi\in\Omega^I$ of this disc would be a limit of points of $K$, and $\xi$ has a neighbourhood in $\bar B^3$ contained in $U_\pi\cup\partial_\infty U_\pi$, so points of $K$ would lie in $U_\pi$. Let $\pi\in\Sigma_\alpha(K)$ touch $K$ at $z\notin\CH$. By~(c), $z$ lies on an $F$-ray of some component $\Omega_\beta$, at parameter at most $H_\beta$, and $\beta=\alpha$ by the overlap step.

(e) Let $\pi\in\Sigma_\alpha(K)$, and suppose that there are $p\in\CH$ and $w\in\pi$ with $d(p,w)<\eps_\alpha$. Since $p\notin U_\pi$, the geodesic from $p$ through $w$ (or, if $p\in\pi$, the geodesic through $p$ orthogonal to $\pi$) contains points $w'\in U_\pi$ with $d(p,w')<\eps_\alpha$. By~(a), $w'$ lies on an $\alpha$-ray at parameter $\dist(w',\CH)\le d(p,w')<\eps_\alpha\le t^*$, so $w'\in K$, which contradicts $K\cap U_\pi=\emptyset$.

(f) $\hat K$ is the intersection of two $\Gamma$-invariant closed convex sets containing $\CH$. The two sets coincide on the open set $\{\dist(\cdot,\CH)<R\}$, so they have the same boundary points there and the same supporting planes at these points, since a plane that supports a convex set near one of its points supports it. By~(c), $\partial K\subset\{\dist(\cdot,\CH)\le H_F\}$, so $\partial K\subset\partial\hat K$. A point $z\in\partial\hat K$ with $\dist(z,\CH)=R$ is a point of $K$ at distance $R>H_F$ from $\CH$, hence on an $I$-ray: $z=\exp_q(R\nu)$ with $(q,\nu)\in\Nb_I$; conversely such points lie in $K\cap\partial N_R(\CH)\subset\partial\hat K$. By the overlap step, every supporting plane of $\hat K$ at such a $z$ faces the component containing $e(q,\nu)$.

Suppose $\eps_*>0$. A point at distance at most $\eps_*$ from $\CH$ lies in $\CH$, on an $I$-ray, or on an $F$-ray at a parameter at most $t^*$; so $N_{\eps_*}(\CH)\subset K$, and $\hat K$ is $\Gamma$-convex. An $F$-ray of a component $\Omega_\beta$ meets $\hat K$ in $[0,\min(t^*,R)]=[0,t^*]$, so $\partial_\beta\hat K$ is as stated (Corollary~\ref{cor:cctopology}(a),(b)). A plane of $\Sigma_\beta(\hat K)$ touches $\hat K$ at points of $\partial_\beta\hat K\subset\partial K$ (Lemma~\ref{lem:sides}(c)), so it supports $K$, with the same half-space $U_\pi$. Conversely, a plane $\pi\in\Sigma_\beta(K)$ touches $K$ at points of $\CH$ or at points within $H_\beta<R$ of $\CH$, by~(d), and these lie in $\hat K\subset K$; so $\pi\in\Sigma_\beta(\hat K)$.

(g) $N_R(\CH)$ is closed, convex and $\Gamma$-invariant, and contains $\hat K$ and $N_\eps(\CH)$, since $\eps\le\eps_\alpha\le H_\alpha\le H_F<R$. So $N_\eps(\CH)\subset K'\subset N_R(\CH)$, and $K'$ is $\Gamma$-convex. Let $\pi\in\Sigma_\alpha(K)$. If $u\in U_\pi$ and $p\in\CH$, the segment $[p,u]$ crosses $\pi$ at a point $w\ne u$, so $d(p,u)>d(p,w)\ge\eps_\alpha$ by~(e); hence $U_\pi$ misses $N_\eps(\CH)$. It also misses $\hat K\subset K$, so $K'$ lies in the closed half-space $\Hy^3\setminus U_\pi$. By~(d) and~(e), $\pi$ touches $K$ at points of $\alpha$-rays within $H_\alpha<R$ of $\CH$, which lie in $\hat K\subset K'$. So every plane of $\Sigma_\alpha(K)$ supports $K'$.

Let $(q,\nu)\in\Nb_\alpha$, let $z=\exp_q(t^*\nu)$ be its exit point from $K$, where $t^*\ge\eps_\alpha>0$, and let $\pi$ be a supporting plane of $K$ at $z$. By the overlap step, $\pi$ faces $\Omega_\alpha$, so $\pi$ supports $K'$; and $q\notin\pi$, since $\dist(\pi,\CH)\ge\eps_\alpha$. So the ray crosses $\pi$ at $z$ and stays in $U_\pi$ afterwards. Since the segment $[0,t^*]$ of the ray lies in $K$ within distance $H_\alpha<R$ of $\CH$, it lies in $\hat K\subset K'$, and the ray meets $K'$ in $[0,t^*]$. Hence $K$ and $K'$ have the same points on $\alpha$-rays, and $\partial_\alpha K'$ is the set of exit points, by Corollary~\ref{cor:cctopology}(a),(b) for $K'$, which also gives the homeomorphism onto $\Nb_\alpha$. Every exit point $z$ lies in $\partial_\alpha K$, by the argument just given. Conversely, if $\pi\in\Sigma_\alpha(K)$ touches $K$ at $z$, then $z\notin\CH$ by~(e), and $z$ lies on an $\alpha$-ray by~(d); the ray from $q(z)\notin\pi$ crosses $\pi$ at $z$, so $z$ is its exit point. Thus $\partial_\alpha K=\partial_\alpha K'$.

Finally let $\pi'\in\Sigma_\alpha(K')$. It touches $K'$ at a point of $\partial_\alpha K'=\partial_\alpha K\subset K$ (Lemma~\ref{lem:sides}(c) for $K'$). The points of $K\setminus\hat K$ are at distance greater than $R>H_F$ from $\CH$, hence lie on $I$-rays, while every point of $U_{\pi'}$ lies on an $\alpha$-ray, by~(a), since $U_{\pi'}\cap\CH=\emptyset$. So $U_{\pi'}\cap K\subset U_{\pi'}\cap\hat K\subset U_{\pi'}\cap K'=\emptyset$, and $\pi'\in\Sigma_\alpha(K)$.
\end{proof}

\begin{lemma}\label{lem:mixsides}
Let $K$ be a mixed set with $\eps_*>0$, and $\Omega_\alpha$ an $F$-component. Then the statements of Corollary~\ref{cor:cctopology}(a),(b) on $\Nb_\alpha$ and $\partial_\alpha K$, of Lemmas~\ref{lem:sides}, \ref{lem:ccG}, \ref{lem:segment} and~\ref{lem:Lstrong} on $\Sigma_\alpha=\Sigma_\alpha(K)$, of Lemmas~\ref{lem:speed}, \ref{lem:G}(a),(b), \ref{lem:idealdisc} and~\ref{lem:qfchart} in the form given by Lemma~\ref{lem:ccG}, and, if $\Omega_\alpha/\Gamma_\alpha$ is compact, of Lemma~\ref{lem:ccdual}, hold for $K$ and $\Omega_\alpha$, with the constants $\eps\le H$ of a $\Gamma$-convex set replaced by $\eps_\alpha\le H_\alpha$.
\end{lemma}

\begin{proof}
Choose $R>H_F$. By Lemma~\ref{lem:mixloc}(f), $\hat K=K\cap N_R(\CH)$ is a $\Gamma$-convex set with $\partial_\alpha\hat K=\partial_\alpha K$ and $\Sigma_\alpha(\hat K)=\Sigma_\alpha(K)$, which has the same supporting planes as $K$ at the points of $\partial_\alpha K$. The cited statements concern only $\Sigma_\alpha$, $\partial_\alpha K$, $\Nb_\alpha$, $\Omega_\alpha$ and the maps between them, so they hold for $K$ with the constants of $\hat K$; it remains to replace these constants by $\eps_\alpha$ and $H_\alpha$ where they enter. In Lemma~\ref{lem:G}(a),(b), $P_{f(q,\nu)}(q,\nu)\in\Sigma_\alpha(K)$ lies at distance $f(q,\nu)$ from $\CH$, so $\eps_\alpha\le f\le H_\alpha$ by Lemma~\ref{lem:mixloc}(d),(e); in Lemma~\ref{lem:idealdisc}, the lower bound is Lemma~\ref{lem:mixloc}(e); and in Lemma~\ref{lem:speed}, $H$ appears in the bound $\dist(z,\CH)\le H$ for the touching points $z$ of planes of $\Sigma_\alpha$, and these points satisfy $z\notin\CH$ and $\dist(z,\CH)\le H_\alpha$ by Lemma~\ref{lem:mixloc}(d),(e). In Lemma~\ref{lem:qfchart}, part~(a) applies the inclusion in $N_H(\CH)$ in a half-space that misses $g\CH$ and whose ideal disc lies in $g\Omega_\alpha$, where Lemma~\ref{lem:mixloc}(a) gives the bound $H_\alpha$; part~(b) uses that the closure of $gK$ meets the sphere outside a closed disc in $g\Omega_\alpha$, which holds by Lemma~\ref{lem:mixloc}(b); parts~(c)--(f) are local. In Lemma~\ref{lem:Lstrong}, a supporting plane of $K$ touches $K$ in $\{\dist(\cdot,\CH)<R\}$, so it supports $\hat K$.
\end{proof}

\begin{definition}\label{def:mixdual}
Let $K$ be a mixed set, and $\Omega_\alpha$ an $F$-component with $\eps_\alpha>0$ and $\Omega_\alpha/\Gamma_\alpha$ compact. Let $K'$ be as in Lemma~\ref{lem:mixloc}(g). The \emph{dual surface} of the side $\partial_\alpha K$ is $\Sigma_\alpha(K)=\Sigma_\alpha(K')$, with its intrinsic metric (\S\ref{sec:dual}), and its \emph{dual metric} is $X_\alpha=\Sigma_\alpha(K)/\Gamma_\alpha$, with the quotient metric. Let $\tilde G_\alpha\colon\partial_\alpha K\to\Sigma_\alpha(K)$ be the map $z\mapsto P_{f(q(z),\nu(z))}(q(z),\nu(z))$ of~\S\ref{sec:ccsets} for $K'$, and $G_\alpha$ the induced map of quotients. If $S$ is a closed surface and $h_S\colon S\to\partial_\alpha K/\Gamma_\alpha$ a homeomorphism, an isometry $\psi$ from $X_\alpha$ onto a metric on $S$ is \emph{in the marking class of $h_S$} if $\psi\circ G_\alpha\circ h_S$ is isotopic to the identity of $S$.
\end{definition}

By Lemmas~\ref{lem:ccG} and~\ref{lem:ccdual} for $K'$, $X_\alpha$ is a closed surface homeomorphic to $\Omega_\alpha/\Gamma_\alpha$, and $\tilde G_\alpha$ is a $\Gamma_\alpha$-equivariant homeomorphism. By Lemma~\ref{lem:mixloc}(g), $f(q,\nu)$ is the unique $s$ with $P_s(q,\nu)\in\Sigma_\alpha(K)$, so these objects depend neither on $R$ nor on $\eps$; and if $\eps_*>0$, they coincide with those defined through the $\Gamma$-convex set $\hat K$ of Lemma~\ref{lem:mixloc}(f), which has the same supporting planes facing $\Omega_\alpha$.

\subsection{Data, realizations and the theorem}\label{sec:mixthm}
From now on, $M$ is a compact connected orientable $3$-manifold with
\[
\partial M=T_1\sqcup\dots\sqcup T_c\sqcup\partial_0M,\qquad\partial_0M=S_1\sqcup\dots\sqcup S_r,
\]
where $c\ge0$, the $T_a$ are tori, $r\ge2$, the surfaces $S_l$ have genera $g_l\ge2$, and $\partial_0M$ is incompressible in $M$. If $c=0$, we assume that $\mathrm{int}\,M$ admits a convex co-compact hyperbolic metric; if $c\ge1$, that it carries an admissible structure (\S\ref{sec:gffill}), as in Theorem~6. We write $c$ for the number of tori, since $k$ will index the dual sides. Put $M^\circ=M\setminus(T_1\cup\dots\cup T_c)$. We fix a partition $\{1,\dots,r\}=I\sqcup J\sqcup\mathcal K$, any part of which may be empty, and put $F=J\cup\mathcal K$, $\partial_IM=\bigcup_{i\in I}S_i$, $\partial_FM=\bigcup_{l\in F}S_l$ and $M^\circ_I=M^\circ\setminus\partial_IM$. Indices $l$ range over $\{1,\dots,r\}$, and $i$, $j$, $k$ over $I$, $J$, $\mathcal K$. Base points, the coverings $\tilde S_l\subset\tilde M$ and the groups $\Pi_l\subset\pi_1M$ are as in~\S\ref{sec:ccsets}; since $S_l$ is incompressible, $\tilde S_l\to S_l$ is the universal covering, with deck group $\Pi_l\cong\pi_1S_l$.

The \emph{data} are $X=(c_i,d_j,d^*_k)$, where $c_i\in\Teich(S_i)$ is a conformal structure on $S_i$, $d_j$ is a CBB$(-1)$ metric on $S_j$, and $d^*_k$ is a length metric on $S_k$ of curvature at most $1$ in the sense of Alexandrov without closed geodesics of length at most $2\pi$ that are contractible in $M$, that is, contractible in $S_k$.

Let $\varrho\colon\pi_1M\to\PSL$ be faithful, with image $\Gamma$, and let $\bar h\colon M^\circ\to\bar N=(\Hy^3\cup\Omega)/\Gamma$ be a homeomorphism inducing $\varrho$, with $\varrho$-equivariant lift $\tilde{\bar h}$, which maps $\partial_0M$ onto $\Omega/\Gamma$. Let $\Omega_{(l)}$ be the component of $\Omega$ containing $\tilde{\bar h}(\tilde S_l)$; its stabilizer is $\Gamma_{(l)}=\varrho(\Pi_l)$, and every component of $\Omega$ is a $\Gamma$-translate of exactly one $\Omega_{(l)}$. We say that the translates of $\Omega_{(l)}$ are \emph{of type $l$}, and call the components of type $i\in I$ the $I$-components and the others the $F$-components, as in~\S\ref{sec:mixsets}; these are the \emph{types defined by $\bar h$}.

\begin{definition}\label{def:mixreal}
A \emph{realization} of $X$ is a triple $(N,Q,h)$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $N=\Hy^3/\Gamma$, where $\Gamma=\varrho(\pi_1M)$ for a faithful representation $\varrho\colon\pi_1M\to\PSL$ which is convex co-compact if $c=0$, and geometrically finite with maximal parabolic subgroups exactly the conjugates of the groups $\varrho(\pi_1T_a)$ if $c\ge1$; $\bar N=(\Hy^3\cup\Omega)/\Gamma$ is its Kleinian manifold. $Q=K/\Gamma$ is a closed convex subset of $N$ containing $\CC(N)$, where $K$ is a $\Gamma$-invariant closed convex set.
\item $h\colon M^\circ_I\to Q$ is a homeomorphism with a $\varrho$-equivariant lift $\tilde h$; $h$ carries the end at each $T_a$ onto the cusp of $\varrho(\pi_1T_a)$, and it extends, by collars of $\partial_FM$ and $\partial Q$, to a homeomorphism $\mathrm{int}\,M\to N$ and to an orientation-preserving homeomorphism $\bar h\colon M^\circ\to\bar N$ inducing $\varrho$.
\item $K$ is a mixed set for the types defined by $\bar h$; $\tilde h(\tilde S_l)=\partial_{\Omega_{(l)}}K$ for $l\in F$; and $\partial Q=\bigsqcup_{l\in F}h(S_l)$, a compact surface.
\item For $j\in J$, $h|_{S_j}$ is an isometry from $(S_j,d_j)$ onto $h(S_j)$ with the intrinsic metric of $\partial Q$.
\item For $k\in\mathcal K$, $\eps_{\Omega_{(k)}}>0$, and the dual metric of $h(S_k)=\partial_{\Omega_{(k)}}K/\Gamma_{(k)}$ (Definition~\ref{def:mixdual}) is isometric to $(S_k,d^*_k)$ by an isometry in the marking class of $h|_{S_k}$.
\item For $i\in I$, the conformal structure of $\bar h(S_i)=\Omega_{(i)}/\Gamma_{(i)}$, pulled back by $\bar h$, is isotopic to $c_i$.
\end{enumerate}
\end{definition}

By~(c), $Q$ contains, for each $i\in I$, the image in $N$ of the $\Omega_{(i)}$-region, the \emph{$I$-end} facing $\bar h(S_i)$; by~(e) and Lemma~\ref{lem:mixloc}(g), $h(S_k)$ lies at distance at least $\eps_{\Omega_{(k)}}>0$ from $\CC(N)$. As in Theorem~8, $\partial\CC(N)$ denotes the frontier of $\CC(N)$ in $N$, which is $\CC(N)$ itself if $\CC(N)$ is a surface.

\begin{theoremten}\headlabel{10}{thm:mix}
Let $M$, $I$, $J$, $\mathcal K$ and $X$ be as above.
\begin{enumerate}[label=(\alph*)]
\item If $c=0$ and $I\cup\mathcal K\ne\emptyset$, or if $c\ge1$ and $J\cup\mathcal K\ne\emptyset$, then $X$ has a realization $(N,Q,h)$. Moreover, for $j\in J$, $h(S_j)\subset\CC(N)$ if and only if $d_j$ is hyperbolic, and then $h(S_j)$ is a component of $\partial\CC(N)$; and $Q$ lies in a bounded neighbourhood of $\CC(N)$ if and only if $I=\emptyset$.
\item If $c=0$ and $I=\mathcal K=\emptyset$, then $X$ is a CBB$(-1)$ metric on $\partial M$; it has a realization as in Theorem~8(i) unless $M\cong S\times[0,1]$ and $X$ is proto-Fuchsian, in which case it has a degenerate realization.
\end{enumerate}
\end{theoremten}

We prove Theorem~10 for $c=0$ in~\S\S\ref{sec:mixfinite}--\ref{sec:mixident}, and for $c\ge1$ in~\S\S\ref{sec:mixgf}--\ref{sec:mixgfident}.

\subsection{The finite-stage convex sets}\label{sec:mixfinite}
In this subsection $c=0$; in~\S\ref{sec:mixgf} its results are applied to the fillings of $M$. \emph{Smooth data} are $X'=(c_i,h_j,h^*_k)$, where $h_j$ is a Riemannian metric on $S_j$ of curvature greater than $-1$ and $h^*_k$ a Riemannian metric on $S_k$ of curvature less than $1$ whose contractible closed geodesics have length greater than $2\pi$. We use the theorem of Chen and Schlenker in the following form.

\begin{theorem}[{from~\cite[Theorem~1.6 and Definition~4.2]{CS25}}]\label{thm:mixCS}
For smooth data $X'$ there are:
\begin{enumerate}[label=(R\arabic*)]
\item a faithful convex co-compact representation $\varrho\colon\pi_1M\to\PSL$, with image $\Gamma$, and an orientation-preserving homeomorphism $\bar\jmath\colon M\to\bar N=(\Hy^3\cup\Omega)/\Gamma$ inducing $\varrho$;
\item for each $l\in F$, a smooth closed strictly convex surface $S'_l$ in the component $E_l$ of $N\setminus\CC(N)$ facing the boundary component $A_l=\bar\jmath(S_l)$ of $\bar N$, where $N=\Hy^3/\Gamma$, and an embedding $\omega_l\colon S_l\to N$ with image $S'_l$ which is isotopic to $\bar\jmath|_{S_l}$ through embeddings into $\bar N$;
\item a closed geodesically convex subset $C\subset N$ whose frontier is $\bigsqcup_{l\in F}S'_l$ and which contains $\CC(N)$ and the ends $E_i$, $i\in I$;
\end{enumerate}
such that
\begin{enumerate}[label=(R\arabic*),start=4]
\item for $i\in I$, the conformal structure of $A_i$, pulled back by $\bar\jmath$, is isotopic to $c_i$;
\item for $j\in J$, the pull-back by $\omega_j$ of the induced metric of $S'_j$ is isotopic to $h_j$, and for $k\in\mathcal K$, the pull-back by $\omega_k$ of the third fundamental form of $S'_k$ is isotopic to $h^*_k$.
\end{enumerate}
\end{theorem}

In this situation, for $l\in F$ let $\Omega_\alpha=\Omega_{(l)}$ be the component of type $l$ defined by $\bar\jmath$, and $\Gamma_\alpha=\varrho(\Pi_l)$. Since $\tilde{\bar\jmath}$ maps the simply connected surface $\tilde S_l$ homeomorphically onto $\Omega_\alpha$, $\Omega_\alpha$ is simply connected. The preimage of $E_l$ is the union of the translates of the $\alpha$-region, so by Lemma~\ref{lem:normalrays}(a), $\Phi$ identifies $E_l$ with $\Phi(\Nb_\alpha\times(0,\infty))/\Gamma_\alpha$ and $\bar E_l=E_l\cup A_l$ with $\Phi(\Nb_\alpha\times(0,\infty])/\Gamma_\alpha$, and the map $p_l\colon\bar E_l\to A_l$ induced by $\Phi((q,\nu),t)\mapsto e(q,\nu)$ is a deformation retraction.

Theorem~1.6 of~\cite{CS25}, which applies since $r\ge2$ and $\partial M$ is incompressible, and which allows any of $I$, $J$, $\mathcal K$ to be empty, gives~(R1), (R4) and~(R5), with smooth surfaces $S'_l$ in the ends $E_l$~\cite[Definition~4.2]{CS25} and embeddings $\omega_l$ as in~(R2); the rest of~(R2) and~(R3) follow. Indeed, by the Gauss equation the curvature of the induced metric of $S'_l$ is $-1+\det B$, where $B$ is the shape operator, and that of its third fundamental form, when it is a metric, is $1-1/\det B$, by the proof of Lemma~\ref{lem:gaussIII}, valid whenever $B$ is invertible; by~(R5), $\det B>0$ for every $l\in F$, so $S'_l$ is locally strictly convex. Its convex side faces $\CC(N)$. Otherwise, since $S'_l$ separates $E_l\cong A_l\times(0,\infty)$ (a closed two-sided surface separates if its mod~$2$ intersection number with every closed curve vanishes; this number is a homotopy invariant, and every closed curve in $E_l$ is homotopic to one that misses the compact surface $S'_l$), the closure of the component of $E_l\setminus S'_l$ adjacent to $A_l$ would be convex near each of its points; a component of its preimage would then be convex by the local-to-global principle~\cite{Tietze28}, and as its closure in $\bar B^3$ contains a translate $g\Omega_\alpha$, it would contain $\CH(\partial g\Omega_\alpha)\ne\emptyset$, whereas it lies in the $g\alpha$-region, which misses $\CH$. So the closure $C$ of the component of $N\setminus\bigsqcup_lS'_l$ that contains $\CC(N)$ is convex near each of its points; its preimage, which is connected since each of its components maps onto $C$ and so meets the connected preimage $\CH$ of $\CC(N)$, is convex by the same principle; and $C$ contains the ends $E_i$, $i\in I$, which miss the surfaces $S'_l$. The principle is stated for closed subsets of $\R^n$; it applies, in the Klein model, where geodesics are segments, to every connected closed subset $Y$ of $\Hy^3$ that is convex near each of its points: two points of $Y$ are joined by a polygonal path in $Y$ ($Y$ being connected and convex near each of its points), which lies in a ball $\{|z|\le s\}$ with $s<1$, and the component of $Y\cap\{|z|\le s\}$ that contains this path is closed in $\R^3$ and convex near each of its points, hence convex, so it contains the segment joining the two points.

\begin{lemma}\label{lem:mixdich}
Let $\varrho$, $\Gamma$ and $\bar h\colon M^\circ\to\bar N$ be as in~\S\ref{sec:mixthm}, with the components $\Omega_{(l)}$, their stabilizers $\Gamma_{(l)}$ and the types defined by $\bar h$. Let $s\in\{1,\dots,r\}$, and let $W\ne\Omega_{(s)}$ be a component of $\Omega$ stabilized by $\Gamma_{(s)}$. Then $\Lambda$ is a Jordan curve, $\Omega=\Omega_{(s)}\sqcup W$, $r=2$, and $W$ is of the type other than $s$. In particular, a component of type $s$ stabilized by $\Gamma_{(s)}$ is $\Omega_{(s)}$.
\end{lemma}

\begin{proof}
Write $W=\gamma\Omega_{(l)}$ with $\gamma\in\Gamma$. Then $\Stab(W)=\gamma\Gamma_{(l)}\gamma^{-1}\cong\pi_1S_l$, a closed surface group, and $\Gamma_{(s)}\cong\pi_1S_s$ is a subgroup of it. It is not free, so it has finite index, since a subgroup of infinite index of a closed surface group is free. So $W/\Gamma_{(s)}$ is a finite covering of the compact surface $W/\Stab(W)$, hence compact, and so is $\Omega_{(s)}/\Gamma_{(s)}$. As in the proof of Lemma~\ref{lem:gfmatch}, $W$ and $\Omega_{(s)}$ are then components of $\Omega(\Gamma_{(s)})\supset\Omega$, and by Maskit's theorem the finitely generated group $\Gamma_{(s)}$ is quasi-Fuchsian, with $\Lambda(\Gamma_{(s)})$ a Jordan curve and $\Omega(\Gamma_{(s)})=\Omega_{(s)}\sqcup W$. Since $\Gamma_{(s)}\subset\Gamma$, $\Omega\subset\Omega(\Gamma_{(s)})=\Omega_{(s)}\sqcup W\subset\Omega$, so $\Omega$ has exactly two components and $\Lambda=\Lambda(\Gamma_{(s)})$. The $r$ components $\Omega_{(1)},\dots,\Omega_{(r)}$ lie in distinct $\Gamma$-orbits, so $r\le2$; hence $r=2$, and $\Omega_{(s)}$ and $W$ are the two components, of the two types.
\end{proof}

\begin{lemma}\label{lem:mixhtpy}
In the situation of Theorem~\ref{thm:mixCS}, let $l\in F$.
\begin{enumerate}[label=(\alph*)]
\item $\omega_l$ is homotopic to $\bar\jmath|_{S_l}$ in $\bar E_l$, and the inclusion $S'_l\to E_l$ is a homotopy equivalence.
\item If $\tau,\tau'\colon S_l\to S'_l$ are homeomorphisms whose compositions with the inclusion $S'_l\to\bar E_l$ are homotopic, then $\tau$ and $\tau'$ are isotopic.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $\tilde E=\Phi(\Nb_\alpha\times(0,\infty])\cong\Omega_\alpha\times(0,\infty]$, which is contractible. Its translates $\gamma\tilde E$, $\gamma\notin\Gamma_\alpha$, are disjoint from it, and $\bar E_l=\tilde E/\Gamma_\alpha$; so $\bar E_l$ is aspherical, and $\bar E_l\to\bar N$ is $\pi_1$-injective with image $\Gamma_\alpha$. Let $\tilde H_s\colon\tilde S_l\to\Hy^3\cup\Omega$, $s\in[0,1]$, be the lift of the isotopy of~(R2) starting at $\tilde{\bar\jmath}|_{\tilde S_l}$. For $\gamma\in\Pi_l$ and $x\in\tilde S_l$, the paths $s\mapsto\tilde H_s(\gamma x)$ and $s\mapsto\varrho(\gamma)\tilde H_s(x)$ lift the same path and have the same initial point, so each $\tilde H_s$ is $\varrho|_{\Pi_l}$-equivariant. The map $\tilde H_1$ lifts $\omega_l$, so its connected image lies in a component of the preimage of $S'_l\subset E_l$, hence in $g_0\tilde E$ for some $g_0\in\Gamma$, and equivariance gives $\Gamma_\alpha\subset\Stab_\Gamma(g_0\tilde E)=g_0\Gamma_\alpha g_0^{-1}$. So $\Gamma_\alpha$ stabilizes the component $g_0\Omega_\alpha$ of type $l$, which is therefore $\Omega_\alpha$ by Lemma~\ref{lem:mixdich}; so $g_0\in\Gamma_\alpha$, and $\tilde H_1$ and $\tilde{\bar\jmath}|_{\tilde S_l}$ are $\varrho|_{\Pi_l}$-equivariant maps into $\tilde E$. They are equivariantly homotopic in $\tilde E$: push $\tilde H_1$ to $\Omega_\alpha$ along the normal rays, and join the result to $\tilde{\bar\jmath}|_{\tilde S_l}$ by the geodesics of the $\Gamma_\alpha$-invariant Poincar\'e metric of the disc $\Omega_\alpha$. This descends to a homotopy from $\omega_l$ to $\bar\jmath|_{S_l}$ in $\bar E_l$. As $\bar\jmath|_{S_l}$ is a homeomorphism onto $A_l$, which is a deformation retract of $\bar E_l$, the map $\omega_l\colon S_l\to\bar E_l$ is a homotopy equivalence; hence so are the inclusions of $S'_l$ into $\bar E_l$ and into $E_l$, since $E_l\to\bar E_l$ is a homotopy equivalence.

(b) The maps $p_l\circ\tau$ and $p_l\circ\tau'$ are homotopic. By~(a), $p_l|_{S'_l}\colon S'_l\to A_l$ is a homotopy equivalence; composing with a homotopy inverse gives $\tau\simeq\tau'$, and homotopic homeomorphisms of a closed surface are isotopic~\cite{Epstein66}.
\end{proof}

\begin{lemma}\label{lem:mixfinite}
In the situation of Theorem~\ref{thm:mixCS}, let $K\subset\Hy^3$ be the preimage of $C$. Then $K$ is a mixed set for the types defined by $\bar\jmath$, $\CH\subset\mathrm{int}\,K$, and:
\begin{enumerate}[label=(\alph*)]
\item $\partial K$ is the preimage of $\bigsqcup_lS'_l$, a smooth surface with positive definite second fundamental form, disjoint from $\CH$; and $\eps=\dist(\partial K,\CH)$ and $H^{\max}=\max_{\partial K}\dist(\cdot,\CH)$ satisfy $0<\eps\le\eps_*$ and $H_F\le H^{\max}<\infty$, and $N_\eps(\CH)\subset K$;
\item every $F$-ray meets $\partial K$ only at its exit point;
\item for every $F$-component $\Omega_\alpha$, $\partial_\alpha K$ is a component of $\partial K$, which covers $S'_l$ if $\Omega_\alpha$ is of type $l$, and its stabilizer is $\Gamma_\alpha$; the sets $\partial_\alpha K$ are the components of $\partial K$; and $t^*$ is continuous on $\Nb_F$;
\item at every $z\in\partial_\alpha K$, the tangent plane of $\partial K$ is the unique supporting plane of $K$, and it faces $\Omega_\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
$K$ is closed, $\Gamma$-invariant, and convex by~(R3), and $\partial K$ is the preimage of the frontier of $C$, smooth and strictly convex by~(R2). Since $S'_l\subset E_l\subset N\setminus\CC(N)$, $\partial K\cap\CH=\emptyset$; as $\CC(N)\subset C$, $\CH\subset K$, hence $\CH\subset\mathrm{int}\,K$. The function $\dist(\cdot,\CH)$ is $\Gamma$-invariant, continuous and positive on $\partial K$, and $\partial K/\Gamma$ is compact, so $\eps>0$ and $H^{\max}<\infty$. If $\dist(y,\CH)<\eps$, the segment from $q(y)$ to $y$ stays within distance $\eps$ of $\CH$, so it misses $\partial K$; it starts in $\mathrm{int}\,K$, so $y\in K$. Hence $N_\eps(\CH)\subset K$.

Let $\rho(t)=\exp_q(t\nu)$ be a normal ray; then $\dist(\rho(t),\CH)=t$. If $(q,\nu)$ is an $I$-ray, of a component $\Omega_\alpha$ of type $i$, its points with $t>0$ lie in the $\alpha$-region, whose image in $N$ is $E_i\subset C$; so $\rho\subset K$. Let $(q,\nu)\in\Nb_\alpha$ with $\Omega_\alpha$ of type $l\in F$, and let $\tilde S$ be a component of the preimage of $S'_l$ in the $\alpha$-region. It is $\Gamma_\alpha$-invariant, since $S'_l\to E_l$ is $\pi_1$-surjective (Lemma~\ref{lem:mixhtpy}(a)). The map $\tilde S\to\Nb_\alpha$, $\Phi((q',\nu'),t)\mapsto(q',\nu')$, is $\Gamma_\alpha$-equivariant, and it descends to the map $p_l|_{S'_l}\colon S'_l\to A_l$ (up to the homeomorphism induced by $e$), a homotopy equivalence of closed surfaces, hence surjective; so $\tilde S\to\Nb_\alpha$ is surjective, and $\rho$ meets $\partial K$ at a point $z=\rho(t_0)$. A point $w$ of $\rho$ beyond $z$ in $K$ would put $z$ in the interior of the convex hull of $B(q,\eps)\cup\{w\}\subset K$, which is impossible; and $\rho([0,t_0])\subset K$ by convexity. So $\rho$ meets $K$ in $[0,t_0]$ and $\partial K$ only at $z$, and $t^*=t_0=\dist(z,\CH)\in[\eps,H^{\max}]$. This proves that $K$ is a mixed set, (a) and~(b).

(c) By~(b), $x\mapsto\exp(t^*(x))$ is a bijection from $\Nb_\alpha$ onto the intersection of $\partial K$ with the $\alpha$-region, with continuous inverse $z\mapsto(q(z),\nu(z))$. This intersection is open in the surface $\partial K$, and $\Nb_\alpha\cong\Omega_\alpha$ is a surface, so by invariance of domain the bijection is a homeomorphism, and $t^*(x)=\dist(\exp(t^*(x)),\CH)$ is continuous. By Lemma~\ref{lem:mixloc}(g), the intersection is $\partial_\alpha K$. The sets $\partial_\alpha K$ are connected, open in $\partial K$, pairwise disjoint, and they cover $\partial K$, by Lemma~\ref{lem:mixloc}(c); so they are its components. A component of the preimage of $S'_l$ in the $\alpha$-region is therefore equal to $\partial_\alpha K$, which covers $S'_l$. The equivariance of $\Phi$ and $e$ gives $\gamma\,\partial_\alpha K=\partial_{\gamma\alpha}K$, so the stabilizer is $\Gamma_\alpha$.

(d) Since $\partial K$ is smooth, its tangent plane at $z$ is the unique supporting plane of $K$ at $z$, and since $z\in\partial_\alpha K$, this plane faces $\Omega_\alpha$.
\end{proof}

\subsection{Approximation and realization}\label{sec:mixapprox}
Let $X$ be data as in~\S\ref{sec:mixthm}, with $c=0$ and $F\ne\emptyset$. By~\cite[Lemmas~1.13 and~1.14]{Slutskiy18}, combined by a diagonal argument, there are $C^\infty$ metrics $d_{j,n}$ on $S_j$ of curvature greater than $-1$ with $\mu_n=\max_j\|d_{j,n}-d_j\|_\infty\to0$, and, after discarding finitely many $n$ as there, Lemma~\ref{lem:inddata}(a)--(d) holds for every $j\in J$, with $D_j=\sup_n\diam(S_j,d_{j,n})$ and $A_j=2\pi(\cosh D_j-1)$, as in~\S\ref{sec:indsetting}, since Lemma~\ref{lem:inddata} and its proof treat each surface separately. If $\mathcal K\ne\emptyset$, let $L_0$, $\mu_0$ and $\sigma_0$ be the constants of~\S\ref{sec:setting}, computed from the metrics $d^*_k$; applying~\cite[Proposition~A.1, Remark~A.2, Lemmas~9.3 and~9.4]{PaperH} and the rescaling of~\cite[\S9.2]{PaperH} to each $(S_k,d^*_k)$, as in~\S\ref{sec:setting}, gives $C^\infty$ metrics $d_{k,n}$ on $S_k$ with properties (1)--(5) of~\S\ref{sec:setting}, with $S$ and $d_\pm$ replaced by $S_k$ and $d^*_k$. Property~(6) of~\S\ref{sec:ccsetting} holds trivially, since $S_k$ is incompressible, and Lemma~\ref{lem:kernelcover} holds for every $k\in\mathcal K$.

For each $n$, the data $X_n=(c_i,d_{j,n},d_{k,n})$ satisfy the hypotheses of Theorem~\ref{thm:mixCS}, by property~(1). Let $\varrho_n$, $\Gamma_n$, $\bar\jmath_n$, $S'_{l,n}$, $\omega_{l,n}$ and $C_n$ be given by that theorem, and let $K_n$ be the preimage of $C_n$, a mixed set by Lemma~\ref{lem:mixfinite}, with constants $\eps_n$ and $H_n^{\max}$; the types are those defined by $\bar\jmath_n$, and $\Omega_{n,l}=\Omega_{(l)}$. We use the notation of~\S\S\ref{sec:ccsetting} and~\ref{sec:indsetting}, with the following changes. Put $R_n=H^{\max}_n+1$ and $\hat K_n=K_n\cap N_{R_n}(\CH_n)$, a $\Gamma_n$-convex set with the same $F$-sides and the same supporting planes at their points as $K_n$ (Lemma~\ref{lem:mixloc}(f)); let $\hat F_n\colon\hat K_n\to\Hy^3\cup\Omega_n$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c), and put $\mathrm{dev}_n=\hat F_n^{-1}\circ\tilde{\bar\jmath}_n\colon\tilde M\to\hat K_n$, a $\varrho_n$-equivariant orientation-preserving homeomorphism with $\mathrm{dev}_n(\tilde S_l)=\partial_{\Omega_{n,l}}\hat K_n$. For $l\in F$, put $\partial_{(l)}K_n=\partial_{\Omega_{n,l}}K_n=\partial_{\Omega_{n,l}}\hat K_n$ and $\Gamma_{n,l}=\varrho_n(\Pi_l)$, and let $H_n^{(l)}$ and $\eps_n^{(l)}$ be the maximum and the minimum of $\dist(\cdot,\CH_n)$ on $\partial_{(l)}K_n$, which are $H_\alpha$ and $\eps_\alpha$ for $\Omega_\alpha=\Omega_{n,l}$ (Lemma~\ref{lem:mixfinite}(c)).

By Lemma~\ref{lem:mixfinite}(c), $p_l|_{S'_{l,n}}$ is a homeomorphism onto $A_l$, so $\tau_{l,n}=(p_l|_{S'_{l,n}})^{-1}\circ\bar\jmath_n|_{S_l}$ is a homeomorphism $S_l\to S'_{l,n}$. Sliding along the normal rays shows that $\tau_{l,n}$ is homotopic to $\bar\jmath_n|_{S_l}$ in $\bar E_l$, so by Lemma~\ref{lem:mixhtpy} it is isotopic to $\omega_{l,n}$, and~(R5) holds with $\tau_{l,n}$ in place of $\omega_{l,n}$. Since $\hat F_n=e\circ(q,\nu)$ on $\partial\hat K_n$, $\mathrm{dev}_n$ maps $x\in\tilde S_l$ to the exit point of the normal ray ending at $\tilde{\bar\jmath}_n(x)$, so $\mathrm{dev}_n|_{\tilde S_l}$ lifts $\tau_{l,n}$. Hence there are isometries $\iota_{n,l}$ from $S_l$, with the pull-back by $\tau_{l,n}$ of the induced metric ($l\in J$) or of the third fundamental form ($l\in\mathcal K$) of $S'_{l,n}$, onto $(S_l,d_{l,n})$, isotopic to the identity. Let $\tilde\imath_n\colon\tilde S_l\to\tilde S_l$ be the lift of $\iota_{n,l}$ obtained by lifting an isotopy from the identity; it commutes with $\Pi_l$.

For $j\in J$, as in~\S\ref{sec:indsetting}, $f_{n,j}=\mathrm{dev}_n\circ\tilde\imath_n^{-1}\colon(\tilde S_j,\tilde d_{j,n})\to(\partial_{(j)}K_n,I_n)$ is a $\varrho_n|_{\Pi_j}$-equivariant isometry onto $\partial_{(j)}K_n$ with its intrinsic metric $I_n$, and it induces an isometry from $(S_j,d_{j,n})$ onto $\partial_{(j)}K_n/\Gamma_{n,j}$. For $k\in\mathcal K$, as in~\S\ref{sec:ccsetting}, put $\Sigma_{n,k}=\Sigma_{\Omega_{n,k}}(K_n)$ and $X_{n,k}=\Sigma_{n,k}/\Gamma_{n,k}$. As there, by Lemmas~\ref{lem:mixfinite}(d) and~\ref{lem:mixsides}, $\tilde\Phi_{n,k}=\tilde\imath_n\circ\mathrm{dev}_n^{-1}\circ\mathrm{Gauss}_n^{-1}$ is a $\varrho_n|_{\Pi_k}$-equivariant isometry from $(\Sigma_{n,k},d_{\Sigma_{n,k}})$ onto $(\tilde S_k,\tilde d_{k,n})$, which descends to an isometry $\psi_{n,k}\colon X_{n,k}\to(S_k,d_{k,n})$. The domes $\mathcal D_{n,l}$, the folding maps $\varpi_{n,l}$, the surfaces $\partial_l\CC_n=\mathcal D_{n,l}/\Gamma_{n,l}$ with their hyperbolic metrics $m_{n,l}$, marked through $z\mapsto q(z)$ on $\partial_{(l)}K_n$, and the marked conformal boundary $Y_n\in\Teich(\partial M)=\prod_l\Teich(S_l)$, marked through $\bar\jmath_n|_{\partial M}$, are as in~\S\S\ref{sec:ccsetting} and~\ref{sec:indsetting}. By~(R4), $Y_{n,i}=c_i$ for all $n$ and $i\in I$. Since $\Omega_{n,l}$ is simply connected, $\mathcal D_{n,l}$ is isometric to $\Hy^2$ (Lemma~\ref{lem:domes}(c)). Put $A_0=\sup_n\max_k(|S_k|_{d_{k,n}}+4\pi(g_k-1))$, which is finite by property~(3); then $\mathrm{area}(\partial_{(k)}K_n/\Gamma_{n,k})\le A_0$ by Lemma~\ref{lem:gaussIII}.

\subsection{Compactness, side by side}\label{sec:mixbounds}
The bounds of~\S\S\ref{sec:ccA}--\ref{sec:ccB} and~\S\S\ref{sec:inddist}--\ref{sec:indconf} are proved separately for each side, from the data on that side, and the only change that the mixed setting requires in their proofs is the use of Lemmas~\ref{lem:mixloc} and~\ref{lem:mixsides} in place of the inclusion $K_n\subset N_{H_n}(\CH_n)$.

For every $n$ and $j\in J$,
\[
H_n^{(j)}\le H_J=\max_{j\in J}\Big(D_j+\mathrm{arcosh}\big((A_j/4\pi(g_j-1))^{1/2}\big)\Big).
\]
Indeed, parts~(a) and~(b) of Proposition~\ref{prop:inddist} hold for every $j\in J$: part~(b) follows from the isometry $f_{n,j}$ and the $1$-Lipschitz function $\dist(\cdot,\CH_n)$ on $\partial_{(j)}K_n$, and part~(a) from Lemma~\ref{lem:indcontract}, which holds for every closed convex set, the homotopy equivalence $\partial_{(j)}K_n/\Gamma_{n,j}\to\partial_j\CC_n$ of Lemma~\ref{lem:domes}(c) for the $\Gamma_n$-convex set $\hat K_n$, whose side facing $\Omega_{n,j}$ is $\partial_{(j)}K_n$, and $\mathrm{area}(\partial_j\CC_n)=4\pi(g_j-1)$.

\begin{proposition}\label{prop:mixdistK}
For every $k\in\mathcal K$, $\sup_nH_n^{(k)}<\infty$.
\end{proposition}

\begin{proof}
We follow the proof of Proposition~\ref{prop:ccA}, taking the maximum over one side. Suppose that $H_n=H_n^{(k)}\to\infty$ for some $k$, along a subsequence. Choose $x_n\in\partial_{(k)}K_n$ with $\dist(x_n,\CH_n)=H_n$, which exists since $\partial_{(k)}K_n/\Gamma_{n,k}$ is compact, and normalize as in the proof of Proposition~\ref{prop:A}, with $x_n=o$, $p_n=q(x_n)$ and $B_n$ the closed half-space containing $\CH_n$ bounded by the plane through $p_n$ orthogonal to $[x_n,p_n]$. Statement~(N5) of the proof of Proposition~\ref{prop:ccA} holds for $\Omega_{n,k}$, by the same argument: the disc $D(0,e^{H_n})$ misses $\CH_n$, and the downward ray from $o$ continues the normal ray of $(q(o),\nu(o))$, which lies in $\Nb_{\Omega_{n,k}}$ by Lemma~\ref{lem:mixfinite}(c). Statements~(N2) and~(N3) concern $\CH_n$ alone. Statements~(N1), (N4) and~(N7) are replaced by the following.

\emph{(N1$'$)} $K_n\subset N_{H_n}(B_n)$. Indeed, $U=D(0,e^{H_n})$ is an open half-space that misses $\CH_n\subset B_n$, and its ideal disc lies in $\Omega_{n,k}$ by~(N5). By Lemma~\ref{lem:mixloc}(a), $K_n\cap U\subset N_{H_n}(\CH_n)\subset N_{H_n}(B_n)$, since $H_\alpha=H_n$ for $\Omega_\alpha=\Omega_{n,k}$; and $K_n\setminus U\subset B_n$.

\emph{(N4$'$)} The tangent plane $\Pi'_n=\partial D(0,1)$ of $E_n=\partial N_{H_n}(\CH_n)$ at $o$ is also the tangent plane at $o$ of the boundary of the convex set $N_{H_n}(B_n)$, which contains $K_n$ by~(N1$'$); so $\Pi'_n$ supports $K_n$ at $o$. It is the unique supporting plane of $K_n$ at $o$, so it lies in $\Sigma_{n,k}$ by Lemma~\ref{lem:mixfinite}(d).

\emph{(N7$'$)} For every $F$-component $\Omega'\ne\Omega_{n,k}$ of $\Omega_n$, the side $\partial_{\Omega'}K_n$ leaves every compact set, and $\partial K_n\cap B(o,R)\subset\partial_{(k)}K_n$ for large $n$. The proof of~(N7) applies to each such side, with Lemma~\ref{lem:mixfinite}(d) in place of Lemma~\ref{lem:sides}(c), and every point of $\partial K_n$ lies on one of these sides or on $\partial_{(k)}K_n$ (Lemma~\ref{lem:mixfinite}(c)).

The rest of the proof of Proposition~\ref{prop:ccA}, with the parts of the proof of Proposition~\ref{prop:A} to which it refers, applies to the side $\partial_{(k)}K_n$. In~(N6), (N8), (N9) and for the limit $G_\infty$ of Blaschke selection, (N1$'$) replaces~(N1): the points of $K_n$ at bounded Euclidean distance from $(c,0)$ have height at least $1/2$ for large $n$, and $G_\infty\subset\{t\ge1\}$. The hypotheses~(S) of~\S\ref{sec:paperH} hold with $X=S_k$, $d_n=d_{k,n}$, $\Gamma_{n,k}$, $\Sigma_{n,k}$, $\psi_{n,k}$ and $\sigma_0$, by properties~(2), (3), (5), Lemma~\ref{lem:kernelcover}, transported by $\tilde\Phi_{n,k}$, (N8), (N6), and Lemma~\ref{lem:ccdual}(b), which applies by Lemma~\ref{lem:mixsides}. In Claim~\ref{claim:A}, both planes lie in $\Sigma_{n,k}$, so the group element lies in $\Gamma_{n,k}$ (Lemma~\ref{lem:sides}(d), applicable by Lemma~\ref{lem:mixsides}), and the loop in $X_{n,k}$ has length less than $L_0-o(1)\le\sysess(d_{k,n})$. If the injectivity radius at $o$ is unbounded, $\partial K_n\cap B(o,R)$ lies in $\partial_{(k)}K_n$ by~(N7$'$) and embeds in $\partial_{(k)}K_n/\Gamma_{n,k}$, of area at most $A_0$, and the Cap and One-cap Lemmas of~\S\ref{sec:paperH} apply with $(X,d)=(S_k,d^*_k)$. If it is bounded, Lemma~\ref{lem:cyclic} applies to $\Gamma_n$, which is discrete, torsion-free and without parabolic elements, with Lemma~\ref{lem:E} for $C=\CH_n$ at distance $H_n$ from $\CH_n$, the Margulis lemma, Claim~\ref{claim:A} and~(N5); the two steps that follow take place in $\Gamma_{n,k}$ and $X_{n,k}$, with~(N6) and property~(4). No other side and no $I$-end meets the normalized compact region, by~(N7$'$) and Lemma~\ref{lem:mixloc}(c).
\end{proof}

Put $H_{\mathcal K}=\max_{k\in\mathcal K}\sup_nH_n^{(k)}$ (and $H_{\mathcal K}=0$ if $\mathcal K=\emptyset$) and $H=\max(H_J,H_{\mathcal K})$. Then $H^{\max}_n\le H$ for all $n$: every $F$-ray of $K_n$ leaves $K_n$ by time $H$.

\begin{lemma}\label{lem:mixK}
Let $k\in\mathcal K$.
\begin{enumerate}[label=(\alph*)]
\item Let $Q'\subset\dS^3$ be compact, and let $\delta_0$ and $N=N(Q',\mu_0)$ be as in Lemma~\ref{lem:OS}. If $\sysess(d_{k,n})>5\delta_0$, then, for every isometry $g$ of $\Hy^3$ and every supporting plane $\pi$ of $gK_n$ facing a component of type $k$, at most $N$ points of the orbit $(g\Gamma_ng^{-1})\cdot\pi$ lie in $Q'$.
\item For large $n$, every closed geodesic of $(\partial_k\CC_n,m_{n,k})$ has length at least $s_0=s_0(H,\mu_0)$, the constant of Lemma~\ref{lem:ccP}, and $\diam(\partial_k\CC_n,m_{n,k})\le D_0$, the constant of Corollary~\ref{cor:ccD} with $s_1=s_0$.
\item For large $n$, $\eps_n^{(k)}\ge\eps_{\mathcal K}$, where $\eps_{\mathcal K}$ is the constant $\eps$ of Proposition~\ref{prop:ccC} for these $H$ and $D_0$.
\item The nearest-point map $q\colon\Sigma_{n,k}\to\mathcal D_{n,k}$ is $\Gamma_{n,k}$-equivariant and $K_q$-Lipschitz, with $K_q=\sinh H/\sinh^2\eps_{\mathcal K}$; for every free homotopy class $\gamma$ of closed curves on $S_k$, $\ell_{m_{n,k}}(\gamma)\le K_q\,L_{d_{k,n}}(\gamma)\le K_q(L_{d^*_k}(\gamma)+o(1))$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are Lemma~\ref{lem:ccOS}, Lemma~\ref{lem:ccP} with Corollary~\ref{cor:ccD}, Proposition~\ref{prop:ccC} and Lemma~\ref{lem:ccR} for the side $k$. In their proofs, with those of Lemmas~\ref{lem:P} and~\ref{lem:R} and Proposition~\ref{prop:C} to which they refer, every use of the convex set is through the planes facing one component and its translates, the bounds $\eps_\alpha\le f\le H_\alpha$, Lemma~\ref{lem:sides}(d), Lemma~\ref{lem:speed}, Lemma~\ref{lem:G}(a),(b), Lemma~\ref{lem:Lstrong} and Lemma~\ref{lem:segment}(b), all available for the side $k$ by Lemma~\ref{lem:mixsides}, with $H_\alpha=H_n^{(k)}\le H$ and $\eps_\alpha=\eps_n^{(k)}$. We comment on~(a), (b) and~(c). In~(a), the hypothesis of Lemma~\ref{lem:ccOS} involves all the sides because there $\pi$ is arbitrary; here the planes $\gamma\pi$ face components of type $k$, by equivariance, so the loops produced by its proof, of length at most $5\delta_0$ and with nontrivial deck class, are essential loops in dual metrics isometric to $X_{n,k}\cong(S_k,d_{k,n})$, whose essential systole exceeds $5\delta_0$. In~(b), every closed geodesic of $\partial_k\CC_n$ has nontrivial deck class, since $\mathcal D_{n,k}$ is simply connected, so the statement of Lemma~\ref{lem:Pc} is vacuous; the area of $\partial_k\CC_n$ is $4\pi(g_k-1)$. In~(c), the minimum of $f$ over $\Sigma_{n,k}$ is attained, since $f$ is continuous and $\Gamma_{n,k}$-invariant and $X_{n,k}$ is compact, and it equals $\eps_n^{(k)}$: $f\ge\eps_n^{(k)}$ by Lemma~\ref{lem:mixloc}(e), and the tangent plane at a point of $\partial_{(k)}K_n$ nearest to $\CH_n$ lies at distance at most $\eps_n^{(k)}$ from $\CH_n$; the geodesic $\ell_n\subset P_0(q_n,\nu_n)\cap\CH_n$ used there lies in $\Dome(\Omega_{n,k})$, since the ideal disc of $U_0(q_n,\nu_n)$ lies in $\Omega_{n,k}$, and $\varpi_{n,k}$ is $1$-Lipschitz.
\end{proof}

The constants are computed in the order $H$, then $s_0$ and $D_0$, then $\eps_{\mathcal K}$, then $K_q$, as in~\S\S\ref{sec:ccA}--\ref{sec:ccB}.

\begin{proposition}\label{prop:mixconf}
The marked conformal boundaries $Y_n$ lie in a compact subset of $\Teich(\partial M)$.
\end{proposition}

\begin{proof}
It suffices to treat each factor $\Teich(S_l)$. For $i\in I$, $Y_{n,i}=c_i$. Let $l\in F$. The component $\Omega_{n,l}$ is simply connected. By Sullivan's theorem in the form of Epstein and Marden~\cite{Sullivan81,EM87}, as in the proof of Proposition~\ref{prop:B}, there is a $K_0$-quasiconformal homeomorphism from $\Omega_{n,l}$ onto $\Dome(\Omega_{n,l})$ with its intrinsic metric, which is isometric to $\Hy^2$ (Lemma~\ref{lem:domes}(a),(c)), where $K_0$ is universal; it is equivariant under the M\"obius transformations preserving $\Omega_{n,l}$, in particular under $\Gamma_{n,l}$, and it descends to a $K_0$-quasiconformal homeomorphism from $Y_{n,l}$ onto $(\partial_l\CC_n,m_{n,l})$. This homeomorphism is in the marking class: $Y_{n,l}$ is marked through $\hat F_n\circ\mathrm{dev}_n=\tilde{\bar\jmath}_n$ and $\partial_l\CC_n$ through $q\circ\mathrm{dev}_n$ on $\tilde S_l$, and $r\circ\hat F_n=q$ on $\partial\hat K_n$ for the nearest-point retraction $r\colon\Omega_{n,l}\to\mathcal D_{n,l}$ (Lemma~\ref{lem:normalrays}(b)); the Sullivan map and $r$ are $\Gamma_{n,l}$-equivariant maps into $\Hy^2$, hence equivariantly homotopic through geodesics. By~\cite{Wolpert79}, $\ell_{Y_{n,l}}(\gamma)\le K_0\,\ell_{m_{n,l}}(\gamma)$ for every free homotopy class $\gamma$. For $j\in J$, $\ell_{m_{n,j}}(\gamma)\le L_{d_j}(\gamma)+o(1)$ by Proposition~\ref{prop:indconf}(a), whose proof takes place on the side $\partial_{(j)}K_n$: the map $z\mapsto\varkappa_{n,j}(q(z),\nu(z))$, which does not increase lengths by Lemma~\ref{lem:indcontract}, the marking through $f_{n,j}$, and Lemma~\ref{lem:inddata}(d). For $k\in\mathcal K$, $\ell_{m_{n,k}}(\gamma)\le K_q(L_{d^*_k}(\gamma)+o(1))$ by Lemma~\ref{lem:mixK}(d). For a finite set of simple closed curves filling $S_l$, the sum of their $Y_{n,l}$-lengths is therefore bounded, and this sum is a proper function on $\Teich(S_l)$~\cite{Kerckhoff83}.
\end{proof}

\subsection{The limit}\label{sec:mixlimit}
Lemma~\ref{lem:ccFQC} applies to the representations $\varrho_n$: $[\varrho_n]\in\mathcal C$ and $\beta([\varrho_n])$ is the class of $Y_n$, since $\bar\jmath_n$ is an orientation-preserving homeomorphism $M\to\bar N_n$ inducing $\varrho_n$ and $Y_n$ is marked through $\bar\jmath_n|_{\partial M}$; the $Y_n$ are precompact by Proposition~\ref{prop:mixconf}; and the proof of Lemma~\ref{lem:ccFQC} does not involve the convex sets. So, after passing to a subsequence, there are $A_n$, $\varrho_\infty$ and $\phi_n$ as in Lemma~\ref{lem:ccFQC}, and, by its proof, $Y_n\to Y_\infty$ with $\beta([\varrho_\infty])=[Y_\infty]$. We renormalize as in~\S\ref{sec:ccFQC}, replacing $\varrho_n$, $\tilde{\bar\jmath}_n$, $\mathrm{dev}_n$, $K_n$, $\hat K_n$, $\hat F_n$, $f_{n,j}$, $\Sigma_{n,k}$ and $\tilde\Phi_{n,k}$ by their conjugates by $A_n$; the statements of~\S\S\ref{sec:mixapprox} and~\ref{sec:mixbounds} are invariant. We write $\Gamma_\infty$, $\Lambda_\infty$, $\Omega_\infty$ and $\CH_\infty$ as there.

\begin{lemma}\label{lem:mixlabels}
There are components $\Omega_{\infty,l}$ of $\Omega_\infty$, $l=1,\dots,r$, such that $\phi_n(\Omega_{\infty,l})=\Omega_{n,l}$ for all large $n$, $\Stab_{\Gamma_\infty}(\Omega_{\infty,l})=\varrho_\infty(\Pi_l)=:\Gamma_{\infty,l}$, and every component of $\Omega_\infty$ is a $\Gamma_\infty$-translate of exactly one $\Omega_{\infty,l}$. For the types defined by the $\Omega_{\infty,l}$, $\phi_n(\Omega^I_\infty)=\Omega^I_n$ and $\phi_n(\Omega^F_\infty)=\Omega^F_n$.
\end{lemma}

\begin{proof}
Let $\mathrm{Ext}(\phi_n)$ be the equivariant extension of $\phi_n$ to $\bar B^3$~\cite{Tukia85}. Then $\tilde h^{(n)}=\mathrm{Ext}(\phi_n)^{-1}\circ\tilde{\bar\jmath}_n\colon\tilde M\to\Hy^3\cup\Omega_\infty$ is a $\varrho_\infty$-equivariant orientation-preserving homeomorphism, which induces a homeomorphism $h^{(n)}\colon M\to\bar N_\infty$ inducing $\varrho_\infty$, and $\tilde h^{(n)}(\tilde S_l)=\phi_n^{-1}(\Omega_{n,l})$. For large $n$ and $n'$, $(h^{(n)})^{-1}\circ h^{(n')}$ is an orientation-preserving homeomorphism of $M$ inducing an inner automorphism, hence homotopic to the identity, as $M$ is aspherical, and isotopic to it, since $\mathrm{Mod}_0(M)$ is trivial (Theorem~\ref{thm:param}). Lift an isotopy $H_s$ from $h^{(n)}$ to $h^{(n')}$ to $\tilde H_s$ starting at $\tilde h^{(n)}$. Each $\tilde H_s$ is $\varrho_\infty$-equivariant, since the paths $s\mapsto\tilde H_s(\gamma x)$ and $s\mapsto\varrho_\infty(\gamma)\tilde H_s(x)$ lift the same path from the same point; and $\tilde H_1=g\circ\tilde h^{(n')}$, where $g\in\Gamma_\infty$ commutes with $\Gamma_\infty$, so $g=1$, as $\Gamma_\infty$ is torsion-free and non-elementary. The component of $\Omega_\infty$ onto which $\tilde H_s$ maps $\tilde S_l$ contains the continuously moving point $\tilde H_s(\tilde b_l)$, so it does not depend on $s$; hence $\phi_n^{-1}(\Omega_{n,l})=\phi_{n'}^{-1}(\Omega_{n',l})=:\Omega_{\infty,l}$. Its stabilizer is $\varrho_\infty(\Pi_l)$, by equivariance, as that of $\tilde S_l$ is $\Pi_l$; the components of $\Omega_\infty$ are the sets $\tilde h^{(n)}(\gamma\tilde S_l)=\varrho_\infty(\gamma)\Omega_{\infty,l}$, with $l$ unique; and the last statement holds because $\phi_n$ conjugates $\varrho_\infty$ to $\varrho_n$.
\end{proof}

Below, $h^{(n)}\colon M\to\bar N_\infty$ and $\tilde h^{(n)}=\mathrm{Ext}(\phi_n)^{-1}\circ\tilde{\bar\jmath}_n$ are the maps of this proof.

Closed sets $A_n\subset\Hy^3$ converge on compact sets to $A$ as in~\S\ref{sec:indalex}. Since $\Lambda_n\to\Lambda_\infty$ in the Hausdorff topology, and the Euclidean convex hull in the Klein model is $1$-Lipschitz for the Hausdorff distance, the closures $\conv(\Lambda_n)$ of the $\CH_n$ in $\bar B^3$ converge to $\conv(\Lambda_\infty)$, and $\CH_n\to\CH_\infty$ on compact sets. If $x_n\to x$ in $\Hy^3$, then $\dist(x_n,\CH_n)\to\dist(x,\CH_\infty)$ and the nearest points $q_n(x_n)$ converge to $q_\infty(x)$: approximating $q_\infty(x)$ by points of $\CH_n$ gives the upper bound, the $q_n(x_n)$ are bounded, and a subsequential limit $q'\in\CH_\infty$ satisfies $d(x,q')\le\dist(x,\CH_\infty)$, so $q'=q_\infty(x)$. By Blaschke selection, after passing to a subsequence, $K_n\to K_\infty$ on compact sets; $K_\infty$ is convex, as a limit of convex sets, it contains $\CH_\infty$, whose points are limits of points of $\CH_n\subset K_n$, and it is $\Gamma_\infty$-invariant, since $\varrho_n(\gamma)K_n=K_n$ and $\varrho_n(\gamma)\to\varrho_\infty(\gamma)$.

\emph{A per-component limit lemma.} We use the next lemma here and, for $c\ge1$, in~\S\S\ref{sec:mixseeds}--\ref{sec:mixgfident}. Its setting is the following, which holds here and, for $c\ge1$, after~\S\ref{sec:mixgf}: each $K_n$ is the preimage of the convex set $C_n$ of a realization as in Theorem~\ref{thm:mixCS}, so Lemma~\ref{lem:mixfinite} applies to it; $H_\beta(K_n)\le H$ for every $F$-component $\Omega_\beta$ of $\Omega_n$, and, for large $n$, $\eps_\beta(K_n)\ge\eps_{\mathcal K}$ for every component $\Omega_\beta$ of type in $\mathcal K$; $\Gamma_\infty$ is torsion-free and non-elementary, and $\Omega_\infty/\Gamma_\infty$ is compact; $\Lambda_n\to\Lambda_\infty$, with the convergence of distances and nearest points stated above; and $K_n\to K_\infty$ on compact sets, where $K_\infty$ is a $\Gamma_\infty$-invariant closed convex set containing $\CH_\infty$. Here these hold by~\S\ref{sec:mixbounds}, Lemma~\ref{lem:mixK}(c) and Lemma~\ref{lem:ccFQC}. For a component $\Omega_\alpha$ of $\Omega_\infty$ we consider the condition
\begin{itemize}
\item[$(\star)$] there are components $\Omega_{\alpha_n}$ of $\Omega_n$, all of the same type $l\in F$, such that every compact subset of $\Omega_\alpha$ lies in $\Omega_{\alpha_n}$ for large $n$.
\end{itemize}
Here every component $\Omega_\alpha=\varrho_\infty(\gamma)\Omega_{\infty,l}$ with $l\in F$ satisfies~$(\star)$, with $\Omega_{\alpha_n}=\phi_n(\Omega_\alpha)=\varrho_n(\gamma)\Omega_{n,l}$, by Lemmas~\ref{lem:ccFQC} and~\ref{lem:mixlabels}.

\begin{lemma}\label{lem:mixlocal}
Let $\Omega_\alpha$ be a component of $\Omega_\infty$ satisfying~$(\star)$, put $R=H+1$ and $\hat K_\infty=K_\infty\cap N_R(\CH_\infty)$, and let $K'_\infty$ be the closure of $\conv(\hat K_\infty\cup N_{\eps_{\mathcal K}}(\CH_\infty))$.
\begin{enumerate}[label=(\alph*)]
\item Every $\alpha$-ray meets $K_\infty$ in a segment $[0,t^*]$ with $t^*\le H$.
\item If $U$ is an open half-space with $U\cap\CH_\infty=\emptyset$ whose open ideal disc $D$ lies in $\Omega_\alpha$, then $K_\infty\cap U\subset N_H(\CH_\infty)$, and no point of $D$ lies in the closure of $K_\infty$ in $\bar B^3$.
\item If $\pi$ is a supporting plane of $K_\infty$ facing $\Omega_\alpha$ and $z\in\pi\cap K_\infty$, $z\notin\CH_\infty$, then $z$ lies on an $\alpha$-ray, and $\dist(z,\CH_\infty)\le H$.
\item If $\mathrm{int}\,K_\infty\ne\emptyset$, then the side $\partial_\alpha\hat K_\infty$ of Lemma~\ref{lem:indsides}(a) for $\hat K_\infty$ is contained in $\partial K_\infty\cap N_H(\CH_\infty)$, it is equal to $\partial_\alpha K_\infty$, it is a component of $\partial K_\infty$, and $\hat K_\infty$ and $K_\infty$ have the same supporting planes at its points.
\end{enumerate}
If $l\in\mathcal K$, then moreover:
\begin{enumerate}[label=(\alph*),start=5]
\item every supporting plane of $K_\infty$ facing $\Omega_\alpha$ lies at distance at least $\eps_{\mathcal K}$ from $\CH_\infty$;
\item every $\alpha$-ray meets $K_\infty$ in $[0,t^*]$ with $\eps_{\mathcal K}\le t^*\le H$;
\item $K'_\infty$ is a $\Gamma_\infty$-convex set with constants $\eps_{\mathcal K}\le R$; every $\alpha$-ray meets $K'_\infty$ in the same segment as $K_\infty$, so $K'_\infty$ and $K_\infty$ have the same points in the $\alpha$-region; $\partial_\alpha K'_\infty=\partial_\alpha K_\infty=\{\exp_q(t^*(q,\nu)\nu):(q,\nu)\in\Nb_\alpha\}$, and $z\mapsto(q(z),\nu(z))$ is a homeomorphism of this set onto $\Nb_\alpha$; $\Sigma_\alpha(K'_\infty)=\Sigma_\alpha(K_\infty)$; and $\pi\mapsto e(q(\pi),\nu(\pi))$ is a homeomorphism of $\Sigma_\alpha(K_\infty)$ onto $\Omega_\alpha$;
\item Lemma~\ref{lem:unifchart} holds at every $\pi\in\Sigma_\alpha(K_\infty)$, for $gK_\infty$ and for $gK_n$, with $\Omega_{\alpha_n}$ for the component at stage $n$ and $t_1=\min(\eta,\eta/(2\sinh(H+1)))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(q,\nu)$ be an $\alpha$-ray, $t>H$, and suppose that $x=\exp_q(t\nu)$ is the limit of points $x_n\in K_n$. Then $\dist(x_n,\CH_n)\to t$ and $q_n(x_n)\to q$, so the endpoints $e_n$ of the normal rays through the $x_n$ converge to $e(q,\nu)\in\Omega_\alpha$. By~$(\star)$, a closed disc about $e(q,\nu)$ in $\Omega_\alpha$ lies in $\Omega_{\alpha_n}$ for large $n$, so $e_n\in\Omega_{\alpha_n}$, and $x_n$ is a point of $K_n$ on an $\alpha_n$-ray at distance greater than $H\ge H_{\alpha_n}(K_n)$ from $\CH_n$, which is impossible. So the ray meets $K_\infty$ in a closed subsegment of $[0,H]$, which contains $0$.

(b) By the first statement of Lemma~\ref{lem:mixloc}(a), a statement about half-spaces that miss $\CH_\infty$, every $x\in U$ lies on an $\alpha$-ray at parameter $\dist(x,\CH_\infty)$; with~(a), $K_\infty\cap U\subset N_H(\CH_\infty)$. If $\xi\in D$ lay in the closure of $K_\infty$, there would be points $x_m\in K_\infty\cap U$ converging to $\xi$, and $y_m\in\CH_\infty$ with $d(x_m,y_m)\le H$; hyperbolic balls of radius $H$ about points tending to the sphere have Euclidean diameters tending to $0$, so $y_m\to\xi$, and $\xi\in\Lambda_\infty$, which contradicts $D\subset\Omega_\infty$.

(c) The open ideal disc of $U_\pi$ misses $\Lambda_\infty$, as $\CH_\infty\subset K_\infty$, and $e(q(z),\nu(z))\in\Omega_\alpha$ by the overlap step. Then $\dist(z,\CH_\infty)\le H$ by~(a).

(d) $\hat K_\infty$ is a $\Gamma_\infty$-invariant closed convex set with $\CH_\infty\subset\hat K_\infty\subset N_R(\CH_\infty)$, with nonempty interior, since points of open segments from $\CH_\infty$ to interior points of $K_\infty$ are interior points, and those near $\CH_\infty$ lie in $\{\dist(\cdot,\CH_\infty)<R\}$. So Lemma~\ref{lem:indsides} applies to $\Gamma_\infty$ and $\hat K_\infty$, as in~\S\ref{sec:indgflimit}. Let $z\in\partial_\alpha\hat K_\infty$; all supporting planes of $\hat K_\infty$ at $z$ face $\Omega_\alpha$ (Lemma~\ref{lem:indsides}(a)). If $\dist(z,\CH_\infty)=R$, then the plane $P_R(q(z),\nu(z))$ supports $N_R(\CH_\infty)\supset\hat K_\infty$ at $z$, so by the overlap step $e(q(z),\nu(z))\in\Omega_\alpha$, and $z$ is a point of $K_\infty$ on an $\alpha$-ray at distance $R>H$ from $\CH_\infty$, against~(a). Hence $\dist(z,\CH_\infty)<R$; near $z$ the sets $\hat K_\infty$ and $K_\infty$ coincide, so $z\in\partial_\alpha K_\infty$, with the same supporting planes, and $\dist(z,\CH_\infty)\le H$ by~(c) if $z\notin\CH_\infty$. Conversely, a point of $\partial_\alpha K_\infty$ lies within $H$ of $\CH_\infty$, by~(c), hence in $\partial\hat K_\infty$ with the same supporting planes, and in $\partial_\alpha\hat K_\infty$. Finally, $\partial_\alpha\hat K_\infty$ is a connected component of $\partial\hat K_\infty$ (Lemma~\ref{lem:indsides}(c)) contained in $\{\dist(\cdot,\CH_\infty)\le H\}$, and $\partial\hat K_\infty$ and $\partial K_\infty$ coincide on the open set $\{\dist(\cdot,\CH_\infty)<R\}$; so it is open and closed in $\partial K_\infty$, hence a component of it.

(e) Choose an isometry $g$ with $g\pi=\partial D(0,1)$ and $U_{g\pi}=D(0,1)$ in the upper half-space model; so the open unit disc lies in $g\Omega_\alpha$, and $gK_\infty\cap D(0,1)=\emptyset$. Fix $0<r<r''<1$ and put $U''=D(0,r'')$. The closure of $U''$ in $\bar B^3$, the union of a closed half-ball in $D(0,1)\cup\{t=0\}$, which misses $g\CH_\infty\subset gK_\infty$, and of $\bar B(0,r'')\subset g\Omega_\infty$, misses $\conv(g\Lambda_\infty)$, hence $\conv(g\Lambda_n)$ for large $n$. So $U''\cap g\CH_n=\emptyset$, and since $\bar B(0,r'')\subset g\Omega_{\alpha_n}$ for large $n$, by~$(\star)$, $gK_n\cap U''\subset N_H(g\CH_n)$ by Lemma~\ref{lem:mixloc}(a). Then $gK_n$ misses the closed half-ball $\bar D(0,r)=\{|x|^2+t^2\le r^2,\ t>0\}$ for large $n$: otherwise, along a subsequence, points $x_n\in gK_n\cap\bar D(0,r)$ converge to a point $x$, which is an ideal point of $g\Omega_\alpha$, as $gK_\infty\cap D(0,1)=\emptyset$, and points $y_n\in g\CH_n$ with $d(x_n,y_n)\le H$ converge to $x$, as in~(b), so that $x\in g\Lambda_\infty$, a contradiction.

Let $\rho_n\ge r$ be the Euclidean distance from the ideal point $0$ to $gK_n$, so that the open half-ball $D(0,\rho_n)$ misses $gK_n$. It is attained at a point of $gK_n$. Indeed, a limit $y^*$ of a minimizing sequence, if ideal, would lie in $g\Lambda_n\cup g\Omega^I_n$ (Lemma~\ref{lem:mixloc}(b)); if $y^*\in g\Omega^I_n$, since a neighbourhood of $y^*$ in the closed ball lies in the closure of $gK_n$ (Lemmas~\ref{lem:mixloc}(c) and~\ref{lem:normalrays}(a)), and if $y^*\in g\Lambda_n$, since the $\eps_n$-neighbourhood of a geodesic ray of $g\CH_n$ ending at $y^*$ lies in $gK_n$ (Lemma~\ref{lem:mixfinite}(a)) and contains a Euclidean cone of positive angle with vertex $y^*$ around the vertical direction, which is tangent to the sphere $|X|=\rho_n$ at $y^*$, points of $gK_n$ would lie in $D(0,\rho_n)$. So $\pi_n=g^{-1}\partial D(0,\rho_n)$ is a supporting plane of $K_n$. Its open ideal disc contains $g^{-1}B(0,r)\subset\Omega_{\alpha_n}$, so $\dist(\pi_n,\CH_n)\ge\eps_{\alpha_n}(K_n)\ge\eps_{\mathcal K}$ (Lemma~\ref{lem:mixloc}(e)), and every $u\in g^{-1}D(0,r)\subset U_{\pi_n}$ satisfies $\dist(u,\CH_n)\ge\eps_{\mathcal K}$, since a segment from $\CH_n$ to $u$ crosses $\pi_n$. Letting $n\to\infty$, $\dist(u,\CH_\infty)\ge\eps_{\mathcal K}$. As $r\to1$, the half-spaces $g^{-1}D(0,r)$ increase to $U_\pi$; so $\dist(\pi,\CH_\infty)\ge\eps_{\mathcal K}$.

(f) Let $(q,\nu)$ be an $\alpha$-ray, $0<t<\eps_{\mathcal K}$, and $x=\exp_q(t\nu)$, and suppose that $x\notin K_\infty$. Let $y$ be the nearest point of $K_\infty$ to $x$, and $\pi$ the plane through $y$ orthogonal to $[y,x]$. Then $\pi$ supports $K_\infty$ and $x\in U_\pi$, and since $x\in U_\pi\cap U_0(q,\nu)$, the overlap principle shows that $\pi$ faces $\Omega_\alpha$; so $\dist(\pi,\CH_\infty)\ge\eps_{\mathcal K}$ by~(e). But $[q,x]$ crosses $\pi$ at distance at most $t<\eps_{\mathcal K}$ from $q\in\CH_\infty$, a contradiction. So $\exp_q(t\nu)\in K_\infty$ for $t\le\eps_{\mathcal K}$, $K_\infty$ being closed; the upper bound is~(a).

(g) $N_{\eps_{\mathcal K}}(\CH_\infty)\subset K'_\infty\subset N_R(\CH_\infty)$, since $\eps_{\mathcal K}\le H<R$, and $K'_\infty$ is $\Gamma_\infty$-invariant, so it is $\Gamma_\infty$-convex. The other statements follow by the proof of Lemma~\ref{lem:mixloc}(g), for the component $\Omega_\alpha$ and with $\eps=\eps_{\mathcal K}$. Besides the overlap step, Corollary~\ref{cor:cctopology}(a),(b) and Lemma~\ref{lem:sides}(c) for $K'_\infty$, and the first statement of Lemma~\ref{lem:mixloc}(a), that proof needs no more than Lemma~\ref{lem:mixloc}(d),(e) for planes facing $\Omega_\alpha$, which are~(c) and~(e) here, the bound $t^*\ge\eps_\alpha$ on $\alpha$-rays, which is~(f), and the fact that the points of $K$ on $\alpha$-rays lie in $\hat K$, which holds here by~(a). The last homeomorphism is Lemma~\ref{lem:ccdual}(a) for $K'_\infty$, since $\Omega_\alpha/\Stab(\Omega_\alpha)$ is a component of the compact surface $\Omega_\infty/\Gamma_\infty$.

(h) Let $\pi\in\Sigma_\alpha(K_\infty)$. Its closed ideal disc lies in $\Omega_\alpha$, since $\dist(\pi,\CH_\infty)\ge\eps_{\mathcal K}>0$, as in Lemma~\ref{lem:idealdisc}; choose $g$ and $\eta$ with $g\pi=\partial D(0,1)$, $U_{g\pi}=D(0,1)$ and $\bar B(0,1+4\eta)\subset g\Omega_\alpha$. As in the geometrically finite case (\S\ref{sec:gflimit}), the only external input of Lemma~\ref{lem:unifchart} is that $\bar B(0,1+4\eta)\subset g\Omega_{\alpha_n}$ for large $n$, which is~$(\star)$; in the mixed setting, its parts~(a) and~(b) also use the position of $gK_n$ and $gK_\infty$ over this disc. For $gK_n$ this is given by Lemma~\ref{lem:mixloc}(a),(b), since $g\Lambda_n$ misses $\bar B(0,1+4\eta)$ and $\Omega_{\alpha_n}$ is an $F$-component; for $gK_\infty$, by~(b) applied to $g^{-1}D(0,1+4\eta)$. The rest of the proof is local; it uses $\ch_n(c)\in\Sigma_{\alpha_n}(K_n)$ (Lemma~\ref{lem:qfchart}(c), applicable by Lemma~\ref{lem:mixsides}) and, for $gK_\infty$, the dome charts of Lemma~\ref{lem:qfchart} for the translate $gK'_\infty$ of the $\Gamma_\infty$-convex set $K'_\infty$ of~(g). These are also the dome charts of $gK_\infty$: the lower domes of $gK'_\infty$ over $\bar B(0,\eta)$ lie in $g\Sigma_\alpha(K'_\infty)=g\Sigma_\alpha(K_\infty)$, so their half-balls miss $gK_\infty$ and they touch $gK_\infty$.
\end{proof}

\begin{lemma}\label{lem:mixlimit}
\begin{enumerate}[label=(\alph*)]
\item For the closed set $A_\infty=\Lambda_\infty\cup\Omega^I_\infty=\hat\C\setminus\Omega^F_\infty$, $\conv(A_\infty)\cap\Hy^3\subset K_\infty$ (Klein model); in particular every $I$-ray of $\Gamma_\infty$ lies in $K_\infty$.
\item Every $F$-ray of $\Gamma_\infty$ meets $K_\infty$ in a segment $[0,t^*_\infty(q,\nu)]$ with $t^*_\infty\le H$.
\end{enumerate}
Hence $K_\infty$ is a mixed set for $\Gamma_\infty$ and the types of Lemma~\ref{lem:mixlabels}, with $H_F\le H$.
\end{lemma}

\begin{proof}
(a) Put $A_n=\Lambda_n\cup\Omega^I_n$. By Lemma~\ref{lem:mixlabels}, $A_n=\phi_n(A_\infty)$, and since $\phi_n\to\mathrm{id}$ uniformly, $A_n\to A_\infty$ in the Hausdorff distance; hence $\conv(A_n)\to\conv(A_\infty)$. The closure $\bar K_n$ of $K_n$ in $\bar B^3$ is a compact convex set containing $A_n$ (Lemma~\ref{lem:mixloc}(b)), so $\conv(A_n)\subset\bar K_n$. Let $x\in\conv(A_\infty)\cap\Hy^3$, and $x_n\in\conv(A_n)$ with $x_n\to x$. For large $n$, $x_n$ lies in the open ball, hence in $\bar K_n\cap\Hy^3=K_n$; so $x\in K_\infty$. An $I$-ray is the Klein segment from $q\in\CH_\infty\subset\conv(A_\infty)$ to $e(q,\nu)\in A_\infty$.

(b) This is Lemma~\ref{lem:mixlocal}(a), since every $F$-component satisfies~$(\star)$.
\end{proof}

For $l\in F$ put $\partial_{(l)}K_\infty=\partial_{\Omega_{\infty,l}}K_\infty$.

\begin{proposition}\label{prop:mixnondeg}
If $I\cup\mathcal K\ne\emptyset$, then $\mathrm{int}\,K_\infty\ne\emptyset$. More precisely:
\begin{enumerate}[label=(\roman*)]
\item if $i\in I$, $q\in\CH_\infty$ and $D\subset\Omega_{\infty,i}$ is an open disc, then the nonempty open set $O=\{(1-s)q+s\xi:0<s<1,\ \xi\in D\}$ (Klein model) lies in $K_\infty$;
\item if $\mathcal K\ne\emptyset$, then $K_\infty$ is not contained in a plane.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{lem:mixlimit}(a), $K_\infty\supset\conv(A_\infty)\cap\Hy^3\supset O$, since $q\in\conv(A_\infty)$, $D\subset A_\infty$, and $|(1-s)q+s\xi|<1$ for $s<1$. The map $(s,\xi)\mapsto(1-s)q+s\xi$ from $(0,1)\times D$ to $\R^3$ is injective, since a point of $O$ determines the ray from $q$ through it, and its differential is invertible, since $\xi-q\notin T_\xi S^2$, as $\langle\xi-q,\xi\rangle=1-\langle q,\xi\rangle>0$; so $O$ is open.

(ii) Suppose that $K_\infty$ lies in a plane $P$. Since $\Lambda_\infty$ has at least three points, $\CH_\infty\subset K_\infty$ contains an ideal triangle, so $P$ is unique, $\Lambda_\infty\subset\partial_\infty P$, and $\Gamma_\infty$ preserves $P$ (Lemma~\ref{lem:indfuchs}, which applies since $[\varrho_\infty]\in\mathcal C$). If $\Lambda_\infty\ne\partial_\infty P$, then $\Omega_\infty$ is connected and $r=1$ by Lemma~\ref{lem:indfuchs}(b), which contradicts $r\ge2$. So $\Lambda_\infty=\partial_\infty P$, $\CH_\infty=P$, and $\Omega_\infty$ consists of the two discs bounded by $\partial_\infty P$; one of them is $\Omega_{\infty,k}$, and for $q\in P$ the unit normal $\nu$ of $P$ pointing into it gives a $k$-ray $(q,\nu)$. By Lemma~\ref{lem:mixlocal}(f), $\exp_q(\eps_{\mathcal K}\nu)\in K_\infty$, a point at distance $\eps_{\mathcal K}>0$ from $P$, a contradiction. A closed convex set with empty interior lies in a plane, so $\mathrm{int}\,K_\infty\ne\emptyset$.
\end{proof}

If $I=\mathcal K=\emptyset$, the limit may lie in a plane, as in case~(D1) of Lemma~\ref{lem:inddich}; this is the exceptional case of Theorem~8.

\begin{lemma}\label{lem:mixtrunc}
Suppose that $\mathrm{int}\,K_\infty\ne\emptyset$, and put $R=H+1$ and $\hat K_\infty=K_\infty\cap N_R(\CH_\infty)$.
\begin{enumerate}[label=(\alph*)]
\item $\partial K_\infty\subset N_H(\CH_\infty)$, and $\hat K_\infty$ is a $\Gamma_\infty$-invariant closed convex set with nonempty interior and $\CH_\infty\subset\hat K_\infty\subset N_R(\CH_\infty)$.
\item For every $F$-component $\Omega_\alpha$, the side $\partial_\alpha\hat K_\infty$ of Lemma~\ref{lem:indsides}(a) is $\partial_\alpha K_\infty$, and $\hat K_\infty$ and $K_\infty$ have the same supporting planes at its points. These sides are the components of $\partial K_\infty$, and $\partial K_\infty/\Gamma_\infty$ is compact. For an $I$-component $\Omega_\alpha$, $\partial_\alpha\hat K_\infty=\{\exp_q(R\nu):(q,\nu)\in\Nb_\alpha\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $K_\infty$ is a mixed set with $H_F\le H$ (Lemma~\ref{lem:mixlimit}), so Lemma~\ref{lem:mixloc}(c),(f) apply with $R=H+1$; and $\mathrm{int}\,\hat K_\infty\ne\emptyset$, as in the proof of Lemma~\ref{lem:mixlocal}(d). Lemma~\ref{lem:indsides} requires a torsion-free non-elementary group $\Gamma$ with $\Omega/\Gamma$ compact, which $\Gamma_\infty$ is, and a $\Gamma$-invariant closed convex set with nonempty interior between $\CH$ and $N_{H'}(\CH)$, which $\hat K_\infty$ is; Lemmas~\ref{lem:indtop}--\ref{lem:indhtpy} and Proposition~\ref{prop:indside}(a),(b) hold for every such $\Gamma$ and set. So all of them apply to $\Gamma_\infty$ and $\hat K_\infty$, and we use them below without further comment.

(b) For an $F$-component, the first two statements are Lemma~\ref{lem:mixlocal}(d). By Lemma~\ref{lem:mixloc}(f), $\partial\hat K_\infty=\partial K_\infty\sqcup\partial^I\hat K_\infty$, and the supporting planes of $\hat K_\infty$ at a point $\exp_q(R\nu)$ of $\partial^I\hat K_\infty$ face the $I$-component containing $e(q,\nu)$; since all supporting planes of $\hat K_\infty$ at a point of $\partial_\alpha\hat K_\infty$ face $\Omega_\alpha$ (Lemma~\ref{lem:indsides}(a)), $\partial_\alpha\hat K_\infty$ is as stated for an $I$-component. By Lemma~\ref{lem:indsides}(c),(e), the sides of $\hat K_\infty$ are the components of $\partial\hat K_\infty$, with compact quotients, finitely many modulo $\Gamma_\infty$; so the $\partial_\alpha K_\infty$, $\Omega_\alpha$ an $F$-component, are the components of $\partial K_\infty$, and $\partial K_\infty/\Gamma_\infty$ is compact.
\end{proof}

Put $Q_\infty=K_\infty/\Gamma_\infty$ and $\hat Q_\infty=\hat K_\infty/\Gamma_\infty$. Then $Q_\infty$ is a closed convex subset of $N_\infty=\Hy^3/\Gamma_\infty$ containing $\CC(N_\infty)$, with compact boundary, and $\hat Q_\infty$ is compact, since $\Gamma_\infty$ acts cocompactly on $N_R(\CH_\infty)$.

\subsection{Identification of the limit; convex co-compact manifolds}\label{sec:mixident}
In this subsection $\mathrm{int}\,K_\infty\ne\emptyset$, which holds if $I\cup\mathcal K\ne\emptyset$ (Proposition~\ref{prop:mixnondeg}).

Let $i\in I$. For every component $\Omega_\alpha$ of type $i$, the $\alpha$-region lies in $\mathrm{int}\,K_\infty$ (Lemma~\ref{lem:mixlimit}(a) and Lemma~\ref{lem:mixloc}(c)), and its image in $N_\infty$ is the component of $N_\infty\setminus\CC(N_\infty)$ facing $\Omega_{\infty,i}/\Gamma_{\infty,i}$; so $Q_\infty$ contains it. Since $Y_{n,i}=c_i$ for all $n$, $Y_{\infty,i}=c_i$. By Theorem~\ref{thm:param}, as $\mathrm{Mod}_0(M)$ is trivial, $Y_\infty$ is the conformal boundary of $\bar N_\infty$ marked by any orientation-preserving homeomorphism $M\to\bar N_\infty$ inducing $\varrho_\infty$, for instance by $h^{(n)}$. So the conformal structure of $h^{(n)}(S_i)=\Omega_{\infty,i}/\Gamma_{\infty,i}$, pulled back by $h^{(n)}$, is isotopic to $c_i$.

\begin{lemma}\label{lem:mixJ}
Let $j\in J$. After passing to a subsequence, $f_{n,j}$ converges uniformly on compact sets to a $\varrho_\infty|_{\Pi_j}$-equivariant map $f_j$, which is an isometry from $(\tilde S_j,\tilde d_j)$ onto $(\partial_{(j)}K_\infty,I_\infty)$, where $I_\infty$ is the intrinsic metric of $\partial K_\infty$; it induces an isometry $\psi_j$ from $(S_j,d_j)$ onto $\partial_{(j)}K_\infty/\Gamma_{\infty,j}$. Moreover, $\partial_{(j)}K_\infty\subset\CH_\infty$ if and only if $d_j$ is hyperbolic, and then $\partial_{(j)}K_\infty=\Dome(\Omega_{\infty,j})$, which is a component of $\partial\CH_\infty$ if $\Lambda_\infty$ lies in no round circle, and is the plane $\CH_\infty$ if $\Lambda_\infty$ is a round circle.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:indlimits}(b)--(d) carries over to $j$ unchanged: (b) uses that $d(x_n,\varrho_n(\gamma)x_n)\le\tilde d_{j,n}(\tilde b_j,\gamma\tilde b_j)$, for $x_n=f_{n,j}(\tilde b_j)$, is bounded (Lemma~\ref{lem:inddata}(b)) and that $\varrho_\infty(\Pi_j)$ is non-elementary; (c) is the Arzel\`a--Ascoli theorem; and (d) uses that the tangent planes of $\partial K_n$ at $x_n$ face $\Omega_{n,j}$ (Lemma~\ref{lem:mixfinite}(d)), and Lemmas~\ref{lem:ccFQC} and~\ref{lem:mixlabels} for the component of the limit, which is $\Omega_{\infty,j}$. Part~(a) is replaced by Lemma~\ref{lem:mixlimit}. The proof of Proposition~\ref{prop:indident} then applies, with Lemma~\ref{lem:indsides} for $\hat K_\infty$: $f_j(\tilde S_j)$ is a connected subset of $\partial K_\infty$ (Lemma~\ref{lem:indconv}(b)) containing $f_j(\tilde b_j)\in\partial_{(j)}K_\infty$, hence contained in the component $\partial_{(j)}K_\infty$ (Lemma~\ref{lem:mixtrunc}(b)), on which the intrinsic metrics of $\partial K_\infty$ and $\partial\hat K_\infty$ agree; $I_\infty(f_j(x),f_j(y))=\tilde d_j(x,y)$ by Corollary~\ref{cor:alexlocal}; $f_j$ is onto by invariance of domain and completeness; and the stabilizer $\Gamma_{\infty,j}$ of $\partial_{(j)}K_\infty$ acts freely, properly discontinuously and cocompactly on it (Lemma~\ref{lem:indsides}(d),(e) and Lemma~\ref{lem:mixlabels}). Finally, $\Lambda_\infty$ is not a proper subset of a round circle (Lemma~\ref{lem:indfuchs}(b) and $r\ge2$), so Proposition~\ref{prop:indside}(a) for $\hat K_\infty$ and Lemma~\ref{lem:domes}(d) give the last statements.
\end{proof}

Let $k\in\mathcal K$. Put $\Sigma_{\infty,k}=\Sigma_{\Omega_{\infty,k}}(K_\infty)=\Sigma_{\Omega_{\infty,k}}(K'_\infty)$ and $X_{\infty,k}=\Sigma_{\infty,k}/\Gamma_{\infty,k}$, the dual metric of $\partial_{(k)}K_\infty/\Gamma_{\infty,k}$ (Definition~\ref{def:mixdual} and Lemma~\ref{lem:mixlocal}(f),(g)). By Lemmas~\ref{lem:ccG} and~\ref{lem:ccdual} for $K'_\infty$, $X_{\infty,k}$ is a closed surface homeomorphic to $\Omega_{\infty,k}/\Gamma_{\infty,k}$, $\Sigma_{\infty,k}$ is connected, and the covering $\Sigma_{\infty,k}\to X_{\infty,k}$ is an isometry on small balls.

\begin{lemma}\label{lem:mixKlim}
There is a $\varrho_\infty|_{\Pi_k}$-equivariant homeomorphism $\tilde\iota_k\colon\Sigma_{\infty,k}\to\tilde S_k$, with $\tilde\iota_k(\pi')=\lim\tilde\Phi_{n,k}(\pi'_n)$ for every sequence $\pi'_n\in\Sigma_{n,k}$ converging to $\pi'$, which descends to an isometry $\bar\iota_k\colon X_{\infty,k}\to(S_k,d^*_k)$.
\end{lemma}

\begin{proof}
We follow~\S\S\ref{sec:limit} and~\ref{sec:cclimit} for the side $k$. Lemma~\ref{lem:cclabels}(a),(d): if $\pi_n\in\Sigma_{n,k}$ converge to $\pi$, then $\pi$ is a supporting plane of $K_\infty$ facing $\Omega_{\infty,k}$, with $\dist(\pi,\CH_\infty)\ge\eps_{\mathcal K}$. Its proof, the part of the proof of Lemma~\ref{lem:limplanes} showing that $\pi$ touches $K_\infty$, uses $\dist(\pi_n,\CH_n)\ge\eps_{\mathcal K}$ (Lemma~\ref{lem:mixloc}(e) and Lemma~\ref{lem:mixK}(c)); the boundedness of the foot points, through the points $q(\pi_n)\in\CH_n$ at distance $f(\pi_n)\le H_n^{(k)}\le H$ (Lemma~\ref{lem:mixsides}); the bound $\cosh r_{\max}=\sinh H/\sinh\eps_{\mathcal K}$ on the distance from the foot point of $\pi_n$ to its touching points (Lemma~\ref{lem:speed}(b), applicable by Lemma~\ref{lem:mixsides}); and, for the component, that a compact subdisc of the ideal disc of $U_\pi$ lies in $\Omega_{n,k}$ and in $\phi_n(\Omega'')$ for the component $\Omega''$ of $\Omega_\infty$ containing it, so $\Omega''=\Omega_{\infty,k}$ by Lemma~\ref{lem:mixlabels}. Lemma~\ref{lem:cclabels}(b), the boundedness of the base planes $\tilde\Phi_{n,k}^{-1}(\tilde b_k)$, uses Lemma~\ref{lem:kernelcover}, Lemma~\ref{lem:mixK}(d), and that $\varrho_\infty(\Pi_k)$ is non-elementary. Lemma~\ref{lem:unifchart} holds at every $\pi\in\Sigma_{\infty,k}$, by Lemma~\ref{lem:mixlocal}(h).

Lemma~\ref{lem:iota}, in its form for the sides $\Sigma_{\infty,j}$ in~\S\ref{sec:cclimit}, gives a continuous $\Pi_k$-equivariant map $\tilde\iota_k$ as in the statement, with the chart convergence of Lemma~\ref{lem:iota}; its proof uses the charts above, Lemma~\ref{lem:Lstrong}, which applies by Lemma~\ref{lem:mixsides}, a path in the connected surface $\Sigma_{\infty,k}$ together with Lemma~\ref{lem:cclabels}(b), and Lemma~\ref{lem:kernelcover}. Lemma~\ref{lem:localiso} shows that $\tilde\iota_k$ preserves distances locally: the rigidity conditions hold by the charts, since $(\tilde S_k,\tilde d^*_k)$ is locally isometric to $(S_k,d^*_k)$, which has curvature at most $1$, and by Lemma~\ref{lem:kernelcover} and property~(3). Lemma~\ref{lem:ccdegree} shows that $\tilde\iota_k$ descends to an isometry $\bar\iota_k\colon X_{\infty,k}\to(S_k,d^*_k)$ and is a homeomorphism; its proof uses Lemma~\ref{lem:ccdual}(b) for $K'_\infty$, the stabilizer of Lemma~\ref{lem:mixlabels}, and the homeomorphism $\Omega_{\infty,k}/\Gamma_{\infty,k}\cong\Omega_{n,k}/\Gamma_{n,k}\cong S_k$ induced by $\phi_n$. Lemmas~\ref{lem:endpoints} and~\ref{lem:ccmark}, which serve compressible sides, have no role here.
\end{proof}

For $l\in F$ let $\theta_l\colon S_l\to\partial_{(l)}K_\infty/\Gamma_{\infty,l}$ be the identification given by the data: $\theta_j=\psi_j$ (Lemma~\ref{lem:mixJ}), and $\theta_k=(\bar\iota_k\circ G_k)^{-1}$, where $G_k$ is induced by the map $\tilde G_k\colon\partial_{(k)}K_\infty\to\Sigma_{\infty,k}$ of Definition~\ref{def:mixdual}. Their lifts $\tilde\theta_j=f_j$ and $\tilde\theta_k=(\tilde\iota_k\circ\tilde G_k)^{-1}$ are $\varrho_\infty|_{\Pi_l}$-equivariant homeomorphisms $\tilde S_l\to\partial_{(l)}K_\infty$.

\begin{proposition}\label{prop:mixtop}
There is an orientation-preserving homeomorphism $h\colon M\setminus\partial_IM\to Q_\infty$ with a $\varrho_\infty$-equivariant lift $\tilde h$ such that:
\begin{enumerate}[label=(\alph*)]
\item $\tilde h|_{\tilde S_l}=\tilde\theta_l$ and $h|_{S_l}=\theta_l$ for every $l\in F$, and $\partial Q_\infty=\bigsqcup_{l\in F}h(S_l)$;
\item $h$ extends, by collars of $\partial_FM$ and $\partial Q_\infty$, to a homeomorphism $\mathrm{int}\,M\to N_\infty$, and to an orientation-preserving homeomorphism $\bar h\colon M\to\bar N_\infty$ inducing $\varrho_\infty$, whose lift maps $\tilde S_l$ onto $\Omega_{\infty,l}$ for every $l$, and which is isotopic to $h^{(n)}$;
\item for $i\in I$, $h$ maps the end of $M\setminus\partial_IM$ at $S_i$ onto the $I$-end of $Q_\infty$ facing $\bar h(S_i)=\Omega_{\infty,i}/\Gamma_{\infty,i}$, and the conformal structure of $\bar h(S_i)$, pulled back by $\bar h$, is isotopic to $c_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: the compact part.} Let $R=H+1$ and $\hat K_\infty$ be as in Lemma~\ref{lem:mixtrunc}, let $\hat K'=N_1(\hat K_\infty)$, which is $\Gamma_\infty$-convex (Lemma~\ref{lem:indsides}), let $F_{\hat K'}\colon\hat K'\to\Hy^3\cup\Omega_\infty$ be the homeomorphism of Corollary~\ref{cor:cctopology}(c), and let $\tilde\Psi\colon\hat K'\to\hat K_\infty$ be the $\Gamma_\infty$-equivariant orientation-preserving homeomorphism of Lemma~\ref{lem:indtop}(b), with $\tilde\Psi(\partial_\alpha\hat K')=\partial_\alpha\hat K_\infty$ for every component $\Omega_\alpha$. Fix $n$ as in Lemma~\ref{lem:mixlabels}, and put
\[
\tilde h_0=\tilde\Psi\circ F_{\hat K'}^{-1}\circ\tilde h^{(n)}\colon\tilde M\to\hat K_\infty,
\]
as in the proof of Proposition~\ref{prop:indmark}. Each factor is an equivariant orientation-preserving homeomorphism, so $\tilde h_0$ is a $\varrho_\infty$-equivariant orientation-preserving homeomorphism, and it induces a homeomorphism $h_0\colon M\to\hat Q_\infty$. Along $\tilde S_l\to\Omega_{\infty,l}\to\partial_{\Omega_{\infty,l}}\hat K'\to\partial_{\Omega_{\infty,l}}\hat K_\infty$, $\tilde h_0(\tilde S_l)=\partial_{\Omega_{\infty,l}}\hat K_\infty$, which is $\partial_{(l)}K_\infty$ for $l\in F$, and $\{\exp_q(R\nu):(q,\nu)\in\Nb_{\Omega_{\infty,i}}\}$ for $l=i\in I$ (Lemma~\ref{lem:mixtrunc}(b)).

\emph{Steps 2 and 3: the finite sides.} Let $l\in F$. The maps $\tilde h_0|_{\tilde S_l}$ and $\tilde\theta_l$ are $\varrho_\infty|_{\Pi_l}$-equivariant homeomorphisms onto $\partial_{(l)}K_\infty$, so $\tilde\theta_l^{-1}\circ\tilde h_0|_{\tilde S_l}$ commutes with the deck group $\Pi_l$ of $\tilde S_l\to S_l$; it is $\Pi_l$-equivariantly homotopic to the identity, by the geodesic homotopy of a hyperbolic metric on $S_l$, so $\theta_l^{-1}\circ h_0|_{S_l}$ is homotopic, hence isotopic, to the identity of $S_l$ (proof of Lemma~\ref{lem:mixhtpy}(b)). The collar twist used in the proof of Proposition~\ref{prop:cctop}, in a collar of $\partial_FM$ that misses the base point, gives a homeomorphism $\kappa$ of $M$ isotopic to the identity, with a lift $\tilde\kappa$ commuting with the deck group and preserving each $\tilde S_l$, such that $h_1=h_0\circ\kappa$ satisfies $h_1|_{S_l}=\theta_l$ for $l\in F$ and $h_1=h_0$ on $\partial_IM$. The maps $\tilde h_1|_{\tilde S_l}=\tilde h_0\circ\tilde\kappa|_{\tilde S_l}$ and $\tilde\theta_l$ both lift $\theta_l$ and are $\varrho_\infty|_{\Pi_l}$-equivariant, so they differ by an element of $\Gamma_{\infty,l}$ commuting with $\Gamma_{\infty,l}$, which is trivial.

\emph{Step 4: the $I$-collars.} Let $\partial^I\hat K_\infty=\{\exp_q(R\nu):(q,\nu)\in\Nb_I\}$ and define
\[
\Theta\colon\partial^I\hat K_\infty\times[0,\infty]\to K_\infty\cup\Omega^I_\infty,\qquad\Theta(z,s)=\exp_{q(z)}((R+s)\nu(z)),\quad\Theta(z,\infty)=e(q(z),\nu(z)).
\]
By Lemma~\ref{lem:normalrays}(a), $\Theta$ is a $\Gamma_\infty$-equivariant homeomorphism onto $\Phi(\Nb_I\times[R,\infty])$, and $\Theta(\partial^I\hat K_\infty\times[0,\infty))\subset K_\infty$ by Lemma~\ref{lem:mixlimit}(a). Every point of $K_\infty$ at distance greater than $R$ from $\CH_\infty$ lies on an $I$-ray, by Lemma~\ref{lem:mixlimit}(b). So $K_\infty=\hat K_\infty\cup\Theta(\partial^I\hat K_\infty\times[0,\infty))$, the two pieces meeting along $\partial^I\hat K_\infty$, and $Q_\infty$ is $\hat Q_\infty$ with $(\partial^I\hat K_\infty/\Gamma_\infty)\times[0,\infty)$ glued along $\partial^I\hat K_\infty/\Gamma_\infty$; likewise, by a collar of $\partial_IM$~\cite{Brown62}, $M\setminus\partial_IM$ is $M$ with $\partial_IM\times[0,\infty)$ glued along $\partial_IM$. So $h=h_1\cup\big(\Theta\circ(h_1|_{\partial_IM}\times\mathrm{id})\big)$, with the lift $\tilde h_1\cup(\Theta\circ(\tilde h_1\times\mathrm{id}))$, is an orientation-preserving homeomorphism $M\setminus\partial_IM\to Q_\infty$, which maps the end at $S_i$ onto the image of the $\Omega_{\infty,i}$-region minus $\hat K_\infty$. With Steps~2 and~3 and Lemma~\ref{lem:mixtrunc}(b), this proves~(a) and the first statement of~(c).

\emph{Step 5: extensions.} By Lemma~\ref{lem:indtop}(a) for $\hat K_\infty$, and by the normal rays of $\hat K'$, as for $K_\infty$ in the proof of Proposition~\ref{prop:cctop}, $\Hy^3\setminus\mathrm{int}\,\hat K_\infty$ is the disjoint union of the sets $V_\alpha$, where $V_\alpha$ is the union of the set $\tilde W_\alpha\subset\hat K'\setminus\mathrm{int}\,\hat K_\infty$ of Lemma~\ref{lem:indtop}(a) and of the normal rays of the points of $\partial_\alpha\hat K'$, and $V_\alpha\cong\partial_\alpha\hat K_\infty\times[0,\infty)$ equivariantly. Every point of $V_\alpha\setminus\partial_\alpha\hat K_\infty$ lies on an $\alpha$-ray: in $\tilde W_\alpha$ by Lemma~\ref{lem:mixloc}(a), applied to the open half-space bounded by the supporting plane of $\hat K_\infty$ at the nearest point, which faces $\Omega_\alpha$ (Lemma~\ref{lem:indsides}(a)), and elsewhere by Corollary~\ref{cor:cctopology}(b). Hence $V_\alpha\subset K_\infty$ is the $I$-collar of Step~4 if $\Omega_\alpha$ is an $I$-component, and $V_\alpha\cap K_\infty=\partial_\alpha K_\infty$ if $\Omega_\alpha$ is an $F$-component, since the points of $K_\infty$ on $\alpha$-rays lie within $H<R$ of $\CH_\infty$. So $N_\infty\setminus\mathrm{int}\,Q_\infty\cong\partial Q_\infty\times[0,\infty)$, and $h\cup(h|_{\partial_FM}\times\mathrm{id})$ is a homeomorphism $\mathrm{int}\,M\to N_\infty$; adding the endpoints of the normal rays, through $\Theta$ for the $I$-collars and through $\hat K'$ for the finite sides, gives an orientation-preserving homeomorphism $\bar h\colon M\to\bar N_\infty$ whose $\varrho_\infty$-equivariant lift maps $\tilde S_l$ onto $\Omega_{\infty,l}$. So $\bar h$ induces $\varrho_\infty$, and it is isotopic to $h^{(n)}$, as $\mathrm{Mod}_0(M)$ is trivial.

(c) An isotopy from $\bar h$ to $h^{(n)}$ restricts to an isotopy between $\bar h|_{S_i}$ and $h^{(n)}|_{S_i}$, which both map onto $\Omega_{\infty,i}/\Gamma_{\infty,i}$, so the pulled-back conformal structures are isotopic, and the second one is $c_i$.
\end{proof}

\begin{proof}[Proof of Theorem~10 for $c=0$]
(a) Suppose first that $F\ne\emptyset$ and $I\cup\mathcal K\ne\emptyset$. Let $d_{j,n}$, $d_{k,n}$, $\varrho_n$, $\bar\jmath_n$ and $K_n$ be as in~\S\ref{sec:mixapprox}, along the subsequences of~\S\S\ref{sec:mixbounds}--\ref{sec:mixlimit}. By Proposition~\ref{prop:mixnondeg}, $\mathrm{int}\,K_\infty\ne\emptyset$. Put $N=N_\infty$, $\varrho=\varrho_\infty$, $K=K_\infty$ and $Q=Q_\infty$, and let $h$ and $\bar h$ be as in Proposition~\ref{prop:mixtop}. We check Definition~\ref{def:mixreal}. (a) $\varrho_\infty$ is faithful and convex co-compact, and $Q$ is a closed convex subset of $N$ containing $\CC(N)$. (b) This is Proposition~\ref{prop:mixtop}(b). (c) The lift of $\bar h$ maps $\tilde S_l$ onto $\Omega_{\infty,l}$, so the types defined by $\bar h$ are those of Lemma~\ref{lem:mixlabels}, for which $K_\infty$ is a mixed set (Lemma~\ref{lem:mixlimit}); the other statements are Proposition~\ref{prop:mixtop}(a) and Lemma~\ref{lem:mixtrunc}(b). (d) $h|_{S_j}=\psi_j$ is an isometry onto $\partial_{(j)}K_\infty/\Gamma_{\infty,j}$ with the quotient of $I_\infty$, which is the intrinsic metric of the component $h(S_j)$ of $\partial Q$ (Lemma~\ref{lem:mixJ}). (e) $\eps_{\Omega_{\infty,k}}\ge\eps_{\mathcal K}>0$ by Lemma~\ref{lem:mixlocal}(f); the dual metric $X_{\infty,k}$ is isometric to $(S_k,d^*_k)$ by $\bar\iota_k$ (Lemma~\ref{lem:mixKlim}), and $\bar\iota_k\circ G_k\circ h|_{S_k}=\bar\iota_k\circ G_k\circ\theta_k=\mathrm{id}$, so $\bar\iota_k$ is in the marking class of $h|_{S_k}$. (f) This is Proposition~\ref{prop:mixtop}(c). The statement on the sides $h(S_j)$ is Lemma~\ref{lem:mixJ}. If $I=\emptyset$, every normal ray is an $F$-ray, so $K_\infty\subset N_H(\CH_\infty)$ by Lemma~\ref{lem:mixlimit}(b), and $Q\subset N_H(\CC(N))$; if $I\ne\emptyset$, $Q$ contains an $I$-end, which contains points at arbitrarily large distance from $\CC(N)$.

If $F=\emptyset$, then $I=\{1,\dots,r\}$, and $M^\circ_I=\mathrm{int}\,M$. Since $\beta$ is surjective (\S\ref{sec:ccFQC}), there is $[\varrho]\in\mathcal C$ with $\beta([\varrho])=(c_i)$; let $j_\varrho$ be as in Theorem~\ref{thm:param} and $N=\Hy^3/\varrho(\pi_1M)$. Then $(N,N,j_\varrho|_{\mathrm{int}\,M})$ is a realization, with $K=\Hy^3$ and $\bar h=j_\varrho$, and $Q=N$ lies in no bounded neighbourhood of $\CC(N)$.

(b) If $I=\mathcal K=\emptyset$, then $X$ is a CBB$(-1)$ metric $d$ on $\partial M$, and Theorem~8 applies. Its case~(ii) with $M$ a twisted $I$-bundle requires $\partial M$ to be connected, and its case~(iii) requires $M$ to be a handlebody, whose boundary is compressible (Lemma~\ref{lem:indfuchs}). So either Theorem~8(i) holds, or $M\cong S\times[0,1]$ and $d$ is proto-Fuchsian, and then $d$ has a degenerate realization by the last statement of Theorem~8.
\end{proof}

\subsection{Geometrically finite manifolds: fillings and the limit structure}\label{sec:mixgf}
In this subsection and the next two, $c\ge1$ and $F\ne\emptyset$. By Lemma~\ref{lem:slopes} there are tuples of slopes $s_n$ tending to infinity such that $\partial_0M$ is incompressible in every partial filling $M_n^{(a)}$, $1\le a\le c$, for large $n$. Put $M_n=M_n^{(c)}$, and let $q_n\colon\pi_1M\to\pi_1M_n$ be the surjection induced by the inclusion (\S\ref{sec:gffill}). Then $M_n$ is compact, connected and orientable, with incompressible boundary $\partial_0M$, and $\mathrm{int}\,M_n$ admits a convex co-compact hyperbolic metric (Proposition~\ref{prop:filling}(i), applied to an admissible structure on $\mathrm{int}\,M$); so $M_n$ is as in~\S\ref{sec:mixthm} with $c=0$ and the same surfaces $S_l$. Since $\partial_0M$ is incompressible in $M_n$, by~\S\S\ref{sec:gffill} and~\ref{sec:indgffill}, $q_n$ is injective on each $\Pi_l$, and the lift of the inclusion maps $\tilde S_l$ onto the component $\tilde S_l^{(n)}$ of the preimage of $S_l$ in $\tilde M_n$ by a $q_n|_{\Pi_l}$-equivariant homeomorphism $p_n$, which preserves lengths of curves; and a closed curve on $S_k$ is contractible in $M$ if and only if it is contractible in $S_k$, if and only if it is contractible in $M_n$.

Let $d_{j,n}$ and $d_{k,n}$ be the approximants of~\S\ref{sec:mixapprox}, one for each filling, as in~\S\S\ref{sec:gfB1} and~\ref{sec:indgffill}, constructed surface by surface. For large $n$ the data $X_n=(c_i,d_{j,n},d_{k,n})$ satisfy the hypotheses of Theorem~\ref{thm:mixCS} on $M_n$, which gives a faithful convex co-compact representation $\mathrm{hol}_n$ of $\pi_1M_n$, an orientation-preserving homeomorphism $\bar\jmath_n\colon M_n\to\bar N_n$ inducing it, surfaces $S'_{l,n}$ and a convex set $C_n$, with preimage $K_n$, a mixed set by Lemma~\ref{lem:mixfinite}. Put
\[
\varrho_n=\mathrm{hol}_n\circ q_n,\qquad\Gamma_n=\varrho_n(\pi_1M),\qquad\Omega_{n,l}=\tilde{\bar\jmath}_n(\tilde S_l^{(n)}),\qquad\Gamma_{n,l}=\varrho_n(\Pi_l).
\]
Since $q_n$ is injective on $\Pi_l$, $\varrho_n|_{\Pi_l}$ is faithful, and $\Omega_{n,l}$ is a simply connected component of $\Omega_n$ with stabilizer $\Gamma_{n,l}\cong\pi_1S_l$; every component of $\Omega_n$ is a $\Gamma_n$-translate of exactly one $\Omega_{n,l}$, and the types of~\S\ref{sec:mixthm} for $M_n$ give $\Omega^I_n$, $\Omega^F_n$ and the mixed structure of $K_n$. We use the notation of~\S\ref{sec:mixapprox} for the realization on $M_n$, and move it to $\tilde S_l$ through $p_n$:
\[
\hat f_{n,j}=f_{n,j}\circ p_n\colon(\tilde S_j,\tilde d_{j,n})\to(\partial_{(j)}K_n,I_n),\qquad\hat\Phi_{n,k}=p_n^{-1}\circ\tilde\Phi_{n,k}\colon(\Sigma_{n,k},d_{\Sigma_{n,k}})\to(\tilde S_k,\tilde d_{k,n}).
\]
So $\hat f_{n,j}$ is a $\varrho_n|_{\Pi_j}$-equivariant isometry onto $\partial_{(j)}K_n$, and $\hat\Phi_{n,k}$ is an isometry onto $\tilde S_k$ with $\hat\Phi_{n,k}(\varrho_n(\gamma)\pi)=\gamma\,\hat\Phi_{n,k}(\pi)$ for $\gamma\in\Pi_k$; unlike the maps of~\S\S\ref{sec:gflimit} and~\ref{sec:indgfident}, they are defined on the whole of $\tilde S_l$. Let $Y_n\in\Teich(\partial_0M)$ be the conformal boundary of $\bar N_n$, marked through $\bar\jmath_n|_{\partial_0M}$; by~(R4), $Y_{n,i}=c_i$ for all $n$ and $i\in I$.

\begin{proposition}\label{prop:mixgfbounds}
For large $n$:
\begin{enumerate}[label=(\alph*)]
\item $H_n^{(l)}\le H$ for every $l\in F$, where $H=\max(H_J,H_{\mathcal K})$, with $H_J$ as in~\S\ref{sec:mixbounds} and $H_{\mathcal K}=\max_{k\in\mathcal K}\sup_nH_n^{(k)}<\infty$;
\item for every $k\in\mathcal K$, $\eps_n^{(k)}\ge\eps_{\mathcal K}$, and Lemma~\ref{lem:mixK}(a)--(d) holds with constants $s_0$, $D_0$, $\eps_{\mathcal K}$ and $K_q$ that do not depend on $n$;
\item the $Y_n$ lie in a compact subset of $\Teich(\partial_0M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The bound $H_n^{(j)}\le H_J$ is proved for each realization separately (compare Proposition~\ref{prop:indgfdist}). Proposition~\ref{prop:mixdistK} and Lemma~\ref{lem:mixK}(b),(c) are proved by contradiction along a sequence of realizations, but each step of their proofs takes place in a single realization and uses the data on one surface and facts valid for every compact manifold with convex co-compact interior and incompressible boundary: the components $\Omega_{n,l}$ are simply connected, Lemma~\ref{lem:ccdual}(c), $\mathrm{area}(\partial_k\CC_n)=4\pi(g_k-1)$, properties~(1)--(5), Lemma~\ref{lem:kernelcover} for $\tilde S_k\cong\tilde S_k^{(n)}$, and Lemmas~\ref{lem:mixloc}, \ref{lem:mixsides} and~\ref{lem:mixfinite} for $K_n$; none of these requires the manifold to be fixed, as observed in the proof of Lemma~\ref{lem:B1}. Parts~(a) and~(d) of Lemma~\ref{lem:mixK} concern one realization. The constants depend on the chosen slopes and approximants, not only on the data. (c) For each $n$, the proof of Proposition~\ref{prop:mixconf} applies on $M_n$, with the bounds of~(b), and $\Teich(\partial M_n)=\Teich(\partial_0M)$.
\end{proof}

By Proposition~\ref{prop:mixgfbounds}(c), after passing to a subsequence, $Y_n\to Y_\infty$ in $\Teich(\partial_0M)$, and $Y_{\infty,i}=c_i$. Let $\zeta$ be the admissible structure with marked conformal boundary $Y_\infty$ constructed in~\S\ref{sec:gfstrong}, with holonomy $\varrho_\infty$, image $\Gamma_\infty$, limit set $\Lambda_\infty$, domain of discontinuity $\Omega_\infty$ and convex hull $\CH_\infty$, and let $h^\zeta\colon M^\circ\to\bar M_\infty=(\Hy^3\cup\Omega_\infty)/\Gamma_\infty$ be the orientation-preserving homeomorphism inducing $\varrho_\infty$ constructed there, which carries the end at each $T_a$ onto a cusp and marks the conformal boundary of $\zeta$ as $Y_\infty$. Its lift $\tilde h^\zeta$ maps $\tilde S_l$ onto a component $\Omega^\zeta_l$ of $\Omega_\infty$, which is simply connected, with stabilizer $\Gamma_{\infty,l}=\varrho_\infty(\Pi_l)$, a non-elementary group; every component of $\Omega_\infty$ is a $\Gamma_\infty$-translate of exactly one $\Omega^\zeta_l$, and $\Omega_\infty/\Gamma_\infty\cong\partial_0M$ is compact. The types defined by $h^\zeta$ (\S\ref{sec:mixthm}) give $\Omega^I_\infty$, $\Omega^F_\infty$, $I$-rays and $F$-rays of $\Gamma_\infty$. The results of~\S\ref{sec:ccsets} hold for $\Gamma_\infty$, with compactness of $\Omega_\alpha/\Gamma_\alpha$ where it is used (\S\ref{sec:gflimit} and the proof of Lemma~\ref{lem:indsides}), and so do Lemma~\ref{lem:mixloc} and Definition~\ref{def:mixdual}, whose proofs rest on these results and the overlap principle.

After conjugating each $\varrho_n$ by some $A_n\in\PSL$, replacing $\tilde{\bar\jmath}_n$, $\mathrm{dev}_n$, $K_n$, $\hat K_n$, $\Omega_{n,l}$, $\hat f_{n,j}$, $\Sigma_{n,k}$ and $\hat\Phi_{n,k}$ by their conjugates, and passing to a subsequence, $\varrho_n\to\varrho_\infty$ algebraically, $\Gamma_n\to\Gamma_\infty$ geometrically, $\Lambda_n\to\Lambda_\infty$ in the Hausdorff topology, and $\CH_n\to\CH_\infty$ on compact sets. This is Proposition~\ref{prop:strong}, whose proof goes through with $Y_n\to Y_\infty$, Proposition~\ref{prop:filling} for $\zeta$, the Teichm\"uller maps $Y_\infty\to Y_n$, Theorem~\ref{thm:param} for $M_n$, and an orientation-preserving homeomorphism $M_n\to\bar N_n$ inducing $\mathrm{hol}_n$ through which the conformal boundary of $\bar N_n$ is $Y_n$, which here is $\bar\jmath_n$ (compare Proposition~\ref{prop:indgfstrong}). As in~\S\ref{sec:mixlimit}, if $x_n\to x$ in $\Hy^3$, then $\dist(x_n,\CH_n)\to\dist(x,\CH_\infty)$ and $q_n(x_n)\to q_\infty(x)$. After passing to a subsequence, $K_n\to K_\infty$ on compact sets, and, as in~\S\ref{sec:mixlimit}, $K_\infty$ is a $\Gamma_\infty$-invariant closed convex set with $\CH_\infty\subset K_\infty$.

\begin{lemma}\label{lem:mixgfnondeg}
$\Lambda_\infty$ lies in no round circle, and $\mathrm{int}\,K_\infty\supset\mathrm{int}\,\CH_\infty\ne\emptyset$.
\end{lemma}

\begin{proof}
The proof of the same two statements in Lemma~\ref{lem:indgfnondeg} applies here: its inputs are the group $\Gamma_\infty$, which contains $\varrho_\infty(\pi_1T_1)\cong\mathbb Z^2$, and the inclusion $\CH_\infty\subset K_\infty$.
\end{proof}

By Lemma~\ref{lem:domes}(d), the domes of distinct components of $\Omega_\infty$ are disjoint, and they are the components of $\partial\CH_\infty$. For a compact connected set $E\subset\Omega_\infty$, which misses $\Lambda_n$ for large $n$ since $\dist(E,\Lambda_\infty)>0$ and $\Lambda_n\to\Lambda_\infty$, let $W_n(E)$ be the component of $\Omega_n$ containing $E$.

\begin{lemma}\label{lem:mixstage}
Let $E\subset\Omega_\infty$ be compact and connected.
\begin{enumerate}[label=(\alph*)]
\item If $E\subset E'$ with $E'\subset\Omega_\infty$ compact and connected, then $W_n(E')=W_n(E)$ for large $n$.
\item Let $\gamma\in\pi_1M$, and let $E^+\subset\Omega_\infty$ be compact and connected with $\varrho_\infty(\gamma)E$ contained in the interior of $E^+$. Then, for large $n$, $\varrho_n(\gamma)E\subset E^+$ and $W_n(E^+)=\varrho_n(\gamma)W_n(E)$.
\item If $E$ lies in a component $\Omega'$ of $\Omega_\infty$, and $\Pi\subset\pi_1M$ is a finitely generated subgroup with $\varrho_\infty(\Pi)\subset\Stab_{\Gamma_\infty}(\Omega')$, then $\varrho_n(\Pi)\subset\Stab_{\Gamma_n}(W_n(E))$ for large $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For large $n$, $E'$ is a connected subset of $\Omega_n$ containing $E$. (b) Since $\varrho_n(\gamma)\to\varrho_\infty(\gamma)$ uniformly on $\hat\C$, $\varrho_n(\gamma)E$ lies in the interior of $E^+$ for large $n$; then $\varrho_n(\gamma)W_n(E)$ and $W_n(E^+)$ are components of $\Omega_n$ containing $\varrho_n(\gamma)E$, so they are equal. (c) Let $\gamma_1,\dots,\gamma_t$ generate $\Pi$, fix $z\in E$, and let $E'\subset\Omega'$ be a compact connected set containing $E$ and closed discs $D_a\subset\Omega'$ centred at the points $\varrho_\infty(\gamma_a)z\in\Omega'$. For large $n$, $W_n(E')=W_n(E)$ by~(a), and $\varrho_n(\gamma_a)z\in D_a\subset E'$. So $\varrho_n(\gamma_a)$ maps the point $z$ of $W_n(E)$ into $W_n(E)$, and, as $\Gamma_n$ permutes the components of $\Omega_n$, it stabilizes $W_n(E)$.
\end{proof}

\subsection{Seeds and labels}\label{sec:mixseeds}
There is no quasiconformal conjugacy between $\varrho_\infty$ and $\varrho_n$ here, since the fillings change the topology; the components of $\Omega_\infty$ are labelled through seeds. A \emph{seed} for $l$ is a closed round disc $E_l\subset\Omega_\infty$ of positive radius such that $E_l\subset\Omega_{n,l}$ for all large $n$. We write $\Omega'_l$ for the component of $\Omega_\infty$ containing $E_l$.

\begin{lemma}\label{lem:mixseeds}
After passing to a subsequence, every $l\in\{1,\dots,r\}$ has a seed. More precisely:
\begin{enumerate}[label=(\alph*)]
\item Let $P_n$ be oriented planes that meet a fixed compact subset of $\Hy^3$, bounding open half-spaces whose open ideal discs $D_n$ lie in $\Omega_{n,l}$. After passing to a subsequence, $P_n$ converges to a plane $P_\infty$, the open ideal disc $D_\infty$ of the limit half-space lies in $\Omega_\infty$, and every closed round disc in $D_\infty$ is a seed for $l$.
\item For $k\in\mathcal K$, the base planes $\pi^\circ_{n,k}=\hat\Phi_{n,k}^{-1}(\tilde b_k)\in\Sigma_{n,k}$ lie in a compact subset of $\dS^3$, and (a) applies to them; a limit $\pi^\circ_{\infty,k}$ is a supporting plane of $K_\infty$ with $\dist(\pi^\circ_{\infty,k},\CH_\infty)\ge\eps_{\mathcal K}$.
\item For $j\in J$, the points $x_{n,j}=\hat f_{n,j}(\tilde b_j)$ are bounded. After passing to a subsequence, $\hat f_{n,j}$ converges uniformly on compact sets to a $1$-Lipschitz, $\varrho_\infty|_{\Pi_j}$-equivariant map $f_j\colon(\tilde S_j,\tilde d_j)\to\Hy^3$ with $f_j(\tilde S_j)\subset\partial K_\infty\cap N_H(\CH_\infty)$, the tangent planes $\pi_{n,j}$ of $\partial K_n$ at $x_{n,j}$ converge to a plane $\pi^\circ_j$ which supports $K_\infty$ at $x_j=f_j(\tilde b_j)$, and (a) applies to the $\pi_{n,j}$.
\item For $i\in I$, there are bounded points $x_n\in\Dome(\Omega_{n,i})$ and unit vectors $\nu_n$ with $(x_n,\nu_n)\in\Nb_{\Omega_{n,i}}$, and (a) applies to the planes $P_0(x_n,\nu_n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Identify oriented planes with unit spacelike vectors $y\in\dS^3\subset\R^{3,1}$, the half-space of $y$ being the set of points $x\in\Hy^3$ with $\langle x,y\rangle>0$, whose open ideal disc $D_y$ is the set of classes $[\xi]$ of future-directed null vectors $\xi$ with $\langle\xi,y\rangle>0$. The planes meeting a fixed compact set form a compact subset of $\dS^3$, so $y_n\to y_\infty$ after passing to a subsequence. If $E\subset D_{y_\infty}$ is compact, then $\min_E\langle\xi,y_\infty\rangle>0$ for the representatives $\xi=(1,\vec\xi)$, so $\langle\xi,y_n\rangle>0$ on $E$ for large $n$, that is, $E\subset D_n\subset\Omega_{n,l}$. If $\xi\in D_\infty\cap\Lambda_\infty$, a closed disc $E\ni\xi$ in $D_\infty$ lies in $D_n$ for large $n$, and since $\Lambda_n\to\Lambda_\infty$, there are $\xi_n\in\Lambda_n$ with $\xi_n\to\xi$, so $\xi_n\in E\subset\Omega_n$ for large $n$, a contradiction. So $D_\infty\subset\Omega_\infty$.

(b) We follow the proof of Lemma~\ref{lem:gfbase}, which is that of Lemma~\ref{lem:cclabels}(b), for one side and with the isometry $\hat\Phi_{n,k}$. For generators $\gamma_a$ of $\Pi_k$, $d_{\Sigma_{n,k}}(\pi^\circ_{n,k},\varrho_n(\gamma_a)\pi^\circ_{n,k})=\tilde d_{k,n}(\tilde b_k,\gamma_a\tilde b_k)\le C$ (Lemma~\ref{lem:kernelcover}), so the foot points $q_n=q(\pi^\circ_{n,k})\in\CH_n$ satisfy $d(q_n,\varrho_n(\gamma_a)q_n)\le K_qC$ (Lemma~\ref{lem:mixK}(d), Proposition~\ref{prop:mixgfbounds}(b), and $\varpi_{n,k}$ is $1$-Lipschitz). They are bounded: otherwise a limit point $\xi\in S^2$ would be fixed by every $\varrho_\infty(\gamma_a)$, and $\Gamma_{\infty,k}$ would be elementary. Each $\pi^\circ_{n,k}$ meets $\bar B(q_n,H)$ (Lemma~\ref{lem:G}(a), applicable by Lemma~\ref{lem:mixsides}), and its touching point lies within $H+r_{\max}$ of $q_n$, where $\cosh r_{\max}=\sinh H/\sinh\eps_{\mathcal K}$ (Lemma~\ref{lem:speed}(b), applicable by Lemma~\ref{lem:mixsides}). So the base planes lie in a compact subset of $\dS^3$, and a limit $\pi^\circ_{\infty,k}$ contains a point of $K_\infty$; a point of $K_\infty$ in its open half-space would be a limit of points of $K_n$ in the open half-spaces of the $\pi^\circ_{n,k}$, so $\pi^\circ_{\infty,k}$ supports $K_\infty$; and $\dist(\pi^\circ_{\infty,k},\CH_\infty)\ge\eps_{\mathcal K}$, since $\dist(\pi^\circ_{n,k},\CH_n)\ge\eps_{\mathcal K}$ (Lemma~\ref{lem:mixloc}(e)) and $\CH_n\to\CH_\infty$. Finally, $\pi^\circ_{n,k}$ faces $\Omega_{n,k}$, so (a) applies.

(c) This is Lemma~\ref{lem:indgfsidemaps}, with the convergence of the tangent planes $\pi_{n,j}$ to a supporting plane $\pi^\circ_j$ shown in~\S\ref{sec:indgfident}, for one side. As $\hat f_{n,j}$ is an isometry onto $(\partial_{(j)}K_n,I_n)$ and $d\le I_n$, $d(x_{n,j},\varrho_n(\gamma_a)x_{n,j})\le\tilde d_{j,n}(\tilde b_j,\gamma_a\tilde b_j)\le\tilde d_j(\tilde b_j,\gamma_a\tilde b_j)+1$ for large $n$, by Lemma~\ref{lem:inddata}(b), and the $x_{n,j}$ are bounded as in~(b). The Arzel\`a--Ascoli theorem gives $f_j$. By Lemma~\ref{lem:indconv}(b) and Lemma~\ref{lem:mixgfnondeg}, $f_j(\tilde S_j)\subset\partial K_\infty$, and $\dist(\hat f_{n,j}(x),\CH_n)\le H_n^{(j)}\le H$ gives $f_j(\tilde S_j)\subset N_H(\CH_\infty)$. By Lemma~\ref{lem:mixfinite}(d), $\pi_{n,j}$ faces $\Omega_{n,j}$. The planes $\pi_{n,j}$ pass through the bounded points $x_{n,j}$, so a subsequence converges to a plane $\pi^\circ_j$ through $x_j$, and a point of $K_\infty$ in the open half-space of $\pi^\circ_j$ would be a limit of points of $K_n$ in the open half-spaces of the $\pi_{n,j}$; so $\pi^\circ_j$ supports $K_\infty$ at $x_j$.

(d) Let $\varsigma_n\colon\Omega_{n,i}\to\mathcal D_{n,i}\cong\Hy^2$ be the $\Gamma_{n,i}$-equivariant $K_0$-quasiconformal homeomorphism of the proof of Proposition~\ref{prop:mixconf}. By~(R4) there is a homeomorphism $\kappa_n$ of $S_i$, isotopic to the identity, such that $\bar\jmath_n\circ\kappa_n\colon(S_i,c_i)\to\Omega_{n,i}/\Gamma_{n,i}$ is conformal. Lift an isotopy from $\bar\jmath_n|_{S_i}$ to $\bar\jmath_n\circ\kappa_n$, starting at $\tilde{\bar\jmath}_n\circ p_n$ on $\tilde S_i$; along a lifted homotopy the homomorphism expressing equivariance is constant, as in the proof of Lemma~\ref{lem:mixlabels}, so the end of the lift is a $\varrho_n|_{\Pi_i}$-equivariant conformal homeomorphism $\tilde\imath_n$ from $\tilde S_i$, with the lift of $c_i$, onto $\Omega_{n,i}$. Then $\varsigma_n\circ\tilde\imath_n\colon\tilde S_i\to\mathcal D_{n,i}$ is a $\varrho_n|_{\Pi_i}$-equivariant $K_0$-quasiconformal homeomorphism, which descends to a $K_0$-quasiconformal homeomorphism $\mu_n$ from $(S_i,c_i)$ onto the hyperbolic surface $X_n=\mathcal D_{n,i}/\Gamma_{n,i}$. So the marked hyperbolic surfaces $[X_n,\mu_n]$ lie in the closed ball $\mathcal B$ of radius $\frac12\log K_0$ about $c_i$ for the Teichm\"uller metric of $\Teich(S_i)$, which is compact, since this metric is proper.

Fix generators $\gamma_1,\dots,\gamma_t$ of $\Pi_i$. For $[X]\in\Teich(S_i)$ with a holonomy representation $\rho_X\colon\Pi_i\to\mathrm{PSL}_2(\R)$, defined up to conjugation, put $\delta([X])=\inf_{x\in\Hy^2}\max_ad(x,\rho_X(\gamma_a)x)$. This does not depend on the choice of $\rho_X$, and $\delta$ is upper semicontinuous, since the holonomy map from $\Teich(S_i)$ to $\mathrm{Hom}(\Pi_i,\mathrm{PSL}_2(\R))/\mathrm{PSL}_2(\R)$ is continuous and $\{\rho:\max_ad(x_0,\rho(\gamma_a)x_0)<c\}$ is open for all $x_0$ and $c$. Hence $C_1=\sup_{\mathcal B}\delta<\infty$. The action of $\Pi_i$ on $\mathcal D_{n,i}\cong\Hy^2$ through $\varrho_n$ is a holonomy representation of $[X_n,\mu_n]$, since $\varsigma_n\circ\tilde\imath_n$ is an equivariant lift of $\mu_n$; so there is $\hat x_n\in\mathcal D_{n,i}$ with $d_{\mathcal D_{n,i}}(\hat x_n,\varrho_n(\gamma_a)\hat x_n)\le C_1+1$ for every $a$. Put $x_n=\varpi_{n,i}(\hat x_n)\in\Dome(\Omega_{n,i})$ (Lemma~\ref{lem:domes}(a)). As $\varpi_{n,i}$ is $1$-Lipschitz and $\Gamma_{n,i}$-equivariant, $d(x_n,\varrho_n(\gamma_a)x_n)\le C_1+1$, and the $x_n$ are bounded, as in~(b), since $\Gamma_{\infty,i}$ is non-elementary. By Lemma~\ref{lem:domes}(a) there is $\nu_n$ with $(x_n,\nu_n)\in\Nb_{\Omega_{n,i}}$, and then $\Delta_0(x_n,\nu_n)\subset\Omega_{n,i}$; the plane $P_0(x_n,\nu_n)$ passes through $x_n$, and (a) applies.
\end{proof}

Write $\Omega'_l=\varrho_\infty(g_l)\Omega^\zeta_{\sigma(l)}$, where $\sigma(l)\in\{1,\dots,r\}$ is the type of $\Omega'_l$ defined by $h^\zeta$ and $g_l\in\pi_1M$.

\begin{lemma}\label{lem:mixtype}
\begin{enumerate}[label=(\alph*)]
\item Every compact subset of $\Omega'_l$ lies in $\Omega_{n,l}$ for large $n$.
\item Every compact subset of $\Omega^\zeta_{\sigma(l)}$ lies, for $n$ large depending on the subset, in $\varrho_n(g_l)^{-1}\Omega_{n,l}$, a component of type $l$; and, for large $n$, $\Gamma_{n,\sigma(l)}$ stabilizes this component.
\item $\sigma$ is a bijection of $\{1,\dots,r\}$.
\item If $\sigma(l)=l$, then $\varrho_n(g_l)^{-1}\Omega_{n,l}=\Omega_{n,l}$ for large $n$, so every compact subset of $\Omega^\zeta_l$ lies in $\Omega_{n,l}$ for large $n$.
\item If $\sigma\ne\mathrm{id}$, then $r=2$, $\sigma$ is the transposition of $\{1,2\}$, and $\Lambda_n$ is a Jordan curve for all large $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E\subset\Omega'_l$ be compact. Joining finitely many closed discs in $\Omega'_l$ covering $E$ to $E_l$ by paths in $\Omega'_l$ gives a compact connected set $E'\subset\Omega'_l$ containing $E\cup E_l$. For large $n$, $E'$ lies in one component of $\Omega_n$, which contains $E_l\subset\Omega_{n,l}$, and so is $\Omega_{n,l}$.

(b) Let $E\subset\Omega^\zeta_{\sigma(l)}$ be compact and connected, and let $E^+\subset\Omega'_l$ be compact and connected with $\varrho_\infty(g_l)E$ in its interior. By~(a), $W_n(E^+)=\Omega_{n,l}$, and by Lemma~\ref{lem:mixstage}(b), $W_n(E^+)=\varrho_n(g_l)W_n(E)$. So $E\subset W_n(E)=\varrho_n(g_l)^{-1}\Omega_{n,l}$. Every compact subset of $\Omega^\zeta_{\sigma(l)}$ lies in such a set $E$. Since $\Stab(\Omega^\zeta_{\sigma(l)})=\varrho_\infty(\Pi_{\sigma(l)})$, Lemma~\ref{lem:mixstage}(c) shows that $\Gamma_{n,\sigma(l)}$ stabilizes $W_n(E)$.

(c) If $\sigma(l)=\sigma(l')=s$ with $l\ne l'$, then by~(b) a closed disc in $\Omega^\zeta_s$ lies, for large $n$, both in a component of type $l$ and in a component of type $l'$, which is impossible. So $\sigma$ is injective, hence bijective.

(d) By~(b), $\varrho_n(g_l)^{-1}\Omega_{n,l}$ is a component of type $l$ stabilized by $\Gamma_{n,l}$, so it is $\Omega_{n,l}$ by Lemma~\ref{lem:mixdich} for $M_n$.

(e) If $\sigma(l)\ne l$, then by~(b), $\Gamma_{n,\sigma(l)}$ stabilizes a component of type $l\ne\sigma(l)$, which is therefore not $\Omega_{n,\sigma(l)}$. Lemma~\ref{lem:mixdich} for $M_n$ gives, for large $n$, that $\Lambda_n$ is a Jordan curve, $r=2$ and $\{l,\sigma(l)\}=\{1,2\}$; a permutation of $\{1,2\}$ that moves $l$ is the transposition.
\end{proof}

The label lemmas of~\S\S\ref{sec:gflimit} and~\ref{sec:indgfident} use properties of the limit convex set near the relevant components, which here are proved with the labels only in~\S\ref{sec:mixgfident}. Before the labels are known, they come from Lemma~\ref{lem:mixlocal}, whose setting holds here by Proposition~\ref{prop:mixgfbounds}(a),(b) and~\S\ref{sec:mixgf}, applied to the components given by the next lemma.

\begin{lemma}\label{lem:mixstar}
Let $l\in F$, $\gamma\in\pi_1M$, $\Omega_\alpha=\varrho_\infty(\gamma)\Omega'_l$ and $\Omega_{\alpha_n}=\varrho_n(\gamma)\Omega_{n,l}$. Then every compact subset of $\Omega_\alpha$ lies in $\Omega_{\alpha_n}$ for large $n$; so $\Omega_\alpha$ satisfies~$(\star)$, and Lemma~\ref{lem:mixlocal} applies to it.
\end{lemma}

\begin{proof}
Let $E\subset\Omega_\alpha$ be compact. Choose a compact connected set $E^0\subset\Omega'_l$ containing $\varrho_\infty(\gamma)^{-1}E$ and $E_l$, and a compact connected set $E^+\subset\Omega_\alpha$ whose interior contains $\varrho_\infty(\gamma)E^0$. By Lemma~\ref{lem:mixtype}(a) and Lemma~\ref{lem:mixstage}(b), $W_n(E^+)=\varrho_n(\gamma)W_n(E^0)=\varrho_n(\gamma)\Omega_{n,l}=\Omega_{\alpha_n}$, so $E\subset E^+\subset\Omega_{\alpha_n}$.
\end{proof}

\begin{proposition}\label{prop:mixFlabels}
For every $l\in F$, $\Stab_{\Gamma_\infty}(\Omega'_l)=\Gamma_{\infty,l}$ and $\Omega'_l=\Omega^\zeta_l$; in particular $\sigma(l)=l$.
\end{proposition}

\begin{proof}
\emph{Step 1: the dual sides.} Let $k\in\mathcal K$, and put $\Sigma_{\infty,k}=\Sigma_{\Omega'_k}(K_\infty)$, which is connected by Lemmas~\ref{lem:mixstar} and~\ref{lem:mixlocal}(g). The open ideal disc of the half-space of $\pi^\circ_{\infty,k}$ contains $E_k$ and lies in $\Omega_\infty$ (Lemma~\ref{lem:mixseeds}(a),(b)), hence in $\Omega'_k$; so $\pi^\circ_{\infty,k}\in\Sigma_{\infty,k}$.

As in Lemma~\ref{lem:gflabels}(b), if $\pi_n\in\Sigma_{n,k}$ converge to $\pi$ and $d_{\Sigma_{n,k}}(\pi^\circ_{n,k},\pi_n)\le C$, then $\pi\in\Sigma_{\infty,k}$. Indeed, paths $c_n$ in $\Sigma_{n,k}$ from $\pi^\circ_{n,k}$ to $\pi_n$ of length at most $C+1$ have foot points within $K_q(C+1)$ of the bounded points $q(\pi^\circ_{n,k})$ (Lemma~\ref{lem:mixK}(d)), and each plane $c_n(s)$ meets $\bar B(q(c_n(s)),H)$; by Lemma~\ref{lem:speed}(c), with $f\ge\eps_{\mathcal K}$, the paths are equi-Lipschitz into $\R^{3,1}$, so a subsequence converges to a path $c$ from $\pi^\circ_{\infty,k}$ to $\pi$ through supporting planes of $K_\infty$, by the limit argument of Lemma~\ref{lem:mixseeds}(b); and $c$ stays in $\Sigma_{\infty,k}$, since the sets $\Sigma_\beta(K_\infty)$ are open in the space of supporting planes of $K_\infty$, by the overlap principle. For $\gamma\in\Pi_k$, the planes $\varrho_n(\gamma)\pi^\circ_{n,k}\in\Sigma_{n,k}$, at $d_\Sigma$-distance $\tilde d_{k,n}(\tilde b_k,\gamma\tilde b_k)\le C_\gamma$ from $\pi^\circ_{n,k}$, converge to $\varrho_\infty(\gamma)\pi^\circ_{\infty,k}$, which therefore lies in $\Sigma_{\infty,k}$ and faces $\varrho_\infty(\gamma)\Omega'_k$; so $\Gamma_{\infty,k}\subset\Stab(\Omega'_k)$, as in Lemma~\ref{lem:gflabels}(c).

By Lemma~\ref{lem:mixlocal}(h), Lemma~\ref{lem:unifchart} holds at every plane of $\Sigma_{\infty,k}$. The boundedness step in the proof of Lemma~\ref{lem:iota} (as applied in~\S\ref{sec:gflimit}) needs, besides this, a path in the connected surface $\Sigma_{\infty,k}$, the statement just proved, and Lemma~\ref{lem:Lstrong} for $K_n$ (Lemma~\ref{lem:mixsides}). It gives: for every $\pi'\in\Sigma_{\infty,k}$ there is $C(\pi')$ such that every sequence $\pi'_n\in\Sigma_{n,k}$ converging to $\pi'$ satisfies $d_{\Sigma_{n,k}}(\pi^\circ_{n,k},\pi'_n)\le C(\pi')$ for large $n$; such sequences exist; and two of them have $d_\Sigma$-distance tending to $0$.

Finally, we show that $\Stab(\Omega'_k)\subset\Gamma_{\infty,k}$, as in Lemma~\ref{lem:gfstab}. Let $g=\varrho_\infty(\gamma)$ stabilize $\Omega'_k$. By Lemma~\ref{lem:mixtype}(a), a point $z\in\Omega'_k$ and a closed disc about $gz$ in $\Omega'_k$ lie in $\Omega_{n,k}$ for large $n$, and $\varrho_n(\gamma)z\to gz$; so $\varrho_n(\gamma)$ maps a point of $\Omega_{n,k}$ into $\Omega_{n,k}$, and $\varrho_n(\gamma)\in\Gamma_{n,k}$: $\varrho_n(\gamma)=\varrho_n(\gamma'_n)$ with $\gamma'_n\in\Pi_k$. The planes $\varrho_n(\gamma)\pi^\circ_{n,k}\in\Sigma_{n,k}$ converge to $g\pi^\circ_{\infty,k}$, which faces $g\Omega'_k=\Omega'_k$ and so lies in $\Sigma_{\infty,k}$. By the boundedness statement and the equivariance of $\hat\Phi_{n,k}$,
\[
\tilde d_{k,n}(\tilde b_k,\gamma'_n\tilde b_k)=d_{\Sigma_{n,k}}(\pi^\circ_{n,k},\varrho_n(\gamma)\pi^\circ_{n,k})\le C(g\pi^\circ_{\infty,k}).
\]
By Lemma~\ref{lem:kernelcover}, $\tilde d^*_k(\tilde b_k,\gamma'_n\tilde b_k)$ is bounded, so the $\gamma'_n$ lie in a finite set, and $\gamma'_n=\gamma'$ along a subsequence. Then $\varrho_\infty(\gamma)=\varrho_\infty(\gamma')$, by algebraic convergence, and $\gamma=\gamma'\in\Pi_k$, as $\varrho_\infty$ is faithful.

\emph{Step 2: the induced sides.} Let $j\in J$. The open ideal disc of the half-space of $\pi^\circ_j$ contains $E_j$, so $\pi^\circ_j$ faces $\Omega'_j$. The set $f_j(\tilde S_j)$ is connected and lies in $\partial K_\infty\cap N_H(\CH_\infty)\subset\partial\hat K_\infty$ (Lemma~\ref{lem:mixseeds}(c)), and it contains $x_j$, at which $\pi^\circ_j$ is a supporting plane of $\hat K_\infty$ facing $\Omega'_j$. By Lemma~\ref{lem:indsides}(a),(c), $x_j$ lies in the component $\partial_{\Omega'_j}\hat K_\infty$ of $\partial\hat K_\infty$, so $f_j(\tilde S_j)\subset\partial_{\Omega'_j}\hat K_\infty$, which is a component of $\partial K_\infty$ by Lemma~\ref{lem:mixlocal}(d) and Lemma~\ref{lem:mixgfnondeg}. For $\gamma\in\Pi_j$, $\varrho_\infty(\gamma)x_j=f_j(\gamma\tilde b_j)$ lies in $\partial_{\Omega'_j}\hat K_\infty$ and in $\varrho_\infty(\gamma)\partial_{\Omega'_j}\hat K_\infty=\partial_{\varrho_\infty(\gamma)\Omega'_j}\hat K_\infty$ (Lemma~\ref{lem:indsides}(d)), and these sides are disjoint unless the components coincide; so $\Gamma_{\infty,j}\subset\Stab(\Omega'_j)$, as in Lemma~\ref{lem:indgflabels}(c). Conversely, let $g=\varrho_\infty(\gamma)$ stabilize $\Omega'_j$. As in Step~1, $\varrho_n(\gamma)=\varrho_n(\gamma'_n)$ with $\gamma'_n\in\Pi_j$. Put $X_n=x_{n,j}$ and $X'_n=\varrho_n(\gamma)X_n=\hat f_{n,j}(\gamma'_n\tilde b_j)\in\partial_{(j)}K_n$. Then $X_n\to x_j$ and $X'_n\to gx_j$, and both limits lie in $\partial_{\Omega'_j}\hat K_\infty$, which $g$ preserves and which is a single component of $\partial K_\infty$. By Lemma~\ref{lem:indgfintrinsic}(a),(b), which hold for closed convex sets $K_n\to K_\infty$ with $\mathrm{int}\,K_\infty\ne\emptyset$ (Lemma~\ref{lem:mixgfnondeg}), $I_n(X_n,X'_n)\to I_\infty(x_j,gx_j)<\infty$. As $\hat f_{n,j}$ is an isometry onto $(\partial_{(j)}K_n,I_n)$, $\tilde d_{j,n}(\tilde b_j,\gamma'_n\tilde b_j)$ is bounded, and so is $\tilde d_j(\tilde b_j,\gamma'_n\tilde b_j)$, by Lemma~\ref{lem:inddata}(b); we conclude as in Step~1, as in Lemma~\ref{lem:indgfstab}.

\emph{Step 3.} Let $l\in F$ and $G=\Gamma_{\infty,l}$. By Steps~1 and~2, $G$ is the full stabilizer of $\Omega'_l$, as it is of $\Omega^\zeta_l$; so the proof of Lemma~\ref{lem:gfmatch}, with $\Omega'_l$ and $\Omega^\zeta_l$ in place of $\Omega_{\infty,j}$ and $\Omega^\zeta_j$, shows that $\Omega'_l=\Omega^\zeta_l$. Then $\varrho_\infty(g_l)\Omega^\zeta_{\sigma(l)}=\Omega^\zeta_l$ gives $\sigma(l)=l$, since the type of a component is well defined.
\end{proof}

\begin{proposition}\label{prop:mixIlabels}
$\sigma=\mathrm{id}$, and for every $l\in\{1,\dots,r\}$, every compact subset of $\Omega^\zeta_l$ lies in $\Omega_{n,l}$ for large $n$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:mixFlabels}, $\sigma$ fixes every element of $F$, and $F\ne\emptyset$. If $\sigma\ne\mathrm{id}$, then by Lemma~\ref{lem:mixtype}(e), $r=2$ and $\sigma$ is the transposition of $\{1,2\}$, which fixes no element, a contradiction. So $\sigma=\mathrm{id}$, and Lemma~\ref{lem:mixtype}(d) gives the second statement.
\end{proof}

From now on, $\Omega_{\infty,l}=\Omega^\zeta_l$.

\begin{corollary}\label{cor:mixkernel}
For $\gamma\in\pi_1M$ and $l\in\{1,\dots,r\}$, every compact subset of $\varrho_\infty(\gamma)\Omega_{\infty,l}$ lies in $\varrho_n(\gamma)\Omega_{n,l}$ for large $n$. Every compact subset of $\Omega^I_\infty$, or of $\Omega^F_\infty$, lies in $\Omega^I_n$, or in $\Omega^F_n$, for large $n$.
\end{corollary}

\begin{proof}
The first statement follows from Proposition~\ref{prop:mixIlabels} and Lemma~\ref{lem:mixstage}(b), as in the proof of Lemma~\ref{lem:mixstar}. For the second, cover a compact subset of the open set $\Omega^I_\infty$, or $\Omega^F_\infty$, by finitely many closed discs, each contained in one component.
\end{proof}

\subsection{The limit and the proof for geometrically finite manifolds}\label{sec:mixgfident}

\begin{lemma}\label{lem:mixgflimit}
\begin{enumerate}[label=(\alph*)]
\item For the closed set $A_\infty=\Lambda_\infty\cup\Omega^I_\infty=\hat\C\setminus\Omega^F_\infty$, $\conv(A_\infty)\cap\Hy^3\subset K_\infty$ (Klein model); in particular every $I$-ray of $\Gamma_\infty$ lies in $K_\infty$.
\item Every $F$-ray of $\Gamma_\infty$ meets $K_\infty$ in a segment $[0,t^*]$ with $t^*\le H$.
\end{enumerate}
Hence $K_\infty$ is a mixed set for $\Gamma_\infty$ and the types defined by $h^\zeta$, with $H_F\le H$.
\end{lemma}

\begin{proof}
(a) Every point of $A_\infty$ is a limit of points of $A_n=\Lambda_n\cup\Omega^I_n$: for points of $\Lambda_\infty$ since $\Lambda_n\to\Lambda_\infty$, and for points of $\Omega^I_\infty$ by Corollary~\ref{cor:mixkernel}. Let $x\in\conv(A_\infty)\cap\Hy^3$. By Carath\'eodory's theorem, $x=\sum_{a=1}^4\lambda_a\xi_a$ with $\xi_a\in A_\infty$, $\lambda_a\ge0$ and $\sum_a\lambda_a=1$. Choose $\xi_{a,n}\in A_n$ with $\xi_{a,n}\to\xi_a$, and put $x_n=\sum_a\lambda_a\xi_{a,n}\in\conv(A_n)$. The closure of $K_n$ in $\bar B^3$ is convex and contains $A_n$ (Lemma~\ref{lem:mixloc}(b)), hence $\conv(A_n)$; for large $n$, $x_n$ lies in the open ball, hence in $K_n$; and $x_n\to x$, so $x\in K_\infty$. An $I$-ray is the Klein segment from $q\in\CH_\infty\subset\conv(A_\infty)$ to $e(q,\nu)\in A_\infty$.

(b) The endpoint of an $F$-ray lies in a translate of some $\Omega_{\infty,l}$ with $l\in F$, and $\Omega_{\infty,l}=\Omega'_l$ (Proposition~\ref{prop:mixFlabels}); so this is Lemma~\ref{lem:mixlocal}(a), by Lemma~\ref{lem:mixstar}.
\end{proof}

\begin{lemma}\label{lem:mixgftrunc}
Put $R=H+1$ and $\hat K_\infty=K_\infty\cap N_R(\CH_\infty)$.
\begin{enumerate}[label=(\alph*)]
\item Lemma~\ref{lem:mixtrunc} holds for $\Gamma_\infty$, $K_\infty$ and $\hat K_\infty$. For $l\in F$, put $\partial_{(l)}K_\infty=\partial_{\Omega_{\infty,l}}K_\infty$; its stabilizer is $\Gamma_{\infty,l}$, and every component of $\partial K_\infty$ is a $\Gamma_\infty$-translate of exactly one $\partial_{(l)}K_\infty$.
\item Let $p\in\Lambda_\infty$ be a parabolic fixed point, normalized to $p=\infty$ in the upper half-space model. Then $\CH_\infty\supset\{t\ge t_p\}$ for some $t_p$, the open horoball $\{t>t_p\}$ lies in $\mathrm{int}\,K_\infty$, and $\partial K_\infty\subset\{t\le t_p\}$. The quotient $\hat Q_\infty=\hat K_\infty/\Gamma_\infty$ is the union of a compact set and of finitely many cusp regions $B/\Stab_{\Gamma_\infty}(B)\cong T^2\times(0,\infty)$, one for each cusp of $N_\infty=\Hy^3/\Gamma_\infty$, where each $B$ is an open horoball contained in $\CH_\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $K_\infty$ is a mixed set with $H_F\le H$ (Lemma~\ref{lem:mixgflimit}), $\mathrm{int}\,K_\infty\ne\emptyset$ (Lemma~\ref{lem:mixgfnondeg}), every $F$-component satisfies~$(\star)$ (Lemma~\ref{lem:mixstar} and Proposition~\ref{prop:mixFlabels}), and Lemma~\ref{lem:indsides} applies to $\Gamma_\infty$, whose domain of discontinuity has compact quotient (\S\ref{sec:indgflimit}); so the proof of Lemma~\ref{lem:mixtrunc} applies. The stabilizer is given by Lemma~\ref{lem:indsides}(d) and $\Stab(\Omega_{\infty,l})=\Gamma_{\infty,l}$, and every $F$-component is a translate of exactly one $\Omega_{\infty,l}$.

(b) This is Lemma~\ref{lem:indgfcusps}, with $K_\infty$ and $H_0(d)$ replaced by $\hat K_\infty$ and $R$. Its proof draws only on the limit set, for $\CH_\infty\supset\{t\ge t_p\}$, the geometric finiteness of $\Gamma_\infty$, and $\hat K_\infty\subset N_R(\CH_\infty)$; the horoballs $B_p=\{t>s_pe^{-R}\}$ chosen there satisfy $s_pe^{-R}\ge t_p$, so $B_p\subset\CH_\infty$. Finally, $\partial K_\infty$ misses the open set $\{t>t_p\}\subset\mathrm{int}\,K_\infty$.
\end{proof}

Put $Q_\infty=K_\infty/\Gamma_\infty$. Let $i\in I$. For every component $\Omega_\alpha$ of type $i$, the $\alpha$-region lies in $\mathrm{int}\,K_\infty$ (Lemma~\ref{lem:mixgflimit}(a) and Lemma~\ref{lem:mixloc}(c)), and its image in $N_\infty$ is the $I$-end facing $\Omega_{\infty,i}/\Gamma_{\infty,i}$. The marked conformal boundary of $\zeta$ through $h^\zeta$ is $Y_\infty$, and $Y_{\infty,i}=c_i$, so the conformal structure of $h^\zeta(S_i)=\Omega_{\infty,i}/\Gamma_{\infty,i}$, pulled back by $h^\zeta$, is isotopic to $c_i$.

For $k\in\mathcal K$, define $\Sigma_{\infty,k}$ and $X_{\infty,k}$ as in~\S\ref{sec:mixident}, through the $\Gamma_\infty$-convex set $K'_\infty$ of Lemma~\ref{lem:mixlocal}(g), which applies to $\Omega_{\infty,k}=\Omega'_k$ (Lemma~\ref{lem:mixstar}); by Lemmas~\ref{lem:ccG} and~\ref{lem:ccdual} for $K'_\infty$, $X_{\infty,k}$ is a closed surface homeomorphic to $\Omega_{\infty,k}/\Gamma_{\infty,k}$.

\begin{lemma}\label{lem:mixgfJ}
\begin{enumerate}[label=(\alph*)]
\item For $j\in J$, the map $f_j$ of Lemma~\ref{lem:mixseeds}(c) is an isometry from $(\tilde S_j,\tilde d_j)$ onto $(\partial_{(j)}K_\infty,I_\infty)$, where $I_\infty$ is the intrinsic metric of $\partial K_\infty$, and it induces an isometry $\psi_j$ from $(S_j,d_j)$ onto the boundary component $\partial_{(j)}K_\infty/\Gamma_{\infty,j}$ of $Q_\infty$, with its intrinsic metric. Moreover, $\partial_{(j)}K_\infty\subset\CH_\infty$ if and only if $d_j$ is hyperbolic, and then $\partial_{(j)}K_\infty=\Dome(\Omega_{\infty,j})$, which is a component of $\partial\CH_\infty$.
\item For $k\in\mathcal K$, the conclusion of Lemma~\ref{lem:mixKlim} holds, with $\hat\Phi_{n,k}$ in place of $\tilde\Phi_{n,k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We follow the proof of Proposition~\ref{prop:indgfident}, as in the proof of Lemma~\ref{lem:mixJ}. By Lemma~\ref{lem:inddata}(b), $\hat f_{n,j}\to f_j$ (Lemma~\ref{lem:mixseeds}(c)) and Corollary~\ref{cor:alexlocal}, which holds for closed convex sets $K_n\to K_\infty$ with $\mathrm{int}\,K_\infty\ne\emptyset$, $I_\infty(f_j(x),f_j(y))=\tilde d_j(x,y)$. By Step~2 of the proof of Proposition~\ref{prop:mixFlabels}, $f_j(\tilde S_j)$ lies in the component $\partial_{(j)}K_\infty$ of $\partial K_\infty$, whose topology is induced by $I_\infty$ (Lemma~\ref{lem:indgfintrinsic}(a)); $f_j$ is onto by invariance of domain and completeness, the stabilizer of $\partial_{(j)}K_\infty$ is $\Gamma_{\infty,j}$ (Lemma~\ref{lem:mixgftrunc}(a)), and $f_j$ induces an isometry $\psi_j$ onto the quotient of $I_\infty$, which is the intrinsic metric of the boundary component. The last statement is Proposition~\ref{prop:indside}(a) for $\Gamma_\infty$, $\hat K_\infty$ and $\Omega_{\infty,j}$, which applies since $\Lambda_\infty$ lies in no round circle (Lemma~\ref{lem:mixgfnondeg}), with Lemma~\ref{lem:domes}(d); on $\partial_{(j)}K_\infty=\partial_{\Omega_{\infty,j}}\hat K_\infty$ the intrinsic metrics of $\partial\hat K_\infty$ and $\partial K_\infty$ agree.

(b) The argument of~\S\ref{sec:gflimit} applies, adapted as in the proof of Lemma~\ref{lem:mixKlim}: the isometries are now the $\hat\Phi_{n,k}$, defined on the whole of $\Sigma_{n,k}$; the boundedness statement of Step~1 of the proof of Proposition~\ref{prop:mixFlabels} replaces Lemma~\ref{lem:cclabels}(b); and the charts are those of Lemma~\ref{lem:mixlocal}(h). Lemma~\ref{lem:iota} gives $\tilde\iota_k$, continuous and independent of the approximating sequences, with $\tilde\iota_k(\pi^\circ_{\infty,k})=\tilde b_k$; it is equivariant, since for $\gamma\in\Pi_k$ the planes $\varrho_n(\gamma)\pi'_n$ converge to $\varrho_\infty(\gamma)\pi'\in\Sigma_{\infty,k}$ and $\hat\Phi_{n,k}(\varrho_n(\gamma)\pi'_n)=\gamma\,\hat\Phi_{n,k}(\pi'_n)$; and it preserves distances locally (Lemma~\ref{lem:localiso}). As in Lemma~\ref{lem:gfdegree}, $\tilde\iota_k$ descends to a local isometry $\bar\iota_k\colon X_{\infty,k}\to(S_k,d^*_k)$, a covering between compact length spaces of degree one, since $X_{\infty,k}\cong\Omega_{\infty,k}/\Gamma_{\infty,k}$, which $h^\zeta$ identifies with $S_k$, and $\chi(S_k)\ne0$. So $\bar\iota_k$ is an isometry, and $\tilde\iota_k$ is a homeomorphism.
\end{proof}

For $l\in F$ let $\theta_l\colon S_l\to\partial_{(l)}K_\infty/\Gamma_{\infty,l}$ and its lift $\tilde\theta_l$ be defined as in~\S\ref{sec:mixident}, from $\psi_j$, $f_j$ and $\bar\iota_k$, $\tilde\iota_k$ (Lemma~\ref{lem:mixgfJ}).

\begin{proposition}\label{prop:mixgftop}
There is an orientation-preserving homeomorphism $h\colon M^\circ_I\to Q_\infty$ with a $\varrho_\infty$-equivariant lift $\tilde h$ such that:
\begin{enumerate}[label=(\alph*)]
\item $\tilde h|_{\tilde S_l}=\tilde\theta_l$ and $h|_{S_l}=\theta_l$ for every $l\in F$, and $\partial Q_\infty=\bigsqcup_{l\in F}h(S_l)$;
\item $h$ carries the end of $M^\circ_I$ at each $T_a$ onto the cusp of $Q_\infty$ corresponding to $\varrho_\infty(\pi_1T_a)$, and it extends, by collars of $\partial_FM$ and $\partial Q_\infty$, to a homeomorphism $\mathrm{int}\,M\to N_\infty$, and to an orientation-preserving homeomorphism $\bar h\colon M^\circ\to\bar M_\infty$ inducing $\varrho_\infty$, whose lift maps $\tilde S_l$ onto $\Omega_{\infty,l}$ for every $l$;
\item for $i\in I$, $h$ maps the end of $M^\circ_I$ at $S_i$ onto the $I$-end of $Q_\infty$ facing $\bar h(S_i)=\Omega_{\infty,i}/\Gamma_{\infty,i}$, and $\bar h|_{S_i}$ is isotopic to $h^\zeta|_{S_i}$ as maps onto $\Omega_{\infty,i}/\Gamma_{\infty,i}$; hence the conformal structure of $\bar h(S_i)$, pulled back by $\bar h$, is isotopic to $c_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1.} As in the proof of Proposition~\ref{prop:indgfh0}, with $\hat K'=N_1(\hat K_\infty)$, $F_{\hat K'}$ and $\tilde\Psi$ as in Step~1 of the proof of Proposition~\ref{prop:mixtop}, $\tilde h_0=\tilde\Psi\circ F_{\hat K'}^{-1}\circ\tilde h^\zeta$ is a $\varrho_\infty$-equivariant orientation-preserving homeomorphism from the preimage of $M^\circ$ in $\tilde M$ onto $\hat K_\infty$, with $\tilde h_0(\tilde S_l)=\partial_{\Omega_{\infty,l}}\hat K_\infty$ for every $l$ (Proposition~\ref{prop:mixIlabels}), which is $\partial_{(l)}K_\infty$ for $l\in F$ (Lemma~\ref{lem:mixgftrunc}(a)). It descends to a homeomorphism $h_0\colon M^\circ\to\hat Q_\infty$, which carries the end at $T_a$ onto the cusp of $\varrho_\infty(\pi_1T_a)$, since the ends of $\hat Q_\infty$ are its cusps (Lemma~\ref{lem:mixgftrunc}(b)) and $\varrho_\infty(\pi_1T_a)$ is a maximal parabolic subgroup, as in the proof of Proposition~\ref{prop:indgfh0}.

\emph{Steps 2--5.} Steps~2--5 of the proof of Proposition~\ref{prop:mixtop}, except for the final isotopy to $h^{(n)}$ in Step~5, apply, with the collars of the $S_l$, $l\in F$, chosen in a compact subset of $M^\circ$, so that $h_1=h_0$ near the ends of $M^\circ$, and with Lemma~\ref{lem:mixgflimit} in place of Lemma~\ref{lem:mixlimit}. They give $h=h_1\cup(\Theta\circ(h_1|_{\partial_IM}\times\mathrm{id}))$ and its extensions, as stated. The $I$-collars lie at distance at least $R$ from $\CH_\infty$, so they miss the horoballs $B\subset\CH_\infty$ of Lemma~\ref{lem:mixgftrunc}(b), and the ends of $Q_\infty$ are its cusps and its $I$-ends. The last statement of~(a) is Lemma~\ref{lem:mixgftrunc}(a).

(c) Since $h_1=h_0$ on $\partial_IM$, the lift of $\bar h|_{S_i}$ is $e\circ(q,\nu)\circ\tilde h_0|_{\tilde S_i}$, a $\varrho_\infty|_{\Pi_i}$-equivariant homeomorphism $\tilde S_i\to\Omega_{\infty,i}$ (Lemma~\ref{lem:normalrays}), as is $\tilde h^\zeta|_{\tilde S_i}$; two such maps are equivariantly homotopic, through the geodesics of the $\Gamma_{\infty,i}$-invariant Poincar\'e metric of $\Omega_{\infty,i}$. So $\bar h|_{S_i}$ and $h^\zeta|_{S_i}$ are homotopic, hence isotopic, and the conformal structure pulled back by $h^\zeta$ is isotopic to $c_i$.
\end{proof}

\begin{proof}[Proof of Theorem~10 for $c\ge1$]
Let the realizations on $M_n$ be as in~\S\ref{sec:mixgf}, along the subsequences of~\S\S\ref{sec:mixgf}--\ref{sec:mixgfident}, renormalized as there, and put $N=N_\infty$, $\varrho=\varrho_\infty$, $K=K_\infty$ and $Q=Q_\infty$. The verification of Definition~\ref{def:mixreal} and of the last two statements of Theorem~10(a) is that of the case $c=0$, with Proposition~\ref{prop:mixgftop} in place of Proposition~\ref{prop:mixtop}, Lemma~\ref{lem:mixgflimit} in place of Lemma~\ref{lem:mixlimit}, Lemma~\ref{lem:mixgftrunc}(a) in place of Lemma~\ref{lem:mixtrunc}(b), Lemma~\ref{lem:mixgfJ} in place of Lemmas~\ref{lem:mixJ} and~\ref{lem:mixKlim}, and Lemma~\ref{lem:mixlocal}(f) used together with Lemma~\ref{lem:mixstar}; the remaining changes are these. In~(a), $\Gamma_\infty$ is geometrically finite and its maximal parabolic subgroups are the conjugates of the rank-two groups $\varrho_\infty(\pi_1T_a)$ (\S\ref{sec:gfstrong}). In~(c), the types defined by $\bar h$ are those defined by $h^\zeta$. For the sides $h(S_j)$, the preimage of $\partial\CC(N)$ is $\partial\CH_\infty$, whose components are the domes, and the stabilizer of $\Dome(\Omega_{\infty,j})$ is $\Gamma_{\infty,j}$.
\end{proof}

\begin{remark}\label{rem:mixsmooth}
Let $(N,Q,h)$ be a realization of $X$, with $Q=K/\Gamma$, let $k\in\mathcal K$, and suppose that $d^*_k$ is of class $C^\infty$ with curvature less than $1$. Then $h(S_k)$ is a $C^\infty$ surface with positive definite second fundamental form, whose third fundamental form is isometric to $d^*_k$ by a $C^\infty$ isometry in the marking class of $h|_{S_k}$. Indeed, put $\Omega_\alpha=\Omega_{(k)}$, so that $\eps_\alpha>0$ (Definition~\ref{def:mixreal}(e)), and let $K'$ be as in Lemma~\ref{lem:mixloc}(g), for $R>H_F$ and $\eps=\eps_\alpha$; for $c\ge1$ this lemma applies by the argument given for $\Gamma_\infty$ in~\S\ref{sec:mixgf}, valid for every geometrically finite $\Gamma$ with $\Omega/\Gamma$ compact. Then $Q'=K'/\Gamma$ is a closed convex subset of $N$ with $N_\eps(\CC(N))\subset Q'\subset N_R(\CC(N))$, and its boundary component $\partial_\alpha K'/\Gamma_\alpha=\partial_\alpha K/\Gamma_\alpha=h(S_k)$ has the dual metric of Definition~\ref{def:mixdual}, isometric to $(S_k,d^*_k)$ by an isometry in the marking class of $h|_{S_k}$. So Theorem~2(e) applies to it, as in~\S\ref{sec:ccreg} if $c=0$ and as in the proof of Corollary~7 (\S\ref{sec:gfsmooth}) if $c\ge1$, and the $C^\infty$ isometry is in the marking class, since the Gauss map is equivariantly homotopic to $\tilde G_\alpha$ (\S\ref{sec:ccreg}). Finally, $K$ and $K'$ have the same points in the $\alpha$-region and its translates (Lemma~\ref{lem:mixloc}(g)), an open set containing the preimage of $h(S_k)$, so $h(S_k)$ has the same second and third fundamental forms as a boundary component of $Q$ and of $Q'$.
\end{remark}
\section{Smooth cusps}\label{sec:cusps}

In this section cusps $(G,\Lambda)$, the groups $T_\Lambda$, smooth strictly convex cusps and induced maps are as defined in~\S\ref{sec:introreg}; by~\cite[Definition~10.1]{PaperH}, $G$ is upward closed and contained in $\{t\ge m\}$ for some $m>0$, and $T_\lambda(x,t)=(x+\lambda,t)$. The Gauss image of a smooth strictly convex cusp, the quotient by $\Lambda$ of its dual surface (\S\ref{sec:paperH}), is isometric, through the Gauss map, to the torus $\partial G/\Lambda$ with the third fundamental form (\S\ref{sec:dual}), a $C^\infty$ metric of curvature $K_{\III}=1-1/\det B<1$ (Lemma~\ref{lem:gaussIII}).

\begin{theoremeleven}\headlabel{11}{thm:cusps}
Let $h$ be a $C^\infty$ metric of curvature $K_h<1$ on $T^2$. Up to isometries of $\Hy^3$, there is at most one smooth strictly convex cusp whose third fundamental form is isometric to $h$. More precisely, let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be smooth strictly convex cusps, and let $\Phi$ be an isometry from the third fundamental form of $\partial G_2/\Lambda_2$ onto that of $\partial G_1/\Lambda_1$. Then there is an isometry $g$ of $\Hy^3$ with $g(\infty)=\infty$, $g(G_2)=G_1$ and $gT_{\Lambda_2}g^{-1}=T_{\Lambda_1}$ that induces $\Phi$, and $g$ is unique up to composition with the elements of $T_{\Lambda_1}$. Moreover, any two convex cusps whose Gauss images are isometric to $h$ are smooth and strictly convex, and every isometry between their Gauss images is induced by an isometry $g$ of $\Hy^3$ as above. In particular, if $h$ has no contractible closed geodesic of length at most $2\pi$, the cusp of Corollary~3 is the only convex cusp, up to isometries of $\Hy^3$, whose Gauss image is isometric to $h$.
\end{theoremeleven}

The isometry $g$ reverses the orientation if $\Phi$ does. The condition on closed geodesics is needed only for the existence statement of Corollary~3; the curvature condition $K_h<1$ holds for the third fundamental form of every smooth strictly convex cusp.

\subsection{The parabolic chart}\label{sec:cuspchart}
For $y\in\R^{3,1}$ put $\xi(y)=(y_1,y_2)\in\R^2$, $\eta(y)=y_0-y_3$ and $\zeta(y)=y_0+y_3$, and write $y=(\xi,\eta,\zeta)$. Then
\[
\langle y,y'\rangle=\xi\cdot\xi'-\tfrac12\,(\eta\zeta'+\zeta\eta').
\]
By~\S\ref{sec:dome}, the point $(x,t)$ of the upper half-space model is $(x/t,\,1/t,\,(|x|^2+t^2)/t)=\iota(\Psi(x,t))/t$, where $\Psi$ is the parabolic Klein model and $\iota(x,q)=(x,1,2q)$. Since $\langle\iota(x,q),\iota(c,w)\rangle=c\cdot x-w-q$, the lower dome $\partial D(c,\rho)$, as an oriented plane (\S\ref{sec:conv}), is the point $\iota(c,(|c|^2-\rho^2)/2)/\rho$ of $\dS^3$: its zero set is the plane $q=c\cdot x+(\rho^2-|c|^2)/2$ of~\S\ref{sec:dome}, and the product is positive below this plane, that is, on $D(c,\rho)$.

We write $a\cdot b$ for the Euclidean product on $\R^3=\R^2\times\R$, and $y=(y_h,y_3)$ for its points. Let $\Pi\colon\R^{3,1}\to\R^3$, $\Pi(\xi,\eta,\zeta)=(\xi,-\eta)$. If $\eta(P)=0$, put $P'=(\xi(P),\zeta(P)/2)\in\R^3$. Then
\begin{equation}\label{eq:cuspstar}
\langle P,Q\rangle=P'\cdot\Pi Q\qquad\text{for all }Q\in\R^{3,1}.
\end{equation}
For $y\in\R^3$ the vector $d\iota(y)=(y_h,0,2y_3)$ has $\eta=0$ and $(d\iota(y))'=y$.

The map $T_v(\xi,\eta,\zeta)=(\xi+\eta v,\ \eta,\ \zeta+2v\cdot\xi+|v|^2\eta)$, $v\in\R^2$, preserves $\langle\cdot,\cdot\rangle$, and it is the horizontal translation by $v$. In the chart, $T_v\iota(y)=\iota(A_vy)$ with $A_v(x,q)=(x+v,\ q+v\cdot x+|v|^2/2)$, whose linear part is $L_v(a,s)=(a,s+v\cdot a)$, and $\Pi T_v=L_v^{-T}\Pi$, where $L_v^{-T}(a,s)=(a-sv,s)$ is the inverse of the transpose of $L_v$. The Lie algebra $\mathfrak p$ of $\Stab(\infty)$ is spanned by the infinitesimal translations $N_\beta(\xi,\eta,\zeta)=(\eta\beta,0,2\beta\cdot\xi)$, $\beta\in\R^2$, the infinitesimal rotation $R(\xi,\eta,\zeta)=(J\xi,0,0)$ about the vertical geodesic over $0$, where $J(x_1,x_2)=(-x_2,x_1)$, and the infinitesimal dilation $S(\xi,\eta,\zeta)=(0,-\eta,\zeta)$; on the upper half-space they are the vector fields $(\beta,0)$, $(Jx,0)$ and $(x,t)$. Conjugation by $T_v$ moves the axis of the rotation and the centre of the dilation to the vertical geodesic over $v$, so $T_vRT_v^{-1}=R-N_{Jv}$ and $T_vST_v^{-1}=S-N_v$, while $T_vN_\beta T_v^{-1}=N_\beta$. Hence
\begin{equation}\label{eq:cuspAd}
\Theta-T_v\Theta T_v^{-1}=N_{(a\,\mathrm{Id}+bJ)v}\qquad\text{for }\Theta=N_\beta+bR+aS.
\end{equation}

\begin{lemma}\label{lem:cuspchart}
Let $(G,\Lambda)$ be a cusp, $\tau(x)=\min\{t:(x,t)\in G\}$ and $\varphi=(|x|^2+\tau^2)/2$.
\begin{enumerate}[label=(\alph*)]
\item The function $\tau$ is finite, continuous, $\Lambda$-periodic and at least $m$. Moreover $G=\{(x,t):t\ge\tau(x)\}$, $\Psi(G)$ is the epigraph of the convex function $\varphi$, and $\varphi(x+\lambda)=\varphi(x)+\lambda\cdot x+|\lambda|^2/2$ for $\lambda\in\Lambda$.
\item If the cusp is smooth and strictly convex, then $\varphi\in C^\infty$ and $D^2\varphi>0$, and $\nabla\varphi$ is a diffeomorphism of $\R^2$ with $\nabla\varphi(x+\lambda)=\nabla\varphi(x)+\lambda$. The Legendre transform $w=\varphi^*$ is $C^\infty$, with $D^2w>0$ and $w(c+\lambda)=w(c)+\lambda\cdot c+|\lambda|^2/2$, and $w=(|c|^2-\rho^2)/2$, where $\rho=\rho_G$ is $C^\infty$ and $\Lambda$-periodic, with $\rho\ge m$ and $|\nabla\rho|<1$.
\item In the situation of~(b), let $X(x)=\iota(x,\varphi(x))/\tau(x)$ be the point of $\partial G$ over $x$, and $\nu(x)$ the supporting plane of $G$ at $X(x)$. Then $X(x+\lambda)=T_\lambda X(x)$ and $\nu(x)=\iota(c,w(c))/\rho(c)$ with $c=\nabla\varphi(x)$. In the parameter $c$, that is, for the parametrization $X\circ\nabla w$, the third fundamental form of $\partial G$ is $\delta=(|dc|^2-d\rho^2)/\rho^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The set $\Psi(G)$ is convex (\S\ref{sec:dome}). It is upward closed in $q$, since $G$ is upward closed and $\Psi$ maps the vertical half-line over $x$ increasingly onto $\{(x,q):q>|x|^2/2\}$. For $(x_0,t_0)\in G$, $\Psi(G)$ contains the vertical half-lines over the points $x_0+\lambda$, $\lambda\in\Lambda$. Every $x\in\R^2$ is a convex combination of three of these points, so $G$ contains a point over $x$. Since $G$ is closed and contained in $\{t\ge m\}$, the minimum $\tau(x)$ exists and $\tau\ge m$. Invariance under $T_\Lambda$ gives the periodicity, and upward closedness gives $G=\{t\ge\tau\}$, hence $\Psi(G)=\{q\ge\varphi(x)\}$. So $\varphi$ is a finite convex function, hence continuous, and so is $\tau=(2\varphi-|x|^2)^{1/2}$. The formula for $\varphi(x+\lambda)$ follows from the periodicity of $\tau$.

(b) The surface $\Psi(\partial G)$ is the graph of $\varphi$, and it is $C^\infty$. Its tangent planes support the convex set $\Psi(G)$, and no supporting plane of the epigraph of a finite convex function on $\R^2$ is vertical. So the vertical projection of $\Psi(\partial G)$ onto $\R^2$ is a bijective local diffeomorphism, and $\varphi\in C^\infty$.

Let $p\in\partial G$, and let $P$ be the tangent plane of $\partial G$ at $p$. If $f$ is a $C^\infty$ function near $p$ in a Riemannian $3$-manifold that vanishes on a totally geodesic surface $P$ tangent to $\partial G$ at $p$ and has $df_p\ne0$, then $f|_{\partial G}$ has a critical point at $p$, and its Hessian there is $df_p$ applied to the vector-valued second fundamental form of $\partial G$ at $p$, because the Hessian of $f$ at $p$ vanishes on $T_pP$. We apply this to $f=\langle\cdot,\nu\rangle$ on $\Hy^3$, where $\nu$ is the supporting plane at $p$, and to $f\circ\Psi^{-1}$ for the Euclidean metric of the chart, in which $\Psi(P)$ is the tangent plane of the graph of $\varphi$. A Hessian at a critical point does not depend on the coordinates. Hence the second fundamental form of $\partial G$ at $p$ is definite if and only if that of the graph of $\varphi$ at $\Psi(p)$ is, that is, if and only if $D^2\varphi$ is definite there. Since $\varphi$ is convex, $D^2\varphi>0$.

So $\nabla\varphi$ is a local diffeomorphism. It is injective, since $(\nabla\varphi(x)-\nabla\varphi(x'))\cdot(x-x')>0$ for $x\ne x'$, and proper, since $\nabla\varphi(x)-x=\tau\nabla\tau$ is periodic, hence bounded. So its image is open and closed, and $\nabla\varphi$ is a diffeomorphism of $\R^2$; the formula for $\nabla\varphi(x+\lambda)$ follows from~(a). Hence $w(c)=c\cdot x-\varphi(x)$ with $x=(\nabla\varphi)^{-1}(c)$, so $w$ is $C^\infty$, $\nabla w=(\nabla\varphi)^{-1}$ and $D^2w=(D^2\varphi\circ\nabla w)^{-1}>0$~\cite[\S26]{Rockafellar}; substituting $x+\lambda$ for $x$ gives the formula for $w(c+\lambda)$. By Lemma~\ref{lem:charts}(c), $(G,\R^2,m)$ is a dome chart, and by Lemma~\ref{lem:legendre}(a), $(|c|^2-\rho^2)/2=\sup_{(x,q)\in\Psi(G)}(c\cdot x-q)=\varphi^*(c)=w(c)$. Since $G\subset\{t\ge m\}$, $\rho\ge m$, so $\rho=(|c|^2-2w)^{1/2}$ is $C^\infty$; it is $\Lambda$-periodic, because $|c|^2/2-w(c)$ is. By Remark~\ref{rem:touching}, the touching point of $\partial D(c,\rho(c))$ has height $\rho(1-|\nabla\rho|^2)^{1/2}$, which is at least $m$; so $|\nabla\rho|<1$.

(c) The first identity holds because $T_\lambda\iota(x,\varphi(x))=\iota(x+\lambda,\varphi(x+\lambda))$ and $\tau$ is periodic. By Remark~\ref{rem:touching}, the lower dome $\partial D(c,\rho(c))$ touches $G$ at the point $(\nabla w(c),\rho(c)(1-|\nabla\rho(c)|^2)^{1/2})$, which lies on $\partial G$ and is therefore $X(\nabla w(c))$. It is the point $X(c)$ of Lemma~\ref{lem:smooth}, applied with $W=\R^2$, whose hypotheses hold by~(b). By that lemma, the tangent plane of $\partial G$ at $X(\nabla w(c))$ is $\partial D(c,\rho(c))$, which is the point $\iota(c,w(c))/\rho(c)$ of $\dS^3$, and the third fundamental form in the parameter $c$ is $\delta$.
\end{proof}

\subsection{Infinitesimal rigidity}\label{sec:cuspinf}
In this subsection $(G,\Lambda)$ is a smooth strictly convex cusp, with $\varphi$, $w$, $\rho$, $X$ and $\nu$ as in Lemma~\ref{lem:cuspchart}. As a map to $\dS^3$, $\nu$ is the unit normal of $X$ pointing out of $G$: $\langle\nu,X\rangle=0$, $\langle\nu,dX\rangle=0$ and $\langle\nu,\nu\rangle=1$. The induced metric and the third fundamental form are the $\Lambda$-invariant tensors $\mathrm I=\langle dX,dX\rangle$ and $\III=\langle d\nu,d\nu\rangle$ on $\R^2$. For $\R^{3,1}$-valued maps $F,Z$ on an open set of $\R^2$, $\mathrm{sym}\langle dF,dZ\rangle$ is the symmetric $2$-tensor $(e,e')\mapsto\frac12(\langle dF(e),dZ(e')\rangle+\langle dF(e'),dZ(e)\rangle)$, and similarly for $\R^3$-valued maps and the Euclidean product.

\begin{lemma}\label{lem:cusppolar}
For every $Z\in C^\infty(\R^2,\R^{3,1})$ with $\langle X,Z\rangle=0$ there is a unique $\mathcal DZ\in C^\infty(\R^2,\R^{3,1})$ with
\begin{equation}\label{eq:cuspP}
\langle\nu,\mathcal DZ\rangle=0,\qquad\langle X,\mathcal DZ\rangle+\langle Z,\nu\rangle=0,\qquad\langle dX,\mathcal DZ\rangle+\langle dZ,\nu\rangle=0.
\end{equation}
\begin{enumerate}[label=(\alph*)]
\item The map $\mathcal D$ is linear and injective.
\item $\mathcal D(\Theta X)=\Theta\nu$ for $\Theta\in\mathfrak{so}(3,1)$, and $\mathcal D(dX(W))=d\nu(W)$ for every vector field $W$.
\item If $\dot A\in\mathfrak{gl}_2(\R)$ and
\begin{equation}\label{eq:cuspE}
Z(x+\lambda)=T_\lambda Z(x)+N_{\dot A\lambda}X(x+\lambda)\qquad(x\in\R^2,\ \lambda\in\Lambda),
\end{equation}
then $\mathcal DZ(x+\lambda)=T_\lambda\mathcal DZ(x)+N_{\dot A\lambda}\nu(x+\lambda)$.
\item If $X_s$ is a smooth family of immersions into $\Hy^3$ with $X_0=X$, and $\nu_s$ are unit normals of $X_s$ depending smoothly on $s$ with $\nu_0=\nu$, then $\partial_s\nu_s|_{s=0}=\mathcal D(\partial_sX_s|_{s=0})$.
\end{enumerate}
\end{lemma}

\begin{proof}
At each point, $X$, $\nu$, $dX(\partial_1)$ and $dX(\partial_2)$ form a basis of $\R^{3,1}$, and~\eqref{eq:cuspP} prescribes the products of $\mathcal DZ$ with its elements. This gives existence, uniqueness, smoothness and linearity. Differentiating the second condition and subtracting the third gives $\langle X,d\mathcal DZ\rangle+\langle Z,d\nu\rangle=0$. If $\mathcal DZ=0$, it follows that $\langle Z,\nu\rangle=0$ and $\langle Z,d\nu\rangle=0$. As $\langle Z,X\rangle=0$, we get $Z=dX(Q)$ for a vector field $Q$ with $\langle dX(Q),d\nu(e)\rangle=0$ for all $e$. Differentiating $\langle dX,\nu\rangle=0$ shows that $\langle dX(\cdot),d\nu(\cdot)\rangle$ is, up to sign, the second fundamental form, which is nondegenerate; so $Q=0$. This proves~(a).

(b) For the pair $(\Theta X,\Theta\nu)$, the conditions~\eqref{eq:cuspP} hold because $\Theta$ is skew. For the pair $(dX(W),d\nu(W))$: $\langle\nu,d\nu(W)\rangle=\frac12W\langle\nu,\nu\rangle=0$; $\langle X,d\nu(W)\rangle=-\langle dX(W),\nu\rangle=0$; and since $\langle\partial_e(dX(W)),\nu\rangle=-\langle dX(W),d\nu(e)\rangle$, the third condition becomes $\langle dX(e),d\nu(W)\rangle=\langle dX(W),d\nu(e)\rangle$, the symmetry of the second fundamental form.

(c) Fix $\lambda$ and put $M=N_{\dot A\lambda}$. By~(b), the pair $(Z-MX,\mathcal DZ-M\nu)$ satisfies~\eqref{eq:cuspP}, in particular at $x+\lambda$. Apply the isometry $T_\lambda^{-1}$, and use $X(x+\lambda)=T_\lambda X(x)$ and $\nu(x+\lambda)=T_\lambda\nu(x)$, as $T_\lambda$ preserves $G$, and the same identities for the differentials. Then the pair $\bigl(T_\lambda^{-1}(Z-MX)(x+\lambda),\,T_\lambda^{-1}(\mathcal DZ-M\nu)(x+\lambda)\bigr)$ satisfies~\eqref{eq:cuspP} at $x$. By~\eqref{eq:cuspE} its first entry is $Z(x)$, so by uniqueness its second entry is $\mathcal DZ(x)$.

(d) Differentiate $\langle\nu_s,\nu_s\rangle=1$, $\langle X_s,\nu_s\rangle=0$ and $\langle dX_s,\nu_s\rangle=0$ at $s=0$, and use uniqueness.
\end{proof}

\begin{definition}\label{def:cuspdef}
A \emph{first-order deformation} of $(G,\Lambda)$ is a pair $(Z,\dot A)$ of a map $Z\in C^\infty(\R^2,\R^{3,1})$ with $\langle X,Z\rangle=0$ and a matrix $\dot A\in\mathfrak{gl}_2(\R)$ that satisfy~\eqref{eq:cuspE}. It \emph{preserves the induced metric}, resp.\ \emph{the third fundamental form}, \emph{modulo diffeomorphisms} if $\dot{\mathrm I}_Z:=2\,\mathrm{sym}\langle dX,dZ\rangle$ equals $\mathcal L_W\mathrm I$, resp.\ $\dot\III_Z:=2\,\mathrm{sym}\langle d\nu,d\mathcal DZ\rangle$ equals $\mathcal L_W\III$, for a $\Lambda$-invariant $C^\infty$ vector field $W$ on $\R^2$, where $\mathcal D$ is the map of Lemma~\ref{lem:cusppolar}. It is \emph{trivial} if $\dot A=a\,\mathrm{Id}+bJ$ and $Z=\Theta X+dX(W)$, where $\Theta=N_\beta+bR+aS$ with $\beta\in\R^2$ and $a,b\in\R$, and $W$ is a $\Lambda$-invariant $C^\infty$ vector field on $\R^2$.
\end{definition}

If $X_s\colon\R^2\to\Hy^3$ is a smooth family of embeddings with $X_0=X$ and $X_s(x+\lambda)=T_{A_s\lambda}X_s(x)$, where $A_s\in GL_2(\R)$ depends smoothly on $s$ and $A_0=\mathrm{Id}$, so that $X_s$ is invariant under the lattice $A_s\Lambda$, marked by $\lambda\mapsto A_s\lambda$, then $(\partial_sX_s|_{s=0},\partial_sA_s|_{s=0})$ satisfies~\eqref{eq:cuspE}, because $\partial_sT_{A_s\lambda}|_{s=0}=N_{\dot A\lambda}T_\lambda$. Then $\dot{\mathrm I}_Z$ is the first variation of $\mathrm I$, and $\dot\III_Z$ that of $\III$ (Lemma~\ref{lem:cusppolar}(d)), while $\mathcal L_W\mathrm I$ and $\mathcal L_W\III$ are the first variations along the flow of $W$. The tensors $\dot{\mathrm I}_Z$ and $\dot\III_Z$ are $\Lambda$-invariant: by~\eqref{eq:cuspE}, $\langle dX,dZ\rangle$ changes under $x\mapsto x+\lambda$ by $\langle T_\lambda dX,N_{\dot A\lambda}T_\lambda dX\rangle$, which is antisymmetric, and the same holds for $\langle d\nu,d\mathcal DZ\rangle$ by Lemma~\ref{lem:cusppolar}(c). Trivial deformations are first-order deformations, by~\eqref{eq:cuspAd} and since $dX_{x+\lambda}=T_\lambda dX_x$, and they preserve $\mathrm I$ and $\III$ modulo diffeomorphisms, since $\Theta$ is skew and by Lemma~\ref{lem:cusppolar}(b). For them $\dot A\in\R\,\mathrm{Id}+\R J$, so the shape of the marked lattice, its class modulo similarities, does not change to first order.

\begin{proposition}\label{prop:cuspinfrig}
Let $(G,\Lambda)$ be a smooth strictly convex cusp. Every first-order deformation of $(G,\Lambda)$ that preserves the induced metric modulo diffeomorphisms is trivial, and every first-order deformation of $(G,\Lambda)$ that preserves the third fundamental form modulo diffeomorphisms is trivial.
\end{proposition}

For cusps with convex polyhedral boundary, infinitesimal rigidity is due to Fillastre and Izmestiev, for the induced metric~\cite[Theorem~B]{FI09} and for the Gauss image~\cite[Theorem~B]{FI11}.

The proof transfers the problem to infinitesimal bendings of convex graphs in $\R^3$, through the chart of~\S\ref{sec:cuspchart}.

\begin{lemma}\label{lem:cusppog}
Let $\epsilon\in\{-1,1\}$, let $U\subset\R^2$ be open, and let $F\in C^\infty(U,\R^{3,1})$ with $\langle F,F\rangle=\epsilon$ and $\eta(F)>0$. Put $\sigma=1/\eta(F)$, and write $\sigma F=\iota\circ Y'$ with $Y'\in C^\infty(U,\R^3)$. For $Z\in C^\infty(U,\R^{3,1})$ with $\langle F,Z\rangle=0$ put $V=\Pi(\sigma Z)$.
\begin{enumerate}[label=(\alph*)]
\item $\sigma^2\,\mathrm{sym}\langle dF,dZ\rangle=\mathrm{sym}(dY'\cdot dV)$.
\item The map $Z\mapsto V$ is a linear bijection from $\{Z\in C^\infty(U,\R^{3,1}):\langle F,Z\rangle=0\}$ onto $C^\infty(U,\R^3)$.
\item For $\Theta\in\mathfrak{so}(3,1)$ the map $\mathcal P\Theta\colon y\mapsto\Pi(\Theta\iota(y))$ is a Killing field of $\R^3$, and $\mathcal P$ is a linear isomorphism from $\mathfrak{so}(3,1)$ onto the Lie algebra of Killing fields of $\R^3$, with $\mathcal PN_\beta=(\beta,0)$, $\mathcal PR(y)=(Jy_h,0)$ and $\mathcal PS=(0,1)$. Moreover, $Z=\Theta F$ if and only if $V=\mathcal P\Theta\circ Y'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Differentiating $\langle F,Z\rangle=0$ gives $\langle dF(e),Z\rangle+\langle F,dZ(e)\rangle=0$. In the expansion of $\langle d(\sigma F)(e),d(\sigma Z)(e')\rangle$ the term containing $\langle F,Z\rangle$ vanishes, and after symmetrization in $(e,e')$ the terms containing one derivative of $\sigma$ combine into $\frac\sigma2\bigl(e(\sigma)\,(\langle F,dZ(e')\rangle+\langle dF(e'),Z\rangle)+e'(\sigma)\,(\langle dF(e),Z\rangle+\langle F,dZ(e)\rangle)\bigr)=0$. So $\mathrm{sym}\langle d(\sigma F),d(\sigma Z)\rangle=\sigma^2\,\mathrm{sym}\langle dF,dZ\rangle$. Since $d(\sigma F)(e)=d\iota(dY'(e))$, \eqref{eq:cuspstar} gives $\langle d(\sigma F)(e),d(\sigma Z)(e')\rangle=dY'(e)\cdot dV(e')$.

(b) Multiplication by $\sigma$ is a bijection from $\{Z:\langle F,Z\rangle=0\}$ onto $\{Q:\langle\sigma F,Q\rangle=0\}$. Since $\eta(\sigma F)=1$, the coefficient of $\zeta(Q)$ in $\langle\sigma F,Q\rangle$ is $-\frac12$. So on the second space $\zeta(Q)$ is determined by $\xi(Q)$ and $\eta(Q)$, that is, by $\Pi Q$, and every value of $\Pi Q$ occurs.

(c) The map $\mathcal P\Theta$ is affine, with linear part $y\mapsto\Pi(\Theta\,d\iota(y))$, and by~\eqref{eq:cuspstar}, $y\cdot\Pi(\Theta\,d\iota(y))=\langle d\iota(y),\Theta\,d\iota(y)\rangle=0$, since $\Theta$ is skew. So $\mathcal P\Theta$ is a Killing field. If $\mathcal P\Theta=0$, then $\Theta\iota(y)\in\ker\Pi=\R e$ for all $y$, where $e=(0,0,1)$. Since $\iota(\R^3)$ spans $\R^{3,1}$, $\Theta=e\otimes\alpha$ for a linear form $\alpha$, and skewness gives $0=\langle\Theta y,y\rangle=-\frac12\alpha(y)\eta(y)$ for all $y$, so $\alpha=0$. Both Lie algebras have dimension $6$, so $\mathcal P$ is an isomorphism. The formulas follow from $N_\beta\iota(y)=(\beta,0,2\beta\cdot y_h)$, $R\iota(y)=(Jy_h,0,0)$ and $S\iota(y)=(0,-1,2y_3)$. If $Z=\Theta F$, then $\sigma Z=\Theta\iota(Y')$ and $V=\mathcal P\Theta\circ Y'$. Conversely, $\Theta F$ satisfies $\langle F,\Theta F\rangle=0$ and has the same image as $Z$ under the bijection of~(b).
\end{proof}

By~(a), $Z$ preserves the metric induced by $F$ to first order if and only if $V$ is an infinitesimal bending of the surface $Y'$ in $\R^3$; Lemma~\ref{lem:cusppog} is a form of Pogorelov's infinitesimal map~\cite{Pogorelov73}, in a chart adapted to the ideal point $\infty$. If $F$ is a parametrization of a surface in $\Hy^3$, then $\sigma$ is the height $t$, and $V_3=-\sigma\,d\eta(Z)=d(\log t)(Z)$ is the rate at which $Z$ crosses the horospheres centred at $\infty$; for the dual surface, $\sigma$ is the dome radius.

\begin{lemma}\label{lem:cuspequiv}
In Lemma~\ref{lem:cusppog} let $U=\R^2$, and suppose that $F(x+\lambda)=T_\lambda F(x)$ and $Z(x+\lambda)=T_\lambda Z(x)+N_{\dot A\lambda}F(x+\lambda)$ for all $x\in\R^2$ and $\lambda\in\Lambda$, where $\dot A\in\mathfrak{gl}_2(\R)$. Then $\sigma$ is $\Lambda$-periodic, $Y'(x+\lambda)=A_\lambda Y'(x)$, and
\begin{equation}\label{eq:cuspEprime}
V_h(x+\lambda)=V_h(x)-V_3(x)\lambda+\dot A\lambda,\qquad V_3(x+\lambda)=V_3(x).
\end{equation}
\end{lemma}

\begin{proof}
Since $\eta\circ T_\lambda=\eta$, $\sigma$ is periodic, so $\sigma F(x+\lambda)=T_\lambda\sigma F(x)$, that is, $Y'(x+\lambda)=A_\lambda Y'(x)$. Multiply the identity for $Z$ by $\sigma$ and apply $\Pi$. Since $\Pi T_\lambda=L_\lambda^{-T}\Pi$, and $\Pi(N_vQ)=(v,0)$ for every $Q$ with $\eta(Q)=1$, we obtain $V(x+\lambda)=L_\lambda^{-T}V(x)+(\dot A\lambda,0)$, which is~\eqref{eq:cuspEprime}.
\end{proof}

\begin{lemma}\label{lem:cuspdarboux}
Let $U\subset\R^2$ be open, $f\in C^\infty(U)$ and $Y'(y)=(y,f(y))$, and let $V\in C^\infty(U,\R^3)$ satisfy $\mathrm{sym}(dY'\cdot dV)=0$. Then
\[
\mathrm{div}\,(C_f\nabla V_3)=f_{22}\,\partial_{11}V_3-2f_{12}\,\partial_{12}V_3+f_{11}\,\partial_{22}V_3=0,\qquad\text{where }C_f=\begin{pmatrix}f_{22}&-f_{12}\\-f_{12}&f_{11}\end{pmatrix}.
\]
\end{lemma}

\begin{proof}
Since $\partial_iY'=(e_i,f_i)$, the hypothesis reads
\[
\partial_1V_1+f_1\partial_1V_3=0,\qquad\partial_2V_2+f_2\partial_2V_3=0,\qquad\partial_2V_1+\partial_1V_2+f_1\partial_2V_3+f_2\partial_1V_3=0.
\]
Apply $\partial_2^2$ to the first equation, $\partial_1^2$ to the second and $\partial_1\partial_2$ to the third. Since $\partial_2^2\partial_1V_1+\partial_1^2\partial_2V_2=\partial_1\partial_2(\partial_2V_1+\partial_1V_2)$, we obtain, with $\vartheta=V_3$,
\[
(f_1\vartheta_1)_{22}+(f_2\vartheta_2)_{11}=(f_1\vartheta_2+f_2\vartheta_1)_{12}.
\]
The third-order terms $f_1\vartheta_{122}+f_2\vartheta_{112}$ and the first-order terms $f_{122}\vartheta_1+f_{112}\vartheta_2$ occur on both sides, and the second-order terms give $4f_{12}\vartheta_{12}=f_{11}\vartheta_{22}+2f_{12}\vartheta_{12}+f_{22}\vartheta_{11}$, which is the second expression in the claim. The two expressions are equal because the columns of $C_f$ are divergence-free.
\end{proof}

This is Darboux's equation for the infinitesimal bendings of a graph~\cite{Darboux96}. It is elliptic if $D^2f>0$, and in our setting it is periodic.

\begin{lemma}\label{lem:cuspcore}
Let $f\in C^\infty(\R^2)$ with $D^2f>0$ and $f(x+\lambda)=f(x)+\lambda\cdot x+|\lambda|^2/2$ for $\lambda\in\Lambda$, and let $Y'(x)=(x,f(x))$. Let $V\in C^\infty(\R^2,\R^3)$ and $\dot A\in\mathfrak{gl}_2(\R)$ satisfy $\mathrm{sym}(dY'\cdot dV)=0$ and~\eqref{eq:cuspEprime}. Then there are $\beta\in\R^2$ and $a,b\in\R$ with $V(x)=(bJx+\beta,a)$ and $\dot A=a\,\mathrm{Id}+bJ$.
\end{lemma}

\begin{proof}
Since $f(x+\lambda)-f(x)$ is affine in $x$, $D^2f$ is $\Lambda$-periodic, and so is the positive definite matrix $C_f=\det(D^2f)\,(D^2f)^{-1}$. By~\eqref{eq:cuspEprime}, $V_3$ is $\Lambda$-periodic, and by Lemma~\ref{lem:cuspdarboux}, $\mathrm{div}(C_f\nabla V_3)=0$. Let $\mathcal F$ be a fundamental parallelogram of $\Lambda$. The vector field $V_3C_f\nabla V_3$ is periodic, so its flux through $\partial\mathcal F$ vanishes, and
\[
\int_{\mathcal F}\langle C_f\nabla V_3,\nabla V_3\rangle=\int_{\mathcal F}\mathrm{div}(V_3C_f\nabla V_3)=0.
\]
Hence $V_3$ is a constant $a$. The hypothesis then says $\partial_1V_1=\partial_2V_2=\partial_2V_1+\partial_1V_2=0$, so $V_1$ depends only on $x_2$, $V_2$ only on $x_1$, and $\partial_2V_1=-\partial_1V_2$ is a constant $-b$; thus $V_h=bJx+\beta$. Finally, \eqref{eq:cuspEprime} reads $bJ\lambda=-a\lambda+\dot A\lambda$ for $\lambda\in\Lambda$, and $\Lambda$ spans $\R^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cuspinfrig} for the induced metric]
Let $(Z,\dot A)$ be a first-order deformation with $\dot{\mathrm I}_Z=\mathcal L_W\mathrm I$. The pair $(dX(W),0)$ is a first-order deformation, as $dX_{x+\lambda}=T_\lambda dX_x$ and $W$ is periodic, and $\dot{\mathrm I}_{dX(W)}=\mathcal L_W\mathrm I$, as $dX(W)$ is the variation field of $X\circ\theta_s$, where $(\theta_s)$ is the flow of $W$. So $Z'=Z-dX(W)$ gives a first-order deformation $(Z',\dot A)$ with $\dot{\mathrm I}_{Z'}=0$. Apply Lemma~\ref{lem:cusppog} with $\epsilon=-1$ and $F=X$, so that $\sigma=\tau$ and $Y'(x)=(x,\varphi(x))$ (Lemma~\ref{lem:cuspchart}(c)). The field $V=\Pi(\tau Z')$ satisfies $\mathrm{sym}(dY'\cdot dV)=0$ by Lemma~\ref{lem:cusppog}(a), and~\eqref{eq:cuspEprime} by Lemma~\ref{lem:cuspequiv}. By Lemma~\ref{lem:cuspchart}(a),(b), $f=\varphi$ satisfies the hypotheses of Lemma~\ref{lem:cuspcore}. Hence $V(x)=(bJx+\beta,a)$ and $\dot A=a\,\mathrm{Id}+bJ$, so $V=\mathcal P\Theta\circ Y'$ with $\Theta=N_\beta+bR+aS$, and $Z'=\Theta X$ by Lemma~\ref{lem:cusppog}(c).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cuspinfrig} for the third fundamental form]
Let $(Z,\dot A)$ be a first-order deformation with $\dot\III_Z=\mathcal L_W\III$, and let $Z'=Z-dX(W)$ as above. By Lemma~\ref{lem:cusppolar}(b), $\dot\nu:=\mathcal DZ'=\mathcal DZ-d\nu(W)$, and since $d\nu(W)$ is the variation field of $\nu\circ\theta_s$, $2\,\mathrm{sym}\langle d\nu,d\dot\nu\rangle=\mathcal L_W\III-\mathcal L_W\III=0$. Moreover $\langle\nu,\dot\nu\rangle=0$, and $\dot\nu(x+\lambda)=T_\lambda\dot\nu(x)+N_{\dot A\lambda}\nu(x+\lambda)$ by Lemma~\ref{lem:cusppolar}(c).

We pass to the dual surface, in the parameter $c$. By Lemma~\ref{lem:cuspchart}, $\nabla w$ is a diffeomorphism of $\R^2$ with $\nabla w(c+\lambda)=\nabla w(c)+\lambda$, and $\hat\nu=\nu\circ\nabla w$ is given by $\hat\nu(c)=\iota(c,w(c))/\rho(c)$. Put $\hat Z=\dot\nu\circ\nabla w$. Then $\hat\nu(c+\lambda)=T_\lambda\hat\nu(c)$, $\hat Z(c+\lambda)=T_\lambda\hat Z(c)+N_{\dot A\lambda}\hat\nu(c+\lambda)$, $\langle\hat\nu,\hat Z\rangle=0$ and $\mathrm{sym}\langle d\hat\nu,d\hat Z\rangle=0$. Apply Lemma~\ref{lem:cusppog} with $\epsilon=1$ and $F=\hat\nu$, so that $\sigma=\rho$ and $Y'(c)=(c,w(c))$. The field $V=\Pi(\rho\hat Z)$ satisfies $\mathrm{sym}(dY'\cdot dV)=0$ and~\eqref{eq:cuspEprime}, by Lemmas~\ref{lem:cusppog}(a) and~\ref{lem:cuspequiv}, and $f=w$ satisfies the hypotheses of Lemma~\ref{lem:cuspcore}, by Lemma~\ref{lem:cuspchart}(b). Hence $\dot A=a\,\mathrm{Id}+bJ$ and, by Lemma~\ref{lem:cusppog}(c), $\hat Z=\Theta\hat\nu$ with $\Theta=N_\beta+bR+aS$ for some $\beta\in\R^2$. So $\mathcal DZ'=\Theta\nu=\mathcal D(\Theta X)$ by Lemma~\ref{lem:cusppolar}(b), and $Z'=\Theta X$ because $\mathcal D$ is injective.
\end{proof}

The argument of this proof in the parameter $c$ shows that the dual surface $\nu(\R^2)\subset\dS^3$ is infinitesimally rigid for its induced metric, among the deformations $\dot\nu$ with $\langle\nu,\dot\nu\rangle=0$ that are equivariant in the sense of Lemma~\ref{lem:cusppolar}(c).

\subsection{An equation for the logarithm of the dome radius}\label{sec:cuspD}
Let $h$ be a Riemannian metric and $r$ a function on a surface, both of class $C^3$ unless stated otherwise. We write $\nabla r$, $|dr|_h$, $\mathrm{Hess}_hr$, $\Delta_hr=\mathrm{tr}_h\mathrm{Hess}_hr$, $K_h$ and $dA_h$ for the gradient, the norm of $dr$, the Hessian, the Laplacian, the curvature and the area form, and $\det_hT=\det(h^{-1}T)$ for a symmetric $2$-tensor $T$. Put
\[
\mu=1+|dr|_h^2,\qquad\mathcal C_h(r)=h+dr\otimes dr-\mathrm{Hess}_hr,
\]
and consider the equation
\begin{equation}\label{eq:cuspD}
\det\nolimits_h\mathcal C_h(r)=(1-K_h)\,\bigl(1+|dr|_h^2\bigr).
\end{equation}
For a smooth strictly convex cusp, with $h$ its third fundamental form and $r$ the logarithm of its dome radius, \eqref{eq:cuspD} expresses that the plane of the dome centres is flat (Lemma~\ref{lem:cuspbranch}). It contains $r$ only through its derivatives; correspondingly, the dilations $(x,t)\mapsto e^a(x,t)$ add $a$ to $r$, while the maps $(x,t)\mapsto(Ex,t)$, for Euclidean isometries $E$ of $\R^2$, preserve the dome radius at corresponding points.

\begin{lemma}\label{lem:cuspgraph}
Let $\bar g=h+dr\otimes dr$, $\tilde g=e^{2r}\bar g$ and $H=\mathrm{Hess}_hr$. Then
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Hess}_{\bar g}r=\mu^{-1}H$ and $\Delta_{\bar g}r=\mu^{-1}\bigl(\Delta_hr-\mu^{-1}H(\nabla r,\nabla r)\bigr)$;
\item $K_{\bar g}=\mu^{-1}K_h+\mu^{-2}\det_hH$;
\item $dA_{\bar g}=\mu^{1/2}\,dA_h$;
\item $K_{\tilde g}\,dA_{\tilde g}=\mu^{-3/2}\bigl(\det\nolimits_h\mathcal C_h(r)-(1-K_h)\,\mu\bigr)\,dA_h$; in particular, $\tilde g$ is flat if and only if $r$ satisfies~\eqref{eq:cuspD}.
\end{enumerate}
\end{lemma}

\begin{proof}
The metric $\bar g$ is induced by the graph map $\Gamma(p)=(p,r(p))$ in the product $(M\times\R,h+dt^2)$, where $M$ is the surface. The field $N=\mu^{-1/2}(-\nabla r,\partial_t)$ is a unit normal. The product connection gives $D_X\,d\Gamma(Y)=(\nabla_XY,(XYr)\,\partial_t)$, so $\langle D_X\,d\Gamma(Y),N\rangle=\mu^{-1/2}H(X,Y)$: the second fundamental form of $\Gamma$ is $\mu^{-1/2}H$. The tangential part of $D_X\,d\Gamma(Y)$ is $d\Gamma(\nabla_XY+\mu^{-1}H(X,Y)\nabla r)$, so the Levi-Civita connection of $\bar g$ is $\bar\nabla_XY=\nabla_XY+\mu^{-1}H(X,Y)\nabla r$. Hence $\mathrm{Hess}_{\bar g}r(X,Y)=XYr-(\bar\nabla_XY)r=H(X,Y)(1-\mu^{-1}|\nabla r|^2)=\mu^{-1}H(X,Y)$, and the formula for $\Delta_{\bar g}r$ follows by taking the trace with $\bar g^{-1}=h^{-1}-\mu^{-1}\nabla r\otimes\nabla r$. For an $h$-orthonormal basis $e_1,e_2$ of $T_pM$ we have $\det(\bar g(e_i,e_j))=\mu$, and the curvature of the product on the plane $d\Gamma(T_pM)$ is $K_h/\mu$, since the factor $\R$ is flat and parallel. So the Gauss equation gives $K_{\bar g}=K_h/\mu+\det(\mu^{-1/2}H(e_i,e_j))/\mu$, which is~(b). Finally, $\det\bar g=\mu\det h$, which gives~(c).

(d) The conformal change of the curvature gives $K_{\tilde g}\,dA_{\tilde g}=(K_{\bar g}-\Delta_{\bar g}r)\,dA_{\bar g}$. By~(a) and~(b),
\[
\mu^2(K_{\bar g}-\Delta_{\bar g}r)=\mu K_h+\det\nolimits_hH-\mu\Delta_hr+H(\nabla r,\nabla r).
\]
In an $h$-orthonormal frame put $p=\nabla r$ and $A=\mathrm{Id}+pp^T$. For symmetric $2\times2$ matrices $\det(A-H)=\det A-\mathrm{tr}(\mathrm{adj}(A)H)+\det H$, and here $\det A=\mu$ and $\mathrm{adj}(A)=\mu\,\mathrm{Id}-pp^T$. So $\det_h\mathcal C_h(r)=\mu-\mu\Delta_hr+H(p,p)+\det_hH$, and $\mu^2(K_{\bar g}-\Delta_{\bar g}r)=\det_h\mathcal C_h(r)-(1-K_h)\mu$. Multiplying by $\mu^{-2}dA_{\bar g}=\mu^{-3/2}dA_h$, by~(c), gives the claim.
\end{proof}

\begin{lemma}\label{lem:cuspbranch}
Let $U\subset\R^2$ be open and $\rho\in C^3(U)$ with $\rho>0$ and $|\nabla\rho|<1$. Put $h=\delta=(|dc|^2-d\rho^2)/\rho^2$, $r=\log\rho$ and $w=(|c|^2-\rho^2)/2$. Then $e^{2r}(h+dr\otimes dr)=|dc|^2$, $r$ satisfies~\eqref{eq:cuspD} with respect to $h$, and
\[
\mathcal C_h(r)=\frac{D^2w}{\rho^2\,(1-|\nabla\rho|^2)}.
\]
In particular, $\mathcal C_h(r)>0$ if and only if $D^2w>0$.
\end{lemma}

\begin{proof}
Since $d\rho=\rho\,dr$, we have $h+dr\otimes dr=\rho^{-2}|dc|^2=e^{-2r}|dc|^2=:\bar g$, and $e^{2r}\bar g$ is flat; by Lemma~\ref{lem:cuspgraph}(d), $r$ satisfies~\eqref{eq:cuspD}. In the rest of the proof $\nabla$, $|\cdot|$ and indices refer to Euclidean derivatives, and $\varkappa=|\nabla\rho|^2=e^{2r}|\nabla r|^2$. By Lemma~\ref{lem:cuspgraph}(a), $\mathrm{Hess}_hr=\mu\,\mathrm{Hess}_{\bar g}r$. Since $h=e^{-2r}(\mathrm{Id}-e^{2r}\nabla r\,\nabla r^T)$, the Sherman--Morrison formula gives $|dr|_h^2=\varkappa/(1-\varkappa)$, so $\mu=(1-\varkappa)^{-1}$. The Christoffel symbols of $\bar g=e^{-2r}|dc|^2$ are $\Gamma^k_{ij}=-\delta_{ik}r_j-\delta_{jk}r_i+\delta_{ij}r_k$, so $(\mathrm{Hess}_{\bar g}r)_{ij}=r_{ij}+2r_ir_j-|\nabla r|^2\delta_{ij}$. Therefore
\[
(1-\varkappa)\,\mathcal C_h(r)_{ij}=(1-\varkappa)e^{-2r}\delta_{ij}-r_{ij}-2r_ir_j+|\nabla r|^2\delta_{ij}=e^{-2r}\delta_{ij}-r_{ij}-2r_ir_j.
\]
On the other hand $w=(|c|^2-e^{2r})/2$ gives $w_{ij}=\delta_{ij}-e^{2r}(r_{ij}+2r_ir_j)=e^{2r}(e^{-2r}\delta_{ij}-r_{ij}-2r_ir_j)$.
\end{proof}

\begin{lemma}\label{lem:cusppos}
Let $h$ be a $C^2$ metric on $T^2$ with $K_h<1$, and let $r\in C^2(T^2)$ satisfy~\eqref{eq:cuspD}. Then $\mathcal C_h(r)>0$.
\end{lemma}

\begin{proof}
By~\eqref{eq:cuspD}, $\det_h\mathcal C_h(r)>0$, so $\mathcal C_h(r)$ is definite at every point; as $T^2$ is connected, it is positive definite everywhere or negative definite everywhere. Since $\int_{T^2}\mathrm{tr}_h\mathcal C_h(r)\,dA_h=\int_{T^2}(2+|dr|_h^2-\Delta_hr)\,dA_h=\int_{T^2}(2+|dr|_h^2)\,dA_h>0$, it is positive definite.
\end{proof}

By~\cite[Lemma~10.2(c)]{PaperH}, the supporting planes of a cusp $G$ are exactly its lower domes $\partial D(c,\rho_G(c))$, $c\in\R^2$. A closed convex set is the intersection of the closed half-spaces bounded by its supporting planes, so
\begin{equation}\label{eq:cuspint}
G=\bigcap_{c\in\R^2}\bigl(\Hy^3\setminus D(c,\rho_G(c))\bigr).
\end{equation}

For a smooth strictly convex cusp $(G,\Lambda)$, the map $X\circ\nabla w$ of Lemma~\ref{lem:cuspchart}(c) induces a diffeomorphism $\R^2/\Lambda\to\partial G/\Lambda$; its inverse, the \emph{dome centre map}, sends a point of $\partial G$ to the centre of the lower dome that touches $G$ there.

\begin{proposition}\label{prop:cuspgauge}
Let $h$ be a $C^\infty$ metric on $T^2$, $(G,\Lambda)$ a smooth strictly convex cusp, $\psi$ an isometry from $(T^2,h)$ onto its third fundamental form, and $\hat\psi\colon T^2\to\R^2/\Lambda$ the composition of $\psi$ with the dome centre map. Then $r=\log\rho_G\circ\hat\psi$ is a $C^\infty$ solution of~\eqref{eq:cuspD} on $(T^2,h)$, and $\hat\psi^*|dc|^2=e^{2r}(h+dr\otimes dr)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:cuspchart}(b),(c), $\rho=\rho_G$ is $C^\infty$ and $\Lambda$-periodic with $|\nabla\rho|<1$ and $D^2w>0$, and $\hat\psi$ is a diffeomorphism with $\hat\psi^*\delta=h$. Lemma~\ref{lem:cuspbranch}, pulled back by $\hat\psi$, gives the claims.
\end{proof}

\subsection{Comparison, and the proof of Theorem~11}\label{sec:cuspcomp}

\begin{proposition}\label{prop:cuspcomp}
Let $h$ be a $C^2$ metric on $T^2$ with $K_h<1$, and let $r_1,r_2\in C^2(T^2)$ be solutions of~\eqref{eq:cuspD}. Then $r_1-r_2$ is constant.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:cusppos}, $\mathcal C_i=\mathcal C_h(r_i)$ is positive definite for $i=1,2$. Let $\psi=r_1-r_2$, and let $x_0$ be a maximum point of $\psi$; then $dr_1(x_0)=dr_2(x_0)$. In a coordinate chart around $x_0$ put
\[
\mathcal G(x,p,M)=\log\det\bigl(h(x)+pp^T-M\bigr)-\log\det h(x)-\log\bigl(1-K_h(x)\bigr)-\log\bigl(1+p^Th(x)^{-1}p\bigr)
\]
for $p\in\R^2$ and symmetric matrices $M$ with $h(x)+pp^T-M>0$. It is continuous, and smooth in $(p,M)$. With $p_i=(\partial_kr_i)_k$ and $M_i=(\partial_{jk}r_i-\Gamma^l_{jk}\partial_lr_i)_{jk}$, the coordinate expressions of $dr_i$ and $\mathrm{Hess}_hr_i$, equation~\eqref{eq:cuspD} for $r_i$ reads $\mathcal G(x,p_i,M_i)=0$. Put $p_s=p_2+s(p_1-p_2)$ and $M_s=M_2+s(M_1-M_2)$ for $s\in[0,1]$. At $x_0$ we have $p_s=p_1=p_2$, so $h+p_sp_s^T-M_s=(1-s)\,\mathcal C_2+s\,\mathcal C_1>0$ there. By continuity and compactness of $[0,1]$, there is a closed coordinate ball $\bar B$ around $x_0$ on which $h+p_sp_s^T-M_s>0$ for all $s\in[0,1]$. On $\bar B$,
\[
0=\mathcal G(x,p_1,M_1)-\mathcal G(x,p_2,M_2)=\int_0^1\frac{d}{ds}\,\mathcal G(x,p_s,M_s)\,ds=-a^{jk}\,\partial_{jk}\psi+b^l\,\partial_l\psi,
\]
where $a^{jk}=\int_0^1\bigl[(h+p_sp_s^T-M_s)^{-1}\bigr]^{jk}ds$ and $b^l=a^{jk}\Gamma^l_{jk}+\int_0^1\partial_{p_l}\mathcal G(x,p_s,M_s)\,ds$. The matrix $(a^{jk})$ is continuous and positive definite on $\bar B$, hence uniformly elliptic there, and $b$ is continuous. So $\psi$ satisfies an elliptic equation without zeroth-order term in the interior of $\bar B$, and it attains its maximum at the interior point $x_0$. By Hopf's strong maximum principle~\cite[Theorem~3.5]{GT}, $\psi$ is constant near $x_0$. Thus the set $\{\psi=\max\psi\}$ is open; it is also closed and nonempty, and $T^2$ is connected, so $\psi$ is constant.
\end{proof}

\begin{proof}[Proof of Theorem~11]
Let $(G_i,\Lambda_i)$ and $\Phi$ be as in the theorem, with dome radii $\rho_i=\rho_{G_i}$. Fix a $C^\infty$ metric $h'$ on $T^2$ and an isometry $\psi_2$ from $(T^2,h')$ onto the third fundamental form of $\partial G_2/\Lambda_2$, and put $\psi_1=\Phi\circ\psi_2$. Let $\hat\psi_i\colon T^2\to\R^2/\Lambda_i$ and $r_i=\log\rho_i\circ\hat\psi_i$ be as in Proposition~\ref{prop:cuspgauge}, applied with $h'$. Both $r_i$ solve~\eqref{eq:cuspD} on $(T^2,h')$, and $K_{h'}<1$ by Lemma~\ref{lem:gaussIII}. By Proposition~\ref{prop:cuspcomp}, $r_1=r_2+a$ for a constant $a$.

By Proposition~\ref{prop:cuspgauge}, $\hat\psi_1^*|dc|^2=e^{2a}\,\hat\psi_2^*|dc|^2$, so $\hat\psi_1\circ\hat\psi_2^{-1}\colon\R^2/\Lambda_2\to\R^2/\Lambda_1$ multiplies the flat metric by $e^{2a}$. Its lift to $\R^2$ multiplies the Euclidean metric by $e^{2a}$, so it is a similarity $S(c)=e^aUc+\beta$ with $U\in O(2)$ and $\beta\in\R^2$, and $S(c+\lambda)=S(c)+e^aU\lambda$ for $\lambda\in\Lambda_2$. Hence $\Lambda_1=e^aU\Lambda_2$. Moreover, $r_1=r_2+a$ gives $\rho_1\circ S=e^a\rho_2$.

Let $g(x,t)=(S(x),e^at)$, an isometry of $\Hy^3$ that fixes $\infty$. It maps $D(c,\rho_2(c))$ onto $D(S(c),e^a\rho_2(c))=D(S(c),\rho_1(S(c)))$, so $g(G_2)=G_1$ by~\eqref{eq:cuspint}. Also $gT_\lambda g^{-1}=T_{e^aU\lambda}$, so $gT_{\Lambda_2}g^{-1}=T_{\Lambda_1}$. A lower dome touches $\partial G_i$ at a single point (Lemma~\ref{lem:cuspchart}(c)), so $g$ maps the point of $\partial G_2$ with dome centre $c$ to the point of $\partial G_1$ with dome centre $S(c)$. In other words, in terms of the dome centre maps, $g$ induces $\hat\psi_1\circ\hat\psi_2^{-1}$, that is, $g$ induces $\psi_1\circ\psi_2^{-1}=\Phi$.

Let $g'$ be another isometry of $\Hy^3$ that induces $\Phi$. It maps $G_2$ onto the closure of one of the two components of $\Hy^3\setminus\partial G_1$, and this image is convex. The closure of $\Hy^3\setminus G_1$ is not convex: otherwise $\partial G_1$, the intersection of two convex sets, would be a convex set with empty interior, hence contained in a plane. So $g'(G_2)=G_1$. The isometry $g'^{-1}g$ preserves $\partial G_2$ and induces the identity of $\partial G_2/\Lambda_2$, so for every $p\in\partial G_2$ we have $g'^{-1}g(p)=T_{\lambda(p)}p$ with $\lambda(p)\in\Lambda_2$; as $\Lambda_2$ is discrete, $\lambda(p)=\lambda$ is constant. Since $\partial G_2$ is not contained in a plane, it spans $\R^{3,1}$, so $g'^{-1}g=T_\lambda$, and $g=(g'T_\lambda g'^{-1})\,g'$ with $g'T_\lambda g'^{-1}\in T_{\Lambda_1}$.

Finally, let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be convex cusps whose Gauss images are isometric to $h$. By Theorem~2(c), their boundaries are $C^\infty$ and strictly convex, and every isometry from the Gauss image of $G_i$ onto $(T^2,h)$, composed with the Gauss map, is an isometry from the third fundamental form. So every isometry between the Gauss images, composed with the Gauss maps, is an isometry $\Phi$ between the third fundamental forms. The isometry $g$ obtained above for $\Phi$ maps the supporting plane of $G_2$ at $p$ to that of $G_1$ at $g(p)$, so it also induces the given isometry of the Gauss images. If $h$ has no contractible closed geodesic of length at most $2\pi$, the cusp of Corollary~3 is one of these cusps.
\end{proof}

\begin{corollary}\label{cor:cuspflat}
Let $(G,\Lambda)$ be a smooth strictly convex cusp. Every isometry of its third fundamental form is induced by an isometry of $\Hy^3$ that preserves $G$. If the third fundamental form is flat, then $G$ is a horoball $\{t\ge t_0\}$.
\end{corollary}

\begin{proof}
The first statement is Theorem~11 with $G_1=G_2$. Let $h$ be the third fundamental form on $T^2=\partial G/\Lambda$, and suppose that it is flat. Then $r=0$ solves~\eqref{eq:cuspD}, since $\mathcal C_h(0)=h$. By Proposition~\ref{prop:cuspgauge}, with $\psi$ the identity, $\log\rho_G$ composed with the dome centre map also solves~\eqref{eq:cuspD}, so by Proposition~\ref{prop:cuspcomp} the dome radius is a constant $t_0$. By~\eqref{eq:cuspint}, $G=\bigcap_c(\Hy^3\setminus D(c,t_0))=\{t\ge t_0\}$.
\end{proof}

\begin{remark}\label{rem:cuspLLR}
For the induced metric, convex cusps of arbitrary regularity are determined by the intrinsic metric of their boundary tori, by~\cite[Theorem~1.2]{LLR26}, a theorem of Luo, Luo and Rao in a preprint: if $X_1$ and $X_2$ are closed non-compact convex sets of dimension at least two in the Poincar\'e ball model of $\Hy^3$ whose boundaries, with their intrinsic path metrics, are isometric, and if the closures of the $X_i$ in $\R^3$ meet the unit sphere in sets of vanishing one-dimensional Hausdorff measure, then any isometry between the boundaries of $X_1$ and $X_2$ extends to an isometry of $\Hy^3$ (the boundary of a two-dimensional $X_i$ being its metric double). For cusps $(G_i,\Lambda_i)$ these closures meet the sphere at infinity only in $\infty$, and an isometry between the boundary tori lifts, since the coverings are local isometries, to an equivariant isometry $\partial G_1\to\partial G_2$, whose extension $A$ therefore fixes $\infty$ and maps $G_1$, the union of the upward vertical rays from $\partial G_1$, onto $G_2$. For $\lambda\in\Lambda_1$, $AT_\lambda A^{-1}$ agrees on $\partial G_2$ with the translation by the image of $\lambda$, and $\partial G_2$, which is invariant under the rank-two group $T_{\Lambda_2}$, is not contained in a plane; so $A$ conjugates $T_{\Lambda_1}$ onto $T_{\Lambda_2}$.
\end{remark}
\section{Complete surfaces with a round circle at infinity}\label{sec:complete}

In this section $\mathbb D$ is the open disc, and all metrics and surfaces are $C^\infty$ unless stated otherwise. Realizations of metrics on $\mathbb D$ and their congruence are as defined in~\S\ref{sec:introcomplete}, and for $\eps,\delta>0$
\[
a(\eps)=\mathrm{arsinh}\sqrt\eps,\qquad b(\delta)=\mathrm{arsinh}\bigl(1/\sqrt\delta\bigr),
\]
so that $\coth^2a(\eps)=1+1/\eps$ and $\coth^2b(\delta)=1+\delta$.

\begin{theoremtwelve}\headlabel{12}{thm:cpA}
Let $h$ be a complete $C^\infty$ Riemannian metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta$ for some constants $\eps,\delta>0$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item \emph{(Existence.)} $h$ has a realization $f$. Its ideal boundary is a round circle $C$, the closed convex set bounded by $f(\mathbb D)$ has as ideal boundary the closed round disc bounded by $C$, and the induced metric of $f(\mathbb D)$ is complete.
\item \emph{(Uniqueness.)} Any two realizations of $h$ are congruent. Equivalently: if $S_1,S_2$ are smooth strictly convex surfaces in $\Hy^3$ bounding closed convex sets, with round ideal boundaries and with third fundamental forms isometric to $h$, then every isometry between their third fundamental forms is the restriction of an isometry of $\Hy^3$.
\item \emph{(Trapping.)} Let $P$ be the plane with $\partial_\infty P=C$, and put $a=a(\eps)$, $b=b(\delta)$. Every tangent plane of $f(\mathbb D)$ is at distance at least $a$ from $P$, and $f(\mathbb D)$ lies in $\{x:a\le d(x,P)\le b\}$ on one side of $P$, that is, between the two equidistant surfaces of $P$ at distances $a$ and $b$ on that side. The support function $v$ of $f$ relative to $P$, $v(x)=d(P,T_{f(x)}f(\mathbb D))$, satisfies $a\le v\le b$ and $|dv|_h^2\le1/(\eps\delta)-1$.
\item \emph{(Sharpness.)} If $K_h\equiv-\kappa$ is constant, the realization is the equidistant surface at distance $\mathrm{arsinh}(\kappa^{-1/2})$ from $P$, and for $\eps=1/\kappa$, $\delta=\kappa$ every inequality in~(iii) is an equality.
\end{enumerate}
\end{theoremtwelve}

\begin{theoremthirteen}\headlabel{13}{thm:cpB}
Let $h$ be a complete $C^\infty$ Riemannian metric on $\mathbb D$, conformally equivalent to the disc, with $-1/\eps\le K_h<1$ on $\mathbb D$ and $K_h\le-\delta<0$ outside a compact set, for some constants $\eps,\delta>0$. Assume that $h$ has a \emph{convex pole}: a point $x_c$ such that $\exp_{x_c}$ is a diffeomorphism from $T_{x_c}\mathbb D$ onto $\mathbb D$ and every geodesic circle about $x_c$ has positive geodesic curvature. Then $h$ has a realization, and any two realizations of $h$ are congruent. The realization lies within bounded distance of the plane $P$ bounded by its ideal circle, its tangent planes are at distance at least $a(\eps)$ from $P$, its induced metric is complete, and the convex set that it bounds has as ideal boundary the closed round disc bounded by its ideal circle.
\end{theoremthirteen}

In Theorem~12, $\eps\delta\le1$, so $a\le b$. The last two conclusions of Theorem~12(i), and the corresponding conclusions of Theorem~13, hold for every realization: $f(\mathbb D)=\partial\Omega$ is closed in $\Hy^3$, and Lemma~\ref{lem:cpnormal}(a) applies.

\emph{Organization of the section.} \S\ref{sec:cpnormal} fixes conventions and proves a normal form for realizations: after an isometry, the polar surface is an entire graph over a plane $P$ in the hyperbolic slicing of de Sitter space. \S\ref{sec:cpeq} derives the equation for the graph function $v$ and shows that every realization gives an admissible solution. \S\ref{sec:cpcomp} proves the comparison principle and its consequences on compact quotients, including Corollary~\ref{cor:cpE}. \S\ref{sec:cptrap} extends the trapping to surfaces without invariance under a group, by the Omori--Yau principle applied in two different metrics. \S\ref{sec:cpuniq} proves Theorems~\ref{thm:cpC} and~\ref{thm:cpD} and the uniqueness in Theorem~12. \S\S\ref{sec:cpapprox}--\ref{sec:cpexist} prove existence: approximation of $h$ by Fuchsian metrics with pinched negative curvature (\S\ref{sec:cpapprox}), their Fuchsian realizations and a compactness theorem (\S\ref{sec:cpcompact}), and the identification of the limit (\S\ref{sec:cpexist}), where Theorem~12 is proved. \S\ref{sec:cppole} allows positive curvature on a compact set and proves Theorem~13, by comparison with an explicit supersolution built from the geodesic circles about the pole. \S\ref{sec:cpbg} proves Theorem~\ref{thm:cpF}: a blow-up argument based on~\cite[Th\'eor\`eme~5.6]{Schlenker96} bounds the principal curvatures of a realization when $K_h\le0$, and a second blow-up, at points where the realization is far from $P$, shows that it lies at bounded distance from $P$. \S\ref{sec:cpremarks} contains remarks.

\subsection{Setting and normal form}\label{sec:cpnormal}
We use the conventions of~\S\ref{sec:conv}. We time-orient $\dS^3$ so that a timelike tangent vector is future-directed when its $x_0$-component is positive; in particular a point $x\in\Hy^3$ with $\langle x,y\rangle=0$ is a future unit timelike vector at $y\in\dS^3$. For $y\in\dS^3$ let $H_y=\{x\in\Hy^3:\langle x,y\rangle\le0\}$ be the closed half-space $\Hy^3\setminus U_y$. Thus $y$ is a supporting plane of a closed convex set $\Omega$ at $z\in\partial\Omega$ if $\Omega\subset H_y$ and $\langle z,y\rangle=0$, and $y$ is the outward unit normal of this plane. If $\partial\Omega$ is $C^1$ at $z$, the supporting plane at $z$ is unique, and we denote it by $\nu(z)$.

For a $C^2$ surface $S=\partial\Omega$ we write $\mathrm I=\langle dz,dz\rangle$, $\II=\langle dz,d\nu\rangle$ and $\III=\langle d\nu,d\nu\rangle$, and $B$ for the shape operator, so that $d\nu=dz\circ B$, $\II=\mathrm I(B\cdot,\cdot)$ and $\III=\mathrm I(B\cdot,B\cdot)$. In $\R^{3,1}$ one has $D_X\,dz(Y)=dz(\nabla_XY)+\mathrm I(X,Y)\,z-\II(X,Y)\,\nu$. Since $\Omega\subset H_{\nu(z)}$, the function $\langle\cdot,\nu(z)\rangle$ restricted to $S$ has a maximum at $z$, where its Hessian is $-\II$; hence $\II\ge0$ (for instance, $\II=\sinh R\cosh R\,g_{S^2}$ for a ball of radius $R$). The surface is \emph{strictly convex} if $\II>0$. The Gauss equation gives $K_{\mathrm I}=-1+\det B$, and $K_{\III}=1-1/\det B$ when $B$ is invertible, by the proof of Lemma~\ref{lem:gaussIII}, which applies to any invertible Codazzi tensor $B$.

Fix $n\in\dS^3$ and the plane $P=n^\perp\cap\Hy^3$, with its hyperbolic metric $g_P$. Put $H^+=\{\langle x,n\rangle<0\}$ and $H^-=\{\langle x,n\rangle>0\}$, with closures $\bar H^\pm$ in $\Hy^3$, let $C=\partial_\infty P$, and let $D^\pm=\partial_\infty H^\pm\setminus C$ be the two open discs bounded by $C$, so that $\partial_\infty\Hy^3=D^+\sqcup C\sqcup D^-$; put $\bar D^+=D^+\cup C$. For $x\in\Hy^3$, $\sinh d(x,P)=|\langle x,n\rangle|$. For $p\in P$ let $\gamma_p(s)=\cosh s\,p+\sinh s\,n$, the unit-speed geodesic orthogonal to $P$ at $p$, which enters $H^-$ for $s>0$; the map $(p,s)\mapsto\gamma_p(s)$ is a diffeomorphism $P\times\R\to\Hy^3$, and $d(\gamma_p(s),P)=|s|$. For $t\ge0$ let
\[
N_t=N_t(\bar H^+)=\{x\in\Hy^3:\langle x,n\rangle\le\sinh t\}=\bar H^+\cup\{d(\cdot,P)\le t\},
\]
the closed $t$-neighbourhood of $\bar H^+$, a closed convex set, and for $t>0$ let $E_t=\partial N_t$, the equidistant surface of $P$ at distance $t$ in $H^-$.

We write $h_0=4|dz|^2/(1-|z|^2)^2$ for the Poincar\'e metric of the unit disc (denoted $h_{-1}$ in~\cite{Schlenker20}); a metric $h$ on $\mathbb D$ has \emph{bounded derivatives} in the sense of~\cite[Definition~1.10]{Schlenker20} if $h=e^{2u}h_0$ where every $h_0$-covariant derivative of $u$ of every order $k\ge0$ is bounded.

\begin{lemma}\label{lem:cpslicing}
For $p\in P$ and $t>0$ put $y(p,t)=\sinh t\,p+\cosh t\,n$ and $q(p,t)=\gamma_p(t)$.
\begin{enumerate}[label=(\alph*)]
\item $y(p,t)^\perp\cap\Hy^3$ is the plane orthogonal to $\gamma_p$ at $q(p,t)$, and $\langle\gamma_p(s),y(p,t)\rangle=\sinh(s-t)$. Moreover $\bar H^+\subset H_{y(p,t)}$, the half-spaces $H_{y(p,t)}$ increase with $t$, and $\bigcap_{t>0}H_{y(p,t)}=\bar H^+$.
\item The map $(p,t)\mapsto y(p,t)$ is a diffeomorphism of $P\times(0,\infty)$ onto
\[
\mathcal R^+=\{y\in\dS^3:\langle y,n\rangle>1,\ \text{and }y-\langle y,n\rangle n\text{ is future-directed}\},
\]
and $y^*\langle\cdot,\cdot\rangle=-dt^2+\sinh^2t\,g_P$. Moreover $\partial_ty(p,t)=q(p,t)$, which is therefore the future unit normal at $y(p,t)$ of the slice $\{t=\mathrm{const}\}$.
\item For $t>0$ the outward normal of $N_t$ at $\gamma_p(t)$ is $y(p,t)$, and $N_t=\bigcap_{p\in P}H_{y(p,t)}$. In the coordinate $p$, the surface $E_t$ has $\mathrm I=\cosh^2t\,g_P$, $\II=\sinh t\cosh t\,g_P$ and $\III=\sinh^2t\,g_P$; its principal curvatures equal $\tanh t$, and $K_{\III}=-1/\sinh^2t$.
\end{enumerate}
\end{lemma}

\begin{proof}
One has $\langle y,y\rangle=\cosh^2t-\sinh^2t=1$ and $\langle\gamma_p(s),y(p,t)\rangle=-\cosh s\sinh t+\sinh s\cosh t=\sinh(s-t)$. Since $y(p,t)=\gamma_p'(t)$, the plane $y(p,t)^\perp$ passes through $\gamma_p(t)$ orthogonally to $\gamma_p$. Every $x\in\Hy^3$ can be written $x=\gamma_{p'}(s)$ with $p'\in P$, and then $\langle x,y(p,t)\rangle=\alpha\sinh t+\sinh s\cosh t$ with $\alpha=\cosh s\,\langle p',p\rangle\le-\cosh s<0$. Hence $x\in H_{y(p,t)}$ if and only if $\sinh s\le|\alpha|\tanh t$. As $\tanh$ is increasing, these sets increase with $t$; they contain all $x$ with $s\le0$, that is $\bar H^+$, and their intersection over $t>0$ is $\{s\le0\}=\bar H^+$. This proves~(a).

For~(b), $\langle y(p,t),n\rangle=\cosh t>1$ and $y-\langle y,n\rangle n=\sinh t\,p$ is future timelike. Conversely, for $y\in\mathcal R^+$ the vector $y'=y-\langle y,n\rangle n\in n^\perp$ is future timelike with $\langle y',y'\rangle=1-\langle y,n\rangle^2$; putting $\cosh t=\langle y,n\rangle$ and $p=y'/\sinh t$ gives the smooth inverse. Differentiating, $dy=q\,dt+\sinh t\,dp$ with $q=\cosh t\,p+\sinh t\,n$; since $\langle q,q\rangle=-1$ and $\langle q,dp\rangle=0$, we get $\langle dy,dy\rangle=-dt^2+\sinh^2t\,g_P$, and $q\in\Hy^3$ is future-directed.

For~(c), the outward normal of $N_t$ at $\gamma_p(t)$ is the velocity $\gamma_p'(t)=y(p,t)$. If $x=\gamma_{p'}(s)$ with $s\le t$, the computation in~(a) gives $\langle x,y(p,t)\rangle\le\sinh(s-t)\le0$, so $N_t\subset H_{y(p,t)}$ for every $p$; if $s>t$, then $x\notin H_{y(p',t)}$. Finally $z(p)=\gamma_p(t)$ and $\nu=y(p,t)$ give $dz=\cosh t\,dp$ and $d\nu=\sinh t\,dp$, whence the fundamental forms, $B=\tanh t\,\mathrm{Id}$ and $K_{\III}=-1/\sinh^2t$.
\end{proof}

The plane $y(p,t)^\perp$ is at distance $t$ from $P$, with common perpendicular $\gamma_p([0,t])$.

\begin{lemma}\label{lem:cppolar}
Let $S=\partial\Omega$ be a $C^3$ surface with invertible shape operator, parametrized by $f\colon\mathbb D\to\Hy^3$, and let $\hat f=\nu\circ f\colon\mathbb D\to\dS^3$ be the \emph{polar map}. Then $\hat f$ is a spacelike immersion with $\mathrm I_{\hat f}=\III_f$, and $f$ is its future unit normal. With respect to this normal the second fundamental form of $\hat f$, $\II_{\hat f}(X,Y)=-\langle D_X\,d\hat f(Y),f\rangle$, equals $\II_f$, and the shape operator of $\hat f$ is $B^{-1}$. Conversely, if $\hat f\colon\mathbb D\to\dS^3$ is a $C^2$ spacelike immersion whose future unit normal $f$ has invertible shape operator, then $f\colon\mathbb D\to\Hy^3$ is an immersion with unit normal $\hat f$ and $\III_f=\mathrm I_{\hat f}$.
\end{lemma}

\begin{proof}
The relations $\langle f,f\rangle=-1$, $\langle\hat f,\hat f\rangle=1$, $\langle f,\hat f\rangle=0$ and $\langle df,\hat f\rangle=0$ give $\langle d\hat f,\hat f\rangle=0$ and $\langle d\hat f,f\rangle=-\langle\hat f,df\rangle=0$, so $d\hat f(X)$ is tangent to $S$ at $f(x)$ and $d\hat f=df\circ B$. Hence $\hat f$ is an immersion with $\mathrm I_{\hat f}=\mathrm I(B\cdot,B\cdot)=\III_f$, and its tangent planes are the spacelike planes $df(T_x\mathbb D)$. The unit normal of $\hat f$ at $\hat f(x)$ is orthogonal to $\hat f(x)$ and to $df(T_x\mathbb D)$, hence equal to $\pm f(x)$, and $f(x)$ is future-directed. Differentiating $\langle d\hat f(Y),f\rangle=0$ gives $-\langle D_X\,d\hat f(Y),f\rangle=\langle d\hat f(Y),df(X)\rangle=\mathrm I(BY,X)=\II_f(X,Y)$. The shape operator of $\hat f$ is $\mathrm I_{\hat f}^{-1}\II_{\hat f}=(B^2)^{-1}B=B^{-1}$, computed with respect to $\mathrm I$. For the converse, the same relations show that $df(X)$ is tangent to $\hat f(\mathbb D)$, and the computation just made shows $df=d\hat f\circ\hat B$, where $\hat B$ is the shape operator of $\hat f$; so $f$ is an immersion, its unit normal is $\pm\hat f$, and $\III_f=\langle d\hat f,d\hat f\rangle=\mathrm I_{\hat f}$.
\end{proof}

Realizations (\S\ref{sec:introcomplete}) are the setting of~\cite[\S\S1.3--1.5]{Schlenker20}, where the surfaces considered are boundaries of convex subsets of $\Hy^3$.

\begin{lemma}\label{lem:cpnormal}
Let $\Omega\subset\Hy^3$ be closed and convex with nonempty interior, and assume that $S=\partial\Omega$ is a connected $C^k$ surface, $k\ge2$, with $\II>0$ and $\partial_\infty S=C$. After replacing $n$ by $-n$ if necessary, the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\partial_\infty\Omega=\bar D^+$, $\Omega\supseteq\bar H^+$ and $\Omega\ne\bar H^+$. Moreover $S\subset H^-$, and $S$ is homeomorphic to a disc.
\item Every outward normal of $S$ lies in $\mathcal R^+$: $\nu(z)=y(\varphi_S(z),t(z))$ with $\varphi_S(z)\in P$ and $t(z)>0$. In particular no tangent plane of $S$ equals $P$ or is asymptotic to $P$.
\item The \emph{foot-point map} $\varphi_S\colon S\to P$ and the \emph{height} $t\colon S\to(0,\infty)$ are $C^{k-1}$, $\varphi_S$ is a $C^{k-1}$ diffeomorphism, and
\begin{equation}\label{eq:cpfoot}
\varphi_S^*g_P=\frac{\III+dt\otimes dt}{\sinh^2t}.
\end{equation}
The polar surface $\nu(S)$ is the entire graph $\{y(p,t\circ\varphi_S^{-1}(p)):p\in P\}$ in the chart of Lemma~\ref{lem:cpslicing}(b).
\item $\Omega=\bigcap_{z\in S}H_{\nu(z)}$, and each plane $\nu(z)$ meets $\Omega$ only at $z$.
\item $t(z)\le d(z,P)$ for $z\in S$, and $\sup_St=\sup_Sd(\cdot,P)\in(0,\infty]$. For $b>0$ the conditions ``$t\le b$ on $S$'', ``$\Omega\subset N_b$'' and ``$S\subset\{d(\cdot,P)\le b\}$'' are equivalent.
\end{enumerate}
\end{lemma}

Note that $t(z)=d(P,\nu(z)^\perp)$ is the distance from $P$ to the tangent plane at $z$.

\begin{proof}
We work in the Klein model, the open unit ball $\mathbb B\subset\R^3$, where geodesics are straight segments and hyperbolic convexity is Euclidean convexity; $\bar H^+$ is a closed half-ball.

(a) Let $\bar\Omega$ be the closure of $\Omega$ in $\R^3$, a compact convex set with nonempty interior, so that $\Sigma=\partial\bar\Omega$ is a $2$-sphere. Since $\mathrm{int}\,\bar\Omega=\mathrm{int}\,\Omega\subset\mathbb B$ and $\Omega=\bar\Omega\cap\mathbb B$, we have $\Sigma\cap\mathbb B=S$ and $\Sigma\setminus\mathbb B=\bar\Omega\cap S^2=\partial_\infty\Omega$. Thus $\Sigma=S\sqcup\partial_\infty\Omega$, $S$ is open in $\Sigma$, and the closure of $S$ in $\Sigma$ is $S\cup C$. By the Jordan--Schoenflies theorem, $\Sigma\setminus C=V_1\sqcup V_2$ with open discs $V_i$. The set $S$ is connected, open in $\Sigma\setminus C$ and closed in $\Sigma\setminus C$, so $S=V_1$; in particular $S$ is a disc and $\partial_\infty\Omega=C\sqcup V_2$. By invariance of domain $V_2$ is open in $S^2$; it is closed in $S^2\setminus C$ because $C\sqcup V_2$ is compact, and it is nonempty and connected. Hence $V_2=D^+$ or $D^-$, and replacing $n$ by $-n$ we may assume $V_2=D^+$. The convex set $\bar\Omega$ then contains the convex hull of the closed cap $\bar D^+$, which is the closed half-ball $\bar H^+\cup\bar D^+$; so $\Omega\supseteq\bar H^+$. If $\Omega=\bar H^+$, then $S=P$, which is not strictly convex. Points of $H^+$ are interior points of $\Omega$, so $S\cap H^+=\emptyset$; and $S\cap P=\emptyset$ by~(b), since a plane $y(p,t)$ with $t>0$ misses $P$ but contains the point at which it touches $\Omega$. Hence $S\subset H^-$.

(b) Let $z\in S$ and $y=\nu(z)$, and write $y=y'+y_nn$ with $y'\in n^\perp$ and $y_n=\langle y,n\rangle$. Since $\bar H^+\subset\Omega\subset H_y$, we have $\langle x,y\rangle\le0$ for all $x\in\bar H^+$. Taking $x=p\in P$ gives $\langle p,y'\rangle\le0$ for all $p\in P$, so $y'$ is zero or future causal: for spacelike $y'$ the function $\langle\cdot,y'\rangle$ takes all real values on $P$, and for past causal $y'\ne0$ it is positive. Taking $x=\cosh s\,p-\sinh s\,n\in H^+$, dividing by $\cosh s$ and letting $s\to\infty$ gives $\langle p,y'\rangle\le y_n$ for all $p\in P$. If $y'=0$, then $y=n$ and $\Omega\subset H_n=\bar H^+$, which is excluded. If $y'$ is timelike, then $\sup_P\langle p,y'\rangle=-|y'|$, where $|y'|=(-\langle y',y'\rangle)^{1/2}$, attained at $p_0=y'/|y'|$; so $y_n\ge-|y'|$, and since $y_n^2=1+|y'|^2>|y'|^2$, we get $y_n>0$, hence $y_n=\cosh t$ and $|y'|=\sinh t$ with $t>0$, that is $y=y(p_0,t)\in\mathcal R^+$. If $y'$ is null, then $\sup_P\langle p,y'\rangle=0$, so $y_n\ge0$, and $\langle y,y\rangle=y_n^2=1$ gives $y=n+\mathbf l$ with $\mathbf l\ne0$ future null and $\mathbf l\perp n$; these are the planes asymptotic to $P$.

The asymptotic case does not occur. Every outward normal satisfies $\langle\nu,n\rangle\ge1$, so $F=\langle\nu(\cdot),n\rangle$ attains its minimum $1$ at $z$ and $dF_z=0$. Now $d\nu_z=W$ with $W$ self-adjoint on $T_zS$ and $\II(X,Y)=\langle X,WY\rangle$ definite. Write $n=\nu(z)-\mathbf l$. Since $\langle\mathbf l,\nu(z)\rangle=0$, the orthogonal projection of $\mathbf l$ to $T_zS$ is $\mathbf l^T=\mathbf l+\langle\mathbf l,z\rangle z$, and $dF_z(X)=\langle WX,n\rangle=-\langle WX,\mathbf l\rangle=-\II(X,\mathbf l^T)$. But $\langle\mathbf l^T,\mathbf l^T\rangle=\langle\mathbf l,z\rangle^2>0$, so $\mathbf l^T\ne0$ and $dF_z(\mathbf l^T)=-\II(\mathbf l^T,\mathbf l^T)\ne0$, a contradiction.

(c) The formulas $t=\mathrm{arcosh}\langle\nu,n\rangle$ and $\varphi_S=(\nu-\cosh t\,n)/\sinh t$ show that $t$ and $\varphi_S$ are $C^{k-1}$. By Lemma~\ref{lem:cpslicing}(b), $\III=\langle d\nu,d\nu\rangle=-dt^2+\sinh^2t\,\varphi_S^*g_P$, which is~\eqref{eq:cpfoot}. Its right-hand side is positive definite, so $\varphi_S$ is a local diffeomorphism.

\emph{Injectivity.} Suppose $\varphi_S(z)=\varphi_S(z')=p$ with $t(z)\le t(z')$. The planes $y(p,t(z))^\perp$ and $y(p,t(z'))^\perp$ are orthogonal to $\gamma_p$. If $t(z)<t(z')$, Lemma~\ref{lem:cpslicing}(a) shows that $y(p,t(z'))^\perp$ lies in $U_{y(p,t(z))}$; then $z'\notin\Omega$, a contradiction. So $\nu(z)=\nu(z')=:y$. The convex set $\Omega\cap y^\perp$ is contained in $\partial\Omega=S$ and contains $z$ and $z'$, hence the geodesic segment $[z,z']$. If $z\ne z'$, this segment is a geodesic of $\Hy^3$ contained in $S$, on whose tangent vector $\II$ vanishes, contradicting $\II>0$. So $z=z'$.

\emph{Surjectivity.} Fix $p\in P$ and let $I_p=\{s>0:\Omega\subset H_{y(p,s)}\}$, a closed sub-interval of $(0,\infty)$ that is unbounded above, by Lemma~\ref{lem:cpslicing}(a). It is nonempty: the endpoint $\xi_p=\gamma_p(+\infty)$ lies in $D^-$, which is disjoint from $\bar\Omega\cap S^2=\bar D^+$, and the closed Euclidean caps $\mathrm{cl}\,U_{y(p,s)}$ decrease to $\{\xi_p\}$ as $s\to\infty$, so they miss the compact set $\bar\Omega$ for $s$ large. It does not accumulate at $0$, since otherwise $\Omega\subset\bigcap_{s>0}H_{y(p,s)}=\bar H^+$. Let $s_0=\min I_p>0$, choose $s_k\uparrow s_0$ and points $q_k\in\Omega\cap U_{y(p,s_k)}$, and let $q\in\bar\Omega$ be a subsequential limit, so that $\langle q,y(p,s_0)\rangle\ge0$ in homogeneous coordinates. If $q\in S^2$, then $q$ lies in $\bar D^+$ and in the closure of $\partial_\infty U_{y(p,s_0)}$, which is a closed disc in $D^-$ because $s_0>0$; this is impossible. So $q\in\Omega\cap y(p,s_0)^\perp$, and $y(p,s_0)$ is a supporting plane of $\Omega$ at $q\in S$. As $S$ is $C^1$ at $q$, $y(p,s_0)=\nu(q)$, so $\varphi_S(q)=p$.

Thus $\varphi_S$ is a bijective local diffeomorphism, hence a diffeomorphism, and $\nu(S)$ is the stated graph by~(b).

(d) The inclusion $\subset$ is clear. If $x\in\Hy^3\setminus\Omega$, let $\pi(x)\in S$ be its nearest point in $\Omega$; the plane through $\pi(x)$ orthogonal to $[x,\pi(x)]$ supports $\Omega$ and separates $x$ from $\Omega$, and since $S$ is $C^1$ it equals $\nu(\pi(x))$. If a plane $\nu(z)$ met $\Omega$ at a second point $z'$, then $\nu(z')=\nu(z)$, hence $\varphi_S(z')=\varphi_S(z)$ and $z'=z$.

(e) The plane $\nu(z)^\perp$ passes through $z$, so $t(z)=d(P,\nu(z)^\perp)\le d(z,P)$. By Lemma~\ref{lem:cpslicing}(c), $N_b=\bigcap_pH_{y(p,b)}$. If $t\le b$ on $S$, then $H_{\nu(z)}\subset H_{y(\varphi_S(z),b)}$ for every $z$, by Lemma~\ref{lem:cpslicing}(a), so~(d) and the surjectivity of $\varphi_S$ give $\Omega\subset N_b$; then $S\subset\Omega\cap H^-\subset\{d(\cdot,P)\le b\}$. Conversely, $d(\cdot,P)\le b$ on $S$ implies $t\le b$. This proves the equivalences, and $\sup t=\sup d(\cdot,P)$ follows.
\end{proof}

\emph{Notation.} If $f\colon\mathbb D\to\Hy^3$ parametrizes a surface $S$ as in Lemma~\ref{lem:cpnormal}, with $h=f^*\III$, we write
\[
v=t\circ f\colon\mathbb D\to(0,\infty),\qquad\varphi=\varphi_S\circ f\colon\mathbb D\to P,\qquad\ell=d(f(\cdot),P)
\]
for the \emph{support function} of $f$ relative to $P$, the \emph{foot-point map} and the distance to $P$. Then $\hat f=\nu\circ f=y(\varphi,v)$, $\varphi$ is a diffeomorphism, and by~\eqref{eq:cpfoot}
\begin{equation}\label{eq:cpfoot2}
\varphi^*g_P=\frac{h+dv\otimes dv}{\sinh^2v},\qquad\text{equivalently}\qquad h=\sinh^2v\,\varphi^*g_P-dv\otimes dv.
\end{equation}
A realization $f$ with $\partial_\infty f(\mathbb D)=C$ for which the conclusions of Lemma~\ref{lem:cpnormal} hold with the given $n$ is called \emph{normalized}. Every realization becomes normalized after composition with an isometry of $\Hy^3$ that maps its ideal circle to $C$, followed if necessary by the reflection in $P$. The reflection in $P$ commutes with every isometry preserving $P$ and $H^+$.

\begin{lemma}\label{lem:cpreduce}
Let $f_1,f_2$ be normalized realizations of $h$ with support functions $v_1,v_2$ and convex sets $\Omega_1,\Omega_2$. If $v_1=v_2$, then $f_1=g\circ f_2$ for an isometry $g$ of $\Hy^3$ with $g(P)=P$, $g(H^+)=H^+$ and $g(\Omega_2)=\Omega_1$.
\end{lemma}

\begin{proof}
Let $\varphi_i$ be the foot-point maps, which are diffeomorphisms $\mathbb D\to P$. By~\eqref{eq:cpfoot2}, $\varphi_i^*g_P=(h+dv_i\otimes dv_i)/\sinh^2v_i$, so $v_1=v_2=:v$ implies that $\alpha=\varphi_1\circ\varphi_2^{-1}$ is an isometry of $(P,g_P)$. It is induced by a unique isometry $g$ of $\Hy^3$ that fixes $n$, and then $g\,y(p,t)=y(\alpha(p),t)$. Hence $g$ maps $\nu_2(f_2(x))=y(\varphi_2(x),v(x))$ to $\nu_1(f_1(x))=y(\varphi_1(x),v(x))$ for every $x\in\mathbb D$. By Lemma~\ref{lem:cpnormal}(d), $g(\Omega_2)=\Omega_1$, and $g$ maps the unique point $f_2(x)$ where $\nu_2(f_2(x))$ meets $\Omega_2$ to the unique point $f_1(x)$ where $\nu_1(f_1(x))$ meets $\Omega_1$.
\end{proof}

Consequently, uniqueness of realizations of $h$ up to congruence follows from the equality $v_1=v_2$ for any two normalized realizations. If $S_1,S_2$ are surfaces as in Theorem~12(ii) and $\Phi\colon(S_2,\III)\to(S_1,\III)$ is an isometry, then $\Phi$ is $C^\infty$~\cite{MS39,CH70}, and applying this to $\mathbb D:=S_2$, $h:=\III_{S_2}$, $f_2:=$ the inclusion and $f_1:=\Phi$ shows that $\Phi$ is the restriction of an isometry of $\Hy^3$. This gives the equivalence of the two formulations in Theorem~12(ii).

\begin{remark}\label{rem:cpscope1}
(1) Lemmas~\ref{lem:cpnormal} and~\ref{lem:cpreduce} hold whether or not $\III$ is complete.
(2) Embeddedness matters: the universal cover of an equidistant tube about a geodesic is a complete, locally strictly convex immersion of the plane whose third fundamental form $\sinh^2r\,ds^2+\cosh^2r\,d\theta^2$ is complete (and flat), but it is not embedded and bounds no convex set.
(3) The hypothesis that $S$ bounds a convex set can be replaced by proper embeddedness. If $K_h<1$, any $C^2$ immersion with $\III=h$ has $\det B=1/(1-K_h)>0$, hence is locally strictly convex. A properly embedded such surface $S$ separates $\Hy^3$, and the closure $Y$ of the component of $\Hy^3\setminus S$ on the convex side of $S$ is connected, closed, and convex near each of its points. By the local-to-global principle of Tietze~\cite{Tietze28}, which applies in the Klein model to connected closed subsets of $\Hy^3$ that are convex near each of their points, as explained in~\S\ref{sec:mixfinite}, $Y$ is convex, and $S=\partial Y$.
\end{remark}

\subsection{The equation}\label{sec:cpeq}
In this subsection $v$ is a positive $C^3$ function and $h$ a $C^2$ Riemannian metric on a surface (in Lemma~\ref{lem:cpwarped}, the metric induced by $v$); all applications have $C^\infty$ data. We write
\[
|\cdot|=|\cdot|_h,\quad H=\mathrm{Hess}_hv,\quad\mu=1+|dv|_h^2,\quad\bar g=h+dv\otimes dv,\quad\det\nolimits_hT=\det(h^{-1}T)
\]
for symmetric $2$-tensors $T$. For a function $\lambda$ of one variable put
\[
\mathcal A_\lambda[v]=\lambda(v)\,(h+dv\otimes dv)+\mathrm{Hess}_hv,
\]
and $\mathcal A[v]=\mathcal A_{\coth}[v]=\coth v\,(h+dv\otimes dv)+\mathrm{Hess}_hv$.
The equation of this section is
\begin{equation}\label{eq:cpE}
\det\nolimits_h\mathcal A[v]=(1-K_h)\,\bigl(1+|dv|_h^2\bigr).
\end{equation}
A solution $v>0$ of~\eqref{eq:cpE} is \emph{admissible} if $\mathcal A[v]>0$.

\begin{lemma}\label{lem:cpwarped}
Let $(M,g)$ be a Riemannian surface, $J\subset\R$ an interval, $\omega\colon J\to(0,\infty)$ smooth and $\lambda=\omega'/\omega$, and let $M\times J$ carry the Lorentzian metric $-dt^2+\omega(t)^2g$, time-oriented by $\partial_t$. Let $v\colon M\to J$ be a function whose graph $\Sigma=\{t=v\}$ is spacelike, and let $h$ be the metric induced on $\Sigma$, regarded as a metric on $M$. Then, with respect to the future unit normal, the second fundamental form of $\Sigma$ is
\begin{equation}\label{eq:cpIIgraph}
\II_\Sigma=\mu^{-1/2}\mathcal A_\lambda[v].
\end{equation}
If the metric $-dt^2+\omega(t)^2g$ has constant curvature $1$, then
\begin{equation}\label{eq:cpEgen}
\det\nolimits_h\mathcal A_\lambda[v]=(1-K_h)\,\bigl(1+|dv|_h^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
In local coordinates on $M$, the vectors $X_i=\partial_i+v_i\partial_t$ span $T\Sigma$, and $h_{ij}=\omega^2g_{ij}-v_iv_j$. The vector $N=\partial_t+\omega^{-2}g^{kl}v_l\partial_k$ satisfies $\langle N,X_i\rangle=0$ and $\langle N,N\rangle=-W^2$, where $W=(1-|dv|_g^2/\omega^2)^{1/2}$, so $\nu_\Sigma=N/W$ is the future unit normal. The nonzero Christoffel symbols of $-dt^2+\omega^2g$ are given by $\bar\nabla_{\partial_i}\partial_t=\bar\nabla_{\partial_t}\partial_i=\lambda\partial_i$ and $\bar\nabla_{\partial_i}\partial_j=\Gamma^k_{ij}\partial_k+\omega\omega'g_{ij}\partial_t$, where $\Gamma^k_{ij}$ are those of $g$. Hence $\bar\nabla_{X_i}X_j=\Gamma^k_{ij}\partial_k+(\omega\omega'g_{ij}+\partial_i\partial_jv)\partial_t+\lambda(v_j\partial_i+v_i\partial_j)$, and, with $D^2_g$ the Hessian of $g$,
\[
\II_{ij}=-\langle\bar\nabla_{X_i}X_j,\nu_\Sigma\rangle=W^{-1}\bigl(\omega\omega'g_{ij}+(D^2_gv)_{ij}-2\lambda v_iv_j\bigr).
\]
To express this in terms of $h$, put $\tilde h=h+dv\otimes dv=\omega(v)^2g$ and $\psi=-\log\omega(v)$, so that $g=e^{2\psi}\tilde h$ and $d\psi=-\lambda(v)\,dv$. Since $\nabla_i\tilde h_{jl}+\nabla_j\tilde h_{il}-\nabla_l\tilde h_{ij}=2v_{;ij}v_l$, where $\nabla$ and the semicolon refer to $h$, and $\tilde h^{kl}v_l=v^k/\mu$, the Christoffel symbols of $\tilde h$ and $h$ differ by $v^kv_{;ij}/\mu$. Consequently
\begin{equation}\label{eq:cpHesstilde}
\mathrm{Hess}_{\tilde h}v=\mu^{-1}\mathrm{Hess}_hv.
\end{equation}
The conformal change formula $D^2_gv=\mathrm{Hess}_{\tilde h}v-d\psi\otimes dv-dv\otimes d\psi+\langle d\psi,dv\rangle_{\tilde h}\tilde h$ and $|dv|_{\tilde h}^2=|dv|_h^2/\mu$ give $D^2_gv=\mu^{-1}\mathrm{Hess}_hv+2\lambda\,dv\otimes dv-\lambda\mu^{-1}|dv|_h^2\tilde h$. As $\omega\omega'g=\lambda\tilde h$, we obtain $W\,\II_\Sigma=\mu^{-1}(\lambda\tilde h+\mathrm{Hess}_hv)$. Finally, the Sherman--Morrison formula for $h=\omega^2g-dv\otimes dv$ gives $|dv|_h^2=q/(1-q)$ with $q=|dv|_g^2/\omega^2$, so $\mu=1/(1-q)$ and $W=\mu^{-1/2}$; this proves~\eqref{eq:cpIIgraph}. For a spacelike surface with timelike unit normal in a Lorentzian $3$-manifold of constant curvature $1$, the Gauss equation reads $K_h=1-\det_h\II_\Sigma$, and $\det_h\II_\Sigma=\mu^{-1}\det_h\mathcal A_\lambda[v]$ by~\eqref{eq:cpIIgraph}; this is~\eqref{eq:cpEgen}.
\end{proof}

For $\omega=\sinh$ and $g=g_P$, the metric $-dt^2+\sinh^2t\,g_P$ is that of $\dS^3$ in the chart of Lemma~\ref{lem:cpslicing}(b). For a surface in normal form, the polar map $\hat f=y(\varphi,v)$ is, after pulling back by the diffeomorphism $\varphi$, the graph of $v$ over $(\mathbb D,\varphi^*g_P)$, with induced metric $h$ by~\eqref{eq:cpfoot2}. So~\eqref{eq:cpEgen} with $\lambda=\coth$ is the equation~\eqref{eq:cpE} for its support function (Proposition~\ref{prop:cpadm}).

\begin{remark}\label{rem:cpslicings}
A metric $-dt^2+\omega(t)^2g_k$, with $g_k$ of constant curvature $k$, has constant curvature $1$ exactly when $\omega''=\omega$ and $\omega'^2+k=\omega^2$. This gives three local models of $\dS^3$, each adapted, through polar duality, to one normalization of convex surfaces in $\Hy^3$.
\begin{itemize}
\item $\omega=\cosh$, $k=1$, $\lambda=\tanh$: the slicing $y=\sinh t\,z_0+\cosh t\,\theta$, with $\theta$ in the unit sphere of $z_0^\perp$, around a point $z_0\in\Hy^3$. The slices are dual to the spheres about $z_0$, and the graph function is the support function, with respect to $z_0$, of a convex body containing $z_0$.
\item $\omega=e^t$, $k=0$, $\lambda\equiv1$: the parabolic slicing around an ideal point. In the upper half-space model with ideal point $\infty$, the plane bounded by the hemisphere of centre $c$ and radius $\rho$ corresponds to $(c,t)$ with $t=-\log\rho$, and the metric is $-dt^2+e^{2t}|dc|^2$. The slices are dual to the horospheres centred at $\infty$.
\item $\omega=\sinh$, $k=-1$, $\lambda=\coth$: the hyperbolic slicing around the plane $P$ of Lemma~\ref{lem:cpslicing}, whose slices are dual to the equidistant surfaces of $P$.
\end{itemize}
In each case the graph function of the polar surface of a smooth strictly convex surface satisfies~\eqref{eq:cpEgen}, and the three cases differ only in the coefficient $\lambda(v)=\omega'/\omega$, which is increasing, constant and decreasing respectively. Only the decreasing case yields the comparison principle of~\S\ref{sec:cpcomp}. In the flat case, with $v=-r$, \eqref{eq:cpEgen} becomes $\det_h(h+dr\otimes dr-\mathrm{Hess}_hr)=(1-K_h)(1+|dr|_h^2)$, which is the equation~\eqref{eq:cuspD} satisfied by the logarithm $r$ of the dome radius of a smooth strictly convex cusp (\S\ref{sec:cuspD} and Lemma~\ref{lem:cuspbranch}). There the equation has no zeroth-order term and the dilations add constants to $r$; on the torus, the comparison at a maximum point shows that two solutions differ by a constant (Proposition~\ref{prop:cuspcomp}), from which Theorem~11 is deduced.
\end{remark}

\begin{lemma}\label{lem:cpgraphid}
Assume that $v$ is of class $C^3$, and put $g=\bar g/\sinh^2v=(h+dv\otimes dv)/\sinh^2v$. Then
\[
(K_g+1)\,dA_g=\mu^{-3/2}\bigl(\det\nolimits_h\mathcal A[v]-(1-K_h)\,\mu\bigr)\,dA_h.
\]
In particular $g$ is hyperbolic if and only if $v$ solves~\eqref{eq:cpE}.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:cuspgraph}(a)--(c), which is the Gauss equation for the graph of $v$ in the Riemannian product $(M\times\R,h+dt^2)$, one has $\mathrm{Hess}_{\bar g}v=\mu^{-1}H$, $\Delta_{\bar g}v=\mu^{-1}(\Delta_hv-\mu^{-1}H(\nabla v,\nabla v))$, $K_{\bar g}=\mu^{-1}K_h+\mu^{-2}\det_hH$ and $dA_{\bar g}=\mu^{1/2}dA_h$; moreover $|dv|_{\bar g}^2=|dv|^2/\mu$. Put $w=-\log\sinh v$, so that $g=e^{2w}\bar g$, $w'=-\coth v$ and $w''=1/\sinh^2v$. Then $\Delta_{\bar g}w=-\coth v\,\Delta_{\bar g}v+|dv|^2/(\mu\sinh^2v)$ and $K_g\,dA_g=(K_{\bar g}-\Delta_{\bar g}w)\,dA_{\bar g}$. In an $h$-orthonormal frame with $p=\nabla v$ and $A_0=\mathrm{Id}+pp^T$ we have $\det A_0=\mu$ and $\mathrm{adj}\,A_0=\mu\,\mathrm{Id}-pp^T$, and for symmetric $2\times2$ matrices $\det(cA_0+H)=c^2\det A_0+c\,\mathrm{tr}(\mathrm{adj}(A_0)H)+\det H$. Therefore $\det_h\mathcal A[v]=\mu\coth^2v+\coth v\,(\mu\Delta_hv-H(p,p))+\det_hH$, and
\begin{align*}
\mu^2(K_{\bar g}-\Delta_{\bar g}w)&=\mu K_h+\det\nolimits_hH+\coth v\,(\mu\Delta_hv-H(p,p))-\frac{\mu|dv|^2}{\sinh^2v}\\
&=\det\nolimits_h\mathcal A[v]-\mu(1-K_h)-\frac{\mu^2}{\sinh^2v},
\end{align*}
where we used $\coth^2v+|dv|^2/\sinh^2v=1+\mu/\sinh^2v$. Multiplying by $\mu^{-2}dA_{\bar g}=\mu^{-3/2}dA_h$ and using $dA_g=\mu^{1/2}dA_h/\sinh^2v$ gives $K_g\,dA_g=\mu^{-3/2}(\det_h\mathcal A[v]-\mu(1-K_h))\,dA_h-dA_g$.
\end{proof}

\begin{lemma}\label{lem:cpfromP}
Let $g$ be a hyperbolic metric on a surface and $v>0$ a function with $|dv|_g<\sinh v$. Then $h=\sinh^2v\,g-dv\otimes dv$ is a Riemannian metric with $(h+dv\otimes dv)/\sinh^2v=g$. Put $u=\coth v$ and $w=\log\tanh(v/2)$, so that $dw=dv/\sinh v$ and $w<0$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\mu=1+|dv|_h^2=1/(1-|dw|_g^2)$;
\item $\mathcal A[v]=\mu\sinh^2v\,(u\,g-\mathrm{Hess}_gu)$;
\item $\det_h\mathcal A[v]=\mu^3\det_g(u\,g-\mathrm{Hess}_gu)$.
\end{enumerate}
Consequently $\mathcal A[v]>0$ if and only if $u\,g-\mathrm{Hess}_gu>0$, and~\eqref{eq:cpE} is equivalent to
\begin{equation}\label{eq:cpEP}
\det\nolimits_g(u\,g-\mathrm{Hess}_gu)=(1-K_h)\,\bigl(1-|dw|_g^2\bigr)^2.
\end{equation}
Moreover
\begin{equation}\label{eq:cpuw}
u\,g-\mathrm{Hess}_gu=\coth v\,g+\frac{1}{\sinh v}\,\mathrm{Hess}_gw-\coth v\,dw\otimes dw.
\end{equation}
\end{lemma}

\begin{proof}
Since $h(\nabla_gv,\nabla_gv)=|dv|_g^2(\sinh^2v-|dv|_g^2)$ and $h=\sinh^2v\,g$ on the $g$-orthogonal complement of $dv$, $h$ is Riemannian, and $h+dv\otimes dv=\sinh^2v\,g$. (i) By the Sherman--Morrison formula, $|dv|_{\bar g}^2=|dv|_h^2/\mu$, and $|dv|_{\bar g}^2=|dv|_g^2/\sinh^2v=|dw|_g^2$; so $1-|dw|_g^2=1/\mu$. (ii) For $\bar g=e^{2\phi_0}g$ with $\phi_0=\log\sinh v$, the conformal change of the Hessian gives $\mathrm{Hess}_{\bar g}v=\mathrm{Hess}_gv-2\coth v\,dv\otimes dv+\coth v\,|dv|_g^2\,g$. Since $\mathrm{Hess}_gu=-\sinh^{-2}v\,\mathrm{Hess}_gv+2\sinh^{-2}v\coth v\,dv\otimes dv$, we have $\mathrm{Hess}_gv-2\coth v\,dv\otimes dv=-\sinh^2v\,\mathrm{Hess}_gu$. With $\mathrm{Hess}_hv=\mu\,\mathrm{Hess}_{\bar g}v$ from~\eqref{eq:cpHesstilde},
\[
\mathcal A[v]=\coth v\sinh^2v\,g+\mu\bigl(-\sinh^2v\,\mathrm{Hess}_gu+\coth v\,|dv|_g^2\,g\bigr),
\]
and $\coth v\,(\sinh^2v+\mu|dv|_g^2)=\mu\coth v\sinh^2v$ because $\mu|dv|_g^2/\sinh^2v=\mu|dw|_g^2=\mu-1$ by~(i). This is~(ii). (iii) One has $\det_gh=\sinh^4v-\sinh^2v\,|dv|_g^2=\sinh^4v/\mu$, so $\det_h\mathcal A[v]=\det_g\mathcal A[v]/\det_gh=\mu^3\det_g(u\,g-\mathrm{Hess}_gu)$, and~\eqref{eq:cpE} becomes $\mu^3\det_g(u\,g-\mathrm{Hess}_gu)=(1-K_h)\mu$, which is~\eqref{eq:cpEP} by~(i). Finally, $du/dw=-1/\sinh v$ and $d^2u/dw^2=\coth v$, so $\mathrm{Hess}_gu=-(1/\sinh v)\,\mathrm{Hess}_gw+\coth v\,dw\otimes dw$, which gives~\eqref{eq:cpuw}.
\end{proof}

For a surface in normal form, Lemma~\ref{lem:cpfromP} applies on $\mathbb D$ with $g=\varphi^*g_P$, by~\eqref{eq:cpfoot2}, and, after transport by $\varphi$, on $(P,g_P)$.

\begin{lemma}\label{lem:cplambert}
Let $f\colon\mathbb D\to\Hy^3$ parametrize a surface in normal form, let $x\in\mathbb D$, let $Q=\nu(f(x))^\perp$ be the tangent plane at $f(x)$, let $q=q(\varphi(x),v(x))$ be the foot on $Q$ of the common perpendicular of $Q$ and $P$, and let $r=d(f(x),q)$. Then
\[
|dv|_h(x)=\sinh r,\qquad\text{so }\mu(x)=\cosh^2r,\qquad\text{and}\qquad\sinh\ell(x)=\sinh v(x)\cosh r.
\]
In particular $\ell\ge v$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:cppolar}, $f(x)$ is the future unit normal of $\hat f$ at $\hat f(x)=y(\varphi(x),v(x))$, and by Lemma~\ref{lem:cpslicing}(b), $q$ is the vector $\partial_t$ at that point. In the notation of the proof of Lemma~\ref{lem:cpwarped}, $\cosh r=-\langle f(x),q\rangle=-\langle\nu_\Sigma,\partial_t\rangle=W^{-1}=\mu^{1/2}$, which is the first identity. For the second, write $f(x)=\cosh r\,q+\sinh r\,e$ with $e$ a unit vector orthogonal to $q$ and to $\hat f(x)$. Since $q$ and $\hat f(x)$ span the same plane as $\varphi(x)$ and $n$, $\langle e,n\rangle=0$, and therefore $\sinh\ell(x)=\langle f(x),n\rangle=\cosh r\,\langle q,n\rangle=\cosh r\sinh v(x)$.
\end{proof}

\begin{lemma}\label{lem:cpenvelope}
In the situation of Lemma~\ref{lem:cpfromP}, let $g=g_P$ on an open set $U\subset P$, put $y(p)=y(p,v(p))$ for $p\in U$, and $m=y/\sinh v=p+u\,n$.
\begin{enumerate}[label=(\roman*)]
\item For each $p\in U$ there is a unique point $z(p)\in\Hy^3$ with $\langle z(p),y(p)\rangle=0$ and $\langle z(p),dy_p\rangle=0$, and $z(p)\in H^-$. Writing $z=z'+z_nn$ with $z'\in n^\perp$, one has $z_n=\sinh v\,\mu^{1/2}$ and $Z=z'/z_n=u\,p-\nabla u$, where $\nabla u$ is the $g_P$-gradient, and $\langle Z,Z\rangle=-1-(\sinh^2v-|dv|_g^2)/\sinh^4v<-1$.
\item $dZ=(u\,\mathrm{Id}-\mathrm{Hess}_gu)^\sharp$. Hence $z$ is an immersion exactly where $\mathcal A[v]$ is nondegenerate, and there $y$ is a unit normal of $z$ and $z^*\III=\langle dy,dy\rangle=h$.
\item $\langle dz,dy\rangle=\mu^{-1/2}\mathcal A[v]$. Hence, where $z$ is an immersion, its shape operator $B$ with respect to the normal $y$ satisfies $B^{-1}=\mu^{-1/2}h^{-1}\mathcal A[v]$; in particular $z$ is strictly convex with respect to $y$ if and only if $\mathcal A[v]>0$, and its principal radii of curvature are $\mu^{-1/2}$ times the $h$-eigenvalues of $\mathcal A[v]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The vectors $m$, $dm(X_1)$, $dm(X_2)$, for a basis $X_1,X_2$ of $T_pP$, are linearly independent, since $dm(X)=X+du(X)\,n$. So the conditions $\langle z,m\rangle=0$ and $\langle z,dm(X)\rangle=0$, which are equivalent to the stated ones because $y=\sinh v\,m$ and $\langle z,m\rangle=0$, define a line. For $z=z'+z_nn$ with $z_n\ne0$ they read $\langle Z,p\rangle=-u$ and $\langle Z,X\rangle=-du(X)$, that is $Z=u\,p-\nabla u$. Then $\langle Z,Z\rangle=-u^2+|du|_g^2$, and $u^2-1=1/\sinh^2v$ and $|du|_g=|dv|_g/\sinh^2v$ give the stated formula; $\langle Z,Z\rangle<-1$ because $|dv|_g<\sinh v$. So the line is spanned by the timelike vector $Z+n$, and $Z$ is future-directed since $\langle Z,p\rangle<0$. The normalization $\langle z,z\rangle=-1$ with $z_n>0$ gives $z_n^2=(-1-\langle Z,Z\rangle)^{-1}=\sinh^4v/(\sinh^2v-|dv|_g^2)=\sinh^2v\,\mu$ by Lemma~\ref{lem:cpfromP}(i); and $z=z_n(Z+n)$ lies in $\Hy^3\cap H^-$.

(ii) In $n^\perp\cong\R^{2,1}$, $D_Xp=X$ and $D_X\nabla u=\nabla_X\nabla u+g(X,\nabla u)\,p$. Hence $dZ(X)=du(X)\,p+uX-\nabla_X\nabla u-du(X)\,p=(u\,\mathrm{Id}-\mathrm{Hess}_gu)^\sharp(X)$. The map $Z\mapsto(-1-\langle Z,Z\rangle)^{-1/2}(Z+n)$ is a diffeomorphism from $\{\langle Z,Z\rangle<-1,\ Z\text{ future}\}$ onto $H^-$, so $z$ is an immersion exactly where $u\,g-\mathrm{Hess}_gu$, equivalently $\mathcal A[v]$ (Lemma~\ref{lem:cpfromP}(ii)), is nondegenerate. Differentiating $\langle z,y\rangle=0$ and using $\langle z,dy\rangle=0$ gives $\langle dz,y\rangle=0$; and $\langle dy,dy\rangle=-dv^2+\sinh^2v\,g_P=h$ by Lemma~\ref{lem:cpslicing}(b).

(iii) From $\langle z,m\rangle=0$ and $\langle z,dm\rangle=0$ we get $\langle dz,m\rangle=0$, so $\langle dz,dy\rangle=\sinh v\,\langle dz,dm\rangle$. Writing $dz=dz_n\,(Z+n)+z_n\,dZ$ and using $\langle Z,X\rangle=-du(X)$ and $\langle dZ,n\rangle=0$,
\begin{align*}
\langle dz(X'),dm(X)\rangle&=dz_n(X')\,\bigl(\langle Z,X\rangle+du(X)\bigr)+z_n\langle dZ(X'),X\rangle\\
&=z_n\,(u\,g-\mathrm{Hess}_gu)(X',X).
\end{align*}
Hence $\langle dz,dy\rangle=\sinh v\,z_n\,(u\,g-\mathrm{Hess}_gu)=\sinh v\cdot\sinh v\,\mu^{1/2}\cdot\mathcal A[v]/(\mu\sinh^2v)=\mu^{-1/2}\mathcal A[v]$, by Lemma~\ref{lem:cpfromP}(ii). Since $\II=\langle dz,dy\rangle$ and $\III=h$ satisfy $\III(B^{-1}X,Y)=\II(X,Y)$, the remaining statements follow.
\end{proof}

\begin{proposition}\label{prop:cpadm}
Let $f$ be a $C^\infty$ parametrization of a strictly convex surface $S=\partial\Omega$ in normal form, with $h=f^*\III$, support function $v$ and foot-point map $\varphi$. Then $v\in C^\infty(\mathbb D)$, $v>0$, and $v$ is an admissible solution of~\eqref{eq:cpE} on $(\mathbb D,h)$. Moreover
\[
\II_{\hat f}=\II_f=\mu^{-1/2}\mathcal A[v],\qquad B^{-1}=\mu^{-1/2}h^{-1}\mathcal A[v],\qquad\mu=\cosh^2r,
\]
where $B$ is the shape operator of $f$ and $r$ is as in Lemma~\ref{lem:cplambert}. Conversely, let $U\subset\mathbb D$ be open and $v>0$ a $C^3$ function on $U$ with $\mathcal A[v]>0$ satisfying~\eqref{eq:cpE}. Then $g=(h+dv\otimes dv)/\sinh^2v$ is hyperbolic, and for every isometric embedding $\iota$ of an open set $U_0\subset(U,g)$ into $(P,g_P)$, the envelope of Lemma~\ref{lem:cpenvelope} built from $v\circ\iota^{-1}$ is a strictly convex immersed surface in $H^-$ with third fundamental form $h$, whose normals are the planes $y(\iota(\cdot),v)$.
\end{proposition}

\begin{proof}
Since $S$ is $C^\infty$, $\nu$ is $C^\infty$, and $v=t\circ f$ is $C^\infty$ and positive by Lemma~\ref{lem:cpnormal}(b),(c). By the remark after Lemma~\ref{lem:cpwarped}, $\hat f$ is the graph of $v$ over $(\mathbb D,\varphi^*g_P)$ in a Lorentzian metric of constant curvature $1$, so Lemma~\ref{lem:cpwarped} gives~\eqref{eq:cpE} and $\II_{\hat f}=\mu^{-1/2}\mathcal A[v]$ with respect to the future unit normal. By Lemma~\ref{lem:cppolar} that normal is $f$ and $\II_{\hat f}=\II_f$, which is positive definite since $S$ is strictly convex. Hence $\mathcal A[v]=\mu^{1/2}\II_f>0$. The formula for $B^{-1}$ follows from $\III(B^{-1}X,Y)=\II_f(X,Y)$ and $\III=h$, and $\mu=\cosh^2r$ is Lemma~\ref{lem:cplambert}. For the converse, Lemma~\ref{lem:cpgraphid} shows that $g$ is hyperbolic; $h=\sinh^2v\,g-dv\otimes dv$ is Riemannian, so $|dv|_g<\sinh v$, and Lemma~\ref{lem:cpenvelope} applies to $v\circ\iota^{-1}$ on $\iota(U_0)$.
\end{proof}

Thus admissibility is exactly strict convexity, and every strictly convex surface in normal form has $\mathcal A[v]>0$ at every point. Lemma~\ref{lem:cpenvelope}(iii) gives a second derivation of $\II_f=\mu^{-1/2}\mathcal A[v]$, since the envelope of the tangent planes of $S$ is $S$ itself. On solutions of~\eqref{eq:cpE}, $\det B^{-1}=\det_h\mathcal A[v]/\mu=1-K_h$, which is the Gauss formula $K_{\III}=1-1/\det B$. In the form~\eqref{eq:cpEP}, the equation is a Monge--Amp\`ere equation for the Minkowski support function $-u$ of the spacelike surface $Z(U)\subset\R^{2,1}$ of Lemma~\ref{lem:cpenvelope}, which is convex when $\mathcal A[v]>0$: $\det_g(u\,g-\mathrm{Hess}_gu)$ is the product of its principal radii of curvature, so its Gauss curvature equals $\mu^2/(1-K_h)$.

For $v\equiv v_0$ one has $\mu=1$ and $\mathcal A[v_0]=\coth v_0\,h$, and~\eqref{eq:cpE} gives $K_h=1-\coth^2v_0=-1/\sinh^2v_0$; the surface is $E_{v_0}$ (Lemma~\ref{lem:cpslicing}(c)).

\subsection{Comparison on compact quotients}\label{sec:cpcomp}
In local coordinates, for $p\in\R^2$ and symmetric $T$ with $A=\coth(v)\,(h+pp^T)+T>0$, put
\[
\mathcal G(x,v,p,T)=\log\det A-\log\det h(x)-\log\bigl(1-K_h(x)\bigr)-\log\bigl(1+p^Th(x)^{-1}p\bigr).
\]
Then~\eqref{eq:cpE} reads $\mathcal G(x,v,dv,\mathrm{Hess}_hv)=0$ (where $1-K_h>0$, which holds for admissible solutions by~\eqref{eq:cpE}). One has $\partial\mathcal G/\partial T=A^{-1}>0$, so~\eqref{eq:cpE} is elliptic on admissible functions, and $\partial\mathcal G/\partial v=-\sinh^{-2}v\,\mathrm{tr}(A^{-1}(h+pp^T))<0$, so $\mathcal G$ is strictly decreasing in $v$. For the coefficients $\lambda\equiv1$ and $\lambda=\tanh$ of Remark~\ref{rem:cpslicings} this derivative vanishes, respectively is positive. The proofs below rest on the following pointwise consequence.

\begin{lemma}\label{lem:cppointwise}
Let $(M,h)$ be a Riemannian surface, $U\subset M$ open, and $v_1,v_2\in C^2(U)$ positive solutions of~\eqref{eq:cpE}, with $v_1$ admissible. Then $\psi=v_1-v_2$ has no local maximum at which $\psi>0$.
\end{lemma}

\begin{proof}
Suppose $\psi$ has a local maximum at $x_0$ with $\psi(x_0)>0$. At $x_0$ we have $dv_1=dv_2$, $\mathrm{Hess}_hv_1\le\mathrm{Hess}_hv_2$ and $v_1>v_2$. So $\bar g=h+dv_i\otimes dv_i$ and $\mu=1+|dv_i|^2$ do not depend on $i$ at $x_0$, and, $\coth$ being decreasing,
\begin{align*}
0<\mathcal A[v_1]&=\coth v_1\,\bar g+\mathrm{Hess}_hv_1\le\coth v_1\,\bar g+\mathrm{Hess}_hv_2\\
&=\mathcal A[v_2]-(\coth v_2-\coth v_1)\,\bar g<\mathcal A[v_2].
\end{align*}
For symmetric matrices $0<X\le Y$ with $X\ne Y$ one has $\det X<\det Y$. Hence $\det_h\mathcal A[v_1]<\det_h\mathcal A[v_2]$, whereas~\eqref{eq:cpE} gives $\det_h\mathcal A[v_1]=(1-K_h)\mu=\det_h\mathcal A[v_2]$ at $x_0$.
\end{proof}

\begin{corollary}\label{cor:cpclosed}
On a closed Riemannian surface $(M,h)$, two positive admissible $C^2$ solutions of~\eqref{eq:cpE} coincide.
\end{corollary}

\begin{proof}
At a maximum point of $v_1-v_2$, Lemma~\ref{lem:cppointwise} gives $v_1-v_2\le0$; so $v_1\le v_2$ everywhere, and $v_2\le v_1$ by symmetry.
\end{proof}

\begin{corollary}\label{cor:cpE}
Let $\Gamma_1,\Gamma_2\subset\Isom(\Hy^3)$ be torsion-free discrete groups preserving a plane $P$ and acting cocompactly on it. For $i=1,2$ let $\Omega_i$ be a $\Gamma_i$-invariant closed convex set whose boundary $S_i$ is a connected, strictly convex $C^\infty$ surface contained in one of the open half-spaces bounded by $P$, with $S_i/\Gamma_i$ compact. Let $\Phi\colon(S_2/\Gamma_2,\III)\to(S_1/\Gamma_1,\III)$ be an isometry. Then there is $g\in\Isom(\Hy^3)$ with $g(P)=P$, $g(\Omega_2)=\Omega_1$ and $g\Gamma_2g^{-1}=\Gamma_1$ that induces $\Phi$.
\end{corollary}

Its proof needs only the maximum principle for~\eqref{eq:cpE}.

\begin{proof}
Each $\Gamma_i$ preserves $\Omega_i$, hence the side of $P$ containing $S_i$. Choose the unit normal $n$ of $P$ so that $S_2\subset H^-$; composing the data for $i=1$ with the reflection in $P$ if necessary, which commutes with every element of $\Gamma_1$, we may then assume that $S_1\subset H^-$ as well, and that $\Gamma_1,\Gamma_2$ preserve $P$ and $H^+$. Then $\Gamma_i$ fixes $n$.

\emph{Ideal boundaries.} Since $\Gamma_i$ preserves $d(\cdot,P)$ and $S_i/\Gamma_i$ is compact, $S_i$ lies within bounded distance of $P$, so $\partial_\infty S_i\subset C$. The set $\partial_\infty S_i$ is nonempty, because the orbits of the infinite group $\Gamma_i$ in $S_i$ are unbounded, and it is closed and $\Gamma_i$-invariant; every nonempty closed $\Gamma_i$-invariant subset of $\partial_\infty\Hy^3$ contains the limit set of $\Gamma_i$, which is $C$. So $\partial_\infty S_i=C$.

\emph{Normalization.} By Lemma~\ref{lem:cpnormal}, $\partial_\infty\Omega_i$ is $\bar D^+$ or $\bar D^-$. In the second case $\Omega_i\supseteq\bar H^-$, and $S_i\subset H^-$ would lie in the interior of $\Omega_i$. So Lemma~\ref{lem:cpnormal} holds with the given $n$. Since $\nu(\gamma z)=\gamma\nu(z)$ and $\langle\gamma y,n\rangle=\langle y,\gamma^{-1}n\rangle=\langle y,n\rangle$ for $\gamma\in\Gamma_i$, the height $t_i$ is $\Gamma_i$-invariant.

\emph{Comparison.} By Lemma~\ref{lem:cpnormal}(a), $S_i$ is a disc, so $S_i\to S_i/\Gamma_i$ is a universal covering, and $\Phi$ lifts to an isometry $\tilde\Phi\colon(S_2,\III)\to(S_1,\III)$ that is equivariant with respect to an isomorphism $\rho\colon\Gamma_2\to\Gamma_1$; $\tilde\Phi$ is $C^\infty$~\cite{MS39,CH70}. Put $\mathbb D:=S_2$, $h:=\III_{S_2}$, $f_2:=$ the inclusion and $f_1:=\tilde\Phi$. By Proposition~\ref{prop:cpadm}, $v_2=t_2$ and $v_1=t_1\circ\tilde\Phi$ are admissible solutions of~\eqref{eq:cpE} on $(\mathbb D,h)$, and both are $\Gamma_2$-invariant. They descend to the closed surface $S_2/\Gamma_2$, and Corollary~\ref{cor:cpclosed} gives $v_1=v_2$.

\emph{Conclusion.} Lemma~\ref{lem:cpreduce} gives $g\in\Isom(\Hy^3)$ with $g(P)=P$, $g(\Omega_2)=\Omega_1$ and $g\circ f_2=f_1$, that is, $g$ restricts to $\tilde\Phi$ on $S_2$. For $\gamma\in\Gamma_2$, the linear maps $g\gamma g^{-1}$ and $\rho(\gamma)$ agree on $S_1$. A subset of $\Hy^3$ that is not contained in a plane spans $\R^{3,1}$ linearly, and $S_1$ is strictly convex; hence $g\gamma g^{-1}=\rho(\gamma)$, and $g\Gamma_2g^{-1}=\Gamma_1$.
\end{proof}

\begin{proposition}\label{prop:cptrapcpt}
\begin{enumerate}[label=(\alph*)]
\item Let $(M,h)$ be a Riemannian surface and $v$ a positive admissible $C^2$ solution of~\eqref{eq:cpE}. If $K_h\le-\delta<0$ and $v$ attains its maximum, then $\max v\le b(\delta)$. If $K_h\ge-1/\eps$ and $v$ attains its minimum, then $\min v\ge a(\eps)$.
\item Let $h$ be a metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta<0$, and let $f$ be a normalized realization of $h$ such that $f(\mathbb D)$ is invariant under a group $\Gamma\subset\Isom(\Hy^3)$ preserving $P$ and $H^+$, with $f(\mathbb D)/\Gamma$ compact. Then, with $a=a(\eps)$ and $b=b(\delta)$,
\[
a\le v\le\ell\le b\qquad\text{and}\qquad|dv|_h^2\le\frac{\sinh^2b}{\sinh^2a}-1=\frac1{\eps\delta}-1\qquad\text{on }\mathbb D.
\]
In particular $N_a\subset\Omega\subset N_b$, the tangent planes of $f(\mathbb D)$ are at distance at least $a$ from $P$, and $f(\mathbb D)$ lies between $E_a$ and $E_b$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) At a maximum point, $dv=0$, $\mu=1$ and $\mathrm{Hess}_hv\le0$, so $0<\mathcal A[v]\le\coth v\,h$ and $1-K_h=\det_h\mathcal A[v]\le\coth^2v$; with $K_h\le-\delta$ this gives $\coth^2(\max v)\ge1+\delta=\coth^2b(\delta)$. At a minimum point, $\mathcal A[v]\ge\coth v\,h$, so $1-K_h\ge\coth^2v$, and $K_h\ge-1/\eps$ gives $\coth^2(\min v)\le1+1/\eps=\coth^2a(\eps)$.

(b) The group $\Gamma$ fixes $n$, so $v$ is $\Gamma$-invariant, and it descends to the compact space $f(\mathbb D)/\Gamma$; hence it attains its maximum and minimum, and~(a) and Proposition~\ref{prop:cpadm} give $a\le v\le b$. By Lemma~\ref{lem:cplambert}, $\ell\ge v$, and by Lemma~\ref{lem:cpnormal}(e), $\sup\ell=\sup v\le b$. Lemma~\ref{lem:cplambert} also gives $\cosh r=\sinh\ell/\sinh v\le\sinh b/\sinh a$ and $|dv|_h^2=\cosh^2r-1$, which is the gradient bound, and $\sinh^2b=1/\delta$, $\sinh^2a=\eps$. Finally $\Omega\subset N_b$ by Lemma~\ref{lem:cpnormal}(e), and $\Omega=\bigcap_xH_{y(\varphi(x),v(x))}\supset\bigcap_pH_{y(p,a)}=N_a$ by Lemma~\ref{lem:cpnormal}(d), Lemma~\ref{lem:cpslicing}(a),(c) and the surjectivity of $\varphi$.
\end{proof}

For closed quotients, the upper bound $\ell\le b(\delta)$ in~(b) is also the Fuchsian case of~\cite[Lemma~4.9(i)]{Sch26}, which bounds by $\mathrm{artanh}\sqrt{1+k}$ the distance to the pleated boundary of a hyperbolic end for good surfaces, in the sense of~\cite{Sch26}, of induced curvature at most $k\in(-1,0)$; for a Fuchsian end that boundary is the totally geodesic surface $P/\Gamma$, and $k=-\delta/(1+\delta)$ corresponds to $K_{\III}\le-\delta$ through $K_{\mathrm I}=-1+\det B$ and $K_{\III}=1-1/\det B$, giving $\mathrm{artanh}\sqrt{1+k}=b(\delta)$. A comparison with equidistant surfaces of a plane at a point of maximal distance, by the maximum principle, appears in the proof of~\cite[Lemme~2.2]{Schlenker98aif}, for embedded surfaces of constant induced curvature with an end bounded by a circle; that proof is credited there to a suggestion of Labourie.

\subsection{Trapping without invariance}\label{sec:cptrap}
We use the Hessian form of the Omori--Yau maximum principle.

\begin{theorem}[{Omori--Yau maximum principle for the Hessian~\cite{Omori67}, in the form stated in~\cite[(1.1)]{FB14}}]\label{thm:cpOY}
Let $(M,g)$ be a complete smooth Riemannian manifold whose sectional curvature is bounded below, and let $F\in C^2(M)$ with $F^*=\sup_MF<\infty$. Then there are points $x_k\in M$ with
\[
F(x_k)>F^*-1/k,\qquad|\nabla F(x_k)|_g<1/k,\qquad\mathrm{Hess}_gF(x_k)<(1/k)\,g.
\]
\end{theorem}

Weaker curvature hypotheses suffice~\cite{PRS05,AMR16}. We apply Theorem~\ref{thm:cpOY} on two different complete surfaces: on $(\mathbb D,h)$, for smooth complete $h$ with $K_h\ge-1/\eps$, and on the hyperbolic plane $(P,g_P)$.

\begin{proposition}\label{prop:cplower}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with $K_h\ge-1/\eps$, and let $v$ be a positive admissible $C^2$ solution of~\eqref{eq:cpE} on $(\mathbb D,h)$. Then $v\ge a(\eps)$. In particular, for every normalized realization $f$ of $h$, every tangent plane of $f(\mathbb D)$ is at distance at least $a(\eps)$ from $P$, and $f(\mathbb D)\cap\mathrm{int}\,N_{a(\eps)}=\emptyset$, that is, $d(\cdot,P)\ge a(\eps)$ on $f(\mathbb D)$.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:cpOY} to $F=-v\le0$: there are $x_k$ with $v(x_k)\to m:=\inf v\ge0$, $|dv(x_k)|<1/k$ and $\mathrm{Hess}_hv(x_k)>-h/k$. At $x_k$, $\mathcal A[v]\ge\coth v\,h+\mathrm{Hess}_hv>(\coth v-1/k)\,h$, and $\coth v-1/k>0$ for $k\ge2$, so
\[
\bigl(\coth v(x_k)-1/k\bigr)^2\le\det\nolimits_h\mathcal A[v]=(1-K_h)\,\mu\le(1+1/\eps)(1+k^{-2}).
\]
If $m=0$, the left side tends to infinity. Hence $m>0$ and $\coth^2m\le1+1/\eps$, that is $m\ge a(\eps)$. The geometric statements follow from $t\le d(\cdot,P)$ (Lemma~\ref{lem:cpnormal}(e)).
\end{proof}

\begin{proposition}\label{prop:cpupper}
Let $f$ be a normalized realization of a metric $h$ on $\mathbb D$ with $K_h\le-\delta<0$. Then, whether or not $h$ is complete, $\sup v\le b(\delta)$. Equivalently, $f(\mathbb D)\subset N_{b(\delta)}$: the surface lies between $P$ and $E_{b(\delta)}$.
\end{proposition}

\begin{proof}
Transport everything to $P$ by the foot-point diffeomorphism $\varphi$ (Lemma~\ref{lem:cpnormal}(c)). Then $v$, $u=\coth v$ and $w=\log\tanh(v/2)<0$ are $C^\infty$ functions on the complete hyperbolic plane $(P,g_P)$, and by Lemma~\ref{lem:cpfromP} and Proposition~\ref{prop:cpadm},
\[
\det\nolimits_{g_P}(u\,g_P-\mathrm{Hess}\,u)=(1-\tilde K)\,\bigl(1-|dw|_{g_P}^2\bigr)^2,\qquad u\,g_P-\mathrm{Hess}\,u>0,
\]
where $\tilde K=K_h\circ\varphi^{-1}\le-\delta$. Apply Theorem~\ref{thm:cpOY} on $(P,g_P)$ to $w$, which is bounded above by $0$: there are $x_k$ with $w(x_k)\to\sup w$, $|dw(x_k)|<1/k$ and $\mathrm{Hess}\,w(x_k)<g_P/k$. Since $w$ is an increasing function of $v$, $v(x_k)\to V:=\sup v\in(0,\infty]$. By~\eqref{eq:cpuw}, $0<u\,g_P-\mathrm{Hess}\,u\le(\coth v+1/(k\sinh v))\,g_P$ at $x_k$, and therefore
\[
(1+\delta)(1-k^{-2})^2\le\bigl(\coth v(x_k)+1/(k\sinh v(x_k))\bigr)^2.
\]
As $v(x_k)\to V>0$, the quantity $1/\sinh v(x_k)$ stays bounded, and letting $k\to\infty$ gives $1+\delta\le\coth^2V$, with $\coth\infty:=1$. Hence $V<\infty$ and $V\le b(\delta)$. The equivalence is Lemma~\ref{lem:cpnormal}(e).
\end{proof}

\begin{remark}\label{rem:cptwometrics}
On $(\mathbb D,h)$, Theorem~\ref{thm:cpOY} applied to a bounded function of $v$ makes $|dv|_h$ small only after multiplication by an unbounded weight, of the order of $\sinh v$ or $\sinh^2v$ depending on the function (for instance $w=\log\tanh(v/2)$ or $u=\coth v$). On $(P,g_P)$ the correct weight is built in: the quantity $|dv|_{g_P}^2/\sinh^2v=|dw|_{g_P}^2$, which controls $\mu$ by Lemma~\ref{lem:cpfromP}(i), is the squared gradient of $w$. Moreover $(P,g_P)$ is complete whatever $h$ is, because $\varphi$ is onto $P$; this is why Proposition~\ref{prop:cpupper} needs no completeness of $h$. Conversely, the lower bound needs $(\mathbb D,h)$: on $(P,g_P)$ the degeneration $v\to0$ is not controlled.
\end{remark}

\begin{corollary}\label{cor:cptrap}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta<0$, and let $f$ be a normalized realization of $h$. Then, with $a=a(\eps)$ and $b=b(\delta)$,
\[
a\le v\le\ell\le b,\qquad|dv|_h^2\le\frac1{\eps\delta}-1,\qquad N_a\subset\Omega\subset N_b.
\]
\end{corollary}

\begin{proof}
Propositions~\ref{prop:cplower} and~\ref{prop:cpupper} give $a\le v\le b$, and the rest follows exactly as in the proof of Proposition~\ref{prop:cptrapcpt}(b).
\end{proof}

\subsection{Uniqueness}\label{sec:cpuniq}

\begin{theorem}\label{thm:cpcomparison}
Let $h$ be a complete $C^\infty$ Riemannian metric on $\mathbb D$ with $K_h\ge-1/\eps$. Let $v_1,v_2\in C^2(\mathbb D)$ be positive admissible solutions of~\eqref{eq:cpE} with $\sup v_1<\infty$ and $\sup v_2<\infty$, with no further bound assumed on $|dv_i|_h$, on $\mathcal A[v_i]$, or on $v_i$ from below. Then $v_1=v_2$.
\end{theorem}

\begin{proof}
We show that $s:=\sup\psi\le0$ for $\psi=v_1-v_2$; then $\sup(-\psi)\le0$ by symmetry. Note that $\psi\le\sup v_1<\infty$. Suppose $s>0$, and let $x_k$ be the points given by Theorem~\ref{thm:cpOY} for $F=\psi$ on $(\mathbb D,h)$, with $k>2/s$. All quantities below are evaluated at $x_k$, and we write $a_k=|d\psi|_h(x_k)<1/k$, $\bar g_i=h+dv_i\otimes dv_i$, $\mu_i=1+|dv_i|_h^2$ and $\mathcal A_i=\mathcal A[v_i]$.

\emph{The gap.} Since $\psi(x_k)>s-1/k>s/2$, we have $v_1>s/2$ and $v_2<v_1-s/2$, and $v_1\le b_1:=\sup v_1$. The function $x\mapsto\coth(x-s/2)-\coth x$ is decreasing on $(s/2,\infty)$, and $\coth$ is decreasing; hence
\[
\coth v_2-\coth v_1>\coth(v_1-s/2)-\coth v_1\ge\coth(b_1-s/2)-\coth b_1=:2c_0>0,
\]
where $c_0$ does not depend on $k$.

\emph{The gradient error.} Put $\mathcal E=\bar g_1-\bar g_2=d\psi\otimes d\psi+d\psi\otimes dv_2+dv_2\otimes d\psi$. First, $d\psi\otimes d\psi\le a_k^2h\le a_k^2\bar g_2$. Second, for $a_k>0$, the inequality $\alpha\beta^T+\beta\alpha^T\le\eta\,\alpha\alpha^T+\eta^{-1}\beta\beta^T$ with $\alpha=d\psi$, $\beta=dv_2$ and $\eta=1/a_k$ gives
\[
d\psi\otimes dv_2+dv_2\otimes d\psi\le a_k^{-1}\,d\psi\otimes d\psi+a_k\,dv_2\otimes dv_2\le a_kh+a_k\,dv_2\otimes dv_2=a_k\bar g_2,
\]
and for $a_k=0$ the left side vanishes. Hence $\mathcal E\le(a_k^2+a_k)\,\bar g_2$. Moreover $\mathrm{Hess}_h\psi<h/k\le\bar g_2/k$ and $0<\coth v_1<\coth(s/2)$.

\emph{The contradiction.} Consequently
\begin{align*}
\mathcal A_1-\mathcal A_2&=(\coth v_1-\coth v_2)\,\bar g_2+\coth v_1\,\mathcal E+\mathrm{Hess}_h\psi\\
&\le\bigl(-2c_0+\coth(s/2)(a_k^2+a_k)+1/k\bigr)\,\bar g_2\le-c_0\,\bar g_2
\end{align*}
for all large $k$. Let $0<\lambda_1\le\lambda_2$ be the $\bar g_2$-eigenvalues of $\mathcal A_2$. From $0<\mathcal A_1\le\mathcal A_2-c_0\bar g_2$ we get $\lambda_1>c_0$ and
\[
\det\nolimits_{\bar g_2}\mathcal A_1\le(\lambda_1-c_0)(\lambda_2-c_0)\le\lambda_1\lambda_2\,(1-c_0/\lambda_1).
\]
By~\eqref{eq:cpE}, $\lambda_1\lambda_2=\det_{\bar g_2}\mathcal A_2=\det_h\mathcal A_2/\det_h\bar g_2=(1-K_h)\mu_2/\mu_2=1-K_h\le1+1/\eps$; in particular $1-K_h>0$ and $\lambda_1\le(1+1/\eps)^{1/2}$. With $\theta=c_0(1+1/\eps)^{-1/2}>0$ we obtain
\[
(1-K_h)\,\mu_1=\det\nolimits_h\mathcal A_1=\mu_2\det\nolimits_{\bar g_2}\mathcal A_1\le(1-\theta)(1-K_h)\,\mu_2,
\]
so $\mu_1/\mu_2\le1-\theta$ for all large $k$. On the other hand $|\mu_1-\mu_2|=\bigl||dv_1|^2-|dv_2|^2\bigr|\le a_k(a_k+2|dv_2|)$, and since $\mu_2\ge1$ and $2|dv_2|\le1+|dv_2|^2=\mu_2$, we get $|\mu_1/\mu_2-1|\le a_k^2+a_k\to0$. This is a contradiction.
\end{proof}

\begin{proposition}\label{prop:cpuniqA}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta<0$. Then any two realizations of $h$ are congruent.
\end{proposition}

\begin{proof}
Normalize both realizations (\S\ref{sec:cpnormal}). By Proposition~\ref{prop:cpadm} their support functions $v_1,v_2$ are positive admissible solutions of~\eqref{eq:cpE} on $(\mathbb D,h)$, and by Proposition~\ref{prop:cpupper}, $\sup v_i\le b(\delta)<\infty$. Theorem~\ref{thm:cpcomparison} gives $v_1=v_2$, and Lemma~\ref{lem:cpreduce} gives the congruence.
\end{proof}

\begin{theorem}\label{thm:cpD}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with $K_h\ge-1/\eps$ for some $\eps>0$. Let $f_1,f_2$ be realizations of $h$ such that each $f_i(\mathbb D)$ lies within bounded distance of the plane bounded by its ideal circle. Then $f_1$ and $f_2$ are congruent.
\end{theorem}

\begin{proof}
After normalization, the distance to $P$ is bounded on $f_i(\mathbb D)$, so $\sup v_i<\infty$ by Lemma~\ref{lem:cpnormal}(e). The conclusion follows from Theorem~\ref{thm:cpcomparison} and Lemma~\ref{lem:cpreduce}.
\end{proof}

Every realization has $K_h=1-1/\det B<1$, so the lower bound $K_h\ge-1/\eps$ is the only curvature assumption in Theorem~\ref{thm:cpD}.

\begin{proposition}\label{prop:cpdeep}
Let $f$ be a normalized realization of a metric $h$ on $\mathbb D$, not necessarily complete, and suppose that $\sup v=\infty$. Then there are points $z_k\in\mathbb D$, leaving every compact subset of $\mathbb D$, with $v(z_k)\to\infty$ and $\liminf_kK_h(z_k)\ge0$. Consequently $\sup v<\infty$ whenever $\limsup_{z\to\infty}K_h(z)<0$.
\end{proposition}

\begin{proof}
Let $x_k\in P$ be the points used in the proof of Proposition~\ref{prop:cpupper}. The inequality obtained there, before the hypothesis on $K_h$ is used, reads
\[
\bigl(1-\tilde K(x_k)\bigr)(1-k^{-2})^2\le\bigl(\coth v(x_k)+1/(k\sinh v(x_k))\bigr)^2,
\]
and its right side tends to $1$, since $v(x_k)\to\sup v=\infty$. Hence $\limsup_k(1-\tilde K(x_k))\le1$. Put $z_k=\varphi^{-1}(x_k)$. Then $v(z_k)\to\infty$, and since $v$ is bounded on compact subsets of $\mathbb D$, the $z_k$ leave every compact set.
\end{proof}

\begin{theorem}\label{thm:cpC}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with $K_h\ge-1/\eps$ for some $\eps>0$ and $\limsup_{z\to\infty}K_h(z)<0$, that is, $K_h\le-\delta<0$ outside a compact subset of $\mathbb D$. Then any two realizations of $h$ are congruent.
\end{theorem}

In Theorem~\ref{thm:cpC} the curvature may be positive on a compact set, where $h$ may have closed geodesics.

\begin{proof}
For normalized realizations, Proposition~\ref{prop:cpdeep} gives $\sup v_i<\infty$, and we conclude by Theorem~\ref{thm:cpcomparison} and Lemma~\ref{lem:cpreduce}.
\end{proof}

\begin{remark}\label{rem:cpscope}
(1) The competitors in Theorem~12(ii), Theorem~13 and Theorems~\ref{thm:cpC} and~\ref{thm:cpD} are realizations: $C^\infty$ strictly convex embedded surfaces that bound closed convex sets and have a round circle at infinity. By Remark~\ref{rem:cpscope1}(3), bounding a convex set may be replaced by proper embeddedness. Convex sets whose boundary is not assumed smooth, with dual metric isometric to $h$, are not treated here (see Section~\ref{sec:remarks}).
(2) The congruence may reverse orientation, since the isometry $\alpha$ of $P$ in Lemma~\ref{lem:cpreduce} may.
(3) In Theorem~\ref{thm:cpcomparison}, completeness of $h$ and the bound $K_h\ge-1/\eps$ are used for Theorem~\ref{thm:cpOY} on $(\mathbb D,h)$ and for the bound $\lambda_1\le(1+1/\eps)^{1/2}$; the bound $\sup v_1<\infty$ is used, and needed, to make $c_0$ positive. Theorem~\ref{thm:cpcomparison} is stated for $C^\infty$ metrics $h$ because Theorem~\ref{thm:cpOY} is stated for smooth metrics; all its applications have $C^\infty$ data.
\end{remark}

\subsection{Fuchsian approximation with pinched negative curvature}\label{sec:cpapprox}
Throughout this subsection $\mathbb D$ is the unit disc with the Poincar\'e metric $h_0$ and its Laplacian $\Delta_0=\mathrm{tr}_{h_0}\mathrm{Hess}_{h_0}$. For a conformal metric $e^{2w}h_0$,
\begin{equation}\label{eq:cpconfK}
K_{e^{2w}h_0}=-e^{-2w}(1+\Delta_0w).
\end{equation}
Decreasing $\eps$ or $\delta$ weakens the hypothesis $-1/\eps\le K\le-\delta$, so in this subsection and in~\S\S\ref{sec:cpcompact}--\ref{sec:cpexist} we assume $\eps,\delta\le1$ where convenient.

\begin{lemma}\label{lem:cpschwarz}
Let $h=e^{2u}h_0$ be a conformal metric on $\mathbb D$.
\begin{enumerate}[label=(\alph*)]
\item If $K_h\le-\delta$, then $u\le\frac12\log(1/\delta)$.
\item If $h$ is complete and $K_h\ge-1/\eps$, then $u\ge\frac12\log\eps$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The metric $\delta h$ has curvature at most $-1$, so $\delta h\le h_0$ by the Ahlfors--Schwarz lemma~\cite{Ahlfors38}, which holds for incomplete metrics as well. (b) Yau's Schwarz lemma~\cite{Yau78}, applied to the identity map from the complete surface $(\mathbb D,h)$, of curvature at least $-1/\eps$, to $(\mathbb D,h_0)$, of curvature $-1$, gives $h_0\le\eps^{-1}h$.
\end{proof}

\begin{lemma}\label{lem:cpconf}
\begin{enumerate}[label=(\alph*)]
\item A simply connected Riemannian surface $(M,h)$ with $K_h\le-\delta<0$ is conformally equivalent to $\mathbb D$.
\item If $h=e^{2u}h_0$ is complete with $-1/\eps\le K_h\le-\delta$ and $\eps,\delta\le1$, then $|u|\le C_0:=\frac12\log(1/\min(\eps,\delta))$, $|\Delta_0u|\le C_2':=1+e^{2C_0}/\eps$, and $|du|_{h_0}\le C_1'$, where $C_1'$ depends only on $\eps$ and $\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the Gauss--Bonnet theorem $M$ is not a sphere, so by uniformization it is conformal to $\C$ or to $\mathbb D$. Suppose that $M=(\C,e^{2u}|dz|^2)$. For every $R>0$, Lemma~\ref{lem:cpschwarz}(a), applied on the disc $\{|z|<R\}$ with its Poincar\'e metric $4R^2|dz|^2/(R^2-|z|^2)^2$, gives $\delta e^{2u(z)}\le4R^2/(R^2-|z|^2)^2$, and the right side tends to $0$ as $R\to\infty$; this is absurd.

(b) The bound on $u$ follows from Lemma~\ref{lem:cpschwarz}, and the bound on $\Delta_0u$ from $\Delta_0u=-1-K_he^{2u}$, which is~\eqref{eq:cpconfK}, and $|K_h|\le1/\eps$. For the gradient, fix $z_0\in\mathbb D$ and a M\"obius isometry $m$ of $h_0$ with $m(0)=z_0$. The function $\tilde u=u\circ m$ satisfies the same bounds as $u$. On the Euclidean disc $\{|z|<\frac12\}$, $\Delta_E\tilde u=4(1-|z|^2)^{-2}\Delta_0\tilde u$ is bounded by $64C_2'/9$, so the interior gradient estimate for Poisson's equation~\cite[Theorem~3.9]{GT} gives $|D_E\tilde u(0)|\le C(C_0,C_2')$. Hence $|du|_{h_0}(z_0)=|d\tilde u|_{h_0}(0)=\frac12|D_E\tilde u(0)|\le C_1'$.
\end{proof}

\begin{lemma}\label{lem:cpstep}
Fix once and for all a smooth nondecreasing function $\chi\colon\R\to[0,1]$ with $\chi=0$ on $(-\infty,0]$ and $\chi=1$ on $[1,\infty)$. Let $c_0<c_1$ and $R\ge1$, put $L=\max(1,(2(c_1-c_0)\|\chi''\|_\infty)^{1/2})$ and $r=d_{h_0}(0,\cdot)$, and let $\varsigma=c_0+(c_1-c_0)\,\chi((r-R)/L)$. Then $\varsigma$ is smooth, $\varsigma=c_0$ on $B_{h_0}(0,R)$ and $\varsigma=c_1$ outside $B_{h_0}(0,R+L)$, and
\[
-\tfrac12\le\Delta_0\varsigma\le C_\varsigma,\qquad|d\varsigma|_{h_0}\le C_\varsigma,\qquad K_{e^{2\varsigma}h_0}\le-\tfrac12e^{-2c_1},
\]
where $C_\varsigma$ depends only on $c_1-c_0$ and $\chi$.
\end{lemma}

\begin{proof}
The function $\varsigma$ is constant near the origin, hence smooth. On radial functions $\Delta_0=\partial_r^2+\coth r\,\partial_r$, and $\varsigma'\ge0$ is supported in $\{r\ge R\}\subset\{r\ge1\}$. Hence $\Delta_0\varsigma\ge\varsigma''\ge-(c_1-c_0)\|\chi''\|_\infty/L^2\ge-\frac12$, and $\Delta_0\varsigma\le\frac12+\coth(1)(c_1-c_0)\|\chi'\|_\infty/L$; also $|d\varsigma|_{h_0}=|\varsigma'|\le(c_1-c_0)\|\chi'\|_\infty$. By~\eqref{eq:cpconfK}, $K=-e^{-2\varsigma}(1+\Delta_0\varsigma)\le-\frac12e^{-2\varsigma}\le-\frac12e^{-2c_1}$.
\end{proof}

\begin{lemma}\label{lem:cpregmax}
Fix a smooth even convex function $\beta\colon\R\to\R$ with $\beta(t)=|t|$ for $|t|\ge1$, $|t|\le\beta(t)\le|t|+1$, $|\beta'|\le1$ and $0\le\beta''\le C_\beta$; for instance $\beta=|\cdot|*\rho$ with $\rho$ an even mollifier supported in $[-1,1]$. For $\eta>0$ put $\mathcal M(s_1,s_2)=(s_1+s_2)/2+(\eta/2)\,\beta((s_1-s_2)/\eta)$. Then $\mathcal M$ is smooth; $\mathcal M(s_1,s_2)=\max(s_1,s_2)$ if $|s_1-s_2|\ge\eta$; $\max(s_1,s_2)\le\mathcal M\le\max(s_1,s_2)+\eta/2$; the partial derivatives satisfy $\mathcal M_1,\mathcal M_2\in[0,1]$ and $\mathcal M_1+\mathcal M_2=1$; and for smooth functions $u_1,u_2$ the function $w=\mathcal M(u_1,u_2)$ satisfies
\begin{equation}\label{eq:cpregmax}
\mathrm{Hess}\,w=\mathcal M_1\,\mathrm{Hess}\,u_1+\mathcal M_2\,\mathrm{Hess}\,u_2+\frac{\beta''((u_1-u_2)/\eta)}{2\eta}\,(du_1-du_2)\otimes(du_1-du_2).
\end{equation}
\end{lemma}

\begin{proof}
This is a direct computation, using $\mathcal M_1=\frac12+\frac12\beta'$ and $\mathcal M_{11}=\mathcal M_{22}=-\mathcal M_{12}=\beta''/(2\eta)\ge0$.
\end{proof}

\begin{proposition}\label{prop:cpapprox}
Let $h=e^{2u}h_0$ be a complete metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta$, where $\eps,\delta\le1$. There are constants $\eps',\delta'\in(0,1]$ and $L_0>0$, depending only on $\eps$ and $\delta$, with the following property. Let $R\ge1$, and let $\Gamma\subset\Isom^+(\mathbb D,h_0)$ be a torsion-free cocompact Fuchsian group with $d_{h_0}(0,\gamma0)>2(R+L_0)$ for all $\gamma\ne1$. Then there is a smooth $\Gamma$-invariant function $W$ on $\mathbb D$ with $W=u$ on $B_{h_0}(0,R)$ such that $h_\Gamma=e^{2W}h_0$ satisfies
\[
-1/\eps'\le K_{h_\Gamma}\le-\delta'.
\]
\end{proposition}

\begin{proof}
Let $C_0,C_1',C_2'$ be as in Lemma~\ref{lem:cpconf}(b), put $c_0=-C_0-1$, $c_1=C_0+1$ and $\eta=\frac12$, and let $L_0$ be the constant $L$ of Lemma~\ref{lem:cpstep} for these values. Let $\varsigma$ be the radial step of Lemma~\ref{lem:cpstep} with the given $R$, and put $w=\mathcal M(u,\varsigma)$. On $B_{h_0}(0,R)$ we have $\varsigma=c_0\le u-1$, so $w=u$; outside $B_{h_0}(0,R+L_0)$ we have $\varsigma=c_1\ge u+1$, so $w=c_1$.

\emph{Upper curvature bound.} Put $\delta_1=\frac12e^{-2c_1}$, $\delta_2=\min(\delta,\delta_1)$ and $F(s)=\delta_2e^{2s}-1$, an increasing function. By~\eqref{eq:cpconfK} and the hypothesis on $h$, $\Delta_0u=-1-K_he^{2u}\ge F(u)$; by Lemma~\ref{lem:cpstep}, $\Delta_0\varsigma\ge-\frac12\ge F(\varsigma)$, because $\delta_2e^{2\varsigma}\le\delta_1e^{2c_1}=\frac12$. The last term of~\eqref{eq:cpregmax} is nonnegative, so $\Delta_0w\ge\mathcal M_1F(u)+\mathcal M_2F(\varsigma)\ge F(\min(u,\varsigma))$. Where $|u-\varsigma|\ge\eta$, the function $w=\max(u,\varsigma)$ carries the full weight, $\mathcal M_1$ or $\mathcal M_2$ being $1$, so $\Delta_0w\ge F(w)$. Where $|u-\varsigma|<\eta$, $\min(u,\varsigma)\ge\max(u,\varsigma)-\eta\ge w-3\eta/2$, so $\Delta_0w\ge\delta_2e^{-3\eta}e^{2w}-1$. By~\eqref{eq:cpconfK}, $K_{e^{2w}h_0}\le-\delta'$ on $\mathbb D$ with $\delta'=\delta_2e^{-3\eta}=\delta_2e^{-3/2}$.

\emph{Lower curvature bound.} By~\eqref{eq:cpregmax}, Lemma~\ref{lem:cpconf}(b) and Lemma~\ref{lem:cpstep},
\[
\Delta_0w\le\max(C_2',C_\varsigma)+\frac{C_\beta}{2\eta}\,(C_1'+C_\varsigma)^2=:C_3.
\]
Also $w\ge u\ge-C_0$, so $K_{e^{2w}h_0}\ge-e^{2C_0}(1+C_3)=:-1/\eps'$ on $\mathbb D$. Clearly $\eps',\delta'\le1$, and they depend only on $\eps$ and $\delta$, the functions $\chi$ and $\beta$ being fixed.

\emph{Periodization.} By discreteness, $m:=\min_{\gamma\ne1}d_{h_0}(0,\gamma0)$ is attained, and $m>2(R+L_0)$; put $\zeta=(m-2(R+L_0))/2>0$. Then the balls $\gamma B_{h_0}(0,R+L_0+\zeta)$, $\gamma\in\Gamma$, are pairwise disjoint. Define $W=w\circ\gamma^{-1}$ on $\gamma B_{h_0}(0,R+L_0+\zeta)$, and $W=c_1$ elsewhere. The two definitions agree, with value $c_1$, on the intersection of the open sets $\bigcup_\gamma\gamma B_{h_0}(0,R+L_0+\zeta)$ and $\mathbb D\setminus\bigcup_\gamma\gamma\bar B_{h_0}(0,R+L_0)$, which cover $\mathbb D$; the second set is open because the family of balls is locally finite. So $W$ is smooth and $\Gamma$-invariant, $W=u$ on $B_{h_0}(0,R)$, and $h_\Gamma=e^{2W}h_0$ is $\Gamma$-invariant, since $\Gamma$ acts by isometries of $h_0$. Locally $h_\Gamma$ is the pull-back of $e^{2w}h_0$ by an isometry of $h_0$, so it satisfies the curvature bounds.
\end{proof}

\begin{lemma}\label{lem:cpgroups}
For every $\tau>0$ there is a torsion-free cocompact Fuchsian group $\Gamma\subset\Isom^+(\mathbb D,h_0)$ with $d_{h_0}(0,\gamma0)>\tau$ for all $\gamma\ne1$.
\end{lemma}

\begin{proof}
Fix a torsion-free cocompact Fuchsian group $\Gamma_0$. By discreteness, the set $\mathcal F=\{\gamma\in\Gamma_0\setminus\{1\}:d_{h_0}(0,\gamma0)\le\tau\}$ is finite. Surface groups are residually finite~\cite{Hempel72}, so some normal subgroup $\Gamma$ of finite index in $\Gamma_0$ meets no element of $\mathcal F$.
\end{proof}

\begin{remark}\label{rem:cpCS}
For complete metrics with $h\le Ch_0$ and $K_h\in[-1/\eps,0]$, an approximation by Fuchsian metrics with curvature in $[-1/\eps',0]$ that agree with $h$ on large balls is given in~\cite[Proposition~5.11]{CS25}. Proposition~\ref{prop:cpapprox} keeps the upper bound $K\le-\delta'<0$, which the trapping of~\S\ref{sec:cpcomp} requires, and assumes only the curvature bounds; the bound $h\le\delta^{-1}h_0$ holds automatically by Lemma~\ref{lem:cpschwarz}(a). The lower curvature bound comes from smoothing the maximum at a scale fixed with respect to $h_0$ (Lemma~\ref{lem:cpregmax}), where the crease term of~\eqref{eq:cpregmax} is controlled by the gradient bound of Lemma~\ref{lem:cpconf}(b).
\end{remark}

\subsection{Fuchsian realizations and compactness}\label{sec:cpcompact}

\begin{proposition}\label{prop:cpfuchs}
Let $\Gamma\subset\Isom^+(\mathbb D,h_0)$ be torsion-free and cocompact, and let $h_\Gamma$ be a $\Gamma$-invariant Riemannian metric on $\mathbb D$ with $K_{h_\Gamma}<1$ whose closed geodesics all have length greater than $2\pi$; for instance, $K_{h_\Gamma}<0$. Then there are a group $\Gamma'\subset\Isom(\Hy^3)$ preserving $P$ and $H^+$ and acting cocompactly on $P$, an isomorphism $\iota\colon\Gamma\to\Gamma'$, and an $\iota$-equivariant normalized realization $f$ of $h_\Gamma$ whose convex set $\Omega$ is $\Gamma'$-invariant and contains $\bar H^+$. Its support function $v$ is $\Gamma$-invariant, and $0<\min v\le\max v<\infty$.
\end{proposition}

\begin{proof}
The surface $S_c=\mathbb D/\Gamma$ is closed and orientable, of genus at least two, and $h_\Gamma$ induces on it a $C^\infty$ metric $d$ with $K_d<1$; in particular $d$ has curvature at most $1$ in the sense of Alexandrov. The contractible closed geodesics of $d$ lift to closed geodesics of $(\mathbb D,h_\Gamma)$, so they are longer than $2\pi$; if $K_{h_\Gamma}<0$, the complete simply connected surface $(\mathbb D,h_\Gamma)$ has no closed geodesics at all, by the Cartan--Hadamard theorem. By~\cite[Theorem~9.1]{PaperH} there are a cocompact Fuchsian group $\Gamma_1\subset\Isom(\Hy^3)$ preserving a plane $P_1$ and a $\Gamma_1$-invariant closed convex set $K$ containing $P_1$ and one of its closed half-spaces, such that the boundary component $\partial^+K$ on the other side of $P_1$ lies at distance between $\eps_1>0$ and $H_1<\infty$ from $P_1$, and the dual metric of $\partial^+K$ modulo $\Gamma_1$ is isometric to $(S_c,d)$. After conjugation by an isometry of $\Hy^3$ we may assume that $P_1=P$ and that the closed half-space contained in $K$ is $\bar H^+$; the reflection in $P$ commutes with every isometry preserving $P$ and $H^+$, so this normalization does not affect the conclusions. An element of $\Gamma_1$ mapping $\bar H^+$ to $\bar H^-$ would force $K\supseteq\bar H^+\cup\bar H^-=\Hy^3$; so $\Gamma':=\Gamma_1$ preserves $P$ and $H^+$, and it fixes $n$. Since $\partial^+K$ lies at positive distance from $P$, \cite[Lemma~9.2(d)]{PaperH} shows that $\partial K$ does not meet $P$, so $\partial K=\partial^+K\subset H^-$. Hence $K\supset N_{\eps_1}(P)$, as $K$ is closed: a point of $H^-$ at distance less than $\eps_1$ from $P$ outside $K$ would put a point of $\partial K$ on the segment from its foot on $P$. So~\cite[Lemma~9.2]{PaperH} applies to $K$. The group $\Gamma'$ acts freely on $\partial^+K$, because the quotient is the smooth closed surface $(S_c,d)$.

By Theorem~2(b), $\partial^+K$ is a $C^\infty$ surface with positive definite second fundamental form, and every isometry from its dual metric onto $(S_c,d)$, composed with the Gauss map, is a $C^\infty$ isometry; so there is a $C^\infty$ isometry $\Psi$ from $(\partial^+K,\III)/\Gamma'$ onto $(S_c,d)$. By~\cite[Lemma~9.2(a)]{PaperH}, the dual surface of $\partial^+K$ is the graph over $P$ of the support function $s_K$ relative to $P$, with $\eps_1\le s_K\le H_1$. The Gauss map of the strictly convex surface $\partial^+K$ is a diffeomorphism onto its dual surface: it is a local diffeomorphism, and it is injective because two points with the same supporting plane would span a segment of $\partial^+K$, on which $\II$ would vanish. Hence $\partial^+K$ is homeomorphic to $P$, and $\partial^+K\to\partial^+K/\Gamma'$ is a universal covering, as is $\mathbb D\to S_c$. So $\Psi^{-1}$ lifts to a $C^\infty$ isometry $f\colon(\mathbb D,h_\Gamma)\to(\partial^+K,\III)$, a diffeomorphism that is equivariant with respect to an isomorphism $\iota\colon\Gamma\to\Gamma'$.

Put $\Omega=K$. Since the planes $y(p,s_K(p))$, $p\in P$, support $\Omega$, Lemma~\ref{lem:cpslicing} gives $\Omega\subset\bigcap_pH_{y(p,H_1)}=N_{H_1}$. For $p\in P$ the ray $\gamma_p([0,\infty))$ starts in $\Omega$ and leaves it by time $H_1$, at a point of $\partial\Omega$ within distance $H_1$ of $p$; and $\partial\Omega$ lies within distance $H_1$ of $P$. Hence $\partial_\infty f(\mathbb D)=C$, and $f$ is a realization of $h_\Gamma$. As $\Omega\supseteq\bar H^+$, Lemma~\ref{lem:cpnormal} holds with the given $n$, so $f$ is normalized. Finally $v(\gamma x)=t(\iota(\gamma)f(x))=t(f(x))$ because $\Gamma'$ fixes $n$, so $v$ descends to the compact surface $S_c$ and attains a positive minimum and a finite maximum.
\end{proof}

The compactness theorem we use is the following.

\begin{theorem}[{\cite[Th\'eor\`eme~5.5]{Schlenker96}}]\label{thm:cpsch96}
Let $X$ be a simply connected Lorentzian $3$-manifold of constant curvature $K_X$, for instance $\dS^3$. Let $F_n\colon O\to X$ be spacelike immersions of a disc $O$ that are uniformly elliptic, that is, the curvatures of the induced metrics satisfy $K\le K_X-\eps_0$ for some $\eps_0>0$ independent of $n$ (for $X=\dS^3$ this means $\det B_n\ge\eps_0$ for the shape operators $B_n$). Assume that the induced metrics $F_n^*g_X$ converge in $C^\infty$ to a metric $g_\infty$, and that the integrals $\int_OH_n\,dA_n$ of the mean curvatures are bounded above independently of $n$. Let $x_n\in O$ be points such that $(x_n)$ and the $1$-jets $j^1F_n(x_n)$ converge. Then a subsequence of $(F_n)$ converges in $C^\infty$, on compact subsets of $O$, to an isometric immersion of $(O,g_\infty)$.
\end{theorem}

In~\cite{Schlenker96} the $1$-jet $j^1F_n(x_n)$ is a point of the bundle of linear isometries from $TO$ to $TX$~\cite[D\'efinition~4.1]{Schlenker96}, uniform ellipticity is expressed through the extrinsic curvature $k=(K_X-K)^{1/2}\ge k_0>0$, and the proof proceeds by exhausting $O$ by compact sets containing $\lim x_n$.

\begin{lemma}\label{lem:cpmean}
Let $f$ be a normalized realization of a metric $h$ on $\mathbb D$ with $a\le v\le b$ and $|dv|_h\le C_1$ on $\mathbb D$. Then for every relatively compact domain $V\subset\mathbb D$ with smooth boundary, the mean curvature $\hat H=\frac12\mathrm{tr}_h\II_{\hat f}$ of the polar map satisfies
\[
\int_V\hat H\,dA_h\le\tfrac12\coth(a)\,(2+C_1^2)\,\mathrm{Area}_h(V)+\tfrac12C_1\,\mathrm{Length}_h(\partial V).
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:cpadm}, $\mathrm{tr}_h\II_{\hat f}=\mu^{-1/2}\mathrm{tr}_h\mathcal A[v]\le\mathrm{tr}_h\mathcal A[v]$, since $\mathrm{tr}_h\mathcal A[v]>0$, and $\mathrm{tr}_h\mathcal A[v]=\coth v\,(2+|dv|_h^2)+\Delta_hv\le\coth a\,(2+C_1^2)+\Delta_hv$. By the divergence theorem, $\int_V\Delta_hv\,dA_h=\int_{\partial V}\partial_Nv\,ds\le C_1\,\mathrm{Length}_h(\partial V)$.
\end{proof}

\begin{lemma}\label{lem:cpjets}
Let $h$ be a complete metric on $\mathbb D$ and $x_0\in\mathbb D$. Let $h_n$ be complete metrics on $\mathbb D$ with $h_n=h$ on $B_h(x_0,R_n)$, where $R_n\to\infty$, and let $f_n$ be normalized realizations of $h_n$ with
\[
a\le v_n\le b,\qquad\ell_n\le b,\qquad|dv_n|_{h_n}\le C_1:=\bigl(\sinh^2b/\sinh^2a-1\bigr)^{1/2},
\]
where $0<a\le b$ do not depend on $n$. After composing each $f_n$ with an element of $\Stab(P,H^+)\cong\Isom(P,g_P)$, assume that $\varphi_n(x_0)=p_*$ for a fixed $p_*\in P$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\hat f_n(x_0)=y(p_*,v_n(x_0))$ lies in the compact set $y(\{p_*\}\times[a,b])$;
\item the $1$-jets $(x_0,\hat f_n(x_0),d\hat f_n(x_0))$ lie in a compact set;
\item $h_n/\sinh^2b\le\varphi_n^*g_P\le(1+C_1^2)\,h_n/\sinh^2a$ on $\mathbb D$; hence $d_{h_n}/\sinh b\le d_P(\varphi_n(\cdot),\varphi_n(\cdot))\le(1+C_1^2)^{1/2}d_{h_n}/\sinh a$ on $\mathbb D\times\mathbb D$, and $d_{h_n}=d_h$ on $B_h(x_0,R_n/3)\times B_h(x_0,R_n/3)$. The functions $v_n$ are $C_1$-Lipschitz with values in $[a,b]$, and $(\hat f_n)$ is precompact in $C^0$ on compact subsets of $\mathbb D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is immediate. (b) By Lemma~\ref{lem:cppolar}, for $n$ large $d\hat f_n(x_0)$ is a linear isometry from $(T_{x_0}\mathbb D,h(x_0))$ onto the spacelike plane orthogonal to $\hat f_n(x_0)$ and $f_n(x_0)$. By Lemma~\ref{lem:cplambert}, $f_n(x_0)$ lies in the plane $\hat f_n(x_0)^\perp$ at distance $r\le\mathrm{arcosh}(\sinh b/\sinh a)$ from $q(p_*,v_n(x_0))$. So the pairs $(\hat f_n(x_0),f_n(x_0))$ range over a compact subset of $\dS^3\times\Hy^3$, and the isometries onto the orthogonal plane, which depends continuously on the pair, range over a compact set. (c) The pointwise bounds follow from~\eqref{eq:cpfoot2}, $\varphi_n^*g_P=(h_n+dv_n\otimes dv_n)/\sinh^2v_n$. Since $\varphi_n$ is a diffeomorphism onto $P$, the distance of $\varphi_n^*g_P$ is $d_P(\varphi_n(\cdot),\varphi_n(\cdot))$, and integrating the pointwise bounds along curves gives the bi-Lipschitz bounds. For $x,y\in B_h(x_0,R_n/3)$, a minimizing $h$-geodesic from $x$ to $y$ stays in $B_h(x_0,R_n)$, and a curve from $x$ to $y$ leaving $B_h(x_0,R_n)$ has $h_n$-length at least $4R_n/3>d_h(x,y)$; so $d_{h_n}(x,y)=d_h(x,y)$. The last statement follows from the Arzel\`a--Ascoli theorem, since $\hat f_n=y(\varphi_n,v_n)$ and $\varphi_n(x_0)=p_*$.
\end{proof}

\begin{proposition}\label{prop:cpsubconv}
In the situation of Lemma~\ref{lem:cpjets}, assume moreover that $1-K_h\ge\kappa_0$ on $\mathbb D$ for a constant $\kappa_0>0$. Then a subsequence of $(\hat f_n)$ converges in $C^\infty$ on compact subsets of $\mathbb D$ to a $C^\infty$ spacelike isometric immersion $\hat f_\infty\colon(\mathbb D,h)\to\dS^3$, whose shape operator $\hat B_\infty$ with respect to the future unit normal is positive definite, with $\det\hat B_\infty=1-K_h\ge\kappa_0$.
\end{proposition}

\begin{proof}
Fix closed discs $O_1\subset O_2\subset\cdots$ with smooth boundaries, containing $x_0$ and exhausting $\mathbb D$, with $O_j$ contained in the interior of $O_{j+1}$; for instance $h_0$-discs about $x_0$. Fix $j$. Since $O_{j+1}$ is compact and $R_n\to\infty$, we have $h_n=h$ on $O_{j+1}$ for $n\ge N(j)$. On the open disc $\mathrm{int}\,O_{j+1}$ the $\hat f_n$ are spacelike immersions with induced metric $h$, independent of $n$. They are uniformly elliptic: by Lemma~\ref{lem:cppolar} their shape operators are $\hat B_n=B_n^{-1}$, where $B_n$ is the shape operator of $f_n$, and $\det\hat B_n=1/\det B_n=1-K_h\ge\kappa_0$. The integrals of their mean curvatures over $O_{j+1}$ are bounded independently of $n$ by Lemma~\ref{lem:cpmean}, and by Lemma~\ref{lem:cpjets}(b) their $1$-jets at $x_0$ converge after passing to a subsequence. Theorem~\ref{thm:cpsch96}, with $x_n=x_0$, gives a subsequence converging in $C^\infty$ on compact subsets of $\mathrm{int}\,O_{j+1}$, in particular on $O_j$. A diagonal extraction over $j$ gives $C^\infty$ convergence on compact subsets of $\mathbb D$ to an isometric immersion $\hat f_\infty$ of $(\mathbb D,h)$. Finally $\hat B_n\to\hat B_\infty$, where $\hat B_n>0$ and $\det\hat B_n=1-K_h\ge\kappa_0$; so $\hat B_\infty\ge0$ and $\det\hat B_\infty\ge\kappa_0$, whence $\hat B_\infty>0$.
\end{proof}

The proof avoids geodesic balls, so Proposition~\ref{prop:cpsubconv} applies also when $(\mathbb D,h)$ has positive curvature or closed geodesics (\S\ref{sec:cppole}).

\subsection{Existence, and the proof of Theorem~12}\label{sec:cpexist}

\begin{proposition}\label{prop:cpexist}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with $-1/\eps\le K_h\le-\delta$, where $\eps,\delta\le1$. Then $h$ has a normalized realization $f_\infty$. Its induced metric is complete, and its convex set $\Omega_\infty$ satisfies $\partial_\infty\Omega_\infty=\bar D^+$.
\end{proposition}

\begin{proof}
\emph{Step 0: conformal normal form.} By Lemma~\ref{lem:cpconf}(a), $(\mathbb D,h)$ is conformally equivalent to the unit disc; since realizations can be composed with diffeomorphisms of $\mathbb D$, we may assume that $h=e^{2u}h_0$ on the unit disc. Put $x_0=0$. Let $\eps',\delta',L_0$ be the constants of Proposition~\ref{prop:cpapprox}, and put $a'=a(\eps')$, $b'=b(\delta')$ and $C_\sharp=(\sinh^2b'/\sinh^2a'-1)^{1/2}=(1/(\eps'\delta')-1)^{1/2}$.

\emph{Step 1: approximants.} Choose $R_n\ge1$ with $R_n\to\infty$. By Lemma~\ref{lem:cpgroups} there are torsion-free cocompact Fuchsian groups $\Gamma_n$ with $d_{h_0}(0,\gamma0)>2(R_n+L_0)$ for all $\gamma\in\Gamma_n\setminus\{1\}$, and Proposition~\ref{prop:cpapprox} gives $\Gamma_n$-invariant metrics $h_n$ with $h_n=h$ on $B_{h_0}(0,R_n)$ and $-1/\eps'\le K_{h_n}\le-\delta'$. Each $h_n$ is complete. Since $h\ge\eps h_0$ by Lemma~\ref{lem:cpschwarz}(b), $B_{h_0}(0,R_n)\supseteq B_h(0,\sqrt\eps R_n)$, so $h_n=h$ on $B_h(0,\sqrt\eps R_n)$.

\emph{Step 2: realization and trapping.} Proposition~\ref{prop:cpfuchs} gives normalized realizations $f_n$ of $h_n$, equivariant with respect to isomorphisms $\Gamma_n\to\Gamma_n'$, with $\Gamma_n'$-invariant convex sets $\Omega_n$, support functions $v_n$ and foot-point maps $\varphi_n$. By Proposition~\ref{prop:cptrapcpt}(b), applied with $\eps'$ and $\delta'$,
\[
a'\le v_n\le\ell_n\le b',\qquad|dv_n|_{h_n}\le C_\sharp,\qquad N_{a'}\subset\Omega_n\subset N_{b'}.
\]

\emph{Step 3: smooth convergence.} Normalize as in Lemma~\ref{lem:cpjets}, with $\sqrt\eps R_n$ in place of $R_n$, so that $\varphi_n(0)=p_*$. Since $1-K_h\ge1$, Proposition~\ref{prop:cpsubconv} with $\kappa_0=1$ gives a subsequence with $\hat f_n\to\hat f_\infty$ in $C^\infty$ on compact subsets of $\mathbb D$, where $\hat f_\infty\colon(\mathbb D,h)\to\dS^3$ is a spacelike isometric immersion with positive definite shape operator $\hat B_\infty$. Let $f_\infty$ be its future unit normal. The future unit normal of a spacelike immersion depends smoothly on its $1$-jet, and $f_n$ is the future unit normal of $\hat f_n$ (Lemma~\ref{lem:cppolar}), so $f_n\to f_\infty$ in $C^\infty$ on compact subsets of $\mathbb D$. By Lemma~\ref{lem:cppolar}, $f_\infty\colon\mathbb D\to\Hy^3$ is an immersion with unit normal $\hat f_\infty$ and $\III_{f_\infty}=h$, and its shape operator with respect to $\hat f_\infty$ is $(\hat B_\infty)^{-1}>0$.

Passing to the limit in Lemma~\ref{lem:cpjets}(c), we get $\hat f_\infty=y(\varphi_\infty,v_\infty)$, where $\varphi_n\to\varphi_\infty$ and $v_n\to v_\infty$ locally uniformly, $a'\le v_\infty\le b'$, $|dv_\infty|_h\le C_\sharp$, and
\[
d_h/\sinh b'\le d_P(\varphi_\infty(\cdot),\varphi_\infty(\cdot))\le(1+C_\sharp^2)^{1/2}\,d_h/\sinh a'\qquad\text{on }\mathbb D\times\mathbb D,
\]
because for fixed points $d_{h_n}=d_h$ once $n$ is large. Since $(\mathbb D,d_h)$ is complete, $\varphi_\infty(\mathbb D)$ is closed in $P$; by invariance of domain it is open, $\varphi_\infty$ being continuous and injective. So $\varphi_\infty\colon\mathbb D\to P$ is a bi-Lipschitz homeomorphism. Passing to the limit in Lemma~\ref{lem:cplambert} for $f_n$, the point $f_\infty(x)$ lies within distance $r_0':=\mathrm{arcosh}(\sinh b'/\sinh a')$ of $q(\varphi_\infty(x),v_\infty(x))$, and $a'\le d(f_\infty(x),P)\le b'$.

\emph{Step 4: the limit convex set.} The space of closed subsets of $\Hy^3$, with the topology of Hausdorff convergence on compact sets, is compact; pass to a subsequence with $\Omega_n\to\Omega_\infty$. Then $\Omega_\infty$ is closed and convex, and $N_{a'}\subset\Omega_\infty\subset N_{b'}$. For $x\in\mathbb D$, $\Omega_n\subset H_{\hat f_n(x)}$ and $\hat f_n(x)\to\hat f_\infty(x)$ give $\Omega_\infty\subset H_{\hat f_\infty(x)}$, while $f_\infty(x)=\lim f_n(x)\in\Omega_\infty$ and $\langle f_\infty(x),\hat f_\infty(x)\rangle=0$. So $f_\infty(x)\in\partial\Omega_\infty$, and $\hat f_\infty(x)$ is a supporting plane of $\Omega_\infty$ at $f_\infty(x)$.

\emph{Step 5: $\partial\Omega_\infty$ is a graph over $P$.} Since $\bar H^+\subset\mathrm{int}\,N_{a'}\subset\mathrm{int}\,\Omega_\infty$, we have $\partial\Omega_\infty\subset H^-$. For $p\in P$, the ray $\gamma_p([0,\infty))$ starts at the interior point $p$ and, as $\Omega_\infty\subset N_{b'}$ and $d(\gamma_p(s),P)=s$, leaves $\Omega_\infty$ by time $b'$. By convexity $\Omega_\infty\cap\gamma_p([0,\infty))=\gamma_p([0,\sigma(p)])$ with $\sigma(p)\le b'$, and $\gamma_p([0,\sigma(p)))\subset\mathrm{int}\,\Omega_\infty$. Hence $\partial\Omega_\infty=\{\gamma_p(\sigma(p)):p\in P\}$. The function $\sigma$ is upper semicontinuous because $\Omega_\infty$ is closed, and lower semicontinuous because $\mathrm{int}\,\Omega_\infty$ is open, so it is continuous. As $(p,s)\mapsto\gamma_p(s)$ is a homeomorphism from $P\times(0,\infty)$ onto $H^-$, $\partial\Omega_\infty$ is homeomorphic to $P$; in particular it is a connected topological surface.

\emph{Step 6: $f_\infty$ is an embedding onto $\partial\Omega_\infty$.} The immersion $f_\infty$ is locally injective and takes values in the topological surface $\partial\Omega_\infty$, so by invariance of domain $f_\infty(U)$ is open in $\partial\Omega_\infty$ for every small disc $U\subset\mathbb D$. Let $z=f_\infty(x)$, with $x$ in such a disc $U$. A supporting plane of $\Omega_\infty$ at $z$ has the smooth surface $f_\infty(U)$, which is a neighbourhood of $z$ in $\partial\Omega_\infty$, on one side, so it is tangent to $f_\infty(U)$ at $z$, and its orientation is determined because $\mathrm{int}\,\Omega_\infty\ne\emptyset$. Hence $\hat f_\infty(x)$ is the unique supporting plane of $\Omega_\infty$ at $z$. If $f_\infty(x)=f_\infty(x')$, then $\hat f_\infty(x)=\hat f_\infty(x')$, so $\varphi_\infty(x)=\varphi_\infty(x')$ and $x=x'$. For surjectivity, let $f_\infty(x_k)\to z\in\partial\Omega_\infty$. By Step~3, $f_\infty(x_k)$ is within distance $r_0'$ of $q(\varphi_\infty(x_k),v_\infty(x_k))$, which is within distance $b'$ of $\varphi_\infty(x_k)$; so $\varphi_\infty(x_k)$ stays in a bounded subset of $P$, and $x_k$ stays in a compact subset of $\mathbb D$, $\varphi_\infty$ being a bi-Lipschitz homeomorphism. A subsequence converges to some $x\in\mathbb D$ with $f_\infty(x)=z$. So $f_\infty(\mathbb D)$ is closed in $\partial\Omega_\infty$, and it is open and nonempty; since $\partial\Omega_\infty$ is connected, $f_\infty(\mathbb D)=\partial\Omega_\infty$. Thus $f_\infty$ is a homeomorphism onto $\partial\Omega_\infty$ and an immersion, hence a $C^\infty$ embedding; its shape operator with respect to the outward normal $\hat f_\infty$ is $(\hat B_\infty)^{-1}>0$, so $f_\infty(\mathbb D)$ is strictly convex. As $\partial\Omega_\infty$ is closed in $\Hy^3$, its induced metric is complete.

\emph{Step 7: ideal boundary.} The surface $\partial\Omega_\infty$ lies within distance $b'$ of $P$, so its accumulation points in $\partial_\infty\Hy^3$ lie in $C$. Conversely, if $p_k\in P$ tends to $\xi\in C$, then $\gamma_{p_k}(\sigma(p_k))\in\partial\Omega_\infty$ is within distance $b'$ of $p_k$ and tends to $\xi$. So $\partial_\infty f_\infty(\mathbb D)=C$, and since $\bar H^+\subset\Omega_\infty\subset N_{b'}$, $\partial_\infty\Omega_\infty=\bar D^+$. Hence $f_\infty$ is a realization of $h$, and it is normalized by Lemma~\ref{lem:cpnormal}, because $\Omega_\infty\supseteq\bar H^+$.
\end{proof}

\begin{proof}[Proof of Theorem~12]
Let $h$ be complete on $\mathbb D$ with $-1/\eps\le K_h\le-\delta<0$. Proposition~\ref{prop:cpexist}, applied with $\min(\eps,1)$ and $\min(\delta,1)$, gives a realization $f$ with $\partial_\infty f(\mathbb D)=C$, $\partial_\infty\Omega=\bar D^+$ and complete induced metric; this is~(i). Part~(ii) is Proposition~\ref{prop:cpuniqA}, together with the discussion after Lemma~\ref{lem:cpreduce}. For~(iii), let $f$ be any realization of $h$, normalized so that its ideal circle is $C$; Corollary~\ref{cor:cptrap}, applied with the given $\eps$ and $\delta$, gives $a(\eps)\le v\le\ell\le b(\delta)$, $|dv|_h^2\le1/(\eps\delta)-1$ and $N_{a(\eps)}\subset\Omega\subset N_{b(\delta)}$, which are the stated bounds. For~(iv), let $K_h\equiv-\kappa$. Then $(\mathbb D,h)$ is isometric to $(P,\kappa^{-1}g_P)$, and by Lemma~\ref{lem:cpslicing}(c) the equidistant surface $E_t$ with $\sinh t=\kappa^{-1/2}$, which is strictly convex with ideal boundary $C$ and bounds the convex set $N_t$, has third fundamental form $\sinh^2t\,g_P=\kappa^{-1}g_P$; so it is a realization of $h$, and by~(ii) it is the only one up to congruence. For constant $K_h$ a realization has constant induced curvature $-\kappa/(1+\kappa)$, since $K_{\III}=1-1/\det B$ and $K_{\mathrm I}=-1+\det B$; so this uniqueness also follows from the uniqueness of complete embedded surfaces of constant curvature in $\Hy^3$ with a given circle at infinity, proved in~\cite[Lemme~2.3]{Schlenker98aif} for finite unions of circles bounding disjoint discs, and, as recalled in the proof of~\cite[Lemme~2.2]{Schlenker98aif}, in~\cite{RS94} for Jordan curves. Its support function is $v\equiv t$ and $\ell\equiv t$, and for $\eps=1/\kappa$, $\delta=\kappa$ one has $a(\eps)=b(\delta)=t$ and $1/(\eps\delta)-1=0=|dv|_h^2$.
\end{proof}

\begin{proposition}\label{prop:cpboundedgeom}
Let $(C_k)_{k\ge0}$ be constants, $\delta_0>0$ and $0<a\le\hat b$. There are constants $0<k_0\le k_1$ and $c_j$, $j\ge1$, depending only on $(C_k)$, $\delta_0$, $a$ and $\hat b$, with the following property. Let $h=e^{2u}h_0$ be a complete metric on $\mathbb D$ with $|\nabla^k_{h_0}u|_{h_0}\le C_k$ for all $k\ge0$ and $K_h\le1-\delta_0$, and let $f$ be a normalized realization of $h$ with $v\ge a$ and $\ell\le\hat b$. Then the principal curvatures of $f$ lie in $[k_0,k_1]$, and $|\nabla^j\II_f|_h\le c_j$ for $j\ge1$, where $\II_f=\II_{\hat f}$ is regarded as a tensor on $(\mathbb D,h)$.
\end{proposition}

In particular, if $h$ satisfies the hypotheses of Theorem~12 and has bounded derivatives, then its realization has principal curvatures pinched between two positive constants and bounded derivatives of all orders: by Corollary~\ref{cor:cptrap}, $v\ge a(\eps)$ and $\ell\le b(\delta)$, and $K_h\le-\delta<0$, so $\delta_0=1$ is allowed.

\begin{proof}
By Lemma~\ref{lem:cplambert}, $v\le\ell\le\hat b$ and $|dv|_h\le C_1:=(\sinh^2\hat b/\sinh^2a-1)^{1/2}$. We first show that $|\mathcal A[v]|_h$ and $|\nabla^j\II_{\hat f}|_h$ are bounded by constants depending only on the data $(C_k)$, $\delta_0$, $a$, $\hat b$. Otherwise there are pairs $(h_i,f_i)$ as in the statement and points $x_i\in\mathbb D$ at which one of these quantities, for a fixed $j$, tends to infinity. Choose M\"obius isometries $m_i$ of $h_0$ with $m_i(0)=x_i$, and $g_i\in\Stab(P,H^+)$ with $g_i\varphi_i(x_i)=p_*$. Then $F_i:=g_i\circ f_i\circ m_i$ is a normalized realization of $m_i^*h_i=e^{2u_i\circ m_i}h_0$, with the same constants, since $v$ and $\ell$ are invariant under $\Stab(P,H^+)$. The functions $u_i\circ m_i$ satisfy the same derivative bounds, so by the Arzel\`a--Ascoli theorem a subsequence of $m_i^*h_i$ converges in $C^\infty$ on $\bar U$, where $U:=B_{h_0}(0,1)$. On $U$ the polar maps $\hat F_i$ are uniformly elliptic, with $\det\hat B=1-K\ge\delta_0$; their induced metrics converge in $C^\infty$; the integrals of their mean curvatures over $U$ are bounded by Lemma~\ref{lem:cpmean}, since the areas of $U$ and the lengths of $\partial U$ are bounded; and their $1$-jets at $0$ lie in a compact set, by the argument of Lemma~\ref{lem:cpjets}(b) with $\hat b$ in place of $b$. By Theorem~\ref{thm:cpsch96} a subsequence of $(\hat F_i)$ converges in $C^\infty$ near $0$, so $\II_{\hat F_i}$ and its covariant derivatives at $0$ stay bounded along it. These are the values of $\II_{\hat f_i}$ and its derivatives at $x_i$, and $\mathcal A[v_i]=\mu^{1/2}\II_{\hat f_i}$ with $\mu\le1+C_1^2$. This is a contradiction.

So $|\mathcal A[v]|_h\le\Lambda$ for a constant $\Lambda$ depending only on the data, that is $\mathcal A[v]\le\Lambda h$, and $\det_h\mathcal A[v]=(1-K_h)\mu\ge\delta_0$ gives $\mathcal A[v]\ge(\delta_0/\Lambda)\,h$. By Proposition~\ref{prop:cpadm} the principal radii of curvature of $f$ are the eigenvalues of $\mu^{-1/2}h^{-1}\mathcal A[v]$, which lie in $[\delta_0/(\Lambda(1+C_1^2)^{1/2}),\Lambda]$; the principal curvatures are their inverses.
\end{proof}

\subsection{Metrics with a convex pole, and the proof of Theorem~13}\label{sec:cppole}
In this subsection the curvature may be positive on a compact set. A metric $h$ belongs to the class $\mathfrak E$ if it is a complete Riemannian metric on $\mathbb D$, conformally equivalent to the disc, and for some $\eps,\delta>0$:
\begin{itemize}
\item $-1/\eps\le K_h<1$ on $\mathbb D$;
\item $K_h\le-\delta$ outside a compact set;
\item every closed geodesic of $h$ has length greater than $2\pi$.
\end{itemize}
These are the hypotheses of~\cite[Question~4.10]{Schlenker20} together with the two curvature bounds. Unlike in Lemma~\ref{lem:cpconf}(a), the conformal type is not automatic here: a complete plane with a cusp end can have $K=-1$ outside a compact set and be conformal to $\C$. As in~\S\ref{sec:cpapprox} we assume $\eps,\delta\le1$ and $h=e^{2u}h_0$ on the unit disc. We fix a compact set $Z_0$ with $K_h\le-\delta$ on $\mathbb D\setminus Z_0$ and a closed $h$-ball $Z_1\supseteq Z_0$; the choice of $Z_1$ is specified in the proof of Theorem~13. Since $K_h$ is continuous, $K_h<1$, and $K_h\le-\delta$ off $Z_0$, we have $\sup K_h<1$. For a metric $g$ on $\mathbb D$, a set $Y\subset\mathbb D$ and $T>0$ we write $V_T(Y)=\{x:d_g(x,Y)<T\}$ for the open $T$-neighbourhood of $Y$.

\begin{lemma}\label{lem:cpubound}
Let $h\in\mathfrak E$. Then $u$, $|du|_{h_0}$ and $\Delta_0u$ are bounded on $\mathbb D$.
\end{lemma}

\begin{proof}
Let $z\in\mathbb D$ with $\rho:=d_{h_0}(z,Z_0)\ge1$. The $h_0$-disc $B_z=B_{h_0}(z,\rho)$ misses $Z_0$, so $h$ has curvature at most $-\delta$ on $B_z$, and the Ahlfors--Schwarz lemma~\cite{Ahlfors38} gives $\delta h\le h_{B_z}$, where $h_{B_z}$ is the complete hyperbolic metric of $B_z$. At the centre of $B_z$, $h_{B_z}=h_0/\tanh^2(\rho/2)$, as one sees in the disc model centred at $z$, where $B_z$ is the Euclidean disc of radius $\tanh(\rho/2)$. Hence $u(z)\le\frac12\log(1/(\delta\tanh^2(\frac12)))$. On the compact set $\{d_{h_0}(\cdot,Z_0)\le1\}$, $u$ is bounded by continuity. The lower bound $u\ge\frac12\log\eps$ is Lemma~\ref{lem:cpschwarz}(b), whose hypotheses, completeness and $K_h\ge-1/\eps$, hold here. By~\eqref{eq:cpconfK}, $\Delta_0u=-1-K_he^{2u}$, which is bounded because $|K_h|\le1/\eps$. The gradient bound then follows from the bounds on $u$ and $\Delta_0u$, as in the proof of Lemma~\ref{lem:cpconf}(b).
\end{proof}

\begin{lemma}\label{lem:cpGBloop}
Let $\sigma$ be a closed geodesic of a complete metric $g$ on $\mathbb D$. Then $\sigma$ contains a geodesic loop $\sigma'$ that bounds a closed disc $\Delta'\subset\mathbb D$ with $\int_{\Delta'}K_g\,dA_g>\pi$.
\end{lemma}

\begin{proof}
Parametrize $\sigma$ by arc length on one period. If $\sigma$ is simple, it bounds a disc $\Delta'$, and the Gauss--Bonnet theorem gives $\int_{\Delta'}K_g=2\pi$. Otherwise, let $L$ be the period and consider the pairs $0\le s<t<L$ with $\sigma(s)=\sigma(t)$. Geodesics are locally injective uniformly on compact sets, and two arcs of $\sigma$ through a common point meet transversally, since otherwise $\sigma$ would have a period shorter than $L$, or would retrace itself; so these pairs form a nonempty compact set, which does not accumulate on $\{t-s=0\}$ or on $\{t=L\}$, and we choose a pair with $t-s$ minimal, so that $0<t-s<L$. Then $\sigma'=\sigma|_{[s,t]}$ is a Jordan curve, smooth except at one corner, and it bounds a disc $\Delta'$. Its exterior angle $\theta$ at the corner satisfies $|\theta|<\pi$: $\theta=\pm\pi$ would mean $\sigma'(t)=-\sigma'(s)$, and then $\sigma$ would retrace itself and reverse its direction at the midpoint of $[s,t]$. If $\theta=0$, then $\sigma'$ is a simple closed geodesic and $\int_{\Delta'}K_g=2\pi$; otherwise the Gauss--Bonnet theorem gives $\int_{\Delta'}K_g=2\pi-\theta>\pi$.
\end{proof}

\begin{lemma}\label{lem:cpislands}
Let $g$ be a complete metric on $\mathbb D$, and let $Y_j$, $j\in J$, be compact connected subsets of $\mathbb D$ such that $K_g\le0$ on $\mathbb D\setminus\bigcup_jY_j$, the open neighbourhoods $V_{T_0}(Y_j)$ are pairwise disjoint for some $T_0>0$, and $\int_{V_{T_0}(Y_j)}K_g\,dA_g\le0$ for every $j$. Then every closed geodesic $\sigma$ of $g$ satisfies $d(\sigma,\bigcup_jY_j)<T_0$.
\end{lemma}

\begin{proof}
Suppose $d(\sigma,\bigcup_jY_j)\ge T_0$, and let $\sigma',\Delta'$ be as in Lemma~\ref{lem:cpGBloop}. If $Y_j$ meets $\Delta'$, then $V_{T_0}(Y_j)$ is connected, misses $\partial\Delta'\subset\sigma$ and meets the interior of $\Delta'$, so it is contained in $\Delta'$. Since $K_g\le0$ off the islands, and the series below converges absolutely because $\int_{\Delta'}|K_g|<\infty$,
\[
\int_{\Delta'}K_g\le\sum_{Y_j\cap\Delta'\ne\emptyset}\int_{V_{T_0}(Y_j)}K_g\le0,
\]
which contradicts Lemma~\ref{lem:cpGBloop}.
\end{proof}

\begin{lemma}\label{lem:cpsystole}
Let $h\in\mathfrak E$ and $c^+=\int_{Z_1}K_h^+\,dA_h$.
\begin{enumerate}[label=(\alph*)]
\item There is $T_0>0$ with $\int_{V_{T_0}(Z_1)}K_h\,dA_h\le0$.
\item Every closed geodesic of $h$ of length $L$ lies in the relatively compact set $V_{T_0+L/2}(Z_1)$.
\item The infimum $L_0$ of the lengths of the closed geodesics of $h$ satisfies $L_0>2\pi$, with $L_0=\infty$ if there are none.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $h\ge\eps h_0$ by Lemma~\ref{lem:cpschwarz}(b), the area of $h$ is infinite, so $\mathrm{Area}_h(V_T(Z_1)\setminus Z_1)\to\infty$ as $T\to\infty$. Choose $T_0$ with $\mathrm{Area}_h(V_{T_0}(Z_1)\setminus Z_1)\ge c^+/\delta$; as $K_h\le-\delta$ off $Z_1$, $\int_{V_{T_0}(Z_1)}K_h\le c^+-\delta\,\mathrm{Area}_h(V_{T_0}(Z_1)\setminus Z_1)\le0$. (b) This is Lemma~\ref{lem:cpislands} with the single island $Z_1$, together with the fact that a closed geodesic of length $L$ has diameter at most $L/2$. (c) Suppose that closed geodesics $\sigma_k$ have lengths $L_k\to L_\infty\le2\pi$. By~(b) they lie in a fixed relatively compact set, so their lengths are bounded below by twice the injectivity radius of $h$ on it, and by the Arzel\`a--Ascoli theorem and the geodesic equation a subsequence converges in $C^1$ to a closed geodesic of length $L_\infty$, possibly covering a shorter one several times. This contradicts the assumption that closed geodesics are longer than $2\pi$.
\end{proof}

\begin{proposition}\label{prop:cpapproxisl}
Let $h\in\mathfrak E$. There are constants $\eps'\in(0,1]$, $\delta'\in(0,\delta)$, $L_0'>0$ and $R_0\ge1$, depending only on $h$ and $Z_1$, with the following property. Let $R\ge R_0$ and let $\Gamma\subset\Isom^+(\mathbb D,h_0)$ be a torsion-free cocompact Fuchsian group with $d_{h_0}(0,\gamma0)>2(R+L_0')$ for all $\gamma\ne1$. Then there is a smooth $\Gamma$-invariant function $W$ on $\mathbb D$ with $W=u$ on $B_{h_0}(0,R)$ such that $h_\Gamma=e^{2W}h_0$ satisfies
\begin{enumerate}[label=(\roman*)]
\item $-1/\eps'\le K_{h_\Gamma}\le K'_{\max}$ on $\mathbb D$, where $K'_{\max}:=\max(\sup K_h,-\delta')<1$;
\item $K_{h_\Gamma}\le-\delta'$ outside $\bigcup_{\gamma\in\Gamma}\gamma Z_1$.
\end{enumerate}
\end{proposition}

\begin{proof}
We repeat the proof of Proposition~\ref{prop:cpapprox}, with the constants $C_0,C_1',C_2'$ now given by Lemma~\ref{lem:cpubound}, and with $R_0$ chosen so that $Z_1\subset B_{h_0}(0,R_0-1)$; the constants $c_0$, $c_1$, $\eta$, $L_0'$ (the constant $L$ of Lemma~\ref{lem:cpstep}), $\delta'=\min(\delta,\frac12e^{-2c_1})\,e^{-3/2}<\delta$ and $\eps'$ are defined as there. The function $w=\mathcal M(u,\varsigma)$ equals $u$ on $B_{h_0}(0,R)$ and $c_1$ outside $B_{h_0}(0,R+L_0')$, so it differs from both only in the annulus $A_R=B_{h_0}(0,R+L_0')\setminus B_{h_0}(0,R)$. This annulus lies outside $Z_1\supseteq Z_0$, where $K_h\le-\delta$ and hence $\Delta_0u\ge F(u)$; this is the only place where the proof of Proposition~\ref{prop:cpapprox} uses the subsolution property of $u$. Therefore $K_{e^{2w}h_0}=K_h$ on $B_{h_0}(0,R)$, $K_{e^{2w}h_0}\in[-1/\eps',-\delta']$ on $A_R$, and $K_{e^{2w}h_0}=-e^{-2c_1}<-\delta'$ outside $B_{h_0}(0,R+L_0')$; the lower bound $-1/\eps'$ holds on all of $\mathbb D$ by the argument of Proposition~\ref{prop:cpapprox}, since $\Delta_0w\le C_3$ and $w\ge-C_0$ everywhere. Periodizing as in Proposition~\ref{prop:cpapprox} gives $W$. For~(ii): on $\gamma B_{h_0}(0,R)\setminus\gamma Z_1$ the curvature is $K_h\circ\gamma^{-1}\le-\delta<-\delta'$, and elsewhere off $\bigcup\gamma Z_1$ it is at most $-\delta'$. For~(i): the curvature is at most $\sup K_h$ on the translates of $B_{h_0}(0,R)$ and at most $-\delta'$ elsewhere.
\end{proof}

\begin{lemma}\label{lem:cpsysapprox}
Let $h\in\mathfrak E$, let $R_n\to\infty$, let $\Gamma_n$ be groups as in Proposition~\ref{prop:cpapproxisl} with $R=R_n$ (they exist by Lemma~\ref{lem:cpgroups}), and let $h_n=h_{\Gamma_n}$. Put $L'=\min(L_0,2\pi+1)$, so that $L'\in(2\pi,L_0]$, and $L''=(2\pi+L')/2$. Then for all large $n$ every closed geodesic of $(\mathbb D,h_n)$ has length greater than $L''>2\pi$.
\end{lemma}

\begin{proof}
Let $T_0$ be as in Lemma~\ref{lem:cpsystole}(a), and let $n$ be so large that the $h$-neighbourhood of $Z_1$ of radius $T_0+L''+1$ is contained in $B_{h_0}(0,R_n)$. On each translate $\gamma B_{h_0}(0,R_n)$ we have $h_n=(\gamma^{-1})^*h$, and a path of $h_n$-length less than $T_0+L''+1$ starting in $\gamma Z_1$ cannot leave $\gamma B_{h_0}(0,R_n)$; so the $h_n$-neighbourhoods of $\gamma Z_1$ of radius at most $T_0+L''$ are the $\gamma$-images of the corresponding $h$-neighbourhoods of $Z_1$. The islands $Y_\gamma=\gamma Z_1$, $\gamma\in\Gamma_n$, satisfy the hypotheses of Lemma~\ref{lem:cpislands} for $h_n$: $K_{h_n}\le-\delta'<0$ off the islands by Proposition~\ref{prop:cpapproxisl}(ii), the neighbourhoods $V_{T_0}(Y_\gamma)$ lie in the pairwise disjoint sets $\gamma B_{h_0}(0,R_n)$, and $\int_{V_{T_0}(Y_\gamma)}K_{h_n}=\int_{V_{T_0}(Z_1)}K_h\le0$. Let $\sigma$ be a closed geodesic of $h_n$ of length $L\le L''$. By Lemma~\ref{lem:cpislands}, $d(\sigma,Y_\gamma)<T_0$ for some $\gamma$, so $\sigma$ lies in the $h_n$-neighbourhood of $Y_\gamma$ of radius $T_0+L/2$, and $\gamma^{-1}\sigma$ is a closed geodesic of $h$ of length $L\le L''<L_0$. This contradicts the definition of $L_0$.
\end{proof}

\begin{proposition}\label{prop:cponeside}
Let $h\in\mathfrak E$ and let $h_n$ be as in Lemma~\ref{lem:cpsysapprox}. For all large $n$, Proposition~\ref{prop:cpfuchs} applies to $h_n$ and gives normalized realizations $f_n$ of $h_n$, equivariant with respect to isomorphisms $\Gamma_n\to\Gamma_n'$, with convex sets $\Omega_n$, support functions $v_n$ and $\ell_n=d(f_n(\cdot),P)$. With $a'=a(\eps')$ and $b'=b(\delta')$:
\begin{enumerate}[label=(\roman*)]
\item $v_n\ge a'$ on $\mathbb D$;
\item either $\max_{\mathbb D}v_n\le b'$, or every maximum point of $v_n$ lies in $\bigcup_\gamma\gamma Z_1$;
\item $\max_{\mathbb D}\ell_n=\max_{\mathbb D}v_n$, and $\ell_n\ge v_n$.
\end{enumerate}
\end{proposition}

\begin{proof}
Proposition~\ref{prop:cpfuchs} applies because $K_{h_n}\le K'_{\max}<1$ and, by Lemma~\ref{lem:cpsysapprox}, the closed geodesics of $(\mathbb D,h_n)$ are longer than $2\pi$. (i) follows from the argument of Proposition~\ref{prop:cptrapcpt}(a) at a minimum point and the bound $K_{h_n}\ge-1/\eps'$. (ii) At a maximum point $x$ of $v_n$, the argument of Proposition~\ref{prop:cptrapcpt}(a) gives $\coth^2v_n(x)\ge1-K_{h_n}(x)$; if $x\notin\bigcup_\gamma\gamma Z_1$, then $1-K_{h_n}(x)\ge1+\delta'$ by Proposition~\ref{prop:cpapproxisl}(ii), so $v_n(x)\le b'$. (iii) follows from Lemmas~\ref{lem:cpnormal}(e) and~\ref{lem:cplambert}.
\end{proof}

At a maximum point in an island, $K_{h_n}$ may be nonnegative, and the inequality $\coth^2v_n\ge1-K_{h_n}$ then gives no information. For metrics with a convex pole, $\max v_n$ is bounded by comparison with an explicit supersolution.

\begin{lemma}\label{lem:cppole}
Let $h$ be a complete metric on $\mathbb D$. A point $x_c\in\mathbb D$ is a \emph{convex pole} of $h$ if $\exp_{x_c}$ is a diffeomorphism from $T_{x_c}\mathbb D$ onto $\mathbb D$ and, in the geodesic polar coordinates $h=d\rho^2+J(\rho,\theta)^2d\theta^2$ about $x_c$, $J_\rho>0$ for $\rho>0$; equivalently, every geodesic circle about $x_c$ has positive geodesic curvature $J_\rho/J$.
\begin{enumerate}[label=(\alph*)]
\item If $h$ has a convex pole, then $h$ has no closed geodesics.
\item If $h=d\rho^2+J(\rho)^2d\theta^2$ in polar coordinates about $x_c$ defined on all of $\mathbb D$, with $J'>0$ on $(0,\infty)$, then $x_c$ is a convex pole. This is the case for a rotationally symmetric metric with $K_h\le K^+$ on $B_h(x_c,\rho_0)$ and $K_h\le0$ outside it, where $K^+>0$ and $0<\rho_0<\pi/(2\sqrt{K^+})$.
\item Suppose that, for some $K^+>0$ and $0<\rho_0<\pi/(2\sqrt{K^+})$, $K_h\le K^+$ on $\mathbb D$, $K_h\le0$ outside $B_h(x_c,\rho_0)$, and $\int_{\mathbb D}K_h^+\,dA_h\le\pi$. Then $x_c$ is a convex pole of $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\sigma$ be a closed geodesic, and let $\rho=d_h(x_c,\cdot)$, which is smooth away from $x_c$. At a maximum point of $\rho\circ\sigma$, where $\rho>0$, the velocity $\sigma'$ is tangent to the geodesic circle, and $(\rho\circ\sigma)''=\mathrm{Hess}\,\rho(\sigma',\sigma')=(J_\rho/J)|\sigma'|^2>0$, since $\mathrm{Hess}\,\rho=JJ_\rho\,d\theta^2$. This contradicts maximality.

(b) The function $J$ satisfies the Jacobi equation $J''=-K_hJ$ with $J(0)=0$, $J'(0)=1$. On $(0,\rho_0]$, where $K_h\le K^+$, the Riccati comparison for $J'/J$ with the model of curvature $K^+$ gives $J>0$ and $J'/J\ge\sqrt{K^+}\cot(\sqrt{K^+}\rho)>0$, since $\rho_0<\pi/(2\sqrt{K^+})$. On $[\rho_0,\infty)$, $J''=-K_hJ\ge0$ as long as $J>0$, so $J'\ge J'(\rho_0)>0$ and $J$ stays positive. In particular the polar coordinates are defined on all of $\mathbb D$, and the first statement applies.

(c) Let $\rho^*\in(0,\infty]$ be the injectivity radius of $h$ at $x_c$. For $\rho<\rho^*$, radial geodesics from $x_c$ are minimizing, so once they leave $B_h(x_c,\rho_0)$ they do not return. Hence along every radial geodesic $K_h\le K^+$ for $\rho\le\rho_0$ and $K_h\le0$ for $\rho_0\le\rho<\rho^*$, and the argument of~(b), applied to the Jacobi fields $J(\cdot,\theta)$, gives $J(\rho,\theta)>0$ and $J_\rho(\rho,\theta)>0$ for $0<\rho\le\rho^*$ and all $\theta$ (with $\rho\le\rho^*$ replaced by $\rho<\infty$ if $\rho^*=\infty$). Suppose $\rho^*<\infty$, and let $q$ be a cut point of $x_c$ at distance $\rho^*$. Since $J(\rho^*,\theta)>0$ for all $\theta$, $q$ is not conjugate to $x_c$, so by Klingenberg's lemma~\cite[Chapter~XIII]{doCarmo92} (a cut point of $x_c$ at minimal distance from $x_c$ that is not conjugate to $x_c$ is joined to $x_c$ by exactly two minimizing geodesics, which arrive with opposite velocities) $q$ is the midpoint of a geodesic loop at $x_c$ formed by two minimizing geodesics from $x_c$ to $q$, which meet smoothly at $q$. Distinct minimizing geodesics from $x_c$ meet only at their endpoints, so this loop is a Jordan curve, smooth except at $x_c$, whose exterior angle at $x_c$ lies in $(-\pi,\pi)$, since the two initial vectors are distinct. By the Gauss--Bonnet theorem, the disc $\Delta$ that it bounds satisfies $\int_\Delta K_h>\pi\ge\int_{\mathbb D}K_h^+$, a contradiction. Hence $\rho^*=\infty$: $\exp_{x_c}$ is injective with nonsingular differential, and it is onto by completeness, so it is a diffeomorphism, and $J_\rho>0$ for all $\rho>0$.
\end{proof}

For a Riemannian metric $g$ we write $\mathcal A_g[v]=\coth v\,(g+dv\otimes dv)+\mathrm{Hess}_gv$, so that~\eqref{eq:cpE} with $h$ replaced by $g$ reads $\det_g\mathcal A_g[v]=(1-K_g)(1+|dv|_g^2)$.

\begin{lemma}\label{lem:cpsuper}
Let $(M,g)$ be a Riemannian surface with an isometric group action whose quotient is compact. Let $v$ be an invariant admissible $C^2$ solution of~\eqref{eq:cpE} with $h$ replaced by $g$, and let $\bar v$ be an invariant positive $C^2$ function such that at every point one of the following holds:
\begin{itemize}
\item $\mathcal A_g[\bar v]$ has an eigenvalue $\le0$;
\item $\mathcal A_g[\bar v]>0$ and $\det_g\mathcal A_g[\bar v]\le(1-K_g)(1+|d\bar v|_g^2)$.
\end{itemize}
Then $v\le\bar v$.
\end{lemma}

\begin{proof}
The invariant continuous function $v-\bar v$ attains its maximum at some point $x$. Suppose $v(x)>\bar v(x)$. Then $dv=d\bar v=:p$ and $\mathrm{Hess}_gv\le\mathrm{Hess}_g\bar v$ at $x$, and since $\coth$ is decreasing on $(0,\infty)$, $\bar v>0$ and $g+p\otimes p>0$,
\[
\mathcal A_g[\bar v]\ge\coth\bar v\,(g+p\otimes p)+\mathrm{Hess}_gv>\coth v\,(g+p\otimes p)+\mathrm{Hess}_gv=\mathcal A_g[v]>0.
\]
So the first alternative fails at $x$, and the second one gives $\det_g\mathcal A_g[\bar v]\le(1-K_g)(1+|p|^2)=\det_g\mathcal A_g[v]$, which contradicts $\mathcal A_g[\bar v]>\mathcal A_g[v]>0$.
\end{proof}

\begin{lemma}\label{lem:cptent}
Let $h$ be a complete metric on $\mathbb D$ with a convex pole $x_c$ and polar coordinates $h=d\rho^2+J(\rho,\theta)^2d\theta^2$ about $x_c$, and suppose that $K_h\le-\delta$ on $\{\rho\ge\rho_2\}$ for some $\rho_2>0$. Let $0<\delta'<\delta$ and let $\bar b>0$ be defined by $\coth^2\bar b=1+\delta'$. Then there are $\rho_c>\rho_2$ and a smooth function $\varpi\ge0$ on $\mathbb D$, depending only on $\rho$ and vanishing for $\rho\ge\rho_c$, such that $\bar v=\bar b+\varpi$ satisfies at every point the alternative of Lemma~\ref{lem:cpsuper} for $g=h$.
\end{lemma}

\begin{proof}
\emph{Construction.} Put $C_{\mathrm t}=2\coth\bar b$ and $m_{\min}(\rho)=\min_\theta J_\rho(\rho,\theta)/J(\rho,\theta)$, which is positive and continuous on $(0,\infty)$; since $h$ is smooth at $x_c$, $\rho\,m_{\min}(\rho)\to1$ as $\rho\to0$. Let $G(\rho)=(C_{\mathrm t}/2)/m_{\min}(\rho)>0$, so that $G(\rho)/\rho\to C_{\mathrm t}/2$ as $\rho\to0$. Choose $\rho_*\in(0,\rho_2]$ with $C_{\mathrm t}\rho>G(\rho)$ on $(0,\rho_*]$, a number $A_{\mathrm t}\ge1+\max_{[\rho_*/2,\rho_2]}G$, and a smooth function $\chi_1\colon[0,\infty)\to[0,1]$ with $\chi_1=1$ on $[0,\rho_*/2]$ and $\chi_1=0$ on $[\rho_*,\infty)$. On $[0,\rho_2]$ put $\varpi'=-C_{\mathrm t}\rho\,\chi_1-A_{\mathrm t}(1-\chi_1)$. Then $\varpi'<-G$ on $(0,\rho_2]$: on $(0,\rho_*/2]$ and on $[\rho_*,\rho_2]$ it equals $-C_{\mathrm t}\rho<-G$, respectively $-A_{\mathrm t}<-G$, and on $[\rho_*/2,\rho_*]$ it is a convex combination of these. Next, with $\chi$ as in Lemma~\ref{lem:cpstep}, put $\kappa_{\mathrm t}=(\delta-\delta')/\coth\bar b$, $L_{\mathrm t}=A_{\mathrm t}\|\chi'\|_\infty/\kappa_{\mathrm t}$ and $\rho_c=\rho_2+L_{\mathrm t}$, and on $[\rho_2,\rho_c]$ put $\varpi'=-A_{\mathrm t}+A_{\mathrm t}\,\chi((\rho-\rho_2)/L_{\mathrm t})$, so that $-A_{\mathrm t}\le\varpi'\le0$ and $0\le\varpi''\le\kappa_{\mathrm t}$ there. Put $\varpi'=0$ on $[\rho_c,\infty)$ and $\varpi(\rho)=\int_\rho^{\rho_c}(-\varpi'(\tau))\,d\tau\ge0$. Since $\chi$ is flat at $0$ and at $1$, $\varpi$ is smooth for $\rho>0$, and near $x_c$, $\varpi=\varpi(0)-C_{\mathrm t}\rho^2/2$ is smooth as well.

\emph{Verification.} Since $\mathrm{Hess}_h\rho=JJ_\rho\,d\theta^2$, with no $d\rho\,d\theta$ term even when $J$ depends on $\theta$, we have $h+d\bar v\otimes d\bar v=(1+\varpi'^2)\,d\rho^2+J^2d\theta^2$ and $\mathrm{Hess}_h\bar v=\varpi''\,d\rho^2+\varpi'JJ_\rho\,d\theta^2$, so
\[
\mathcal A_h[\bar v]=\lambda_\rho\,d\rho^2+\lambda_\theta J^2\,d\theta^2,
\]
with $\lambda_\rho=\coth\bar v\,(1+\varpi'^2)+\varpi''$ and $\lambda_\theta=\coth\bar v+\varpi'J_\rho/J$, and $|d\bar v|_h^2=\varpi'^2$. Since $\bar v\ge\bar b$, $\coth\bar v\le C_{\mathrm t}/2$. On $0<\rho\le\rho_2$, $\varpi'<0$ and $J_\rho/J\ge m_{\min}$ give $\lambda_\theta\le C_{\mathrm t}/2+\varpi'm_{\min}<C_{\mathrm t}/2-G\,m_{\min}=0$, so the first alternative holds; at $x_c$ itself $d\bar v=0$ and $\mathrm{Hess}_h\bar v=-C_{\mathrm t}h$, so $\mathcal A_h[\bar v]=(\coth\bar v-C_{\mathrm t})\,h<0$. On $\rho_2\le\rho\le\rho_c$, where $K_h\le-\delta$, either $\lambda_\theta\le0$, or $0<\lambda_\theta\le\coth\bar v$ and $\lambda_\rho\ge\coth\bar v>0$, in which case
\begin{align*}
\det\nolimits_h\mathcal A_h[\bar v]=\lambda_\rho\lambda_\theta&\le\coth\bar v\,\bigl(\coth\bar v\,(1+\varpi'^2)+\varpi''\bigr)\le(1+\delta')(1+\varpi'^2)+(\delta-\delta')\\
&\le(1+\delta)(1+\varpi'^2)\le(1-K_h)(1+|d\bar v|_h^2).
\end{align*}
On $\rho\ge\rho_c$, $\bar v=\bar b$, $\mathcal A_h[\bar b]=\coth\bar b\,h>0$, and $\det_h\mathcal A_h[\bar b]=1+\delta'<1+\delta\le1-K_h$.
\end{proof}

\begin{proof}[Proof of Theorem~13]
Let $h$ be as in Theorem~13; decreasing $\eps$ and $\delta$, we may assume $\eps,\delta\le1$. By Lemma~\ref{lem:cppole}(a), $h$ has no closed geodesics, so $h\in\mathfrak E$. The closure of $\{K_h>-\delta\}$ is compact, so there is $\rho_2>0$ with $\{K_h>-\delta\}\subset B_h(x_c,\rho_2)$; we take $Z_0=Z_1:=\bar B_h(x_c,\rho_2)$, a closed $h$-ball outside which $K_h\le-\delta$. Let $\delta'<\delta$ be the constant of Proposition~\ref{prop:cpapproxisl}, let $h_n$, $\Gamma_n$ and $f_n$, $v_n$ be as in Lemma~\ref{lem:cpsysapprox} and Proposition~\ref{prop:cponeside}, and let $\bar v=\bar b+\varpi$ be the function of Lemma~\ref{lem:cptent} for this $\delta'$, with support $\bar B_h(x_c,\rho_c)$.

\emph{A uniform bound.} For $n$ large, $\bar B_h(x_c,\rho_c)\subset B_{h_0}(0,R_n)$, and the function
\[
\bar v_n=\bar b+\sum_{\gamma\in\Gamma_n}\varpi\circ\rho\circ\gamma^{-1}
\]
has pairwise disjoint supports $\gamma\bar B_h(x_c,\rho_c)\subset\gamma B_{h_0}(0,R_n)$; it is smooth, positive and $\Gamma_n$-invariant. On $\gamma B_{h_0}(0,R_n)$ we have $h_n=(\gamma^{-1})^*h$ and $\bar v_n=\bar v\circ\gamma^{-1}$ near the support, and the alternative of Lemma~\ref{lem:cpsuper} is a pointwise condition on the metric, its curvature and the $2$-jet of the function; so it holds for $(h_n,\bar v_n)$ there by Lemma~\ref{lem:cptent}. Off the supports, $\bar v_n=\bar b$, and since $Z_1\subset B_h(x_c,\rho_c)$, Proposition~\ref{prop:cpapproxisl}(ii) gives $K_{h_n}\le-\delta'$, so $\mathcal A_{h_n}[\bar b]=\coth\bar b\,h_n>0$ and $\det_{h_n}\mathcal A_{h_n}[\bar b]=1+\delta'\le1-K_{h_n}$. By Proposition~\ref{prop:cpadm}, $v_n$ is an admissible solution of~\eqref{eq:cpE} for $h_n$, and it is $\Gamma_n$-invariant because $\Gamma_n'$ fixes $n$. Lemma~\ref{lem:cpsuper}, applied on $\mathbb D$ with the action of $\Gamma_n$, gives $v_n\le\bar v_n\le\bar b+\varpi(0)$. So
\begin{equation}\label{eq:cpU}
\hat b:=\sup_n\max_{\mathbb D}v_n<\infty.
\end{equation}

\emph{Existence.} By Proposition~\ref{prop:cponeside} and~\eqref{eq:cpU}, $a'\le v_n\le\ell_n\le\hat b$ on $\mathbb D$, so $|dv_n|_{h_n}\le C_{\hat b}:=(\sinh^2\hat b/\sinh^2a'-1)^{1/2}$ by Lemma~\ref{lem:cplambert}, and $N_{a'}\subset\Omega_n\subset N_{\hat b}$ as in the proof of Proposition~\ref{prop:cptrapcpt}(b). We now repeat the proof of Proposition~\ref{prop:cpexist} with $b'$ replaced by $\hat b$ and $C_\sharp$ by $C_{\hat b}$. In Step~0 the conformal type is part of the hypotheses. In Step~1 the approximants are those of Proposition~\ref{prop:cpapproxisl}, with $R_n\ge R_0$, and $h_n=h$ on $B_{h_0}(0,R_n)\supseteq B_h(0,\sqrt\eps R_n)$ by Lemma~\ref{lem:cpschwarz}(b). In Step~2 the bounds just stated replace Proposition~\ref{prop:cptrapcpt}(b). In Step~3, Lemma~\ref{lem:cpjets} applies with the constants $a'$, $\hat b$, $C_{\hat b}$, and Proposition~\ref{prop:cpsubconv} applies with $\kappa_0:=1-K'_{\max}>0$, because $1-K_h\ge1-\sup K_h\ge\kappa_0$; it uses exhausting discs with smooth boundary rather than geodesic balls, so it applies although $(\mathbb D,h)$ need not be a Cartan--Hadamard surface. Steps~4--7 go through with these bounds, the inclusions $N_{a'}\subset\Omega_n\subset N_{\hat b}$, and the completeness of $h$. This gives a normalized realization $f_\infty$ of $h$ with complete induced metric, whose convex set $\Omega_\infty$ satisfies $N_{a'}\subset\Omega_\infty\subset N_{\hat b}$ and $\partial_\infty\Omega_\infty=\bar D^+$; so $f_\infty(\mathbb D)$ lies within distance $\hat b$ of the plane $P$ bounded by its ideal circle $C$. By Proposition~\ref{prop:cplower}, applied with the constant $\eps$ of Theorem~13, its tangent planes are at distance at least $a(\eps)$ from $P$.

\emph{Uniqueness.} Since $K_h\ge-1/\eps$ and $K_h\le-\delta$ outside a compact set, any two realizations of $h$ are congruent by Theorem~\ref{thm:cpC}.
\end{proof}

\begin{remark}\label{rem:cpU}
In the proof of Theorem~13, the convex pole is used only to obtain the uniform bound~\eqref{eq:cpU}. For every $h\in\mathfrak E$ whose approximants of Proposition~\ref{prop:cponeside} satisfy~\eqref{eq:cpU}, the part of the proof after~\eqref{eq:cpU} gives a realization of $h$ at bounded distance from its plane, with complete induced metric, and it is unique up to congruence by Theorem~\ref{thm:cpC}; so for complete metrics conformal to the disc with $-1/\eps\le K_h<1$, $K_h\le-\delta<0$ outside a compact set, and closed geodesics longer than $2\pi$, existence reduces to~\eqref{eq:cpU}. The functions of Lemma~\ref{lem:cptent} obtain the first alternative of Lemma~\ref{lem:cpsuper} from the strict convexity of the geodesic circles about the pole. By the argument of Lemma~\ref{lem:cppole}(a), a region exhausted by strictly convex sublevel sets of a function contains no closed geodesic; so compact regions of positive curvature carrying closed geodesics, which the class $\mathfrak E$ allows, cannot be treated by functions of this shape, and~\eqref{eq:cpU} is open for them.
\end{remark}

\subsection{Uniqueness under bounded geometry}\label{sec:cpbg}

\begin{theorem}\label{thm:cpF}
Let $h$ be a complete Riemannian metric on $\mathbb D$ with bounded derivatives in the sense of~\cite[Definition~1.10]{Schlenker20} (\S\ref{sec:cpnormal}), and with $-1/\eps\le K_h\le0$ for some $\eps>0$. Then:
\begin{enumerate}[label=(\roman*)]
\item every realization of $h$ lies within bounded distance of the plane bounded by its ideal circle;
\item every realization of $h$ has principal curvatures in an interval $[k_0,k_1]$ with $0<k_0\le k_1<\infty$;
\item any two realizations of $h$ are congruent.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:cpF} asserts no existence; for metrics with $\sup K_h=0$, existence is open (Section~\ref{sec:remarks}). Its proof uses the two compactness theorems of~\cite{Schlenker96}, Th\'eor\`emes~5.5 and~5.6.

In this subsection $h$ is a complete metric on $\mathbb D$ with bounded derivatives, $h=e^{2u}h_0$ with $|\nabla^k_{h_0}u|_{h_0}\le C_k$ for all $k\ge0$, unless weaker hypotheses are stated. For a realization $f$ of $h$ with $S=f(\mathbb D)=\partial\Omega$ we write $0<\kappa_{\min}\le\kappa_{\max}$ for the principal curvatures of $S$ at a point. Since $\det B=1/(1-K_h)$ and $K_{\mathrm I}=-1+\det B=K_h/(1-K_h)$, the bounds $-1/\eps\le K_h\le0$ give $\eps/(1+\eps)\le\kappa_{\min}\kappa_{\max}\le1$ and $K_{\mathrm I}\le0$.

\emph{Bounded principal curvatures.} Besides Theorem~\ref{thm:cpsch96} we use the following compactness theorem, which has no hypothesis on the mean curvature.

\begin{theorem}[{\cite[Th\'eor\`eme~5.6]{Schlenker96}}]\label{thm:cpsch96b}
Let $X$ be a simply connected Lorentzian $3$-manifold of constant curvature, for instance $\dS^3$. Let $F_n\colon O\to X$ be uniformly elliptic spacelike immersions of a disc $O$, in the sense of Theorem~\ref{thm:cpsch96}, whose induced metrics $F_n^*g_X$ converge in $C^\infty$ to a metric $g_\infty$. Let $x_n\to x_\infty$ be points such that the $1$-jets $j^1F_n(x_n)$ converge, but such that $(F_n)$ does not converge in $C^\infty$ on any neighbourhood of $x_\infty$. Then, after passing to a subsequence, there are a maximal geodesic $\gamma$ of $(O,g_\infty)$ through $x_\infty$ and a geodesic segment $\Gamma$ of $X$ such that $F_n|_\gamma$ converges to an isometry onto $\Gamma$.
\end{theorem}

We use the conclusion in pointwise form: $F_n(\gamma(t))\to\Gamma(t)$ for every $t$, with $\gamma$ and $\Gamma$ parametrized by arc length; the maximality of $\gamma$ gives a fold along an interval of length greater than $\pi$. For $X=\dS^3$ and spacelike $F_n$, $\Gamma$ is an arc of a great circle $\cos t\,e_1+\sin t\,e_2$, with $e_1,e_2$ orthonormal spacelike vectors.

\emph{Recentring.} Let $f$ be a realization of $h$ and $x_n\in\mathbb D$. Choose M\"obius isometries $m_n$ of $(\mathbb D,h_0)$ with $m_n(0)=x_n$, and isometries $A_n$ of $\Hy^3$ with $A_nf(x_n)=p_0$ and $A_n\nu(f(x_n))=\nu_0$, where $p_0\in\Hy^3$ and $\nu_0\in\dS^3\cap p_0^\perp$ are fixed. The functions $u\circ m_n$ satisfy the same bounds as $u$, so after extraction $u\circ m_n\to u_\infty$ in $C^\infty$ on compact sets, and $g_\infty:=e^{2u_\infty}h_0$ is a complete metric with $e^{-2C_0}h_0\le g_\infty\le e^{2C_0}h_0$, whose curvature satisfies the same bounds as $K_h$. The maps $F_n:=A_n\circ\hat f\circ m_n$ are the polar maps of the surfaces $A_nS$, with $F_n^*g_{\dS^3}=m_n^*h\to g_\infty$ in $C^\infty$ on compact sets and $F_n(0)=\nu_0$. Their $1$-jets at $0$ lie in a compact set, because $dF_n(0)$ is a linear isometry from $(T_0\mathbb D,(m_n^*h)(0))$ onto the plane orthogonal to $p_0$ and $\nu_0$ (Lemma~\ref{lem:cppolar}). So after extraction the $1$-jets converge, and $A_n\Omega\to\Omega_\infty$ locally in Hausdorff distance, with $p_0\in\Omega_\infty$. Let $O_*:=B_{h_0}(0,R_*)$ with $R_*:=2\pi e^{C_0}$. Each half of a maximal $g_\infty$-geodesic of $O_*$ through $0$ either has infinite length or leaves every compact subset of $O_*$, so it has length at least $e^{-C_0}R_*=2\pi$. If $K_h\le1-\eps$, the maps $F_n|_{O_*}$ are uniformly elliptic, Theorem~\ref{thm:cpsch96b} applies to them at the points $x_n:=0$, and so does Theorem~\ref{thm:cpsch96} wherever the integrals of their mean curvatures are bounded.

\begin{lemma}\label{lem:cpfoldplanes}
Let $\Omega_n$ be closed convex subsets of $\Hy^3$ with smooth boundaries, and let $F_n$ be maps from an interval $J$ of length greater than $\pi$ to $\dS^3$ such that $F_n(t)$ is the outward normal of $\Omega_n$ at some point of $\partial\Omega_n$. Suppose that $F_n(t)\to\cos t\,e_1+\sin t\,e_2$ for every $t\in J$, where $e_1,e_2$ are orthonormal spacelike vectors. Then every local Hausdorff limit of the $\Omega_n$ is contained in $\mathcal L:=\Hy^3\cap\{e_1,e_2\}^\perp$, which is empty or a complete geodesic.
\end{lemma}

\begin{proof}
Let $z$ be a limit of points $z_n\in\Omega_n$. Since $\Omega_n\subset H_{F_n(t)}$, we get $\langle z,\cos t\,e_1+\sin t\,e_2\rangle\le0$ for all $t\in J$. Writing $z=a\,e_1+b\,e_2+w$ with $w\perp e_1,e_2$, this says $a\cos t+b\sin t\le0$ on an interval of length greater than $\pi$, which forces $a=b=0$. The plane $\{e_1,e_2\}^\perp$ has signature $(1,1)$, so it meets $\Hy^3$ in the empty set or in a geodesic.
\end{proof}

\begin{lemma}\label{lem:cpnoray}
Let $h$ be as in this subsection with $-1/\eps\le K_h\le1-\eps$, let $f$ be a realization of $h$, and let $\Omega_\infty$ be a local Hausdorff limit of $A_n\Omega$ for isometries $A_n$ of $\Hy^3$. Then $\Omega_\infty$ is not a geodesic ray.
\end{lemma}

\begin{proof}
Suppose that $\Omega_\infty=\{r(t)=\cosh t\,q+\sinh t\,e_0:t\ge0\}$, with $e_0\perp q$ a unit vector. At $r(t)$ with $t>0$, a supporting plane $\nu$ of $\Omega_\infty$ satisfies $\nu\perp r(t)$ and $\langle\nu,r(t\pm\tau)\rangle\le0$ for small $\tau>0$, hence $\nu\perp r'(t)$; so $\nu$ lies in the great circle $\Gamma_r:=\mathrm{span}(q,e_0)^\perp\cap\dS^3$. Consequently, a supporting plane of $\Omega_\infty$ whose normal is not in $\Gamma_r$ touches $\Omega_\infty$ only at $q$. Put $\nu_1:=-e_0$. Then $\nu_1\notin\Gamma_r$, and $\nu_1^\perp\cap\Omega_\infty=\{q\}$, since $\langle r(t),\nu_1\rangle=-\sinh t$.

We find points $y_n\in\partial(A_n\Omega)$ with $y_n\to q$ and $\nu(y_n)\to\nu_1$. For $s\in\R$ put $\nu_s:=\cosh s\,\nu_1+\sinh s\,q$; the planes $\nu_s^\perp$ are the level sets $\{F=\tanh s\}$ of $F(z):=\langle z,\nu_1\rangle/(-\langle z,q\rangle)$, and they are orthogonal to the geodesic through $q$ in the direction $\nu_1$. Let $a_n\in A_n\Omega$ with $a_n\to q$, and $\tau_n:=\sup_{A_n\Omega}F\ge F(a_n)\to0$. If $w_n\in A_n\Omega$ and $F(w_n)\ge-o(1)$, then $d(w_n,q)\to0$. Indeed, otherwise $d(w_n,q)\ge2d_1$ along a subsequence, for some $d_1\in(0,\frac12]$, so $d(a_n,w_n)\ge d_1$ for large $n$; write the segment $[a_n,w_n]$ as $\{\cosh t\,a_n+\sinh t\,e_n:0\le t\le T_n\}$, so that $\langle w_n,\nu_1\rangle=\alpha_n\cosh T_n+\beta_n\sinh T_n$ with $\alpha_n=\langle a_n,\nu_1\rangle\to0$ and $\beta_n=\langle e_n,\nu_1\rangle$. Since $\langle w_n,\nu_1\rangle\ge-o(1)\cosh d(w_n,q)$ and $\coth T_n\le\coth d_1$, we get $\beta_n\ge-o(1)$, so a limit $e$ of the $e_n$ satisfies $\langle e,\nu_1\rangle\ge0$. Then the point $\cosh(d_1)\,q+\sinh(d_1)\,e$ lies in $\Omega_\infty\cap\{\langle\cdot,\nu_1\rangle\ge0\}=\{q\}$, although it is at distance $d_1$ from $q$, a contradiction. Hence $\tau_n\to0$. The supremum $\tau_n$ is attained for large $n$: otherwise, for infinitely many $n$, maximizing sequences leave every compact set, and we could choose $w_n\in A_n\Omega$ with $F(w_n)\ge\tau_n-1/n\ge F(a_n)-1/n$ and $d(w_n,q)\ge1$, contrary to what we just proved. So there are maximizers $y_n$, and $F(y_n)=\tau_n\ge-o(1)$ gives $y_n\to q$. The plane $\nu_{s_n}^\perp$ with $\tanh s_n=\tau_n$ supports $A_n\Omega$ at $y_n$; so it is the tangent plane there, and $\nu(y_n)=\nu_{s_n}\to\nu_1$.

Now recentre the conformal parameter at the points corresponding to $y_n$, keeping $A_n$. As in the recentring paragraph, after extraction the polar maps $F_n'$ converge on compact sets in the sense of metrics, with $F_n'(0)=\nu(y_n)\to\nu_1$, and their $1$-jets at $0$ converge. If a subsequence converges in $C^\infty$ near $0$, the limit $F_\infty'$ is an isometric immersion of a neighbourhood $U$ of $0$ for the limit metric $g_\infty'$; the future normals $N_n(y)$, which are points of $\partial(A_n\Omega)$, converge to points $N_\infty(y)\in\Omega_\infty$, and $F_\infty'(y)^\perp$ supports $\Omega_\infty$ at $N_\infty(y)$. Since $F_\infty'(0)=\nu_1\notin\Gamma_r$ and $\Gamma_r$ is closed, $F_\infty'(y)\notin\Gamma_r$ for $y$ near $0$, so $N_\infty(y)=q$. Thus $F_\infty'$ maps a neighbourhood of $0$ isometrically into the totally geodesic unit sphere $q^\perp\cap\dS^3$, and $K_{g_\infty'}\equiv1$ there, which contradicts $K_{g_\infty'}\le1-\eps$. Otherwise, Theorem~\ref{thm:cpsch96b} on $O_*$ gives a fold geodesic $\gamma'$ through $0$ of length at least $4\pi$ and a great circle $\Gamma'$ through $\nu_1$ with $F_n'(\gamma'(t))\to\Gamma'(t)$. By Lemma~\ref{lem:cpfoldplanes}, $\Omega_\infty\subset\mathrm{span}(\Gamma')^\perp\cap\Hy^3$; as $\Omega_\infty$ is a ray spanning $\mathrm{span}(q,e_0)$, $\mathrm{span}(\Gamma')^\perp=\mathrm{span}(q,e_0)$, so $\Gamma'=\Gamma_r$ and $\nu_1\in\Gamma_r$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:cpblowup}
Let $h$ be as in this subsection with $-1/\eps\le K_h\le1-\eps$, let $f$ be a realization of $h$, and let $x_n\in\mathbb D$ with $\kappa_{\max}(f(x_n))\to\infty$. Recentre at $x_n$. Then, after extraction, $A_n\Omega$ converges locally in Hausdorff distance to a complete geodesic $\mathcal L$ through $p_0$, and the polar maps fold along a $g_\infty$-geodesic $\gamma$ through $0$ of length at least $4\pi$ onto the great circle $\Gamma:=\mathrm{span}(\mathcal L)^\perp\cap\dS^3$, with $F_n(\gamma(t))\to\Gamma(t)$.
\end{lemma}

\begin{proof}
If a subsequence of $(F_n)$ converges in $C^\infty$ near $0$, the limit is an isometric immersion whose shape operator at $0$ is the limit of the shape operators $\hat B_n(0)=B^{-1}(f(x_n))$ (Lemma~\ref{lem:cppolar}); it is positive semidefinite with determinant $1-K_{g_\infty}(0)\ge\eps$, hence has finite eigenvalues. Then $1/\kappa_{\min}(f(x_n))$ is bounded; since $\det B=1/(1-K_h)\le1/\eps$, also $\kappa_{\max}(f(x_n))=\det B/\kappa_{\min}(f(x_n))$ is bounded, which contradicts $\kappa_{\max}(f(x_n))\to\infty$. Hence Theorem~\ref{thm:cpsch96b} applies on $O_*$ and gives a fold geodesic $\gamma$ through $0$ of length at least $4\pi$ onto a great circle $\Gamma$, and Lemma~\ref{lem:cpfoldplanes} gives $\Omega_\infty\subset\mathcal L:=\mathrm{span}(\Gamma)^\perp\cap\Hy^3$. The convex set $A_n\Omega$ is unbounded, so it contains a geodesic ray from $p_0$; such rays subconverge, so $\Omega_\infty$ contains a ray from $p_0$, and $\Omega_\infty$ is a ray or all of $\mathcal L$. Lemma~\ref{lem:cpnoray} excludes the ray.
\end{proof}

\begin{proposition}\label{prop:cptubes}
In the situation of Lemma~\ref{lem:cpblowup}, parametrize $\mathcal L$ by arc length with $\mathcal L(0)=p_0$, let $Q_s$ be the plane through $\mathcal L(s)$ orthogonal to $\mathcal L$, and for $y\in\Hy^3$ let $e(y)$ be the unit normal at $y$ of the plane $Q_s$ through $y$, oriented by increasing $s$. Put $S_n:=A_nS$ and $\Omega_n:=A_n\Omega$, and fix $R_1>2$. Then for every $s$ with $|s|\le R_1-2$ and all large $n$:
\begin{enumerate}[label=(\alph*)]
\item $\Omega_n\cap Q_s$ is a compact convex disc whose diameter tends to $0$, and $S_n$ is transverse to $Q_s$; the curve $c_n:=S_n\cap Q_s$ is a smooth convex Jordan curve whose length tends to $0$, and it bounds a compact disc $\Delta_n\subset S_n$;
\item the tilt $\beta:=\arcsin\langle\nu,e\rangle$ satisfies $\sup_{S_n\cap B(p_0,R_1)}|\beta|\to0$;
\item $\int_{c_n}|\kappa_g|\,ds\to0$, where $\kappa_g$ is the geodesic curvature of $c_n$ in $(S_n,\mathrm I)$; hence $\int_{\Delta_n}K_{\mathrm I}\,dA_{\mathrm I}\to2\pi$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For large $n$, $\Omega_n\cap\bar B(p_0,R_1)$ lies in the $\delta_n$-neighbourhood of $\mathcal L$, and every point of $\mathcal L\cap B(p_0,R_1)$ is within $\delta_n$ of $\Omega_n$, with $\delta_n\to0$. So $\Omega_n$ has points near $\mathcal L(s-1)$ and near $\mathcal L(s+1)$, strictly on both sides of $Q_s$, and the segment between them meets $Q_s$ near $\mathcal L(s)$. Hence $Q_s$ is not a supporting plane of $\Omega_n$: $S_n$ is transverse to $Q_s$, since a tangent plane of $S_n$ is a supporting plane, and the section $\Omega_n\cap Q_s$ has nonempty relative interior. A point of $\Omega_n\cap Q_s$ at distance greater than $2\delta_n$ from $\mathcal L(s)$ would be joined to a point of $\Omega_n\cap Q_s$ near $\mathcal L(s)$ by a segment in $\Omega_n\cap Q_s$, which would contain points of $\Omega_n\cap B(p_0,R_1)$ outside the $\delta_n$-neighbourhood of $\mathcal L$; so the section has diameter at most $2\delta_n+o(1)\to0$. Its relative boundary $c_n=S_n\cap Q_s$ is a convex Jordan curve, smooth by transversality, contained in a disc of radius tending to $0$, so its length tends to $0$. Since $S_n$ is a properly embedded disc, $S_n\setminus c_n$ has exactly one component with compact closure, which is the disc $\Delta_n$.

(b) Let $y_n\in S_n\cap\bar B(p_0,R_1)$. After extraction, $y_n\to\mathcal L(s^*)$ with $|s^*|\le R_1$, and $\nu(y_n)\to\nu$. Since $\Omega_n\subset H_{\nu(y_n)}$ and $\mathcal L(s^*\pm\tau)$ are limits of points of $\Omega_n$ for small $\tau>0$, we get $\langle\mathcal L(s^*),\nu\rangle=0$ and $\langle\mathcal L(s^*\pm\tau),\nu\rangle\le0$. The function $s\mapsto\langle\mathcal L(s),\nu\rangle$ has the form $\alpha\cosh(s-s^*)+\alpha'\sinh(s-s^*)$ with $\alpha=0$, so $\alpha'\sinh(\pm\tau)\le0$ forces $\alpha'=0$, and $\nu\perp\mathrm{span}(\mathcal L)$. For $y$ on $\mathcal L$ and $\nu\perp\mathrm{span}(\mathcal L)$, $\langle\nu,e(y)\rangle=0$; by continuity and compactness, $\sup|\langle\nu,e\rangle|\to0$ on $S_n\cap\bar B(p_0,R_1)$.

(c) Along $c_n$, the normal $\nu$ is orthogonal to the tangent of $c_n$, so $\nu=\cos\beta\,n_Q+\sin\beta\,e$, where $n_Q$ is the outward unit conormal of $c_n$ in $Q_s$; the unit conormal of $c_n$ in $S_n$ is then $\pm(-\sin\beta\,n_Q+\cos\beta\,e)$. The curvature vector of $c_n$ in $\Hy^3$ is $-\kappa_Qn_Q$, where $\kappa_Q>0$ is its geodesic curvature in the totally geodesic plane $Q_s$. Projecting onto the conormal gives $|\kappa_g|=\kappa_Q|\sin\beta|$. For a closed convex curve in the hyperbolic plane, $\int\kappa_Q\,ds=2\pi+\mathrm{Area}$ by the Gauss--Bonnet theorem, so $\int_{c_n}|\kappa_g|\,ds\le\sup|\sin\beta|\,(2\pi+\mathrm{Area}(\Omega_n\cap Q_s))\to0$ by~(a) and~(b). The Gauss--Bonnet theorem on the disc $\Delta_n$ gives $\int_{\Delta_n}K_{\mathrm I}\,dA_{\mathrm I}=2\pi-\int_{c_n}\kappa_g\,ds\to2\pi$.
\end{proof}

\begin{proposition}\label{prop:cpcurvbound}
Let $h$ be complete on $\mathbb D$ with bounded derivatives and $-1/\eps\le K_h\le0$, and let $f$ be a realization of $h$. Then $k_1:=\sup_S\kappa_{\max}<\infty$, and the principal curvatures of $f$ lie in $[k_0,k_1]$ with $k_0:=\eps/((1+\eps)k_1)>0$.
\end{proposition}

\begin{proof}
Put $\eps':=\min(\eps,\frac12)$, so that $-1/\eps'\le K_h\le1-\eps'$. If $\kappa_{\max}$ is unbounded, choose $x_n$ with $\kappa_{\max}(f(x_n))\to\infty$. By Lemma~\ref{lem:cpblowup} and Proposition~\ref{prop:cptubes}(c), applied with $\eps'$, the discs $\Delta_n\subset A_nS$ satisfy $\int_{\Delta_n}K_{\mathrm I}\,dA_{\mathrm I}\to2\pi$. But $K_{\mathrm I}=K_h/(1-K_h)\le0$, so these integrals are nonpositive, a contradiction. The lower bound follows from $\kappa_{\min}\kappa_{\max}=\det B\ge\eps/(1+\eps)$.
\end{proof}

\emph{Blow-up at points far from the plane.}

\begin{lemma}\label{lem:cpOYpen}
Let $F\in C^2(P)$ with $F^*:=\sup F<\infty$, and let $\eta>0$. Then there is $\bar p\in P$ with $F(\bar p)>F^*-2\eta$, $|dF(\bar p)|_{g_P}\le\eta$, $\mathrm{Hess}\,F(\bar p)\le\eta C_P\,g_P$ for an absolute constant $C_P$, and $F(p)\le F(\bar p)+\eta\,d_P(p,\bar p)$ for all $p\in P$.
\end{lemma}

\begin{proof}
Choose $p_1$ with $F(p_1)>F^*-\eta$, and let $\zeta:=(1+d_P(\cdot,p_1)^2)^{1/2}$. It is smooth and $1$-Lipschitz, and since $\mathrm{Hess}\,d=\coth d\,(g_P-dd\otimes dd)$ for $d=d_P(\cdot,p_1)$, $\mathrm{Hess}\,\zeta\le(d\coth d/\zeta)\,g_P\le C_Pg_P$. The function $F-\eta\zeta$ tends to $-\infty$ at infinity, so it attains its maximum at some $\bar p$. Then $F(p)-\eta\zeta(p)\le F(\bar p)-\eta\zeta(\bar p)$, so $F(p)\le F(\bar p)+\eta(\zeta(p)-\zeta(\bar p))\le F(\bar p)+\eta\,d_P(p,\bar p)$; moreover $dF(\bar p)=\eta\,d\zeta(\bar p)$ and $\mathrm{Hess}\,F(\bar p)\le\eta\,\mathrm{Hess}\,\zeta(\bar p)$; and $F(\bar p)\ge F(p_1)-\eta\zeta(p_1)+\eta\zeta(\bar p)\ge F(p_1)-\eta>F^*-2\eta$.
\end{proof}

In the upper half-space model with coordinates $(c,t)$, $c\in\R^2$, $t>0$, recall the half-balls $D(c,\rho)$ of~\S\ref{sec:conv} (written there with radius $r$), whose boundary hemispheres $\partial D(c,\rho)$ are planes, and let $B_E(R):=\{|c|<R\}$. A subset of $\Hy^3$ is \emph{upward closed} if it contains $(c,t')$ whenever it contains $(c,t)$ and $t'\ge t$. By Remark~\ref{rem:cpslicings}, the plane $\partial D(c,\rho)$ is the point of the parabolic slicing of $\dS^3$ with coordinates $(c,-\log\rho)$; so for a strictly convex surface whose tangent planes are the hemispheres $\partial D(c,\rho(c))$, parametrized by the centre $c$, the third fundamental form is
\begin{equation}\label{eq:cpdome}
h=\frac{|dc|^2-d\rho\otimes d\rho}{\rho^2},\qquad\text{equivalently}\qquad|dc|^2=\rho^2(h+dr\otimes dr),\quad r=\log\rho.
\end{equation}

\begin{proposition}\label{prop:cpdomefn}
Let $h$ be complete on $\mathbb D$ with $K_h\ge-1/\eps$, let $f$ be a normalized realization of $h$ with $\sup v=\infty$, and put $a:=a(\eps)$. Let $\eta_k\to0$, and let $p_k\in P$ be the points of Lemma~\ref{lem:cpOYpen} for $F:=w=\log\tanh(v/2)$, transported to $P$ by $\varphi$, and $\eta=\eta_k$. Then $v(p_k)\to\infty$ and $\mu(p_k)\to1$, and with $s_k:=\cosh v(p_k)\to\infty$ there are isometries $A_k$ of $\Hy^3$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $A_k$ maps a point of $C$ to $\infty$, $P$ onto the vertical plane $\{c_2=s_k\}$, $H^+$ onto $\{c_2>s_k\}$, and the tangent plane of $S$ with foot $p_k$ onto the hemisphere $\partial D(0,1)$.
\item $A_k\Omega$ is upward closed. For every $c\in U_k:=\{c_2<s_k\}$, the hemisphere $\partial D(c,\rho_k(c))$ with $\rho_k(c):=\dist_E((c,0),A_k\Omega)$ is the tangent plane of $S_k:=A_kS$ at exactly one point $z_k(c)$, and $\rho_k(c)\le(s_k-c_2)/\cosh a$. Every tangent plane of $S_k$ is of this form, and $c\mapsto z_k(c)$ is a diffeomorphism from $U_k$ onto $S_k$.
\item $\rho_k$ is $1$-Lipschitz, $\rho_k(0)=1$, and for every $R>0$, $\min_{|c|\le R}\rho_k(c)\ge1-2R\eta_k-O_R(1/s_k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $w(p_k)\to\sup w=0$, $v(p_k)\to\infty$; since $|dw(p_k)|\le\eta_k$, $\mu(p_k)=(1-|dw|^2)^{-1}\to1$ by Lemma~\ref{lem:cpfromP}(i). (i) After an isometry sending a point of $C$ to $\infty$, $P$ is a vertical plane, the tangent plane with foot $p_k$ is a hemisphere on the side of $P$ opposite to $H^+$, and a similarity fixing $\infty$ normalizes it to $\partial D(0,1)$ and $P$ to $\{c_2=s\}$ with $s>1$. The distance between the vertical plane $\{c_2=s\}$ and a hemisphere of radius $\rho$ centred at horizontal distance $s$ from it is $\mathrm{arcosh}(s/\rho)$, so $s=\cosh v(p_k)$.

(ii) The point $\infty$ lies in $\partial_\infty(A_k\Omega)$, and a closed convex set contains the geodesic rays from its points to its ideal points, so $A_k\Omega$ is upward closed. A tangent plane of $S_k$ is not vertical: it would contain the vertical ray from its point of contact, which lies in $A_k\Omega$ and hence in $S_k$, contradicting strict convexity. So it is a hemisphere $\partial D(c,\rho)$ whose open half-ball misses $A_k\Omega$; by Lemma~\ref{lem:cpnormal}(a),(b) it is ultraparallel to $\{c_2=s_k\}$, so $c\in U_k$ and $\rho<s_k-c_2$, and by Proposition~\ref{prop:cplower} its distance $\mathrm{arcosh}((s_k-c_2)/\rho)$ from $A_kP$ is at least $a$, that is $\rho\le(s_k-c_2)/\cosh a$; since it touches $A_k\Omega$, $\rho=\rho_k(c)$. Conversely, let $V$ be the set of $c\in U_k$ for which $\rho_k(c)$ is attained at a point of $A_k\Omega$. By Lemma~\ref{lem:cpnormal}(a), the closure of $A_k\Omega$ in the closed upper half-space meets $\{t=0\}$ only in $\{c_2\ge s_k\}$, at Euclidean distance $s_k-c_2$ from $(c,0)$. If $c\in V$, the hemisphere $\partial D(c,\rho_k(c))$ supports $A_k\Omega$ at the point where $\rho_k(c)$ is attained, so it is a tangent plane of $S_k$ and $\rho_k(c)\le(s_k-c_2)/\cosh a$. Now $0\in V$; $V$ is open in $U_k$, because for $c'$ near $c\in V$ we have $\rho_k(c')\le\rho_k(c)+|c-c'|<s_k-c'_2$, so a minimizing sequence for $c'$ cannot accumulate at $\{t=0\}$; and $V$ is closed in $U_k$, because the points where $\rho_k(c_j)$ is attained, for $c_j\in V$ converging in $U_k$, stay in a compact subset of $\Hy^3$ by the same bound. So $V=U_k$. The point of contact $z_k(c)$ is unique by Lemma~\ref{lem:cpnormal}(d). The map $z\mapsto c(z)$, assigning to a point of $S_k$ the centre of its tangent plane, is smooth, it is the inverse of $c\mapsto z_k(c)$, and it is an immersion by~\eqref{eq:cpdome}; so it is a diffeomorphism.

(iii) As a distance function, $\rho_k$ is $1$-Lipschitz, and $\rho_k(0)=1$ by~(i). For $c\in U_k$, the hemisphere $\partial D(c,\rho_k(c))$ has distance $v=\mathrm{arcosh}((s_k-c_2)/\rho_k(c))$ from $A_kP$, its foot on $A_kP$ is $(c_1,s_k,T)$ with $T:=((s_k-c_2)^2-\rho_k(c)^2)^{1/2}$, and $e^{-v}=\rho_k(c)/((s_k-c_2)+T)$. In the coordinates $(c_1,t)$ of $A_kP$, $g_P=(dc_1^2+dt^2)/t^2$. For $|c|\le R$ and $k$ large we have $\rho_k(c)\le1+R$, $T(c)=s_k(1+O_R(1/s_k))$ and $|T(c)-T(0)|\le|c_2|+O_R(1/s_k)$, so the feet of the tangent planes with centres $c$ and $0$ are at $g_P$-distance at most $2R/s_k$; the latter foot is $A_kp_k$. By Lemma~\ref{lem:cpOYpen}, $W:=-w=2\,\mathrm{artanh}(e^{-v})$ satisfies $W(c)\ge W(0)-2R\eta_k/s_k$, where $W(c)$ denotes the value at the foot of $\partial D(c,\rho_k(c))$. Since $W(c)=\rho_k(c)(1+O_R(1/s_k))/s_k$ and $W(0)=(1+O(1/s_k))/s_k$, multiplying by $s_k$ gives~(iii).
\end{proof}

\begin{proposition}\label{prop:cpC0limit}
In the situation of Proposition~\ref{prop:cpdomefn}, after extraction $\rho_k\to\rho_\infty$ locally uniformly on $\R^2$, and:
\begin{enumerate}[label=(\alph*)]
\item $\rho_\infty$ is $1$-Lipschitz and $\rho_\infty\ge1$;
\item $A_k\Omega\to\Omega_\infty:=\bigcap_{c\in\R^2}(\Hy^3\setminus D(c,\rho_\infty(c)))$ locally in Hausdorff distance; $\Omega_\infty$ is closed, convex and upward closed, $\Omega_\infty\subset\{t\ge1\}$, $\partial_\infty\Omega_\infty=\{\infty\}$, and $\dist_E((c,0),\Omega_\infty)=\rho_\infty(c)$ for every $c$;
\item the points $z_k(0)$ converge to $(0,0,1)\in\partial\Omega_\infty$;
\item at every point $c$ where $\rho_\infty$ is differentiable, $\partial D(c,\rho_\infty(c))$ touches $\Omega_\infty$ at a point of height $\rho_\infty(c)(1-|\nabla\rho_\infty(c)|^2)^{1/2}\ge1$; hence $(1-|\nabla\rho_\infty(c)|^2)^{-1/2}\le\rho_\infty(c)\le1+|c|$.
\end{enumerate}
\end{proposition}

\begin{proof}
The functions $\rho_k$ are $1$-Lipschitz with $\rho_k(0)=1$, and $U_k$ increases to $\R^2$, so a subsequence converges locally uniformly, and~(a) follows from Proposition~\ref{prop:cpdomefn}(iii). Let $\Omega'$ be a local Hausdorff limit of a further subsequence of $A_k\Omega$. If $z=\lim z_k$ with $z_k\in A_k\Omega$, then $|z_k-(c,0)|\ge\rho_k(c)$ for all $c$, hence $|z-(c,0)|\ge\rho_\infty(c)$, so $\Omega'\subset\Omega_\infty\subset\{t\ge1\}$. Next, let $q_k\in A_k\Omega$ be a point nearest to $(c,0)$, so $|q_k-(c,0)|=\rho_k(c)\le1+|c|$. If $t(q_k)\to0$ along a subsequence, then $q_k\to(c',0)$ with $|c'-c|=\rho_\infty(c)$, whereas $A_k\Omega$ misses $D(c',1-o(1))$ by Proposition~\ref{prop:cpdomefn}(iii); so the $q_k$ stay in a compact subset of $\Hy^3$, and their limits lie in $\Omega'$ at Euclidean distance $\rho_\infty(c)$ from $(c,0)$. Hence $\dist_E((c,0),\Omega')=\rho_\infty(c)$. Finally let $z\in\Hy^3\setminus\Omega'$, let $\pi(z)$ be the point of $\Omega'$ nearest to $z$, and consider the supporting plane of $\Omega'$ at $\pi(z)$ orthogonal to $[z,\pi(z)]$. Since $\Omega'$ is upward closed, this plane is a hemisphere or vertical. If it is a hemisphere $\partial D(c,\rho)$, then $\rho=\dist_E((c,0),\Omega')=\rho_\infty(c)$ and $z\in D(c,\rho_\infty(c))$, so $z\notin\Omega_\infty$. If it is vertical, let $e$ be its horizontal unit normal pointing towards $z$, $\pi_h(\cdot)$ the horizontal projection, and $c_j:=\pi_h(\pi(z))+je$; then $\rho_\infty(c_j)=\dist_E((c_j,0),\Omega')\ge j$, while $|z-(c_j,0)|^2=j^2-2j\delta+O(1)$ with $\delta:=(\pi_h(z)-\pi_h(\pi(z)))\cdot e>0$, so $z\in D(c_j,\rho_\infty(c_j))$ for large $j$ and $z\notin\Omega_\infty$. Thus $\Omega'=\Omega_\infty$, independently of the subsequence, which proves~(b), with $\partial_\infty\Omega_\infty=\{\infty\}$ because $\Omega_\infty$ is a nonempty upward closed subset of $\{t\ge1\}$. (c) By Lemma~\ref{lem:cplambert} and $\mu(p_k)\to1$, $z_k(0)$ is within $o(1)$ of the foot on $\partial D(0,1)$ of the common perpendicular with $A_kP$, which is $(0,1/s_k,(1-s_k^{-2})^{1/2})\to(0,0,1)$; this point lies in $\Omega_\infty$ and on $\partial D(0,\rho_\infty(0))$. (d) The function $\rho_\infty$ is the restriction to $\{t=0\}$ of the Euclidean distance to $\Omega_\infty$, and nearest points have $t\ge1$; so a unit vector from $(c,0)$ to a nearest point is determined by its horizontal part, and at a point of differentiability of $\rho_\infty$ the first-order expansion of the distance forces that part to be $-\nabla\rho_\infty(c)$. Hence the nearest point of $\Omega_\infty$ to $(c,0)$ is unique and has horizontal coordinate $c-\rho_\infty\nabla\rho_\infty$, hence height $\rho_\infty(1-|\nabla\rho_\infty|^2)^{1/2}$, which is at least $1$ because $\Omega_\infty\subset\{t\ge1\}$; and $\rho_\infty(c)\le\rho_\infty(0)+|c|$.
\end{proof}

\begin{proposition}\label{prop:cpdomemean}
In the situation of Proposition~\ref{prop:cpdomefn}, regard the third fundamental form $h$ of $S_k$ as a metric on $U_k$ through the diffeomorphism $c\mapsto z_k(c)$, so that $h=(|dc|^2-d\rho_k\otimes d\rho_k)/\rho_k^2$ by~\eqref{eq:cpdome}. Then for every $R>0$ and all large $k$, on $B_E(R)$,
\[
(1-o(1))^2\,\frac{|dc|^2}{(1+|c|)^4}\le h\le(1+o(1))\,|dc|^2,\qquad\int_{B_E(R)}\hat H\,dA_h\le(1+o(1))\,\pi R(2R+1),
\]
where $\hat H=\frac12\mathrm{tr}\,B^{-1}$ is the mean curvature of the polar surface.
\end{proposition}

\begin{proof}
Put $\omega_k:=(|c|^2-\rho_k^2)/2$ (the function $w$ of Theorem~5). The flat-slicing analogues of Lemma~\ref{lem:cpenvelope}(iii) and Proposition~\ref{prop:cpadm}, proved in the same way with $\lambda\equiv1$ (Remark~\ref{rem:cpslicings}; see Lemma~\ref{lem:cuspbranch}), give $B^{-1}=\mu^{-1/2}h^{-1}\mathcal C$ with $\mathcal C=D^2\omega_k/(\rho_k^2(1-|\nabla\rho_k|^2))>0$ and $\mu=(1-|\nabla\rho_k|^2)^{-1}$; moreover $dA_h=(1-|\nabla\rho_k|^2)^{1/2}\rho_k^{-2}\,dc$. By the Sherman--Morrison formula, $h^{-1}=\rho_k^2(I+\nabla\rho_k\nabla\rho_k^T/(1-|\nabla\rho_k|^2))$, and therefore
\[
\hat H\,dA_h=\frac12\Bigl(\Delta\omega_k+\frac{\nabla\rho_k^TD^2\omega_k\nabla\rho_k}{1-|\nabla\rho_k|^2}\Bigr)\rho_k^{-2}\,dc\le\frac{\Delta\omega_k}{2(1-|\nabla\rho_k|^2)\rho_k^2}\,dc,
\]
since $D^2\omega_k>0$ gives $\nabla\rho_k^TD^2\omega_k\nabla\rho_k\le|\nabla\rho_k|^2\Delta\omega_k$. The point $z_k(c)$ has horizontal coordinate $q:=c-\rho_k\nabla\rho_k(c)$, with $|q|\le2R+1$ for $|c|\le R$, and height $\rho_k(1-|\nabla\rho_k|^2)^{1/2}$; it lies outside $D(q,\rho_k(q))$, so by Proposition~\ref{prop:cpdomefn}(iii) its height is at least $1-o(1)$, that is $(1-|\nabla\rho_k|^2)\rho_k^2\ge(1-o(1))^2$ on $B_E(R)$. The divergence theorem gives $\int_{B_E(R)}\Delta\omega_k\,dc\le2\pi R\sup_{\partial B_E(R)}|\nabla\omega_k|$, and $|\nabla\omega_k|=|c-\rho_k\nabla\rho_k|\le2R+1$; this gives the integral bound. The metric bounds follow from the eigenvalues $(1-|\nabla\rho_k|^2)/\rho_k^2$ and $1/\rho_k^2$ of $h$ relative to $|dc|^2$, together with $1-o(1)\le\rho_k\le1+|c|$ on $B_E(R)$.
\end{proof}

\begin{proposition}\label{prop:cpsmoothlimit}
In the situation of Proposition~\ref{prop:cpdomefn}, assume moreover that $h$ has bounded derivatives and $K_h\le1-\eps$. Let $x_k\in\mathbb D$ be the parameters with $f(x_k)=A_k^{-1}z_k(0)$, and let $m_k$ be M\"obius isometries of $(\mathbb D,h_0)$ with $m_k(0)=x_k$; after extraction, $m_k^*h$ converges in $C^\infty$ on compact sets to a complete metric $h_\infty=e^{2u_\infty}h_0$, which is conformally equivalent to the disc. Then, after a further extraction:
\begin{enumerate}[label=(\alph*)]
\item $\rho_k\to\rho_\infty$ in $C^\infty$ on compact subsets of $\R^2$; $z_k(c)\to z_\infty(c)\in\partial\Omega_\infty$, and $c\mapsto z_\infty(c)$ is a smooth embedding of $\R^2$ onto an open subset $S_\infty$ of $\partial\Omega_\infty$; $S_\infty$ is strictly convex, its tangent plane at $z_\infty(c)$ is the hemisphere $\partial D(c,\rho_\infty(c))$, and its third fundamental form in the dome-centre coordinate $c$ is $\delta_\infty:=(|dc|^2-d\rho_\infty\otimes d\rho_\infty)/\rho_\infty^2$;
\item $(\R^2,\delta_\infty)$ is isometric to an open subset of $(\mathbb D,h_\infty)$;
\item $\sup_{\R^2}|\nabla\rho_\infty|=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a), (b). Fix $R>0$. By Proposition~\ref{prop:cpdomemean}, every curve in $B_E(R)$ from $0$ to $\partial B_E(R)$ has $h$-length at least $(1-o(1))\int_0^Rdr/(1+r)^2=(1-o(1))R/(1+R)$, and every curve from a point of $B_E(R/2)$ to $\partial B_E(R)$ has $h$-length at least $r_R:=(1-o(1))(R/2)/(1+R)^2$. Let $\psi_k$ be the inverse dome-centre map composed with $m_k^{-1}$, that is, $\psi_k(c)$ is the recentred parameter of the point $A_k^{-1}z_k(c)$, so that $\psi_k(0)=0$. The maps $\psi_k$ are uniformly Lipschitz from $(B_E(R),|dc|^2)$ to $(\mathbb D,h_0)$, because $h\le(1+o(1))|dc|^2$ on $B_E(R)$ and $h\ge e^{-2C_0}h_0$; so after extraction $\psi_k\to\psi_\infty$ uniformly on $B_E(R)$. Since $e^{-2C_0}h_0\le h\le e^{2C_0}h_0$ in the conformal parameter, there is $r'>0$, depending on $R$ and $C_0$ only, such that for every $c\in B_E(R/2)$ and all large $k$ the $h_0$-disc of radius $2r'$ about $\psi_k(c)$ lies in $\psi_k(B_E(R))$. On the $h_0$-disc of radius $r'$ about $0$, the polar maps of $S_k$ are uniformly elliptic, because $\det\hat B=1-K_h\ge\eps$; their induced metrics converge in $C^\infty$; the integrals of their mean curvatures are bounded by Proposition~\ref{prop:cpdomemean}; and their $1$-jets at $0$ converge after extraction, because their values are the fixed plane $\partial D(0,1)$ and the base points $z_k(0)$ converge by Proposition~\ref{prop:cpC0limit}(c). By Theorem~\ref{thm:cpsch96} they converge in $C^\infty$ near $0$. Every point of $B_E(R/2)$ can be joined to $0$ by a chain of boundedly many points $c_0=0,c_1,\dots,c_N$ of $B_E(R/2)$ such that $\psi_\infty(c_{i+1})$ lies in the $h_0$-disc of radius $r'/2$ about $\psi_\infty(c_i)$; applying Theorem~\ref{thm:cpsch96} successively on the fixed $h_0$-discs of radius $r'$ about the points $\psi_\infty(c_i)$, the polar maps converge in $C^\infty$ on a neighbourhood of $\psi_\infty(\bar B_E(R/2))$. The limit of the $\psi_k$ on $B_E(R/2)$ is then an isometric diffeomorphism from $(B_E(R/2),\delta_\infty)$ onto an open subset of $(\mathbb D,h_\infty)$, where $\rho_\infty$ is now smooth, being the radius of the plane given by the limit polar map. A diagonal extraction over $R$ gives~(a) and~(b), as follows. The limit polar map has positive semidefinite shape operator with determinant $1-K_{h_\infty}\ge\eps$, so the points $z_\infty(c)$ form a strictly convex immersed surface; they lie in $\partial\Omega_\infty$ by Proposition~\ref{prop:cpC0limit}(b),(d). Hence $\Omega_\infty$ is not contained in a plane, so it has nonempty interior and $\partial\Omega_\infty$ is a topological surface. A supporting plane of $\Omega_\infty$ at $z_\infty(c)$ has the immersed surface near $z_\infty(c)$ on one side, so it is its tangent plane $\partial D(c,\rho_\infty(c))$; as distinct $c$ give distinct planes, $c\mapsto z_\infty(c)$ is injective, and its image $S_\infty$ is open in $\partial\Omega_\infty$ by invariance of domain.

(c) Suppose that $|\nabla\rho_\infty|\le\theta_0<1$ on $\R^2$. Then $\delta_\infty\ge(1-\theta_0^2)|dc|^2/\rho_\infty^2\ge(1-\theta_0^2)|dc|^2/(1+|c|)^2$, and $\int^\infty dr/(1+r)=\infty$, so $(\R^2,\delta_\infty)$ is complete. An isometry from a complete connected surface onto an open subset of the connected surface $(\mathbb D,h_\infty)$ is onto, so $(\R^2,\delta_\infty)$ is isometric to $(\mathbb D,h_\infty)$, which is conformally equivalent to the disc. On the other hand, the eigenvalues of $\delta_\infty$ relative to $|dc|^2$ are $(1-|\nabla\rho_\infty|^2)/\rho_\infty^2$ and $1/\rho_\infty^2$, whose ratio lies in $[1-\theta_0^2,1]$, so the identity map from $(\R^2,|dc|^2)$ to $(\R^2,\delta_\infty)$ is quasiconformal, and $(\R^2,\delta_\infty)$ is conformally equivalent to $\C$. An isometry is conformal, so this is a contradiction.
\end{proof}

\begin{lemma}\label{lem:cptilt}
Let $\Omega_\infty\subset\Hy^3$ be a closed convex set with $\infty\in\partial_\infty\Omega_\infty$ in the upper half-space model, and let $p\in\partial\Omega_\infty$. Suppose there are $k_0,r_0,\Lambda>0$ such that, in normal coordinates of $\Hy^3$ of radius $r_0$ centred at $p$, $\partial\Omega_\infty$ contains the graph over a plane $T$ through $p$ of a function $F$ with $F(0)=0$, $dF(0)=0$ and $D^2F(0)\ge k_0$, whose $C^2$-norm and the Lipschitz constant of $D^2F$ are at most $\Lambda$. Then the angle $\beta(p)$ between $T$ and the vertical ray from $p$ to $\infty$ satisfies $\sin\beta(p)\ge c(k_0,r_0,\Lambda)>0$. If $T=\partial D(c,\rho_\infty(c))$, then $\sin\beta(p)=(1-|\nabla\rho_\infty(c)|^2)^{1/2}$.
\end{lemma}

\begin{proof}
The vertical ray from $p$ to $\infty$ lies in $\Omega_\infty$, by convexity and $\infty\in\partial_\infty\Omega_\infty$. In normal coordinates at $p$ it is the straight line $s\mapsto s(\cos\beta\,e+\sin\beta\,\nu_{\mathrm{in}})$, where $e$ is a unit tangent vector and $\nu_{\mathrm{in}}$ the inner unit normal at $p$. Near $p$, the points of $\Omega_\infty$ in the coordinate cylinder over the disc of radius $r_1$ in $T_p\partial\Omega_\infty$ lie on or above the graph of the defining function $F$, even if other parts of $\partial\Omega_\infty$ enter the cylinder. Indeed, $\Omega_\infty$ is not contained in a plane, since $\partial\Omega_\infty$ contains the graph of $F$, so $\partial\Omega_\infty$ is a topological surface in which the graph is open; a segment from $p$ to a point of $\Omega_\infty$ strictly below the graph would pass below the graph at points near which $\partial\Omega_\infty$ coincides with the graph, so it would leave $\Omega_\infty$, contradicting convexity; and $F(y)\ge(k_0/4)|y|^2$ for $|y|\le r_1$, where $r_1:=\min(r_0,3k_0/(2\Lambda))$, by Taylor's formula: $F(y)\ge\frac{k_0}2|y|^2-\frac\Lambda6|y|^3$. So $s\sin\beta\ge(k_0/4)s^2\cos^2\beta$ for $0<s\le r_1$, which gives $\sin\beta\ge(k_0r_1/4)\cos^2\beta$ and hence a positive lower bound for $\sin\beta$. For the last statement: the point of contact of $\partial D(c,\rho)$ has relative height $t/\rho=(1-|\nabla\rho|^2)^{1/2}$ on its hemisphere, so the Euclidean angle between the vertical and the tangent plane there has sine $(1-|\nabla\rho|^2)^{1/2}$; angles are conformally invariant.
\end{proof}

\begin{theorem}\label{thm:cpbgdist}
Let $h$ be a complete metric on $\mathbb D$ with bounded derivatives and $-1/\eps\le K_h\le1-\eps$, and let $f$ be a realization of $h$ whose principal curvatures are bounded above. Then $f$ lies within bounded distance of the plane bounded by its ideal circle.
\end{theorem}

\begin{proof}
Normalize $f$, and suppose that $\sup v=\infty$. Let $\eta_k\to0$, and let $p_k$, $A_k$, $S_k=A_kS$, $\rho_k$, $z_k$, $\rho_\infty$, $\Omega_\infty$ and $z_\infty$ be as in Propositions~\ref{prop:cpdomefn}--\ref{prop:cpsmoothlimit}, which apply since $h$ is complete with bounded derivatives, $-1/\eps\le K_h\le1-\eps$ and $\sup v=\infty$. Let $k_1:=\sup\kappa_{\max}<\infty$; since $\det B=1/(1-K_h)\ge\eps/(1+\eps)$, the principal curvatures lie in $[k_0,k_1]$ with $k_0=\eps/((1+\eps)k_1)$, and $\hat H=\frac12(1/\kappa_{\min}+1/\kappa_{\max})\le1/k_0$.

We first show that $\sup_S|\nabla^m\hat B|_h<\infty$ for every $m$, where $\hat B=B^{-1}$ is the shape operator of the polar map. Otherwise there are points $y_n$ with $|\nabla^m\hat B|(y_n)\to\infty$ for some $m$. Recentre at $y_n$ as in the recentring paragraph. On every $h_0$-disc $O_r$ about $0$, the induced metrics of the polar maps converge in $C^\infty$, their $1$-jets at $0$ converge after extraction, they are uniformly elliptic, and $\int_{O_r}\hat H\,dA_h\le k_0^{-1}e^{2C_0}\,\mathrm{Area}_{h_0}(O_r)$. By Theorem~\ref{thm:cpsch96} they converge in $C^\infty$ near $0$, so $\nabla^m\hat B(y_n)$ stays bounded, a contradiction. Since $B=\hat B^{-1}$ is pinched between $k_0$ and $k_1$, the second fundamental form of $S$ and all its covariant derivatives are bounded, and $\II\ge k_0$; hence there are $r_0,\Lambda>0$ such that at every point $S$ is, in normal coordinates of radius $r_0$, the graph over its tangent plane of a function with $C^3$-norm at most $\Lambda$. These bounds are invariant under isometries, so they hold for every $S_k=A_kS$. Fix $c\in\R^2$. In normal coordinates centred at $z_k(c)$, $S_k$ contains the graph over $\partial D(c,\rho_k(c))$ of a function $F_k$ with $C^3$-norm at most $\Lambda$ on the $r_0$-disc, and $A_k\Omega$ meets the cylinder over the $r_1$-disc only on or above it (proof of Lemma~\ref{lem:cptilt}). As $z_k(c)\to z_\infty(c)$, after extraction the base planes $\partial D(c,\rho_k(c))$ and orthonormal frames at $z_k(c)$ converge, so the normal coordinates converge, and the Arzel\`a--Ascoli theorem gives $F_k\to F_\infty$ in $C^2$, where the $C^2$-norm of $F_\infty$ and the Lipschitz constant of $D^2F_\infty$ are at most $\Lambda$. By Proposition~\ref{prop:cpC0limit}(b) the graph of $F_\infty$ lies in $\Omega_\infty$, and $\Omega_\infty$ meets the cylinder only on or above it, so the graph lies in $\partial\Omega_\infty$; moreover $D^2F_\infty(0)\ge k_0$, and its base plane is $\partial D(c,\rho_\infty(c))$. Lemma~\ref{lem:cptilt} at $z_\infty(c)$ gives $(1-|\nabla\rho_\infty(c)|^2)^{1/2}\ge c(k_0,r_0,\Lambda)$ for every $c\in\R^2$, so $\sup|\nabla\rho_\infty|<1$, which contradicts Proposition~\ref{prop:cpsmoothlimit}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cpF}]
Let $h$ be as in Theorem~\ref{thm:cpF}, and let $f$ be a realization of $h$. By Proposition~\ref{prop:cpcurvbound} the principal curvatures of $f$ lie in $[k_0,k_1]$ with $0<k_0\le k_1<\infty$; this is~(ii). With $\eps':=\min(\eps,\frac12)$, the metric $h$ satisfies $-1/\eps'\le K_h\le1-\eps'$, so Theorem~\ref{thm:cpbgdist} applies and gives~(i). Any two realizations of $h$ therefore lie within bounded distance of the planes of their ideal circles, and they are congruent by Theorem~\ref{thm:cpD}, since $h$ is complete with $K_h\ge-1/\eps$; this is~(iii). Every isometry between the third fundamental forms of two realizations is then induced by an isometry of $\Hy^3$, as explained after Lemma~\ref{lem:cpreduce}.
\end{proof}

The constants $k_0,k_1$ in~(ii) depend on the realization; by~(iii) there is at most one realization up to congruence. In the proof of Theorem~\ref{thm:cpF}, the hypothesis $K_h\le0$ serves only to apply Proposition~\ref{prop:cpcurvbound} (see Section~\ref{sec:remarks} for the case $0<\sup K_h\le1-\eps$).

\subsection{Remarks}\label{sec:cpremarks}
The following necessary condition for a realization at bounded distance from its plane, the property to which Theorem~\ref{thm:cpD} reduces uniqueness (Section~\ref{sec:remarks}), shows that this property is strong.

\begin{proposition}\label{prop:cpbounded}
Let $h$ be a complete metric on $\mathbb D$ with $K_h\ge-1/\eps$, and suppose that $h$ has a normalized realization $f$ with $\sup v=b<\infty$. Put $a=a(\eps)$. Then the foot-point metric $g=\varphi^*g_P$, a complete hyperbolic metric on $\mathbb D$, satisfies
\[
\frac{h}{\sinh^2b}\le g\le\frac{\sinh^2b}{\sinh^4a}\,h.
\]
Hence $(\mathbb D,h)$ is bi-Lipschitz to the hyperbolic plane, and $\mathrm{area}_h(U)\le c_1\,\mathrm{length}_h(\partial U)$, where $c_1=\sinh^3b/\sinh^2a$, for every relatively compact domain $U\subset\mathbb D$ with smooth boundary.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:cplower}, Lemma~\ref{lem:cpnormal}(e) and Lemma~\ref{lem:cplambert}, $a\le v\le\ell\le b$ and $\mu=\cosh^2r=\sinh^2\ell/\sinh^2v\le\sinh^2b/\sinh^2a$. By~\eqref{eq:cpfoot2}, $g=(h+dv\otimes dv)/\sinh^2v$, so $g\ge h/\sinh^2v\ge h/\sinh^2b$ and $g\le\mu h/\sinh^2v\le(\sinh^2b/\sinh^4a)\,h$. The metric $g$ is complete because $\varphi$ is a diffeomorphism onto $P$. In the hyperbolic plane, area $\le$ length for relatively compact domains with smooth boundary; hence $\mathrm{area}_h(U)\le\sinh^2b\,\mathrm{area}_g(U)\le\sinh^2b\,\mathrm{length}_g(\partial U)\le(\sinh^3b/\sinh^2a)\,\mathrm{length}_h(\partial U)$.
\end{proof}

If $-1/\eps\le K_h<0$ with $\sup K_h=0$, the upper trapping gives nothing where $K_h$ is close to $0$, and Proposition~\ref{prop:cpdeep} shows that a realization can go infinitely far from $P$ only along points where $K_h\to0$. In this case no uniform bound of the kind used in~\S\S\ref{sec:cpexist}--\ref{sec:cppole} can hold in general, as the following example shows.

\begin{remark}[a smooth metric with $K<0$, $\sup K=0$, and no realization at bounded distance from its plane]\label{rem:cpsupK0}
Let $\lambda$ be a smooth nondecreasing function on $\R$ with $\lambda=-1$ on $(-\infty,0]$ and $\lambda(\sigma)=-1/\sigma$ for $\sigma\ge2$, let $m(\sigma)=\exp\int_0^\sigma\lambda$, and let $h=d\sigma^2+m^2dx_1^2$ on $\R^2$. Then $K_h=-(\lambda'+\lambda^2)<0$, $K_h\ge-(1+\sup\lambda')$, and $K_h=-2/\sigma^2$ for $\sigma\ge2$, so $\sup K_h=0$. The metric $h$ is complete and has no closed geodesics, and it is conformally equivalent to a half-plane, hence to the disc: the map $(\sigma,x_1)\mapsto(\int_0^\sigma d\tau/m,x_1)$ is conformal, and $\int_{-\infty}^0d\sigma/m<\infty$ while $\int_0^\infty d\sigma/m=\infty$. For the domains $U=[\sigma_1,\sigma_1^2]\times[0,\sigma_1^4]$ with rounded corners, $\mathrm{area}_h(U)$ is of order $\sigma_1^4\log\sigma_1$ while $\mathrm{length}_h(\partial U)$ is of order $\sigma_1^3$, so $h$ satisfies no linear isoperimetric inequality, and by Proposition~\ref{prop:cpbounded} it has no realization within bounded distance of the plane bounded by its ideal circle. Consequently, for Fuchsian approximants $h_n$ of $h$ that agree with $h$ on exhausting balls, satisfy $-1/\eps'\le K_{h_n}\le\kappa<1$, and have closed geodesics longer than $2\pi$, the support functions of the realizations cannot be uniformly bounded: otherwise the part of the proof of Theorem~13 after~\eqref{eq:cpU} would produce a realization of $h$ at bounded distance from its plane. Whether $h$ has a realization at all is open.
\end{remark}

The bounded-distance property fails for some smooth realizations whose third fundamental form is complete with curvature in $[-21/4,0]$ and has no closed geodesics; the data in the following example do not have bounded derivatives, and the example says nothing about uniqueness.

\begin{remark}[a smooth realization at unbounded distance]\label{rem:cpunbounded}
In the upper half-space model $\{(x_1,x_2,t):t>0\}$, let $P=\{x_2=0\}$ and $H^+=\{x_2>0\}$. Let $b_0>0$ with $\sinh b_0\ge2$, and let $\tau\in C^\infty((-\infty,0),(0,\infty))$ satisfy $\tau(x_2)=-x_2/\sinh b_0$ on $[-1,0)$, $\tau\equiv\tau_0:=3/(2\sinh b_0)$ on $(-\infty,-2]$, and $\tau$ concave on $[-2,-1]$ with $|\tau''|\le(1+\eta_0)/\sinh b_0$ for some $\eta_0\in(0,1)$; for instance $\tau''=-\phi_0/\sinh b_0$ on $[-2,-1]$, with $\phi_0\ge0$ smooth, flat at both endpoints, even about $-3/2$, $\int\phi_0=1$ and $\sup\phi_0\le1+\eta_0$ (these conditions make $\tau$ and $\tau'$ match at $-2$ and $-1$). Then $\tau\le3/(2\sinh b_0)$, so $\tau\tau''\ge-\frac32(1+\eta_0)/\sinh^2b_0\ge-\frac38(1+\eta_0)>-1$, and hence $1+\tau'^2+\tau\tau''>0$. Put $\Omega=\bar H^+\cup\{(x_1,x_2,t):x_2<0,\ t\ge\tau(x_2)\}$ and $S=\partial\Omega=\{t=\tau(x_2),\ x_2<0\}$. In the parabolic chart of~\S\ref{sec:cuspchart}, in which planes are affine, $\Omega$ becomes the epigraph of $\phi(x)=|x|^2/2+\tilde\tau(x_2)^2/2$, with $\tilde\tau=\tau$ for $x_2<0$ and $\tilde\tau=0$ for $x_2\ge0$; its Hessian is $\mathrm{diag}(1,1+\tau'^2+\tau\tau'')>0$ for $x_2<0$ and the identity for $x_2>0$, and $\phi$ is $C^1$ across $x_2=0$. So $\Omega$ is closed and convex, and $S$ is a $C^\infty$ strictly convex properly embedded disc with $\partial_\infty S=C$; near the line $\{x_2=t=0\}$, $S$ is the equidistant surface of $P$ at distance $b_0$. Since $\sinh d((x_1,x_2,t),P)=|x_2|/t$ and $\tau$ is bounded, $\sup_Sd(\cdot,P)=\infty$. The principal curvatures of $S$ are $\kappa_1=(1+\tau'^2)^{-1/2}$ and $\kappa_2=(1+\tau'^2+\tau\tau'')(1+\tau'^2)^{-3/2}$; they are continuous and invariant under $x_1$-translations, equal to $\tanh b_0$ near the line and to $1$ on the horospherical part $\{t=\tau_0\}$, so $\det B\in[4/25,1]$, $-21/4\le K_{\III}\le0$, $\III\ge c\,\mathrm I$ for some $c>0$, and $\III$ is complete. Writing $\III=d\sigma^2+m(\sigma)^2dx_1^2$ with $x_1\in\R$, Clairaut's relation $m^2\dot x_1=\mathrm{const}$ shows that every geodesic of $\III$ either has $x_1$ strictly monotone or is a $\sigma$-line, so $\III$ has no closed geodesics. Finally $\III$ contains the flat half-plane $\{t=\tau_0\}$, where $\III=\mathrm I$. Since this half-plane contains discs of area $\pi R^2$ and perimeter $2\pi R$ for every $R$, $\III$ satisfies no linear isoperimetric inequality; hence it does not have bounded derivatives, which would make it bi-Lipschitz to $h_0$, and by Proposition~\ref{prop:cpbounded} it has no realization at bounded distance from its plane, although $S$ itself is a realization at unbounded distance. In particular, bounded derivatives cannot simply be dropped from Theorem~\ref{thm:cpF}(i).
\end{remark}

\emph{Parabolic-invariant data.} For data invariant under a one-parameter group of parabolic isometries preserving $P$, uniqueness among invariant realizations holds with no curvature assumption (Proposition~\ref{prop:cpparab}). In the upper half-space model $\{(x_1,x_2,t):t>0\}$, let $P=\{x_2=0\}$, $H^+=\{x_2>0\}$, and let $T_a(x_1,x_2,t)=(x_1+a,x_2,t)$; the $T_a$ are parabolic isometries fixing $\infty\in C$ and preserving $P$ and $H^+$. On $P$ we use the coordinates $(x_1,\vartheta)$ with $\vartheta=\log t$, so that $g_P=d\vartheta^2+e^{-2\vartheta}dx_1^2$. Let $h$ be a complete metric on $\R^2\cong\mathbb D$ of the form
\[
h=d\sigma^2+m(\sigma)^2dx_1^2,\qquad m>0\text{ smooth},
\]
with the isometric $\R$-action $\tau_a(\sigma,x_1)=(\sigma,x_1+a)$; every complete metric on $\R^2$ with a free proper isometric $\R$-action whose orbits are lines can be written in this form. Then $K_h=-m''/m$, and we put $\lambda=m'/m$ and $s=(1+\lambda^2)^{1/2}$. A realization $f$ of $h$ is \emph{invariant} if $f\circ\tau_a=T_{\kappa a}\circ f$ for all $a$ and some $\kappa>0$; conjugating by a dilation centred at a point of $C\setminus\{\infty\}$, which preserves $P$ and $H^+$ and conjugates each $T_a$ to $T_{ra}$ for a fixed $r>0$, we may assume $\kappa=1$. Invariance always refers to the fixed action $\tau$.

\begin{proposition}\label{prop:cpparab}
Let $f$ be a normalized invariant realization of $h$, with support function $V$. Then $V=V(\sigma)$, and after a translation in $x_1$ the foot-point map is $(\sigma,x_1)\mapsto(x_1,\vartheta(\sigma))$, where $\vartheta$ is a diffeomorphism of $\R$; moreover $\sinh V=m\,e^\vartheta$ and $\sinh^2V\,\vartheta'^2-V'^2=1$. If $\vartheta'>0$, then
\[
\Bigl(\frac{\cosh V}{m}\Bigr)'=\frac sm,\qquad\text{so that}\qquad\cosh V=m\,(c+\Phi),\quad\Phi(\sigma):=\int_{\sigma_0}^\sigma\frac sm\,d\tau,
\]
for a constant $c$, and $e^{2\vartheta}=(c+\Phi)^2-m^{-2}$; if $\vartheta'<0$, the same holds for the reflected data $m(-\sigma)$. Consequently, whatever the curvature of $h$, it has at most one invariant realization up to isometries of $\Hy^3$.
\end{proposition}

\begin{proof}
Since $T_a$ fixes $n$, $V$ is $\tau$-invariant, so $V=V(\sigma)$. The foot-point map $\varphi$ is equivariant, so $\varphi(\sigma,x_1)=(x_1+\alpha(\sigma),\vartheta(\sigma))$, and by~\eqref{eq:cpfoot2}, $\varphi^*g_P=\vartheta'^2d\sigma^2+e^{-2\vartheta}(dx_1+\alpha'd\sigma)^2$ equals $((1+V'^2)\,d\sigma^2+m^2dx_1^2)/\sinh^2V$, which has no $d\sigma\,dx_1$ term; so $\alpha'=0$, and after a translation $\alpha=0$. Comparing coefficients gives $e^{-2\vartheta}=m^2/\sinh^2V$ and $\vartheta'^2=(1+V'^2)/\sinh^2V$; as $\varphi$ is a diffeomorphism onto $P$, $\vartheta$ is a diffeomorphism of $\R$, so $\vartheta'$ has constant sign. From $\vartheta=\log\sinh V-\log m$ we get $\vartheta'=\coth V\,V'-\lambda$, and substituting into $\sinh^2V\,\vartheta'^2-V'^2=1$ gives $V'^2-2\lambda\coth V\,V'+\lambda^2-\sinh^{-2}V=0$, so $V'=\lambda\coth V\pm s/\sinh V$ and $\vartheta'=(\lambda\pm s\cosh V)/\sinh^2V$. Since $s\cosh V>|\lambda|$, $\vartheta'>0$ corresponds to the sign $+$, and then $(\cosh V)'=\sinh V\,V'=\lambda\cosh V+s$, which is equivalent to $(\cosh V/m)'=s/m$. The formula for $e^{2\vartheta}$ follows from $\sinh V=m\,e^\vartheta$. Reversing $\sigma$ treats $\vartheta'<0$.

For uniqueness, let $f_1,f_2$ be invariant realizations, normalized with the same $P$. Suppose first that $\vartheta_1',\vartheta_2'>0$, with constants $c_1,c_2$. Since $\vartheta_i$ is an increasing diffeomorphism of $\R$, $e^{2\vartheta_i}=(c_i+\Phi)^2-m^{-2}\to0$ as $\sigma\to-\infty$, and subtracting, $(c_2-c_1)(c_1+c_2+2\Phi)\to0$. If $c_1\ne c_2$, then $\Phi\to-(c_1+c_2)/2$, so $c_1+\Phi$ and $c_2+\Phi$ tend to $\pm(c_1-c_2)/2$, and one of these limits is negative, whereas $c_i+\Phi=\cosh V_i/m>0$. So $c_1=c_2$, $V_1=V_2$, and $f_1,f_2$ are congruent by Lemma~\ref{lem:cpreduce}. The case $\vartheta_1',\vartheta_2'<0$ reduces to this one by reflecting $\sigma$. Suppose now that $\vartheta_1'>0>\vartheta_2'$. For $f_1$, $\vartheta_1\to+\infty$ as $\sigma\to+\infty$ and $e^{\vartheta_1}\le c_1+\Phi$, so $\int^{+\infty}s/m\,d\sigma=\infty$. For $f_2$, the first part applies to the reflected data $\tilde m(\sigma)=m(-\sigma)$ and gives $\tilde c+\tilde\Phi>0$, where $\tilde\Phi(\sigma)=-\int_{-\sigma_0}^{-\sigma}s/m\,d\tau$; if $\int^{+\infty}s/m\,d\sigma=\infty$, then $\tilde\Phi(\sigma)\to-\infty$ as $\sigma\to-\infty$, which is impossible. So $\int^{+\infty}s/m\,d\sigma<\infty$, a contradiction.
\end{proof}
\section{Remarks and questions}\label{sec:remarks}

\emph{Uniqueness for smooth data.} Let $d$ be a $C^\infty$ metric with $K_d<1$ as in Theorem~1. By Theorem~2(e), every realization $(N,Q,h)$ of $d$ as in Theorem~1 has smooth strictly convex boundary. Is it unique, as in Corollary~4(c): given two realizations $(N_i,Q_i,h_i)$, $i=1,2$, is there an isometry $\Phi\colon Q_1\to Q_2$ with $\Phi\circ h_1$ isotopic to $h_2$? We expect an affirmative answer. The argument of Corollary~4(c), with Lemma~\ref{lem:segment}(b) and the injectivity in~\cite[Theorem~0.2]{Schlenker06}, would give it if the $h_i$ were isotopic to diffeomorphisms for a smooth structure on $M$; homotopy would not suffice, since for compressible $\partial M$ homotopic homeomorphisms of $M$ can differ on $\partial M$ by twists about meridians (the group $\mathrm{Mod}_0(M)$ of Theorem~\ref{thm:param}). This needs the statement that every homeomorphism between compact smooth $3$-manifolds is isotopic to a diffeomorphism, for which we have not found a precise reference; its ingredients are in~\cite{Moise77,Bing59,EK71,Munkres60,Cerf68,Hatcher83}. The same question can be asked for the induced metric, for the realizations of smooth metrics of curvature greater than $-1$ in Theorems~8 and~9.

\emph{Uniqueness for general metrics.} Are the realizations of Theorems~1, 6, 8 and~9, or those of~\cite{PaperH}, unique for general metrics? For the sphere, this is the uniqueness part of the announcement in~\cite[\S7.4]{DM99}, of which Corollary~4(a) is a special case. For the induced metric, Prosanov proved uniqueness for compact Fuchsian manifolds with convex boundary, with no assumption on the boundary beyond convexity~\cite{Prosanov23}. One possible route is a quantitative stability version of the polyhedral uniqueness theorems~\cite{HR93,Schlenker01,Fillastre11,FI11,Prosanov25}, combined with the polyhedral approximations used for existence. Another is Pogorelov's transformation of pairs of isometric surfaces, which Milka used in de Sitter space~\cite{Milka86}; there the restriction to small bodies comes from the need to prove that the transformed surfaces are convex.

\emph{Smooth cusps.} For the induced metric, see Proposition~\ref{prop:cuspinfrig} and Remark~\ref{rem:cuspLLR}. For general metrics of curvature at most $1$ on the torus, uniqueness of the cusps of~\cite[Theorem~10.3]{PaperH} is part of the previous question. Are the realizations of Theorem~6 and Corollary~7 unique for smooth data, already for one cusp and one further boundary component?

\emph{Mixed data.} Are the realizations of Theorem~10 unique? For smooth data, the dual sides of every realization are smooth and strictly convex (Remark~\ref{rem:mixsmooth}), so for such data the regularity question concerns only the induced sides, as for Theorems~8 and~9. Does Theorem~10 extend to manifolds whose boundary is compressible?

\emph{Degenerate realizations.} Does every doubled metric that is not hyperbolic have a non-degenerate realization?

\emph{Regularity for the induced metric.} Without the assumptions of Corollary~\ref{cor:indsmooth}, does every smooth metric of curvature greater than $-1$ on $\partial_0M$ have a realization as in Theorem~9 with smooth strictly convex boundary, and is every realization in Theorem~9, or in Theorem~8(i), of such a metric smooth and strictly convex?

\emph{Rank-one cusps.} Theorems~6, 9 and~10 exclude rank-one cusps. With them the conformal boundary consists of punctured surfaces; for the dual metric, the dual surfaces have non-compact quotients, and the compactness arguments of~\cite[\S7.4]{PaperH}, which use closed surfaces, do not apply as they stand. Convex torus boundary components, as opposed to cusps, are not covered either.

\emph{Complete surfaces with a round circle at infinity.} Let $h$ be a complete metric on $\mathbb D$ with $K_h\ge-1/\eps$. By Theorem~\ref{thm:cpD}, uniqueness among all realizations of $h$ (\S\ref{sec:introcomplete}) reduces to the property that every realization of $h$ lies within bounded distance of the plane bounded by its ideal circle; Proposition~\ref{prop:cpdeep} proves it when $\limsup_{z\to\infty}K_h<0$, Theorem~\ref{thm:cpF}(i) when $h$ has bounded derivatives and $K_h\le0$, and, when $h$ has a realization, by Proposition~\ref{prop:cpbounded} it forces $(\mathbb D,h)$ to be bi-Lipschitz to the hyperbolic plane. Does this property hold whenever $(\mathbb D,h)$ is bi-Lipschitz to the hyperbolic plane? This is open also for $K_h\le0$. The property holds if $K_h\in[-1/\eps,1-\eps]$, $h$ has bounded derivatives in the sense of~\cite[Definition~1.10]{Schlenker20}, and the closed geodesics of $h$ have length at least $2\pi+\eps$; such $h$ are bi-Lipschitz to the hyperbolic plane, since bounded derivatives include a bound on the conformal factor. Indeed, by the bound on principal curvatures of~\cite[Lemma~3.1(2)]{Schlenker20}, Theorem~\ref{thm:cpbgdist} applies to every realization of $h$, and Theorem~\ref{thm:cpD} then gives uniqueness for all such $h$. For $K_h\le0$ this is Theorem~\ref{thm:cpF}(i), the condition on closed geodesics being vacuous, and Proposition~\ref{prop:cpcurvbound} proves the bound on principal curvatures. By Lemma~\ref{lem:cpblowup} and Proposition~\ref{prop:cptubes}, a realization with unbounded principal curvatures produces, after recentring, thin two-sided tubes around a geodesic, closed off by caps whose total curvature tends to $2\pi$. We know no realization at unbounded distance from its plane of data with bounded derivatives (for data without bounded derivatives, see Remark~\ref{rem:cpunbounded}); by Theorem~\ref{thm:cpF} there is none when $K_h\le0$.

If $-1/\eps\le K_h<0$ and $\sup K_h=0$, existence is open, and so is uniqueness for data without bounded derivatives (Theorem~\ref{thm:cpF}). By Remark~\ref{rem:cpsupK0}, existence then requires local rather than global $C^0$ estimates for the approximants, and uniqueness for such data a comparison among realizations at unbounded distance from their plane. For metrics with $K_h\le-\delta<0$ outside a compact set, existence reduces to the uniform bound~\eqref{eq:cpU} (Remark~\ref{rem:cpU}), which is open when compact regions of positive curvature carry closed geodesics. For Schlenker's hypotheses $K<1$ and $L>2\pi$ in general, positive curvature is allowed everywhere, constants are no longer barriers for~\eqref{eq:cpE}, and the approximants must keep their contractible closed geodesics longer than $2\pi$.

In the point case~\cite[Question~4.12]{Schlenker20} beyond the doubly periodic case of Theorem~11, the polar surface of a smooth strictly convex surface with a single ideal point is a graph in the parabolic slicing of Remark~\ref{rem:cpslicings}, and its graph function satisfies~\eqref{eq:cpEgen} with $\lambda\equiv1$. Without invariance, the equation has no zeroth-order term, the dilations centred at the ideal point add constants to the solutions, and the argument of Theorem~\ref{thm:cpcomparison} gives no contradiction; a Liouville-type theorem for~\eqref{eq:cpEgen} with $\lambda\equiv1$ would be needed. The same equation appears at the ends of realizations at unbounded distance from their plane: there $\coth v_2-\coth v_1\approx4e^{-2v}(v_1-v_2)$, and~\eqref{eq:cpE} approaches the equation of the parabolic slicing.

Theorem~12(ii), Theorem~13 and Theorems~\ref{thm:cpC} and~\ref{thm:cpD} should extend to all closed convex sets with round ideal circle whose dual metric is isometric to $h$, using the local regularity theorem behind Theorem~2 (Theorem~\ref{thm:Cinfty}), once the dual metric of unbounded convex sets is set up as in~\cite[\S\S9--10]{PaperH}. Versions of the Omori--Yau principle under weaker hypotheses~\cite{PRS05,AMR16} may allow some decay of $K_h$ at infinity in Theorems~\ref{thm:cpC} and~\ref{thm:cpD} (see Remark~\ref{rem:cpscope}(3)).

\section{External results used}\label{sec:extres}
We use the following results without reproving them; other results, which are standard or come from~\cite{PaperH}, are cited where they are used. Theorems~1 and~6 use the existence part of Schlenker's theorem~\cite[Theorem~0.2]{Schlenker06}, applied to the approximations of~\cite[Appendix~A]{PaperH}; Corollary~4(b),(c) use its uniqueness part, and Corollary~4(a) uses~\cite[Th\'eor\`eme~7.3]{Schlenker96}. Theorem~5(i) uses the convergence theorem for curvature measures~\cite[Ch.~VII, Theorem~6]{AZ62}, and Theorems~2 and~5 use Caffarelli's regularity theory for the Monge--Amp\`ere equation~\cite{Caffarelli90b,Caffarelli90a,Caffarelli91}. Theorems~1, 6, 8 and~9 use the parametrization of convex co-compact and geometrically finite structures by their conformal boundaries (Theorem~\ref{thm:param} and Lemma~\ref{lem:gfunique}) and the results of Bridgeman and Canary~\cite{BC12} (Lemma~\ref{lem:domes} and Proposition~\ref{prop:ccB}). Theorems~6 and~9 use Magid's filling theorem~\cite[Theorem~1.2(i),(iii)]{Mag12} with the cone deformation of~\cite[\S4.3 and Lemma~4.6]{Mag12}; the continuation of cone deformations in Lemma~\ref{lem:bromcont}, from~\cite[proof of Theorem~6.11]{Bro04}, with~\cite[Proposition~4.1 and Theorems~6.10 and~6.11]{Bro04} and~\cite[Theorem~3.2(2) and Lemma~4.5]{Mag12} for its hypotheses; Bromberg's local parametrization~\cite[Theorem~1.1]{Bro04}; the drilling theorem of Brock and Bromberg~\cite[Theorem~6.2]{BB04}, with its tube-radius hypothesis from~\cite[Theorem~6.9]{BB04}, the uniform constant of~\cite[Theorem~1.1]{FPS22b}, and~\cite[Corollary~6.10 and Theorem~6.12]{BB04} and~\cite[Theorem~1.1(1)]{BBinf17} for the homotopy class of its bilipschitz map; McMullen's convergence of cores~\cite[Theorem~4.1]{McM99}; and, for the markings, Hejhal's theorem~\cite[Theorem~1]{Hej74} and Ker\'ekj\'art\'o's theorem~\cite{Ker19,CK94} (Lemma~\ref{lem:confrigid}). Theorems~8 and~9 use Labourie's theorem~\cite{Lab92} and the approximation lemmas~\cite[Lemmas~1.13 and~1.14]{Slutskiy18}, and the last statement of Theorem~8 uses the Dehn--Nielsen--Baer theorem for closed non-orientable surfaces~\cite{Mangler39} (Lemma~\ref{lem:indPFreal}). When $\partial_0M$ is incompressible, Theorem~9 also uses the results on incompressibility after Dehn filling~\cite[Theorem~1]{Wu92} and~\cite[Theorem~2.4.3(b)]{CGLS87} and the $6$-theorem for pared manifolds~\cite[Theorem~3.1]{FPS22b} (Lemma~\ref{lem:slopes}). Corollary~\ref{cor:indsmooth} is conditional: part~(a) on the properties~(S1) and~(S2) of~\S\ref{sec:indgfsmooth} of the Monge--Amp\`ere structure constructed in~\cite{Lab89}, to which we apply Labourie's compactness theorem~\cite[Th\'eor\`eme~1.2]{Lab97}, in the setting of~\cite[\S2.10]{Lab97}, or on the assumption of part~(b); part~(b) on Pogorelov's regularity theorem as quoted in~\cite[Theorem~1.10]{FIV16}. Proposition~\ref{prop:indcond} uses~\cite[Corollary~4.8]{DS26}, and Remark~\ref{rem:cuspLLR} uses~\cite[Theorem~1.2]{LLR26}. Theorem~10 uses the existence theorem of Chen and Schlenker~\cite[Theorem~1.6 and Definition~4.2]{CS25}, applied to smooth approximations of the data, together with the results listed above for the steps of the proofs of Theorems~1, 6, 8 and~9 that it reuses; if all the data are conformal structures, it uses instead the surjectivity of the map $\beta$ of Theorem~\ref{thm:param}~\cite[Theorem~11.1]{Can10}, \cite[\S3, Theorem~3.1]{Can10b}. Propositions~\ref{prop:B} and~\ref{prop:ccB} and Section~\ref{sec:mixed} use Sullivan's theorem in the form of Epstein and Marden~\cite{Sullivan81,EM87}, and Sections~\ref{sec:gf} and~\ref{sec:mixed} use Maskit's theorem on groups with two invariant components~\cite[Theorem~7]{Har78},~\cite{Mas70}. Section~\ref{sec:complete} uses the Omori--Yau maximum principle for the Hessian~\cite{Omori67}, in the form stated in~\cite[(1.1)]{FB14} (Theorem~\ref{thm:cpOY}), Schlenker's compactness theorems~\cite[Th\'eor\`emes~5.5 and~5.6]{Schlenker96} (Theorems~\ref{thm:cpsch96} and~\ref{thm:cpsch96b}; Theorem~\ref{thm:cpF} uses both), the Schwarz lemmas of Ahlfors~\cite{Ahlfors38} and Yau~\cite{Yau78} (Lemma~\ref{lem:cpschwarz}), the interior gradient estimate for Poisson's equation~\cite[Theorem~3.9]{GT} (Lemma~\ref{lem:cpconf}), and the residual finiteness of surface groups~\cite{Hempel72} (Lemma~\ref{lem:cpgroups}). Remark~\ref{rem:cpscope1}(3), on which the scope statement of Remark~\ref{rem:cpscope}(1) rests, uses Tietze's local-to-global principle~\cite{Tietze28}, as does~\S\ref{sec:mixfinite}. The statement on Schlenker's bounded geometry in Section~\ref{sec:remarks} uses~\cite[Lemma~3.1(2)]{Schlenker20}.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}